\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=23mm,top=23.5mm,bottom=22mm,headheight=15pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{mathtools,bm,booktabs,array,tabularx,enumitem,needspace}

\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{165267}
\definecolor{slate}{HTML}{43515B}
\definecolor{rulegray}{HTML}{9DADB3}
\colorlet{accent}{ink}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Single-source shortest paths with arbitrary real weights},
 pdfauthor={Yilin Liu},pdfsubject={MSC 2020: 05C85, 68R10, 68W20, 68W40},
 pdfkeywords={single-source shortest paths, directed graphs, real weights, negative cycles, Las Vegas algorithms}}
\allowdisplaybreaks[1]
\setlist{leftmargin=1.8em,itemsep=2pt,topsep=4pt,parsep=0pt}
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\hd}[1]{\par\Needspace{5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\out}{\mathrm{out}}

\newcommand{\N}{\mathbb{N}}

\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\roundup}[1]{\left\langle #1\right\rangle}
\bookmarksetup{depth=2}
\makeatletter

\newcommand{\runningpart}{Single-source shortest paths}
\def\ps@paper{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\color{slate}\runningpart\hfill\rightmark}%
                \vskip 4.6pt{\color{rulegray!67}\hrule height .32pt}}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\small\thepage\hfil}\let\@evenfoot\@oddfoot}
\renewcommand*\l@section[2]{%
  \addpenalty{-\@lowpenalty}\addvspace{3.25pt}%
  \begingroup\@dottedtocline{1}{0pt}{2.55em}{#1}{#2}\endgroup}
\renewcommand*\l@part[2]{%
  \par\addvspace{12pt}\noindent{\normalsize\bfseries #1}\par\nobreak
  \vspace{1.5pt}}
\renewcommand{\tableofcontents}{%
  \thispagestyle{plain}\phantomsection\pdfbookmark[0]{Contents}{nav.toc}%
  \section*{\contentsname}%
  \begingroup\hypersetup{linkcolor=black}%
  \renewcommand{\@dotsep}{7.5}\@starttoc{toc}\endgroup}
\makeatother
\newcommand{\parthead}[1]{\par\noindent{\large\bfseries\color{ink}#1\par}%
   \vspace{5pt}{\color{rulegray}\hrule height .4pt}\par}
\newcommand{\startgroup}[1]{\clearpage\renewcommand{\runningpart}{#1}\thispagestyle{plain}}

\newcommand{\partline}[2]{\startgroup{#1\enspace #2}\phantomsection
  \addcontentsline{toc}{part}{#1\texorpdfstring{\quad}{ }#2}%
  \parthead{#1\quad #2}}

\title{Single-source shortest paths with arbitrary real weights}
\author{Yilin Liu}
\date{3 January 2027}
\makeatletter
\newcommand{\resultbookmark}[1]{\bookmark[level=2,dest=\@currentHref]{#1}}
\def\@maketitle{\begin{center}
  {\LARGE\@title\par}\vskip .65em
  {\large\@author\par}\vskip .22em
  {\small\@date\par}\end{center}}
\makeatother
\newcommand{\LV}{\mathrm{LV}}
\newcommand{\Det}{\mathrm{det}}
\newcommand{\Dc}{D_{\star}}

\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{9\baselineskip}}
\AddToHook{env/claim/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/proof/before}{\par\Needspace{4\baselineskip}}
\begin{document}
\maketitle

\begin{abstract}
We solve the single-source shortest paths problem in directed
graphs with arbitrary real weights. Our deterministic algorithm takes
$O(n)+m\exp(O(\sqrt{\log n}))$ time in general and $O(m\log n)$ time
when the average degree grows polynomially in $n$.
On dense graphs it runs in $O(m(\log\log n)^3\log\log\log n)$ time.
Our Las Vegas algorithm runs in $O(n+m\log^3 n)$ time in general
and $O(m\log\log n)$ time for graphs of inverse
polylogarithmic density or greater, both in expectation and with high probability.
Both algorithms use only addition and comparison on real weights
and compute all distances in the presence of negative cycles.
On a fixed graph, the Las Vegas bound plus linear time per query
suffices for adaptive queries from sets of~sources.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $G$ be a directed multigraph with $n$ vertices, $m$ arcs and
real arc weights. The distance from $s$ to $v$ is the infimum of the
costs of walks from $s$ to $v$. It is $+\infty$ if $v$ is
unreachable and $-\infty$ if the costs are unbounded below.
We use the addition--comparison RAM of Appendix~\ref{app:model}.
All logarithms are binary. For sufficiently large $n$~write
\[
                 L=\log n,\qquad \ell=\log L,\qquad z=\log\ell .
\]

\begin{mainthm}\label{thm:summary}
\resultbookmark{Theorem 1. Single-source shortest paths}
Given a source, we can compute all distances, a shortest-path tree
on the vertices at finite distance and negative cycles with paths
certifying all distances of $-\infty$. The running times~are
\[
\begin{aligned}
 T_{\Det}&=O(n)+mL\exp\!\left(O\!\left(\frac{L}{\sqrt L+\log(1+m/n)}\right)\right),\\
 T_{\LV}&=O(n+mL^3).
\end{aligned}
\]
The deterministic time is worst case. The Las Vegas time holds
in expectation and with probability at least $1-n^{-c}$ for
every fixed $c>0$.

For $m/n=n^{\Omega(1)}$ the deterministic time is $O(mL)$.
For $m=\Omega(n^2)$ the two bounds improve~to
\[
                 T_{\Det}=O(m\ell^3 z),\qquad T_{\LV}=O(m\ell).
\]
The Las Vegas bound $O(m\ell)$ holds throughout the range
$m\ge n^2/L^{O(1)}$.
\end{mainthm}

The difficulty with arbitrary real weights is that large positive
and negative costs can cancel to any precision. We locate the precision
needed on a cycle in two ways. One uses the cost of a round trip
between its vertices. The other tracks changes in the individual
arc costs under reweighting. The graph density determines which
computation to~use.

\clearpage
\subsection{Running times at all densities}\label{sec:rates}
Put $\mu=\min\{m,n^2\}$. For an empty arc set $T_{\Det}=T_{\LV}=O(n)$.
For $m>0$~write
\[
       R=n^2/\mu,\qquad
       d=\log R,\qquad x=\log(1+\mu/n).
\]
A linear scan keeps a lightest arc per ordered pair, so at most
$\mu$ arcs remain. As the density
increases, $d$ decreases to zero and $x$ increases to about $L$.

\hd{Compression}
Both algorithms use the same deterministic bound per arc. Put
$t=L/(L^{2/3}+d)$ and $\tau=\log(4+t)$. For sufficiently large
absolute constants $C,H$, define
\begin{equation}\label{eq:middle}
     D=L\exp\!\left(\frac{CL}{\sqrt L+x}\right)
                   \frac{\tau^H}{t^{7/18}} .
\end{equation}
The exponential factor is bounded at polynomial average degree.
The last factor tends to zero when $d=o(L)$.

\hd{Repeated searches}
Put $U=\ell+d$, $B=L/\ell^{1/8}$ and $p=R\ell^6/L$. The two
bounds per arc~are
\[
\begin{aligned}
 S_{\Det}&=\ell^3(z+d^2)
      +\left(\frac{Bp}{\log(1+B/p^2)}\right)^{1/3},\\
 S_{\LV}&=U+\frac{U^4\tau^2}{L\log\tau}.
\end{aligned}
\]

\begin{mainthm}[All densities]\label{thm:all}
\resultbookmark{Theorem 2. All densities}
With the output and guarantees of Theorem~\ref{thm:summary},
the running times~are
\[
        T_i=O\bigl(n+m+\mu\min\{D,S_i\}\bigr),
                 \qquad i\in\{\Det,\LV\}.
\]
\end{mainthm}
\noindent
The choice uses only the numbers of vertices and arcs.
For instance, the Las Vegas search takes $O(\ell+d)$ time per
arc for $d\le (Lz/\ell^2)^{1/3}$. In this range the second term
of $S_{\LV}$ is $O(U)$.

\subsection{Online queries}
Write $T_{\LV}$ for the Las Vegas time bound in Theorem~\ref{thm:all}.

\begin{corollary}[Online shortest paths]\label{cor:online}
\resultbookmark{Corollary 1.1. Online shortest paths from sets of sources}
On a fixed graph with arbitrary real weights, a Las Vegas algorithm
answers $q$ adaptive queries in total~time
\[
                O\bigl(T_{\LV}+q(n+\mu)\bigr)
\]
including preprocessing, in expectation and with high probability.
Each query specifies a set $S$ of sources. Before the next query
the algorithm returns $\min_{u\in S}\dist(u,v)$ for every $v$,
a shortest-path forest on the finite part and certificates for
all distances of $-\infty$.
\end{corollary}
\noindent
For nonnegative weights the preprocessing is deterministic and
takes $O(s\log s)$ time for $s=n+m$. The total time is
$O(s(q+\log s))$ in expectation and with high probability in $s$.
Section~\ref{sec:online} proves both~statements.

\clearpage
\section{Comparison with earlier work}\label{sec:prior}
\subsection{Changes from the first version}

\hd{General graphs}
The first version~\cite{v1} gave a deterministic running time~of
\[
       n\exp\!\big(O(L^{2/3})\big)+m\exp\!\big(O(L^{1/3})\big).
\]
Theorem~\ref{thm:summary} gives $O(n)+m\exp(O(\sqrt L))$.
The general Las Vegas bound remains $O(n+mL^3)$.

\hd{Polynomial average degree}
For $m/n=n^{\Omega(1)}$ the deterministic bound improves from
$O(mL^3/(\ell z))$ to $O(mL)$. The earlier algorithm grouped
successive updates by scale. We choose the size of the compressed
graph from the average degree. This separates the work charged to
vertices from the work charged to arcs. At polynomial average
degree the vertex term fits in the arc budget and the recursion
has constant~depth.

\hd{Dense graphs}
At $m=\Theta(n^2)$ the deterministic and Las Vegas bounds in the
first version were $O(mL^3/(\ell z))$ and $O(mL)$, respectively.
They~become
\[
                         O(m\ell^3z)\quad\text{and}\quad O(m\ell).
\]
The latter bound extends to inverse polylogarithmic density.
For example, when $m=\Theta(n^2/L)$ the earlier Las Vegas
bound was $O(mL\ell)$. See~\cite[Theorem~3]{v1} for the
earlier bounds at other~densities.

The first version packed the results of comparisons for short
lists of arcs. Here we keep the information needed to reuse a row
even as its set of active columns changes. The deterministic
algorithm restricts the encoding to a subset of columns. The
Las Vegas algorithm uses one sampled rank at each scale. Static
lists locate the corresponding~split.

\hd{Negative cycles}
The first version allowed termination at a reachable negative
cycle. Theorem~\ref{thm:summary} identifies every vertex at
distance $-\infty$ and computes the remaining distances.
We save one negative cycle in each strong component that contains
one. These cycles and two traversal forests give all the
certificates in linear~space.

\hd{Online queries}
For nonnegative weights we retain the $O(s(q+\log s))$ total time
of~\cite[Corollary~1.1]{v1}. For signed weights the earlier
$O(s(q+\log^3s))$ algorithm could stop at any negative cycle
during preprocessing. Corollary~\ref{cor:online} allows a set
of sources and returns the complete distance vector for every
query. A common price on the components without negative cycles
lets us pay the bound of Theorem~\ref{thm:all} once and add
$O(n+\mu)$ per query to the total~time.

\clearpage
\subsection{Related work}\label{sec:related}

\hd{Arbitrary real weights}
The Bellman--Ford algorithm spends $O(mn)$ time on the reachable
graph. Fineman~\cite{Fineman} gave the first polynomial improvement,
a randomized $\widetilde O(mn^{8/9})$ bound.
Li, Li, Rao and Zhang~\cite{LLRZ} introduced a shortcutting method
that reduces the number of negative arcs needed to realize shortest
paths. Li, Li and Zhang~\cite{LLZ} and Khanna and Song~\cite{KS}
independently obtained $n^{2+o(1)}$ time, almost linear in the
input size on dense~graphs.

Hair, Li, Li and Zhang~\cite[Theorem~1.1]{HLLZ} obtained a Las Vegas
bound of $m^{1+o(1)}$ by controlling the total size of the shortcuts
through betweenness reduction and unfolding. The first
version~\cite{v1} gave polylogarithmic randomized overhead and
deterministic almost-linear time at every density. The improvements
here come from sharing comparisons across searches and sharing
changes of price across~arcs.

\hd{Integral weights and scaling}
For integer weights bounded below by $-W$, Bernstein, Nanongkai
and Wulff-Nilsen~\cite{BNW} combined scaling with directed
low-diameter decompositions. Li, Mowry and Rao~\cite{LMR}
obtained a randomized bound of $O((m+n\ell)L\ell\log(nW))$.
Haeupler, Jiang and Saranurak~\cite{HJS} gave a deterministic
algorithm based on path covers. Duong~\cite{Duong} obtained
$O((m+n\ell)L^2\log(nW))$ deterministically using size-sensitive
padded decompositions. For polynomially bounded integer weights
and no negative cycle, Li~\cite{XL} gave a deterministic
$O(n+mL^2\ell/z)$ algorithm on a word RAM.
Here the input weights have no prescribed scale. We obtain
integer instances by locating the precision needed on~cycles.

\hd{Repeated searches}
For nonnegative real weights, Duan, Mao, Shu and Yin~\cite{DMSY}
gave a deterministic single-source bound of
$O(m\sqrt L+\sqrt{mnL\ell})$ on the reachable graph.
For all pairs, Kawarabayashi, Kohara and Masuda~\cite{KKM}
gave an $O(n(n+m))$ deterministic algorithm in the path-comparison
model for arbitrary real weights, with the option of reporting
a negative~cycle.

In the online problem each source may depend on the preceding
answers. For polynomially bounded nonnegative integer weights,
Jo~\cite{Jo} obtained $O((n+m)\ell)$ preprocessing and
$O(n+m)$ worst-case time per query on a word RAM, deterministically.
Our searches on nonnegative real lengths accept an entire vector
of initial distances. On sparse graphs with $m=O(n)$ and
$q\ge L$, their total time matches the cost of writing the~answers.

\hd{Deterministic compression}
Our construction draws on the cut--matching method of
Chuzhoy et al.~\cite{CGL} and the dynamic cut approach to dual
optimization of van den Brand et al.~\cite{BC}. In our setting
a few arcs can have arbitrarily large residuals. We approximate
the cost of a potential simultaneously at every truncation level.
Section~\ref{ma:failure} uses this property to certify a negative~cycle.

\clearpage
\section{Technical overview}\label{sec:guide}

Consider opposite arcs $uv$ and $vu$ of weights $a$ and $-a+\epsilon$,
where $0<\epsilon<a$. Reweighting by a vertex price $p$ adds
$p_u-p_v$ to the cost of $uv$. Both arcs become nonnegative
precisely~when
\[
                         a-\epsilon\le p_v-p_u\le a .
\]
The width of this interval is the cost of the cycle. It can be
arbitrarily small compared with either input~weight.

Write $(\nabla p)_{uv}=p_u-p_v$. A price is \emph{feasible} if
$w+\nabla p\ge0$. Reweighting preserves cycle costs, so feasibility
excludes negative cycles. Conversely, in their absence the distances
from a new source with zero-cost arcs to all vertices give a feasible
price. We call these the \emph{zero-source distances}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 box/.style={align=center,inner xsep=2pt,inner ysep=4pt,
 minimum width=3.72cm,minimum height=1.32cm,font=\small,
 draw=rulegray,line width=.45pt,rounded corners=1.3pt},
 wide/.style={box,minimum width=7.72cm},
 use/.style={fill=ink!4,draw=ink!58},
 flow/.style={-{Stealth[length=5pt,width=4pt]},line width=.6pt,draw=ink}]
\node[box] (fix) at (0,0)
 {\textbf{Fixed graph}\\I\quad Lemma~\ref{rs:batch}};
\node[box,use] (online) at (4,0)
 {\textbf{Online queries}\\Corollary~\ref{cor:online}};
\node[wide] (round) at (2,-1.95)
 {\textbf{Round trips and local prices}\\II\quad \S\S\,\ref{ra:start}--\ref{ra:pass2}};
\node[box] (det) at (0,-3.90)
 {\textbf{Row encodings}\\VI\quad \S\,\ref{db:rowprep}};
\node[box] (lv) at (4,-3.90)
 {\textbf{Sampled ranks}\\VII\quad \S\,\ref{sec:one-sample}};
\node[box,use] (dt) at (0,-5.85)
 {\textbf{Deterministic}\\Proposition~\ref{prop:dense-det}};
\node[box,use] (lt) at (4,-5.85)
 {\textbf{Las Vegas}\\Proposition~\ref{prop:dense-lv}};
\node[wide] (fit) at (10.23,0)
 {\textbf{Paths and residuals}\\III\quad \S\S\,\ref{sec:compression}--\ref{dc:pieces}};
\node[box] (star) at (8.23,-1.95)
 {\textbf{Two-edge paths}\\IV\quad \S\,\ref{app:sparse}};
\node[box] (batch) at (12.23,-1.95)
 {\textbf{Batched updates}\\V\quad \S\,\ref{app:midbase}};
\node[wide] (rec) at (10.23,-3.90)
 {\textbf{Recovery from cycle bounds}\\III\quad \S\,\ref{do:win}};
\node[wide,use] (comp) at (10.23,-5.85)
 {\textbf{Deterministic compression}\\\S\,\ref{sec:compression}\quad $O(n+mD)$};
\node[box,use,minimum width=15.95cm,minimum height=1.04cm] (all) at (6.115,-7.7)
 {\textbf{All densities}\qquad \S\,\ref{sec:reduction}\qquad Theorems~\ref{thm:summary} and~\ref{thm:all}};
\draw[flow] (fix)--(online);
\draw[flow] (fix.south)--(fix.south |- round.north);
\foreach \v in {det,lv} \draw[flow] (\v.north |- round.south)--(\v.north);
\draw[flow] (det)--(dt);
\draw[flow] (lv)--(lt);
\foreach \v in {star,batch} {
 \draw[flow] (\v.north |- fit.south)--(\v.north);
 \draw[flow] (\v.south)--(\v.south |- rec.north);}
\draw[flow] (rec)--(comp);
\foreach \v in {dt,lt,comp} \draw[flow] (\v.south)--(\v.south |- all.north);
\end{tikzpicture}
\caption{Main steps of the proof. Parts I and II give the uniform
Las Vegas bound. Parts VI and VII implement
the two passes of Part II on dense graphs. Roman numerals refer to parts.}
\label{fig:structure}
\end{figure}

\hd{From prices to distances}
Section~\ref{sec:reduction} solves the price problem separately in
each strong component. A negative cycle makes its entire component
and all its descendants have distance $-\infty$ whenever the
component is reached. On the components without negative cycles we can shift
the local prices in topological order. The resulting price works
for all sources at once. This is what permits online queries even
when only some of the sources reach a negative~cycle.

\hd{Notation}
Section~\ref{sec:rates} uses input parameters. Within a construction
$n,m$ refer to its own graph and $L$ may denote the integer logarithm
of a polynomial size bound. Appendix~\ref{app:model} gives the
elementary operations and the data structures used~throughout.

\clearpage
\subsection{Round trips and local precision}

Mark the arcs of negative reduced cost. A round either finds a
negative cycle or satisfies at least three quarters of the marked
constraints while preserving every unmarked constraint.
Rebuilding the price on the satisfied constraints leaves only the
exceptions as possible negative arcs. Thus the number of rounds
is logarithmic regardless of the range of the~weights.

\hd{One search per column}
For a fixed graph $P$ of unmarked arcs, define the closure of an
initial vector $a$~by
\[
                    (\mathcal C_P a)_v
                  = \min_u\{a_u+\dist_P(u,v)\}.
\]
Let $d_i$ give distances from a root using at most $i$ marked
arcs. Split a walk at its last marked arc. To obtain $d_{i+1}$
we close the~offers
\[
             a_v=\min\bigl\{d_i(v),
                  \min_{uv\ {\rm marked}}\{d_i(u)+w_{uv}\}\bigr\}.
\]
Only the offers change between columns. Part I organizes the fixed
graph into an ordered hierarchy and reuses its comparisons. On a
graph of size $s$ the expected cost of $t$ adaptive columns is
$O(s(L+t))$, including preprocessing. In Corollary~\ref{cor:online}
the offers come directly from the source~set.

\hd{The first pass}
Consider a closed walk $Q$ through an endpoint of a surviving
mark. Suppose it avoids omitted arcs and uses few marks.
Proposition~\ref{ra:treegoal} builds a tree whose edges represent
walks in both directions. Between any two vertices of $Q$, the
largest scale on the tree path is at most a polylogarithmic
multiple of $w(Q)$. The path realizes a round trip at this scale
up to another logarithmic factor. A cycle of cost zero therefore
forces exact~agreement.

Search from a sampled root in both directions. A thin layer
separates the graph at the cost of a few marked incidences.
Otherwise the two searches find a large region joined by cheap
round trips. Contract this region and process excursions through
its exterior. A decrease in scale can leave almost the entire graph
intact. Charging such decreases to the variation in the mass
reached from the root bounds the work independently of the
number of distinct~scales.

\hd{The second pass}
The tree now specifies a precision for each subproblem.
Solve disjoint pieces before copying their prices into an ordered
cover. A short path can follow the cover in order. Each restart
on a longer path costs at least one period, so contracting the
price axis periodically removes the surcharge for restarts
(Lemma~\ref{ra:period}). Only marked arcs whose required drop
meets a flattened interval can be lost. The two passes cost
$O(mL^2)$ per round on the reduced graph in expectation, with
the shared work of Lemma~\ref{ra:mixed} charged once over all~rounds.

\hd{Dense graphs}
Parts VI and VII process several offers in one word. Real weights
stay in real registers. Section~\ref{db:rowprep} encodes the
comparisons in a row and Section~\ref{db:colgroups} maintains them
as columns disappear. In the randomized search a sampled rank
determines where each list splits. Section~\ref{rb:stored} charges
the comparisons over the successive uses of the~list.

\clearpage
\subsection{Cycle costs from the history of slacks}

Compression estimates the precision needed on a cycle by watching
its individual arcs. In an ideal continuous process start each arc
with unit slack, increase a common multiplier $\Lambda$ of the
input weights and vary the price $p$. The slacks~satisfy
\[
 s_e=1+\Lambda w_e+(\nabla p)_e,\qquad
 \sum_{e\in C}s_e=|C|+\Lambda w(C).
\]
For the two opposite arcs at the start of this section the sum is
$2+\Lambda\epsilon$. Suppose we keep the slacks nonnegative until
one of the two first reaches a large threshold $H$. At this
instant the sum lies between $H$ and $2H$. Thus $H/\Lambda$
estimates $\epsilon$ within a constant factor, however small
$\epsilon$ is compared with the input~weights.

\hd{Recording a scale}
On a longer cycle the factor two becomes the length of the cycle.
An arc can be the first to reach the threshold on many cycles,
and we need only record its own scale. The discrete process
accounts for overshoots, changes of representation and rounding.
In the absence of a negative cycle the goal is a system of
constraints implying the original ones, with nonnegative labels
$L_e$~satisfying
\[
       \max_{e\in C}L_e\le w(C)\le A_0\max_{e\in C}L_e
\]
for every simple cycle of the system and a polynomial factor $A_0$.
In particular, every arc on a cycle of cost zero has label~zero.

\hd{Representing a change}
If an arc $uv$ uses a path through a center $a$, write
$w_{uv}=z_{ua}-z_{va}+r_{uv}$. For any extension of the price to
the center we~have
\[
 w_{uv}+p_u-p_v=(z_{ua}+p_u-p_a)-(z_{va}+p_v-p_a)+r_{uv}.
\]
A change in the first coordinate serves every arc using $ua$.
The cost of maintaining these coordinates depends on how often
a change is large relative to the current scale. A bound on the
sum of absolute changes alone can be dominated by one large
residual. Part III bounds the sum after truncation at every
threshold, so each update can be charged at its own~scale.

\hd{Two implementations}
Part IV uses two-edge paths and updates the endpoint tables as
the graph changes. Part V compresses a second time to handle
heavily used coordinates. When there are enough arcs, a common
partition serves several scales. Inside each block, the cut test
in Section~\ref{sec:masscuts} increases capacity at vertices
of small degree. This limits the number of arcs transferred to the
next graph while keeping one port at each end of an~edge.

\hd{Recovering a price}
Process overlapping ranges of labels. Smaller labels determine
the strong components to contract. On each quotient, differences
along a forest specify the price up to translation. Combining
the ranges in decreasing order leaves slack for later corrections.
Part IV obtains the differences for all ranges by one integer
search. Part V reads them from the history of the updates.
Both use the same correction in Section~\ref{do:win}.

\clearpage
\markboth{Contents}{Contents}
\tableofcontents
\clearpage
\bookmarksetup{startatroot}
\Needspace{12\baselineskip}
\section{Proof of the density bounds}\label{sec:reduction}

We first isolate the parts of the graph that require a general
shortest-path computation. On each resulting graph the basic task
is to find a feasible price $p$, so that $w_{uv}+p_u-p_v\ge0$,
or return a simple negative cycle. On a reduced graph without a negative
cycle, distances from any vertex give a feasible price by strong
connectivity.
Section~\ref{sec:allvalues} recovers all distances and~certificates.

\begin{lemma}[Reduction to strong components]\label{lem:size}
In $O(n+m)$ time we can reduce the basic computations to simple
strongly connected graphs with at most $3\mu$ arcs in total.
Each is complete or has average outdegree at least $\mu/n$.
\end{lemma}
\begin{proof}
Order vertices by a depth-first search. For an arc between
components the maximum finishing time in the tail component
exceeds that in the head component. Indeed if the tail component
is discovered first it reaches the head, whereas the head cannot
reach the tail. Search the transpose in decreasing finishing order,
skipping visited vertices. Each new search then extracts one whole
component. The two searches take linear~time.

Record a negative loop if present in each component. Remove loops
and use two stable counting sorts to keep a lightest representative
per ordered pair. Preserve this graph, including crossing arcs and
all components, for the final traversals. Store negative loops
separately. Skip singletons and components with a known negative
cycle. In each remaining component let $W$ be the largest absolute
weight of a representative. If $W=0$, take price zero and skip the
component. Otherwise, for $v$ vertices and $e$ arcs, fill~to
\[
               q=\min\{v(v-1),e+\lceil\mu v/n\rceil\}.
\]
Since $v\le e$, we have $\sum q\le3\mu$. Use row order and mark
the existing entries of each row as it is visited. Each skip charges
a vertex or an~arc.

Give every added arc cost $4vW$, formed by doubling and addition. A simple cycle using any such arc is positive.
Thus a returned negative cycle is original, and a feasible price
restricts to the original graph. Retain identifiers~throughout.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Comparing compression and search}\label{sec:choice}
On each graph of Lemma~\ref{lem:size} use its own parameters and~put
\[
             f_i=\min\{D,S_i\},\qquad i\in\{\Det,\LV\}.
\]
We write $f$ for either rate and $\lesssim$ for an inequality up
to an absolute factor. Since $1/3\le t\le L^{1/3}$ and
$\log^H(4+t)/t^{7/18}$ is bounded on this~interval,
\[
             L^{47/54}\lesssim D\le L\exp(O(\sqrt L)).
\]
When $D\lesssim S_i$ use the deterministic algorithm of
Section~\ref{sec:compression}. We show how to achieve the search
bound whenever $S_i\lesssim D$.

\hd{Near quadratic size}
If $d\le L^{2/3}$ then $x\asymp L$, $t\asymp L^{1/3}$,
$\tau\asymp\ell$ and $D\asymp\Dc=L^{47/54}\ell^H$.
For the deterministic search~write
\[
       W^3=\frac{Bp}{\log(1+B/p^2)},\qquad
       J=\log(2+\sqrt B/p).
\]
Since $\log(1+B/p^2)\asymp\min\{B/p^2,J\}$,
\[
      W^3\asymp p^3+\frac{Bp}{J},\qquad
      Bp=R\ell^{47/8},\qquad
      \frac{\sqrt B}{p}=\frac{L^{3/2}}{R\ell^{97/16}} .
\]
In particular $p\lesssim S_{\Det}\lesssim D$ implies
$R\lesssim L\Dc/\ell^6=o(L^2)$. Proposition~\ref{prop:dense-det}
therefore applies, with $J\asymp J_r$ and $W\asymp p+K_r$ in its notation.
Also $z+\log^2(2R)\asymp z+d^2$, giving the claimed~cost.

For the Las Vegas~search,
\[
 S_{\LV}\asymp U+\frac{U^4\ell^2}{Lz}.
\]
Hence $S_{\LV}\lesssim D$ implies
$U^2\lesssim(L\Dc z/\ell^2)^{1/2}=o(L/\ell^a)$ for every
fixed $a$. Proposition~\ref{prop:dense-lv} gives the required~bound.

\hd{Away from quadratic size}
For $d>L^{2/3}$ we have $S_{\Det}\gtrsim p\gg D$ and
$S_{\LV}\gtrsim L^{5/3}$. If $x\ge L/2$ then $D=O(L)$,
so compression suffices for both bounds. Otherwise $d\asymp L$
and $\tau\asymp1$, giving $S_{\LV}\asymp L^3$.
Sections~\ref{ra:start}--\ref{ra:pass2} give this bound
by repeated~searches.

\hd{Making the choice}
Compare the two costs once, within constant factors.
Take $C/\ln 2$ and $H$ integral. Bit lengths estimate $L,\ell,d,x$
to additive error $O(1)$. Rounding $\sqrt L$ up as well changes
$L/(\sqrt L+x)$ by $O(1)$, so round the exponent of two to an
integer. Dyadic estimates suffice for the remaining powers and
logarithms. Use the expression for $W^3$ with $J$ above to avoid
taking a logarithm near one. All comparisons take a constant
number of words. The estimates on either side of $d=L^{2/3}$
remain valid within a fixed factor of this threshold, where
compression wins for both~algorithms.

\Needspace{10\baselineskip}
\subsection{Uniform estimates}\label{sec:comparison}
For $x\le L/2$ we have $d\asymp L$. Thus
$f_{\Det}\asymp D$, $f_{\LV}\asymp\min\{D,L^3\}$ and both
rates are $\gtrsim L$. For $x\ge L/2$ compression costs $O(L)$
per arc. In particular $f_{\LV}=O(L^3)$ everywhere.
For $m\le n^2$ the bound $f_{\Det}\le D$ gives
the first estimate of Theorem~\ref{thm:summary}, since
$L/(\sqrt L+x)$ is bounded away from zero.
At polynomial average degree $x=\Omega(L)$, so the exponential
factor is bounded and $D=O(L)$.

If $R=O(1)$ then $p=o(1)$, $J\asymp\ell$ and
$W^3=O(\ell^{39/8})$. Thus $S_{\Det}=O(\ell^3 z)$,
which also proves the general deterministic estimate for $m>n^2$.
Throughout $R\le L^{O(1)}$ we have $U=O(\ell)$ and
$S_{\LV}=O(\ell)$.

\Needspace{10\baselineskip}
\subsection{Summing over strong components}\label{sec:componentcosts}

\begin{lemma}[Component costs]\label{lem:components}
One basic computation in each nontrivial strong component, from
an arbitrary local source, takes $O(n+m+\mu f)$ time in total,
with the guarantees of Theorem~\ref{thm:all}.
\end{lemma}
\begin{proof}
Use primes for the parameters of one reduced graph on $v$ vertices.
We show $D'\lesssim D$ and $f'\lesssim f$. Lemma~\ref{lem:size}
then gives the sum. Bounded orders are handled directly~below.

The function $g(t)=\log^H(4+t)/t^{7/18}$ is eventually decreasing
and $t\le L^{1/3}$. Thus $D\gtrsim Lg(L^{1/3})\asymp\Dc$.
For a complete component $R'\le2$, so $D'\lesssim\Dc$.
Its search costs are $O((\ell')^3 z')$ and $O(\ell')$,
respectively. These are bounded by the global rates since
$S_{\Det}\ge\ell^3z$ and $S_{\LV}\ge\ell$.

Otherwise $x'\ge x$, $R'\le R$ and $L'\le L$. In~particular
\[
             \frac{L'}{\sqrt{L'}+x'}\le \frac{L}{\sqrt L+x}.
\]
For $x\le L/2$ we have $g(t)\asymp1$ and $g(t')=O(1)$,
giving $D'\lesssim D$. The uniform bound $f'_{\LV}=O((L')^3)$
and Section~\ref{sec:comparison} give $f'\lesssim f$.

For $x>L/2$ we have $v\ge\mu/n$, so $L'\asymp L$ and
$t'\gtrsim t$. Hence $g(t')\lesssim g(t)$ and $D'\lesssim D$.
It remains to compare searches when $S_i\lesssim D$.
Here $d'\le d\le L^{2/3}$, $\tau'\asymp\tau\asymp\ell$,
$U'\le U$ and $p'\lesssim p$. Thus $S'_{\LV}\lesssim S_{\LV}$.
Also $B'\le B$ and $W$ increases with both $p$ and $B$, since
$u/\log(1+u)$ increases for $u>0$. Multiplying $p$ by a fixed
factor changes $W$ by at most a fixed factor. This gives
$S'_{\Det}\lesssim S_{\Det}$.

\hd{Direct computation}
For bounded orders and on timeout use $v$ Bellman--Ford passes
from zero, storing predecessors by pass. A strict improvement on
the last pass realizes a walk of $v$ arcs cheaper than every shorter
one to its endpoint. Its first cycle is negative by erasure.
Otherwise the labels are feasible. This costs $O(v^3)$.

\hd{Combining probabilities}
For $v\ge n^{1/8}$ use local tail exponent $8(c+2)$ and sum the
failure probabilities. For smaller components use independent bits
and cap the local run at $v^3$ operations, finishing by Bellman--Ford
on timeout. This increases the mean by at most a constant factor
by Markov's inequality. For a uniform bound $M=O(n^{3/8})$ on
each such time $X$, convexity gives $\E e^{X/M}\le
1+(e-1)\E X/M$. Their sum exceeds twice its mean plus
$(c+2)M\ln n$ with probability at most $n^{-c-2}$.
The extra term is $O(n)$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Combining the certificates}\label{sec:allvalues}
\begin{proof}[Completion of Theorems~\ref{thm:summary} and~\ref{thm:all}]
Call components with a negative cycle bad and save one such
simple cycle in each. On the original representative graph search
from the source. Assign $+\infty$ to unreachable vertices. Start a
second traversal at one vertex of the saved cycle in each reached
bad component. Assign $-\infty$ to exactly the vertices reached
this time. The two forests certify entry to the cycle and exit to
the destination. Repetitions give arbitrarily low costs. Conversely,
every walk from the source visiting a bad component ends in this
second set, since the cycle reaches the entire~component.

Use price zero on good singletons and on components skipped
because $W=0$. In every other good component take the local
price $p$ in input units. A computation using scaled costs can
return a shortest-path tree from a local vertex. No such tree
uses a padding arc, since between its ends there is an original
path of cost at most $(v-1)W<4vW$. Summing input weights along
the tree gives a feasible price without converting~denominators.

On the acyclic graph of good components use crossing lengths
$w_{uv}+p_u-p_v$. Distances from zero entries in topological
order give additive offsets making $p$ globally feasible there.
If the source is good, run the search of Section~\ref{pre:closure}
with this price and keep the reached vertices outside the second
traversal. Every walk to such a vertex stays in good components.
Each closed subwalk lies in one component and has nonnegative
cost, so erasure gives a simple minimizing path. Every tree ancestor is retained,
since otherwise the second traversal would also reach its
descendant. If the source is bad the finite part is~empty.

After setting aside isolated vertices the final search costs
$O(\mu+\min(n,2\mu)L)$, covered by the theorem since $f\gtrsim L$
when $x\le L/2$ and $nL=O(\mu)$ otherwise. Ordering,
traversals and restoration add $O(n+m)$. The same proof gives
$O(n+m+\mu D)$ using compression~alone.
\end{proof}

\bookmarksetup{startatroot}
\partline{Part I}{Online shortest paths}
\renewcommand{\runningpart}{Online shortest paths}
\Needspace{12\baselineskip}
\section{Prices, paths and ordered covers}\label{sec:common}
For a price $\pi$ put $(\nabla\pi)_{uv}=\pi_u-\pi_v$.
It is feasible if $w^\pi=w+\nabla\pi\ge0$.
The closure of entries $a$ is $d_v=\min_u(a_u+\dist(u,v))$.
Zero-source distances take $a=0$.
Use $n_0,\bar m$ for the local vertex and arc counts,
including any zero-source arcs, with $n_0\le\bar m+1$.

\hd{Size parameters}
On reduced graphs take $N=\roundup{16(n+\bar m+1)^2}$,
$L=\log N=\Theta(\log n)$ and $\ell=\lceil\log L\rceil$,
where $\roundup{x}$ is the least power of two at least $x>0$.
The shared tables of Appendix~\ref{app:model} cost
$O(N^{1/4})=O(n)$ once. The density test retains the parameters
of Section~\ref{sec:rates}. In the online setting use the size bound
chosen in Section~\ref{sec:online} instead.

\Needspace{10\baselineskip}
\subsection{Closure and shortest paths}\label{pre:closure}
To close $a$ under a feasible price $p$, run Dijkstra's algorithm
from $a-p$ with weights $w+\nabla p$ and add $p$ back. Indeed a path from $u$ to $v$
offers $a(u)+w(P)-p(v)$ before restoration. At extraction a
cheaper path would have a first unsettled vertex with smaller
tentative value. Change predecessors only on strict improvements
and rebuild on the resulting forest. For the final search set
$a_s=0$ and $a_v=+\infty$ elsewhere. It costs
$O(\bar m+n_0\log n)$ by Appendix~\ref{app:model}.

Traverse tight arcs from $s$ for a tree even with zero cycles.
Reachability, tree equalities and arc inequalities certify the answer
in linear time. For a negative closed walk, pop simple cycles at
repeated vertices on a stack and retain a negative one.
Section~\ref{sec:allvalues} supplies the entering~path.

\hd{Realizing prefixes}
For costs $x$, keep $q\le0$ and a walk $P_u$ ending at each $u$
with $x(P_u)\le q(u)$. A walk $Q:u\to v$ then~satisfies
\begin{equation}\label{eq:prefix}
 x(P_u Q)\le q(u)+x(Q)=(x+\nabla q)(Q)+q(v)\le(x+\nabla q)(Q).
\end{equation}
Begin at zero with empty walks. If $p$ is the zero-source
distance vector on any subgraph for $x+\nabla q+s$ with $s\ge0$, the update
$q\gets q+p$ preserves the property. Indeed for a realizing
path $Q:u\to v$ the new value is $q(u)+x(Q)+s(Q)$, so keep
$P_u Q$. Each update adds just one path to a traceback. Store its
predecessor forest, choosing fewest arcs on ties.
In particular, if every walk in the original graph costs at
least $-d$, the same holds in the full reweighted graph after
every update. This walk bound is equivalent to existence of a
feasible price of span at most $d$. One implication follows by
telescoping, the other by taking zero-source~distances.

\Needspace{10\baselineskip}
\subsection{Ordered covers}\label{pre:covers}
An ordered cover is a sequence of sets covering the vertices.
A walk respects the order if its vertex occurrences can be assigned
nondecreasing indices of sets containing them. Such a walk
propagates in one forward scan by closing each set in turn and
sending offers across~transitions.

\Needspace{4\baselineskip}
\begin{lemma}[Ordered cover at one scale]\label{rs:cover}
Let $z$ be nonnegative integer arc lengths and let each vertex have integer mass at least one plus its incident degree. Suppose the total mass $M$ is polynomial in $N$ and $T\ge1$ is a polynomially bounded power of two. Put $\Lambda=\roundup L$ and $H_0=\Lambda^{24}$. In deterministic time $O(ML)$ one can construct an ordered cover with the following~properties.
\begin{enumerate}
\item Every walk of length at most $T$ respects the order.
\item For any ordered pair of vertices in a member, the input graph contains a path between them of length at most $4H_0T$.
\item The total mass of all occurrences of vertices appearing more than once is $O(M/\Lambda^{22})$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\mu$ for vertex mass, extended to sets by summation. We first describe the order in terms of exact balls and then implement the searches by rounding the~lengths.

\hd{Peeling rule}
Write $H=H_0$, $h=\lceil\log(2M)\rceil+1$ and $\beta=4h/H$. In a call on $C$ fix the mass limit $\mu(C)/2$ and work on the remaining induced graph. From one center interleave forward and reverse searches by equal work. In each direction inspect closed balls $B_j$ at radii $2jT$ for $0\le j\le H/4$. Report a heavy ball as soon as its mass exceeds the limit. For $j\ge1$ accept a light ball~if
\[
 \mu(B_j\setminus B_{j-1})\le\beta\mu(B_j).
\]
A failed test increases the mass by a factor greater than $(1-\beta)^{-1}\ge\exp(\beta)$. Since $\exp(\beta H/4)>M$, each direction either succeeds or becomes~heavy.

On accepting a light ball, recurse on $B_j$ and remove only $B_{j-1}$. Put the resulting members last for a forward ball and first for a reverse ball. After a walk of length at most $T$ enters the inner forward ball, its remaining suffix lies in the outer ball. Assign this suffix to the recursive call and the preceding positions to the remainder. The reverse search uses a prefix. In particular the walk may visit and leave the outer layer before it first reaches the inner~ball.

If both directions become heavy, freeze the current graph and search both ways to radius $2HT$. Use vertices missed in either direction as subsequent centers. For instance, if the forward search missed $v$, the current reverse ball of radius $HT/2$ at $v$ is disjoint from the frozen forward ball of that radius. The latter is heavy, so the reverse search at $v$ succeeds. Once all missed vertices have been removed, the remaining vertices form one member. Its paths through the frozen center have length at most $4HT$.

\hd{Integer searches}
Use the rule above with lengths $\lceil qz_e/T\rceil$ and radii $2jq$, starting each direction at $q=1$. Before admitting a vertex that would raise the mass above $q$, double $q$ and restart at the current index. On a restart recompute both balls for the current comparison.
Normalized distances only decrease, so the recomputed inner mass
is at least the mass used for the preceding failed test. This is
the direction needed for the growth~estimate.

At success $|B_j|\le q$. If a short walk could leave the outer ball after visiting the inner ball, simplify the segment up to the first exit. The distinct vertices
before the exit all lie in the outer ball. There are at most $q$
of them, so the segment uses at most $q$ arcs. Rounding adds at most
$q$ to the scaled length, giving at most $2q$, a~contradiction.

Heavy balls lie inside the true balls of radius $HT/2$. For the two frozen searches take $q=\roundup{\mu(C)}$ and radius $2Hq$. A missed vertex has true distance greater than $(2H-1)T$ by rounding a simple path. Thus the same disjointness argument applies, and all certified distances remain~valid.

For fixed $q$ use $q+1$ groups of $2H$ keys with lists, dropping keys above $2Hq$. Within each group, summarize occupied words by bitmaps to constant height since $H=L^{O(1)}$. A table on $\lfloor L/16\rfloor$-bit chunks locates the first set bit. Scan groups monotonically and initialize only touched entries. Each radius test charges a new vertex or the first empty layer. The work is $O(q)$, and on success the final $q$ is at most twice the ball mass. Geometric summation and interleaving charge both searches to this ball. The heavy pair and the frozen searches cost $O(\mu(C))$ once per~call.

\hd{Total mass}
Write $M'$ for the final mass with copies and $W$ for the sum of the accepted outer masses. Each recursive call on an accepted ball has at most half the mass of its parent. Charging an outer ball to its descendant occurrences gives $W\le hM'$, and only the accepted layers are duplicated. Thus
\[
  M'-M\le\beta W,\qquad
  \sum_{v:\,a_v>1}a_v\mu(v)\le2(M'-M)=O(M/\Lambda^{22}),
\]
where $a_v$ counts occurrences. The total work is $O(M+W)=O(ML)$.
\end{proof}

\begin{corollary}[Size-sensitive peeling]\label{pre:peel}
Under the hypotheses of Lemma~\ref{rs:cover}, take an integer $h\ge\lceil\log(2M)\rceil+1$ with $h=O(L)$ and set $H=\roundup{64h\lceil\log h\rceil}$. In $O(M\ell)$ time one can perform a single stage of the peeling rule, keeping the peeled balls as members. Every walk of length at most $T$ respects their order together with the final central member. The latter, when present, has two trees joining every ordered pair through a center within length $4HT$. The member masses $s$~satisfy
\[
                          \sum s^{1+1/h}\le M^{1+1/h}.
\]
\end{corollary}
\begin{proof}
Use the size-sensitive layer test of Duong~\cite{Duong}. For a light ball of mass $s_j$ put $x_j=\log(M/s_j)\ge1$ and $\beta_j=\lfloor x_j\rfloor/(8h)$. Find the integer part by binary search in $O(\ell)$ time. A failed test gives $s_{j-1}<(1-\beta_j)s_j$, even with restarts. Hence
\[
 x_{j-1}>x_j-\log(1-\beta_j)\ge x_j+\beta_j
                   \ge (1+1/(16h))x_j .
\]
Thus $H/4$ failures would contradict $x_0<h$.

At success the removed mass is at least $(1-\beta_j)s_j\ge s_j(s_j/M)^{1/h}$, since $1-2^{-u}\ge u/2$ for $0\le u\le1$. Charge $s^{1+1/h}/M^{1/h}$ to the mass removed for each member, including the final remainder. These charges are disjoint. The search accounting of Lemma~\ref{rs:cover} gives $O(M\ell)$ time for this single~stage.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Accounting for retries}
\Needspace{4\baselineskip}
\begin{lemma}[Adaptive charges]\label{ra:retry}
At each step let $0\le X,Y\le1$ satisfy $\gamma\E X\le\E Y$ conditionally on the past, for fixed $0<\gamma\le1$. Then $\gamma\E\sum X\le\E\sum Y$ and, except with probability $\exp(-t)$,
\[
 \gamma\sum X\le4\big(\sum Y+t\big).
\]
For repeated trials let $x\ge0$ be the predictable weight of a trial and $I$ its success indicator. If $x\le1$ and $\Pr(I=1\mid\mathrm{past})\ge\gamma$, take $X=x$ and $Y=xI$. 
\end{lemma}
\begin{proof}
Checking the four corners and using convexity gives $\exp(\gamma X/4-Y)\le1+\gamma X/2-Y/2$. The product of these exponentials has conditional expectation at most its preceding value. Stop at the first violation or after a fixed number of terms. Markov's inequality bounds the crossing probability by $\exp(-t)$, and letting the horizon grow proves the tail bound. Summing conditional means gives the expectation~bound.
\end{proof}

\Needspace{12\baselineskip}
\section{Online shortest paths}\label{sec:online}
On a fixed graph a query can supply an entire vector of initial
distances. Its closure is $x_v=\min_u\{a_u+\dist(u,v)\}$.
A realizing forest consists of paths from entries attaining these
minima, rooted at vertices with $a_u=x_u$. Two columns let us compare
lengths at different scales without multiplying a new real by a
large integer at each~visit.

\begin{lemma}[Repeated multisource search]\label{rs:batch}
On a fixed directed multigraph of size $s\le N=2^L$ with nonnegative real lengths, deterministic $O(sL)$ preprocessing supports up to $t$ adaptive closures. Including preprocessing and allowing early stopping, the total conditional expected time is $O(s(L+t))$. For $0<\delta<1$, with probability at least $1-\delta$ the time~is
\[
             O\big(s(L+t+\log(1/\delta))\big).
\]
Initial labels may be finite or $+\infty$. Each finite label is supplied in both forms $a_u$ and $N^{12}a_u$. The algorithm returns a realizing forest and both forms of each finite answer along its simple path. The Las Vegas algorithm uses a separate $O(N^{1/4})$ discrete setup shared across~graphs.
\end{lemma}

Sections~\ref{rs:main} and~\ref{rs:global} prove this lemma, including
construction of the tables and accounting for adaptive~queries.

\begin{proof}[Proof of Corollary~\ref{cor:online}]
Use Section~\ref{sec:allvalues} once to find the bad components,
their cycles and a common price $p$ on the good graph. Keep one
lightest arc per ordered pair, with its original identifier. For
nonnegative weights take $p=0$ on the whole~graph.

For each query traverse the representative graph from $S$, including
the bad components. Traverse it again from the saved cycles in the
bad components reached. As in Section~\ref{sec:allvalues}, the second
traversal finds exactly the vertices of value $-\infty$.

Compute one closure on the fixed graph induced by all good components,
with lengths $w_{uv}+p_u-p_v$. Give each good source $u\in S$ the
initial label $-p_u$ and every other good vertex $+\infty$.
Adding $p_v$ to the closure at $v$ cancels
the price change on every path from every possible source.
Discard the destinations of value $-\infty$. No path to a
remaining vertex can pass through a discarded one, so the
remaining finite witnesses form a forest. An empty source set
gives $+\infty$~everywhere.

Each pair of traversals costs $O(n+\mu)$. If $\mu\ge nL$, the
same bound holds for each closure by Dijkstra's algorithm.
Otherwise $m=\mu<nL$. Handle isolated vertices directly. If any
good arcs remain, apply Lemma~\ref{rs:batch} to this fixed graph with
$N=\roundup{(2+n)^4}$ and $\delta=(2+n)^{-c-1}$.
Condition on preprocessing and use fresh bits for the queries.
Prepare both forms of each finite entry once by doubling.
The discrete setup costs $O(n)$. After removing isolates the
graph has size $O(\mu)$, so the additional work is
$O(n+\mu L+q(n+\mu))$. For $m>0$ we have $x\le L/2$, hence
$n+\mu L=O(T_{\LV})$ by Section~\ref{sec:comparison}.

For nonnegative weights only the input scan and the deterministic
setup remain before the first query. When $\mu<nL$ we have
$\log s=O(L)$, so the same estimate holds with high probability
in $s$ by increasing $c$. Otherwise all queries are~deterministic.
\end{proof}

\Needspace{12\baselineskip}
\section{Local searches and real entries}\label{rs:main}
\hd{Proof outline}
Sample a few entries and group the other vertices in bands of comparable
uncertainty. On each band Lemma~\ref{rs:log} charges an arc logarithmically
in the variation of adjacent answers relative to its length.
Section~\ref{rs:prices} pays this in one query for small ranges.
For large ranges a reference price on each fixed block makes the
logarithms telescope across queries (Lemma~\ref{rs:update}).
The same recursion refines both the integer and real~answers.

\hd{Units and tables}
Put $\Lambda=\roundup L$, $D=N^{12}$, $\ell_0=\lceil\log(2L)\rceil$. Keep actual real columns alongside scaled lengths. For constant-time access to polylogarithmic multiples of a unit, tabulate digits per position in radix $2^{\lfloor\log L\rfloor}$ using $O(L)$ additions. Merge parallel arcs in small graphs using head marks per~tail.

\Needspace{10\baselineskip}
\subsection{Local searches}\label{rs:structures}

\hd{A common scheduling rule}\label{rs:tiny}
Both local searches scan successive windows $[l,r)$. A coordinate holds a decreasing tentative value, or \emph{quote}, $y$. The scheduler chooses the next window in which to test the quote. A quote is due when $y<r$. Use a fixed origin and unit per coordinate, writing windows in these units, of width at most one with $O(1)$ windows meeting each unit interval. When a quote drops during a window, test it at once if its turn is still ahead and in the next window otherwise. An independent settlement may cancel the~coordinate.

Give the possible vectors of target indices joint dyadic weights of total at most one. The actual target index $j$ of a coordinate satisfies two conditions. At each test $j\le\lfloor\max(l,y)\rfloor$, and a skipped appointment beyond $j$ cannot be reached without a quote change or termination of the~coordinate.

Let $k=\lceil r\rceil-1$ and take a weighted median $h$ of this coordinate. Test a due quote directly. Otherwise if $h>k$ and $y<h$, erase indices at least $h$ and repeat. Put $i=\max(h,k)$. For $y\ge i+1$ halve weights through $i$ and schedule the first window meeting $[i+1,\infty)$. Otherwise schedule index $i$ if $i>k$, or check next window. Cancel on a decrease that invalidates the scheduled threshold. Other decreases may cancel as well. Start at the first window. These rules skip only safe~windows.

Erasure preserves the target. Each erasure or halving removes at least one quarter of total weight. A halving hitting the target is the last for this quote, and checks without loss reach its own unit interval or schedule that interval. Thus for target weight $w$ the work is linear in the number of quotes plus $\log(1/w)$.

All vectors used below have $L^{o(1)}$ coordinates and indices. Store halving counts by threshold and erasure bounds per coordinate. Counts need only be polynomial in the local parameters when updates are polynomially bounded. Tabulate all updates and medians in $\exp(L^{o(1)})$ preprocessing time, including the common denominator. Masks on small sets select the scheduled~indices.

\Needspace{4\baselineskip}
\begin{lemma}[Small graphs]\label{rs:micro}
On a graph of size $q\le q_*=L^{o(1)}$ with integer lengths $0\le z_e\le L^{O(1)}$ in unit $A$, closure from real entries takes deterministic $O(q)$ time. Prepare multiples of $A/E_c$ for $E_c=\roundup{64(1+q_*)^2}$.
\end{lemma}
\begin{proof}
Contract zero strong components, keeping least entries. Discard
loops and solve strong components topologically with outgoing
relaxations. Skip infinite components and handle singletons~directly.

\hd{Choosing a price}
For $m'$ arcs on $n'$ remaining vertices tabulate integers $f$~with
\[
 w_e=E_c z_e+\nabla f(e)\ge4,\qquad
 \sum_e E_c(z_e+\nabla d(e))/w_e\le2m'
\]
for every feasible $d$. Fix one price at zero. Paths from and to that vertex bound all
other feasible prices. Each remaining cycle has positive
integral length. Subtracting $1/(2n')$ from each arc leaves
all cycle costs nonnegative, so the resulting zero-source price
has original slack at least $1/(2n')$ on every arc.
Write $\ell_e(d)=z_e+\nabla d(e)$. The product of the slacks
attains its maximum at a strictly feasible price $p$. For any
feasible $d$ with the same normalization, differentiating
the logarithm at $p$ in the direction $d-p$~gives
\[
             \sum_e\frac{\ell_e(d)}{\ell_e(p)}=m'.
\]
Taking $d$ to be the zero-source price above gives
$\ell_e(p)\ge1/(2n'm')$ for each $e$. Thus $E_c\ell_e(p)\ge32$.
Flooring $E_cp$ changes each scaled slack by less than one and
gives the two required~bounds.

To find $f$, enumerate integers of absolute value at most
$E_c n'\max_e z_e+1$. Test only bounded integral $d$.
Indeed $\lfloor d+\theta\rfloor$ for uniform $\theta\in[0,1)$
is feasible and averages to $d$. All discrete simulations use
$\poly(q_*)$ fields of $O(\ell_0)$ bits and fit $N^{o(1)}$~tables.

Translate entries and answers by $d\mapsto E_cd-f$. For the true
translated answers $s$ we have $\sum_e|\nabla s(e)|/w_e\le3m'$.
Tabulate the tree of distinct strong components formed by
$w<2\Delta$ as the dyadic scale $\Delta$ increases. At a node $X$
of birth scale $\Delta_X$, order its children topologically for
$w<\Delta_X$. Over internal arcs with $w<2\Delta_X$, let $D_X,V_X$
be the respective sums of $w$ and $|\nabla s|$, both zero at leaves.
Each bounds the price range and $D_X$ bounds the diameter.
Only the analysis uses $V_X$. Summing the geometric series for
each arc~gives
\[
        \sum_{X\ \mathrm{internal}}\frac{D_X+V_X}{\Delta_X}
        \le4\sum_e\left(1+\frac{|\nabla s(e)|}{w_e}\right)
        \le16m'.
\]

\hd{Subtree representatives}
In each subtree we need a quote within $D_X$ of the visible minimum. Keep exact unsettled quotes visible as follows. Assign internal radii $R_X=\roundup{D_X}$, contracting equal radii while keeping original subtree masks. Each occupied node keeps a real origin, at a leaf its quote minus an integer code. Adjacent origins differ by at most the parent radius divided by eight, so descendants differ from a node by at most its radius divided by four. The least visible code in any subtree therefore~suffices.

Delete on settlement or replacement. To insert a quote take its
deepest occupied ancestor $I$ and any visible descendant. If the quotes differ by more than $R_I$, discard the larger as inexact by diameter and retry as needed. Otherwise trying a constant number of steps of $R_I/8$ from the old code gives a leaf origin within $R_I/8$ of the ancestor's. Share that origin down the new chain, using code zero for an empty tree. Occupancy, stored origin indices and codes are tabulated, real values separate. Retries charge to~deletions.

\hd{Activation and settlement}
Start the root at the least entry with cutoff $+\infty$.
An active node $X$ advances in windows $[l,r)$ up to each parent
cutoff $b$. Given the preceding endpoint $l$, set
\[
 r=\begin{cases}
      b,& b-l\le\Delta_X,\\
      \min\{l+\Delta_X,b-\Delta_X/2\},& b-l>\Delta_X.
    \end{cases}
\]
Thus a nonfinal window leaves at least half a scale for the
next window. By scale doubling only the first window at $X$
can have width below $\Delta_X/2$.

At activation initialize each child's quote $y_Y$ to its representative minus $D_Y$, or $+\infty$ if empty. Until $Y$ starts, an offer $a$ replaces $y_Y$ by $\min\{y_Y,a-D_Y\}$. Notify just the highest unstarted node containing a decreased leaf. Defer notifications after its turn to the next window. In child order advance active children and start due children at $\max(l,y_Y)$, advancing to $r$. A leaf settles at its quote and relaxes outgoing~arcs.

Put $p_Y=\min_Y s$. Whenever $p_Y<r$ an attaining offer arrives by this turn. Indeed an incoming tight arc has come from outside by induction, from an earlier child, or from below $l$ by its length. Internal lengths are positive. Hence $y_Y\le p_Y$ then, and the start lies in $[p_Y-D_Y,p_Y]$ even for an early activation. This proves correctness and bounds windows at $X$ by $O(1+D_X/\Delta_X)$.

\hd{Cost of scheduling}
Schedule children in units $\Delta_X$ from the start of $X$, targeting the floor of each actual start. This satisfies the scheduling conditions since a pending quote forces activation by its own window, even after decreases. Tabulate active and due masks, tracking successive endpoint indices by constant comparisons. Encode the targets in order of first visits by a spanning tree tour on the defining arcs, ignoring~direction.

The first index is $O(1+D_X/\Delta_X)$, and successive absolute differences sum to
$O(t+(V_X+\sum_Y D_Y)/\Delta_X)$ for $t$ children, by charging each tour edge twice and each child diameter constantly often. Unary magnitudes with sign therefore give a prefix code of total length $O(q)$ over the tree. Give a code of length $k$ weight $2^{-k}$. All indices are $O(q)$ and all charges linear. Traverse tight arcs for realizing paths in original~units.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Differences between adjacent prices}\label{rs:short}

\Needspace{4\baselineskip}
\begin{lemma}[Local variation]\label{rs:log}
Let $B\ge8$ be a power of two with $B=L^{o(1)}$. On a graph with $q$ vertices and total size $M$, suppose the lengths $w$ and the true answers $s$ lie in $[0,B\rho]$, $\rho>0$. Suppose each strong component of arcs shorter than $\rho$ has at most $B^3$ vertices. Given $\lfloor B^{10}w_e/\rho\rfloor$ and constant-time access to multiples of $\rho/B^{10}$ up to $2B^{14}$, the closure~takes
\[
 O(M+Z_\rho),\qquad Z_\rho=\sum_{uv}\log\left(1+
              \frac{|s_u-s_v|}{\max(\rho,w_{uv})}\right)
\]
work plus calls on subgraphs of at most $B^3$ vertices each and total size $O(M)$. A call with current quotes as entries need only return values between $s_v$ and the local closure at $v$. The vertices may be supplied in a fixed leaf order. In particular, for integral lengths in $[1,B]$ in units $\rho$, Lemma~\ref{rs:micro} handles all calls in linear~time.
\end{lemma}

\begin{proof}
Measure in units $\rho$ and discard offers above $B$. Give each edge the least dyadic level $\delta\ge1$ with $w<2\delta$. Ignore orientation and run Prim's algorithm with buckets and a bitmap of nonempty levels. Discard each stale entry once. Solve whole trees of fewer than $b=B^3$ vertices~directly.

For each remaining vertex let $\delta_v$ be the first level at which its component has at least $b$ vertices. In Prim order the components at any level form intervals, separated precisely by arrivals above that level. Indeed, a partially explored component always offers an edge at or below its level. In each interval of $b$ consecutive vertices take the maximum of its $b-1$ intervening arrival levels. The minimum of these maxima over intervals containing $v$ is exactly $\delta_v$. Two sliding windows compute all widths in linear time by monotone deques. Each index enters and leaves once per~pass.

An arc shorter than the larger endpoint width joins equal widths. Above one it already connects the endpoints at the preceding level. Thus at width above one the weak components of these short arcs have fewer than $b$ vertices. At width one take strong components in topological order. All blocks have size at most $b$.

\hd{Settling a window}
Use aligned windows of width $\delta_v$ and scan integer starts $0,\ldots,B$. This costs $O(q)$ since a remaining tree has at least $b$ vertices. At each window process unsettled quotes below the right end $r$ as seeds. For each seed $u$ select remaining unsettled vertices $v$ with $y_u+\bar d(u,v)<r$, using block distances on short arcs rounded down to the $B^{-10}$ grid. A table on the block, seed and remaining mask gives a closest candidate, so tests charge to seeds and selections. Simple paths lose at most $B^{-7}$.

Every unsettled answer below $r$ is selected. Its tight suffix enters by an exact seed, since any long arc comes from below the left end. At width one send short offers immediately to later blocks, adding seeds there. Scan groups of $B$ blocks by nonempty masks each time, costing $O(B+q)$ overall. All other offers can wait until this time~ends.

Solve the selected subgraph with actual short arcs by the stated interface and settle returned prices below $r$. The entire tight suffix was selected, so these are exactly the required settlements. Other selections have answers below $r+B^{-7}$, hence settle next window. Keep their appointments unchanged. Thus each vertex pays twice for scans and masks in prescribed leaf~order.

\hd{Encoding the target windows}
Schedule seeds by the common rule with $j_v=\lfloor s_v/\delta_v\rfloor$. Cancel an appointment on a decrease only if the quote falls below the scheduled threshold. Consequently no halving threshold recurs at a~coordinate.

A parent edge $uv$ in the Prim tree is exceptional if its level exceeds $\delta_v$. It then enters a level-$\delta_v$ component of at least $b$ vertices. Each such component has only one entering edge, giving at most $(1+\log B)q/b$ exceptions. Otherwise $\delta_u\le\delta_v$ and $w<2\delta_v$.

Split each depth-first tour of the tree into consecutive runs of $b$ steps, the last possibly shorter. Each run visits a connected subtree on at most $b+1$ vertices, rooted at its highest vertex. Use a separate code per run, scheduling each vertex in its first run. There are $O(q/b)$ runs and each edge occurs in at most~two.

Charge each root and exceptional child $1+\log B$ bits. For other children~charge
\[
    3+2\lfloor\log(1+|j_v-\lfloor j_u\delta_u/\delta_v\rfloor|)\rfloor.
\]
Given a parent, the sum of $2^{-c}$ over child codes of charge $c$ is at most one by dyadic grouping. The difference is at most $2+|s_u-s_v|/\delta_v$, with $\max(1,w)\le2\delta_v$. Thus total cost is $O(M+Z_\rho)$. Time lists use cancellation pointers. Local state takes $B^{O(1)}=L^{o(1)}$~bits.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Sampling for real entries}\label{rs:probe}\label{rs:tworounds}

Here the lengths $z$ are positive integers and the entries are real. If every entry is infinite, return the infinite vector. Subtract the least finite entry and cap the resulting entries $\alpha$ at $P$. During capped searches skip lengths above $P$. If the integer parts of the entries are available, close them first. The integer-tight arcs form an acyclic graph by positivity, so a topological scan propagates the minimum remainders and recovers the real~answers.

We use two operations, integer closure in either direction with keys of magnitude $O(P)$ and a search on small subsets. For the latter, any values between a feasible lower bound and the local closure propagate a path tight for the lower bound from an exact entry. The two ranges use different implementations.
\begin{itemize}
\item For polylogarithmic size and cap, use lists and constant-height bitmaps for integer closures and Lemma~\ref{rs:micro} for subsets.
\item For larger ranges with $P=N^{O(1)}$, use the augmented groups of Lemma~\ref{rs:ints} and the subset search of Lemma~\ref{rs:few} on unique~vertices.
\end{itemize}
Translate negative entries before integer closure. The subset
lower bound is used only in the proof. After merging parallel
arcs the small case has subsets of size polynomial in $\ell_0$.
Lemma~\ref{rs:few} in turn uses only this small~case.

\hd{Real columns of integer answers}
With one unit $A$, keep the real multiple by $A$ of every
exposed integer part. Along an integer-tight arc add the
stored $z_e A$, using the fallback as an additional entry.
A topological scan thus supplies the real multiple of every
integer answer along with its minimum~remainder.

Negation,
translation by the cap, taking extrema and rounding to the
adjacent integer preserve this representation in constant
time. In particular $H,F$ and the thresholds in the reverse
searches below have their real columns. The integer parts
at exposed sources are formed by trying precomputed powers
in descending order. This also supplies the remainders by
subtraction. For added stars use the powers of the same
unit prepared at~construction.

Let $x$ be the closure from $\alpha$ and write $u^\circ=2^{\lfloor\log u\rfloor}$. The first round uses $t=b=\roundup{\lceil\log(P+2)\rceil}$. Only the large case needs a second round, with $t=a=\roundup{\log b}$. Put
\[
 K=t^4,\qquad \kappa_t=K^6,\qquad \nu=K^{-3},\qquad \theta=4/\kappa_t.
\]
Take $a$ sufficiently large and $b\ge\kappa_a^2$, since bounded ranges allow direct conversion. Subscripts distinguish the two~rounds.

\hd{Rounding the entries}
In either round let $\bar x$ be the closure from entries $r$ fixed before sampling. In the first round $r=\alpha$, giving $\bar x=x$. This round also gives feasible integer bounds $H_1\le x\le F_1$. In the second round write $u_s=\alpha_s-H_{1,s}+1$ and $g_s=u_s^\circ/\kappa_b$. For $g_s>1$ round $u_s$ down to a multiple of $g_s$ and restore the offset to obtain $r_s$. Otherwise keep $r_s=\alpha_s$. This preserves $r\ge H_1$. For $D_{1,v}=F_{1,v}-H_{1,v}+1$ we~have
\begin{equation}\label{rs:entryerror}
 0\le x_v-\bar x_v\le\epsilon_v,\qquad
 \epsilon_v=\lfloor D_{1,v}^\circ/\kappa_b\rfloor .
\end{equation}
On any path from $s$ attaining $\bar x_v$ we~have
\[
 u_s^\circ\le r_s-H_{1,s}+1\le \bar x_v-H_{1,v}+1\le D_{1,v}
\]
since the mesh divides $u_s^\circ$ and $H_1$ is feasible. Hence the rounding loss is less than $g_s\le\epsilon_v$ whenever the mesh exceeds~one.

Computing the integer part and remainder of $r_s$ takes $O(t)$ comparisons by binary search. In round two search among $O(b)$ exponents and then $O(\kappa_b)$ offsets. Testing $r_s<y$ for a threshold of known integer part and remainder takes constant time. Compare directly in round one or when $Y=y-H_{1,s}+1\le2\kappa_b$. Otherwise set $g=(\lfloor Y\rfloor)^\circ/\kappa_b$ and test $u_s<g\lceil Y/g\rceil$, since adjacent meshes share~endpoints.

The multiplier $\lceil Y/g\rceil$ is at most
$2\kappa_b+1$, obtained by shifts and the remainder test.
Prepare digit tables in the radix above for each of $O(L)$
dyadic shifts of $A$, costing $O(L^2)$ additions. This gives
constant-time real multiples by a polynomial in $L$ at
every shift. Only large groups with more than $b^4$ vertices,
$b=\Theta(L)$, need these tables, also used in
Section~\ref{rs:large}. For small ranges all required multiples
use the single prepared~unit.

\hd{Probes}
Sample sources $J_0$ and probes $Q$ independently at rates $1/t,1/t^2$ by stopping at the first failed bit. In the first round on a large graph also include in $Q_1$ every vertex with multiple leaves in the ordered cover of Section~\ref{rs:ordered}. Close the sampled entries with fallback $P$ to obtain $B^0$. For a set $W$, run a reverse closure from $-B^0$ on $W$ with fallback zero. Since $r_s\ge0$, the sources where the negated answer exceeds $r_s$ form the~set
\[
 I(W)=\{s:\exists v\in W,\ r_s+d_z(s,v)<B_v^0\}.
\]
Closing from $J_0\cup I(Q)$ with fallback $P$ gives $B=\bar x$ on $Q$. Update the preceding bounds $H^-,F^-$, initially $0,P$, by~taking
\[
 F=\min(F^-,\lceil B\rceil),\qquad
 H_u=\max\{H_u^-,\max_{v\in Q}(\lfloor B_v\rfloor-d_z(u,v))\}.
\]
Integer lengths and closure under extrema give feasible bounds $H\le\bar x\le F$. In particular the width $D=F-H+1$ is at most two on $Q$.

\hd{Exceptional vertices}
Put $p=z+\nabla H$, $c=z+\nabla F$. Call $uv$ short if both widths are at least 16 and $p_e\le\nu D_v$, $c_e\le\nu D_u$. Widths differ by a factor at most $(1-\nu)^{-1}$ since $D_v-D_u=p_e-c_e$. Mark and remove all short strong components larger than $K$. In the remaining condensation mark components with both an incoming and an outgoing path of at least $K$ arcs, using two longest-path scans. Outside the marked set $C$ every simple short path has at most $4K^2$~arcs.

\hd{Expected size of the exceptional set}
For $q$ vertices we claim $\E|C|\le q\exp(-t^2/2)$ conditional on earlier rounds. For the analysis, fix before sampling the orders from each $u$ by distance in $\sigma=z+\nabla\bar x$, in each direction. We show that every marked vertex lies in a prefix of at least $K$ vertices preceding the first probe in one of these $2q$~orders.

Decompose the width at the true~answer,
\[
       D=M+N,\qquad M=\bar x-H+1,\qquad N=F-\bar x .
\]
Let $v$ be marked. Then $D_v\ge16$. First suppose $M_v\ge D_v/2$. Along a simple short path of $K$ arcs from $u$ to $v$, widths stay within a factor two of $D_v$ and $\sum p_e\le2K\nu D_v$. Thus on the path $M_j\ge D_v/3$~and
\[
 d_\sigma(u,j)\le M_u-M_j+2K\nu D_v<M_u-D_v/4.
\]
If no such path ends at $v$, its component has more than $K$ vertices, each reaching $v$ in fewer than $K$ steps. These paths give the same lower bound on $M_j$. Take $u=v$ and the first $K$ vertices in a breadth-first search within the component to obtain the displayed bound. Every probe has $M_j\le2$, hence $d_\sigma(u,j)\ge M_u-2$. For $N_v\ge D_v/2$ reverse the arcs and use $N,c$.

The length $Z$ of the prefix before the first probe satisfies $\Pr(Z\ge i)\le\exp(-i/t^2)$. Summing
$\E[Z\ind_{Z\ge K}]\le(K+2t^2)\exp(-K/t^2)$
over the orders proves the~claim.

\hd{Exposing the required entries}
Ordering sources by their offers at $v$ gives $\Pr(R_v\ge i)\le\exp(-i/t)$ for the number $R_v$ improving on $B_v^0$. Independence gives $\E|I(Q)|=O(q/t)$ apart from $O(b)$ per forced probe, and
\[
 \E|I(C)|\le\big(\E|C|\cdot\E\sum_v R_v^2\big)^{1/2}=O(q/t).
\]
Closing from $J_0\cup I(Q\cup C)$ with fallback $P$ therefore gives a vector $B'$ exact for $\bar x$ on $Q\cup C$ in linear expected work plus $O(b^2)$ per forced vertex, including all~conversions.

\hd{Known boundary values}
The first round gives $x$ on $Q_1\cup C_1$. If $q\le b^4$, send their exact offers and use the subset solver on the rest with lower bound $x$. This suffices by the last known vertex on a tight path. Otherwise the small case proceeds directly to exact~prefixes.

In the large case take $B'$ from the second round and let $x'=\min(x,B')$, the closure from $\min(\alpha,B')$. This uses rounded entries only at exposed sources. Since $B'\le B$,
\[
 H_2\le\bar x\le x'\le F_2,\qquad 0\le x-x'\le\epsilon .
\]
On $Q_1\cup C_1$ compute $x'=\min(x,B')$ from the known $x$. On $Q_2\cup C_2$ we have $x'=B'=\bar x$. Denote the union of these four sets by $C_0$.

\begin{claim}[Paths and cycles]\label{rs:return}
Outside $C$ put $\widehat D_v=D_v\ind_{D_v\ge16}$. On a simple path ending at $v$,
\[
 \sum\widehat D_u=O\left(K^5\left(D_v+\sum_e(p_e+c_e)\right)\right).
\]
For a simple cycle containing a nonshort arc omit $D_v$. Consequently for any labels $y$ the~arcs
\[
 z_e+\nabla y(e)\le \theta(\widehat D_u+\widehat D_v)
\]
induce strong components of size at most $K$, as does any~subset.
\end{claim}
\begin{proof}
An arc violating either slack test pays for both widths within a factor $O(K^3)$ since $|D_u-D_v|\le p_e+c_e$. Other arcs are short or join equal widths below 16 by integrality. Charge each short run to the next violation or the last vertex. It has at most $4K^2$ arcs with widths within a factor two. On a cycle the labels telescope, so $\sum(p+c)=2\sum z\le4\theta\sum\widehat D$. A nonshort arc would imply $\sum z=0$, impossible. Short components have size at most $K$.
\end{proof}

\hd{Exact prefixes}
In round two strengthen the lower bound by one reverse integer~closure,
\[
 H_{2,u}\gets\max\{H_{2,u},\max_{v\in C_0}(\lfloor x'_v\rfloor-d_z(u,v))\}.
\]
This preserves feasibility and $H_2\le x'$, with $x'<H_2+1$ on $C_0$. Recompute $D_2$ and $p_2$. The component bound of Claim~\ref{rs:return} persists because each $\widehat D$ can only decrease and the test holds for arbitrary labels, including the new $H_2$.

Use target $x$ with known set $Q_1\cup C_1$ in round one and $x'$ with $C_0$ in round two. Let $M$ be the target minus $H$ plus one and $N=D-M$. Send exact offers from known vertices and remove them. Include $B'$ as entries for $x'$. Keep the arcs with $p_e\le\theta D_v$. This includes every zero-slack arc for $H$. If $D_v<16$, integrality forces $p_e=0$, so Claim~\ref{rs:return} applies with $y=H$ at every~width.

Along a tight path $M$ increases by $p_e$ and $N$ decreases by $c_e$. Hence $M/D$ is nondecreasing, and a vertex with $M_v\le\theta D_v$ has a realizing suffix of retained arcs. If $M_v<2$, every arc on such a suffix has $p_e=0$ since $M$ starts at least at one and its increments are integers. Solve components topologically with the target as lower bound. Save in $Z_i$ the results $\beta_v$~with
\[
 \beta_v-H_v+1<2\qquad\text{or}\qquad \beta_v-H_v+1\le\theta D_v^\circ .
\]
These are exact by the two suffix tests. Every remaining vertex satisfies $M\ge2$ and $M>2D/\kappa_t$.

\hd{Reduction to the core}
In the small case the \emph{core} consists of all vertices outside $Q_1\cup C_1\cup Z_1$. Send exact boundary offers to it and cap entries at $F_1$, which cannot decrease the answers. It remains to compute $x$~there.

In the large case, send the exact first-round offers and remove $Q_1\cup C_1\cup Z_1$. On a subset $S$ of the remainder, specified in Section~\ref{rs:large}, we need to propagate $x$ along tight paths from exact offers. It suffices first to propagate $x'$ along its own tight paths. Wherever $x'<x$, the explicit entry $B'$ already equals $x'$. If a path tight for $x$ ends at $x'=x$, then $x'=x$ throughout it by~feasibility.

Send $x'$ from $C_0\cup Z_1\cup Z_2$, using $x'=\min(x,B')$ on $Z_1$. Keep the incoming offers and take minima with $\alpha,B',F_2$. The \emph{core} consists of the remaining vertices of $S$. There compute values $y\ge x'$ exact along $x'$-tight paths from exact entries. Combining these with the known values gives $x'\le y\le x$ along all required paths. By~\eqref{rs:entryerror}, every required arc satisfies $z_e+\nabla y(e)\le\epsilon_u+\epsilon_v$. Keep these arcs and apply Claim~\ref{rs:return} in round one. Solve the components topologically using the original entries, exact offers and lower bound $x$.

\hd{Overlapping bands}\label{rs:bands}
In the last round write $D,H$ for the width and lower bound. Use $(r,y)=(b,x)$ in the small case and $(a,x')$ in the large case. Group $\lfloor\log D\rfloor$ into intervals of $\log\kappa_r$ consecutive indices, extending each down by one interval. For an extended interval starting at index $j$~use
\[
 D_0=2^{\max(0,j)},\qquad R_0=\kappa_r^2D_0,\qquad
 \Delta=\max(1,D_0/\kappa_r^3).
\]
Thus $D_0\le D<R_0$ and $R_0/\Delta\le\kappa_r^5$. Group $H$ in widths $R_0$ with the same overlap. Make a copy at each membership. Keep arcs on lexicographically nondecreasing pairs of bands and send original offers between them. There are at most four copies per vertex and sixteen per~arc.

Every $y$-tight path in the core lifts. Indeed $y-H+1>2D/\kappa_r$ is nondecreasing along the path, so an earlier width is less than $\kappa_r/2$ times a later one. Within one width band $H\le y<H+R_0$ and $y$ is nondecreasing. The running maxima of the two main indices, restarting the second at each increase of the first, select available~copies.

\Needspace{10\baselineskip}
\subsection{Small search ranges}\label{rs:prices}

\hd{Error along a tight path}
Subtract the extended band's lower endpoint, cap entries at the translated $F_1$ and discard internal arcs longer than $4R_0$. Entries and answers lie in $[0,3R_0]$. Round lengths up to multiples of $\Delta$. With fallback $8R_0$ in original units the local range is bounded by $U=8\kappa_b^5=\ell_0^{O(1)}$.

The minimum $y$ across copies, capped by $F_1$, overestimates $x$ by at most the allowance $\epsilon_v$ in~\eqref{rs:entryerror}. On a lifted simple tight path from $u$ to $v$,
\[
 \sum(p_1+c_1)=M_v-M_u+N_u-N_v\le(1+\kappa_b/2)D_{1,v}.
\]
Rounding at a tail of width $D$ adds at most $\widehat D/\kappa_b^3$. Claim~\ref{rs:return} bounds the total by $O(K^5D_{1,v}/\kappa_b^2)=o(D_{1,v}/\kappa_b)$, since $K=b^4$ and $\kappa_b=K^6$. Any rounding requires a width above $\kappa_b^3$, hence $D_{1,v}>\kappa_b^2$ by the width ratio. Thus $\epsilon_v$ suffices. Keep $z_e+\nabla y(e)\le\epsilon_u+\epsilon_v$. All tight arcs survive and the same claim lets the subset solver recover $x$.

\Needspace{10\baselineskip}
\hd{Prices for a local range}
On the fixed band graphs, before using their entries, set $B=2U$ and remove vertices of degree above $B$ from the local graphs, of total size $p=L^{O(1)}$ with $1\le z\le U$. The following prices serve every feasible $d\in[0,U]^q$ on the remaining $q$ vertices and $m'$ arcs. Write $\ell(h)=z+\nabla h$. Starting at $h=0$, perform $T=B^{10}$~iterations
\[
 c_e=\left\lceil\frac B{\max(B^{-2},\ell_e(h))}\right\rceil,\qquad
 g_v=\sum_{\rm out}c_e-\sum_{\rm in}c_e,\qquad
 h\gets\clip_{[0,U]}(h+B^{-8}g).
\]
Bars denote pre-update averages. Since $|g_v|\le B^4$, expanding the squared distance to $d$ before clipping and telescoping~gives
\[
 \sum_{\rm iterations}g\cdot(d-h)
 \le q(B^8U^2+T)/2\le qT.
\]
We use the pointwise~bounds
\[
 c_e\ell_e(h)\le2B,\qquad B/c_e\le\ell_e(h)+c_e/B^2 .
\]
Both follow by rounding when $\ell_e(h)\ge B^{-2}$. Otherwise $c_e=B^3$ and $\ell_e(h)\ge-U$. The first inequality gives $\sum_e\bar c_e\ell_e(d)\le2Bm'+q$. Taking $d=0$, set aside both endpoints of every edge with $\bar c_e>B^2$. Together with the high-degree vertices, these endpoints form a set $Q$ of size $O(p/U)$.

On remaining edges convexity and the second inequality give $B/\bar c_e\le\ell_e(\bar h)+1$. Set $f=\lfloor\bar h\rfloor$ and $w=4z+\nabla f$. Then $B/\bar c_e+1\le w_e\le5U$. Since $w+\nabla(4d-f)=4\ell(d)$,
\begin{equation}\label{rs:var}
 \sum_{\rm retained}|\nabla(4d-f)|/w
 \le m'+(4/B)\sum_e\bar c_e\ell_e(d)=O(p).
\end{equation}

\hd{Recovering the answers}
Once entries arrive, recover exact $d$ on $Q$ in the full graphs by probing $Q$ with $r=\alpha$ and fresh source rate $1/\roundup{\sqrt U}$. Ranking improving sources gives $O(p/\sqrt U+|Q|\sqrt U)$ expected exposures. At $O(\log U)$ each plus three integer searches this costs expected $O(p)$. Send offers from $Q$ and remove it. The last visit on a tight path shows answers~persist.

Use entries $4\alpha-f+U$ including fallback in quarter units. Answers lie in $[0,5U]$. Apply Lemma~\ref{rs:log} with $B=\roundup{5U},\rho=1$. Equation~\eqref{rs:var} gives $O(p)$ total logarithmic cost since $\log(1+x)\le2x$. Rebuild on a tight forest in original~units.

\hd{Implementing the iterations}
The price iterations have denominators dividing $TB^8$ and use $\ell_0^{O(1)}$ bits per padded vertex record including ports with opposite indices and lengths. Pack power-of-two chunks of at most $L^{1/2}$ bits. If all fit, tabulate directly. Otherwise each chunk has $L^{1/2-o(1)}$ records. Tabulate local updates and replication to~ports.

Deliver messages by permuting ports, dummy ports addressing themselves. Use stable binary radix sorting on aligned chunks of at least $L^{1/3}$ ports. Each bit splits a chunk by table into compact strings, placed by prefix sums into at most two chunks each by shifts and disjoint unions. Thus each round costs $O(pU\ell_0/L^{1/3})$ and all rounds $O(p)$. Tables cost $N^{o(1)}$ by~simulation.

\begin{corollary}[Polylogarithmic ranges]\label{rs:poly}
Let a graph of size $p\le L^{O(1)}$ have positive integer lengths. If the lengths and the cap span are at most $L^{O(1)}$ in a prepared unit, a capped closure from arbitrary real entries takes conditional expected $O(p)$~time.
\end{corollary}

\Needspace{16\baselineskip}
\section{Repeated closures on the fixed graph}\label{rs:global}
\Needspace{10\baselineskip}
\subsection{Integer closures on an ordered cover}\label{rs:ordered}

Refine the ordered covers of Lemma~\ref{rs:cover} across scales.
Each query restricts this tree to disjoint groups. Interval minima
schedule subproblems and a random shift controls transmission~costs.

\Needspace{4\baselineskip}
\begin{lemma}[Interval minima]\label{rs:split}
Decreases, splits and queries on current intervals given by their endpoints in leaf order take linear total time including initialization for exact integer minima. For real quotes $p_i\ge d_i$ with fixed finite unknown $d_i$ varying by at most $D_X$ in each node $X$, bounds nonincreasing downwards, return a quote or~infinity.

If $p_j=d_j$ in the interval the returned value is at most $d_j+\Lambda^2D_X$ for every containing node $X$. Restrictions of the order are~allowed.
\end{lemma}
\begin{proof}
Divide the leaves into blocks of $\Lambda^2$ with exact minima.
Between the two possibly partial end blocks of an interval,
list the maximal dyadic subtrees of whole blocks. Store the
minimum for each subtree and list, a pointer from each whole
block to its subtree and one from there to its list. Decreases
update all three minima directly. Use small queues at the ends
for integer~keys.

Only a split breaking a block or separating adjacent whole
blocks can change the list. It costs $O(L)$ on the boundary
chains. On each newly exposed subtree scan the stored block
minima and update the pointers. No split reunites blocks,
so a dyadic subtree becomes maximal at most once. Each block
pays for $O(L)$ scans. With $O(\Lambda^2)$ work to initialize
the end queues when a whole block breaks, total work is linear.
A short final block can be kept partial~throughout.

For reals keep visible finite quotes in a block by constant-depth bitmaps. Reinsert on decreases. Whenever neighbors form with lowest common ancestor $Y$, delete the larger if differing by more than $D_Y$. Charge new checks to insertions and deletions, ignoring obsolete pairs. Exact quotes survive since removed quotes exceed their targets. Return any visible quote per partial end or infinity if empty and minimize over parts. A chain of at most $\Lambda^2-1$ neighbor gaps proves the~bound.

For lowest common ancestor queries take the minimum Euler depth
between first visits. Tabulate all subinterval minima on $\lfloor L/16\rfloor$ successive unit changes and store minima for every power-of-two block count from each start. Two overlapping intervals cover the middle. This takes linear time plus a shared $\exp(L\ln 2/16)\poly(L)$~table.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Fixed integer graph]\label{rs:ints}
Fix a graph $G$ of size $s\le N^{O(1)}$ with integer lengths $0\le z_e\le P$ and columns $z_e A$ for a positive unit $A$, with $P\le N^{O(1)}$ a power of two. After $O(sL)$ deterministic preprocessing, a round specifies disjoint vertex sets $U$. In total conditional expected $O(s)$ time one can augment each $G[U]$ by bidirectional arcs no shorter than the corresponding distances in $G$, and perform a constant number of exact forward or reverse integer closures on each augmented graph with labels in $[0,4P]$. The sets are given together. Order and entries may depend on earlier~results.
\end{lemma}

\hd{Building the tree}
Use $H=\Lambda^{24}$, $R=H^2$ and scales from $T_{\rm top}=R^d$, least $d\ge2$ giving $R^d>8P$, down by factors $R$ to $R^2$. Below a formal root refine each member once per scale by Lemma~\ref{rs:cover} on its induced graph, concatenating same-scale outputs, using mass one plus full incident degree. Make final occurrences leaves. For $a_v$ occurrences and $\mathcal D=\{v:a_v>1\}$,
\begin{equation}\label{rs:copies}
             \sum_{v\in\mathcal D}a_v\mu(v)=O(s/\Lambda^{22}).
\end{equation}
Indeed the same $W\le hM'$ applies across scales since intervening refinements never increase branch mass. Initial mass per scale is at most $M'$, giving $O(sL)$~work.

\hd{Restriction to a group}
For each group retain its leaves and ancestors, suppress nonroot unary nodes and collapse subtrees without unique vertices to terminal sets of distinct vertices. Scan leaves into groups in order. A stack constructs restricted trees by popping to each consecutive pair's common ancestor, inserting it on the last popped edge when needed. Every retained branch occurs this way. During preprocessing tabulate each static leaf's ancestors by
original depth in $O(sL)$~time.

For the Euler minima of
Lemma~\ref{rs:split} use depths in the static tree after
suppressing unary chains, so each step is $\pm1$. Keep the
original depth separately at each retained node. Thus a pair
of leaves gives its common ancestor and the first two static
edges below the fork in constant time. Store each restricted
child under the first static edge on its chain in a temporary
dictionary for that~group.

Represent each internal nonroot $X$ of scale $T_X$ by its first unique vertex. Add bidirectional stars of length $4HT_X$ to represented child representatives and every repeated vertex below $X$, omitting loops. Enumerate repeated ancestors by \eqref{rs:copies}, deduplicating. The links have witnesses within the original static parent. The graph $G_X$ on distinct vertices with induced original arcs and links owned at or below $X$ has diameter $\Gamma_X=16HT_X$ by geometric~summation.

Set $\Delta_X=T_X/R$ or $T_{\rm top}$ at the root. Except at the finest scale, a walk in $G_X$ shorter than $\Delta_X$ can use children in order, with free forward changes of occurrence and original arcs to later children. Links of $X$ are too long. Expand descendant links inside the static set of $X$ and apply the ordered cover. Each link has a unique endpoint fixing its owner's child. Its other endpoint exists there too, so use a forward change before or after traversing the actual link in that child. Reverse order for reverse~searches.

\hd{Searching in shifted intervals}
Use a small queue directly on groups of fewer than $L$ vertices. Otherwise choose a fresh uniform integer shift in $[0,T_{\rm top})$, costing $O(L)$ bits. Each block receives offers and reports new settled vertices below successive cutoffs, later offers at least the last cutoff. Terminal sets use heaps, unique leaves one price, finest internal nodes bounded integer queues. Other blocks use shifted slots $[l,r)$ of width $\Delta_X$, aligned with parent~cutoffs.

At most two root slots meet $[0,4P]$. Throughout, the entries
are finite in that range, so offers above $4P$ can be dropped.
In particular, all star lengths above the cap can be ignored by
a search. The shift is drawn after fixing the entries for that
closure. Use a new shift if earlier answers determine later entries. Route incoming offers recursively to the first containing~child.

In a slot advance children in order to $r$.
On each report $(u,x)$ send $x$ to the next occurrence and for original arcs $uv$ send $x+z_{uv}<r$ to the first strictly later child containing $v$, when present. At slot end report each newly reported vertex once at its minimum $x^*$ and send offers $x^*+z_{uv}\ge r$ on all arcs including links to first~occurrences.

Offers respect preceding cutoffs and are realized. The final in-slot part of a tight walk starts at an exact offer by the slot-end rule. Its length is below $\Delta_X$, so it propagates by the walk property and forward transmissions. No needed occurrence settled earlier at a larger local price since then its parent price would be below $l$. Thus reports are exact inductively. A unique vertex has its fixed root price $d(v)$~throughout.

\hd{Transmitting offers}
An arc between unique vertices needs one direct transmission at terminal settlement. It crosses only at its separating node, the owner in the case of a link. A backward crossing has length at least its slot width, so even
immediate delivery is safe. For a forward crossing the receiving
child has not passed the current slot. An immediate offer above
that slot can wait in the receiving queue. Both rules send from
the fixed unique occurrence and use its final value. They replace
the slot-end transmission on that~arc.

For original arcs touching repeats list containing nodes and ordered child occurrences of both ends along ancestor paths, merging lists to find first later heads. This uses $O(L(a_u+a_v))$ records per arc. Links touching repeats need one record at their owner and each ancestor for slot-end sends. Sort by node and vertex to store first terminal locations, successor occurrences and minimum reports. Allow upward reports for repeats and incident unique vertices. Even $O(L^2)$ per transmission including heaps is covered by $O(L^6\sum_{\mathcal D}a_v\mu(v))=O(s)$.

\hd{Scheduling}
Activate on the first advance with minimum offer $p_X$ below cutoff. This is the first report, so only $2+16HR$ slots meeting $[p_X,p_X+\Gamma_X]$ matter, or $16HR^2+1$ finest keys. Ignore larger offers until decreased. Register each child by earliest pending slot using its minimum unstarted offer, terminal queue minimum or earliest registered slot's left endpoint, valid by~alignment.

Advance the first child in the earliest slot, temporarily removing its registration. Update on return and on decreases. New same-slot registrations lie later. Each advance settles a terminal position since a pending entry leads to one or to an unstarted minimum in range. Beyond the diameter all distinct vertices have reported even if some copies have~not.

Use constant-height bitmaps with deletion pointers for slots and terminals. Within slots scan child indices in groups of $J=\roundup{2+16HR}$ with bitmaps. Complete groups over all slots cost linear in children, the last partial group charges to an advance. For highest unstarted blocks keep intervals of terminal positions in leaf order by Lemma~\ref{rs:split}, initially entering each price only at its first~occurrence.

On activation split into child intervals and read minima or build a terminal queue. Locate intervals by endpoint bits in words of $\Theta(L)$ positions and the interval of each full word's last position if the next endpoint is outside. Each such pointer changes $O(L)$ times down its~chain.

\hd{Cost of an advance}
Charge each advance to one new terminal settlement. Repeats pay $O(L)$ times, terminal children once per position. Otherwise group unique settlements by their grandchild $Z$ of $X$. Their root prices differ by at most $\Gamma_Z\le16H\Delta_X/R<\Delta_X$ (zero at a leaf), hence meet at most two slots. The child
containing $Z$ returns at most once in each slot, and $Z$ has
only one grandparent. Thus advances total $O(s)$.

For a unique crossing into unsettled $v$, update registrations only to the separating $X$, currently on the stack. A leaf child or a finest queue takes constant time. The same holds if the grandchild $Z$ containing $v$ is unstarted, since only the highest unstarted interval containing $v$ and at most two registrations need updating. Otherwise its side already returned at an $X$-boundary $r'$ with $p_Z<r'\le d(v)\le p_Z+\Gamma_Z$. The fixed interval $(d(v)-\Gamma_Z,d(v)]$ contains a shifted boundary with probability at most $16H/R$, covering all possible transmission times. Even $O(L)$ work then costs constant in expectation. This proves Lemma~\ref{rs:ints}.

\Needspace{10\baselineskip}
\subsection{A common refinement procedure}\label{rs:fewsec}

We use the same refinement twice, first for a small subset of an integer graph and then for the original graph with real lengths. In each application a tree gives diameter bounds for the target $d$. A call handles whole children of $X$ on which current entries dominate and realize $d$. Maintain entries by Lemma~\ref{rs:split}.

Return leaf entries and descend directly on a single child. Otherwise split child intervals into grandchildren (singleton children count as grandchildren), reading one representative each. Contract grandchildren and close the representatives with rounded crossing lengths and a high fallback. For the pullback $d-\eta\le h\le d+\epsilon$ keep crossings~satisfying
\[
 h(u)+w_{uv}\le h(v)+\Theta,\qquad \Theta\ge\eta+\epsilon .
\]
Tight arcs survive. Each retained $k$-cycle costs at most $k\Theta$, confining quotient strong components to individual children as verified below. Recurse topologically with all induced arcs, sending exact offers on retained arcs. The last segment of an attaining path proves the invariant. Each arc supplies records only at its separating node and that node's parent. Bucket by tail child and filter by marked head children. Disjoint child lists per node and two levels of records per object give linear total~size.

\Needspace{4\baselineskip}
\begin{lemma}[Search on a subset]\label{rs:few}
In Lemma~\ref{rs:ints} with positive original lengths, select $K=O(L^4)$ unique vertices in static leaf order and any subset of the augmented graph's arcs between them. Given real entries above a finite feasible $f$ varying by at most $\Gamma_X$ on every scaled static branch $X$, one can return values between $f$ and local closure in conditional expected linear~time.
\end{lemma}
\begin{proof}
Merge parallel arcs at entry so every local graph
has polynomial size in $L$.

Restrict the tree again and add two-way stars of length $\Gamma_X$ between first leaves of each internal $X$ and its children. These preserve $f$ and give diameter $\widehat\Gamma_X=64HT_X$. Discard arcs longer than $\widehat\Gamma_X$ at their scaled separating node $X$. Across root children arcs go forward. At $T_X>R^2$ all crossings below $T_X/R$ go forward since crossing links have owner scale at least $T_X$. Solve root children in order with outgoing relaxations, skipping infinite ones. The new closure serves as the target and satisfies the~bounds.

At $T_X=R^2$ use Corollary~\ref{rs:poly} with cap span $2\widehat\Gamma_X$. Otherwise put $\eta=64HT_X/R^2$, $K_+=\max(K,\Lambda^2)$. Grandchild diameters are at most $\eta$. Use lengths $\lceil z_e/\eta\rceil+1\le R^2+1$ in units $\eta A$ and the corollary with cap $4R^2$ above the minimum representative. Grandchild target minima are feasible on the quotient, since the extra unit pays for reaching an arc's tail. The fallback exceeds them by the diameter bound. A realizing simple path starts at an exact entry whose representative overpays by at most $\Lambda^2\eta$, then loses at most $2\eta$ per arc. Thus $\epsilon=4K_+\eta$ works. With $\Theta=(4K_++2)\eta$, we~have
\[
       \frac{K\Theta}{T_X/R}
       =\frac{64K(4K_++2)H}{R}
       =O(L^8/H)=o(1).
\]
Thus no retained cycle crosses children, as required by the
common~procedure.
\end{proof}

\Needspace{10\baselineskip}
\subsection{The reference potential}\label{rs:learning}

\Needspace{4\baselineskip}
\begin{lemma}[Updating the reference potential]\label{rs:update}
Fix a graph of size $S$ with integer lengths $1\le z_e\le P\le N^{O(1)}$, and write $\ell_e(h)=z_e+\nabla h(e)$. Supply a real unit $A/512$. Start with $p=0$ and at each update receive $CAd_v$ for a fixed positive integer constant $C$ and an arbitrary adaptive price $d$ with $0\le\ell_e(d)\le P$. We can maintain $512p_v$ integral and $Ap_v$ explicit, with $s_e=\ell_e(p)\in[z_e/4,4P]$. The update costs $O(S+W)$~where
\[
             W=\sum_e\log(2+|\nabla d(e)|/s_e).
\]
Over $t$ updates the total is $O(S(t+L))$, also when the numerator is replaced by $\ell_e(d)$ or $|\nabla(d-p)(e)|$.
\end{lemma}

\begin{proof}
We round $f=p/2+d/4$ to a new reference price $q$. To control the error on every arc, we round along a spanning forest at a precision determined by the arc~levels.

Give arcs levels $8^j\le s_e<8^{j+1}$ starting at $-1$ and build a minimum spanning forest as in Lemma~\ref{rs:log} with $O(L)$ buckets. Initialize touched buckets only and locate
a first occupied level by a constant number of word masks. Prepare
the powers of the fixed unit once during preprocessing. Set $q=0$
at roots. On descent from $u$ to $v$ at level $j$ find the highest ancestor $r$ reachable up from $u$ through levels at most $j$. Maintain a bitmap of record high levels seen upward with lower endpoints. The first above $j$ gives $r$, defaulting to the root. Erase levels through $j$, insert $j$ and restore the old bitmap and overwritten endpoint on~return.

With $\xi=8^j/64$ choose greatest integral $h$ with $q_v=q_u+h\xi$ satisfying $q_v-q_r\le f_v-f_r$. Multiply comparisons by $4CA$ and search exponentially then refine using prepared powers times $A/512$. In each level-$j$ component $q-f$ differs from its value at the highest vertex by at most $\sum_{i\le j}8^i/64=8^j/56$. Indeed the last level-$j$ edge uses that vertex as $r$, leaving only lower levels. Thus $|\nabla(q-f)|\le s/28$ and $|h|\xi\le|f_v-f_u|+8^j/56+\xi$. Since $|\nabla p|\le3s$, the search costs $O(S+W)$.

Writing $s'=\ell(q)$~gives
\[
 s'=(1/2\pm1/28)s+(z+\ell(d))/4 .
\]
This preserves the range and gives $2+|\nabla d|/s\le8s'/s$ also with either alternate numerator. Telescope $\sum_e\log(s_e/z_e)$ from zero to at most $S\log(4P)$. Each $Aq$ is rebuilt from tree increments with $|q|\le5SP$, independent of old~expressions.
\end{proof}

\Needspace{10\baselineskip}
\subsection{From real lengths to fixed integer graphs}\label{rs:real}

Contract zero strong components and solve strong components in order as in Lemma~\ref{rs:micro}. Within each, build the tree of strong components in order of
increasing length threshold in $O(sL)$ time
(Section~\ref{app:trees}). For distinct $u,v$ let $\lambda(u,v)>0$ be their merger threshold. Delete $uv$ with $w_{uv}>N\lambda(u,v)$ since a shorter simple path exists at that threshold. By increasing weight these replacements preserve all threshold~components.

Coarsen by taking at node $X$ of threshold $A_X$ the components at $A_X/N^8$ as children, descending the merger tree to this cutoff and repeating. Its diameter is at most $NA_X$, a grandchild's at most $NA_X/N^{16}$. Assign arcs to separating nodes by binary lifting. There $w_e\le NA_X$. Fix $q_*=2^{\lceil\sqrt{\ell_0}\rceil}$, enough for every fixed power of $\ell_0$ below. Choose a power $E_0=L^{o(1)}$ of two divisible by $4E_c$ and $512 B_*^{10}$ for $B_*$ below. At each $X$ make a fixed integer graph on grandchildren with crossing~arcs
\[
 \delta_X=E_0A_X/D,\qquad z_e=\lfloor w_e/\delta_X\rfloor+2,\qquad P=2DN .
\]
Precompute $Dw_e,z_e,z_e E_0A_X$ in $O(L)$ time per record. Use Lemma~\ref{rs:ints} with unit $E_0A_X$. For Lemma~\ref{rs:few} prepare also multiples of the scaled units divided by $4E_c$. These remain integer powers of two times $A_X$, and there are linearly many static branch nodes. Setup costs $O(sL)$.

\hd{Refining the answers}
Apply the recursion of Section~\ref{rs:fewsec} to the true answers $d^*$, tracking both real columns. In a call subtract the minimum representative from entries, cap by $P$ in units $\delta_X$, and solve the augmented group by the two rounds of Section~\ref{rs:probe} and the band searches of Section~\ref{rs:large}. Restore the offset to obtain $d_X$, stored as $Dd_X$.

Grandchild minima of $d^*$ are feasible throughout the fixed integer graph since the extra $\delta_X$ pays for reaching each tail. Added arcs preserve this even with outside witnesses. The fallback suffices by diameter. An attaining simple path loses at most $\Lambda^2 NA_X/N^{16}\le\delta_X$ at its representative and at most $2\delta_X$ per arc. Thus
\begin{equation}\label{rs:coarse}
        d^*-\delta_X\le d_X\le d^*+2N\delta_X,\qquad
                    \Theta_X=A_X/(16N^9).
\end{equation}
As $N\Theta_X<A_X/N^8$, each retained cycle lies within a child by nonnegativity and threshold connections. The comparison uses integral multiples of $A_X$ after scaling. Groups at one node are known together from the call containing it as an entire child, expanding their members a level for the integer~graph.

\hd{Static blocks}
Prepare a reference potential for the full augmentation at each
node $X$. Use it whenever one group covers $X$. This always happens
at a root or when $4NA_X\le\Theta_Y$ for the parent $Y$, since in
the latter case the threshold connections in $X$ pass the parent
test by $NA_X+A_X+4N\delta_Y<\Theta_Y$.

At each nonroot node with $4NA_X>\Theta_Y$ also prepare
references for the case of several groups. Choose the largest
cover scale $T$ satisfying
the first inequality~below,
\begin{equation}\label{rs:t}
       64HT\delta_X\le\Theta_Y,\qquad
       T\delta_X/(N^2\delta_Y)>N/(1024HRE_0).
\end{equation}
The first condition admits a scale since $\Theta_Y/\delta_X\ge N^{11}/(16E_0)$. It excludes the top scale by $4NA_X>\Theta_Y$. The second inequality follows by~maximality.

Each member at scale $T$ lies in one group. Its two-way witnesses of length $4HT$ lift through representatives of two vertices to a closed walk of length at most $(8HT+2)\delta_X$. Each reduced cost at $d^*$ is nonnegative and at most this bound. Adding $4N\delta_Y$ still passes the parent~test.

For each member containing a unique vertex prepare a reference on all distinct vertices there with induced arcs and stars owned there or below. All leaves there survive in that group, fixing these stars in advance. Higher links exceed $T$. Arcs of length at most $T$ between unique vertices in distinct members go forward by their first separating cover. Repetitions cost linear total size even scanning their incident lists by \eqref{rs:copies}. Each complete block is used at most once per~query.

\Needspace{10\baselineskip}
\subsection{Large search ranges}\label{rs:large}

Apply the two rounds of Section~\ref{rs:probe} in units $\delta_X$, using Lemma~\ref{rs:ints} with signed offsets for integer searches. The probes forced by repeated vertices cost linear time by \eqref{rs:copies}. Round two needs $O(L^2)$ shift preparation only for graphs larger than $b^4$. The subset solver of Lemma~\ref{rs:few} applies after removing known vertices. Both targets are feasible on the full augmentation, giving every required variation bound by stars, and $b^4=O(L^4)$.

\hd{Prefixes and suffixes}
When the group contains several blocks, the first-round widths determine which parts of a tight path can be handled by the parent price. Put $B_0=T/(16N)$ and, after removing the known first-round vertices, let
\[
 S=\{D_1\le B_0\},\qquad W=\{D_1>2B_0/\kappa_b\}.
\]
For a single block take $S$ to be all remaining vertices, take $W$ empty and omit terms involving $B_0$. After leaving $S$ a tight path stays in $W$ by monotonicity of $M_1$. Solve prefixes in $S$ as in Section~\ref{rs:probe} and send results to $W$ by same-vertex minima and outgoing relaxations. The parent price $g=d_Y$ differs from $d_X$ by at most $4N\delta_Y$ by \eqref{rs:coarse}. On $W$ retain $z+\nabla(g/\delta_X)\le8N\delta_Y/\delta_X$, preserving tight arcs. By \eqref{rs:t} this threshold is $o(D_1/\kappa_b)$, so Claim~\ref{rs:return} applies. Solve components with lower~bound~$x$.

\hd{One closure per band}
Use $D_0,R_0,\Delta$ from Section~\ref{rs:probe} with $r=a$. Within each pair of width and $H_2$ bands, order core copies by block. Within a block with reference $p$ use a third band for $-p$ in widths $W_0=4R_0$, again extending each interval down by one width. Process pieces in lexicographic order, sending offers along original arcs to later core~copies.

Every required tight path lifts to this order. Within a pair of bands the target $x'$ lies in an interval of length $3R_0<W_0$. Thus each tight segment has length below $W_0$. With several blocks, $D_0\le B_0$ and $W_0\le4\kappa_a^2 B_0<T$, so the segment visits blocks in order by uniqueness of core vertices. Within a block, feasibility bounds every rise of $p$ by the intervening path length. Running maxima of the main indices for $-p$ therefore give the last band~choice.

\hd{Boundary values for a piece}
Let $C_i$ be the core copies in a nonempty piece. Keep
the original discrete bands for membership and order. For
the bounds on this piece~take
\[
             b_0=\min_{C_i}H_2,\qquad p_0=\max_{C_i}p .
\]
Thus $H_2\in[b_0,b_0+2R_0)$ and $-p\in[-p_0,-p_0+2W_0)$
on $C_i$. Both extrema already have their real columns.
Put $c=\max(1,D_0/\kappa_a)$. Define on the full~block
\begin{align*}
 g_i&=\max\{H_2+c,F_2-R_0,F_1-B_0,b_0,p+b_0-p_0\},\\
 E_i&=\{v\notin C_0:c\le D_{2,v}\le2R_0,\quad D_{1,v}\le2B_0,\quad
                  H_{2,v}\ge b_0-2R_0,\\
 &\hspace{38mm} p_v\ge p_0-3W_0,\quad g_i(v)\le b_0+W_0\}.
\end{align*}
The core bounds give $C_i\subseteq E_i$ and $g_i\le x'$ on $C_i$. Compute a single closure $y_i$ with entries $g_i$ off $E_i$, $b_0+W_0$ on $E_i$, and the additional current offers on $C_i$. By feasibility, $y_i\ge g_i$ with equality off $E_i$.

We verify inductively that $y_i\ge x'$ on $C_i$. Earlier offers dominate $x'$ by feasibility, and the cap exceeds the target there. For a path starting outside $E_i$, consider the failed membership~test.
\begin{itemize}
\item On $C_0$ or at $D_2<c$, the term $H_2+c$ dominates $x'$. For $D_2>2R_0$, the term $F_2-R_0$ dominates $H_2+R_0$ at the start, and this feasible price dominates $x'$ on $C_i$. For $D_1>2B_0$ use $F_1-B_0$ and $H_1+B_0$ in the same way.
\item With $D_2\le2R_0$, a start below $b_0-2R_0$ in $H_2$ has $x'\le F_2<b_0$. A start below $p_0-3W_0$ in $p$ needs length greater than $W_0$ to reach $C_i$, where $p>p_0-2W_0$. The last test excludes only entries above the~cap.
\end{itemize}
Thus no path underestimates a core target. The lifted tight paths give equality wherever~required.

\hd{Local search}
Consider the last entrance of an attaining path into $E_i$. It suffices to work on $E_i$ with incoming offers from $g_i$. Subtract $p+b_0-p_0$ from the labels. Then
\[
 0\le y_i-p-b_0+p_0\le4W_0\qquad\text{on } E_i .
\]
Apply Lemma~\ref{rs:log} with $\rho=\Delta/4$ and $B_*=64\kappa_a^5$, discarding $s_e=z_e+\nabla p(e)>4W_0$ since $B_*\rho\ge 4W_0$. If $\Delta=1$, all $s_e\ge\rho$. Otherwise $D_2\ge c=\kappa_a^2\Delta$, so Claim~\ref{rs:return} with $y=p$ bounds components of $s_e<\rho$ by $a^4$. For the subset calls undo the translation and apply Lemma~\ref{rs:few} with lower bound $y_i$. Its feasibility on the complete block gives the required variation by the~stars.

\Needspace{.53\textheight}
\hd{Charging all bands together}
Each vertex belongs to a constant number of sets $E_i$. Indeed $c\le D_2\le 2R_0$ restricts $\log D_0$ to an interval of length at most $3\log\kappa_a+1$. Also $b_0-2R_0\le H_2\le b_0+W_0$ and $p_0-3W_0\le p\le p_0+W_0$. These ranges meet only constantly many bands of each kind. Let $A_0$ bound the number of pieces touching any edge or vertex. On the complete block~put
\[
 d=\big(H_2+F_2+F_1+p+A_0^{-1}\textstyle\sum_i(y_i-g_i)\big)/5 .
\]
The five prices being averaged before correction are $H_2,F_2,F_1,p$
and zero. Their slacks include $z_e$ for the constant term in $g_i$.
For an arc $e$, let $I_e$ be the pieces touching it. Since the slack
of a maximum is at most the maximum slack of its terms, we~obtain
\begin{align*}
 5\ell_e(d)
 &=\ell_e(H_2)+\ell_e(F_2)+z_e+\ell_e(F_1)+s_e
     +A_0^{-1}\sum_{i\in I_e}\big(\ell_e(y_i)-\ell_e(g_i)\big)\\
 &\ge A_0^{-1}\sum_{i\in I_e}\ell_e(y_i)\ge0.
\end{align*}
Let $\bar P$ bound lengths and cap. Take $P_*=64\kappa_a^2(\bar P+1)$ in Lemma~\ref{rs:update}. Since $s_e\le4P_*$ and $0\le y_i-g_i\le W_0$, the expression is at most $7\bar P+4P_*+8\kappa_a^2(\bar P+1)\le5P_*$. Thus $|\nabla(y_i-p)(e)|\le s_e+5A_0\ell_e(d)$ for every incident piece. A single update with $C=5A_0$ pays all logarithmic terms in Lemma~\ref{rs:log}.

Compute rounded lengths by shifting $512s_e$. In the scaled
column the unit is $A=E_0A_X$. The choice of $E_0$ supplies
$\rho A/B_*^{10}$ at all shifts. The band index gives the
power $D_0$. Use the shift tables of Section~\ref{rs:probe}
for the multiples in Lemma~\ref{rs:log} and read $Ab_0,Ap_0$
from the extremizers. Hence forming all entries and the
column $5A_0 A d$ uses only additions and comparisons on
stored real columns, with constant work per~incidence.

The chosen $b_0$ and $-p_0$ differ from their discrete band
starts by less than $2R_0$ and $2W_0$, respectively. Thus
the displayed ranges for $E_i$ allow only constantly many
candidate band indices per vertex even before testing the
actual extrema. Use a sparse directory of nonempty pieces,
stable distribution in leaf order and scans of incident arcs
at inside endpoints. These cost linear time including
topological sorts on actual~groups.

\Needspace{.79\textheight}
\subsection{Total time and reconstruction}
\begin{proof}[Proof of Lemma~\ref{rs:batch}]
The common recursion uses $O(s)$ records and one round of Lemma~\ref{rs:ints} per fixed graph per query. The subset calls of Lemma~\ref{rs:few} reduce to Corollary~\ref{rs:poly} and then to Lemma~\ref{rs:micro}. These small calls have linear total size in a constant number of passes. By Lemma~\ref{rs:update}, each complete block of size $S$ contributes $O(S(L+t))$ for every query sequence. The block sizes sum to $O(s)$.

\hd{Trial budgets}
For an augmented group $U$ in Lemma~\ref{rs:ints} give the searches the~budget
\[
 w_U=\sum_{v\in U}\mu(v)+L^6\sum_{v\in U\cap\mathcal D}a_v\mu(v).
\]
Here $\mu$ is one plus incident degree and $\mathcal D$ contains
vertices with $a_v>1$ occurrences. The second term covers their
ancestor lists, transmissions and $O(b^2)$ per forced probe. Thus
Lemma~\ref{rs:ints} gives conditional expected cost $O(w_U)$ for a
fresh shift, with linear total budget by disjointness and~\eqref{rs:copies}.

A group trial runs through the known boundary values in
Section~\ref{rs:probe}, including $B'$, exceptional sets and the final
reverse closure, stopping before subset calls. For small graphs
use their size, including direct conversion in bounded ranges.
For the separate probe of $Q_i$ in a local graph of size $p_i$ in
Section~\ref{rs:prices} use $p_i+U|Q_i|$, since
$\sqrt U\log U=O(U)$. These budgets sum to $O(p)$.

Cap each trial at four times its conditional mean bound and retry
from scratch on timeout. Accepted budgets sum to $O(s)$ per query
by linear size and constant overlap. Apply Lemma~\ref{ra:retry}
after normalization by a sufficiently large multiple of $s$.
Thus expected trial work is $O(st)$, with
$O(s(t+\log(1/\delta)))$ work except with probability $\delta$,
including the last query in case of early stopping.
Reference updates lie outside the~trials.

\hd{Outputs and expression size}
Traverse the original tight arcs from vertices whose answers equal their entries. First discovery yields a forest even through zero components. Rebuild both columns along this forest. Real recursion passes only exact entries extended along original arcs. Quotient calculations use constantly many stages and extend realizing entries through linearly many ordered~copies.

Unit multiples are polynomial and reference updates rebuild columns from new tree increments. Thus the expansion factor relative to the fixed lengths and the
supplied entries is polynomial, independently of previous queries.
In particular no temporary real expression of a preceding search
is used for a new query. A caller reusing answers as entries must
bound their sizes as well. For source queries all finite entries
are zero, and the bounded-step searches in Part~II maintain their
own realizing~paths.
\end{proof}

\bookmarksetup{startatroot}
\partline{Part II}{Eliminating negative arcs}
\renewcommand{\runningpart}{Eliminating negative arcs}
\Needspace{12\baselineskip}
\section{Integer distances and cycle certificates}\label{sr:integer}

A round eliminates a constant fraction of the negative arcs.
Section~\ref{ra:start} gives the reduction to two passes.
The first constructs a tree of round trips
(Section~\ref{ra:tree}), and the second uses the tree to solve
local constraints (Section~\ref{ra:pass2}). We first give the
integer subroutines used in the reduction. Halving a deficit on
selected arcs also recovers distances in Parts~IV and~V.

The following elementary observation also supplies the stopping
test in both dense searches. Write $c^+(P)=\sum_{e\in P}\max(0,c_e)$,
counting~occurrences.

\begin{lemma}[Counting designated arcs]\label{lem:count}
Fix a set $I$ of designated arcs. Let $c\ge-\delta\ind_I$ on a graph of order $s$, where
$\delta>0$. Put $z=c-\epsilon\ind_I$ for $\epsilon>0$.
For a walk $P$ with $c(P)\le a$, $a\ge0$, take $d\ge0$ and
put $b=\floor{(d+a)/\epsilon}$. Write $j(P)$ for the number
of occurrences of arcs of $I$.
\begin{enumerate}
\item If $j(P)\le b$, then $c^+(P)\le a+\delta b$.
\item If $j(P)>b$, then $z(P)<-d$. One can extract a negative
simple cycle for $z$ given a return of $z$-cost at most $d$,
or without a return if $d\ge(s-1)(\delta+\epsilon)$.
\end{enumerate}
For every integer $b\ge0$ a minimum-cost zero-source walk to
each vertex under the restriction $j\le b$ exists. With hops
minimized next it consists of at most $b+1$ simple ordinary
pieces joined by at most $b$ designated~arcs.
\end{lemma}
\begin{proof}
The negative terms have total magnitude at most $\delta j(P)$
and $z(P)=c(P)-\epsilon j(P)$. In the second case append the
return if given. The closed walk is negative, so its decomposition
by a vertex stack includes a negative simple cycle. Without a
return use the same stack on $P$. If every erased cycle were
nonnegative, the remaining simple path would cost less than $-d$,
contradicting the lower bound $-(s-1)(\delta+\epsilon)$.
Finally, for the minimum in costs $c$, erase cycles within each
ordinary piece. This never increases the cost and saves hops.
The resulting finite candidate set contains the empty walk
to each~vertex.
\end{proof}

\hd{Integer queues}
A queue of polynomially bounded integer keys takes $O(\ell)$ time
per operation. Translate keys and append vertex indices to break ties.
Keep the minimum separately and record the maximum. Partition other
keys by their high halves, storing low halves recursively within each
group and occupied high halves in a recursive directory. An insertion
into an empty group creates a singleton and recurses in the directory.
Otherwise it recurses only in the group. Delete symmetrically, promoting
a new minimum if needed. The bit width halves at each level. Use the
sparse initialization of Appendix~\ref{app:model}.

\begin{lemma}[Halving on selected arcs]\label{ra:half}
Let $S$ be the number of vertices plus arcs, $I$ a set of arcs and
$W\ge2$ a power of two. Given integer weights $w\ge-W\ind_I$,
put $c=w+(W/2)\ind_I$. For any integer $d_0\ge W$ one can
return a simple negative cycle for $w$, a walk of $w$-cost below
$-d_0$, or the zero-source distances for $c$ deterministically~in
\[
                O\big(SL\ell^2(1+\log(d_0/W))\big)
\]
time. Here $S,W$ and all magnitudes are polynomial in $N$.
\end{lemma}
\begin{proof}
Give vertex $v$ mass $1+\deg^+(v)+\deg^-(v)$ in the initial graph.
Use $M(X)$ for the mass of $X$, $M_*=M(V)$, and $l_e=\max(0,c_e)$.
Fix $h=\lceil\log(2M_*)\rceil+1$ and $H$ as in
Corollary~\ref{pre:peel}. Empty graphs are~immediate.

Start at $d=\roundup{d_0}$. A call on $X$ solves the induced
graph in costs $c$. Below the root we have return walks of
$l$-length at most $d$ through one center. They may leave $X$.
A nonpositive $c$-walk of $l$-length greater than $d$ uses more
than $2d/W$ designated arcs. By Lemma~\ref{lem:count} with
$\delta=\epsilon=W/2$ and $a=0$, its $w$-cost is below $-d$.
At the root return this walk. Elsewhere close it by its return
and extract a negative~cycle.

Return zero when $c\ge0$. If $d<W/2$ close a negative $c$-arc
by its return, since its $w$-cost is below $-W/2$.

\hd{One cover per scale}
Apply Corollary~\ref{pre:peel} with lengths $8H l$ and threshold $d$.
Replace each light member by the result of peeling it at the
\emph{same} scale, until only central members remain. Use this
single ordered list as the children of $X$. Indeed, each run assigned
to a light member on a walk of $l$-length at most $d/(8H)$ obeys
the same length bound and can be reassigned inside its sublist.
Every final member has two return trees of bound $4Hd/(8H)=d/2$.
Solve precisely these members recursively at $d/2$.

\hd{One scan}
Initialize all labels to zero before the first scan. In each scan
visit children in order. Close the current labels within the child
using its solution as a price. From a snapshot of these answers
relax all outgoing arcs to $X$. Keep the best value in a single label
per original vertex, even when it occurs in several children.
Strict improvements store pointers to the records realizing the
offers. Within a closure use settlement~order.

A walk respecting the order propagates its starting label in one
scan. Internal runs use the closures and transitions use outgoing
relaxations. Split any walk of $l$-length at most $d$ greedily into
pieces of length at most $d/(8H)$, reserving the next arc after each
nonfinal piece as a connector. A nonfinal piece together with its
connector exceeds $d/(8H)$, and the connector is relaxed in the
same scan as that piece. Thus after $8H+1$ scans the label at $v$
is at most the cost of every such walk ending at $v$.

\hd{Certification}
Feasible labels are exact by their realizing walks. For a violated
arc $uv$, append it to the realizing walk at $u$. The result ends
at $v$ strictly below its label, hence has negative cost and
$l$-length greater than $d$. The count test above~applies.

\hd{Total cost}
Each peeling preserves the upper bound on the sum of the
$(1+1/h)$-powers of the masses by Corollary~\ref{pre:peel}. Thus
any collection of incomparable calls has total mass at most
$M_*^{1+1/h}\le2M_*$. Even counting the intermediate light
members, the depth is $O(L)$ since each descent halves either
mass or $d$. Form induced graphs from original incidences and
membership marks. All peeling together takes $O(SL\ell)$.

Only the final lists are scanned. Their mass at each scale is
$O(S)$, and a scan costs $O(S\ell)$ there by the integer queues.
There are $O(L\ell)$ scans per scale and
$O(1+\log(d_0/W))$ scales. A single final traceback is linear in the records created.
Each stored label realizes a walk of at most polynomial length, so
all integer keys fit a constant number of~words.
\end{proof}

\begin{lemma}[Integer distances]\label{sr:int}
For a graph of size $S$ with integer weights $z$, suppose that
$S$ and all magnitudes are polynomial in $N$. Deterministic time $O(SL^3\ell^2)$ suffices for
a negative simple cycle or exact zero-source~distances.
\end{lemma}
\begin{proof}
An empty arc set is immediate. Otherwise take the least power of
two $b>|V|$, start at $P=0$ and
$W=\roundup{\max(1,b\max_e|z_e|)}$, and maintain
$w=bz+\nabla P\ge-W$.

While $W>1$, apply Lemma~\ref{ra:half}
with all arcs designated and $d_0=|V|W$. A walk below $-d_0$
contains a negative cycle by Lemma~\ref{lem:count}, or directly
by erasing cycles. A negative cycle transfers. Otherwise
add the returned distances to $P$ and halve $W$. Each increment
has magnitude at most $|V|W/2$ by a simple realizing path.
After $O(L)$ steps $P$ is feasible for $bz+1$. A negative simple
cycle for $z$ would remain negative there. Compute the zero-source
distances in these costs by closure. Every simple path gained
less than $b$, so flooring after division by $b$ gives the
required~distances.
\end{proof}

\Needspace{12\baselineskip}
\section{Prices of bounded span}\label{app:prices}
All costs use common integer units, refined dyadically when needed. Graph sizes $S$ and integer magnitudes are polynomial in $N$. Put $L_0=\roundup{L+\lceil\log(2+S)\rceil}=\Theta(L)$ and $\ell_0=\lceil\log(2L)\rceil$. The span of a vector is its maximum minus its~minimum.

\Needspace{4\baselineskip}
\begin{lemma}[Bounded span]\label{rp:span}
Suppose $w$ is nonnegative off $I$, $W$ is a power of two and $w+\nabla\pi\ge0$ for some $\pi$ of span at most $d\le L_0^aW$, $a\ge0$ fixed. In this section constants may depend on this fixed exponent. Given $w,I,W,d$, the algorithm finds the zero-source distances for $w+(W/2)\ind_I$ in expected time $O(SL)$. It supports a prescribed time budget and a feasibility check on the returned price for arbitrary~inputs.
\end{lemma}

We first price the graph off an exceptional set and then
restore the missing constraints at a larger~unit.

For the first step take $d/V\le L^{O(1)}$ and~put
\[
 H=\roundup{L_0^{1/8}},\quad b=H^6,\quad C=bV,\quad
 a_e=w_e^++V\ind_I(e),\quad c=w+(V/2)\ind_I .
\]
The first step takes $O(SL)$ expected work and produces a price feasible for $c$ outside a set $J$~with
\begin{equation}\label{rp:cut}
                  \Pr(e\in J)=O(Ha_e/C).
\end{equation}

\Needspace{10\baselineskip}
\subsection{Pivot searches}
Each pivot removes vertices from its batch. Only the two low groups can start new~batches.

Fix $\mu(v)=1+\deg^+(v)+\deg^-(v)$. In a batch draw successive pivots $r$ by remaining mass. Maintain forward and reverse prices $U,B\in(C/2,C]$ feasible on ordinary arcs $P=E\setminus I$ in their respective directions, initially $C$. Search independently in both directions from the same state, swapping bounds on~transposition.

\hd{One direction}
Use the~increments
\[
       g=\frac{C}{128L_0},\qquad
       \delta=\frac{V}{128L_0^2},\qquad
       \eta=\frac{\delta}{4L_0}.
\]
Draw independent geometric indices with $\Pr(i\ge s)=2^{-s}$
for integers $s\ge0$ before capping.
Choose $j$ capped at $L_0$ once per pivot direction.
Starting at $h=U$, offer $x$ at $r$ and close on $P$.
Draw $i$ anew for each wave, stopping at $i\ge H$ with
probability $p_0=2^{-H}$. Use
\[
 x=C/16-2gj,\qquad \lambda=V/8-4\delta j-Vi/(128H).
\]
Thus $3C/64\le x\le C/16$ and $V/12\le\lambda\le V/8$.
For $i<H$ keep the old labels and close on $P$ with additional
offers $A_v+\lambda$ from the preceding column, where
\[
 A_v=\min_{\substack{uv\in I\\h(u)<U(u)}}
       \max\{h(u)+w_{uv},-B(v)+x\}.
\]
Call a strict decrease from $U$ a registration.
Write $F,G$ for the two final~columns.

\hd{Rounding}
For each head keep its least new offer only if strictly below
the current label, before discount. Freeze this list through retries.
For a nonempty list start with budget $t$ its size rounded up to
a power of two. Discount each offer by $\eta\log t$, then round
it and ordinary costs down on grid $\max(1,\eta/(4t))$ in refined
integral units. Keep the previous labels unchanged as upper
bounds and run Dijkstra on strict~improvements.

Before
scanning a vertex exceeding settled mass budget $t$, double $t$
and restart. Through that vertex each witness uses at most $t$
ordinary arcs, so rounding loses at most $\eta/2$. With $t\le4S$
the total loss including discount is at most $\delta$.
The successful column satisfies the true ordinary constraints
by scanning changed tails and using old feasibility elsewhere.
Every changed label comes from an offer followed by a simple
ordinary segment. Stopping that segment at an unchanged label
cannot lose a strict improvement in the true~costs.

Write $h_j^*$ for any computed column and $h_j$ for its exact
version without discount or rounding. With the same wave~indices,
\[
 h_j^*\le h_j,\qquad
 h_{j+1}(v)\le h_j^*(v)-g
 \quad(h_j^*(v)<U(v),\ j<L_0).
\]
Indeed the computation retains every exact registration by
induction and respects its offers by ordinary feasibility.
For the second comparison the initial offer drops by $2g$.
On a realizing segment the shifted exact tail remains registered,
both arguments of the maximum drop by at least $g$ and the
surcharge drops by $4\delta$, covering the entire loss.
Here and below the wave numbers are coupled, including waves
which produce no change in one of the~searches.

Feasibility of $-B$ on $P$ keeps new segments above
$-B+x+\lambda-\delta$ (initially $x-\delta$). Initial price and
surcharges absorb the losses. Registrations therefore
upper-bound pivot walks for $w+(V/16)\ind_I$, so $F,G$ cannot
both be negative at a~vertex.

\hd{Removing vertices}
Remove each vertex with $\min(F,G)\le C/2$, including $r$. On the remaining vertices replace $(U,B)$ by $(F,G)$. Among the removed vertices form the forward and reverse low groups $F\le-R_+$ and $G\le-R_-$ using independent thresholds $R_\pm\in[C/8,C/4)$ as specified below. Each nonempty group starts a child batch with the pre-pivot bounds restricted to it. Other removals are terminal. Process full low groups even if only subsets are used~later.

Mark designated $uv$ when $F(u)<U(u)$, $F(v)>-C/4$ and $F(v)>F(u)+c_{uv}$, or symmetrically on transposition. Keep marks throughout this batch and omit marked arcs in children. Whenever this test would hold at a stopping decision, continuing lowers the head by at least $V/4$, since even the cutoff gives at most $-C/2+C/16+V/8$. Summing the odds $p_0/(1-p_0)$ against total drop at most $2C$ gives marking probability $O(bp_0)$ per arc per batch. At pivot end $i$, an unmarked arc present there~satisfies
\begin{equation}\label{rp:ineq}
 F_i(u)<C,\quad F_i(v)>-C/4\quad\Longrightarrow\quad F_i(v)\le F_i(u)+c_{uv}
\end{equation}
and its reverse analogue. Trace the tail's last strict decrease, through inherited bounds if necessary. The head only decreased afterwards. Ordinary arcs satisfy the inequality unconditionally.

\hd{Batch mass}
For the analysis give $v$ rank $\lfloor-8\pi(v)/C\rfloor$. Forward low ranks strictly exceed the pivot's and reverse low ranks are strictly smaller by the realizing walks. A vertex thus belongs to at most $2+8d/C$ batches. We~show
\begin{equation}\label{rp:mass}
                   \E\sum_{\rm batches}\mu(X)=O(S\ell_0).
\end{equation}

Condition on the pre-pivot history. The chance that pivot $u$
puts $v$ forward low is at most twice the chance that pivot $v$
removes $u$ reverse low or terminal, plus $2^{-L_0}$.
Indeed for $j<L_0$ the exact forward search at index $j+1$
has a witness ending at most $-C/8$. Use this same shifted index
in the reverse search. Write $x,\lambda_t$ for the shifted start
and the surcharge at wave $t$.

Given $T>0$ waves take the forward
wave indices in order $T-1,\ldots,1$ followed by a fresh index below $H$
numbered zero. This is the independent law conditional on $T$.
If the forward witness used waves $t_1<\cdots<t_k$, reverse
its designated arcs with surcharges of
$t_{k-1},\ldots,t_1,0$, waiting as needed. Here $k\ge1$ since
an ordinary-only witness cannot be~negative.

On the ordinary segment after wave $t$ the exact reverse label
is strictly below $-h+x+\lambda_t$ for forward witness price $h$.
This holds at $v$ by negativity, persists by telescoping and
implies registration since $h\ge-B+x+\lambda_t$. On reversing
a designated arc $yz$, the incoming reverse price plus $w_{yz}$
is below $-h(y)+x$, as is $-U(y)+x$ by forward registration.
Adding the preceding surcharge restores the~invariant.

On the
initial segment $h\ge x$ gives final reverse price at most
$\lambda_0\le V/8$. The computed reverse search does at least
as well. Forward low in the opposite order would close a
negative walk. Shifting $j$ costs a factor two except at its
cap. Interchanging directions proves the symmetric~comparison.

\hd{Entropy of the ranks}
The potential of a batch is its mass times the entropy of its
rank distribution. For parent rank law $p$ and child laws $p_Y$
on the remainder, low groups and terminal singletons, the drop~is
\[
        \sum_Y\mu(Y)\sum_i p_Y(i)\ln\frac{p_Y(i)}{p(i)}.
\]
Merging ranks decreases divergence by convexity of $x\ln x$.
Merge into a set and its complement. The resulting binary
divergence is bounded below by a positive constant if a part
misses $1/8$ of rank mass or puts at least $1/4$ of its mass
on ranks of total mass below $1/8$.

Let $L',R'$ denote the ranks of inclusive lower and upper tail mass below $1/8$, respectively. For pivot $u$ placing $v$ forward low, $u\notin L'$ pays by exclusion. For $u\in L',v\notin R'$, interchange the pair by the preceding comparison. Pair weights are proportional to $\mu(u)\mu(v)$ and both the reverse low group and terminal singleton at $u$ pay by exclusion. If the group places a quarter on $R'$ its own divergence pays. Otherwise its mass in $R'$ is at most a third of the mass paid outside $R'$. Transpose for reverse~groups.

The cap errors sum to $o(S)$, since there are
$O(S(1+d/C))$ pivots, each contributing at most
$O(S2^{-L_0})=O(1/N)$ in expectation. Summing expected drops
from initial potential $O(S\log(2+d/C))$ proves \eqref{rp:mass}.

\Needspace{10\baselineskip}
\subsection{Ordering and separation}
Within a batch freeze the prices of each vertex at its removal. Draw $\alpha,\beta\in[9C/16,5C/8)$ independently, and assign the earlier time and its direction~from
\[
 i^+(v)=\min\{i:F_i(v)\le\alpha\},\qquad
 i^-(v)=\min\{i:G_i(v)\le\beta\}.
\]
Use pivot indices starting at one, so pre-pivot bounds alone
assign no time. Missing times are infinite, ties go to reverse,
and the chosen time is no later than removal. Place reverse before forward. Apply the following rule to forward vertices. For reverse use the transpose, negate terminal prices and reverse block order before inserting child~sequences.

Give time $i$ the mass $m_i$ of all vertices removed at that
pivot, including terminal removals and both low groups. Build a
binary tree of consecutive time intervals. Isolate a weighted
median in at most two splits and recurse on the two strict sides,
omitting empty intervals. Each strict side has at most half the
mass. Thus leaf $i$ in a batch $X$ has depth at most
$2(1+\log(\mu(X)/m_i))$. Each split has the form
$[h,t],[t+1,k]$. Draw a fresh independent pair of thresholds at
each split and in each direction.
Earlier times than $t$ stay~left.

For the rest use $A_t=3C/4-Z_1$, $B_t=7C/8+Z_2$ with independent $0\le Z_i<C/16$. Move $F_t\le A_t$ to time $t$ on the left, settle $A_t<F_t\le B_t$ in a middle block priced at $F_t$, and keep the rest on the right. Order right, middle, left. At a leaf put ordinary vertices with that time's prices before the retained low group of that direction at its true removal~time.

After any strict move to an earlier time, that time is the
right endpoint of the current interval and remains so until
another move or settlement. Thus an excluded earlier time is
always unmodified. Every strict move precedes the original
threshold time, so its price exceeds $\alpha$. In particular
a vertex passed to a child reaches its true removal leaf.
Nonlow prices lie strictly between $-C/4$ and $C$. Thus \eqref{rp:ineq} gives~feasibility.

Insert restricted child orders for retained low groups. Put marks and arcs going to earlier blocks in $J$. Flatten the unshifted terminal blocks once and subtract successive offsets of gap $4C+1+\max_e w_e^-$ from block potentials, with $w_e^-=\max(0,-w_e)$, making all remaining arcs feasible for $c$.

\hd{Thresholds}
Use $H$ equal bins per one-sided range, choosing bin $j$ proportionally to $2^{-j}$ by geometric rejection, then a uniform integer in it. For $\alpha,\beta,-R_+,-R_-$ choose an equiprobable half of the prescribed range and sample from the middle outwards. Refine grids to integral widths. For integer $f<g'$ and two-sided threshold $Z$,
\[
 \Pr(f\le Z<g')\le O((g'-f)H/C)
         \big(\min\{\Pr(Z\ge f),\Pr(Z<g')\}+2^{-H}\big).
\]
Each atom before truncation is bounded by the outward tail including it divided by bin width, since the following bins together weigh as much as its bin. Restoring the omitted tail gives the additive term in parentheses. Across the midpoint both tails are at least half. For one-sided thresholds use just the outward~tail.

\hd{Probability of separating an arc}
Follow $uv$ while its ends remain together. Batch trajectories are independent of that batch's ordering thresholds, which may be drawn afterwards. Marks cost $O((2+8d/C)bp_0)=O(1/b)$ only on $I$. Assume $a_{uv}<C/16$.

A backward change of direction has $u$ forward and $v$ reverse. If $i^+(u)<j=i^-(v)$ fix $\beta$ first. Otherwise fix $\alpha$ first, writing $i=i^+(u)$. The respective necessary intervals~are
\begin{align*}
 f=F_{\min(j,i^-(u))-1}(u)&\le\alpha<F_{j-1}(v)=g',\\
 f=G_{\min(i,i^+(v))}(v)&\le\beta<G_i(u)=g'.
\end{align*}
Ignore an empty time interval or a missing required time. In both cases $g'-f\le a_{uv}$ when the interval meets the threshold range. Apply \eqref{rp:ineq} at the earliest of the two removals and the comparison time $j-1$ or $i$. Indeed, in the first interval $v$ is present through $j$ and in
the second $u$ is present through $i$, since the chosen time
precedes or equals~removal.

If the other endpoint was removed
earlier, its lower label has been frozen. Thus the lower label
is at most $f$ and the higher at least $g'$ in either comparison. In the first interval $\alpha\ge f$ makes $u$ forward and
$\alpha<g'$ makes $v$ reverse. In the second, $\beta\ge f$
makes $v$ reverse and $\beta<g'$ makes $u$ forward. Condition
also on the raw low groups before ordering. If the endpoints
are in one such group, its direction is fixed, so one of the
two tail events rules out further common descent. Different
groups already preclude~it.

In a forward time split (transpose for reverse) an excluded earlier time has price at most $\alpha$ there. A backward arc from it would require head price at least $11C/16$ then, impossible by \eqref{rp:ineq}. For two participants a backward crossing requires $f=F_t(u)<F_t(v)=g'$ with $A_t$ or $B_t$ in $[f,g')$. Again the gap is at most $a_{uv}$. The outward event $A_t<g'$ ends common descent since $f\le3C/4$, as does $B_t\ge f$ since $g'\ge7C/8$. Settling both in the middle also ends~descent.

At a leaf the backward low-to-ordinary crossing needs
$f\le -R_+<g'$ at the tail's true removal, with $f,g'$ the
two prices there. The relaxation $-R_+<g'$ excludes the head
from the low group. This threshold is still fresh. The order
down to the leaf uses only the removal times, their masses,
the price histories and the earlier ordering tests, all
independent of the low thresholds in this~batch.

Each crossing probability thus costs $O(Ha_{uv}/C)$ times the conditional probability of ending common descent plus the same factor times $2^{-H}$. Each ending occurs at most once per branch. With $O(L)$ tests in each of at most $2+8d/C$ batches, this proves~\eqref{rp:cut} even for zero~gaps.

\Needspace{10\baselineskip}
\subsection{Work per price change}
\hd{Registrations}
Fix the history, pivot and waves except $j$. On registration
increasing $j$ by one gives pivot drop at least $g$, so
\[
 \Pr(v\text{ registers})\le
 2\E\min(1,R_v/g)+2^{-L_0}
\]
for pivot drop $R_v$. Retained drops telescope through inherited
bounds. Only removing pivots lose drops, so the minima sum to at
most $C/g+a'_v$ per direction for $a'_v$ batches containing $v$.

\hd{Later decreases}
Given the past, an improvement at $i<H-1$ gives a drop
of at least $V/(256H)$ at $i+1$, by ordinary feasibility
and the segment loss bound. After each registration the expected
number of remaining draws of $H-1$ before stopping is
$\Pr(i=H-1)/\Pr(i\ge H)=1$. Charge them to that registration. With total drop at most $2C$ per batch and direction,
\eqref{rp:mass} bounds the expected improved mass~by
\[
 O\left(\sum_v\mu(v)(L+bH\E a'_v)\right)
                  =O(S(L+H^7\ell_0))=O(SL).
\]

\hd{Closures}
The grid in $[-2C,C]$ has $O(1+tL^{O(1)})$ positions.
Scan $O(1+t)$ groups of polylogarithmic width by the bitmaps
of Lemma~\ref{rs:cover} in $O(t)$ time. At the successful budget
$T$ every vertex reached through the overflowing settlement of
a failed budget improves. Its witnessing offer gains at least
$\eta$ in discount, exceeding the previous rounding loss.
Apply true ordinary feasibility along its suffix. The last
failure thus certifies improved mass above $T/2$. Without failure
each strict offer already improves its vertex. Geometric summation
pays for all~trials.

\hd{Skipping empty waves}
Scan changed tails to maintain $A_v$ and test final marks.
Store the first $i<H$ with $A_v+\lambda(i)<h(v)$, or $H$ if
absent, using the affine formula. For the least stored $i_*$
draw $i_*$ plus a fresh geometric index, stopping at or above $H$.
This skips exactly the ineffective draws by memorylessness.

Lists and a bitmap enumerate eligible offers. Refresh the index
on every change to $A_v$ or $h(v)$ at column end. Each nonstopping
event improves at least one vertex and the fresh suffix uses an
expected constant number of bits. No skipped waves are counted or
stored. Thresholds and sampling from mass positions with swap
deletion use $O(L)$ expected bits per~pivot.

\hd{Reading price histories}
Generate the full batches. Order only the vertices passed down,
which restricts the full order since every placement uses its own
history and the shared tests. Scan the strict changes at pivot
ends for direction and time. In a time interval keep the entering
price and indices bounding its change list. Locate the split by
scanning alternately from both ends. Retain the chosen sublist,
carrying $F_t$ on the right. The work above constant is at most
twice the discarded length, paid once per~record.

A vertex passed from $X$ to $Y$ reaches a leaf of mass at least
$\mu(Y)$. Its logarithmic depth charges telescope to $O(L)$,
including a final path of length $O(L)$. The constant per visit
is covered by \eqref{rp:mass}. Each pivot removes itself
terminally. Thus scanning for medians at every depth and drawing
$O(L)$ expected bits per split costs $O(SL)$ altogether.
Splice child orders by block position. This proves \eqref{rp:cut}.

\Needspace{10\baselineskip}
\subsection{Temporary surcharges}
\begin{proof}[Proof of Lemma~\ref{rp:span}]
\hd{One recursion}
Use the equivalent walk bound from Section~\ref{pre:closure}.
By~\eqref{eq:prefix} reweighting by zero-source distances on
any subgraph with increased costs preserves this same bound
on the full~graph.

Write $\bar w$ for the input. If $d\le W/2$ return zero.
Otherwise put $t=HW$.
Recurse on $\bar w,I,d$ at unit $2t$, obtaining zero-source
distances $p$ for $\bar w+t\ind_I$. Then
$w=\bar w+\nabla p\ge-t\ind_I$. Put
\[
 r=\roundup{4(a+2)},\qquad V=W/(2r),\qquad
 \alpha=V/(4t),\qquad l=w+2t\ind_I .
\]

Use $w_0=w$, $w_i=(1-\alpha)w_{i-1}+\alpha l$ for $1\le i\le r$. Then $l_e\ge a_e$ and $w+(V/2)\ind_I=w_1\le w_i\le w+(W/4)\ind_I$. Use independent exceptional sets $J_i$ for the same $w,V$, exposing each only after fixing the realizing paths for $h_i$~below.

Put $f_0=0$ and let $h_0$ be the zero-source distances for $w$, in $[-d,0]$. Let $h_i$ be the closure from $(1-\alpha)f_{i-1}$ under $w_i$. For $1\le i<r$ compute only $f_i\ge h_i$, the same closure with surcharge $t\ind_{J_i}$. Use the complement price to obtain zero-source distances $g$ off $J_i$ under $w_i$, again in $[-d,0]$. Costs $u=w_i+\nabla g$ are nonnegative there and retain walk
bound $d$ on the full graph by the prefix argument. Recurse
on $u,J_i,d$ at unit $2t$ to obtain a price for
$u+t\ind_{J_i}$. Add $g$ and use nonnegative search to obtain
$f_i$. Each such search costs $O(S\ell_0)$ by the integer
queues of Section~\ref{sr:integer}.

\hd{Contraction of the error}
Before drawing $J_i$ fix a simple realizing path $U$ from $x$ for $h_i(v)$. By feasibility of $h_{i-1}$,
\[
 (1-\alpha)f_{i-1}(v)\ge h_i(v)=(1-\alpha)f_{i-1}(x)+w_i(U)
 \ge(1-\alpha)h_{i-1}(v)+\alpha l(U).
\]
Thus $\E[f_i(v)-h_i(v)\mid\text{past}]$ is bounded by $t$ times the conditional expected number of exceptional arcs of $U$, at~most
\[
 O(tH/(\alpha bV))(f_{i-1}(v)-h_{i-1}(v)).
\]
The multiplier is $O(Ht^2/(bV^2))=O(H^{-3})\le L_0^{-1/3}$. Therefore $\E[f_{r-1}(v)-h_{r-1}(v)]\le W$. At $r$ the same path calculation gives $\E|U\cap J_r|=O(HW/(\alpha bV))=O(1)$. To compute $h_r$, alternate complement closure with parallel relaxation of exceptional arcs until stable. After the first pass, scan and resend only strict improvements.
Within a complement closure an unchanged old label cannot improve
an outgoing offer already~made.

Use its old value as a cutoff,
in the same reduced units. After $j$ exceptional relaxations all
paths using at most $j$ such arcs have propagated, by induction
on the last exceptional arc. Hence $v$ settles at most
$1+|U\cap J_r|$ times, for its fixed realizing path $U$.
Charging the incident lists and the integer queue operations
gives expected work $O(S\ell_0)$.

Since $h_r$ is feasible for $w_r$, the price $p+h_r$ is
feasible for $\bar w+(W/2)\ind_I$. Close zero entries in
these costs to obtain the required distances. Every recursive
call increases the unit by a factor $2t/W\ge L_0^{1/8}$
and keeps $d$ unchanged. The depth and the
branching are bounded in terms of $a$, so the total expected
time is $O(SL)$.

At one level all fixed scales, discounts and thresholds admit
a common dyadic grid of polynomial refinement. Budget doubling
uses powers of two up to $4S$. Take the grid fine enough for
the largest budget, so earlier labels never need to change units
during a search. The $r$ affine steps add $O(L)$ bits, and
simple paths and block offsets increase magnitudes by polynomial
factors. Constant depth therefore uses $O(L)$~bits.

For integral targets floor feasible prices and close. For calls without the promise, check reweightings before searches,
reject inconsistent pivot groups and abort before exceeding a word,
address or work limit. None of the structural checks can reject a
promised input. The caller tests the returned inequalities on the
original instance of the~trial.
\end{proof}

\Needspace{12\baselineskip}
\section{Eliminating negative arcs in rounds}\label{ra:start}
Start with $\pi=0$ in the uniform and deterministic searches.
The dense Las Vegas search initializes $\pi$ in Section~\ref{rb:setup}.
For input weights $w^0$ all three begin each round~with
\[
 w=w^0+\nabla\pi,\quad K=\{e:w_e<0\},\quad k=|K|,\quad P=E\setminus K .
\]
Call the arcs in $K$ \emph{marked} and those in $P$ \emph{ordinary}. Each traversal of a marked arc counts as one \emph{step}. If $K$ is empty, $\pi$ is feasible and Section~\ref{sec:common} finishes the~computation.

Each round either finds a negative cycle or constructs a price $z$ feasible for $w$ outside a set $F\subseteq K$ with $|F|\le k/4$. The first pass builds a tree of round trips for walks with few steps. The second uses the tree to choose local precisions and solve the surviving~constraints.

On $E\setminus F$, use $\pi+z$ to compute zero-source distances for $w^0$ and take them as the next $\pi$. Rebuilding each price along its simple path bounds its number of original summands by the number of vertices in the current graph. All new negative arcs lie in $F$, so there are $O(L)$~rounds.

\hd{Mass}
We use one measure to bound both the cost of a search and the number of marks it can omit. Let $a(v)$ count marked incidences, and~put
\[
 \mu(v)=1+\deg^+(v)+\deg^-(v),\qquad \mu_*=\mu(V),\qquad
 h(v)=k\mu(v)+\mu_*a(v).
\]
We sum vertex functions over sets. Thus $h(V)=3k\mu_*\le3\bar m(3\bar m+1)<N$. Scanning $X$ costs $O(h(X)/k)$ and touches at most $h(X)/\mu_*$ marked~arcs.

\Needspace{10\baselineskip}
\subsection{Bounded-step searches}
For a root $r$, let $d_i^+(v)$ and $d_i^-(v)$ be the minimum costs of walks from $r$ to $v$ and from $v$ to $r$, respectively, with at most $i$ steps. In either orientation column zero is the closure on $P$ from $r$. For each subsequent column relax all marked arcs once from the preceding labels, keeping the old labels as additional offers. Close these offers on $P$. Splitting a walk at its last step proves the recurrence. Store the closure forests and the pointers to the preceding~column.

The ordinary graph stays fixed across columns. By Lemma~\ref{rs:batch}, $t$ adaptive columns on a graph of size $S$ cost $O(S(L+t))$ in~expectation.

\Needspace{10\baselineskip}
\subsection{Approximate prices}
\begin{lemma}[Mixed constraints]\label{ra:mixed}
Let a graph of size $S$ have costs $x$ and a known potential feasible outside a designated set $I$. Fix $\theta>0$, $D=R\theta$ with $R\ge1$ a power of two bounded by $L^{O(1)}$. One can return a negative cycle, a walk of cost below $-D$, or
the zero-source distances $q\in[-D,0]^V$ for $x+\theta\ind_I$
with realizing paths. Each certificate ends the whole computation. For adaptive
calls of sizes $S\le S_*$ the total time~is
\[
              O\left(L\sum S+S_*L^2\ell^4\right)
\]
in expectation and with high probability, including all calls
in discarded~attempts.
\end{lemma}
\begin{proof}

Close zero entries off $I$ using the given potential. If a distance
$g_v$ is below $-D$, return its path. Put $y=x+\nabla g\ge0$ off $I$.
If $y_e<-D$ prepend the path to its tail by~\eqref{eq:prefix}.
Temporarily drop arcs with $y_e>D$. For $\Delta=\theta/\roundup{64(S+1)}$~put
\[
 z=\Delta\lfloor y/\Delta\rfloor+(\theta/4)\ind_I,\qquad
 z'=z-(\theta/16)\ind_I .
\]
A negative simple cycle or a simple path below $-D$ in $z'$
uses a designated arc. Its margin $3\theta/16>S\Delta$ covers
rounding, so the same strict inequality holds in $y$.
Cycles transfer to $x$ and paths lift by~\eqref{eq:prefix}.

\hd{Two ways to obtain a price}
Let $P$ be the assertion that $z$ admits a feasible price in
$[-D,0]^V$. It need not be tested. At each trial, independently
choose the deterministic procedure below with probability $1/h$,
where $h=\roundup{\ell^4}$. Otherwise apply Lemma~\ref{rp:span}
to $z$ with unit $\theta$ and span bound $D$, allowing four
times its promised mean time. Check the box and feasibility for
$z+(\theta/2)\ind_I$. Repeat on failure. On the grid $\Delta$
the magnitudes are polynomial and $D/\theta=L^{O(1)}$.
Under $P$ the returned distances lie in the box by telescoping,
so the randomized procedure passes with probability at least $3/4$.

\hd{Fallback}
Start on $z'\ge-D\ind_I$ at $W=D$ in units of $\Delta$.
Use Lemma~\ref{ra:half} on the current reduced costs with
$d_0=D$, adding the distances to the price and halving $W$
until $W=\theta/16$. The price has realizing prefixes in $z'$
by~\eqref{eq:prefix}. Prepend one to any low walk. A final
price below $-D$ at any vertex also supplies a low walk. Erase cycles
in $z'$ first, returning a negative one if found, then use
the rounding argument above. Otherwise the final price belongs
to the box and is feasible for $z$, proving $P$. Since
$D/W\le16R$, these $O(\ell)$ halvings and traceback cost
$O(SL\ell^4)$~altogether.

Every accepted price $f$ is feasible for $y+\theta\ind_I$ since
$z+(\theta/2)\ind_I\le y+\theta\ind_I$ and the box covers dropped arcs.
Use $g+f$ to close zero entries for $x+\theta\ind_I$. Return the
distances or a path below $-D$, which remains low on removal of
the surcharge. Whenever the computation continues it returns the
exact zero-source vector for $x+\theta\ind_I$, independent of
the trials. The two real closures and conversion by bounded
comparisons cost $O(SL)$.

\hd{Cost}
For each trial put $s=S/S_*$. Take $X=s$ on the deterministic
choice and $X=s/h$ otherwise. Take $Y=1$ on a certificate ending
the computation, $Y=s/h$ on any returned price and $Y=0$ on a retry.
Conditionally $\E X\le2s/h$. Under $P$ the trial returns an answer
with probability at least $3/4$. Otherwise the deterministic choice
must give a certificate. Thus $\E Y\ge \E X/4$ in either case.
The cost is $O(S_*Lh X)$ and $\sum Y\le1+\sum S/(S_*h)$,
counting each call once. Lemma~\ref{ra:retry} with $t=O(L)$
gives the stated~bound.
\end{proof}

\Needspace{12\baselineskip}
\section{A tree of round trips}\label{ra:tree}
The first pass assigns a scale to each pair of vertices. Along a cheap target walk, every pair must have a small scale. The tree must also supply actual walks that certify these~scales.

Put $\Lambda=\roundup L$, $H=32\Lambda^{24}$ and $J=8H$. We omit only marked arcs and call the endpoints of surviving marked arcs \emph{terminals}. A \emph{target} is a nonempty closed walk visiting a terminal, avoiding omissions and taking at most $2H+1$ steps. This includes walks with no~steps.

\begin{proposition}\label{ra:treegoal}
The first pass either finds a negative cycle or omits at most $k/8$ arcs and builds a tree on the vertices and their copies. Each edge represents two opposite walks of nonnegative combined cost bounded by its scale. Along any tree path their total cost is at most $B_0=\roundup{16(L+1)}$ times the maximum scale $d_T(u,v)$. Every target $Q$~satisfies
\[
 z=w(Q)\ge0,\qquad d_T(u,v)\le B_1 z\quad (u,v\in Q)
 \tag{T}\label{ra:T}
\]
for a power of two $B_1=L^{O(1)}$. An attempt costs $O(\mu_*L^2)$, with the charging convention of Lemma~\ref{ra:mixed}, and succeeds with conditional probability at least $3/4$. Final expansion of a witness is charged~once.
\end{proposition}

\hd{Structure of a call}
Search from a sampled root in both directions. A thin boundary gives a cut and two calls at the same scale. If neither search finds a cut, the two root tables identify a large set $C_0$ with cheap round trips. Contract $C_0$ and process excursions through its exterior by Lemma~\ref{ra:outside}. The resulting round trips determine a smaller scale for the next call. The potential in~\eqref{ra:P} bounds the work when the scale decreases with little change in the vertex~set.

\Needspace{10\baselineskip}
\subsection{Scales and cuts}
Fix $C=512$, $\theta=1/C$ and a sufficiently large absolute
constant $c_b$. Put
\[
 b=\roundup{c_bCL},\qquad J_0=b\ell,\qquad
 \lambda_*=\frac{512J}{b},\qquad B_p=J^3 .
\]
Here $b=\Theta(L)$ is the step budget for excursions,
$J_0$ bounds the radii used in the growth estimate and
$\lambda_*$ allows for $O(J/b)$ excursions.
In particular $b=o(J_0)$ and $J_0=o(J)$.

A main call on $U$ uses all induced
arcs, including omissions. At scale $\beta>0$ put
$\sigma=\beta/(256J)$. We maintain a price $p$ and~lengths
\begin{equation}\label{eq:walktoll}
 l=w+\nabla p+(\beta+\sigma)\ind_K\ \ge\ \beta\ind_K .
\end{equation}
Initially take $B_*=\sum_e|w_e|$, $\beta=N^2 B_*$ and $p=0$.
Indeed $k>0$ and $\sigma\ge B_*$. We describe each price change
below. For a closed walk $Q$ of cost $z$ with $j$~steps,
\[
 l(Q)=z+j(\beta+\sigma),\qquad
 j+z^+/\beta\le l(Q)/\beta\le j+z^+/\beta+j/(256J),
 \qquad z^+=\max(0,z).
\]
In particular if $j\le20J$ and $z<\beta/4$, the total excess
over the step tolls $j\beta$ is less than $\beta/2$. Each marked
arc and each intervening ordinary portion then has length less
than $3\beta/2$. For a walk without steps the same holds for the
whole~walk.

\hd{The layer test}
For a root $r$ consider the forward and reverse balls $B_j$ of radius $j\beta$ in $l$. In each direction test $j=2,6,10,\ldots$, with $B^-=B_{j-2}$, $B^+=B_{j+2}$ and $W=h(U)$. Stop that direction when $h(B^+)>(1-\theta)W$. Until then use the first cut~satisfying
\[
 h(B^+\setminus B^-)\le \frac{u(1+\lceil\log(W/u)\rceil)}{CL},\qquad
 u=\min\{h(B^+),W-h(B^-)\}.
 \tag{C}\label{ra:cut}
\]
Separate $B_j$ and its complement, retaining the old lengths on both. Omit all marked arcs incident to the layer $B^+\setminus B^-$, including arcs to other blocks. The layer mass is at most $16W\mathcal H(h(B_j)/W)/(CL)$, where $\mathcal H(x)=-x\log x-(1-x)\log(1-x)$. Indeed the two masses in the minimum each lose at most half to the layer, since $W<N$. Use the smaller remaining mass and $\mathcal H(x)\ge \min(x,1-x)\log(1/\min(x,1-x))$.

No target walk of cost below $\beta/4$ is split. Once it touches $B_j$, follow it to its next marked endpoint, using a surviving terminal as a breakpoint on a zero-step walk. That endpoint is in $B^+$, hence in $B^-$. Each following portion stays inside $B_j$ and ends in $B^-$. This proves the claim in either~orientation.

\hd{Testing small balls}
At creation of the lengths store the integers
$\lceil N^2 l_e/\beta\rceil$ capped at $N^3$, by bounded
comparisons in $O(L)$ time per arc. For any dyadic budget $Q$
used below, $2Q$ divides $N^2$. Hence a single ceiling division
gives $\lceil2Q l_e/\beta\rceil$ exactly up to the cap, which
lies beyond every tested radius. These codes pass unchanged
through cuts at the same~scale.

In the preliminary searches stop just before scanning a row that would bring settled $h$-mass to $\theta W$, checking all earlier complete radii. Use the doubling rule of Lemma~\ref{rs:cover}. Start $Q=1$ and use integer lengths $\lceil2Q l_e/\beta\rceil$, comparing to radii $2Qi$ for indices $i=j-2,j,j+2$. Before scanning past $\mu$-mass $Q$, double $Q$ and restart at the same test $j$. Otherwise keep advancing one search. Use these three rounded balls for both the test and any resulting~cut.

In a completed test each rounded ball of index $i$ lies in the true $B_i$ and contains the true ball of radius $(i-1/2)\beta$. Indeed up to a first exit a simple path has at most $Q$ arcs, so rounding adds at most $\beta/2$. The layer proof still works since each short portion costs less than $3\beta/2$ in length by the scale bounds. Simplify up to a first exit even if the portion repeats. Normalized lengths never increase on doubling, so each new inner ball contains the last completed outer~ball.

With no preliminary cut, perform the full tests on true lengths only at outer masses at least $\theta W$. Every smaller true outer ball already had a completed rounded test, since rounding only shrinks balls. At the change to true lengths the inner ball again contains the preceding rounded outer~ball.

\hd{Growth between cuts}
Let $R_\pm$ be the first multiples of four where the true masses exceed $(1-\theta)W$, including zero. For the growth estimate use rounded tests until the true outer mass reaches $\theta W$, then switch to true tests. Before half mass each failed test decreases $1+\log(W/h(B^+))$ across outer boundaries by a factor at least $1+1/(CL)$, since $\log(h(B^+)/h(B^-))\ge h(B^+\setminus B^-)/h(B^+)$.

After half mass the analogous complement quantity increases by at least that factor. There is at most one crossing of half mass. Thus $O(CL\ell)$
indices suffice, so $R_\pm\le J_0$ for our choice of $c_b$.
Between masses $\theta W$ and $(1-\theta)W$ the two logarithmic
quantities are bounded, giving $O(CL)$ indices even for tests
confined to this~range.

We also need the lower tails of the root distances to bound the cost of the root tables. For a point sampled by mass let $D_\pm$ be its true directed distances divided by $\beta$. For absolute $c_1,c_2$ and $e=c_1CL$,
\[
 \Pr(D_\pm<R_\pm-e)\le\theta,\qquad
 \Pr(D_\pm<R_\pm-e-x)\le\exp(-x/(c_2CL)),\quad x\ge0 .
\]
Indeed take $e$ to exceed the intermediate range by at least eight indices. Before it, stepping backwards four indices retains at most $1-1/(CL)$ of the tested mass. A shift of one more index covers the rounding~error.

\Needspace{10\baselineskip}
\subsection{The two root tables}
If neither direction cuts, compute columns through $R_\pm+4b$ in each direction. Group indices $j$ by the leading bit of $\mu(B_j)$. Use the group's last ball throughout, extending previous labels by infinity. Column $j$ realizes walks of at most $j$ steps and costs no more than any corresponding walk of $l$-length at most $j\beta$. Indeed the walk stays in $B_j$ and its prefix before the last step has length at most $(j-1)\beta$. The empty root offer handles zero~steps.

Group masses sum geometrically to $O(\mu(U))$, each within twice any constituent mass. Summing the lower tails gives $\sum_j h(B_j)=O(Wb)$ including the final $4b$ columns. By Lemma~\ref{rs:batch} the conditional expected cost is $O(\mu(U)L+(W/k)b)$. Use settlement prefixes and store finite entries with path~references.

\hd{Choosing the set to contract}
Each column retains the preceding offers, so the last labels are the smallest. Denote them by $A_v,D_v$ in the two directions and put $M_v=A_v+D_v$. A negative sum gives a witness. The root has both labels zero, since each admits the empty walk. Let $M$ be the first value where the cumulative mass of $M_v$ reaches $(1-10\theta)W$. The two final balls intersect in mass at least $(1-2\theta)W$. Apply~\eqref{eq:walktoll} to a pair of shortest paths in these balls to~obtain
\[
 0\le M\le (R_++R_-)\beta,\qquad C_0=\{v:M_v\le M\},\qquad h(U\setminus C_0)\le10\theta W.
\]
Start from the values $A_x$ on $C_0$ and infinity elsewhere. Close on $P$, then perform $b$ steps on the full induced graph. A final label at $y\in C_0$ plus $D_y$ below zero gives a witness. Otherwise every $x$--$y$ walk $P'$ between points of $C_0$ with at most $b$ steps~satisfies
\[
 \omega(P')=A_x+w(P')-A_y\ge-M.
 \tag{E}\label{ra:exc}
\]

\hd{Contraction}
Contract $C_0$ to a vertex $o$ of zero mass representing $r$. Keep arcs outside $C_0$. Discard internal arcs and replace crossing arcs $xv,vx$ with $x\in C_0$ by $ov,vo$ of costs $A_x+w_{xv},w_{vx}+D_x$, respectively. Retain the original step counts and identifiers. An arc incident to $o$ can now be negative even at zero steps. Its saved path expands it to the original graph. We call a pair of realized walks from the root to $v$ and back a \emph{star edge} at $v$, of length their combined weight. Always test negative lengths~immediately.

\Needspace{10\baselineskip}
\subsection{Recursion outside the contracted set}
The exterior recursion releases blocks that can be processed separately. Its threshold $T$ protects cheap walks through the contracted root. For a split walk through the root we reserve half the threshold to pay for the return in a projected~excursion.

\Needspace{4\baselineskip}
\begin{lemma}[Exterior recursion]\label{ra:outside}
In a contracted graph on $o$ and $E'$ of nonroot mass $m'=h(E')$, given $T\ge0$, we can report a negative cycle or partition it into a retained block containing $o$ and a list of released blocks. Each block has a common upper bound on its star lengths, $8T$ on the retained block and possibly infinite on a released block. Consider a closed walk of at most $20J$ steps avoiding all omissions, with cost $z$. At zero steps require that it meet $o$ or a surviving~terminal.
\begin{enumerate}
\item If it meets $o$ and $z\le T$, it stays in the retained block and $z\ge-T/\lambda_*$.
\item If split, it has $z>0$, $z\ge T/(1024J)$, and every block it meets has bound at most $B_p s$, where $s=z-(T/2)\ind_{\{o\text{ on the walk}\}}$.
\end{enumerate}
One call excluding children charges $O(m'b/k)$ expected time and omits $O(m'/(b\mu_*))$ arcs. For final released masses $m_i$, the sum of all nonroot entrance masses is $O(m'+\sum_i m_i\log(m'/m_i))$.
\end{lemma}
\begin{proof}
Skip empty nonroot sets. Compute minimum step counts from and to $o$. In each direction choose a level in $[b/2,b-1]$ of least mass, omit marked arcs incident to that level, and intersect the two closed balls, obtaining $X$. Release the rest as one block with infinite bound. A walk leaving either ball must use a marked arc from its last level in the corresponding orientation. Thus no relevant walk is split. Stop if $X=\{o\}$.

On the entrance graph compute forward and reverse labels $A_v,D_v$ for at most $b$ steps, with no internal visit to $o$. Initialize from the arcs of $o$ at the appropriate columns and continue on $E'$ alone. Use $A_o=D_o=0$. On $X$ the sums $M_v=A_v+D_v$ are finite. Test them for negativity. Now $A$ is feasible on zero-step arcs of $X$, including $vo$ since $A_v+w_{vo}\ge M_v$. Any return to $o$ within the step budget can be removed without increasing cost, by the same test at an internal vertex. Thus the labels bound from below the costs of all corresponding walks in $X$.

\hd{The upper recursion}
Take a weighted median $M$ of $M_v$ on $X\setminus\{o\}$ and~put
\[
        Y=\{v\in X:M_v\le M\},\qquad E''=X\setminus Y,\qquad
        T'=\max\{4T,\lambda_*M\}.
\]
The strict upper and lower sides each have mass at most $m'/2$.
Obtain \eqref{ra:exc} on $Y$ by the same $b$-step test, reweighting
zero-step searches by $A$. Contract $Y$ and recurse on $E''$ and
the contracted root at threshold $T'$.

Pass the released blocks to the output unchanged. Let $V'$ consist
of $Y$ and the retained nonroot vertices of this recursive call.
Every vertex in $V'$ has a star edge of length at most $8T'$. Keep this bound on any block subsequently released inside $V'$ by choosing, at each vertex, the cheaper round trip and retaining both of its~paths.

\hd{Excursions}
If a walk in $X$ meets $Y$, decompose it into internal arcs of $Y$ and excursions through $E''$. Each excursion $P'$ from $x$ to $y$ induces a closed walk at the
contracted root with~weight
\[
          z_{P'}=\omega(P')+M_y\ge-T'/\lambda_*
\]
by induction. Fix one excursion and read the remaining units
in cyclic order starting just after it. Isolate each excursion
using more than $b$ steps and greedily pack consecutive remaining
units into pieces of at most $b$ steps. Any two adjacent pieces,
including isolated excursions, together use more than $b$ steps.
There are therefore at most $1+40J/b$ pieces, independently of
the number of zero-step~arcs.

By \eqref{ra:exc} each packed piece has $\omega$-cost at least
$-M$, and each isolated excursion has $\omega$-cost at least
$-M-T'/\lambda_*$. The $\omega$-costs telescope to $z$.
Since $M\le T'/\lambda_*$ and $\lambda_*=512J/b$, we~get
\[
 z_{P'}\le z+(2+40J/b)(M+T'/\lambda_*)\le z+T'/4.
 \tag{X}\label{ra:X}
\]
If the walk leaves $V'$, some $z_{P'}>T'$, so $z>3T'/4$. Hence $s>5T'/8$ since $T'\ge4T$. By~\eqref{ra:X},
$z_{P'}-T'/2\le z-T'/4\le s$ for every excursion.
Induction bounds the released blocks by $B_p s$, and the rest
have bound $8T'<16s$. If the walk lies wholly in $E''$, a split already made there retains its guarantees, since its retained block had bound $8T'$ and this bound is preserved on subsets. Otherwise it lies in a released block or within $V'$. In particular any walk meeting $o$ with $z\le T$ remains in $V'$.

\hd{Changing the price}
Use the stored pairs of paths of costs $a_v,c_v$ with
$0\le a_v+c_v\le A_*$, taking the empty pair at the root.
Put $x=w+\nabla a$. A feasible price off the marked set for $x$
is $A-a$ here and $-a$ in a main call. For every walk $Q:u\to v$,
\begin{equation}\label{eq:pairclose}
                  a_u+w(Q)+c_v=x(Q)+a_v+c_v .
\end{equation}
Thus any walk below $-A_*$ closes negatively, even when the two
stored paths leave the current vertex set. At $T'=0$ take $A_*=0$.
Test $x\ge0$ directly. A violating arc gives a certificate.
Otherwise retain $V'$ with price $a$ and its original~pairs.

At a new scale $\beta_0>0$ apply Lemma~\ref{ra:mixed} to $x$
on the current arcs with precision $\sigma=\beta_0/(256J)$
and range $A_*$. The ratio $A_*/\sigma$ is a power of two of
size $L^{O(1)}$. On a distance return $q$, take $p=a+q$ and
use~\eqref{eq:walktoll} at $\beta_0$.

For $T'>0$, measure distances from and to $o$ in the new lengths, in units of the new scale $\beta_0$. In each direction choose an integer radius $i$ in the range below minimizing the mass in $(i-2,i+2]$. Omit marked incidences of both layers. The proof after \eqref{ra:cut} applies also to these balls. A zero-step walk through $o$ of cost below $\beta_0/4$ stays inside both by its total~length.

\hd{The lower recursion}
If $M>JT$, set $\beta_0=M/(128b)$ and $A_*=8\lambda_*M$. Take radii in $[b/2,b-1]$. In the intersection $V''$, two simple shortest paths give a round trip costing at most $2b\beta_0<M$ with at most $b$ steps in each direction. Comparison with the entrance labels gives $M_v<M$, hence $h(V'')\le m'/2$ with root mass zero. Release $V'\setminus V''$ and recurse on the original induced graph of $V''$ with threshold $T$. A walk split here has $z\ge M/(512b)>T$ since $J/b\to\infty$. Thus $8T'=8\lambda_*M\le B_p z/2$ for large $L$, which suffices since $s\ge z/2$.

\hd{Stopping at the current threshold}
In the remaining case $M\le JT$ and $T>0$. Set $A_*=8\lambda_*JT$, $\beta_0=T/(256J)$ and take radii in $[320J,384J]$. Retain the intersection, releasing the rest as one block. The new simple round trips cost at most $768J\beta_0=3T$. A walk through $o$ of cost $z\le T$ has length at most $T+20J(\beta_0+\sigma)<320J\beta_0$ and $z\ge-20J\sigma\ge-T/\lambda_*$. The last inequality follows from $\lambda_*/J=O(1/b)$. A split requires $z\ge T/(1024J)$ and, through $o$, also $z>T$. Thus $s\ge z/2$ on a split. Since $\lambda_*/J=O(1/b)$,
$8T'\le8\lambda_*JT=o(J^2T)$ whereas
$B_p s\gtrsim J^2T$.

\hd{Work}
Each original arc appears at most once and every root arc can be scanned at its nonroot end. A level belongs to at most five test layers. Enumerate nonempty layer events by sorting the distance indices, using an empty layer if available. This avoids scanning a range of order $J$. Choosing a minimum loses $O(m'/(b\mu_*))$ marked arcs. Use real nonnegative searches and binary search among dyadic
multiples of the scale to find the indices, at cost $O(L)$ per
vertex. A constant number of price changes and $O(b)$ columns on fixed graphs by Lemma~\ref{rs:batch} cost $O((m'/k)(L+b))$ in conditional~expectation.

The total entrance mass is at most $2m'+4\sum_i m_i(1+\log(m'/m_i))$. Indeed for the upper child alone, of mass $m_H\le m'/2$, use $m'+2m_H\le2m'$. If a lower child occurs, use the same inequality for it. Every released upper block gains at least four times its mass in the logarithmic terms. Every retained upper vertex has $M_v>M$, so it is in the newly released $V'\setminus V''$. The new linear term for this block pays at least four times that retained mass. Together they cover $2m_H$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Changing scale in the main call}
Apply Lemma~\ref{ra:outside} to the contracted graph on
$\{o\}\cup(U\setminus C_0)$ with $T=\lambda_* M$. Return each released block separately to the main procedure at the old scale. Let $F_0$ be their union and $S=U\setminus F_0$. Throughout $S$ we have star edges of length at most $8\lambda_*M$, using the original table pairs on $C_0$.

For a target walk wholly outside $C_0$ the lemma applies directly. For one meeting $C_0$ use the proof of \eqref{ra:X} with $T$ in place of $T'$ and \eqref{ra:exc} on $C_0$. If it meets a released block then $z>3T/4$ and each projected excursion costs at most $z+T/4$. Since $z_{P'}-T/2\le z$, the split bound of the lemma gives $B_p z$ for every released block touched. The bound $8T$ on $S$ also~suffices.

At $M=0$ use the zero-range test of~\eqref{eq:pairclose} to finish $S$ with a feasible price and zero-length star edges. Otherwise~set
\[
 \beta'=M/(128J)\le\beta/32,\qquad A_*=8\lambda_*M .
\]
Change the price on $S$ at $\beta'$ as in Lemma~\ref{ra:outside}. If $h(F_0)\ge\theta W$, continue on $S$ with these lengths. For smaller $F_0$ perform an additional test before passing on the new~lengths.

\hd{Two quantiles}
Keep the old columns $A^*,D^*$ at indices $R_\pm+3b/2$.
For the new price $p'$ let $t_+,t_-$ be the lower quantiles~of
\[
                      A_v^*-p'_v,\qquad D_v^*+p'_v
\]
on $C_0$ at mass $\theta h(S)$, respectively. Each threshold is
finite since the corresponding old ball at $R_\pm$ meets $C_0$
in mass at least $(1-11\theta)W$. Start each search at zero on
its lower set, including ties, and infinity~elsewhere.

On $S$ use the new lengths and test~\eqref{ra:cut} through
index $b$ when $\theta h(S)\le h(B^+)\le(1-\theta)h(S)$.
Extending a path from any source proves the same preservation
of short walks. Recurse with the new lengths on both sides of
a successful cut, or on all of $S$ otherwise. In the latter
case both balls exceed $(1-\theta)h(S)$ by index $b/4$, by the
intermediate growth estimate for sufficiently large $c_b$.

\Needspace{10\baselineskip}
\subsection{Progress without a substantial split}
When almost all mass stays in one block, we measure progress by the radius needed to reach a given mass from the old root and back. We then average over the choice of~root.

For $q>0$ let $d_q(r,v)$ be the minimum of $j(Q)+w(Q)^+/q$ over pairs of opposite simple paths between $r,v$ in $U$, capped at $20J_0$. Include omitted arcs and use the cap for missing pairs. Define
\[
 F_q(t)=\frac{h\{v:d_q(r,v)\le t\}}W,\qquad
 \Phi_q(U,r)=\min_{0\le t\le20J_0}\{t+b\log(1/F_q(t))\}.
\]
Ignore empty balls. Smaller $q$ can only increase $\Phi$. Restricting to $r\in U'\subseteq U$ increases ball fractions by at most $W/h(U')$, so
\[
 0\le\Phi_q\le20J_0,\qquad
 \Phi_q(U',r)\ge\Phi_q(U,r)-b\log(W/h(U')).
 \tag{P}\label{ra:P}
\]
When the additional test finds no cut we claim, on the old~domain,
\[
 \Phi_{\beta'}(U,r)-\Phi_\beta(U,r)\ge b .
 \tag{G}\label{ra:G}
\]
\hd{Consequences of a small gain}
Put $R=R_++R_-$. By~\eqref{eq:walktoll} applied to the minimizing~pairs,
\[
 0\le\min\{20J_0,D_++D_-\}-d_\beta(r,v)\le20J_0/(256J).
\]
Indeed a pair improving the cap uses at most $20J_0$ steps. Thus the intersection of mass at least $(1-2\theta)W$ gives $\Phi_\beta\le R+b\log(1/(1-2\theta))+o(b)$. The two lower tails give, for $u=F_{\beta'}(t)>0$,
\[
 t\ge R-2e-o(L)-2c_2CL\ln(2/u).
\]
Indeed $d_{\beta'}\ge d_\beta$, and one directed distance must account for half a deficit. Choose $c_b$ so that $e,c_2CL\le b/100$. Then $\Phi_\beta<R+b/4$. If $u\le4\theta$, then
\[
   t+b\log(1/u)\ge R-b/20+(b/2)\log(1/u)>R+2b .
\]
Failure of~\eqref{ra:G} therefore implies $F_{\beta'}(R+5b/4)>4\theta$.

\hd{Bounding the two quantiles}
From this last ball discard the two tails $D_\pm<R_\pm-e$.
More than $2\theta W$ mass remains. On each realizing pair $Q$ of cost $z$ and $j$~steps,
\[
 R-2e\le l(Q)/\beta\le j+z^+/\beta+o(b),\qquad
 j+z^+/\beta'\le R+5b/4 .
\]
Since $\beta'/\beta\le1/32$, subtraction gives $z^+<2b\beta'$.
Each old directed length in units of $\beta$ is at most
$R_\pm+5b/4+e+o(b)<R_\pm+3b/2$ by the opposite lower bound.
Thus
\[
             0\le M_v\le A_v^*+D_v^*\le z<2b\beta'<M .
\]
All these vertices belong to $C_0$. The two strict lower tails
of the quantiles together have mass less than $2\theta h(S)$.
At a remaining vertex add the two inequalities to obtain
$t_++t_-<2b\beta'$.

\hd{Contradiction at the old quantile}
The set $\{y:M_y\ge M\}$ has mass at least $10\theta W$.
Removing $F_0$, both new ball exceptions at $b/4$ and both old
tails costs at most $5\theta W$. Choose a remaining $y$.
Let $Q:u\to y\to v$ join the two new paths between sources.
With the old column witnesses it forms a round trip in $U$ of
at most $R+3b+b/2$ steps. Dropping the new tolls bounds its cost~by
\[
 A_u^*+w(Q)+D_v^*\le (A_u^*-p'_u)+(D_v^*+p'_v)+b\beta'/2
 \le t_++t_-+b\beta'/2<M .
\]
By~\eqref{eq:walktoll} its old length in units of $\beta$ is at~most
\[
                 R+7b/2+(5b/2)/32+o(b)<R+15b/4 .
\]
Subtract the opposite lower bound. Both lengths lie within the
old limits $R_\pm+4b$, forcing $M_y<M$. This proves~\eqref{ra:G}.

\Needspace{10\baselineskip}
\subsection{Sampling and total mass}
Stop directly if $W\le kL$. Then $|U|\le L$. For each start, compute shortest walks up to $|U|$ arcs by successive snapshot relaxations. A negative diagonal certifies a negative cycle. Otherwise store the shortest round trip for each mutually reachable pair, breaking ties by fewer arcs. Such leaves are disjoint and cost $O(\mu_* L^2)$ altogether. Singletons can always~stop.

\hd{Sampling small balls}
Interleave preliminary searches in both directions from $8L$ independent mass samples, taking the first cut. If all pass (event $F$), use the first~root.

At guess $Q$ use $O(Q)$ groups of polylogarithmic width through $J_0$ with constant-height bitmaps as in Lemma~\ref{rs:cover}. Monotone scanning costs $O(Q)$ since each failed test adds a vertex. The last $Q$ is at most twice the outer $\mu$-mass on success, since the preceding doubling was forced inside this ball. For cut $T_s=B_j$, $h(B^+)\le2h(T_s)$ gives interleaved work $O(Lh(T_s)/k)$, or $O(LW/k)$ without a~cut.

Selected masses total $O(h(V)L)$ by constant shrinkage. After a preliminary cut delete the selected leaves from the
balanced mass tree, retaining the rest for the complementary call.
Build a new tree on the selected side. At a full call rebuild
for the children. This costs $O(L)$ per affected point and
expected $O(L)$ per draw. Fewer than $n_0$ cuts cost $O(\mu_*L^2)$ in expectation. Full calls pay $O(LW/k)$ each since $W>kL$.

\hd{Averaging over roots}
The next estimate also counts visits to a fixed vertex in
Section~\ref{rb:mass}. Write $H_*=h(V)$. Children are disjoint,
active masses at least $w_0$ and scales nonincreasing.
A score $0\le f_q(U,v)\le R$ increases weakly as $q$ decreases
and loses at most $\log(W/h(Y))$ on restriction to $Y\subset U$.
On progress the root gains at least $1/2$ on the old domain
at a new scale $q'$. Children inheriting $q'$ then cover
all but at most $\theta W$ of the~mass.

\begin{lemma}[Changing roots]\label{ra:couple}
Let $I$ indicate a call to be counted. For each $v\in U$ let $t$
be its active child fraction, zero on exit. Suppose conditionally
on entrance that either $\E(1-t)\gtrsim\theta\E I$ or there is an
event of probability $\gtrsim\E I$ on which the root has the mass
law on a set of mass at least $32\theta W$ and progress has
conditional probability at least $1/2$.
Write $D=1+\log(H_*/w_0)$. Expected counted mass is
$O(H_*(R+D)/\theta)$. For $R=O(1)$ a fixed point sees
$O((D+s)/\theta)$ counted visits except with probability $\exp(-s)$.
\end{lemma}
\begin{proof}
On progress~put
\[
 g=\left(W^{-1}\sum_{v\in U}h(v)\min\{1,f_{q'}(U,v)-f_q(U,v)\}
       -\theta\right)_+,
\]
and otherwise put $g=0$. In the second case draw two independent
outcomes conditional on the event. With probability at least $1/8$
both progress and the first new scale is at most the second.
The second root then gains at least $1/2$ at the first scale.
Integrating over its marginal law gives mean $g$ on the event
at least $32\theta/16-\theta=\theta$. Thus
$\E(1-t+g)\gtrsim\theta\E I$ in both~cases.

Along a point's chain $\sum(1-t)\le D$.
Also $\sum_U Wg\le H_*(R+D)$ by summing gains along all chains,
since restrictions lose at most their logarithmic mass drops and
the subtraction covers points missing the new scale.
Weighting by $h(v)$ and summing proves the first bound.
For a fixed point follow the mean score of its current~block.

On a transition with $t>0$ this mean rises by at least
$g-R(1-t)-\log(1/t)$ when the point inherits the new scale,
by dropping the other points and restricting.
If it misses the scale then $t\le\theta$, so replacing $R$ by
$R+2$ in the loss suffices. Thus $\sum g=O(D)$ for bounded $R$,
including the exit. Apply Lemma~\ref{ra:retry} to $I,(1-t+g)/2$.
\end{proof}

Here count full calls, with $f_q=\Phi_q/b$, $R=20J_0/b$ and $w_0=1$.
If fewer than half the roots pass then $\E I\le2^{-8L}$,
whereas a preliminary cut gives $1-t\ge1/W$ and $W<N$.
Otherwise on a full call the first root has the mass law on the
passing set. A finish, release of at least $\theta W$ or intermediate
cut gives $1-t=\Omega(\theta)$ since the exterior has mass at most
$10\theta W$. All remaining outcomes give~\eqref{ra:G}.
The lemma yields expected full mass $O(h(V)L)$.
Proper splits and this finite expectation give almost sure~termination.

\hd{Budgets and omissions}
Cap full-call mass at $C_4h(V)L$ for large constant $C_4$, losing probability at most $1/8$. Initial outside masses total at most $10\theta C_4h(V)L$. Each released block becomes a distinct main child, so the logarithmic charges in Lemma~\ref{ra:outside} telescope to at most $h(V)L$ using main parent-to-child ratios. An interrupted last recursion also fits by disjoint halving. Thus total outside entrance mass is $O(h(V)L)$ independently of $c_b$. Outside omissions cost $O(kL/b)\le k/C$ and main layers cost $16h(V)/(C\mu_*)=48k/C$ by \eqref{ra:cut}, together below $k/8$.

Excluding the exterior recursion, a full call has conditional expected cost $O((W/k)b)$ including root tables, closure, sorting, price changes, length codes and ball tests by distance
events. Putting the two saved columns over the denominator
of $p'$ and sorting costs $O(|S|L)$. Total expected cost is $O(\mu_*L^2)$ per attempt. Stop at a large constant multiple of this bound. Markov's inequality bounds the additional failure probability by $1/8$. Reset touched records~only.

\Needspace{10\baselineskip}
\subsection{Assembling the tree and expanding witnesses}
\begin{proof}[Proof of Proposition~\ref{ra:treegoal}]
Each block inherits an anchor copy $s'$ and star edges of length at most $A_0$. Initialize the anchor at a copy of any vertex. On the strongly
connected input of Lemma~\ref{lem:size} take an out-tree and an
in-tree at this vertex, by two traversals. Their paths give every
initial star~edge.

Test their sums for negativity, keeping
$A_0=2B_*$ otherwise. The trees can be fixed before the rounds,
since reweighting changes a path cost only by the endpoint prices.
Use these paths also in both dense implementations. Calls on a
general explicit graph first separate strong components as in
Section~\ref{sec:allvalues}. Old-scale cuts preserve these data. After outside recursion the released blocks and $S$ share root $r$ with individual bounds $W_i$, $W_S=8\lambda_*M$. Blocks with $2W_i>A_0$ keep their data. The others share a fresh anchor copy of $r$ attached to $s'$ by its inherited edge at scale $A_0$, and take bound $W_i$.

Each change halves the bound and $A_0=O(J\lambda_*\beta)$ persists since in $S$ the new bound is at most $16\lambda_*M$ at scale $M/(128J)$. At singletons or $M=0$ attach originals directly at the inherited bound. In small leaves build a minimum spanning tree on anchor and originals using inherited edges and finite round trips at actual lengths. Each direct edge bounds the path maximum since replacing a heavier edge would improve the~tree.

\hd{Verification of the tree bound}
Follow a target $Q$ of cost $z$ down the recursion. For $z\ge\beta/4$ the current bound controls descendant scales. Otherwise old cuts preserve it. At an outside split all touched bounds are at most $B_pz$. If any kept its anchor then $A_0<2B_pz$, else measure from their shared new anchor. Inside $S$ repeat the argument at $\beta'$ before cutting. For $M=0$ feasibility gives $z\ge0$ and scale zero. In small leaves each pair on the walk has round trip at most $z$. This proves \eqref{ra:T} with a sufficiently large power $B_1=O(B_p+J\lambda_*)$ of two. Halving and at most $L$ leaf edges per side give the sum~bound.

Each full call has $W>kL$, so the mass cap gives $O(\mu_*)$ tree vertices. Directed root sums and binary ancestors give both path costs in $O(L)$ time. Tables and scale comparisons by doubling fit the~budget.

\hd{Expansion}
A new root arc inherits or extends one prior root arc by a path avoiding internal root visits and one original arc. Each outside level therefore adds $O((|E'|+1)b)$ occurrences per expanded arc after $O((|U|+1)J_0)$ initially. Lower recursion restarts on the old induced graph. Returned stars use entrance paths or simple ball paths without internal root visits. For a low walk erase cycles first, keeping a negative one if present.
The remaining path in~\eqref{eq:pairclose} uses two stored paths. In a closed
walk through the root keep a negative segment between consecutive
visits before expanding the incident arcs.
An initial star path has at most $n_0-1$~arcs.

Each simple tree path uses at most two edges per main star since they share an anchor. Expanding constantly many paths once thus costs $O(\mu_*J_0L+\mu_*bL+n_0L)=O(\mu_*L^2\ell)$. Rebuild reweighted labels along realizing paths before each column. Upper recursion multiplies $T$ by four at most $O(L)$ times between path-sum resets. Other scales use polynomial dyadic factors. On a price return rebuild $p(v)=a_u+w(Q)+\sigma j(Q)$
along the final closure forest of Lemma~\ref{ra:mixed}, where
$Q$ starts at $u$. Cuts at the same scale inherit these prices
and the ceiling codes. Hence expansions remain~polynomial.
\end{proof}

\Needspace{12\baselineskip}
\section{Local prices and exact constraints}\label{ra:pass2}
The second pass solves disjoint subproblems determined by the
tree scales. The exterior solution controls the deficit of arcs
entering the center. An ordered cover combines the local prices,
and a periodic adjustment absorbs the error on long~paths.

\Needspace{10\baselineskip}
\subsection{A periodic adjustment}
A short path can be followed in order through the cover.
Each time the order must restart, a disjoint portion of the
path has already cost more than $T$. We use $T$ as the period
of a contraction, recovering one surcharge per full~period.

\Needspace{4\baselineskip}
\begin{lemma}[Compressing terminal prices]\label{ra:period}
Suppose $h_P\ge0$, $h_K\ge-\theta$ and the endpoints of $K$ are
terminals. Put $T=b\theta$ for an integer $2\le b\le L^{O(1)}$.
Let terminal prices
$q$ of magnitude $L^{O(1)}\theta$ satisfy, for every marked arc or
ordinary walk $U$ from terminal $u$ to terminal $v$,
\[
 q(v)-q(u)\le h(U)+\theta\lfloor h(U)^+/T\rfloor .
 \tag{D}\label{ra:D}
\]
In $O(SL)$ time one can omit at most $2|K|/b$ marked arcs and make
all remaining constraints~exact.
\end{lemma}
\begin{proof}
Measure prices in units of $\theta$. For an integer residue $z\bmod b$,
write $x=z+jb+r$ with $0\le r<b$ and~set
\[
             F_z(x)=j(b-1)+(r-1)^+ .
\]
This nondecreasing contraction shortens each interval of length
$b$ by one. If $h(U)\ge0$, the allowed increment in units of
$\theta$ is $h(U)/\theta+\lfloor h(U)/T\rfloor$.
The map removes at least $\lfloor h(U)/T\rfloor$ from an
interval of this length. Thus $\theta F_z(q/\theta)$
satisfies the exact constraint by~monotonicity.

For $h(uv)<0$ it suffices to keep slope one on the last unit
ending at $q(u)/\theta$. Only $i-1,i$ modulo $b$ can interfere,
where $i=\lfloor q(u)/\theta\rfloor$. Choose a residue excluded
by the fewest arcs and omit those arcs. It suffices to count the first
$\min(b,2|K|+1)$ residues. The floors use bounded comparisons.
Close the new prices on $P$, initializing nonterminals at the
largest terminal price or zero if there are no terminals. The ordinary
walk constraints keep terminal prices~unchanged.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Choosing a central component}
For this pass keep the round weights $w$ and tree fixed. Use the~mass
\[
 m_v=\lceil h(v)/k\rceil,\qquad M(X)=\sum_{v\in X}m_v,\qquad M(V)\le4\mu_*.
\]
A call on $X$ solves $P[X]$ and surviving internal $K_X$, returning a feasible price and further omissions. Return zero for empty $K_X$. At the least threshold $a\ge0$ giving a tree component with half the $X$-mass, let $C_*$ be its intersection with $X$, $E'=X\setminus C_*$. Then $M(E')\le M(X)/2$. For $a>0$ any subset of $X$ meeting $C_*$ with all $d_T<a$ lies there and has less than half the~mass.

Merge tree edges once by scale. Common ancestors record $d_T$ and threshold components are leaf intervals. Sort $X$ by leaf order and merge adjacent leaves by $d_T$, finishing ties including zero. Binary ancestors and sorting cost $O(|V(T)|L)$ initially and $O(|X|L)$ per~call.

\hd{Disjoint children}
Solve $E'$ first. For $a>0$ also solve the nonempty intersections
of $C_*$ with tree components at $a/2$. These children are disjoint
and each has at most half the parent mass. Apply their omissions
before joining them. All recursive domains are fixed by the tree
and the masses, independently of the ordered covers~below.

\hd{Arcs entering the central component}
From $r\in C_*$ read tree costs $A_x,D_x$ to and from $x\in C_*$,
with $0\le A_x+D_x\le d_0=B_0a$. Set $p_*(x)=A_x$. Close on $E'$
using its solution from offers $A_x+w_{xv}$ and~fallback
\[
 4\left(\sum_{e\text{ in the call}}|w_e|+\sum_{x\in C_*}(|A_x|+|D_x|)\right)
\]
to obtain $p_*$ there. Then $g=w+\nabla p_*$ is nonnegative except on arcs $vy$ entering $C_*$. Any walk below $-d_0$ in $g$ must visit $C_*$. Trim its
nonnegative suffix after the last such visit $y$. If the starting
price is realized from a center, prepend that path from $r$
and append the return of cost $D_y$. The result costs less than
$-d_0+A_y+D_y\le0$.

For a fallback start drop the prefix through
the first central visit. Indeed its $g$-cost is nonnegative since
exterior cycles can be erased and the fallback covers the remaining
simple path, entering arc and endpoint price. The same argument
now applies from that first center. At $a=0$ simply test the entering
arcs for negativity in $g$. If all pass, $p_*$ is~feasible.

\Needspace{10\baselineskip}
\subsection{Solving the central region}\label{ra:central}
For $a>0$~set
\[
 T=\frac{a}{B_1H},\qquad \theta=\frac{T}{\Lambda^2},\qquad H_0=\frac H{32}.
\]
Apply Lemma~\ref{ra:mixed} to $g$ with designated set $K_X$, range $d_0$
and precision $\theta$. On $P$ the price $-p_*$ restores the original
round weights. A low walk gives the certificate above. Otherwise
\[
 w_1=w+\nabla p_1\ge-\theta\ind_{K_X},
 \qquad -d_0\le p_1-p_*\le0 .
\]
The difference $p_1-p_*$ has realizing prefixes in $g$.
Thus~\eqref{eq:prefix} lifts any $w_1$-walk below $-d_0$
at the same~threshold.

\hd{The ordered cover}
Give each marked arc a toll $T$ and use the lengths
$z=w_1^++T\ind_{K_X}$. The cover is an ordered family of sets of vertices with two~properties.
\begin{enumerate}
\item For any marked arc or simple ordinary path whose $w_1$-cost is at most $T$, the vertices admit a nondecreasing assignment to members.
\item Within a member, each ordered pair has a connecting walk of
$z$-length at most $8H_0T$ in the input to the~cover.
\end{enumerate}
For the uniform algorithm take $U=\roundup{|X|+1}$ and apply
Lemma~\ref{rs:cover} at scale $2U$ with masses $m_v$ and integer~lengths
\[
 \min\{16H_0U,\lceil Uz_e/T\rceil\}.
\]
A marked arc of cost at most $T$ rounds to at most $2U$. An ordinary
path as in item~1 rounds to at most $U+|X|\le2U$. The connecting walks
have integer length at most $8H_0U$, so they avoid the cap and give item~2.

\hd{Member prices}
Color vertices by tree components at threshold $a/2$. In a member
containing a terminal, the two walks in item~2 between the terminal
and any vertex form a target with at most $16H_0$ steps and cost
at most $16H_0T=a/(2B_1)$. Thus~\eqref{ra:T} makes the member
monochromatic under the omissions of the first~pass.

Omit marks incident to repeated vertices, whose occurrences have
mass $O(M(X)/\Lambda^{22})$. From now on use as terminals just
the endpoints of surviving marks in $X$. Each has a unique copy.
Each member with an internal mark lies in a solved child and
inherits its price. The others use zero on $w$.

\hd{Composition of prices}
Use one vertex per occurrence. For each arc $uv$ of cost $w_1(uv)$
and each copy $u_i$ take the earliest copy $v_j$ with $j\ge i$.
If none exists, go to the first copy of $v$ and designate this arc.
Merge occurrence lists per arc in $O(M(X))$ total time by the
degree charges. Subtract $p_1$ from the member prices, then
subtract $iB$ in member $i$ for $B$ the resulting span plus
$\theta$. This gives feasibility
off the designated~set.

Apply Lemma~\ref{ra:mixed} at range $d_0$ and precision $\theta$.
Every walk projects at equal cost in $w_1$. For a simple ordinary
path between terminals follow the chosen copies. Before a
designated transition, each current index is the least attainable
by a nondecreasing assignment since the last restart. Thus the
segment through this transition has no such assignment and costs
more than $T$ by item~1. Restart at its~head.

These segments are
edge-disjoint along the path, so a path of cost $h$ uses at most
$\lfloor h/T\rfloor$ designated transitions. Here the first
segment starts at a unique copy and all later ones at the
first copy of their starting vertex. Ordinary cycles may
first be erased. A marked arc has unique endpoint copies and can
be designated only above $T$. Thus the terminal prices satisfy
\eqref{ra:D}. Apply Lemma~\ref{ra:period} with $b=\Lambda^2$
and add $p_1$. Rebuild zero-source distances in round weights
on return, confining offsets and denominators to one~level.

\Needspace{10\baselineskip}
\subsection{The uniform time bound}
\begin{proof}[Analysis of the uniform algorithm]
By disjointness, each of $O(L)$ levels has mass at most $4\mu_*$.
The charge at $X$ is $O(M(X)L)$ including the incidence scans
and both mixed calls. A repeated vertex loses at most $km_v/\mu_*$
marks, and $|K_X|\le kM(X)/\mu_*$. Hence the second pass~loses
\[
 O\left(\frac{k}{\mu_*}\sum_X M(X)(\Lambda^{-22}+2\Lambda^{-2})\right)
 =O(k/L)\le k/8.
\]
Together with Proposition~\ref{ra:treegoal} this leaves at most $k/4$ omissions. Each second pass costs $O(\mu_*L^2)$. Lemma~\ref{ra:retry} gives $O(L)$ first-pass attempts over all rounds in expectation and with high probability. Apply Lemma~\ref{ra:mixed} globally with $S_*=O(\mu_*)$, including abandoned calls. Each local graph has this size bound by the mass estimates, including cover copies. Before starting a call, debit its nominal $O(SL)$ charge against
the first-pass~limit.

If the charge would exceed the limit, abandon
the attempt before sampling. Otherwise complete that call, leaving
its excess to be counted once globally. This excess and one witness expansion fit $O(\mu_*L^3)$ in both bounds. Since $\mu_*=O(\bar m)$ and shared tables cost $O(N^{1/4})=O(n)$, including input and output gives $O(n+mL^3)$.
\end{proof}

\bookmarksetup{startatroot}
\partline{Part III}{Deterministic compression}
\renewcommand{\runningpart}{Deterministic compression}
\Needspace{12\baselineskip}
\section{Paths, residuals and the compression bound}\label{sec:compression}

Here $D$ and its fixed exponent $H$ are as in~\eqref{eq:middle}. We prove the deterministic $O(n+mD)$ bound on the reduced graph. Sections~\ref{app:sparse} and~\ref{app:midbase} separate work per vertex from work per arc. Sections~\ref{app:midparams}--\ref{app:midcounts} share updates across arcs for large $t$.

\hd{Slacks on a smaller graph}
Write $(\nabla p)_{uv}=p_u-p_v$. Represent each arc $e=uv$ by a signed path
$P_e$ from $u$ to $v$ in an auxiliary graph with weights $z_a$, and set
$r_e=w_e-\sum_{a\in P_e}\sigma_{ea}z_a$, where $\sigma_{ea}$ records the
direction of traversal. For every extension $y$ of a price $p$,
\[
 w_e+(\nabla p)_e=r_e+\sum_{a\in P_e}\sigma_{ea}(z_a+(\nabla y)_a).
\]
The choice of paths controls the cost of this representation. In
\eqref{sp:fit} and~\eqref{ma:loss}, $T_e$ is the scale of the arc
and of each coordinate on its path, $\mu_e$ is its mass and $C_a$ is
the coordinate capacity. For
each price and truncation $f(s)=\min\{s,h\}$, $0<h\le\infty$, the required
extension~satisfies
\[
 \sum_a C_a T_a f\left(\frac{|z_a+(\nabla y)_a|}{T_a}\right)
 +\sum_e \mu_e f\left(\frac{|r_e|}{T_e}\right)
 \le F\sum_e\mu_e f\left(\frac{|w_e+(\nabla p)_e|}{T_e}\right).
\]
Here $F$ is the fitting loss. We also need this estimate with
$w=z=0$ and the same scales and paths. The auxiliary graph handles changes of price. The original arcs
track the residuals and receive the changes along their paths. A single
coordinate can thus serve many arcs between successive~updates.

In Part IV a path has two edges incident to a center. The two signed
increments and the residual are averaged at resets. Their mean tracks
$1+\Lambda w_e+(\nabla p)_e$ for total affine step length $\Lambda$.
Summing around a cycle cancels the price. Section~\ref{sp:recover}
uses this identity both to justify retirements and to extract a negative
cycle from an excessive step. Proposition~\ref{sr:windows} handles
normal~termination.

\hd{One choice of the compression scale}
On a reduced graph $n\le m\le n^2$. Put
$x_0=\lceil\log(m/n)\rceil$ and $L_n=\lceil\log n\rceil$.
In Parts IV and V let $L$ be the logarithm of the respective
polynomial size bound $N$. In both constructions~use
\begin{equation}\label{eq:fixedA}
  a=\ceil{\sqrt L}+\floor{x_0/c_a},\qquad
  A=2^a,\qquad r_0=\ceil{L/a}.
\end{equation}
Choose the absolute integer $c_a$ sufficiently large after the
fixed exponents of the two constructions. Thus
$r_0=\Theta(L_n/(\sqrt{L_n}+x))$. The scale can be computed
by bit lengths and integer~arithmetic.

Use Part IV when $x_0^4<L_n^3$. Proposition~\ref{sp:base} charges
$m+nP$ items at cost $\exp(O(r_0))$ each, with $P=A^{p_0}$.
If $x_0\le4p_0\sqrt L$ then $a=O(\sqrt L)$ and
$P=\exp(O(r_0))$. Otherwise $p_0a\le\log(m/n)$, so $nP\le m$.
In either case the cost is $m\exp(O(r_0))$.

For $x_0^4\ge L_n^3$, Part V uses two successive compressions.
Here $a=\Theta(x_0)$ and the vertex term is absorbed by the
arc term from the start. Section~\ref{ma:basecost} gives
$mL\exp(O(r_0))$ time with individual row updates. This proves
the bound in~\eqref{eq:middle} for bounded $t$ since
$\tau^H/t^{7/18}$ is then bounded below. Choose $C/\ln 2$
an integer above the required constant in base~two.

\hd{The width of a block}
For large $t$ we group arcs in complete bipartite blocks of width
$k$. In each block a sparse cut moves some arcs to a new graph.
A group of ports contributes its full size to the mass of
each vertex, even when the group is only partly used. The capacities used to test a cut increase as its
vertices lose~degree.

At each split we bound the crossings
by the proportions of the two shores and by the mass separated.
The same rule applies at both intermediate depths. After
three transfers we can afford to handle each further crossing
individually. Section~\ref{sec:masscuts} proves the
cut estimate, Section~\ref{mg:44} bounds route lengths and
Section~\ref{mc:six} accounts for the~storage.

For width $k$, Proposition~\ref{mc:cost} gives
\[
    O\bigl(n+mL k^{-7/18}\log^{O(1)}(2k)\bigr).
\]
The one-time work per arc is
$O(k^{5/2}\ell^{O(1)})$, and the discrete tables use
$O(k^3\ell^{O(1)})$ bits per block for the local encodings.
Use the dyadic width in Section~\ref{app:midparams}, of~order
\[
       \frac{c_{\rm w}L}{\log R+L^{2/3}\ell^{C_4}}
\]
for $c_{\rm w}$ sufficiently small and $C_4$ sufficiently large. The table
bound is then $o(L)$, and $5/2+7/18<3$ absorbs the one-time
work. Choose $t_0$ a sufficiently large constant multiple of
$\max\{1/c_*,k_0/c_{\rm w}\}$, where $k_0$ is the minimum width
in Section~\ref{app:midparams}. For $t>t_0$ we have $\log R<L/t_0$
and $L^{2/3}\ell^{C_4}=o(L)$. Thus for sufficiently large $L$
both $D_{\rm in}\le c_*L$ and $k\ge k_0$ hold, even after the
constant-factor change to local logarithms and dyadic rounding.
Use the wide blocks in this range. Bounded sizes take constant time
after~reduction.

If $\log R\ge L^{2/3}\ell^{C_4}$ then $k\asymp t$. Otherwise
$\log(4+t)\asymp\ell$ and $t/k=O(\ell^{C_4})$. In either case
$\log(2k)=O(\tau)$ and $t/k=\tau^{O(1)}$. Choosing $H$ last
gives $O(n+mD)$ throughout this range. Lemma~\ref{lem:components} sums these costs over the
reduced graphs, charging only $\mu$ arcs at the compression~rate.

\Needspace{12\baselineskip}
\section{Grouping labels}\label{dc:group}

Each label in a group shares a comparison potential $p_i$.
Request comparisons by matching labels. An answer $w_{ij}$
reads $p_j-p_i$, in Section~\ref{dc:pieces} by a signed path
sum. The algorithm must fit every unknown $p$ up to~translation.

\hd{Parameters}
Use the local size conventions of Parts IV and V with
$a$ as in~\eqref{eq:fixedA}. Put $L_+=2^\ell$, $A=2^a$~and
\[
 r_0=\ceil{L/a},\quad u=r_0+\ell(1+\ceil{\log r_0}),\qquad
 G=2^{ca}\le N^{1/10},\quad X=2^{Cu}
\]
for large absolute $c,C$. Bounds $\mathcal Y=\exp(O(u))$ and
$E_0=\exp(O(r_0))$ absorb fixed powers. For Section~\ref{dc:sparse}
we have $r_0=O(L^{1/4})$, so $r_0u=O(a)$, $r_0\ell^2=o(a)$, $X^{O(r_0)}=A^{O(1)}$ and
$\mathcal Y\exp(O(r_0\ell))=A^{o(1)}$.

Write $w_p=w+\nabla p$, negating readings on reversal. For
nonnegative nondecreasing subadditive $f$ vanishing at zero,
$|x|_f=f(|x|)$ obeys the triangle inequality. A median among
observations costs at most twice their average loss against any
target since half lie at least as far~away.

\Needspace{4\baselineskip}
\begin{lemma}[Matching and estimation]\label{dc:labels}
For $s\le N^9$ labels in groups of $G$, the following two procedures take $s\mathcal Y$ time, excluding the cost of answering matching~requests.
\begin{enumerate}
\item Request $O(1+\log s)$ matchings between disjoint equal sides, accepting any bijection. With the group edges they give degree $O(L)$ and boundary at least $|S|/X$ for $|S|\le s/2$.
\item Given signed weights on the resulting graph, compute estimates $b$. As edges are declared spoiled, discard at most $C_f q'$ labels after $q'$ spoilages, monotonically, for a fixed $C_f\le\mathcal Y$. For every group-constant $p$ and every $f$ some $z$~satisfies
\[
 \sum_{\rm retained}|p_v-b_v-z|_f\le C_f\sum_{\rm intact}|w_p(e)|_f .
\]
At this~center
\[
    \max_{\rm retained}|p_v-b_v-z|_f\le
C_f\max_{\rm intact}|w_p(e)|_f,
\]
with empty maxima zero.
The same retained labels satisfy both bounds with all weights and estimates set to zero. The estimates have polynomial expression size. In the static case, $sX^{O(1)}$ time suffices for expression size and loss factor $X^{O(1)}$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Prescribed pairs]\label{sp:router}
On $s\le N^9$ labels we can request $O(1+\log s)$ matchings between
equal disjoint sets so that the union of arbitrary answers routes
any partial permutation with length and congestion $X^{O(1)}$.
The strategy and the routing take $s2^{O(a)}$~time.
\end{lemma}

\hd{Proof of the two lemmas}
We use one test for both purposes, as suggested by the connection
between matching strategies and routing in~\cite{CHS}. It either
finds a sparse cut or routes on a large set of terminals.
For grouped labels we first reduce the graph so that the routing
fits the smaller time bound. Routing just the edges of a cube
then suffices for~estimation.

Write $E=\sum_{e\in H}|w_p(e)|_f$ on a comparison graph $H$
of degree $O(L)$. Put $\eta=2^{-C_2u}$ for a large fixed $C_2$.

\Needspace{10\baselineskip}
\subsection{Local comparisons}

For a graph with vertex masses $d_i$ and edge masses $b_e$, test by symmetric elimination~whether
\[
 \min_z\sum d_i(x_i-z)^2\le4R\phi^{-2}\sum b_{ij}(x_i-x_j)^2,\qquad R=\max_i\deg_b(i)/d_i .
\]
Substitute the weighted mean for $z$. Eliminate positive diagonal
pivots. A negative diagonal gives a negative direction, and if all
remaining diagonal entries are zero, any nonzero off-diagonal gives
one by adding or subtracting two unit vectors. Lift the direction
by back substitution. The minor formula for elimination bounds the
rational work by a polynomial in dimension and bit~length.

Subtract a weighted median and split the direction into its positive
and negative parts. Their energies sum to at most the original
energy and their squared norms to at least the variance. Choose a
nonzero part $y$ of least energy quotient. Every positive level of
$y^2$ has at most half the total mass and the integrated boundary~is
\[
 \sum b_{ij}|y_i^2-y_j^2|
 \le\left(2R\sum d_i y_i^2\sum b_{ij}(y_i-y_j)^2\right)^{1/2}.
\]
Thus some level has boundary below $\phi$ times its~mass.

\hd{Fitting a small graph}
For integral $b_e$ start a signed flow $x_e=b_e\sgn w_e$
in $[-b_e,b_e]$. Residual steps have gains $\pm w_e$, initially
nonpositive. Until balanced augment a unit on a maximum-gain path
from negative to positive net outflow. Such a path exists since
otherwise a set with all outward steps saturated has negative net
outflow. Longest labels from negative vertices by repeated relaxation
make reachable gains nonpositive with the path tight. New reverses
are tight, preserving absence of positive cycles. Imbalance drops
by~one.

At balance take longest labels $a$ from a zero supersource.
Nonpositive residual gains force $x_e=b_e\sgn w_a(e)$
when $w_a(e)\ne0$. Thus balance gives
$\sum w_e x_e=\sum b_e|w_a(e)|$.
Work is polynomial in order and total capacity, with simple path~expressions.

Residual capacities $b_e\mp x_e$ give the original cut capacity
each way. Every positive direction satisfies $w_a(ij)\le0$, so
$u=a-p$ satisfies $u_i-u_j\le|w_p(ij)|$. Whenever both directions
expand by $\psi$ relative to $d$, for a weighted median $z$ of $u$
put $t_i=\sgn(u_i-z)|u_i-z|_f$. Integrate outgoing boundaries of
positive levels and incoming boundaries of negative levels. For
current directed capacities $c_{ij}$,
\begin{equation}\label{dc:localfit}
 \psi\sum_i d_i|u_i-z|_f\le\sum_{ij} c_{ij}(t_i-t_j)_+
 \le 4\sum_e b_e|w_p(e)|_f.
\end{equation}
Indeed a positive difference costs at most $2|w_p(ij)|_f$.
These directions also work for zero readings and~estimates.

\hd{Local pruning}
Use integer capacities and masses $d_i$. Suppose both directions
have expansion at least a fixed rational $\psi>0$ relative to
these original masses, with degrees $O(d_i)$.
After losing directed capacity $q$ we discard $O(q)$ mass
and retain constant expansion, as~follows.

Let $l_i$ count original outgoing capacity lost to deletions or discarded vertices. Route $l_i$ through surviving arcs at $1/\epsilon$ times capacity to sinks of size $\psi d_i/4$, with $\epsilon>0$ a small constant. On failure remove the residual reachable set $S$ from unsatisfied supplies. Net flow~gives
\[
 l(S)>\psi d(S)/4+\out_{\rm live}(S)/\epsilon .
\]
Repeat in either direction until both succeed. For each remaining shore $S$ of smaller mass,
success~implies
\[
 \psi d(S)\le\out_{\rm live}(S)+l(S)
  \le (1+1/\epsilon)\out_{\rm live}(S)+\psi d(S)/4,
\]
and likewise in~reverse.

Let $O,I$ be the disjoint unions removed forward and backward, $r=d(O)+d(I)$. Each failed test gives $\out_{\rm live}(S)<\epsilon l(S)=O(\epsilon d(S))$ or its reverse. Original capacity out of $O$ plus that into $I$ is $O(q+\epsilon r)$ by the failed tests and bounded degrees. Charge an $O$-to-$I$ arc at the earlier removal, with multiplicity at most~two.

While both unions have at most half the original mass, expansion gives $r=O(q)$. Each next removal has mass $O(q+r)$ by its test, so induction applies up to a sufficiently small constant fraction of the original mass in losses. Thereafter discard all. Constant scaling permits integral augmentations. Apply \eqref{dc:localfit} to~survivors.

\Needspace{10\baselineskip}
\subsection{Fitting tables of readings}\label{ma:table}

We use one procedure to group labels here and to maintain paths
in Section~\ref{ma:paths}. Both applications here use only insertions. Fix a sufficiently large absolute
integer $c_0$. Let $h,d$ be powers of two polynomially bounded in $N$,
$d\ge h^{c_0}$, and~put
\[
 D=h^{40},\quad t=d/h^{120},\quad u=d/h^3,\quad
 j=2+\ceil{20\log_h N}\ll h .
\]
A reading $w_{iv}$ compares row $i$ with column $v$. Row and
column names lie in $[1,N^{20}]$. Keep the row and column vertices
distinct even for equal names. Each row or column has at most
$d$ readings and each cell at most $d/D$. Each reading retains
its owner's polynomially bounded identifier under transformations. A value change counts as deletion and~insertion.

\begin{lemma}[Tables of readings]\label{ma:local}
After $z$ edits, including initialization, one can maintain in
$z\exp(O(j))$ total work a disjoint assignment of the current owners to
the following three~destinations.
\begin{enumerate}
\item A local table $B$ initially containing $k_B\ge dh^{13}$
readings, $k_{Bi}\ge t$ in each occupied row. It only loses readings,
retaining at least $k_B/2$ and $\Omega(k_{Bi})$ in each surviving row.
The fixed estimates $b_{Bi}$ admit centers $z_B$~with
\[
 \sum_B\sum_{i\text{ live}} k_{Bi}|p_i-b_{Bi}-z_B|_f
 \le \exp(O(j))\sum_{iv}|w_{iv}+p_i-p_v|_f .
\]
\item Row remainders, at most $O(jd/h)$ per row.
\item Column remainders with transformed readings $v_{ix}$, at most
$O(jd/h^2)$ per column $x$, with total loss bounded by the same
right-hand side as in the first~item.
\end{enumerate}
These bounds hold for all prices $p$ and losses $f$ as above, also with
weights and estimates zero. All owner moves and value or label changes
are reported individually. Their count and the sum of $k_B$ over table
births are at most $z\exp(O(j))$. Expression size grows by at most
$2^jh^{O(1)}$.
\end{lemma}

\begin{proof}
At each depth we pass paired readings to the next depth, extract
tables from the free readings, and distribute the rest between the
two kinds of~remainders.

\hd{Pairing readings}
Split each current row interval into at most $h$ equal subintervals up
to rounding. Within a group consisting of a column $v$ and a child
interval, two distinct records in rows $i,l$ may be paired, even if
$i=l$. Send both differences $w_{iv}-w_{lv}$ from $i$ to $l$ and its
negative from $l$ to $i$ to the child, retaining the respective owners.
Keep the pair until an input disappears, then withdraw both children
and return a surviving partner to the free~pool.

Use a common quota
per unordered row pair across the current columns. Close it at $d/(4D)$
pairs and reopen below $d/(8D)$. There are at most $8D$ closed partners
per row, including itself. The child cell bound follows from twice the
quota, and row and column counts are bounded by the previous row counts.
After the first split, both indices lie in the current interval.
At a singleton interval declare its at most $d/D$ records row~remainders.

A pair costs at most twice the two input losses. Records taken by local
tables are excluded from pairing. Each dissolution is charged to an input
deletion, and each formation to a new free record or a previous dissolution.
Thus edits passed to the next depth cost at most a constant times input
edits here. We show that all other work and the fit factor at a single
depth are constant per change and per unit of current loss, respectively.

\hd{Extracting a table}
Maintain a matrix $B$ of certified free multiplicities divided by $d$,
in multiples of $t/d$. This use of $B$ is local to the extraction. With
$c=BB^\top$~require
\begin{equation}\label{ma:gram}
  \sum_{l:c_{il}\ge 1/(Dh^4)}c_{il}\le h^{-8}.
\end{equation}
If row $i$ fails, drop entries below $1/(Dh^5)$ to obtain $\bar B$.
At most $2/(Dh^5)$ is lost in any dot product, a fraction at most $2/h$
of each counted term. Put $Y_i=\{l:(\bar B\bar B^\top)_{il}
\ge 1/(2Dh^4)\}$. The sum on $Y_i$ exceeds $h^{-8}/2$ and each cell
is at most $1/D$. Thus $Y_i\times\operatorname{supp}\bar B_i$ has
mass above $Dh^{-8}/2$ on at most $2Dh^4+Dh^5$ vertices. Write
$b_0,k_0$ for this mass and order. In~particular,
\[
        b_0/k_0\ge h^{-13}/6,\qquad k_0\le h^{46}.
\]

Drop isolates and apply the quadratic test with degrees as masses
and $\phi=2^{-10}$. On failure retain the shore maximizing
$b/k^{1+\epsilon}$, where $b$ is internal mass, $k$ is order
and $\epsilon=1/128$. The ratio does not decrease. Indeed for the
shore of smaller order fraction $q$, multiplying its internal mass
by $(1+\phi)/(1-\phi)$ covers the crossings as well, and
\[
 \frac{1+\phi}{1-\phi}q^{1+\epsilon}+(1-q)^{1+\epsilon}
 \le\frac{1+\phi}{1-\phi}2^{-\epsilon}q+1-q<1.
\]
Compare ratios by raising both to power $128$. Repeat
until the test passes. Since $k_0^\epsilon=o(\sqrt h)$ and
$b\le k^2/(4D)$, we~obtain
\[
       b/k\ge (b_0/k_0) k_0^{-\epsilon}\ge h^{-13}/\sqrt h,
       \qquad b\ge4D(b/k)^2\ge h^{13}.
\]
Testing the indicator of a shore of smaller volume gives expansion
at least $\phi^2/8$. Extract the certified multiples of $t$ in
the surviving cells of $\bar B$.

\hd{Keeping only current evidence}
Use the original median of each cell with integer capacity equal to its
multiplicity divided by $t$. Compute the circulation, estimates and
residual directions of~\eqref{dc:localfit}. For each cell, both directions
together have twice the old capacity. Each cut has the original undirected
capacity in either~direction.

When over a quarter of a cell has left,
invalidate it, deleting both directions. Run the local pruning procedure
above, deleting incident cells of removed rows and
columns. With original degrees as masses, $a'$ externally deleted
capacity removes $O(a')$ mass, or a constant fraction of the table has
already been lost and we discard~it.

On the surviving directions,
\eqref{dc:localfit} applies to the fixed estimates with a new comparison
center. At least one quarter of the initial cell multiplicity still
witnesses its median against any target. Multiplying back by $t$ proves
the claimed fit for a single table. The opposite shore of a singleton
row contains at least $k_B/2$ records at the columns, so expansion gives
$\Omega(k_{Bi})$ valid~records.

Return remaining records of invalid cells to the free pool. Discard a
table with fewer than $k_B/2$ readings and release its remainder. All
returns cost a constant times actual departures while assigned to this
table. A quarter loss pays for an invalidated cell, external losses pay
for pruning, and a positive fraction loss pays for dissolution.
Each actual input deletion is charged at most once. Thus total extractions and returns
are linear in edits at this depth, including the records still assigned
at the~end.

The integer graph, its total capacity and the number of
distinct cell checks are polynomial in $h$. Recomputing the pruning
tests after each invalidation takes $h^{O(1)}$ total work per table,
absorbed by its initial size. Never rescan a surviving cell for
the pruning tests. Medians take linear time. Pivot on the median
of the medians of groups of five. On $n'$ items the two recursive
calls have sizes at most $n'/5$ and $7n'/10+O(1)$, as at least
three items in half the full groups lie on either closed~side.

\hd{Certifying the free pool}
Keep an old list and a fresh list per group. Insertions, returns and
released partners enter the fresh list as column remainders. After
$t$ changes of the free pool in a group, refresh it. Changes include
deletions and withdrawals for extraction or renewed~pairing.

Greedily
match old and fresh together to maximality, then move all remaining
fresh records to the old list. The resulting old list has at
most $8D+1$ distinct rows, since different surviving rows are closed
partners. Record each old cell count $a'$ after the refresh. Mark a cell
at $a'\ge4t$ and unmark it at $a'<2t$, preserving its status between
thresholds. Its contribution to $B$ when marked~is
\[
                  (t/d)(\floor{a'/t}-1).
\]
The certified count is still available before the next refresh and
$a'$ is at most three times that count. After a batch withdrawal, refresh
all affected groups whose guarantees might fail before using $B$~again.

Whenever $il$ reopens, scan the groups with both cells marked, pairing
these two rows until one is exhausted or the pair closes. For $i=l$ a
single leftover counts as exhaustion. Exhaustion triggers a refresh
because the old marked count was at least $2t$. Refreshes can only close
further pairs. Find the groups by the positive cell lists of these rows,
of length $O(d/t)$. Complete this work after each dissolution. Then while
\eqref{ma:gram} fails, extract, refresh and retest. This loop strictly
decreases the free pool. Each extracted cell contains at least
$d/h^{45}\gg t$ records, so immediate refresh is affordable. Process all
affected cells of a group~together.

Call the group large when the sum of its certified counts exceeds $2u$,
small when it falls below $u$, retaining the status in between. Make the
marked old entries of large groups row remainders and all remaining free
entries column remainders. The latter number $O(u)$ per group, since there
are fewer than $t$ fresh entries, $O(Dt)$ unmarked old entries and at most
$6u$ marked old entries in a small group. There are at most $h$ groups per
column. For a marked row $i$ in a large group of column $v$, all marked
rows belong to its closed partner set $F_i$, including $i$. Consequently
$\sum_{l\in F_i} B_{lv}\ge h^{-3}$, and the row remainder count is at~most
\[
 3dh^3\sum_{l\in F_i} c_{il}
 \le 3dh^3\left(h^{-8}+\frac{8D}{Dh^4}\right)=O(d/h).
\]

\hd{Implementation}
Opposite changes of a cell mark are separated by $2t$ edits and move at
most $O(t)$ old records plus new arrivals. The group thresholds differ by
$u$ and rounding and omission cost $O(Dt)=o(u)$, so a group status change
can similarly pay for all records whose roles change. No other old
records need be visited individually except those actually~moved.

Color the graph of closed pairs with $8D+1$ colors, ignoring
loops. When a pair closes, recolor one endpoint if necessary
by inspecting its closed neighbors. In the group being refreshed
keep the nonempty rows of each color and a list of colors with
at least two rows. Pair any two distinct rows of the same color.
The pair is open, so each step takes constant time apart from
recoloring. When no such color remains, inspect each pair of
the $O(D)$ remaining rows once, including~self-pairs.

For each
pair match until a list is exhausted or its quota closes.
No pair reopens during this scan.
A closure and reopening are separated by $\Omega(d/D)$ changes,
paying for recoloring and scans. Each change of $B$ affects only a
bounded-depth neighborhood in a graph of degree $O(d/t)$. Recheck
\eqref{ma:gram} there.

All overhead beyond actual record moves is
$h^{O(1)}$ per $t$ edits, absorbed by choosing $c_0$ large. Sparse
address tables use the convention in Appendix~\ref{app:model}.
The depth is at most $j$. Iterating the constant bounds proves the
lemma. Differences double expression size per depth and the final
simple paths in the small circulation multiply it by $h^{O(1)}$.
\end{proof}

\hd{Initialization}
When all records are supplied at once, insert them without
deletions. As above, leave groups of fewer than $t$ fresh
records alone until their first refresh. Pairings then persist
and tables never lose records.
In particular the quadratic certificate at extraction holds
in every final table. Each retained cell of $\bar B$ contributes
at least $d/(Dh^5)=d/h^{45}$ records. Pairing preserves the row
of each owner and extraction takes that owner out of the recursion.
Thus at most $h^{45}$ tables meet a given row over all~depths.

There are $O(jd/h)$ row remainders per row and
$O(jd/h^2)$ column remainders per column. After the first level
all column names are row names. Use counts and identifiers alone for the assignment, including
all tie breaking. For routing retain the readings before taking
cell medians.
Each occurrence stops or contributes to two child differences.
The resulting binary tree has at most $2^j$ leaves, counting
extractions at all~depths.

\Needspace{10\baselineskip}
\subsection{Reducing a grouped graph}

Set $\sigma=2^{c'a}$ with $c'$ large and $c$ much larger.
Give each group $qG/\sigma$ vertices of a bounded-degree graph
$\mathcal K$ of order $S=qs/\sigma$, where $q=L_+^2$. Let $y_i$ be initial group potentials. At vertex $v$ owned by group $i(v)$ we need a reading $t_v$ and comparison labels $y'$~with
\[
 \sigma\left(E_{\mathcal K}(y')+\sum_v|t_v+y'_v-y_{i(v)}|_f\right)
                      \le \exp(O(r_0))E ,
\]
where $E_{\mathcal K}$ denotes edge loss. We choose $c'$ after the routing test below. A cut in $\mathcal K$
with smaller size $b\ge\eta S/4$ and boundary at most $b/L^6$
will give a cut in $H$ respecting the~groups.

\hd{Routes through the tables}
Contract initial groups, ignoring internal edges, with degree bound $g=O(L)G$ rounded to a power of two and $n'=s/G$ vertices. At each layer~set
\[
        h=2^{\lfloor(\log g)/c_0\rfloor},\qquad D=h^{40},
\]
with $c_0$ a large even integer exceeding the local polynomial exponents. Take $c>9c_0 c'$ so initially $h\ge\sigma^8$. Keep loops and pairs of multiplicity at least $g/D$, combining each orientation at its median. For $n'\le8D$ keep all pairs and stop. Otherwise initialize Lemma~\ref{ma:local} with $d=g$ on the
remaining ends, one reading in each direction. In each extracted table order assigned ends by row and make a parent per $gh$ ends including a partial last set. The next layer has degree bound $gh$ and at most $n'/h+n'/h^{13}$~vertices.

Keep edges with an unassigned end. For every other $vw$ with parents $V,W$ put stars to the parents of weights $-b_v,-b_w$ from their tables and pass $VW$ with weight $w_{vw}+b_v-b_w$. Give parents the table centers. By Lemma~\ref{ma:local} the combined cost increases by a
factor $\exp(O(j))$ per layer. A route uses its tail chain,
a kept edge and its reversed head chain. Merge identical stars
separately for tail and head uses. Since $\log g$ grows
geometrically, $\sum j=O(r_0)$ and $n'g=O(sL)$ by multiplying
$1+h^{-12}$. Each row meets at most $h^{45}$ tables and at
most two parents per table. Thus kept bundles, unassigned ends
and stars~number
\[
 \sum O(n'D+jn'g/h+n'h^{45})=O(L^8s/\sigma^8).
\]
The table work and $O(L)$ sorting per end cost $s\mathcal Y$.
Expression sizes are polynomial since the product of nonfinal
$h$'s is at most $2sL^6$.

\hd{Bundling and returns}
Separate tail and head nodes. The acyclic route flow decomposes into at most this many paths by repeatedly removing a bottleneck amount. Retain $\lfloor b/\sigma\rfloor$ copies of each multiplicity-$b$ path and reunite the nodes. Match old to decomposed uses independently per edge. Except for $O(L^9s/\sigma^7)$ routes touching remainders, old routes now have congestion $\sigma$. 

Each unit end returns to its group along its decomposed path. Length and congestion are $O(1+\log r_0)$ by the number of layers, with $O((1+\log r_0)LG/\sigma)$ returns per~group.

Make one vertex per end with signed return weight $t_v$. Fill the remaining positions with empty returns. Join paired ends and put a zero-weight bounded-degree expander of expansion one on each location, using the construction below. Copy node potentials.
Telescoping and division of unit costs by $\sigma$ give the loss~bound.

For boundary $d$, rounding locations to majorities moves at most $2d$ vertices and leaves at most $3d$ crossing units. By return congestion $O((1+\log r_0)d)$ vertices disagree with their group. Each original shore has at least $\sigma b/(2q)$ labels and at most $3\sigma d+O(L^9s/\sigma^7)$ crossings, as $\eta\ge\sigma^{-1/2}$.

\Needspace{10\baselineskip}
\subsection{A cut or routing on most vertices}\label{dc:fixed}\label{sp:route}

On any graph of order $s\le N^9$ and degree $\Delta\le L^2$ we
find a cut of smaller size $b\ge\eta s/4$ with boundary at most
$b/L^6$, or route any partial permutation on a fixed set of at
least $9s/10$ vertices. The time is $s2^{O(a)}$ and both length and
congestion are $2^{O(u)}$. This holds for $\sqrt L\le a\le L$,
with constants independent of $c',c$.

\hd{Slots}
Take $\sigma_*=2^{c_*a}$ with $c_*$ sufficiently large that
$\sigma_*\eta\ge L^{10}$. If $s>\sigma_*^{44}$, take the largest power
of two $m'$ at most $s/\sigma_*$ and pad by isolated vertices to
$s'=m'\ceil{s/m'}$, adding fewer than $s/\sigma_*$ vertices.
Otherwise put $s'=s$. Replace each vertex by a cube of
$g_*=\sigma_*^{C_*}$ slots, copying edges between corresponding
slots, for a fixed integer $C_*\ge c_0$. Write $S=s'g_*$.

The cube has edge expansion one. Induct on halves of size $q$
with $u',v'$ selected, using
\[
 \min(u',q-u')+\min(v',q-v')+|u'-v'|\ge\min(u'+v',2q-u'-v').
\]
A cut on slots with smaller size $b\ge\eta S$ and boundary at
most $b/L^{10}$ suffices. Rounding cubes to majorities moves
no more slots than the boundary size, so boundary grows by a factor
at most $\Delta+1$. Both shores keep at least half their slots.
Identifying copies and removing padding gives the stated~cut.

\hd{Lists of walks}
There is a constant power of two $D_*$ such that on $q'$ points, any power of
$D_*^2$, a symmetric positive semidefinite stochastic matrix of degree
$D_*^2$ and mean-zero norm at most $1/16$ can be listed in
$O(q'\log(2q'))$ time. To see this take a large constant power of two
$d_*$ and $D_*=d_*^2$.

On the binary vector space of size $d_*^4$
choose $d_*$ translations for which each nontrivial character has
average sign of magnitude at most $1/32$. A random list fails for a
given character with probability at most $2\exp(-d_*/2048)$ by the
exponential moment bound $\cosh t\le \exp(t^2/2)$. Thus constant-size
exhaustion suffices. Orthogonality gives the same norm bound for the
translation average $Z$. Starting with a singleton of degree $D_*$,
replace each point by its list of two-step~walks.

On these lists take
$(I\otimes Z)R(I\otimes Z)$ where $R$ reverses the two-step walk.
This has degree $D_*$. Replacing both copies of $Z$ by averaging gives
the old squared transition on list-constant vectors and zero on their
orthogonal complement. The new mean-zero norm is at most the old one
squared plus $2/32+1/32^2$, hence at most $1/4$. Square the final
transition to obtain the required matrix. The indicator quadratic form gives constant edge expansion. For any order pad cyclically to the next allowed size and identify copies. Degree grows by a constant and preimage shores have at least the original sizes. A constant number of copies gives expansion~one.

For an undirected graph pad with stationary steps to a regular degree
$d_0$ equal to the smallest power of $D_*^2$ at least twice the
maximum degree and at least two. Its transition $P$ is positive
semidefinite. To square a current transition of degree $q'$, join two
incoming records at a common endpoint by the preceding list matrix
$B$, following the first walk and reversing the second. The new
degree is $q'\deg B$. Keep reverse records~paired.

If a set $U$ of
vertices survives, retain only walks wholly in $U$, keeping original
denominators. Let $C$ copy $x_i/\sqrt{q'}$ to every surviving record
from $i$ and zero to the rest. For the current surviving transition
$R_U$ the new one and the exact square~are
\[
 C^\top(I\otimes B)C,\qquad R_U^2=C^\top(I\otimes\Pi)C,
\]
where $\Pi$ averages a list. In particular the error is at most
$\|B-\Pi\|$, simultaneously for every $U$. In a full table of length $T$ and degree $d$, each vertex occurs
$d$ times at each position and each edge at most $2Td$ times, by
induction on~concatenation.

On the slot graph $d_0=O(L^2)$. Take $T=\roundup{L^{26}}$.
At each squaring use a power of the list matrix of mean-zero norm
at most $T^{-2}$. Squaring contractions at most doubles their
distance, so the final table~satisfies
\[
               \|R_U-P_U^T\|\le 1/T,\qquad d=2^{O(\ell^2)},
\]
where $P_U$ denotes the restriction padded with zeros.
Store the walks and their inverse incidence~lists.

Both sweeps below start at an indicator supported in $U$.
Iterate $P_U$ for $T$ steps, rounding down to multiples of $T^{-2}$.
Substochasticity bounds the error in each coordinate by $1/T$.
For successive iterates $y,y'$ we~have
\[
       y^\top(I-P_U)y\le\|y\|^2-\|y'\|^2
\]
by positive semidefiniteness and rounding. We extend vectors by
zero when taking boundaries in the full slot~graph.

\hd{Testing the spread}
Initially group slots by cube. For $m$ current groups of $k=S/m$
slots put $h=\max(\sigma_*,2^{\lfloor(\log k)/c_1\rfloor})$
with $c_1$ larger than $C_*$ and all local polynomial exponents.
Thus $k\ge h^{C_*}$ and initially $h=\sigma_*$. Write $W$ for the group indicator matrix,
$Q=W^\top R_U W/k$ for the final table.
For $m>h^{44}$ set $D=h^{40}$, $J=\log D+2$, $\beta=1/2$.
Start with all slots present. Either remove at least $\eta S$
slots across sparse cuts as above or obtain
$\max_{ij}(Q^J)_{ij}\le1/(2D)$.

For each starting group compute $J$ steps from its unit vector, zeroing
matrix entries below $\xi$, rounding each resulting coordinate down
to a multiple of $2\xi$, where $1/(64DJ)<\xi\le1/(32DJ)$ is dyadic.
The infinity error is at most $3J\xi$ by substochasticity. A final
maximum at most $1/(4D)$ certifies this start forever, by monotonicity.
Otherwise some step contracts the Euclidean norm by less than a
factor $\beta$, since $\beta^J\le1/(4D)$.

On the union of its two
supports the thresholded matrix has norm greater than $\beta$.
Peeling rows and corresponding columns of internal sum at most
$\beta^2/4$ leaves a nonempty set. Otherwise, in peeling order the
upper triangle with half the diagonal has row sums at most
$\beta^2/4$ and column sums at most one, hence norm at most
$\beta/2$, a contradiction after adding its~transpose.

\hd{A cut from a failed test}
Let $A'$ be the union of the surviving groups, $a'=|A'|\le k/\xi$.
The surviving rows~give
\[
 \mathbf1_{A'}^\top P_U^T\mathbf1_{A'}
       \ge(1/16-1/T)a'.
\]
Start at $\mathbf1_{A'\cap U}$. The final rounded iterate has
inner product at least $a'/32$ with $\mathbf1_{A'}$, hence squared
norm at least $c_s a'$ for $c_s=2^{-10}$. By telescoping, some
iterate $y$ has energy at most $a'/T$ and squared norm at least
$c_s a'$. Sweeping $y^2$ gives integrated boundary at most
$d_0\sqrt{2/T}\,a'$ by Cauchy--Schwarz. Levels of size below
$c_s a'/2$ contribute at most half the integral of size since
$0\le y\le1$. Thus some level $Y$~satisfies
\[
 c_s a'/2\le |Y|\le T^2 a'<S/4,\qquad
 |\partial Y|\le O(d_0/\sqrt T)|Y|\le |Y|/L^{10}.
\]
Indeed $\|y\|_1\le a'$, its positive coordinates are at least
$T^{-2}$, and $T^2/\xi=h^{40+o(1)}$ while $m>h^{44}$.
Delete $Y$ and retry.
The first union reaching $\eta S$ is a smaller shore with the
required boundary. Otherwise at most $(T+1)d\eta S$ records are~lost.

Maintain thresholded entries by deletion lists. A spread test
touches $O(J/\xi^2)$ entries. Each failure removes $\Omega(a')$
slots, with $a'\ge k$, so there are $O(m)$ tests. The sweep
touches only supported coordinates and their neighbors, costing
$|Y|L^{O(1)}$. Thus the total work is
$O(SdL^{O(1)}+mh^{O(1)})$ including the walk~lists.

\hd{Assigning walks to tables}
Realize these coarse steps by $M=kd$ integer positions per group, initially filled by that group's tokens.
At each step order the live outgoing positions by target group
and put all dead positions last. Partition incoming tokens by origin, adding dummy
tokens to fill $M$ positions. Split classes down a balanced binary~tree.

At a node with $n'$ positions give the left child needing $p$
positions exactly $\lfloor ip/n'\rfloor$ among the first $i$, preserving
order. In each target segment the error for each origin is at most
the tree height $O(L)$, by summing the unit errors down the tree.
Discard tokens sent to dead positions. Stop an origin-target batch
whenever it has fewer than $M/D^2$ tokens, and stop all at step $J$.

Each active origin then visits at most $D^2$ groups at a time.
Normalized final counts are bounded entrywise by
$Q^J+O(JD^2 L/M)\mathbf1\mathbf1^\top$ by the column sums.
Thus counts divided by $M$, with columns indexed by stopping time
and target, form a table with row and column sums at most one, entries at
most $1/D$, missing
fraction at most $J(T+1)\eta$, and each step using a given record
at most~once.

\hd{Larger groups}
Start all groups normal. Drop tokens touching exceptional groups
at step endpoints. Initialize Lemma~\ref{ma:local} with degree
bound $\roundup{M}$, retaining paths. Divide all record counts
by $M$ for masses. This common rescaling preserves the quadratic
certificate. Concatenate readings paired in a column by reversing
the second. Between consecutive steps there may be a gap within
a group. By initialization each recorded path has length at most
$2^j JT$, and each slot edge or slot occurs $O(2^j JTd)$ times
including gap~ends.

For assigned mass $d_i^B$ in row $i$ of table $B$ give this
table $\floor{k d_i^B}$ distinct slots of the row. Form whole
new groups within each table, reducing the count first to $m'$
and subsequently by a factor $h$. Group sizes increase by factors
in $[h,2h]$. Pool tails and unused slots to make the remaining
groups exceptional. For exceptional fraction $\epsilon$,
\[
 \epsilon_{\rm new}\le(J+1)\epsilon+J(T+1)\eta+O(j/h).
\]
Indeed endpoint loads are uniform. The $m$ rows and $O(Jm)$
possible columns leave $O(jmM/h)$ remainders since $J=O(\log h)$.
Rounding loses at most $h^{45}$ slots per row and there are
at most $m/h^{13}$ tails of fewer than $2kh$ slots each.
Since $\log k$ grows geometrically, there are $O(1+\log r_0)$
levels, $\sum j=O(r_0)$ and $\prod(J+1)=2^{O(u)}$. Hence
$\epsilon=o(1)$ for sufficiently large $C_2$.

\hd{The last level}
For $m\le h^{44}$ start again with all slots present. Use
$M=kd$ and the full walk table $Q=W^\top R W/k$ with exact
record masses. Omit records with exceptional ends, of total
mass $\le2\epsilon m$. Use the quadratic test with unit vertex
masses and $\phi=2^{-10}$, peeling isolated exceptional groups
first and then smaller shores until the test passes or their
union reaches size $m/40$. On success at least $39m/40$ groups
remain. A singleton needs only earlier~routing.

Otherwise lift the union to $b$ slots with indicator $x$.
We have $S/40\le b\le3S/5$ since the last shore has at most
half the remaining groups. Summing peeled boundaries and restoring
omissions~gives
\[
     x^\top(I-P^T)x\le x^\top(I-R)x+b/T
                    \le \phi b+2\epsilon S+b/T.
\]
For all $0\le i\le T$, positivity gives
$\|P^i x-x\|^2\le x^\top(I-P^T)x$. Rounding adds at most
$\sqrt S/T$ to the distance, so each rounded iterate $y$ satisfies
$\|y-x\|^2\le2\phi b$. Choose one of energy at most $b/T$ by
telescoping. Every level in $[1/4,3/4]$ changes at most
$32\phi b=b/32$ memberships, leaving both shores of size $\Omega(S)$.
The integrated boundary is at most $d_0\sqrt{Sb/T}$ by
Cauchy--Schwarz, giving the required~cut.

\hd{Choosing paths}
For each request let a distribution on candidates have expected
load, summed over requests, at most $A_e$ on resource $e$.
Use positive integer bounds also covering each candidate's
multiplicity $r_e$. At load $l_e$ put $W_e=2^{\floor{l_e/(4A_e)}}$.
Pay at most the average of $\sum_e r_e W_e$ and add the chosen
multiplicities to the~loads.

Identical requests can be served together
if their combined increment at each resource is at most $A_e$.
Total score is at most $\sum_e A_e W_e^{\rm end}$.
The last $3A_e$ uses in each complete batch of $4A_e$ see at
least the starting weight, even for repeated uses. Thus score
is at least $3\sum_e A_e(W_e^{\rm end}-1)$.
Applied to every prefix this bounds loads by $O(LA_e)$ and
keeps weights in words for polynomial total~bounds.

\hd{Local routing}
Each extracted table, with row and column vertices kept distinct,
has masses $b_{ij}$, degrees $w_i$ and
$Mb_{ij}$ channels per pair carrying recorded walks. On the last
graph use the exact masses of $Q$.

For $i<j$ take the records
from $i$ to $j$ as undirected channels, reversing walks as needed.
The unit-mass test bounds degrees below by a constant on singleton
indicators when more than one group remains. Both tests
bound weighted variance by constant times energy since terminal
degrees are at most one. Thus the lazy walk contracts mean-zero
norm by a constant factor under $\pi_i=w_i/\sum w_j$ and after
$t=O(L)$ steps $P^t_{ij}\in[\pi_j/2,2\pi_j]$ by testing coordinate
vectors ($\min\pi$ is inverse polynomial).

Replicate each request $d$ times. Endpoint counts are $O(Mw_i)$
by $d\floor{k d_i^B}\le M d_i^B$ and the terminal degree bound.
Choose a middle point from $\pi$, using two $t$-step walks conditioned
to end there and reversing the second. Either half uses at most
twice unconditioned mass, so stationarity gives expected edge load
$O(LMb_{ij})$. Use this distribution only for the~proof.

For each endpoint
pair take a cheapest path of at most $2t$ steps with prices $W_e$
on positive edges and $A_e=\ceil{C LM b_e}$ for large $C$.
Repeated relaxation suffices and the path is simple by positivity.
Serve the pair in batches, each time sending as many remaining
requests as possible up to the least $A_e$ on the path, and
recomputing the path at the new~prices.

Equal endpoints need
no edges. By the preceding rule the load is $O(L A_e)$.
Each batch finishes a pair or adds $A_e$ on some edge, so only
$O(L)$ batches charge each edge. Thus after grouping requests
the work is polynomial in local order and $L$, independent of
multiplicities. Cyclically distribute
all uses among channels, giving $L^{O(1)}$ uses per~channel.

Expand these routes. At level $i$ each request has $d$ candidates
of length $\le C_i=2^{O(r_i)}L^{O(1)}$, where
$r_i=2+\ceil{20\log_h N}$, zero at termination. Each slot edge,
endpoint or visit occurs at most $dC_i$ times overall.
Apply the rule to uniform distributions with $A_e=\ceil{C_i}$.

Connect gaps, including initial and terminal slots, by the preceding
level's within-group routing. The maximum number of gaps at any
slot in either role is $O(LC_i+1)$. Greedy bipartite edge coloring
gives $O(LC_i+1)$ batches of partial permutations. At the bottom
each cube routes any permutation by pairing inputs and outputs in
the first dimension. Between the two sets of pairs the permutation
forms alternating~cycles.

Their two colors determine the subcubes,
with one swap on entering and one on leaving. Recurse on the two
subcubes. This has length $O(1+\log g_*)$ and congestion at most four.
Thus length, congestion and the number of recursive calls multiply
per level by at most $2^{O(r_i)}L^{O(1)}$. Since
$\sum_i(r_i+1)=O(1+L/a)$, all three are $2^{O(u)}$.
The work at any level also includes
$O((sg_*+mM)2^{O(r_i)}L^{O(1)}+m h^{O(1)})$. Here $mM=sg_* d$
up to padding and $m h^{O(1)}\le O(sg_*+s\sigma_*^{O(1)})$ by the
choice of $c_1$. This fits the stated~time.

At least $39/40$ of slots in the padded graph are terminal slots.
After removing the padding, at least $9/10$ of original vertices
have at least $g_*/2$ such slots. Fix $g_*/2$ representatives each and
route each request on their paired representatives. Project by
dropping cube edges. Each original edge has $g_*$ copies, so the
preceding deterministic choice applies with $A_e=2^{O(u)}$.
This proves the routing~test.

\Needspace{10\baselineskip}
\subsection{From routing to estimates}\label{dc:cubefit}

\hd{Fitting a cube}
Take $h=2^r$ labels with arbitrary comparison potentials.
Given antisymmetric cube readings $w'$, find labels $a_x$ as follows.
Order the $m'$ two-dimensional faces by decreasing absolute boundary
sum and give rank $k$ score $2^{\lceil\log m'\rceil-\lfloor\log k\rfloor}$.
Start with zero labels. Process the bits in order. At each dimension
choose one half to retain and extend every retained $x$ to its opposite
$y$ by $a_y=a_x+w'_{xy}$.

Each previously processed parallel edge
on the other side now has residual equal to the retained residual
plus a signed face sum. Track just sums of scores of these expansions.
The average of the two choices counts all old scores once and adds
the scores of the new faces once. Choose the cheaper half.
The total score is $O(m'(1+\log m'))$, so the first $k$ faces
occur at most $O(k(1+\log m'))$ times in all~residuals.

Summation
by parts against their ordered losses bounds the residual loss by
$O((1+r)^2)$ times the comparison loss, since every edge belongs to
$r-1$ faces. Dimensions zero and one admit exact fitting. Join all
ordered pairs by correcting differing bits from low to high. Each
edge is used by exactly $h$ ordered pairs. Averaging over the terminal
gives a center for the errors $p_x-a_x$ with total loss at most
$C_a=O((1+r)^2)$ times the comparison loss. Every $a_x$ uses at most
$r$~readings.

\hd{Lifting to the original labels}
Apply the test to $\mathcal K$. A returned cut gives a cut
respecting groups with smaller size at least $\eta s/8$
and boundary at most $1/L^2$ of that size. Indeed the return bound
gives a ratio $O(q/L^6+L^9/(\eta\sigma^7))$.
Otherwise pad the terminals to a power of two by duplicating
distinct terminals once. Route each cube dimension, splitting
the requests into at most three partial permutations by greedy
bipartite edge coloring. Give each edge its signed path reading.
Congestion and telescoping bound the cube loss by
$\mathcal Y E_{\mathcal K}(y')$. Thus for terminal estimates
$a_v$ from one designated copy and some $z$,
\[
        \sum_{v\ {\rm terminal}}|y'_v-a_v-z|_f
             \le\mathcal Y E_{\mathcal K}(y').
\]
Assign exactly $\sigma/q$ labels of the owning group to
each vertex. Give those at a terminal $v$ the estimate $t_v+a_v$.
The reduction inequality gives total loss $\mathcal Y E$,
omitting at most $s/10$ labels. Test time is $s\mathcal Y$
since $S\,2^{O(a)}\le s$ on choosing $c'$ sufficiently large.
All choices of terminals and cuts are independent of readings,
and zero readings give zero~estimates.

\hd{From cuts to matchings}
For grouped labels place $\Theta(L)$ copies of a bounded-degree
expander inside each group. For prescribed pairs apply the routing
test directly to the matching graph and regard terminals as fitted
labels. With zero readings peel the smaller shores returned by
successive tests until at least a quarter of the labels have been
peeled or a fit succeeds. There are $O(1/\eta)$~tests.

If we peel a quarter, at most $5s/8$ labels have been peeled since
the last removal takes at most half the remainder. The smaller
final shore $S$ thus~satisfies
\[
                |S|\ge s/4,\qquad |\partial S|=O(|S|/L^2).
\]
Match it to as many opposite labels and restart on all labels.
Otherwise the fitted labels form a majority. Match all others into
them and finish. For prescribed pairs this last matching brings
all endpoints to terminals, again requiring at most three partial~permutations.

For grouped labels consider a union of groups. The smaller fitted
count is at most $\mathcal Y$ times the boundary by applying the fit
to its indicator and absolute loss. If the last matching crosses $j$
times, each shore has at least half the smaller size minus $j/2$
fitted labels. For arbitrary cuts round groups to majorities. Moving
$j$ labels requires $\Omega(Lj)$ internal crossings and changes
$O(Lj)$ others. This proves the required~expansion.

For the round bound start one unit of distinct origin per label
and average on each matching. Mass on the wrong side of $S$ from
its origin totals at most $2|\partial S|$ since each matching was
used once. For a matched pair and an origin of combined mass $w$
with $e$ misplaced, entropy increases by $w(1-H_2(e/w))$, with
$H_2$ the binary entropy. Summing by concavity gives a gain of at~least
\[
            2|S|\big(1-H_2(|\partial S|/|S|)\big)\ge |S|.
\]
Total entropy is at most $s\log s$. This proves the round and
degree bounds. In particular degree stays below $L^2$ and the
$O(L/\eta)$ tests fit the stated times.
This proves Lemma~\ref{sp:router}.

\Needspace{10\baselineskip}
\subsection{Stability under edge deletion}\label{dc:prune}

Replay the successful test on its induced graph with the given
weights, fixing assignments, decompositions, row splits and ties by
identifiers. All cuts and omissions are weight independent. Extend
to every other label by the last matching, subtracting the edge
weight towards the fitted endpoint. This at most doubles the loss
apart from the matching cost. Write $a$ for this full fit and
$C_a\ge1$ for its loss factor, bounded by $\mathcal Y$.

\Needspace{10\baselineskip}
\hd{Predictions along walks}

\begin{lemma}\label{dc:predict}
Take $C_a\ge1$. On $s\ge1$ labels of maximum degree $\Delta$,
suppose the fixed $a$
admits, for each permitted $p$ and each loss $f$ above, a
center $z$~satisfying
\[
       \sum_i|p_i-a_i-z|_f\le C_a\sum_e |w_p(e)|_f .
\]
Use $t$ successive doubly stochastic steps. At each step each
point has $d$ equiprobable options, each a signed edge traversal
or a stay of reading zero. Every final point has probability at
most $2/s$ from every start. With polynomially bounded parameters
one can form fixed estimates $b$ and discard labels monotonically
on edge spoilages. Put $C_f=64(C_a(\Delta+1)+t)$.
After $q'$ spoilages at most $C_f q'$ labels are discarded.
For each $p,f$ some common $z$~satisfies
\begin{align*}
 \sum_{\rm retained}|p_i-b_i-z|_f&\le C_f\sum_{\rm intact}|w_p(e)|_f,\\
 \max_{\rm retained}|p_i-b_i-z|_f&\le C_f\max_{\rm intact}|w_p(e)|_f .
\end{align*}
Empty maxima are zero. Work is $s((1+t)dL+\Delta)^{O(1)}$.
Each estimate uses one original estimate and at most $t$ readings.
The discarded set is independent of the~readings.
\end{lemma}
\begin{proof}
At $i$ predict $a_j-w(P)$ from the random path $P$ ending
at $j$.

Take $b_i$ to be an approximate median. Work backwards
from lists of $m_0=\roundup{16(t+1)}$ copies of each $a_j$.
Merge the $d$ shifted successor lists, sort and keep the last
element of every consecutive group of $d$. Translation and mixing
do not increase the maximum distribution function error, and thinning
adds at most $1/m_0$. Each closed side of the final list median
therefore has true mass at least $7/16$.

Track the probability that a path touches a spoiled edge. Use zero
at the end and the average of successor values at preceding layers,
substituting one on a spoiled option and rounding down to the
$1/m_0$ grid. Error is at most $t/m_0$. Discard a start when its
rounded value reaches $1/16$.

Maintain inverse lists of options
by edge and by successor. A counter increases at most $m_0$ times,
each affecting at most $d$ incoming options by double stochasticity.
This and the initial lists give the work bound. With one unit at each
start, every layer has one unit per label, so a given edge receives
at most two units per layer. Thus at most $32tq'$ starts are lost.
Discard all if $q'>s/(32C_a)$.

Write $E$ for the sum of intact losses. For $E>0$ apply the
original fit with loss $\min(f,U)$, $U=32C_a E/s$. At its center
$z$, at most $s/32+C_aq'\le s/16$ ends have loss above $U$
under $f$. For $E=0$ take $U=0$ and apply the nonzero indicator,
since any nontrivial such $f$ is positive on positive arguments.
The identically zero loss is~immediate.

Let $e_i$ be the expected sum of losses on intact steps from $i$.
The probabilities of a bad end, a spoiled path and a sum greater
than $8e_i$ are each at most $1/8$ at a retained start, by
the endpoint bound, the rounding error and Markov's inequality,
respectively. Since $3/8<7/16$, each closed side of its median contains a prediction
from an intact path to a good end with sum at most $8e_i$.
Telescoping and monotonicity give
$|p_i-b_i-z|_f\le U+8e_i$. Now $\sum_i e_i\le2tE$ and each
$e_i$ is at most $t$ times the maximum intact loss, proving both
bounds. All estimates are zero for zero readings and zero input~estimates.
\end{proof}

\hd{Applying the prediction bound}
Use the least power of two $d\ge2\Delta$ with $\Delta\ge1$
bounding the degree. Take each incident edge once, padding by
stays. For either nonnegative part $y$ after subtracting a median,
sweeping $y^2$~gives
\[
 X^{-1}\sum_i y_i^2\le\sum_{ij}|y_i^2-y_j^2|
       \le(2\Delta\sum_i y_i^2\sum_{ij}(y_i-y_j)^2)^{1/2}.
\]
The two energies sum to at most the original energy and the two
squared norms sum to at least the variance about the mean. Thus
$I-\mathcal L/d$ for the combinatorial Laplacian is positive
semidefinite with mean-zero norm at most $1-1/(2d\Delta X^2)$.
After $t=\ceil{20Ld\Delta X^2}$ steps the image of each unit
vector is within $1/s$ of uniform in Euclidean norm. This includes
the singleton case. Lemma~\ref{dc:predict} gives the claimed estimates,
since $C_f\le\mathcal Y$ and its work is $s\mathcal Y$.

\hd{Short estimates before deletions}

Here let $a$ denote predictions before spoilages. Order edges
by decreasing $|w_a(e)|$. With $D=\ceil{64X\Delta L}$ find a
root whose $3D$-ball misses $O(Xk)$ vertices after deleting any
prefix of $k$~edges.

First delete $\floor{s/(8X)}$ edges. Grow a breadth-first ball
to size $s/4$. If a smaller ball $B$ grows by at most
$|B|/(2X\Delta)$ vertices, remove it and start again.
The removed union $U$ stays of size $\le s/4$, since just after
each addition $|U|\le s/2$ and expansion gives
$|U|/X\le s/(8X)+|U|/(2X)$. Failed searches scan only removed
vertices, and some search succeeds within $D$~layers.

Keep its root. With $k\le s/(8X)$ prefix deletions the
$D$-ball still contains $s/4$ vertices. Until half is reached
it grows by factor at least $1+1/(2X\Delta)$. Thereafter
the complement shrinks by factor at most $1-1/(2X\Delta)$
while larger than $2Xk$, again by expansion. Each stage takes
at most $D$ layers. Larger $k$ are~immediate.

Insert all edges in reverse order from empty. Maintain distances
to depth $3D$ by scanning neighbors on decreases, recording
the weight $b_v$ of the first such path. This costs $O(s\Delta D)$
besides sorting. If $k$ residuals exceed $t$, all but $O(Xk)$
paths use only residuals $\le t$, giving
$|b_v-a_v+a_{\rm root}|\le3Dt$ there. Sum tail counts for this
error divided by $3D$ against successive differences of $f$
at the residuals including zero. By~subadditivity,
\[
 \sum_v|b_v-a_v+a_{\rm root}|_f
 \le O(XD)\sum_e|w_a(e)|_f .
\]
The rightmost sum costs at most $E$ plus $\Delta$ times fitted
loss. Each residual loss is at most $1+2C_f$ times maximum
input loss by prediction. Thus translating the center gives
both static bounds and proves Lemma~\ref{dc:labels}.\hfill\(\square\)

\Needspace{12\baselineskip}
\section{Maintaining expanding pieces}\label{dc:pieces}

We route matchings of Lemma~\ref{dc:labels} and use path weights as~readings.

Each unit edge has two dedicated ports, one at either end. Add extra ports as needed and retain ports after deletions. We allow port additions and edge insertions within a piece. Write $\nu$ for port counts and $M\le N^8/4$ for cumulative total. Here $R=G$. Section~\ref{ma:reports} reuses the routing with different~quotas.

\hd{Routing}
With capacity $c'$ each way on undirected edges and integral supplies and sink limits each at most $l\nu(v)$, a residual ball $S$ from unsent supplies or in reverse from unused sinks~satisfies
\begin{equation}\label{dc:ball}
 |\partial S|\le (l/c')\nu(S)+2\nu(S_{\rm next}\setminus S).
\end{equation}
Nontraversable edges carry full net flow and traversable ones use distinct ports in the next layer. Under~expansion
\begin{equation}\label{dc:expand}
 |\partial_C S|\ge\gamma\min(\nu(S),\nu(C\setminus S))
\end{equation}
and $c'\ge2l/\gamma$, balls grow by factor $1+\gamma/4$ up to~half.

Thus with sufficient sinks all supplies route in $O(L/\gamma)$ shortest-path blocking phases. Use unit copies and exhaust shortest paths by depth-first search dropping saturated arcs and dead ends. New reverses point backwards so shortest distance increases and each phase takes linear time. Decompose by Euler tours adding sink-to-source returns, cutting at returns and erasing cycles. Average length is at most the longest augmentation. Retain paths of at most twice this bound, rematching the discarded half afresh for $O(c'L)$~congestion.

\Needspace{10\baselineskip}
\subsection{Partition and error bound}\label{dc:aux}
Use a reciprocal power of two $\phi$ with $L\le1/\phi\le A^{O(1)}$. Give each vertex at least $G$ permanent ports. We split pieces along cuts of sparsity at most $4\phi$, maintaining a report $a_C(v)$ at every vertex. For every $p,f$ some center $z_C$~satisfies
\[
 \sum_{v\in C}\nu(v)|p_v-a_C(v)-z_C|_f
 \le(\mathcal Y/\phi)\sum_{e\in E(C)}|w_p(e)|_f.
\]
Each split decreases $\sum_C\nu(C)\log\nu(C)$ by at least the smaller volume. Inserting ports increases the sum by at most its increase in a single piece of total current volume. Thus smaller volumes sum to at most $8LM$, and at most $32L_+\phi M$ units are~cut.

For a matching with at most two labels per port use capacity $2/\phi$ each way for $\lceil100L/\phi\rceil$ blocking phases. If $k>0$ pairs remain, the two residual balls to a third of this radius are disjoint. Within the smaller one some step grows by at most a $\phi$ fraction. By \eqref{dc:ball} this gives a shore of volume at least $k/2$, at most half, with sparsity at most $4\phi$.

\hd{Anchors}
At volume $s$ round vertex counts up to multiples of $G$ for matching,
designating one label per port ($\le2s$ labels). Let $\Delta=O(L)$
bound degree and number of matchings, $\Delta\ge20L$, and~set
\[
 J_*=\ceil{L C_f},\quad C_0=4\Delta/\phi,\quad H_*=\ceil{100L/\phi},
 \qquad D_1=16\Delta J_*(H_*+4).
\]
Route each matching as above. If $k>s/(\Delta J_*)$ pairs remain,
split at the cut of smaller volume at least $k/2$ and restart both
sides. Otherwise complete arbitrarily. Spoil the added pairs and
paths longer than $D_1$. This spoils at most $2s/J_*$ edges since
total path length per matching is at most $2s(H_*+4)$.
Use the signed path readings, zero elsewhere, and keep inverse lists.
Full decompositions have congestion at most $C_0$.

On later splits restart the smaller side. Count added or departed
ports by $i$, lost physical edges including crossings by $j$,
excluding edges internal to departing vertices. Spoil all matches
losing edges or labels. Restart before repairing if
$2\Delta i+C_0j\ge s/J_*$, so at most $3s/J_*$ matches are spoiled.
Ports with surviving designated labels are anchors. By
Lemma~\ref{dc:labels} at most $3C_fs/J_*+i$ ports lack anchors.
Writing $E,B$ for the sum and maximum of internal losses, anchor
losses about one center have sum $\le C_f C_0 E$ and maximum
$\le C_f D_1 B$ by congestion and length. Extend $p$ arbitrarily
to departed~vertices.

\hd{Borrowing estimates}
Route one task per nonanchor, merging equal nominal batch sizes
as in binary addition. Reroute live tasks on a merge and leave
holes on withdrawal. A size-$k$ batch has edge capacity $1/\phi$
each way and sink~quota
\[
 c_k(v)=\ceil{(L^{-2}+8k/s)\nu(v)}
\]
at $v$. Cancel departed tasks and requeue surviving tasks losing
paths or sinks, including on cuts. Use the next batch for~requeues.

Start heights at zero, absorbing supplies on arrival up to the quota.
At a lowest vertex with excess and height below $H_*$ push a unit
along a residual arc to height one less or, if impossible, raise
height by one. Residual arcs thus drop at most one level. A receiver
had no excess, so excess never exceeds port count. For
$S_i=\{v:h(v)\ge i\}$ saturated sinks give
$\nu(S_1)\le\min(L^2k,s/8)$. For $i\ge2$, arcs out of $S_i$
leaving $S_{i-1}$ are saturated and net outflow is at most initial
supply, so
\[
 |\partial S_i|\le\phi\nu(S_i)+2\nu(S_{i-1}\setminus S_i).
\]
If excess remains, $S_{H_*}$ is nonempty. Find from level counts
some $2\le i\le H_*$ with
$\nu(S_{i-1}\setminus S_i)\le\phi\nu(S_i)$, since otherwise
geometric growth exceeds current volume. Split off $S_i$,
which has sparsity at most $3\phi$ and contains all excess. Decompose the
flow into paths to sinks or excess, dropping cycles. A surviving
task ending at excess crosses the~cut.

Each push lowers excess times height summed over vertices by at
least one. Each relabel adds at most $\nu(v)$, hence there are
at most $L^2H_*k$ pushes. Current arcs need rescanning only on
relabeling, since skipped arcs cannot become admissible earlier.
Bucket excesses by height. The minimum drops at most one per push,
so upward scans cost at most the pushes plus $H_*$. Only positive
heights require incidence scans. This gives $O(kL^3/\phi)$ time
including~decomposition.

Requeue paths longer than $D_2=L^4H_*$, at most $k/L^2$ per
batch by the push bound. Up to a first excess over $10L$ batches
each arrival contributes to at most $10L+1$ nominal sizes by
doubling. Thus long paths account for an $O(1/L)$ fraction of
arrivals. All others number at~most
\[
  3C_fs/J_*+(10L+2)i+2(10L+1)j/\phi\le(3C_f+3)s/J_* .
\]
Indeed each lost unit interrupts at most $2/\phi$ paths per batch,
including one in progress, and each withdrawn port costs at most
one sink per batch by rounding. Since $J_*\ge LC_f$, arrivals
total $O(s/L)$, fitting in fewer than $10L$ binary digits.
The sum of the current nominal sizes is bounded by the number of arrivals. Hence
\[
   \sum_k c_k(v)\le 10L+O(\nu(v)/L)\le\nu(v)/32,
\]
as $\nu(v)\ge G$ even after withdrawals by~replication.

\hd{One calculation for sum, maximum and changes}
Start at report zero. For $d=\ceil{\log(16s)}$ successive layers
an anchor supplies its fixed prediction, a task from $v$ to $w$
the preceding report at $w$ minus the path reading. Keep inverse
lists for these dependencies. At each vertex
initialize at the median and refresh after edits totaling a quarter
of the previous count, counting a replacement twice. At least a
fifth of current samples lie on either side. Process in layer order
and deliver the last~report.

Truncate $f$ at the largest individual final loss $\lambda$ about
the anchor center. Total volume-weighted truncated losses~satisfy
\[
 Z_0\le2s\lambda,\qquad
 Z_j\le5(C_f C_0 E+20LE/\phi+Z_{j-1}/32)
\]
by congestion and the sink quota. Since $Z_d\ge\lambda$, the
initial term contributes at most $Z_d/4$. This proves the desired
sum bound without truncation on the final reports. For the maximum,
let $V_j$ be vertices with untruncated loss above $(C_fD_1+jD_2)B$.
A fifth of their samples require destinations in $V_{j-1}$.
Thus $\nu(V_j)\le5\nu(V_{j-1})/32$ and $V_d$ is empty.
Each expression adds at most $d$ paths to one~anchor.

If $B_0$ counts sample edits per layer excluding those from earlier
reports, including initialization, the refreshed volume satisfies
$W_j\le5B_0+10W_{j-1}/32$, $W_0=0$. Indeed the new count is at
most five times intervening edits, and a changed report replaces
at most a $1/32$ fraction of its volume in samples downstream.
Thus all layers cost $O(LB_0)$ sample operations, including
linear selection on~refresh.

\hd{Total cost and expansion}
Smaller volumes sum to $8LM$ at most, giving $O(ML)$ port events
and $O(M)$ unit losses. Failed starts charge $2\Delta J_*$ times
smaller volume, later restarts $O(\Delta J_*)$ per port event
and $O(C_0J_*)$ per loss. Thus starts, task arrivals and report
volume total $M\mathcal Y/\phi$, since each arrival participates
in $O(L)$ batches. Time is $M\mathcal Y/\phi^2$. In matching
phases use capacity counters, scanning $O(s)$ entries per phase
and charging unit paths by length, at most $O(H_*)$ per~supply.

For zero readings all reports vanish. Taking $p=\mathbf1_S$ and
absolute loss proves~\eqref{dc:expand} with $\gamma=\phi/X^{O(1)}$.
When only one extra port per vertex is available replicate each
port and unit $G$ times, applying bundle edits before repairs.
Cut and fit bounds divide back by $G$. With $GM\le N^8/4$ this
respects the label bound and takes $MA^{O(1)}$~time.

\hd{Earlier comparisons}
For $L\le1/\phi\le2^{O(a)}$ the bounds apply also to the local
choices $\sqrt L\le a=o(L)$ of Part IV. In Section~\ref{sp:stars}
we have $r_0=\Omega(L^{1/4})$, so $u=O(r_0)$ and both work and
loss per port fit $F$. This gives~\eqref{sp:physical}. The maximum
bound holds for earlier comparisons since adding copies of current
rows cannot increase their~maximum.

\Needspace{10\baselineskip}
\subsection{Static fitting with short expressions}
For $l(v)\le l\nu(v)$ selected positions take $R$ labels per position. Reroute the matchings of Lemma~\ref{dc:labels} with capacity $\lceil8Rl/\gamma\rceil$, using short paths and shortened estimates. Assign path weights and take medians at each vertex. By congestion and division by $R$, for some center $z_C$,
\begin{equation}\label{dc:fit}
 \sum_{v\in C}l(v)|p_v-a_C(v)-z_C|_f
 \le X^{O(1)}(1+l/\gamma)\sum_{e\in E(C)}|w_p(e)|_f.
\end{equation}
Empty selections need no fit. Work per port and terms per output are $A^{O(1)}$ for the $l$~below.

\Needspace{12\baselineskip}
\section{A common recovery from cycle bounds}\label{do:win}
We combine prices computed separately on overlapping ranges of
cycle labels. The combination uses one sort per~range.

\begin{lemma}\label{sr:prefix}
Let $A+\nabla z\ge0$ and $A+\nabla b\ge-\delta$, $\delta\ge0$.
On the $r$ vertices incident to nonloop arcs one can compute
a feasible price $b'$ with
$-\max(0,r-1)\delta\le b'-b\le0$ using only these $r$
pairs of labels and $\delta$, in $O(r\log(2+r))$~time.
\end{lemma}
\begin{proof}
Keep other vertices unchanged and sort by $d_i=b_i-z_i$
in nondecreasing order. Take
\[
                t_i=\max_{j\le i}\{d_j-(j-1)\delta\},
                     \qquad b'_i=z_i+t_i .
\]
Since $d_i-(i-1)\delta\le t_i\le d_i$, the displacement
has the required bound. On $uv$ with $t_v\le t_u$ use
feasibility of $z$. Otherwise $v>u$ and a maximizing
index for $v$ is greater than $u$. Thus
$t_v-t_u\le d_v-d_u-\delta\le A_{uv}+z_u-z_v$.
Keeping the maximizing index permits the assignment
$b'_i=b_j+z_i-z_j-(j-1)\delta$ with only one old~label.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Two overlapping bands}
Use a local power of two $N\ge2(n+m+1)^2$, $L=\log N$,
and nonnegative labels $L_e$. Let $N^8\le A_0\le N^{O(1)}$ be an integer power
of two. Suppose every simple directed cycle~satisfies
\begin{equation}\label{eq:bandcycles}
              \max_{e\in C} L_e\le w(C)\le A_0\max_{e\in C}L_e .
\end{equation}
Work inside strong components. Use the new~labels
\[
                         l_e=\min_{C\ni e}\max_{f\in C}L_f .
\]
This is the larger of $L_e$ and the first threshold merging the
two endpoints in the component tree of Appendix~\ref{app:model}.
Witness cycles preserve all cycle maxima and make every weak
component at every threshold strong. If this already holds for the input labels, $l_e=L_e$ for every~$e$.

Zero-source distances give a feasible price $X$, so witnesses
give $0\le w_X(e)\le A_0l_e$. On an undirected minimum spanning
forest for $l$ choose $P$ making $x=w+\nabla P$ vanish. Along
the forest path for $e$ all labels are at most $l_e$.
Telescoping $P-X$ gives $|x_e|\le nA_0l_e$.

Starting at the largest positive label $T$~put
\[
 K_f=A_0^2,\quad R=T/K_f,\quad h=R/K_f,\quad u=R/N^4 .
\]
Contract components at $h$ and retain $h<l_e\le T$, including
loops. Continue at the largest positive label at most
$R$, stopping if none. Each positive arc occurs at most twice,
once in an upper band $R<l_e\le T$.

\begin{lemma}[Combining the bands]\label{lem:bands}
Suppose each quotient comes with a price $z$ such that
$x+\nabla z\ge-u$. We can construct a feasible price using
$O(n\log(2+n)+m)$ operations on the prepared quotients and
one threshold test per retained arc. These operations exclude
forming common integer multiples for comparisons. There are at
most $4n$ nonisolated quotient vertices in all, counting only
incidences with~nonloops.
\end{lemma}
\begin{proof}
The retained forest spans the incident components and each
forest edge occurs at most~twice.

Keep a correction $b$, initially
zero, constant on components at $R$, with $x+\nabla b\ge-\lambda$
on $l\le T$, taking $\lambda=nA_0T$ initially and the previous
$u$ thereafter. Apply Lemma~\ref{sr:prefix} on the quotient to
$A=x+u$, $\delta=\lambda$. The new correction $b'$ moves at most
$n\lambda$ and leaves slack at least $-u$ even below the window,
where corrections cancel and $x_e\ge-nA_0h$.

Select arcs with $x+\nabla b'\le R/N$. A simple selected quotient
cycle lifts by simple paths in the contracted components to a walk
of cost at most $nR/N+n^3A_0h<R$. By~\eqref{eq:bandcycles} its
decomposition excludes upper-band arcs, also ruling out selected
upper-band loops. Subtract $R/N^2$ times the increasing topological
index of each selected strong component starting at zero.
This never decreases the slack of a selected arc.
A selected upper-band arc crosses components and gains at least
$R/N^2$, leaving slack at least $R/N^2-u$. Unselected arcs keep slack $>R/N-nR/N^2\ge R/N^2$.

The next $R$ is at most $h$, preserving constancy and bounding
the next component shift by $nh/N^2\le nu$. All later losses
combined are at most $4nu/(1-1/K_f)<R/N^2-u$, preserving the
upper band. Zero labels keep zero slack. Thus $P+b$ is feasible.
Order merger-tree leaves consecutively under each node. Use a
binary interval tree for range assignments and point queries,
reading all old quotient labels before writing any and skipping
vertices with no nonloop incidence. This gives the
stated~cost.
\end{proof}

\Needspace{.47\textheight}
\begin{lemma}[Forest readings]\label{lem:history}
It suffices at a top label $T$ to have a price $p$ with
$y=w+\nabla p\ge-h$ on $l\le T$ and to know $y$ only on the
retained forest edges, to absolute error $h$.
\end{lemma}
\begin{proof}
Integrate these readings on the retained forest to define $z$,
using that $x$ is zero on its edges. A contracted forest edge
has $|\nabla(p-P)|=|y_e|\le(A_0+n)h$ by a witness cycle.
Thus on every retained edge, including~loops,
\[
 |x_e+(\nabla z)_e-y_e|\le n(A_0+n+1)h=o(u).
\]
This is the sum of reading errors and omitted differences on its
forest path. Hence $x+\nabla z\ge-u$ as~required.
\end{proof}

\hd{Arithmetic}
With a common integer multiplier $Q'$ for labels, use units
$\Delta=K_f^2Q'$ when the readings are multiples of $h$.
All thresholds, shifts and initial errors in the construction
then have integer multipliers on $Q'T$. Each assignment from
Lemma~\ref{sr:prefix} inherits one old expression and adds only
fresh terms and an integer multiple of the tolerance, so all
expressions have polynomial size. Shift the original strong
components by zero-source distances in their condensation in the
scaled reduced costs. The final reweighted search needs only a
realizing tree, on which summing the original weights gives the
exact, unscaled~distances.

\Needspace{14\baselineskip}
\subsection{One integer search for all bands}\label{app:recovery}

\begin{proposition}\label{sr:windows}
Given nonnegative labels satisfying~\eqref{eq:bandcycles} as
$D_{\rm lab}L_e$ with a common polynomially bounded positive
integer multiplier, a feasible price, exact distances and a
shortest-path tree on reachable vertices take
$O((m+n)L^3\ell^2)$ deterministic time. One call of
Lemma~\ref{sr:int} suffices, with $O((m+n)L)$ other~work.
\end{proposition}
\begin{proof}
Enlarge any polynomial upper factor $A_0\ge1$ as needed to
the prescribed power of two. On disjoint copies of the quotients
use~integers
\[
            y_e=\ceil{x_e/a}+n,\qquad a=NA_0h .
\]
Each contracted component has simple connecting paths of
$x$-cost at most $n^2 A_0 h\le na$. A closed quotient walk
of $j$ arcs lifts using $j$ such paths. The lift has nonnegative
cost, so the quotient walk has $x$-cost at least $-jna$ and
therefore nonnegative $y$-cost. Moreover
$|y_e|\le K_f^2+n+1$. Discard loops and isolates and apply
Lemma~\ref{sr:int} to the union, giving isolates distance zero.
With distances $d$ take $z=ad$ on each quotient. Since
$ay_e\le x_e+(n+1)a\le x_e+u$, Lemma~\ref{lem:bands} applies
including on discarded~loops.

Sorting and binary ancestors locate quotient endpoints. In
units $\Delta=K_f^2D_{\rm lab}$, $a$ is represented by $NA_0(D_{\rm lab}T)$.
Descending through its doubles up to the polynomial ratio bound
computes $-\floor{-x_e/a}$ in $O(L)$ time, also sufficient for
scaled products $ad$. A final scaled zero-source closure and
summing original costs on its forest give an unscaled~price.
\end{proof}

\bookmarksetup{startatroot}
\partline{Part IV}{Sparse graphs}
\renewcommand{\runningpart}{Sparse graphs}
\Needspace{12\baselineskip}
\section{The computation at small average degree}\label{app:sparse}

Use a local power of two $N=2^L$ between $2^{20}(n+m+2)^2$ and
twice this number, $\ell=\lceil\log L\rceil$ and $L_+=2^\ell$.
Use~\eqref{eq:fixedA} with $x_0^4<L_n^3$. Thus
$\lceil\sqrt L\rceil\le a\le L/\ell^2$. Put
\[
 H=2^{\lceil\sqrt L\rceil},\qquad r_0=\lceil L/a\rceil,\qquad
 P=2^{p_0a},\qquad D=m+nP .
\]
Use $F=2^{O(r_0)}$ for factors affordable on all $D$ items,
absorbing $2^{O(\ell^2)}$. We can spend $H^{O(1)}$ per item on
$D/P$ items by choosing $p_0$ last, still with $P=N^{o(1)}$.

\begin{proposition}\label{sp:base}
On the reduced graph the deterministic computation takes
$O(DF)$ operations, including the extraction of a price or a negative
cycle. The exponent constant in $F$ is independent of $p_0$.
\end{proposition}

We prove the proposition in this section. Each original arc
has a residual and two contributions from a smaller graph. We first describe the
graph and the potential that pays for its changes, then analyze the
steps and the stopping rule. The remaining sections of this part
give the algorithms used on the smaller graph.
Section~\ref{app:calibration} maintains a representative of the
weights. Section~\ref{app:fitting} fits the tables needed at phase
starts. Sections~\ref{app:gradient} and~\ref{app:cover} implement
the search for a~gradient.

\Needspace{10\baselineskip}
\subsection{Two edges per original arc}\label{sp:stars}

The original arcs are called rows. Write $T_e,u_e,u^0_e$ for the
scale, multiplicity and base multiplicity of a row. They start at
one and increase by powers of two. The scale is at most $N^{10}$.
Removal is permanent. Over any execution prefix~put
\[
 W_0=m+\sum_e\max u^0_e,\quad W=\sum_e\max u_e,\quad
 D'=D+W_0,\quad R'=D'/P .
\]
The estimates initially assume $D'\le N^4$. We will prove the
stronger bound $D'=O(D)$ up to and including the first~excess.

For each dyadic $T\le N^{10}$ maintain $10L$ graphs, numbered by
$j$. In each graph $G_{T,j}$ give every vertex $P$ permanent ports.
Install $u_e$ copies of $e$ while it is present, has $T_e\le T$ and
has never been cut in this graph. Use the partition of Section~\ref{dc:aux}
with $\phi=2^{-10\lceil\log(2L)\rceil}$. All copies have identical
endpoints and weight. Cutting a row removes it from the graph and
doubles its global multiplicity~once.

Raise $u_e$ also whenever
necessary to keep $u_e\ge u^0_e$. Before refining a graph remove all
ineligible rows and bring the multiplicities and ports up to date.
An increase is internal to the old piece, since the row has been
there from the start. A cut changes the multiplicity of a row already
removed locally. Queue its changes to the other graphs. An uninitialized
graph starts with the latest multiplicities.

In each piece $C$ add a center and stars $b=xC$ of length
$T_b=T$ and weight $z_b$ the negative report at $x$. A star
keeps its name $(x,T,j)$ and cumulative endpoint volume $\nu_b\ge P$.
On center splits only the largest child inherits the old name,
independently of partition identifiers. Thus each star changes
center $O(L)$~times.

For every price $p$ and
every $f(t)=\min(t,h)$, $0<h\le\infty$, the centers can be priced so
that in a~graph
\begin{equation}\label{sp:physical}
 \sum_b\nu_b f(|z_b+\nabla p_b|)
 \le F\sum_{e\in G_{T,j}} u_e f(|w_e+\nabla p_e|).
\end{equation}
Here $\nabla p_b$ abbreviates $(\nabla p)_b$. Moreover if
$|w+\nabla p|\le KT$ in that graph at any earlier delivery, the
current values of $z_{xC}+p_x$ in a common piece have range $O(FKT)$.
Projecting a center price onto this range maintains the first
inequality. These properties hold also with all weights set to~zero.

\hd{Feedback}
The requested multiplicities for the star graph are
$\ell_b=\lceil\nu_b/P\rceil$. The prices $p_b$ of Sections~\ref{gr:matrix} and~\ref{cv:finish} for its
gradient representation are nondecreasing, with $p_b\ge\ell_b$ and
$\sum_b p_b\le G_1\sum_b\ell_b$ for fixed $G_1=H^{O(1)}$.
At the physical endpoint raise the number of extra ports to $\lfloor Pp_b/(64G_1)\rfloor$. The price depends only on
the topology and the multiplicities. If $M$ is total cumulative
volume over all graphs, these requests, including pending ones,
use at most $P\sum_b\ell_b/64\le M/32$ ports. At~stability,
\[
       \nu_b/P\le\ell_b\le p_b\le128G_1\nu_b/P .
\]
Each installed row contributes at most its maximum multiplicity
per graph. The increase on a cut is exactly the number of copies cut.
Since each port can be charged on a smaller side at most $O(L)$~times,
\[
   M\le O(L^2)(nP+W)+M/32,\qquad W\le W_0+O(\phi LM).
\]
Thus $W=O(D')$ and $M=O(L^2D')$. Include the pending batch in these
inequalities to rule out a first violation. Each nonempty batch
installs a port or raises a multiplicity, proving~termination.

\hd{Path and mass}
Use a graph $G_{T_e,j}$ still containing $e=xy$. Retain the current
choice while possible and take the least available index otherwise.
Losing every copy at a scale would imply $u_e\ge2^{10L}$. There are
$O(L^2)$ intervals of constant choice for a row. Write $B$ for the
linear map sending a star vector $v$ to $(v_{xC}-v_{yC})_{xy}$. Set
\[
 r=w-Bz,\quad \mu_e=u_e/P,\quad \alpha_e=\mu_e/T_e,\quad
 C_b=L_+^{16}\ell_b/T_b,\qquad \|v\|_C=\sum_b C_b|v_b|.
\]
In each row both star lengths are $T_e$. The incident masses sum
to at most $\nu_b/P$ on each star, and
$\sum_b C_bT_b=O(L^{18}R')$. Apply~\eqref{sp:physical} with
$f(\cdot/T)$, multiply by $2L_+^{16}/P$ and sum over graphs.
The triangle inequality for $f$ gives an extension $y$ of every
physical price $p$~with
\begin{equation}\label{sp:fit}
 \sum_b C_bT_b f(|z_b+\nabla y_b|/T_b)
 +\sum_e\mu_e f(|r_e|/T_e)
 \le Y_0\sum_e\mu_e f(|w_e+\nabla p_e|/T_e),
 \qquad Y_0=2^{O(r_0)} .
\end{equation}
Use this also with zero weights. The total volume of edited reports
and changed names is $O(FD')$. As $\nu_b\ge P$ and the sum of all
increases of $\ell_b$ is $O(L^2R')$, the number of star edits is
$O(FR')$. Keep a list of current users of each star. A change of
weight requires notifying at most $\nu_b$ copies. A residual
version ends when its weight, graph, scale or multiplicity changes.
The sum of $\mu_e$ over all versions is $O(FR')$, by the volume bound,
the $O(L^2)$ choices and the geometric increases in~multiplicity.

\Needspace{10\baselineskip}
\subsection{A potential for three readings}\label{sp:potential}

Maintain three slots per row. For a signed motion $d$ of the
residual or of one of its stars, add $3d$ to the corresponding
slot. On resetting, replace all three slots by their mean $s$.
Changing a graph or a report does not change any reading. Write $a_e$
for the mean at the preceding reset, and $t_e$ for the largest such
mean to date, with $T_e$ its downward dyadic rounding. Start with
all slots, $a_e,t_e$ and a record $v_e$ equal to~one.

At a reset
with $s\ge N^{10}$ retire the row, freezing its contribution before
the reset. Otherwise put $a_e=s$. If $s>t_e$ set $t_e=s$, $v_e=1$.
In the other case replace $v_e$ by $(t_e/s)^L$ when the latter
differs from $v_e$ by more than $v_e/128$. Add the old record in
this last case to a counter $I$. Increase $u_e^0$ minimally in
powers of two to ensure $v_e\le L^8u_e^0$.

Suppress the row index, write $a$ for its last mean and $s_k$ for
its slots. Define
\begin{align*}
 j(x)&=(t/x)^L,\quad
 \Psi(x)=\ln t+\frac{1-j(x)-(j(x)-v)^2/(4v)}L,\quad
 \Theta(x)=\Psi(x)+4u\ln(16x),\\
 D_e&=a\Theta'(a)=j(a)(1+j(a)/v)/2+4u,\\
 p_*&=64L,\quad y_k=\min\{s_k/a-1,1/(4p_*)\},\\
 \Phi_e&=\frac1P\left(\Theta(a)+
                  \frac{D_e}3\sum_{k=0}^2(y_k-2p_*y_k^2)\right),
 \qquad h_{e,k}=\frac{D_e}{Pa}(1-4p_*y_k).
\end{align*}
The algorithm uses only the latter derivatives. Write $h_e=h_{e,0}$
for the residual derivative. Set $\rho$ to the downward dyadic rounding
of $\eta/L^{24}$ with $0<\eta\le1/1024$. Reset after the simultaneous
step whenever $|s_k/a-1|\ge\rho$ for some $k$. A trigger at $\rho/2$
is allowed. Choose the three step bounds below so that
$1024\max(\theta_n,\theta,\delta_0)\le\rho$.
The actual negative increment of a slot is then at most $\rho a/8$
in magnitude, including the rounding error. Until the trial limit below we have $v\le N^3$ and
$|j(a)/v-1|\le1/128$. Hence
\[
 T/16\le a\le t<2T,\quad
 \alpha_e\le h_{e,k}\le L^{12}\alpha_e,\quad
 |h_{e,k}-h_e|\le\eta\alpha_e .
\]
Indeed $t/a\le(2N^3)^{1/L}<9$ and $4u\le D_e\le 2L^8u$
by the record and multiplicity rules. The last bound follows
from $|y_k-y_0|\le2\rho$ when the derivatives are read, after any
required reset and before the next step.

Direct differentiation gives
$\Psi'(x)=j(x)(1+j(x)/v)/(2x)$ and
$|\Theta''(x)|\le(2L+1)\Theta'(x)/x$. For $|y|\le1/(4p_*)$,
$a\Theta'(a(1+y))$ lies between $D_e/2$ and $2D_e$ and has derivative
of magnitude at most $2p_*D_e$. Integrate and use monotonicity for
positive overshoots, then average by concavity. This~gives
\[
       \Theta(s)/P-\Phi_e\ge (D_ep_*/(3P))\sum_k y_k^2.
\]
Thus each nonretiring reset gains at least $\mu_e\rho^2/4$.
Increasing the maximum and refreshing the record gains
$(j-1-\ln j+(j-v)^2/(4v))/L$ in $\Psi$, with $j=(t_{\rm old}/s)^L$.
Replacing just the record gains $(j-v)^2/(4Lv)\ge v/(2^{16}L)$.
A new record is at most twice the old one since the mean drops by
at most a $2\rho$ fraction. A new maximum record requiring an increase
of the base multiplicity is therefore paid by the corresponding term of $I$.
The potential is increasing in $u$ at delivery, since $a\ge1/9$
and $|s_k/a-1|\le\rho$. Including frozen rows, the initial potential
is nonnegative~and
\begin{equation}\label{sp:upper}
 W_0\le2m+4I/L^8,\qquad
 \Phi=\sum_e\Phi_e\le O(L)R'-\frac1{2LP}\sum_{\rm live}j(a_e).
\end{equation}
Indeed the positive slot contribution is bounded by
$(2j(a)+4u)/(512LP)$, using $y-2p_*y^2\le1/(8p_*)$ even at retirement.
The term $-j(a)/L$ in $\Psi$ absorbs its first~summand.

\hd{Aggregating the derivatives}
Write $H_b=\sum_e B_{eb} h_{e,k(e,b)}$, using the slot for $b$
in row $e$. Give the gradient search the rounded vector
$y$ with $|y_b-T_bH_b|\le(\tau_0/64)\ell_b$. We have
$|y_b|\le2L_+^{12}\ell_b$. Its stopping test~implies
\begin{equation}\label{sp:stop}
             |\langle H,\nabla q\rangle|\le\tau\|\nabla q\|_C
                   \quad\text{for all }q
\end{equation}
when $(8J^2\cdot128G_1+1)\tau_0\le\tau$, where $J$ is the
representation bound in Section~\ref{gr:pure}. On a pure step with motion $\Delta$,
budget $\beta$ and representation potential $F_w$ its guarantee~gives
\[
 \langle H,\Delta\rangle-\Delta F_w\ge(1/2-1/64)\tau_0\beta,\quad
 \sum_b\ell_b|\Delta_b|/T_b\le\beta,\qquad |\Delta_b|\le\delta_0T_b.
\]
The gain for motion $d$ in one slot is at least
$h_{e,k}d-L^{20}\mu_ed^2/T_e^2$, since its derivative changes at rate
at most $12p_*D_e/(Pa^2)$. Require also
$L^{20}\delta_0\le\tau_0/8$. The gain in $\Phi-F_w$ before resets
is at least $\tau_0\beta/4$. Replacing the representation increases
$F_w$ by at most $\delta_0 H^{O(1)}R'$ in~total.

Let $M_s$ be the sum of $\mu_e$ over nonretiring resets, $W_c$ the
sum of $\beta$ and $W_a$ the sum of $\|\Delta\|_C$ on affine steps.
Zero extend the sequence of delivered derivatives at either end. Then
\begin{equation}\label{sp:var}
       \sum_b\TV(T_bH_b)\le F(R'+M_s+W_c+W_a).
\end{equation}
Indeed attachments and resets cost $O(L^{12}\mu_e)$ each. Between
them, changes in a star derivative use only that star's motion, at
most $L^{20}\mu_e|\Delta_b|/T_b$ after normalization. Sum the incident~masses.

\hd{Updating an aggregate}
Keep a cumulative displacement $X_b$ across edits and splits.
At registration save the pointer $x_0$ and slot $s_0$. Since
$s_k=s_0+3B_{eb}(X_b-x_0)$, until reset each contribution
$T_bB_{eb}h_{e,k}$ is affine in $X_b$. Sum rounded intercepts
and slopes, subtracting exactly the stored terms on removal.
For $N^c$ bounding term counts and pointer magnitudes on the
provisional prefix, a dyadic mesh $\le\tau_0/N^{2c+1}$
gives total error $O(\tau_0/N)$. Compute $j(a)$ and individual
coefficients in $O(L^2)$ bits and $L^{O(1)}$ word operations,
without combining row~denominators.

Heap the two pointer thresholds $s_k/a=1\pm3\rho/4$, clearing
denominators. Combine simultaneous motions before enumerating
triggers, reset each row once from final readings and update its
registrations before using the sums. At batch end send a touched
star's new estimate only if it differs from its old objective by
more than $\tau_0\ell_b/128$. This guarantees the required error.
Since $\ell_b$ only increases, successive changes require true
variation $\Omega(\tau_0)$, giving
$O(FR'+\tau_0^{-1}\sum_b\TV(T_bH_b))$ objective~edits.

\Needspace{10\baselineskip}
\subsection{Choosing an affine step}\label{sp:affine}
Write $\Lambda$ for the sum of affine step lengths, zero initially.
At a completed state some physical price~satisfies
\begin{equation}\label{sp:geo}
                    |\Lambda w+\nabla p|\le4T_e
\end{equation}
entrywise. This is proved by induction below. Apply the range
property of the star estimates to $p/\Lambda$ when $\Lambda>0$.
It follows that $\Lambda |r_e|/T_e\le J_0$ for a fixed $J_0=F$,
also true at zero. Maintain on the star edges with $T_b\le 2^k$
an explicit representative $g^k=z+\nabla q^k$ by Theorem~\ref{sp:cal}. At the last level write $g=g^k$,
$M_g=\sum_b C_bT_b|g_b|$. This sum dominates both $\|g\|_C$
and every $|g_b|$ since $C_bT_b=L_+^{16}\ell_b$ and $T_b\ge1$.
Apply the fitting bound to the whole graph and restrict a
whole-graph representative to each subgraph to~get
\[
       \Lambda M_g\le N^{O(1)},\qquad \max_{k,b}|g_b^k|\le N^{O(1)} M_g .
\]
All denominators in this construction are discrete multiples of
a common power of two or single positive real~registers.

\hd{Recording the length}
Store every step as $d=a_d/D_d$ with a positive integer numerator
and a positive real denominator. Clear dyadic factors into the
denominator. This notation requires no real division. Keep the
largest actual step $d_*$ and an integer $b$ encoding
$\widehat\Lambda=b d_*/Z$, with $Z=N^{c_2}$. Set $b=Z$ on the
first step. For $d\le d_*$ add $\lfloor Zd/d_*\rfloor$ to $b$.

For $d>d_*$ set $b=Z+\lfloor b d_*/d\rfloor$ before replacing $d_*$.
The estimate increases monotonically, and after $i$ steps
$0\le\Lambda-\widehat\Lambda\le i d_*/Z$. The stored denominator
always belongs to one actual step. Put $\epsilon=N^{-c_1}$,
choosing $c_1$ larger than the fixed polynomial exponents for
prefixes and sizes, then $c_2$ sufficiently large in terms of $c_1$
and those~exponents.

\hd{Endpoint tables}
Continue an unfinished phase through pure steps, splits and
feedback. Let $(Y,\sigma)$ be the last completed table and
multiplier, initially zero. While $\widehat\Lambda M_g\le\epsilon$
use residual steps, retaining this pair through all edits.
Otherwise start a phase~with
\[
 \Gamma=\frac{2\floor{Z\widehat\Lambda M_g}}{ZM_g},\qquad
 \sigma^-=\frac{\floor{Z\sigma M_g}}{ZM_g},\qquad
 \sigma^+=\sigma^-+\Gamma .
\]
Take $Y^-=Y$ and compute $Y^+$ for $\sigma^+z$ by
Section~\ref{sp:changes}. At the end save $(Y^+,\sigma^+)$.

After $i$ steps
$\widehat\Lambda\ge(1-i/Z)\Lambda$ and $1/(ZM_g)<\Lambda/(Z\epsilon)$.
Thus $\Lambda\le\Gamma\le2\Lambda$ since $i/Z+1/(Z\epsilon)<1/2$
on the provisional prefix. The length at least doubles
and the invariant $\sigma\le2\Lambda$ persists, since
$\sigma^+\le2\Lambda+\Gamma$. Split the phase into $Q$ equal
steps with $Q$ the next power of two above $J'/\theta$.

Use $d=\Gamma/Q$,
$\Delta=(Y^+-Y^-)/Q$ on the stars and $dr_e$ on the residual.
Here $J'=F$ dominates $2J_0$ and the normalized table differences
by Section~\ref{sp:changes}. Since $\Gamma\le2\Lambda$, both motions are bounded by
$\theta$ times the corresponding scale. The phase length and its two
tables are registered before processing any induced~changes.

\hd{A residual step}
Put $x_e=|r_e|/T_e$ and $A_*=\gamma\theta_n/(4\epsilon)\ge1$,
using dyadic parameters. If $M_g=0$ and the mass of nonzero
residuals is at most $\gamma$, stop with $t=0$.
Otherwise take the unique positive solution and step~length
\[
        A_*M_g+\sum_e\mu_e\min(x_e,t)=\gamma t,\qquad
        d=\theta_n/t .
\]
This choice gives $dM_g\le4\epsilon$. In both cases put
$S=\{e:x_e>t\}$ and $I'=E\setminus S$. Thus
\begin{equation}\label{sp:root}
 \|g\|_C+\sum_{I'}\mu_e x_e+\mu(S)t\le\gamma t,\qquad
 \mu(S)\le\gamma .
\end{equation}
A negative residual in $S$ gives the certificate below. Otherwise,
unless stopping, take zero motion on the stars and $dr_e$ on
residuals. The error relative to $dg$ has $C$-norm and maximum
at most $4\epsilon$. Omit a row with $dr_e>N^{20}$ immediately,
including its positive increment only in the~analysis.

After division by $t$ the left side decreases continuously to zero,
strictly after any initial plateau. The stopping rule excludes a
plateau at or below $\gamma$. Store positive keys in a balanced
tree with subtree sums of $\mu_e$ and $\mu_ex_e$, and keep $M_g$
by the same rule. Testing the equation at a key determines the
search direction. Hence we~obtain
\[
            t=\frac{A_*M_g+\sum_{I'}\mu_ex_e}{\gamma-\mu(S)}
\]
with positive denominator. Equal keys lie in $I'$. This represents
$d$ in the required inverse form. Enumerate $S$ by descending
key in linear time in its size plus a polylogarithmic search~cost.

\Needspace{10\baselineskip}
\subsection{Comparison prices at phase starts}\label{sp:projection}

\begin{lemma}\label{sp:compare}
Consider any subsequence of states satisfying~\eqref{sp:geo}
on which $\Lambda>0$ at least doubles. There are prices $p_j$~with
\[
        \max_e\sum_{j:e\ {\rm live}}
         |\Lambda_j w_e+(\nabla p_j)_e|/T_e^j=O(L^6).
\]
\end{lemma}
\begin{proof}
Fix nonnegative edge weights $b_e$. A tenure $(e,u)$ is the
interval on which $e$ has scale $u$. Give it weight $b_e/u$ and
put $M=\sum_{e,u} b_e\le O(L)\sum_e b_e$. Give each vertex mass
$M/n$ plus the incident summands, totaling at most $3M$. Assume $M>0$.

For each dyadic radius $r$ from $1/2$ to at least $nN^{10}$ construct
refining partitions of weak diameter at most $r$. Charge each
tenure separated while present, including separations preceding it.
The total weight charged is $O(L^2)M/r$. Indeed, in an offending
piece take two vertices farther apart than $r$ in the current
undirected metric. One radius-$r/3$ ball meets the piece in at
most half its mass. Intersect its concentric subballs with the
piece, calling the results $B(x)$. Divide $[0,r/3]$ into
$\ceil{\log(3n)}+1$ equal~intervals.

On some interval $[a,b]$
the mass at most doubles. Integrate the crossing weight, counting
all present and future tenures. Each edge crosses over length at
most its present scale, no larger than any future one. Its nearer
endpoint lies in $B(b)$, so the integral is at most that set's mass.
Some cut costs $O(L/r)$ times the smaller mass. Each point lies
on smaller sides at most $O(L)$ times. Intersect each partition
with all coarser ones, keeping the same bound by geometric summation.
Use connected components at the~top.

Choose representatives backwards through time, inheriting from
the largest child at a split. At each level a point changes
representative $O(L)$ times. From each representative to its
parent representative use a shortest path at the last state of
their consecutive pairing. It remains valid with no greater length
at earlier states. Set $p_j(v)$ to $-\Lambda_j$ times the signed
weight up these paths from $v$. On a tenure, the two routes from
the ends are constant on $O(L^2)$ intervals. On each, absolute
residuals sum to at most twice the last by doubling. At that last
state~\eqref{sp:geo} applied to the closed walk bounds the residual~by
\[
 4\left(u+4\sum_{r:\ e\ {\rm separated\ at}\ r} r\right)
\]
since common path segments cancel. Multiplying by $b_e/u$ and
summing gives $O(L^2)(M+\sum_r r\,O(L^2)M/r)=O(L^6)\sum_e b_e$.

The vectors of time sums from these finitely many path choices
have a convex combination below the asserted bound coordinatewise.
Otherwise separation from that downward closed box gives a
nonnegative normal contradicting the weighted estimate. Average
the prices and use~convexity.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Table changes and their cost}\label{sp:changes}

The lengths $\Lambda_j$ at successive phase starts at least
double. By Lemma~\ref{sp:compare} choose prices $p_j$ for which
$D^j=\Lambda_j w+\nabla p_j$ satisfies
$\sum_{j:e\text{ live}}|D^j_e|/T_e^j=O(F)$ for each row.
Extend $p_j/\Lambda_j$ to the centers and multiply the result by
$\sigma_j^+$. By~\eqref{sp:physical} with the identity loss this gives
a table $y^j=\sigma_j^+z+\nabla x^j$~satisfying
\begin{equation}\label{sp:y}
 |y_b^j|\le J_1 T_b,\quad J_1=F,\qquad
 \sum_{j,b}\nu_b^j |y_b^j|/T_b=O(FD').
\end{equation}
Indeed $\sigma_j^+/\Lambda_j\le4$. Divide each graph estimate by
its own $T$, use $T_e^j\le T$, sum the $O(L^2)$ graph choices and
use $\sum_e\max u_e=O(D')$.

At a phase start apply Proposition~\ref{ft:multi} to
$W^k=\operatorname{round}_{1/Z}(\sigma_j^+g^k)$ with weights $\ell_b$
and hard bound $J_1$. In each sorted table report just those terms with
$2Z\sigma_j^+|g_b^k|\ge1$. Each unchanged nonzero report can occur
only $O(L)$ times, since $\sigma_j^+$ grows geometrically up to constant
factors and its product with that entry lies between $1/(2Z)$ and
$N^{O(1)}$.

While $M_g$ stays fixed, $\widehat\Lambda M_g$ passes
from $\epsilon$ to at most a polynomial, giving $O(L)$ active
phases. Each change to $M_g$ requires a calibration update
or a change in $\ell_b$. By Theorem~\ref{sp:cal} and the port
bound, these changes, phases and reported entries together
number $H^{O(1)}R'$.
Summing the cost of the representatives over $k$ uses
$\sum_{k:2^k\ge T_b}2^{-k}\le 2/T_b$ for each edge.
With~\eqref{sp:y}, the fitting procedure gives~tables
\begin{align}
 Y^+&=\sigma^+z+\nabla q+E^+,\qquad
 |E_b^+|\le\delta T_b,\qquad |Y_b^+|\le8J_1T_b,\label{sp:Y}\\
 \sum_{j,b}\nu_b^j |Y_b^{+,j}|/T_b&\le H^{O(1)}D'. \label{sp:massY}
\end{align}
The multiplier in~\eqref{sp:massY} is fixed before $\delta,\theta$.
The time, including the nonzero lists, is $H^{O(1)}R'$ and may
depend polynomially on $\delta^{-1}$.

\hd{Errors with bounded total mass}
We may enlarge the pointwise tolerance in~\eqref{sp:Y} to~obtain
\[
 |E_b^+|\le (1+J)\delta T_b,\qquad
              \sum_j\|E^{+,j}\|_{C^j}\le H^{O(1)}R' .
\]
Indeed $Y^+-y^j=T d+E^+$ for a normalized gradient $d$ and
the original error. Apply~\eqref{gr:trim} with $\alpha=\delta$.
Replace the error by $Y^+-y^j-Td'$. Its pointwise bound follows
immediately. For its mass use
$(|d_b|-\delta)_+\le(|Y_b^+|+|y^j_b|)/T_b$ and
$p_b\le128G_1\nu_b/P$ in~\eqref{gr:trim}, then
\eqref{sp:y} and~\eqref{sp:massY}. This choice is only for the~proof.

For a surviving table of multiplier $s$, in each new piece~set
\[
 Y'_b=Y_b+\operatorname{round}_{1/Z}(s(z'_b-z_b-h)).
\]
Take $h$ the change at one star, choosing an unchanged one if
available. This common shift is a gradient. Rounding $\sigma$
at the next phase adds $(\sigma-\sigma^-)g$, bounded by $1/Z$.
Use the phase of creation throughout the table's lifetime.
There $s\le4\Lambda_0$, and comparison with the original
$p_0/\Lambda_0$ bounds both the scaled changes after
subtracting $h$ and all differences of table values in a common
descendant by $J_2 T_b$ for $J_2=F$, including~rounding.

If any magnitude exceeds $3J_2T_b$, subtract that value
throughout the piece. All magnitudes fall from above $2J_2T_b$
to at most $J_2T_b$, so charge each star a separate weight
edit since creation or recentering. This argument still applies
through any intervening residual~steps.

Carry these errors with their tables through the edits,
adding only rounding errors since common shifts are gradients.
Put $\xi_i=(E^+-E^-)/Q$ on a divided step and zero on
residual steps. Thus every divided step has
$\Delta_i-\xi_i=d_i z_i+\nabla q_i$ for some labels $q_i$.
A complete phase charges the difference of its two table errors
up to rounding on~edits.

These differences telescope across
successive phases since the intervening steps retain the table.
Including the proportional charges of partial phases bounds the
sum on any interval at a star by $O(J\delta T_b)+N^{O(1)}/Z$.
Each table is used in at most two phases. Charge its weighted
values and errors at creation by the preceding estimates and any
increase by the $O(FT_b)$ magnitude bounds on edited stars or
the new volume. Thus
\begin{equation}\label{sp:motion}
  \sum_i(\|\Delta_i\|_{C_i}+\|\xi_i\|_{C_i})\le H^{O(1)}R',
                 \qquad W_a\le H^{O(1)}R'.
\end{equation}
Full enumeration of the nonzero entries on each divided step costs
at most $QH^{O(1)}R'$.

\hd{Residual versions}
Except for the last step of a version,
$\sum_i d_i |r_e|/T_e\le J_0$ by~\eqref{sp:geo} before that last
step. Truncate the last term at one. Hence
\begin{equation}\label{sp:motionr}
             \sum_{i,e}\mu_e^i\min(d_i|r_e^i|/T_e^i,1)\le FR'.
\end{equation}
On an actual residual step each exceptional row pays at least
$\theta_n/P$ here. A final query ending the algorithm may scan
all $m$ rows once. Every residual step~satisfies
\[
       \gamma\theta_n=dA_*M_g+\sum_e\mu_e\min(dx_e,\theta_n).
\]
If the sum pays at least half, charge~\eqref{sp:motionr}, giving
$O(FR'/(\gamma\theta_n))$ such steps. Otherwise $dM_g>2\epsilon$.
Unless $M_g$ changes, the rounding bound gives
$\widehat\Lambda M_g>\epsilon$ at the next affine calculation,
which starts a phase. This accounts for all~steps.

Read residual motion by signed differences since attachment of
$\floor{Z\widehat\Lambda|r|}/Z$. Check immediate omissions before
reading the final value. Since $d_*|r|\le\Lambda|r|\le J_0T_e$
at delivery and $\Lambda|r|\le J_0T_e+N^{20}$ before a reset
or removal, errors are $N^{O(1)}/Z$. The provisional prefix
has polynomial derivatives and increments, including unreported~ones.

Choose $Z$ so their total errors in potential and row
identities are below $N^{-60}$. For $r\ne0$ heap each trigger
at $q/Z$ by $q/(Z|r|)$, comparing with other keys or lengths by
cross addition. Together with the star heaps this takes
polylogarithmic time per edit or trigger. Tripling increments
preserves the dyadic grid under~averaging.

\Needspace{10\baselineskip}
\subsection{A return path and a lower bound on progress}\label{sp:returns}

For a physical price $p$ put $K=\min_y\|\nabla y\|_C$ over extensions
to the centers. Weighted medians attain the minimum. For $K>0$
apply~\eqref{sp:fit} at zero weights with truncation $K$.
A truncated star alone contributes at least $K$. Without truncation
the sum is at least $K$ by definition. The rows of $S$ contribute
at most $Y_0\gamma K$ on the right. Absorbing this term for
$Y_0\gamma\le1/2$ gives the first bound below, also trivial at $K=0$.
\[
 K\le2Y_0\sum_{I'}\alpha_e|\nabla p_e|,\qquad
                        |\nabla p_e|\le T_e K\quad(e\in E).
\]
The second follows on a minimizing extension from $C_bT_b\ge1$
on both stars. Set
$\zeta=\tau+\eta/L_+^{16}$. Replacing the two slot derivatives by
$h_e$ in~\eqref{sp:stop} costs at most $\eta K/L_+^{16}$.
Removing $S$ costs at most $L^{12}\gamma K$. Choose
$(\zeta+L^{12}\gamma)Y_0\le1/64$. With
$D_{I'}(p)=\sum_{I'}h_e(-\nabla p_e)_+$, we~obtain
\begin{equation}\label{sp:AI}
 \sum_{I'}h_e|\nabla p_e|
   \le2D_{I'}(p)+(\zeta+L^{12}\gamma)K\le3D_{I'}(p).
\end{equation}
The final inequality follows by first absorbing the $K$~term.

In a residual step the exact representative is $v=r+Bg$.
For $e=xy$ use $p(v')=\min\{A,\dist_{I',|v|}(y,v')\}$ for arbitrary
$A>0$. By the triangle inequality and~\eqref{sp:root},
$D_{I'}(p)\le\sum_{I'}h_f|v_f|\le L^{12}\gamma t$. Thus there
is a return path of absolute length at most $6Y_0L^{12}\gamma tT_e$.

If $e\in S$ has negative residual then $v_e<-(1-\gamma)tT_e$,
strict also at a direct stop. This proves a genuine negative cycle.
Read the whole remaining graph for a shortest return path just on
termination. If $r_e>0$ on $S$, any feasible price on $I'$ also
satisfies $S$. Indeed subtract the price used to form $v$ from that
price and apply~\eqref{sp:AI} to the difference. Its negative-part
sum is again at most $L^{12}\gamma t$, whereas
$v_e>(1-\gamma)tT_e$ on $S$.

\hd{A circulation on the original arcs}
If $|\langle h,x\rangle|\le\sum a_e|x_e|$ on the gradient space,
there is a circulation $g$ with $|g-h|\le a$. Otherwise the closest
point to zero in the projection of the box $[h-a,h+a]$ onto that
space has positive inner product with the entire box, contradicting
the inequality. Apply this on $I'$ with the estimate preceding
\eqref{sp:AI} and $K\le 2Y_0\sum_{I'}\alpha_e|\nabla p_e|$.
This gives a physical circulation $b_i$~with
\[
 |b_{i,e}-h_{i,e}|\le\chi\alpha_{i,e},\qquad
          \chi=2Y_0(\zeta+L^{12}\gamma)<1 .
\]
It is nonnegative. On divided steps use the same argument with
$S=\varnothing$. Extend $b_i$ by zero on omitted~rows.

Suppose that before each affine step every current simple directed
cycle satisfies $d_iw(C)\ge-N^{-80}$. We~show
\begin{equation}\label{sp:first}
 \begin{aligned}
 &\sum_i\big(d_i\langle h_{i,I'},r_{i,I'}\rangle+
              \langle H_i,\Delta_i\rangle\big)\\
 &\qquad\ge -N^{-40}-(\tau H^{O(1)}+(\eta+\gamma)F)R'
                -O(J\delta)\sum_b\TV(T_bH_b).
 \end{aligned}
\end{equation}
On divided steps replace $\Delta_i$ by $\Delta_i-\xi_i$.
Summation by parts against the interval error of
Section~\ref{sp:changes} costs at most the variation term
plus $N^{-60}$. For a step $i$ in phase $j$, restrict
$p_j/\Lambda_j$ to the surviving graph, extend to current centers
and multiply by $d_i$. This supplies
$\widetilde v_i=d_i z_i+\nabla y_i$~with
\[
       \|\widetilde v_i\|_{C_i}\le
       F\frac{d_i}{\Lambda_j}\sum_{e\in E_i}
                       \frac{u^i_e|D^j_e|}{P T_e^i}.
\]
Since $\sum_{i\in j}d_i/\Lambda_j\le2$ and $T_e$ increases, the
total is $O(FR')$. The difference $\Delta_i-\xi_i-\widetilde v_i$
is a gradient, so~\eqref{sp:stop} and~\eqref{sp:motion} allow
replacing $\Delta_i-\xi_i$ by $\widetilde v_i$ at total cost
$\tau H^{O(1)}R'$. Now
$|H_i-B_i^\top b_i|\le(\eta+\chi)C_i/L_+^{16}$ entrywise,
so this replacement of coefficients costs $(\eta+\chi)FR'$.
The circulation $B_i^\top b_i$ pairs to zero with the gradient in
$\widetilde v_i$.

On the residuals use~\eqref{sp:motionr}
to replace $h$ by $b_i$ at cost $\chi FR'$. The remaining expression
on a divided step is $d_i\langle b_i,w\rangle$. On a residual step
insert the missing star motion $d_i g$ at negligible loss, obtaining
the same expression modulo a gradient. Subtracting the least positive
flow around successive positive-flow cycles decomposes $b_i$ into
simple cycles with coefficient sum at most $\|b_i\|_1$. The trial
limits below give at most $N^{10}$ steps and $\|b_i\|_1\le2N^{10}$.
This proves~\eqref{sp:first}.

\Needspace{10\baselineskip}
\subsection{Stopping and recovery}\label{sp:recover}

After every pure search take its step or proceed to the affine
calculation. Complete a phase already opened before starting another.
Settle every old reading before changing scales or assignments. The invariant on the active
rows and on those just removed, using the old scales, is
\[
 s_e=1+\Lambda w_e+\nabla p_e+\epsilon_e,\qquad
 |\epsilon_e|\le O(L^2)(J\delta+\delta_0)T_e+N^{-40}.
\]
The pure search contributes a gradient up to $2\delta_0T_b$ on
each interval. When a center splits, give its label to each successor.
On every fixed graph interval the two center terms cancel. Use the
affine error estimate of Section~\ref{sp:changes} and the exact
residual identity on that interval. Resets leave the mean fixed.
This proves the invariant by induction with error at most $T_e/128$.
Before each step $T_e/17\le s_e\le3T_e$, giving~\eqref{sp:geo}.
Immediately after the motion the mean is at least $T_e/18$.
On a simple cycle until and including its first~removal,
\begin{equation}\label{sp:cycle}
       \tfrac34\sum_Cs_e-|C|\le\Lambda w(C)\le\tfrac54\sum_Cs_e .
\end{equation}
Include the positive omitted motions for this comparison. At removal
the left side exceeds $N^{10}/2$. A negative cycle therefore~survives.

The second-order loss on the star and ordinary residual slots is
bounded by $L^{20}\theta W_a$ plus $L^{20}\max(\theta,\theta_n)$
times the sum in~\eqref{sp:motionr}. Positive exceptions can only
increase the potential. Combine~\eqref{sp:upper}, \eqref{sp:var},
\eqref{sp:first} and the gains from the pure steps and resets. For
fixed $F_*=2^{O(r_0)}, H_*=H^{O(1)}$ one~obtains
\begin{align*}
 \frac{I}{2^{16}LP}+\frac{\sum_{\rm live} j(a_e)}{2LP}
   +\frac{\rho^2}4 M_s+\frac{\tau_0}4 W_c
 &\le O(L)R'+\big(F_*(\eta+\gamma+\theta_n)
               +H_*(\tau+\theta+\delta_0)\big)R'\\
 &\quad+\delta H_*(R'+W_c+M_s)+N^{-20}.
\end{align*}
Fix the structural constants first. Take $\eta,\gamma,\rho,\theta_n$
in that order with inverses $2^{O(r_0)}$, so the $F_*$ term is at
most one and the return-path conditions hold with room for $\tau$.
Choose $\tau,\tau_0,\theta,\delta_0,\delta$ with inverses $H^{O(1)}$
satisfying the local step restrictions,
$H_*(\tau+\theta+\delta_0)\le1$ and
$\delta H_*\le\min(\tau_0,\rho^2)/32$.
Absorb the movement terms, then substitute $D'\le3D+4I/L^8$ and
absorb the resulting $O(I/(PL^7))$. Thus
\[
 I+\sum_{\rm live}j(a_e)=O(L^2D),\quad D'=O(D),\quad
                  M_s\le FD/P,\quad W_c\le H^{O(1)}D/P .
\]

Check the four limits $L^3D$ on the sum of the separately upward
dyadically rounded terms of $I$, the largest record, $P\rho^2M_s$
and $P\tau_0W_c$. The last step before a first violation at most
doubles an individual record. Its added $I$ is at most $L^8W$,
the additional reset mass at most $W/P$, and its pure budget at
most $H^{O(1)}D/P$. Thus all coarse polynomial assumptions hold
through this step. Under the cycle hypothesis of~\eqref{sp:first}
the preceding sharper bounds exclude a~violation.

If one occurs,
some negative cycle with $d_iw(C)<-N^{-80}$ survives. Zero the
weights on a spanning forest by a price change. The invariant bounds
the resulting $d_*|w'_e|$ by $5(n+1)N^{10}$. Round $N^{83}d_*w'_e$
up to integers by cross comparisons. The cycle has rounded cost
below $-N^3+n$, and every negative rounded cycle is genuine. Apply
Lemma~\ref{sr:int} on these integers to extract~it.

At a direct stop, remove the positive exceptions. On the rest the
current representative vanishes. Every omitted positive row is
restored in reverse batch order by Section~\ref{sp:returns}, treating
an omission before an ordinary retirement within the same batch.
For ordinary retirements mark a row by $D_*/2^{\lceil\log a_*\rceil}$
where $d_*=a_*/D_*$ is the largest step to that date. Mark by zero
before any step and on the last zero rows. On a cycle containing an
ordinary retirement consider the first such batch. No omitted arc
lies on this cycle in the recovery graph. Equation~\eqref{sp:cycle}
gives
\[
     N^{10}/2\le\Lambda w(C)\le5nN^{20},\qquad
              1/2\le\Lambda\max_{e\in C}L_e\le N^2
\]
for the marks $L_e$. Indeed at most $N^2$ steps precede or end this batch, so
$d_*\le\Lambda\le N^2d_*$. Its mark lies in
$[1/(2d_*),1/d_*]$, and later marks are at most $1/d_*$.
A cycle entirely in the final rows has weight zero.
These inequalities give the cycle comparison for the price
reconstruction of Proposition~\ref{sr:windows}, with $A_0=N^{23}$.
For the lower bound use $N^2\le N^{10}/2$, and for the upper
bound use $10nN^{20}\le N^{23}$. A common multiplier for the
labels is the largest of the dyadic denominators in the~marks.

Each pure step has budget $\lambda=H^{-O(1)}$ and reports at most
one entry. The counts of phases and of residual steps, and~\eqref{sp:var}, bound the
sparse work by $H^{O(1)}D/P$. In particular a provisional limit of
$N^2$ steps cannot be reached. Every reset has mass at least $1/P$.
Equation~\eqref{sp:motionr} bounds enumerated exceptions by $FD$.
Choosing $p_0$ large pays this work and leaves $O(DF)$ time,
including the $O((m+n)L^3\ell^2)$ integer recovery in either~case.

All additions at a reset preserve the
common slot grid. Use fresh denominators from a sorted residual sum
or a representative and compare by polynomial integer multiples.
The real expressions follow the chain from physical path sums to
star reports, star calibration and current subtree sums. No calibrated
star value is fed back into a physical report. This bounds the number
of summands before cancellation also at the first~violation.

\Needspace{12\baselineskip}
\section{Maintaining one representative of the weights}\label{app:calibration}

Put $u=\lceil\sqrt L\rceil$, $H=2^u$. In this section $X$ denotes
$X_a=2^{O(u_a)}$ from Lemma~\ref{sp:router}, with $u_a$ the $u$ of Section~\ref{dc:group}, increased by fixed powers as needed.
We construct the $g^k$ of Section~\ref{sp:affine}. The auxiliary graphs
may have parallel edges. For background on dynamic expander decompositions and hierarchies
see~\cite{Hua,GRST}. All paths on the underlying undirected graph
use signed~readings.

\Needspace{8\baselineskip}
\begin{theorem}\label{sp:cal}
For a graph of size $S\le N^3$ undergoing edge deletions and $V$ weight
replacements, the explicit entries of $g=w+\nabla q$ can be maintained
deterministically in $(S+V)H^{O(1)}$ total time, including reporting
all changes. At every delivery and for every price $p$ and nonnegative,
nondecreasing subadditive $f$ vanishing at~zero,
\[
             \sum_e f(|g_e|)\le H^{O(1)}\sum_e f(|w_e+\nabla p_e|).
\]
The same bound holds with endpoint classes which only split, with
the number of endpoint moves included in $S$. Every real register
uses polynomially many input summands before~cancellation.
\end{theorem}

\Needspace{10\baselineskip}
\subsection{Reporting from a single cube}\label{sp:terminal}\label{sp:localreports}

Suppose a piece with port volume $\nu\ge\deg$ has inverse
expansion at most $\beta X$. Each reporting endpoint
owns $\beta$ distinct ports, $\beta\ge1$. Count initial volume,
port and edge edits, changes of endpoints and smaller volumes on
splits in $M$, weight changes in $V$. We maintain readings $\theta_t$
with, for each $p,f$, a center $\zeta_C$~satisfying
\begin{equation}\label{sp:piece}
 \sum_{t\text{ in } C}f(|p_{\pi(t)}-\theta_t-\zeta_C|)
                 \le X\sum_{e\in C} f(|w_e+\nabla p_e|).
\end{equation}
Here $\pi(t)$ is the location of $t$. We allow $X$ to absorb
fixed powers. The number of outputs is $X(M+V)$ and time is
$M\beta^{O(1)}2^{O(a)}+VX$. Each expression has at most $\beta X$
terms. We route one cube, keeping its surviving paths for the
entire structural interval. Replacements of weights act only
on a graph of polylogarithmic~degree.

\begin{lemma}[Maintaining forest tours]\label{sp:tours}
In a multigraph on a fixed polynomial universe of vertex identifiers,
each edge insertion or deletion takes amortized $L^{O(1)}$ time
to maintain a spanning forest and its binary sequence trees.
The tour of each tree has both directed steps of every tree edge
and one stay per~vertex.

An update makes only constantly many
cuts and joins of the output~tours.
\end{lemma}
\begin{proof}
Use levels $0\le j\le\log n_0$ as in~\cite{HDT}, $n_0$ a
power-of-two order bound, ignoring loops. Tree edges of level
$\ge j$ span those levels in components of size $\le n_0/2^j$.
Insert at zero, linking distinct components. To delete a level-$i$
tree edge cut through level $i$ and seek replacement from $i$
down to~zero.

At $j$ promote all level-$j$ tree edges in the
smaller side, making it connected at $j+1$ with size
$\le n_0/2^{j+1}$. Scan incident exact-level nontree edges,
promoting internal ones. A leaving edge reconnects the two
sides since its ends were in this tree. Make it a tree edge
through $j$ and stop. Otherwise no edge of level $\ge j$
crosses, higher levels already repaired. Nontree deletions
just remove the record. The top level has only~singletons.

Aggregate vertex counts and flags for exact-level incidence
lists of both kinds at stays of the cyclic tours. Counts,
nonempty lists and connectivity follow by tree paths.
Link by rotating to the endpoints and inserting both directed
steps. Cut by removing those steps and closing each sequence.
Join height-balanced trees by descending the taller to matching
height and restoring balance by single or double rotations on~ascent.

Split by joining siblings along the cut path on either
side. The minimum-size Fibonacci recurrence gives logarithmic
height, hence $O(L^2)$ even charging each join separately.
Each deletion has $O(L)$ final checks, each edge version
$O(L)$ promotions. Only insertions, deletions and replacements
change bottom~tours.
\end{proof}

Reserve child names. An endpoint move deletes and reinserts its
edge. After each batch deduplicate roots at changed endpoints
and new vertices. They meet every resulting part of affected
components, so tour counts permit enumerating all but the~largest.

\hd{Grouping the ports}
Group ports along a spanning tree tour. Include an auxiliary port
at every point and at every departure of a tour step, changing
expansion by a constant factor. A specified endpoint occupies a
group itself. Divide the rest into groups with $\beta$ to $2\beta$
ports, permitting one smaller group if necessary. Each group has
a fixed representative point and each of its ports can reach it
by a tree segment of length $O(\beta)$. Taken together the underlying
segments of all groups use an edge at most twice. If $p(A)$ is the
number of representatives in $A$, then
\[
 p(A)\le\nu(A)/\beta+2|\partial A|+1\le Y|\partial A|,
 \quad Y=4+X,\quad 0<\nu(A)\le\nu(C)/2 .
\]
A group not wholly inside must use a crossing tour step. Maintain
tour intervals in balanced trees. At a point keep unspecified ports
in a single run, so taking or releasing $\beta$ of them affects
constantly many groups. At a cut or link merge every short fragment
with a neighbor and divide evenly. New groups receive new names.
Unchanged groups keep their representative. Maintain groups even
in a piece with no specified~endpoints.

\hd{Routing the cube}
At a start with $s$ groups duplicate distinct groups once as needed
to obtain $h=2^r\in[s,2s)$ labels. Request Lemma~\ref{sp:router}'s
matchings with capacity $c=\ceil{16(4+X)}$ each way. In the smaller
of two disjoint residual balls $A$ with $d'$ traversable crossings,
$c(|\partial A|-2d')\le2p(A)\le2(4+X)|\partial A|$.
Thus $d'\ge|\partial A|/4$, giving $t_0=O(\beta XL)$ blocking
phases by expansion. Retain the decompositions.

Route each cube
dimension in the matching graph. Substitution gives congestion
$X$ and total length $s\beta X$ by the total length of the
augmentations. For a sufficiently large fixed power $B$ of $L_+$
spoil paths longer than $\beta XB^2$, at most $s/B^2$.
Spoil others upon losing an edge or an endpoint group. Restart
at $s/B$ further spoilages and group births or deaths combined.
Use fresh starts on smaller sides. Starting sizes sum to $MX$,
since a physical loss spoils at most $X$ paths, a group death
$O(L)$, and each restart charges the preceding edits. Starting
volume is $O(s\beta)$ per~start.

\hd{Maintaining expansion on the groups}
Keep the intact cube paths as edges on current groups.
Each new group and each surviving spoiled end sends $R_0=L_+^2$
tasks. Each group originates at most $P_0=(2r+1)R_0$.
For $k$ live tasks in a batch use capacity $cP_0$ and one sink
per group accessible from any of its ports. Keep paths of length
$\le2t_0$, retiring even the sinks of discarded paths, and rerun
on remaining~tasks.

At most $2k$ sinks are touched by halving.
Indeed $k\le s/64$, and vertices without a free sink have volume
$\le4k\beta<\nu(C)/2$, so the same residual growth proves this
inductively. Expand only those vertices. Saturated sinks need
reverse records for at most $4k\beta$ incidences, giving
$k(\beta X)^{O(1)}$ work. Finish along group tour segments,
adding congestion at most two. Keep each path as another edge
on the~groups.

Use binary batches with holes on departure. Requeue interrupted
tasks with surviving owners. For $J_0$ batches a physical deletion
interrupts $O(J_0 cP_0 L)$ task paths, a group death affects
$\le P_0+J_0$ tasks. Keep inverse lists, retaining paths through
unrelated group changes. Arrivals satisfy
$Z\le MX(1+\log(2+Z))$, so $Z$ is polynomial and $J_0=O(L)$.
Thus total congestion is $X$ and there are at most $MX$ structural~edits.

Take the shore of a group cut carrying at most half the initial
cube labels. For $o$ surviving old groups there, $a'$ new groups,
$b'$ incident spoiled ends and $d$ crossing edges, cube expansion~gives
\[
          d\ge o-b',\qquad d\ge R_0(a'+b')-J_0(o+a').
\]
The second bound uses at most one arrival per internal group per
batch. Add the first inequality to the second divided by $R_0$.
Since $J_0/R_0=o(1)$ we have $d\ge(o+a')/4$.
Bound the degree by a power of two $D=O(L^3)$ with $D\ge L$.

\hd{Estimation on the same cube}
Keep balanced sums on paths. A physical weight change now costs
$X$ and affects at most $X$ readings. Freeze cube readings, zero
on absent edges, for intervals of $s/B$ group graph edits including
weight changes, restarting also at each structural start. Invalidate
each missing or altered cube reading for the rest of the interval.
At most $O(s/B)$ are invalid at~delivery.

Fit the frozen readings by Section~\ref{dc:cubefit}, with
$C_a=O((1+r)^2)$ and at most $r$ readings per label.
Apply Lemma~\ref{dc:predict} with $t=r,d=2$, keeping or
flipping each bit in order, ending uniformly. Spoil invalid
readings. Give each old group a designated label, using its fixed
prediction while retained. There are at most $O(C_f s/B)$ groups
without predictions including births, with $C_f=O((1+r)^3)$.
The predictor bound uses just intact cube losses. Departed labels
can be assigned arbitrary comparison~values.

Use the borrowing and layered reports of Section~\ref{dc:aux}
on the group graph. Give each group $R=D\roundup{L^2}$
ports, all anchors if it has a prediction. Give each edge $R/D$
copies and take $\phi=1/(32D)$. Repair on the completed group graph, where expansion precludes
a cut. Before a first excess over $10L$ batches, arrivals apart from
long paths number at~most
\[
 O(RC_fs/B+LRs/B+LRs/(BD\phi))=O(sR/L),
\]
by prediction losses, group and edge edits and the choice of $B$.
Thus the same doubling and sink bounds apply since $R\gg L$. Divide the layered
loss bound by $R$, using the predictor bound for anchors.
Telescoping each group edge through its path with congestion
$X$ proves~\eqref{sp:piece}. Expressions use $L^{O(1)}$ group
readings. Each interval costs $sL^{O(1)}$ including all output
changes by the refresh bound and inverse lists on changed
readings. Each restart charges its $s$ to a structural start or $s/B$ edits.
Thus starting sizes sum to $X(M+V)$, proving all~claims.

\Needspace{10\baselineskip}
\subsection{An interval hierarchy}\label{sp:hierarchy}

We now prove Theorem~\ref{sp:cal}. Keep $d=\lceil4L/u\rceil+2$
nested partitions $\mathcal D_0,\ldots,\mathcal D_d$ from single
vertices to connected components. Each only refines with time.
The graph of an interval $[i,r]$ has $\mathcal D_i$ as vertices and
the original edges crossing $\mathcal D_i$ but internal to
$\mathcal D_r$. Start at $[0,d]$. For $r-i>1$ split at $b=i+\delta$,
where, with $C$ a large~constant,
\[
 m_*=\max(1,\lceil d/\ell\rceil),\quad
 \delta=\min\{\lfloor(r-i)/2\rfloor,1+\lfloor i/C\rfloor,m_*\},
 \qquad P=H^\delta L_+^{20},\quad \beta=H^\delta/L_+^4 .
\]
Use $a_i=\max(u,\lfloor(1+\min(i,m_*))u/C\rfloor)$ and
$X_i=X_{a_i}$. In a leaf put $P=1$. Choose $C$ so
$P^c2^{ca_i}\le H^{O(1)+i/2}$ for each required fixed $c$.
On any root-to-leaf~chain
\begin{equation}\label{sp:pathbounds}
 \#\text{intervals}=O(\ell),\qquad
 \sum\log X_i=O(u),\qquad\sum\delta=O(d).
\end{equation}
Before a left turn or bisection, $1+i$ grows by factor
$\ge1+1/(2C)$ until the cap, which permits $O(\ell)$ steps.
Thus $\sum L/a_i=O(L/u+\ell L/(m_*u))=O(u)$.
Thereafter the remaining interval bisects in $O(\log(2+j))$
steps costing $O(L/(ju))$ each, $j=1+\min(i,m_*)$ at the turn.
Additive logarithms sum to $O(\ell^3)$. Right displacements
sum to at most $d$ and left turns at least halve the~length.

\hd{Ports and refinement}
On the first crossing of level $j$ by a live edge, give one permanent
ticket of that level to each of its two original endpoints. Add
one level-zero ticket per vertex. Denote the counts at $x$ by $d_j(x)$
and totals by $s_j$. Set
\[
        \nu_i(x)=d_i(x)+L_+^{-4}\sum_{j>i}H^{j-i}d_j(x),
                  \qquad m_i=\sum_x\nu_i(x).
\]
Aggregate over each quotient vertex. Endpoints have tickets at all
lower levels, $\nu_i\ge\beta\nu_b$, and a live crossing at $b$
owns $\beta$ distinct ports at each end. Ignore zero-volume vertices
in the routing~tables.

Inside $\mathcal D_r$ construct $\mathcal D_b$ by
Section~\ref{dc:aux} with $\phi=1/P$, replicating each port
and edge $G=2^{O(a_i)}$ times before testing. Use
Section~\ref{dc:aux} for $a_i$. Sparsity and expansion divide
back unchanged, costing $2^{O(a_i)}(PX_i)^{O(1)}$ per installed
unit and giving inverse expansion $PX_i^{O(1)}$ on the left.
Withdraw edges and ports before splits and additions. A forced
split charges departures on the smaller side, losses on crossings
and a fresh start there. Defer starts until repair, sharing old
setup budgets in proportion to inherited volumes. Internal
additions preserve~paths.

Intersect finer partitions with each cut. Propagate tickets and
endpoint moves before the next active repair. Within a batch
of cuts hold port counts fixed, as its lower and upper boundaries
are unchanged. Newly exposed edges already crossing the upper
boundary never enter the internal graph. Each positive cut
separates nonempty parts, so cuts and tickets are finite.
Component splits create no live~crossing.

Keep the side of larger original level-zero mass under each old name,
independently of the choice for internal repairs. Each endpoint moves
$O(L)$ times per level. Scan its initial incidences and deduplicate
new crossing tickets by identifier. Maintain member lists, parent
pointers and volumes, moving only the smaller side at each affected
level. A reported physical side can be detached before enumerating
the complementary list when~necessary.

Untouched empty vertices can
follow the inheriting side. Thus the original lists cost $SL^{O(1)}$
in all, and installed volume per interval is $O(Lm_i)$. Physical
versions, specified endpoint changes and forced smaller volumes sum
to $O(L^2 m_i)$ by charging each endpoint move and using the decrease
of $\sum_C\nu(C)\log\nu(C)$ on splits. A ticket at $b$ comes either
from an active cut or a forced split already crossing $r$. A higher
boundary strictly inside this interval in its right subtree treats
$\mathcal D_b$ as whole atoms, so cannot force such a split. Hence
\[
                s_b\le s_r+O(L^2)m_i/P.
\]
For $Z=\max_i H^is_i$ we have $H^i m_i\le2Z$. Therefore
$H^bs_b\le Z/H+O(L^{-18})Z$ and $Z=s_0\le2S$,
so $m_i\le4S/H^i$. These estimates hold on every completed prefix.
Even before using them the coarse bound $H^d\le N^5$ guarantees
polynomial size, enlarging the local polynomial universe if~necessary.

The root has inverse expansion at most $H^d$ by connectivity
and $m_0\le4S$.
On moving right a quotient cut lifts with the same boundary and
at least $\beta$ times the volume, reducing the inverse bound by
$\beta$ down to a minimum of one. On moving left it is reset to
$PX_i^{O(1)}$. By~\eqref{sp:pathbounds} the bound in $[i,r]$ is
$H^{r-i+O(1)}$.

At leaves take $a=u,\ \beta=1$ and one reporting endpoint
per port in Section~\ref{sp:terminal}. A median refreshed after
a quarter of the previous count in edits, charging replacement
twice, gives one report per vertex. Each refresh charges at most
five times the intervening edits in volume, and the same factor
in loss suffices since a fifth of the samples remain on either~side.

\hd{Two readings per crossing}
At a leaf output the weights plus the gradient of the reports.
At any other interval split the edges into left and right sets.
On the left graph obtain sparse reports $\theta_t$ at the ends of
right edges by Section~\ref{sp:terminal}. Send
$w_R(e)=w(e)+\theta_t-\theta_{t'}$ to the right child.
Independently recurse on the original left weights. Write the two
answers as $g_L=w_L+\nabla\psi$ and $g_R=w_R+\nabla y$.

Use a second system of sparse reports on $w_L-g_L=-\nabla\psi$.
Exact fitting gives $\rho_t=\psi_{\pi(t)}-c_C$ in each block $C$,
where $\pi(t)$ is the original quotient endpoint. Maintain a stable
median $m_C$ of $z_t=\rho_t-\theta_t$ and put $d_t=z_t-m_C$.
Recompute after a quarter as many edits as the previous count,
charging a replacement twice. Then
$\sum f(|d_t|)\le6\sum f(|z_t-z|)$ for every constant $z$.
Indeed at least one fifth of the values lie on the far side from
$z$. Recomputing all differences after a refresh costs at most five
times the triggering~edits.

Deliver $g_L$ on the left and $g_R(e)+d_t-d_{t'}$ on the right.
A common price is $\psi_v-c_C-m_C+y_C$. Write $E_L,E_R$ for
the comparison losses of the two sets at the original endpoints
and $M_L$ for the loss of $g_L$. The centers of the first reports
give a right comparison of cost at most $E_R+X_i^{O(1)}E_L$.
The second reports have comparison cost at most
$X_i^{O(1)}(E_L+M_L)$ using the original comparison price.
Subtract the two centers in the median inequality. Thus child loss
factors $K_L,K_R$ give the parent factor
$X_i^{O(1)}(K_L+K_R)$. The right input never uses $g_L$.

The same addition holds for event counts. In an interval of structural
cost $D_I=O(L^2m_i)$, with $V_I$ incoming changes and $W_I$ output
changes, the two children receive at most $X_i^{O(1)}(D_I+V_I)$
changes altogether, and $W_I$ is bounded by
$X_i^{O(1)}(D_I+V_I+W_L+W_R)$. Leaves use $H^{O(1)}$.
Expanding first down and then up by~\eqref{sp:pathbounds} proves
the claimed total report count and comparison factor. Local time
charged to structure is $D_I P^{O(1)}2^{O(a_i)} H^{O(1)}$.

The decay of $m_i$ pays it. Other time costs $H^{O(1)}$ per change.
Expression sizes before cancellation satisfy
$B_I\le P H^{O(1)}(B_L+B_R)$ by rebuilding from current operands.
The product of $P$ along a path is $H^{O(d)}L^{O(\ell)}=N^{O(1)}$.
The same proof applies when the bottom classes split. Use fixed end
tags with permanent level-zero tickets, and register the moves at
each actual split. Current components and all higher partitions
are stabilized before forwarding changes of weight.
This proves Theorem~\ref{sp:cal}.\hfill$\square$

\Needspace{10\baselineskip}
\subsection{A tree for unit capacities}\label{sp:unittree}
Join the nested parts by containment, adding a common root. Every
labeling $x$ of the leaves has an extension $y$~with
\[
       \sum_{A\ne\mathrm{root}}|\partial A|\,|y_A-y_{\mathrm{parent}(A)}|
                     \le H^{O(1)}\sum_e|\nabla x_e|.
\]
To see this, start at $x_0=x$ and at a split $b$ of $[i,r]$ take
the $\nu_i$-weighted median of $x_i$ in each $b$-block for $x_b$.
Write $J_i$ for the edge variation at level $i$, and $E_j(v,w)$
for the sum of $|v-w|$ over endpoints of edges crossing level $j$.
Integrating the cuts about the median gives total $\nu_i$-weighted
movement at most $PX_i^{O(1)}J_i$.

Each crossing endpoint at $b$
owns $\beta$ units, and at $b-1$ at least $\beta/H$. Hence
$E_b(x_i,x_b)+E_{b-1}(x_i,x_b)/H\le X_i^{O(1)}J_i$.
In particular $J_b\le X_i^{O(1)}J_i$. Follow the dependency path
to bound $J_b$ by $H^{O(1)}J_0$ and telescope back to $x_0$ at
both levels, since a crossing of a coarser part is a crossing of
each finer one. Each tree level costs $E_j(x_j,x_{j+1})$, bounded
by going through $x_0$. The last two boundaries are empty since
$s_{d-1}\le 2S/H^{d-1}<1$. This proves the~estimate.

\Needspace{12\baselineskip}
\section{Fitting the endpoint tables}\label{app:fitting}

Here $N=2^L$, $2\le H\le N$, $L\le H^{O(1)}$.
Discrete dimensions, magnitudes and common dyadic denominators
have given polynomial bounds in $N$. Sparse tables list~nonzeros.

\Needspace{10\baselineskip}
\subsection{A local saddle calculation}\label{ft:local}
Let $r(y)=w+My$, $F(y)=\sum_jd_j|y_j|$, $d_j\ge1$.
Rows have thresholds $\kappa_i\ge\eta$,
$0<\eta\le1$, $\eta^{-1}\le H^{O(1)}$, and are hard or soft,
the latter with prices $\ell_i\ge1$. Given a row or column one can
enumerate its nonzeros in $M$ and look up prices and bounds
in $H^{O(1)}$ time, with $|M_{ij}|\le H^{O(1)}$.

\begin{lemma}\label{ft:saddle}
Given a sparse $w$, suppose some comparison vector $y^*$ of
polynomially bounded magnitude satisfies
$|r_i(y^*)|\le\kappa_i/2$ on all hard rows. Put
\[
 B=F(y^*)+
          \sum_{i\ {\rm soft}}\ell_i(|r_i(y^*)|-\kappa_i/2)_+ .
\]
There is a deterministic algorithm using $(1+|\operatorname{supp}w|+B)H^{O(1)}$
time and addresses which outputs a sparse dyadic $y$~with
\[
 |r_i(y)|\le2\kappa_i\quad(i\ {\rm hard}),\qquad
 F(y)+\sum_{i\ {\rm soft}}\ell_i(|r_i(y)|-2\kappa_i)_+\le4B .
\]
It needs a bound on the magnitude of $y^*$ and no access to
$y^*$ or $B$. The constant in the output cost inequality is
independent of $\eta$.
\end{lemma}

\begin{proof}
Round $\eta$ down dyadically. Write $y=x^+-x^-$ with nonnegative
parts, $x=(x^+,x^-)$, $D(x)=\sum_jd_j(x_j^++x_j^-)$~and
\[
 \mathcal M=\begin{pmatrix}M&-M\\-M&M\end{pmatrix},
 \qquad \widetilde w=(w,-w),\qquad
 \mathcal L(x,q)=D(x)+q^\top(\widetilde w+\mathcal M x-\kappa).
\]
Repeat thresholds on signed rows. Use boxes $[0,R_i]$ with
upper bound $\ell_i$ for soft multipliers, otherwise $R$, a
power of two dominating prices and comparison magnitudes with
$R\eta\ge2(1+B)$ by the crude polynomial bounds.
For $u=(u_x,u_q)$ write
$g(u)=(\partial_x\mathcal L,-\partial_q\mathcal L)=b+Au$.
Here $A$ is skew, and $b_i\ge\eta$ except on the dual support
of $\widetilde w$. Let a dyadic $J=H^{O(1)}$, $J\ge2$, bound
sparsity and absolute entries of $A$. Direct expansion~gives
\begin{equation}\label{ft:gap}
 \langle g(u),u-z\rangle
       =\mathcal L(u_x,z_q)-\mathcal L(z_x,u_q).
\end{equation}

\hd{A discrete iteration}
Let $\varphi(0)=0$, with slope $2^{-k}$ on
$2^k\le1+v<2^{k+1}$ and continuous at the breakpoints.
Set $\psi(v)=\int_0^v\varphi(t)\,dt$~and
\[
 \mathcal D(z,v)=\sum_i
  \big(\psi(z_i)-\psi(v_i)-\varphi(v_i)(z_i-v_i)\big).
\]
Then $\mathcal D\ge0$ and $\mathcal D(z,0)\le P\|z\|_1$ for
$P=2+\log R$. Take $T=\roundup{8P/\eta}$. For a sufficiently
small absolute dyadic constant $c$, set
\[
 \varepsilon=c\eta/J^2,\qquad
 \Delta=\frac{\varepsilon}{128(1+R)(1+\|b\|_\infty+J^2R)} .
\]
Use the given upper bound for $\|b\|_\infty$ and round both
parameters down to powers of~two.

Start with $v=a=0$. At each of $T/\Delta$ ticks use
$\widehat g=b+Aa$ and~set
\[
 h_i=\varepsilon\,2^{\lfloor\log(1+a_i)/2\rfloor},\qquad
 u_i=\min\mathop{\rm argmin}_{a_i/64\le t\le R_i,\ |t-a_i|\le 2h_i}
                       \widehat g_i t .
\]
Obtain $\varphi(v'_i)$ by clipping $\varphi(v_i)-\Delta g_i(u)$
to $[0,\varphi(R_i)]$. Set $v=v'$ after the tick.
If $|v'_i-a_i|\ge h_i$ or $v'_i<a_i/4$, refresh $a_i$ by rounding
$v'_i$ to the nearest multiple of $\varepsilon$ and clipping to
the box. All refreshes are simultaneous. Each tick moves $v_i$
by at most $\varepsilon/64$ by the lower slope bound $1/(1+R)$. Since $a_i>0$ implies $a_i\ge
\varepsilon$ and $h_i\le a_i$, before refreshing we have
$|v'_i-a_i|\le 3h_i/2$ and $v'_i\ge a_i/5$.
After a refresh the error is at most $\varepsilon/2$.

\hd{One inequality for cost and work}
Call $i$ interior if $v'_i$ is at least $h_i/32$ from both walls.
Put $\Gamma=\sum_{i\ {\rm interior}}h_i|g_i(u)|/64$. For every
comparison $z$ in the~box,
\begin{equation}\label{ft:div}
 \langle g(u),u-z\rangle+\Gamma
 \le\frac{\mathcal D(z,v)-\mathcal D(z,v')}{\Delta}
                   +(\eta/8)\|u\|_1 .
\end{equation}
Indeed the quotient bounds $\langle g(u),v'-z\rangle$ from
above by expansion, clipping and $\mathcal D(v',v)\ge0$.
From $v'_i$ move $h_i/64$ toward lower true cost on interior
coordinates, leaving all others fixed. This stays in the response
interval, since even half of $v'_i$ is at least $a_i/64$.
The resulting vector saves $\Gamma$. The chosen $u$ is at
least as good under $\widehat g$ and differs coordinatewise by
at most $4h_i$ from this vector. For $I=\{j:u_j\ne a_j\}$
the resulting error is at~most
\[
 4\varepsilon^2\sum_{i,j:j\in I}|A_{ij}|(2+a_i+a_j)
 \le4J^2\varepsilon^2(2|I|+128\|u\|_1)
 =O(J^2\varepsilon)\|u\|_1 ,
\]
using $a\le64u$ and $u_j\ge\varepsilon/64$ on $I$. The choice
of $c$ bounds this by $(\eta/8)\|u\|_1$.

Take $z=(x^*,q)$ with $x^*$ the two parts of $y^*$.
At most one sign exceeds a soft half threshold, so
$\mathcal L(x^*,u_q)\le B-(\eta/2)\|u_q\|_1$.
Averaging~\eqref{ft:div} and using~\eqref{ft:gap} gives
\[
 \tfrac78 D(\bar x)+q^\top(\widetilde w+\mathcal M\bar x-\tfrac98\kappa)
                  +\bar\Gamma\le\tfrac98 B ,
\]
where $\bar x$ averages $u_x$. Indeed $P/T\le\eta/8$ and $\|x^*\|_1\le B$.
Take $q=0$ to bound $\bar\Gamma$, then $q_i=R$ on any one
hard violation above $2\kappa_i$ to exclude it. Taking the soft
prices on all exceeding signs proves the cost bound for
$y=\bar x^+-\bar x^-$.

\hd{Skipping unchanged ticks}
Between successive refreshes of $i$, counting initialization,
$v_i$ travels at least $h_i/4$ from its initial value.
The tick intervals cover the segment between the two endpoints. Those ending outside the interior lie in
two wall strips of width $h_i/32+\varepsilon/64$ each. Thus
interior ticks cover length at least $h_i/8$. On these ticks
$\Delta|g_i(u)|\ge |v'_i-v_i|/(2(1+a_i))$.
Each refresh therefore accounts for at least
$\Omega(h_i^2/(1+a_i))=\Omega(\varepsilon^2)$ in $\sum\Delta\Gamma$.
There are $O(TB/\varepsilon^2)$~refreshes.

Store $\varphi(v_i)$ and heap the next refresh of each touched
coordinate. With fixed $g_i(u)$ advance any number of ticks by
one clipped subtraction. Binary search finds the next trigger.
Initialize within distance two of $\operatorname{supp}\widetilde w$
in the sparsity graph. A refresh changes responses within one
step and speeds within two. All unvisited coordinates stay
blocked at~zero.

Advance affected states at the old speeds before
simultaneous changes and sum each constant response over its
duration. Balanced dictionaries suffice. Each $a_i$ is a
multiple of $\varepsilon$ or a wall value. Responses require only
an extra factor $64$ in their common denominator, and the slopes
and intercepts of $\varphi$ have common dyadic denominator $O(R)$.
Thus speeds, states and averages use polynomial dyadic denominators,
with $O(L)$ bits even before~cancellation.
\end{proof}

\Needspace{10\baselineskip}
\subsection{A common price across scales}

\begin{proposition}\label{ft:multi}
Let $H=2^{\ceil{\sqrt L}}$, $S=n+m\le N^2$. In a decremental
directed multigraph let $U_e=2^{k_e}$ be nondecreasing scales,
$0\le k_e\le h=O(L)$, and let $G_k$ consist of all vertices
and the current edges with $k_e\le k$. A request gives sparse
dyadic tables $W^k$ on $G_k$ and access to prices $\ell_e\ge1$.
Suppose there are real values $a_e$ and labels $q^k$~with
\begin{equation}\label{ft:input}
                  |W^k-a-\nabla q^k|\le1/Z\qquad\text{on }G_k ,
\end{equation}
using $\nabla q(uv)=q_u-q_v$. These values and labels need
not be given. Let $1\le M\le H^{O(1)}$ be an integer and take
dyadic powers $\delta\le1/256$, $\delta^{-1}\le H^{O(1)}$ and
$N^4/\delta\le Z\le N^{O(1)}$. Suppose a comparison table
$u^*=a+\nabla x^*$ satisfies $|u^*|\le MU$ and~set
\[
 \mathcal J=1+\sum_{k=0}^h
   \left(|\operatorname{supp} W^k|+\sum_{e\in G_k}|W_e^k|/2^k\right)
                 +\sum_e\ell_e |u^*_e|/U_e .
\]
A deterministic algorithm outputs a sparse table $B$ on the $1/Z$
grid such that for some common labels $p$,
\begin{equation}\label{ft:output}
 |B-a-\nabla p|\le\delta U,\qquad |B|\le8MU,\qquad
                    \sum_e\ell_e|B_e|/U_e\le K_J\mathcal J .
\end{equation}
Here $K_J=H^{O(1)}$ is fixed before choosing $\delta$. Preparation
and all structural changes take $SH^{O(1)}$ time. Each request
costs $\mathcal J H^{O(1)}$, allowing polynomial dependence on
$\delta^{-1}$, and a price update or redundant scale notice
costs $L^{O(1)}$. The same bounds hold with the center splits
of Section~\ref{sp:stars}.
\end{proposition}

\begin{proof}
\hd{Partition and forest}
For each $G_k$ maintain the tree $T_k$ of Section~\ref{sp:unittree}
of height $O(L)$, with extension factor $K_*=H^{O(1)}$ and cuts
$\partial_k A$ at nonroot nodes $A$. Maintain also an undirected
spanning forest by Lemma~\ref{sp:tours}, retaining parallel~identifiers.

Break each cyclic tour anywhere. In its balanced binary tree
pair the starting positions $u_t,v_t$ of the two children of every
internal node $t$ and write $I_t$ for the left child's interval.
Following such pairs on ascent from right children joins every
vertex to the first in at most the tree height in hops.
Take $P=\Theta(L)$ dyadic, above all tree heights
including the copy trees below. Pairs crossing any cut $A$ number
at most $2P|\partial_k A|$, since $I_t$ must cross and each directed
step lies in at most $P$ such~intervals.

For $k<h$ sum $2^{-k}(W^k-W^{k+1})$ along $I_t$ with traversal
signs to obtain $\omega_{kt}$. Stays contribute zero and opposite
traversals cancel, leaving the simple path. Thus
\begin{equation}\label{ft:bridge}
 \left|\omega_{kt}-2^{-k}\left((q^k-q^{k+1})(u_t)
                        -(q^k-q^{k+1})(v_t)\right)\right|\le2n/Z.
\end{equation}
For each nonzero input traverse ancestors of the two directed
forest steps if present, adding contributions on ascent from the
left. Clear only touched entries. With
$m_W=\sum_k|\operatorname{supp}W^k|$ this takes $(1+m_W)L^{O(1)}$
time with at most $4Pm_W$~nonzeros.

\hd{The sparse system}
Use parent increments $y_{kA}$ in $T_k$ with zero root label,
inducing leaf labels $z^k$. Write
\[
    D_k(u,v)y=z^k(u)-z^k(v)=\sum_A(\ind_A(u)-\ind_A(v))y_{kA}.
\]
Take $\kappa_0=\delta/P^4\ge4n/Z$ for large $L$.
For $e=uv$ use only $k=k_e$~in
\begin{equation}\label{ft:edge}
                      R_e=W_e^k/2^k+D_k(u,v)y .
\end{equation}
Use this as both a hard row of threshold $4M$ and a soft row
of threshold $\delta/16$ and price $\ell_e$. For each adjacent
pair of scales and every sequence pair at level $k$ add the
hard~row
\begin{equation}\label{ft:adj}
             \omega_{kt}+D_k(u_t,v_t)y-2D_{k+1}(u_t,v_t)y
\end{equation}
of threshold $\kappa_0$.

For each $(k,A)$ maintain a balanced binary tree with one
leaf per occurrence of $y_{kA}$, sharing the two uses of
\eqref{ft:edge}. Give every node a price-one variable, using
the root for $y_{kA}$, or zero when absent. Substitute leaves
in the rows and impose hard threshold $\kappa_0$ on parent-child
differences. There are at most $(1+4P)|\partial_k A|$ leaves
by the pair bound at $k$ and $k-1$, since $G_{k-1}\subseteq G_k$.
Thus height $O(\log(2+PS))$ permits our choice of $P$.
Both incidence lists now have size $\le4P+O(1)$ and are explicit.
Coefficients have magnitude at most two and at most $(4P+2)m_W$
offsets are~nonzero.

\hd{Comparison vector}
Extend $(x^*-q^k)/2^k$ on $T_k$ and put the resulting
increment at every copy of a variable. Omitted variables
separate no queried pair.
Copy constraints vanish, and~\eqref{ft:bridge} gives absolute
value at most $\kappa_0/2$ in adjacent-scale rows. Each
edge expression is within $1/Z$ of $u_e^*/U_e$. Thus its
hard comparison bound holds and the soft comparison cost
is at most $\sum_e\ell_e|u_e^*|/U_e$. The absolute sum of
comparison variables is at~most
\[
 2(1+4P)K_*
 \left(\sum_{k,e\in G_k}|W_e^k|/2^k
                  +2\sum_e|u_e^*|/U_e+2m/Z\right)
\]
by the extension inequality and $\sum_{k\ge k_e}2^{-k}\le2/U_e$.
Replacing $|u_e^*|$ by $MU_e$ gives a known polynomial magnitude
bound without access to the real~labels.

Use Lemma~\ref{ft:saddle} with $\eta=\kappa_0$. Its budget is at
most $B_0=O(P(1+K_*))\mathcal J$, uniformly in $\delta$. Let $\widehat R_e$ denote
the output expression using leaf copies. Then
\[
 |\widehat R_e|\le8M,\qquad
 \sum_e\ell_e(|\widehat R_e|-\delta/8)_+\le4B_0.
\]
All copy and adjacent-scale differences have magnitude at most
$2\kappa_0$.

\hd{Joining the scales}
Define $p_k=q^k+2^k z^k$ from the root variables for analysis.
Every used copy differs from its root by at most $2P\kappa_0$.
Hence at $k=k_e$
\[
 \left|\widehat R_e-(a_e+(\nabla p_k)_e)/2^k\right|
                         \le4P^2\kappa_0+1/Z .
\]
The coefficient absolute sum in~\eqref{ft:adj} is at most $6P$.
Using~\eqref{ft:bridge} yields
\[
 2^{-k}|(p_k-p_{k+1})(u_t)-(p_k-p_{k+1})(v_t)|
 \le 2n/Z+2\kappa_0+12P^2\kappa_0\le16P^2\kappa_0 .
\]
By the sequence pairs $p_k-p_{k+1}$ has range at most
$\xi2^k$ on each component of $G_k$, $\xi=32P^3\kappa_0$.
Start with $\bar p_0=p_0$. If
$\|\bar p_k-p_k\|_\infty\le b_k$, then $\bar p_k-p_{k+1}$
has range at most $2b_k+\xi2^k$ in each component.
Subtract its midrange from all $\bar p_k$ labels there to get
$\bar p_{k+1}$. This preserves differences on all edges already
processed and gives $b_{k+1}=b_k+\xi2^{k-1}\le\xi2^{k+1}$,
starting at $b_0=0$. Thus with $p=\bar p_h$,
\[
      |\widehat R_e-(a_e+(\nabla p)_e)/U_e|
                   \le4P^2\kappa_0+1/Z+2\xi\le\delta/32 .
\]
This proves existence without real midrange operations.
Only inspect edges with nonzero own-scale offset or nonzero
edge leaf. All others have $\widehat R_e=0$. Output
\[
          B_e=\frac{\sgn(\widehat R_e)}Z
                   \left\lfloor ZU_e(|\widehat R_e|-\delta/4)_+
                   \right\rfloor .
\]
The normalized change is at most $\delta/4+1/Z$. This proves
\eqref{ft:output} with $K_J=O(P(1+K_*))$. All output addresses
are charged to the sparse solve or the nonzero~input.

\hd{Maintaining the structures}
Store each expression by its two endpoint paths and link its
occurrences to the copy trees. After edits these trees may rebalance
freely since no solution persists. A tour cut or join changes
$L^{O(1)}$ sequence nodes by Lemma~\ref{sp:tours}. Only those nodes
need new pairs, as unchanged subtrees retain their first positions.
Logically keep pairs at all times, with offsets computed on~demand.

On a change of partition name at any depth rebuild incident rows.
An oriented step or stay supplies a pair endpoint only at its
$O(P)$ ancestors. Charge each step to its edge end, and a stay
at a nonisolated vertex to any current end there. Each end changes
block name $O(L)$ times per depth by Section~\ref{sp:hierarchy}.
Thus scanning affected incidence lists and rewriting occurrences
cost $SL^{O(1)}$.

At a center split retain the largest group under
the old name and move other endpoints by deletion and reinsertion.
Each moves $O(L)$ times by halving. Use permanent end identifiers,
reserve new vertices in advance with zero unused mass, and finish
all changes to forests and partitions before solving.
Including the partitions gives $SH^{O(1)}$ structural~work.
\end{proof}

In Section~\ref{sp:changes} take $a_b=\sigma_j^+z_b$,
$U_b=T_b$, $M=\ceil{J_1}$ and $\ell_b=\ceil{\nu_b/P}$,
using the $P$ of Section~\ref{sp:stars}. For active phases
the calibrated tables rounded to the $1/Z$ grid
satisfy~\eqref{ft:input}. Equation~\eqref{sp:y} supplies $u^*$.
The identity-loss bound for each calibration, followed by
$\sum_{k:2^k\ge T_b}2^{-k}\le2/T_b$, bounds its normalized
input sum by $H^{O(1)}\sum_b|y_b^j|/T_b+O(S/Z)$.
Consequently the weighted output bound has a multiplier fixed
before the error parameter, as required in~\eqref{sp:massY}.

\Needspace{12\baselineskip}
\section{A search in the space of gradients}\label{app:gradient}

On a star graph of initial size $S$ allow vertex splits retaining
edge-end identities. Use nondecreasing lengths $U_e$ (powers of two
in $[1,N^{10}]$) and integer multiplicities $r_e\ge1$, and comparison
prices $p_e\ge r_e$, respectively $T_b,\ell_b,p_b$ in
Section~\ref{sp:stars}. Put $R_*=\sum_e\max r_e$.

\Needspace{10\baselineskip}
\subsection{Local operations on a matrix}\label{gr:pure}

Let $J\ge L$ be a power of two larger than the bit length of
every row identifier. A matrix $G$ has at most $J$
nonzeros in each row of magnitude at most $J$, dyadic and on a
polynomial grid. We~require
\begin{align}
 \operatorname{im}G&=\mathcal G_U=\{\nabla v/U:v\in\mathbb R^V\},\notag\\
 \forall d\in\mathcal G_U\quad
 &\exists x:\quad Gx=d,\qquad
  \sum_e r_e\sum_{f:G_{ef}\ne0}|x_f|\le J\sum_e p_e|d_e| .
                                                        \label{gr:repr}
\end{align}
For the affine tables we need one further property.
For $d\in\mathcal G_U$ and $\alpha\ge0$ some
$d'\in\mathcal G_U$~satisfies
\begin{equation}\label{gr:trim}
 \|d-d'\|_\infty\le J\alpha,\qquad
 \sum_e r_e |d'_e|\le J\sum_e p_e(|d_e|-\alpha)_+ .
\end{equation}
Queries give an objective $|y_e|\le A r_e$ by point updates.
Use powers of two $A\ge1$, $0<\delta_0,\tau_0\le1$~and
\[
 B=32A,\qquad \epsilon=\delta_0/(16J^3),\qquad
                         \lambda=\tau_0\epsilon/(32BJ^3).
\]
Maintain cumulative physical motion $w^c=Uz$ within $\delta_0U$
of a gradient, without storing vertex labels.
In each column $f$ store incident row names in a binary prefix
tree of depth $<J$, keeping unary nodes. Give the root parent
variable $x_f$ and each prefix $a$ a copy $X_a$ of mass $M_a$
equal to descendant $r_e$ sum. With leaves $X_{fe}$ and
$W=(z,x,X)$~set
\[
 (DW)_a=X_a-X_{\mathrm{parent}(a)},\qquad
 (DW)_e=z_e-\sum_f G_{ef}X_{fe}.
\]
Take masses $\rho_a=M_a,\rho_e=r_e$ and tolerances
$\delta_a=\epsilon,\delta_e=\delta_0$. Round each variable mass
up to a power of two for its cost $c_j$ (root mass for $x_f$).
Each variable touches at most three rows with $\rho_i\le c_j$,
$|D_{ij}|\le J$. Copying a witness of~\eqref{gr:repr} unchanged
gives $W^0\in\ker D$ with physical part $d$ and
$\sum c_j|W^0_j|\le8J^2\sum p_e|d_e|$, charging at most $J+1$
copies per~leaf.

Store $E=DW$, initially zero. For prefix paths $P_{fe}$,
\[
 b_e=z_e-(Gx)_e=E_e+\sum_fG_{ef}\sum_{a\in P_{fe}}E_a .
\]
Order prefixes by depth $h_a$, starting at zero, with physical
rows last. Set
\[
 \omega_a=4J-h_a,\quad \omega_e=1,\qquad
 F_w=\sum_i\frac{B\omega_i\rho_i E_i^2}{2\delta_i},\quad
 q=\nabla_E F_w,\qquad g=(y,0,0)-D^\top q .
\]

\hd{One variable per step}
If $|E_i|>\delta_i/4$ anywhere, take a deepest such row $i$
and its own variable $j$ ($X_i$ or $z_i$). Then $g_j$ points
inward and $|g_j|>\tau_0 c_j$. For a physical row this follows
from $B/4>A+2$. At an internal prefix the child masses sum to $\rho_i$
and their weights are one less. At a leaf the one physical
coefficient is at most $J$ in magnitude. In both cases the
outgoing terms therefore leave at least $B\rho_i/4$.
If no bound fails, take any $j$ with $|g_j|>\tau_0 c_j$.
If none exists, testing against $W^0$ proves
$|\langle y,d\rangle|\le8J^2\tau_0\sum p_e|d_e|$.

Move $j$ by $\sgn(g_j)\lambda/c_j$. The second derivative of
$F_w$ is at most $12BJ^3 c_j/\epsilon$. Thus for budget
$\beta=\lambda$,
\[
 \langle y,\Delta z\rangle-\Delta F_w\ge\tau_0\beta/2,\qquad
 \sum_e r_e|\Delta z_e|\le\beta,\qquad |\Delta z_e|\le\delta_0 .
\]
Only a move of $z_e$ emits a record. Every affected residual
except a selected violation was within its quarter bound.
Hence $|E_a|\le\epsilon/2$ always. Also $|b_e|\le\delta_0/3$.
The path terms total at most $J^3\epsilon/2$. A root variable
moves only within quarter bounds and a prefix move leaves $b_e$
unchanged. A physical move outside its quarter bound decreases
$|b_e|$, while one inside leaves $|E_e|\le\delta_0/4+\lambda$.

\hd{Edits}
Read old $b_e$ on rewritten surviving rows. Preserve common
prefix residuals, zero new ones and solve the displayed identity
for the new physical residual with $b'_e=U_eb_e/U'_e$.
This preserves the bounds and gives $|E_e|\le\delta_0/2$
through any edits. Old labels extend to descendants by copying,
a new $x$ realizes the gradient by~\eqref{gr:repr}, and adding
prefix residuals downward realizes this state. For $M'$ summing
new $r_e$ on rewritten rows plus positive increments elsewhere,
prefix mass increases sum to at most $J^2 M'$. Thus
$F_w$ increases by at most
$B(\delta_0+4J^3\epsilon)M'/8\le B\delta_0M'$.
Objective and price changes cost~nothing.

Heap normalized derivatives and failed tests by depth. Update
changed prefix paths and neighbors in $J^{O(1)}$ time per edit,
query or step.
For a polynomial power of two $Q$ clearing data and cost reciprocals,
prefix residuals lie in $(\lambda/Q)\mathbb Z$ and $U_e E_e$ in
$(\lambda/Q^2)\mathbb Z$. Use $U_e b_e$ before subtracting
new prefix terms. Denominators never compound and $O(L)$ bits~suffice.

\Needspace{10\baselineskip}
\subsection{From shrinking sets to matrix entries}\label{gr:matrix}

Use the construction below at every dyadic radius $1\le R\le N^{14}$.
The graph has at most $N^3$ vertex names, counting all descendants,
so the top radius exceeds every finite distance.
In the fixed-vertex description of the graph it provides clusters
$C$ with clients $C'\subseteq C$. Both sets only shrink during a
name's~lifetime.

Every vertex is a client and $B(v,R)\subseteq C$
for each client $v$. Diameter is at most $KR$, and a vertex belongs
to at most $K$ names at that radius over the entire history, with
$L\le K=H^{O(1)}$ dyadic. For prescribed member demands $a_C(v)$
it provides nondecreasing edge prices $\widehat p_e$ such that for
each labeling $y$ and $\alpha\ge0$ there are numbers $\mu_C$~with
\begin{equation}\label{gr:center}
 \sum_{C,v}a_C(v)(|y_v-\mu_C|-K\alpha R_C)_+
                    \le K\sum_e\widehat p_e(|\nabla y_e|/U_e-\alpha)_+ .
\end{equation}
The sum of peak prices is at most $K(S+\sum_{C,v}R_C\max a_C(v))$.
Time has this bound plus $K$ per input edit, including demand~edits.

\hd{One truncation per pair}
At a coarse radius $R$ take a second cover at $r=R/(4K)$, using
singletons below one. Initially put
$f_C(v)=\min(1,\dist(v,V\setminus C_0)/R)$ for initial members $C_0$
of $C$. When $s$ leaves $C$, choose a current fine cluster $D$
with $s\in D'$. Only on first use of $(C,D)$ take $A=C_0\cap D$,
and on $A$ lower $f_C$ to the minimum with
$\min(1,\dist_{G[A]}(v,A\cap D')/r)$. Later departing clients of
the same fine name were already set to~zero.

The fine diameter
is less than $R$, so no current coarse client is affected.
The edge difference bound $U_e/r$ holds inside $A$. At a boundary
toward a vertex outside $C_0$ the other value is zero. At a boundary
toward $C_0\setminus D$ the truncating value inside is at least
$1-U_e/r$ by the fine clients' guarantee. This proves the bound
everywhere. Process a disappearance by clearing all remaining~entries.

Allocate one unit greedily in name order, taking the minimum of
$f_C(v)$ and the remaining mass. The result $\phi_C$ sums to one
and is supported on $C$, since every client has $f_C(v)=1$.
Increasing a single input by $b$ increases its assigned share by at
most $b$ and can decrease later shares by no larger total amount.
Thus the map is $2$-Lipschitz in the sum norm and
$\sum_C|\nabla\phi_C(e)|\le32K^2 U_e/R$.

Each vertex is in at most $K^2$ relevant pairs. Enumerate intersections
using the lists at each point, storing a pair list on seeing its two
names and removing expired fine memberships. At a first truncation
scan just that list and its incidences for the nonnegative search.
Initialization scans all incidences of $C_0$ for distance from its
boundary. Thus total work is $S(KL)^{O(1)}$ plus input~changes.

At radius $1/2$ use singleton indicators. At the coarsest level a
cluster with clients equals an entire component since every finite
distance is below $N^{14}$. Choose the first such cluster per point,
constant throughout each component. On loss of the last client scan
its remaining members once. Every point changes its table $O(K^2)$
times at a~level.

For consecutive scales $R,2R$ use~columns
\[
          G_{e,(R,C,D)}=R\,\nabla(\phi_C\phi_D)_e/U_e.
\]
There are at most $2K^2$ entries per scale in a row, each bounded
by $48K^2$. Put $a_C(v)=\sum_{e\ni v}r_e/R_C$ on all current members
and $\mu_{\{v\}}=y_v$ at the singleton level. For $d=\nabla y/U$ choose
$x_{R,C,D}=(\mu_C-\mu_D)/R$. At a point the sum of
$\phi_C\phi_D(\mu_C-\mu_D)$ telescopes between consecutive scales,
leaving $y$ minus a component constant. This proves the image
identity. For each nonzero entry choose an endpoint supporting the
product. Each incident cluster contributes at most $K$ times in
either role, with an extra factor two for the coarse denominator.
Indeed $(|x_{R,C,D}|-3K\alpha)_+$ is at most the sum of
the two excesses there divided by $R$. Thus
\[
 \sum_e r_e\sum_{f:G_{ef}\ne0}(|x_f|-3K\alpha)_+
             \le3K^2\sum_e\widehat p_e(|d_e|-\alpha)_+ .
\]
Taking $\alpha=0$ gives~\eqref{gr:repr} for $p_e=\max(r_e,\widehat p_e)$.
For~\eqref{gr:trim} set $d'=Gx'$ with
$x'_f=\sgn(x_f)(|x_f|-3K\alpha)_+$. Use the row size and
entry bounds, enlarging $J$.

A point has $O(LK)$ historical memberships and the sum of maximum
incident masses is at most $2R_*$. Hence all prices sum to
$H^{O(1)}(S+R_*)$. Recompute the rows at a changed endpoint and
on length increases. Each row is registered $O(LK^2)$ times.
Consequently the sum of $M'$ including initialization is
$H^{O(1)}(S+R_*)$. Compute all memberships, then demands, then
prices and rows, before accepting feedback. This yields the same
time bound plus $H^{O(1)}$ per input edit. The dyadic denominators
of the products after scaling divide $2RU_e$ for $R\ge1$, and
$2U_e$ at the~bottom.

\Needspace{12\baselineskip}
\section{Detecting distant pairs and pricing a center}\label{app:cover}

Build the covers of Section~\ref{gr:matrix} and pass demands to
smaller graphs before computing prices in reverse order. Thus
demands can change after reporting covers. Use
\[
 \sqrt L\le a\le L/\ell^2,\qquad X=2^{O(L/a+\ell^2)}\ge L^{10},
\]
enlarging $L$ by constant factors to cover local size logarithms.
In Section~\ref{dc:aux} charge $G=2^{O(a)}$ only to~time.

Tag every edge end distinctly, adding tags so each vertex has one. Splits
distribute tags to children. At most one child inherits the old name.
Retired names are never reused. Tags move only on splits or depart,
end tags only departing after deletion. We assume $O(L)$ moves
per tag, as verified below for the input and the recursive graphs.
Edges may disappear, move on splits or grow in length. Each
current undirected path projects to a walk of no greater length
before each~edit.

\Needspace{10\baselineskip}
\subsection{A single cut procedure for bounded length ratios}\label{cv:price}
Use powers of two $D,B$ and lengths $l_e\in[D/B,D]$ also powers
of two, dropping longer edges. Let $M$ count vertex, tag and edge
names and $T$ input records and~requests.

For fixed integer $Q\ge1$ and changing demands $a(v)\ge0$ put
$A=D\sum_v\max a(v)$. Maintain nondecreasing prices $p_e$ starting
at $Q$ and doubling. Either return two tags farther apart than $D$
or certify diameter $\le K_0D$, $K_0=X^{O(1)}$, together with
the following estimate for every labeling $y$ and $\alpha\ge0$,
with a suitable center $\mu$. The algorithm does not read $y$.
\begin{align}
 \sum_v a(v)(|y_v-\mu|-K_0\alpha D)_+&\le K_0
                 \sum_e p_e(|\nabla y(e)|/l_e-\alpha)_+,\label{cv:med}\\
 \sum_e\max p_e&\le L^{O(1)}(A+QM).\label{cv:peaks}
\end{align}
Total time~is
\begin{equation}\label{cv:work}
       T L^{O(1)}+(M+A/Q)2^{O(a)}(BX)^{O(1)},
\end{equation}
with constant time per repeated read. Use zero demands and $Q=1$
for detection. When only prices are needed we know the diameter
is at most $D$, forcing~certification.

\hd{Raising capacities}
Retain increases through deletions as in~\cite{BGS}.
Use the degree bound $\Delta_*$ of the constant-degree expanders
of Section~\ref{dc:fixed} with expansion at least one.
Restart when the tag count $m$ falls below
$(1-1/(64\Delta_*))m_0$ for initial $m_0$, giving $O(L)$ runs.
Stop on empty graphs. Set
\[
 t_e=D/l_e,\quad P=\roundup{BL^{10}},\quad
 b_e=2^{\floor{z_e/B}},\quad p_e=Q\max_{\rm history} b_e .
\]
In each run the counters $z_e$ start at zero and persist through
moves and length changes. Install $b_et_e$ edge units with dedicated ports
plus $\ceil{Pb_e/L^6}$ extra ports per end. A moving end takes
fresh ports. Give each vertex one port per resident tag and
$P\ceil{D\max a(v)/Q}$ demand ports by historical peak. Retain
ports until vertex departure. With $Z=\sum_e\max b_e$ in one run,
installations~satisfy
\begin{equation}\label{cv:install}
 \mathcal M\le O\big(P(M+A/Q)+L(B+P/L^6)Z\big).
\end{equation}
Indeed $t_e$ only decreases and there are $O(L)$ moves per~edge.

Test a single piece by Section~\ref{dc:aux} with zero readings,
$\phi=1/P$ and replication by $G$. Count before replication.
Test only when connected.
When disconnected return tags from different components by
Lemma~\ref{sp:tours}, keeping one tag at each stay and listing
component tours. Apply edits during~pauses.

A proposed split has
$0<x=\sum_{\partial S}b_et_e\le4v/P$ for
$v=\min(\nu(S),\nu(\bar S))$. Instead of splitting, add $t_e$
to each crossing counter repeatedly until $x\ge8v/P$ with old
$v$. Install all increases together. This takes $O(BL)$ steps
since every $B$ steps at least double $x$. One step at most
doubles $x$ and raises
$\sum_e b_e(1+(z_e\bmod B)/B)$ by $\le2x/B<16v/(PB)$,
retaining terms on~departure.

As long as $z_e\le BL$, a present path of length $d$ has endpoints
separated on at most $LdB/D$ earlier steps. Its projection
crosses then, and each edge pays for at most $z_e/t_e\le BLl_e/D$
steps by monotonicity. Truncation preserves distances through $D$.

\hd{Counting separations}
Count each step at the tags on the side of fewer live tags.
Put such an expander on the initial tags and count separations
of adjacent live tags, retaining counts through splits.
Before another test or delivery, including after withdrawals, pause
if the maximum live tag count reaches $K=64\Delta_*BL$.
If the minimum is at most $K/2$, return the extreme tags.
Otherwise return the live adjacent pair of largest separation~count.

Indeed put departed tags on the uncharged side at every step.
By expansion the sum of edge counts is at least the total charge,
now at least $mK/2$ in the second case. Each edge contributes
at most $4K$, since each separation charges an end.
At most $m_0/64$ edges meet departed tags, leaving more than
$m_0K/4$ separations on at most $m_0\Delta_*$ live edges.
Thus in either case the returned tags were separated more than
$BL$ times and are farther than $D$ by the path~bound.

Counts stay below $2K$ since an increase takes at most $BL$
steps under the counter bound. Charge the chosen side's ports,
each at most $2K$ times by following a tag there at its last
test. That tag projects to the port's vertex throughout its
residence. Thus $Z\le M+32K\mathcal M/(PB)=M+O(L)\mathcal M/P$.
With~\eqref{cv:install} this gives $Z\le L^{O(1)}(M+A/Q)$.
Sum over runs to obtain~\eqref{cv:peaks}.
For the provisional bound enlarge $L$ so all external sizes,
$P$ and $M+A/Q$ are below $2^{L/8}$. At the first step with
$Z\ge2^{L/2}$ the sum at most doubles, so $z_e\le BL$
through that step. The same bounds on this prefix exclude~it.

\hd{Successful tests}
At delivery let $PX'$ bound the inverse expansion in port volume,
$X'=X^{O(1)}$. Take a $\nu$-median $\mu$ and~put
\[
 E_y=\sum_e b_e(|\nabla y(e)|/l_e-\alpha)_+,\qquad
 F(t)=\sum_v\nu(v)(y_v-\mu-t)_+ .
\]
Set $q=L^6 X'\alpha D$. For $t\ge0$ integrate level cuts above $\mu+t$. In addition to
its excess each crossing edge contributes over length at most
$\alpha l_e$. Its upper end owns at least $Pb_e/L^6$ ports. Thus
\[
 F(t)\le PX'D\,E_y+q\,\nu\{y>\mu+t\},\qquad
 F(t+2q)\le PX'D\,E_y+F(t)/2 .
\]
Here $2q\nu\{y>\mu+t+2q\}\le F(t)$.
After $O(L)$ iterations the remainder from $q\nu(V)$ is at most
$q$. One more shift by $q$ absorbs it since each vertex has at
least one port. Apply also to $-y$ and divide by $PD/Q$ to get
\eqref{cv:med}. For diameter use $\alpha=1$ and distances from
one point. Now $E_y=0$, so the entire range is $X^{O(1)}D$.

\hd{Work on a failed test}
Each increase adds at least $4v/P$ units. Scan the smaller
port side and its incidences and the crossing names on each of
$O(BL)$ steps. Update counts once, using a common offset and
subtraction on the smaller port side for a complementary update.
Heap extremes and update separations of live expander
pairs from the same smaller port side, with $O(1)$ checks per tag. This costs $PB L^{O(1)}$ per added unit. Process
departures before repairs, spoiling matches and cancelling tasks
or sinks as in Section~\ref{dc:aux}.

In that section's replicated counts, failed initialization has
$Gv\ge s/(2\Delta J_*)$. Restart after the increase, charging
$O(P\Delta J_*)$ per added unit. For a local batch keep paths
to sinks and requeue paths to excess, at most $Gv$ by the height
shore bound. Finish the batch before pausing. Restart at
$(2\Delta+P)i+C_0j\ge s/J_*$ before further repairs.
Extra arrivals before restart number at most $Pi\le s/J_*$
by added units, replacing $3C_f+3$ by $3C_f+4$ in the batch~bound.

On pausing finish the increase accounting and retain queues,
checking departures and restarts before resuming. Thus arrivals
and restarts charge installations or losses with $(PX)^{O(1)}$
factors apart from replication, giving
$\mathcal M2^{O(a)}(BX)^{O(1)}$ per run. Records changing no
unit or port cost only dictionary work. This proves~\eqref{cv:work}.

\Needspace{10\baselineskip}
\subsection{Shrinking supports and an intersection graph}\label{cv:split}
For radius $\rho$ take a detector on each induced support with
threshold $D\ge hL^2\rho$, integer $h\ge2$, and diameter guarantee
$K_0D$. Start with one support, all tags clients of mass one.
Memberships and clients include whole vertices and pass to all
children on splits. Write $M_0$ for initial tag count, $M$ for
current support mass. At a far pair the two closed $D/3$-balls
are disjoint. From one end find balls $B_\pm$ of radii
$t\pm\rho$ in $[0,D/3]$~with
\[
 P=\mathrm{mass}(B_+)\le M/2,\qquad
 Q=\mathrm{mass}(B_+\setminus B_-)\le P/(8h).
\]
Indeed successive $2\rho$ increments in the lighter ball cannot
all grow by factor $>1+1/(8h)$ without exceeding $M_0$.

Give $B_+$ a new name, retaining the old outside $B_-$.
Transfer clients at distance $\le t$ to the new name.
The triangle inequality preserves each client's closed $\rho$-ball
and its witnessing paths, as does projection through edits.
Drop supports without clients. Multiply mass by $h$ on both
copies of the annulus. The two totals satisfy
$P+(h-1)Q\le9M/16$, $M-P+hQ\le M-7P/8$, so $M\le M_0$.
Each branch duplicates a tag at most $\floor{\log_h M_0}$ times
and changes to a fresh name $O(L)$ times. Thus for
$\Xi=2^{\floor{\log_h M_0}}$ each tag sees $O(L\Xi)$ historical
names, proving termination. A client follows only one~branch.

Interleave both searches by elementary steps, checking closed radii
before extracting larger keys, stopping a side before exceeding
half mass. Each failed growth test has nonempty annulus. With a
heap, timestamps and dedicated end tags the winning search pays
for both in $L^{O(1)}$ time per tag of $B_+$. Use this list to
update both detectors. Move only changing tags at vertex splits
and notify memberships on length changes or deletion. Thus
initializations sum to $O(M_0 L\Xi)$ and structural work and
notifications to $M_0\Xi L^{O(1)}$ before detector~costs.

\hd{A single graph across scales}
Use $s_0$ covers with common upper power $\Xi$ and nominal dyadic
scales $r_C$. Credits $b_C(z)$ for tag memberships start at
$\Xi$ per cover. Halve on both copies at duplication, transfer
unchanged to a sole successor, discard on departure.
Use one vertex per name and for each unordered pair $C,D$, including
$C=D$, put between~them
\begin{equation}\label{cv:edges}
 \floor{B^{-1}\sum_{z\in C\cap D}b_C(z)b_D(z)}
          \quad\text{edges of length }2\max(r_C,r_D)
\end{equation}
for integer $B$. Credits are positive integers, so $B$ common tags
suffice and an edge implies intersection. Each successor pair
has a unique parent pair. For distinct parents, summing products
of successor credits at a tag gives at most its old product.
For a loop this sum is at most the square of the sum of successor
credits. Thus even after taking floors the child edges can inherit
distinct old identifiers. Move the two ends of a loop independently
when its vertex splits. Delete unused identifiers. Loops retain
their end tags but need no distance or cut tests. Initially there are $\le s_0^2\Xi^2M_0/B$ edges.
Each end moves $O(L)$ times by mass~decrease.

Store pair numerators and identifier lists. Combine contributions
from affected tags before redistribution. A pair retaining both
names only loses edges, removed from its list head. Each tag has
$O(s_0L\Xi)$ historical memberships, with only halvings inside
each. This gives $M_0(s_0L\Xi)^{O(1)}$ work including intersections
and moves, independent of length~roundings.

\Needspace{10\baselineskip}
\subsection{Compressing paths by number of edges}\label{cv:recurse}
For dyadic threshold $R\ge1$, $M$ initial tags, $O(L)$ moves
per tag, $H=2^{\ceil{\sqrt L}}$ and nondecreasing power-of-two
lengths $U_e\ge1$, return a pair farther than $R$ or certify
diameter $\le H^{O(1)}R$. Only on certification accept demands
and produce prices with $W=M+R\sum_v\max a(v)$. For $K=H^{O(1)}$
each labeling $y$ and $\alpha\ge0$ admits a center $\mu$~with
\begin{equation}\label{cv:conclude}
 \begin{aligned}
 \sum_v a(v)(|y_v-\mu|-K\alpha R)_+&\le K
       \sum_e p_e(|\nabla y(e)|/U_e-\alpha)_+,\\
             \sum_e\max p_e&\le KW .
 \end{aligned}
\end{equation}
Work is $(W+T)H^{O(1)}$ with $T$ external operations, or the
same bound with $W=M$ if only detecting pairs. The empty graph
needs no~prices.

\hd{Geometry of one level}
Use its current threshold $R$, initial size $m_0$, parameter $a$~and
\[
 B=2^a,\qquad h=2^{\lceil C_1L/a\rceil},\qquad
 \Xi=2^{\lfloor\log_h m_0\rfloor}.
\]
For detector stretch $K_a=X^{O(1)}$ take the next dyadic
$J$ above $8hL_+^2K_a$, so $\log J=O(L/a+\ell^2)$.
For each dyadic $1\le r\le R$ cover radius $8r$ with lengths
$U_e^{(r)}=\max(U_e,r/B)$. Also cover radius $8JR$ with
$U^{(R)}$, nominal scale $R$. In Section~\ref{cv:split}
take threshold $hL_+^2$ times radius, rounding up dyadically
and including factor two in $K_a$.

Truncated length ratios
are $\le16hL_+^2JB=2^{O(a)}$. Tags inherit their moves and
depart on leaving. Child ends also move $O(L)$ times, since a
new support has mass at most $9/16$ of its parent. Thus detection
costs $2^{O(a)}$ per initial tag and edit by~\eqref{cv:work}.
Internal diameters are bounded by $Jr$ and $J^2R$~respectively.

Build $Y$ by~\eqref{cv:edges} using only clusters with at least
$B$ tags, requiring clients also for top clusters. Failure persists
in descendants. Each retained cluster has a loop.
Recurse once, if nonempty, with threshold $32R$ and only the
edge-end tags. With $s_0=2+\log R$ the child starts~with
\begin{equation}\label{cv:small}
              m_1\le 2s_0^2\Xi^2m_0/B.
\end{equation}
Below $B$ tags use direct nonnegative searches permanently.
In this case a simple path uses fewer than $B$ edges, so diameter
$\le R$ implies rounded diameter $\le2R$ for $U^{(R)}$.

\hd{Lifting a distant pair}
Suppose at least $B$ tags remain. If an ordinary cluster at $R$
has fewer than $B$ tags and a client $x$, take $y$ outside by
examining at most $B$ tags.
Any simple path to $y$ of length $\le R$ has rounded length
$\le2R$ through its first $B$ edges, forcing $B$ points or $y$
into the cluster. Use lists for this~test.

Now every $x$ has a retained top client cluster $T(x)$.
Indeed any ordinary cluster $C$ containing $x$ lies in $T(x)$ by
$U^{(R)}\le(R/r_C)U^{(r_C)}$, in particular the ordinary client
cluster at $R$. Represent each ordinary node by any member and
each top node by a client. Each node reaches its representative's
top cluster in at most one~edge.

Take a simple path of length $\le R$ between representatives.
For fewer than $B$ edges the ordinary client cluster of its
start at $R$ lies in both top clusters by rounded distance
$\le(J+2)R$. Otherwise divide into $B$-edge segments, appending
the short remainder to the last. Round lengths up to powers
$r_j\le R$ with $\sum r_j\le2R$. Each segment has rounded path
length $\le3r_j$ and lies in its start's client cluster at $r_j$.

Consecutive segments at the larger scale $r$ together cost
$\le6r$, so the smaller segment supplies $B$ common tags.
The end segments similarly meet the respective top clusters.
Including both endpoints and their top clusters the nominal
scales sum to at most $6R$. Each edge costs at most twice the sum
of its endpoint scales. This gives a walk of length at most $24R$.
Consequently representatives of child vertices farther than $32R$
are farther than $R$ in the parent. Conversely a common
tag realizes each child edge at cost $\le J^2$ times its length,
so diameter is at most $J^2(2R+\operatorname{diam}Y)$.

\hd{Transferring demands}
At level $i$ with $R_i=32^iR_0$ price every support, including
those omitted from $Y$, at
$D_C=J_i^2r_C$, $l_{C,e}=U_e^{(r_C)}$, ratio $J_i^2 B_i$.
Drop longer edges without losing certifying paths. Current edges
project throughout earlier requests by their two end tags.
Below $B_i$ tags also start the entire graph $Z$ with $D_Z=2R_i$
and truncated $U^{(R_i)}$, ratio $\le2B_i$.
On a price request all nonempty levels have certified diameter,
since distant answers propagate up. The last is small so $Z$
has the required diameter~then.

Start at $d_0=a$. Put $d_i(v)$ on $v$ in $T(v)$, adding it to
$d_{i+1}(T(v))$, or on $v$ in $Z$ at the last level.
Call these demands $a^0_C(v)$ and write
$A_i=\sum_v\max d_i(v)$, $E_i=\sum_{C,v}D_C\max a^0_C(v)$.
A vertex name follows only $O(L)$ top clients by tracking any
tag there at its last appearance. Hence
\begin{equation}\label{cv:lift}
       A_{i+1}\le O(L)A_i,\qquad E_i\le O(L)J_i^2 R_i A_i .
\end{equation}
In particular no branching factor $\Xi_i$ occurs~here.

\hd{Transferring prices}
Work backwards from the last level. Within a level sum current
local prices by edge identifier, take the historical maximum
and round up to a power of two, leaving zero unchanged. On the
child graph do the same for the sum over all current parallel
edges of a distinct pair $C,D$. Divide this pair price by its
common length $U_f=2\max(r_C,r_D)$ to obtain $w$. With $k>0$
remaining common tags, put $w/2^{\lfloor\log k\rfloor}$ on
each tag in both parent clusters, at its current vertex. These
additional demands and the external ones make the input to
Section~\ref{cv:price}.

For fixed names the common tag set only shrinks. Number tags
in reverse order of departure, breaking ties arbitrarily.
The $j$th tag receives at most $2\max w/j$ and visits $O(L)$
positions. Each edge visits $O(L)$ pairs, and
$D_C+D_D\le J_i^2 U_f$. Write $E'_i$ for the version of $E_i$
with actual demands, $M_i$ for the local vertex, tag and edge names,
$P_i$ for the sum of peak level prices and $Q_i$ for the price
unit. Harmonic summation and~\eqref{cv:peaks} give
\begin{equation}\label{cv:down}
 E'_i\le E_i+L^{O(1)}J_i^2 P_{i+1},\qquad
 P_i\le L^{O(1)}(E'_i+Q_iM_i).
\end{equation}
For the analysis start with $\alpha_0=\alpha$ and input labels
$y^0=y$. At level $i$ use \eqref{cv:med} with factor $K_i=X_i^{O(1)}$
and tolerance $\alpha_i$. Rounding lengths up can only decrease
the right side. Give child vertex $C$ label $\mu_C$ and
put $\alpha_{i+1}=K_i J_i^2\alpha_i$.

At any common tag the two
excesses at its vertex sum to at least
$(|\mu_C-\mu_D|-\alpha_{i+1}U_f)_+$ since $D_C+D_D\le J_i^2U_f$.
Thus the additional shares pay for the child edges.
Along the chain of top clients the tolerances sum to at most
$\sum_i K_i J_i^2 R_i\alpha_i$. By the triangle inequality,
excess beyond this sum about the final center $\mu_Z$ is paid
by the local excesses with weights $a_C^0(v)$. Applying
\eqref{cv:med} from the last level back gives factor
$\prod_i X_i^{O(1)}$.

\hd{Size and time}
Let $u=\lceil\sqrt L\rceil$, $a_{\max}=\lfloor L/\ell^2\rfloor$,
and~set
\[
 a_0=u,\quad a_{i+1}=\min\{a_{\max},\lfloor(1+\eta)a_i\rfloor\},
 \qquad b_i=\sum_{j<i}a_j,\qquad Q_i=2^{\lfloor b_i/4\rfloor}.
\]
Here $\eta>0$ is sufficiently small. Choose $C_1$ so
$\Xi_i\le2^{a_i/64}$. Write $m_i$ for initial tag counts.
By~\eqref{cv:small}, $m_{i+1}\le2^{-a_i/2}m_i$ and
$m_i\le M2^{-b_i/2}$, as $s_0=O(L)$ through the first $O(L)$
levels. This also bounds the number of levels by $O(L)$.
Up to the cap growth is at least geometric with ratio
$1+\eta/2$ except for the truncated step. There are $O(\ell)$
such steps and $O(\ell^2)$ further levels. Hence
\[
 \sum_i(L/a_i+\ell^2)=O(\sqrt L),\qquad
             \prod_i(L J_i X_i)^{O(1)}=H^{O(1)}.
\]
This bounds the diameter stretch, accumulated tolerance and comparison~loss.

Structural work, including all $M_i$ names, is at most
$m_i2^{O(a_i)}$ per level. Charge initializations to memberships,
changes of positions and length classes to the $O(L)$ changes
of a tag, and changes of intersection lists to ordered pairs
of its historical names. The direct small-graph computations
cost $B_i^{O(1)}L^{O(1)}$ per actual structural edit. Cache the
answers on other reads. Choose a fixed $c$ covering all these
exponents and those of~\eqref{cv:work}. As
$a_i\le u+\eta b_i$, choosing $\eta<1/(16c)$~gives
\[
  \sum_i Q_i m_i 2^{c a_i}\le MH^{O(1)},\qquad
                   \max_i 2^{c a_i}/Q_i\le H^{O(1)}.
\]
Equations~\eqref{cv:lift} and~\eqref{cv:down} now give
$E'_i,P_i\le WH^{O(1)}$. Non-input work for local prices is
bounded by $\sum_i(M_i+E'_i/Q_i)2^{c a_i}\le WH^{O(1)}$,
proving the claimed estimate even for concentrated~demands.

Between requests transfer only net changes, subtracting the
old amount on receiver changes and combining by destination.
Beyond structural work this sends constantly many records per
change to the next level. Even over $O(\ell^2)$ levels work stays
$(W+T)H^{O(1)}$. On return keep intersection lists per unordered
pair, refreshing all shares on pair price or dyadic list-size
changes, $O(L)$ times. Moving tags transfer their own~shares.

Combine before installing ports, retaining unchanged certificates.
Local capacities induce no structural edits. Integer prices divide
only by length and one dyadic count for shares. As $b_i\le2\log M$
on nonempty levels, polynomial word bounds suffice. Enlarge them
by a fixed power before choosing $\eta$, since remaining $H^{O(1)}$
factors are eventually below $N$. This proves~\eqref{cv:conclude}.

\Needspace{.42\textheight}
\subsection{The covers for the gradient matrix}\label{cv:finish}
For each dyadic $R$ of Section~\ref{gr:matrix} apply
Section~\ref{cv:split} with $h=H$ and threshold $HL_+^2R$.
Use Section~\ref{cv:recurse} within each induced support, with
this threshold. Continue splitting on distant answers and
request prices only on settled supports. There are $H^{O(1)}$
historical names per tag per scale and $H^{O(1)}R$ bounds the~diameters.

The initial vertex and end tags cost $O(S)$.
Sum~\eqref{cv:conclude} over all local graphs with the member
demands from Section~\ref{gr:matrix}. Taking historical peaks
of the sums on each original edge gives~\eqref{gr:center}
and the asserted work and price bounds. Structural changes are
reported before demands, followed by the new~prices.

On star splits keep the largest group of ends under the old name.
Each moving tag halves its group size, hence moves $O(L)$ times.
Interpret Section~\ref{gr:matrix} on tags, constant at each vertex.
Children inherit values, preserving old edge differences. Truncate
on intersections of initial supports with current fine sets after
identifying coincident tags. Later departures through the same pair
were already zeroed since fine clients only~shrink.

Below unit scale
use current singletons with the same inheritance rule.
Charge intersection and row edits to scanned end tags.
The sum of peak incident masses over vertex names is $O(L)R_*$ by
the move count. Transfer moved masses and copy potential labels to
children as in the matrix edit rule. Thus all bounds of
Section~\ref{app:gradient} apply with enlarged powers of $H$.

\addtocontents{toc}{\protect\newpage}

\bookmarksetup{startatroot}
\partline{Part V}{Batched compression}
\renewcommand{\runningpart}{Batched compression}
\Needspace{12\baselineskip}
\section{Two compressions and batched slack updates}\label{app:midbase}

We prove the bounds of Section~\ref{sec:compression} at and above
the transition to polynomial density. Both algorithms run the
same iteration. They differ in how they store the slacks and
apply a~step.

First we compress the graph twice. Section~\ref{dc:sparse}
finds directions on the compressed graph. Sections~\ref{do:outer}
and~\ref{do:maintenance} choose and implement a step with one
explicit record per~row.

At higher densities Sections~\ref{app:midparams} and~\ref{app:midgraphs}
group the records into wide blocks. Sections~\ref{app:midwide}--\ref{mw:timers}
implement the iteration on these blocks. In particular the affine
test of Section~\ref{mw:trial} also applies to the explicit
representation with just one stream. Sections~\ref{app:midflow}
and~\ref{app:midcounts} give the failure certificate, recovery
and time~bound.

Here $m$ counts arcs after the
initial reduction, $N=\roundup{2^{16}(n+m+1)^2}$, $L=\log N$ and
$\ell=\ceil{\log L}$. We use the conventions of Section~\ref{dc:group},
using~\eqref{eq:fixedA}. In~particular
\[
 a=\Theta(x_0),\quad r_0=O(L^{1/4}),\quad
 G=A^c,\quad E_0=\exp(O(r_0)),\quad Y=\exp(O(u)).
\]
The last two bounds can increase by fixed powers in successive uses.
Only $E_0$ is affordable in work repeated $mL$ times. Since
$Y\exp(O(r_0\ell))=A^{o(1)}$, the bounds in Section~\ref{dc:sparse} apply also to expression sizes.
Fix an integer $q_0$ larger than the absolute exponents in its work,
approximation and motion bounds. Set
\[
\begin{gathered}
 \phi=A^{-2q_0},\quad \sigma=G/\phi^4,\quad
 g=\sigma^{16c_0},\quad P=g^2=A^{p_0},\quad U=P^2,\quad B=UA^{q_0},\\
 J_s=8,\quad H=N^{60},\quad Q=N^{96},\quad
 R_*=(m+nP)/B,\quad R_b=\phi^{-2},\quad Q_b=4R_b/\phi .
\end{gathered}
\]
Choose the even integer $c_0$ after fixing all polynomial procedures on
small tables. We require $p_0=32c_0(c+8q_0)>512(q_0+1)$ and will ensure
$B\le N^{1/256}$. The local budget $R$ below is distinct from the inverse
density in the main~theorem.

\Needspace{10\baselineskip}
\subsection{The representation and its costs}\label{ma:contract}

A live original arc is a row. It submits $(S_e,T_e,b_e)$ initially, on
change and on withdrawal, counting both sides where applicable. $S_e$ is a
nondecreasing power of $\sigma$ in $[1,\sigma H]$, and $T_e$ is a power of
two in $[1,2H]\cap[S_e/(4\sigma^2),2S_e]$. The mass $\mu_e$ can change
without a submission. Assume
\[
 \sum_e\mu_e\le N^3,\qquad
 \mu_e\ge(8BJ_s^2)^{-1},\qquad b_e\ge(8B)^{-1},\qquad
 \mu_e\le b_e\le4J_s^4\mu_e
\]
with $b_e$ a power of two. Write $S'$ for the number of submitted sides
and $R\in[R_*,N^3]$ for an upper bound on their total $b_e$. The
construction can permanently mark $O(UR_*)$ rows, requiring
$b_e\ge1/U$ immediately upon~marking.

\begin{proposition}\label{ma:compression}
There is a dynamic directed graph $J$ containing the original vertices.
Its arcs, called coordinates, have fixed endpoints, weights $z_a$, scales
$T_a$ and capacities $C_a\in Q^{-1}\N_{>0}$ during their lifetimes.
A row has a signed path $P_e$ of distinct coordinates of scale $T_e$, of
length below a power of two $K=O(1+\log r_0)$. With traversal signs
$\epsilon_{ea}$,
\begin{equation}\label{ma:cap}
 r_e=w_e-\sum_{a\in P_e}\epsilon_{ea}z_a,\qquad
 C_a\ge\max\left\{(UT_a)^{-1},128\sum_{e:a\in P_e}\mu_e/T_e\right\},
 \qquad \sum_a C_a\le N^5.
\end{equation}
For every price $p$ and $f(x)=\min(x,h)$, $0<h\le\infty$, some extension
$y$~satisfies
\begin{equation}\label{ma:loss}
 \sum_a C_aT_a f(|z_a+(\nabla y)_a|/T_a)+\sum_e\mu_e f(|r_e|/T_e)
 \le Y_{\rm fit}\sum_e\mu_e f(|w_p(e)|/T_e),\qquad
 Y_{\rm fit}=J_s^5 E_0 .
\end{equation}
This also holds with weights and residuals zero on the same topology.
Counting both sides of all path changes and weighting them by the current
$b_e$ in $W_b$~gives
\begin{equation}\label{ma:edits}
 W\le E_0(S'+m+nP),\qquad W_b\le E_0R,\qquad T_J\le E_0UR,
 \quad \sum_{\rm creations} C_aT_a\le E_0 R .
\end{equation}
Here $T_J$ counts structural edits including vertices. The local work is
$O(((m+nP)L+S')E_0)$, excluding attaching the~clocks.
\end{proposition}

At each coarse scale $S$ start with the physical graph on rows $S_e\le S$,
deleting as rows leave or cut edges are removed. Give each vertex
$\nu(v)=P+\deg_{\rm initial}(v)$ fixed ports, counting both ends.
Write $M=\sum_v\nu(v)$. The first compression splits along sparse cuts,
marking every row at its first separation at any scale. It maintains
reports $a_C(v)$ in each block $C$, giving a center $z_C$ for any $p,f$~with
\begin{equation}\label{ma:access}
 \sum_{v\in C}\nu(v)|p_v-a_C(v)-z_C|_f
 \le Q_bY\sum_{e\text{ in }C}|w_p(e)|_f.
\end{equation}
Here $|x|_f=f(|x|)$ and the inequality holds for all the losses of
Section~\ref{dc:group}. Give $C$ a separate center vertex for each
admissible $T$. Its stars from $v$ have weight $-a_C(v)$. The second
compression uses these stars for low demand and constructs extra
coordinates for larger demands. We use Lemma~\ref{ma:local} to build the paths assuming
\eqref{ma:access}, then construct the~reports.

\Needspace{10\baselineskip}
\subsection{Paths at a fixed scale}\label{ma:paths}

Set $\rho=\sigma^{-4}$~and
\[
 d_0=g,\quad h_i=2^{\floor{(\log d_i)/c_0}},\quad
 d_{i+1}=d_ih_i,\quad j_i=2+\ceil{20\log_{h_i}N}.
\]
Stop at the first $m_1$ with $d_{m_1}>N^4$. Since $\log d_i$ grows
geometrically and $h_0=\sigma^{16}$,
\begin{equation}\label{ma:levels}
 m_1=O(1+\log r_0),\quad \sum_i j_i=O(r_0),\quad
 \prod_i h_i=N^{O(1)},\quad j_i/h_i=o(\rho).
\end{equation}
Use a dedicated copy of the input arc with capacity $2^{12}b_e/T_e$
for $b_e\ge1/U$. Handle the other submissions in streams indexed by
$(S,T,b)$ with no time subdivision. At a vertex use groups of $d_0$
incidences in each stream as level-zero names for the same physical
vertex. Fill a vacancy by the last entry, changing a constant number of
records. Delete affected records before inserting any. The total number
of slots including incomplete groups at a given $(v,S,T)$ is at most
$\deg_{\rm initial}(v)+O(L)d_0\le 2\nu(v)$.

Each name $x$ at level $i$ has a fallback star to its physical block
center $C$, with weight $a_x$. At level zero the names at $(v,S,T)$
share a single star of weight $-a_C(v)$ and~capacity
\[
                   C_*\rho\nu(v)/(UT)
\]
for a sufficiently large constant power of two $C_*$. On other levels
the star has $C_*\rho d_i$ units, one unit being $b/T$. Suppose, as
proved below, that the total volume of report changes and center changes
over all scales is at most $MA^{6q_0}Y$. Then total capacity times scale
of all level-zero stars created is $O(M\rho A^{6q_0}Y/U)=O(R_*)$.
For any physical edge contributing to~\eqref{ma:access},
$T_e\le 8\sigma^2 T$. Subadditivity and the lower mass bound show that
the level-zero star loss in~\eqref{ma:loss} is at~most
\[
 O(J_s^2 \rho\sigma^2 A^{7q_0}Y)=o(1)
\]
times original loss, even summing over $O(r_0 L)$ scale pairs and
allowing fixed powers of $E_0$.

\hd{Bundles}
Write $d=d_i$, $h=h_i$, $t=d/h^{120}$, $D=h^{40}$ and $k_0=\rho d$.
For readings between the same endpoints use a dedicated median coordinate
upon reaching $2k_0$ readings. A snapshot of $k$ readings contributes
$2^{12}k$ units. Refresh after $k/8$ edits, including replacements, and
revert to the fallback below $k_0$. At least $3k/8$ of the original
readings still witness the median against any target. Scans, total
snapshot sizes and reassignments are linear in~edits.

On an endpoint
change count every surviving reading as changed and make a new snapshot
only after all endpoints agree. A large batch also pays its own new
entries. Treat a heavy unordered cell similarly, using thresholds
$d/D$ to enter and $d/(2D)$ to leave, orienting readings consistently.
Move the entire cell out before an insertion would exceed the light
cell bound. A loop stays in the residual with empty~path.

\hd{Joining the two ends}
Give both orientations of every light edge to Lemma~\ref{ma:local}.
Each end $x$ receives an arm of weight $z_x$. A row remainder takes
the fallback. For column remainders use $v_{xj}+a_j$ as readings from
$x$ to $C$, bundled by $x$ with its own fallback for small bundles.
For a new local table $B$, order the $k_B$ records by row and divide
them into groups of sizes in $[dh/2,dh]$. Create a next-level vertex
$V$ per group, with comparison potential $p_V=z_B$.

Give $x\to V$
weight $-b_{Bx}$ and $2^{12}$ times the larger of $t$ and the initial
group share of row $x$ in units. A row meets at most two groups, so
the total basis is $O(k_{Bx})$. Never fill holes. Delete an arm when
its row is pruned and keep even empty group vertices until the table
dies. For all these vertices use a common fallback weight, the median
of $a_x+b_{Bx}$ over the live records of the table. Use the eighth
refresh rule and store just one weighted entry per~row.

For an edge $xy$ set $w'=w_{xy}-z_x+z_y$. If both arms meet at $C$,
use just the two arms. If one reaches $V$ and the other $C$, orient
$w'$ from $V$ to $C$ and bundle by $V$, with its fallback. If both
reach next-level vertices pass $w'$ to the next level. Its degree bound
is $dh$. At the final level all current inputs can use fallback stars
since their number never increases and is at most $m$. Concatenate
the first arm, the middle path and the reverse last~arm.

Different
levels have distinct vertices and an original loop was already removed.
Cancel any opposed copies of a shared physical star. This gives the
claimed path length. A fallback serves row remainders, its small bundle
and small bundles passed from the previous level, in total $O(\rho d)$
uses. A column reading of its value consumes no path capacity.
Since $t,k_0\gg A^{q_0}$, $b\ge1/(8B)$ and $\nu(v)\ge P$, all
capacities satisfy both lower bounds of~\eqref{ma:cap}. Their power-of-two
denominators divide $Q$ since $8B\sigma^4T\le N^{96}$.

\hd{Loss}
At a completed update, both members of a pair are current readings in
the same column. The surviving rows and columns of each local table are
connected by expansion. Induction shows that each table is within one
current physical block even for groups now empty. When a center changes,
change the corresponding reading endpoints before the next median test.
No estimate needs an old cross-cut reading as~evidence.

Let $E_i$ be the sum of current input losses in a stream at level $i$,
and let $A_i=\rho d_i\sum_x|a_x+p_x-z_{C(x)}|_f$, counting level-zero
names. The table arms cost $\exp(O(j_i))E_i$ including padding.
The large column bundles cost
$O(\exp(O(j_i))E_i+j_i A_i/(\rho h_i^2))$ by the column guarantee.
Each $x$ supplies at most $d_i$ fallback samples, and the slot sum at
the next level for table $B$ is at most $2k_B$, so
\[
 A_{i+1}\le O(A_i+\rho\exp(O(j_i))E_i).
\]
Telescoping over the two arms bounds the total loss of all middle
readings by $\exp(O(j_i))(E_i+A_i)$, including those sent on. Heavy
cells pay directly for their medians. Thus the same bound applies to
all new coordinates in units and to $E_{i+1}+A_{i+1}$. Iterate using
\eqref{ma:levels}, apply the result to $f(\cdot/T)$ and multiply by $b$.
The shared stars and the input mass bounds pay for the sum over streams.
Telescoping once more along each path and using~\eqref{ma:cap} pays for
residuals. The directed inequalities of~\eqref{dc:localfit} also hold
with zero weights and estimates. This proves~\eqref{ma:loss} in both~cases.

\hd{Separating shape edits from changes to star readings}
For a stream let $Z_i$ count input edits and $V_i$ count fallback weight,
endpoint and existence changes multiplied by $d_i$. We~claim
\begin{gather}
 Z_{i+1}\le \exp(O(j_i)) Z_i,\qquad
 V_{i+1}\le \exp(O(j_i))(Z_i+V_i), \label{ma:shape}\\
 \text{work, path changes and new capacity in units at }i
 \le \exp(O(j_i))(Z_i+\rho V_i). \label{ma:thin}
\end{gather}
First make all ordinary table changes. Only middle edges between two
new vertices pass to the next level. They use the fixed local estimates
and the input weight, independently of fallback stars. The first
inequality follows from Lemma~\ref{ma:local}. The table sizes pay for
the arms and vertices at birth and~death.

Next propagate fallback changes through the completed tables. Each
live row contributes $\Omega(t)$ readings, so a star change modifies at
most $O(d_i/t)$ weighted entries by inverse lists, in $O(\rho d_i)$
work. Increment the edit counters by their multiplicities. A table
refresh requires $\Omega(k_B)$ changes, and the weighted selection costs
$O(1+k_B/t)$ plus $O(k_B/d_{i+1})$ for writing stars. Its new volume
is at most $2k_B$. A change of the whole center changes every remaining
sample endpoint. This proves the second estimate in~\eqref{ma:shape}
while spending just the allowance in~\eqref{ma:thin}.

A changed star has $O(\rho d_i)$ actual users and column readers.
Refresh the bundles from rows to $C$, then the middle bundles from
$V$ to $C$. Each uses the eighth rule once. A center change affects
each surviving member through its arm to $C$, paying for the new
snapshot. Arms ending at $V$ keep their weights. Count a small middle
bundle using the next star at its own level. This proves~\eqref{ma:thin}.
Keep pointers to original rows. On first touch settle the old clocks
once, attach the final path after all movements, and enqueue any new
submissions due to resets, marking or price changes. All intermediate
changes occur with clocks~stopped.

For level zero, empty aliases cost constant work and produce no samples.
Charge $V_0$ just for actual weight or center changes with old or new
samples. Using the group bound and $b<1/U$,
\[
 \sum Z_0=O(S'),\quad \sum bZ_0=O(R),\quad
 \rho\sum V_0=O(M\rho A^{6q_0}Y),\quad
 \rho\sum bV_0=O(R_*).
\]
Iterating~\eqref{ma:shape}--\eqref{ma:thin} proves the path and capacity
creation bounds of~\eqref{ma:edits}. A private vertex has a star and
each coordinate contributes at least $1/U$ to the capacity times scale
sum, giving the structural bound. Reading a whole path costs another
factor $O(K)$ absorbed in $E_0$. Expression sizes multiply by at most
$\prod_i2^{O(j_i)}h_i^{O(1)}=N^{O(1)}$ using current inputs~throughout.

\Needspace{10\baselineskip}
\subsection{Projecting onto the physical vertices}\label{ma:project}
At one coarse scale maintain a projection under physical deletions
and cuts, allowing up to $N$ input edges including distinct parallels.
An option supplies a representative reading to a physical destination.
For a shore $X$ let $a(X)$ count originating options and $d'$
crossing projection edges. We~obtain
\begin{equation}\label{ma:cut}
 |\partial X|\le 2\sigma d'+R_b a(X)+R_b|X|,\qquad
 \deg'(v)\le E_0\nu(v)/\sigma.
\end{equation}
In each component of input loss $E$, projection loss times $\sigma$
and total representative loss are each at most $E_0E$. Exceptional
edges outside the first cut term number at most component volume
divided by $\sigma^5$. At most $\nu(v)/\sigma^5$ representatives end
at $v$. Work and representative changes are bounded by $ME_0$,
projection edits by $ME_0/\sigma$, option births and deaths by
$ME_0/R_b$.

\hd{Locations}
Use~\eqref{ma:levels} with fixed initial incidence groups of size
at most $d_0$. Keep two return arrays per level-$i$ location,
of lengths $C_1^{m_1-i+1}d_i/\sigma^j$, $j=1,8$, for large dyadic
$C_1$. A slot at $x$ holds $(v,t_x)$ of loss $|t_x+p_x-p_v|_f$,
initially its physical vertex with value zero. Use the heavy and
light procedure without fallback stars. Light edges with both arms
pass on their middle edge unless its ends~agree.

Missing arms and
all last-level edges are exceptional. Other inputs have routes
through locations. Give an arm one parallel edge per $\sigma$
units of initial group share padded to $t$, rounding up. For heavy
cells use twice the snapshot count before dividing. Thus parallel
families cover their uses at $\sigma$ per edge in aggregate.
Outgoing incidences and incoming arms are $O(d_i/\sigma)$ per
location by row and group bounds including two boundary rows.
As in Section~\ref{ma:paths}, parallel loss times $\sigma$ and
input losses across levels are bounded by $E_0E$.

Assign upper locations of $B$ distinct lower slots. In each array
reserve $\floor{c'C_1^{m_1-i+1}k_{Bx}/\sigma^j}$ slots per surviving
row $x$. Small $c'$ fits since rows retain a constant fraction. Large $C_1$ suffices since surviving $k_{Bx}$ sum to at
least $k_B/2$, upper degrees to at most $2k_B$ and
$k_{Bx}\ge t\gg\sigma^8$. Return via $(v,t_x)$ as $(v,b_{Bx}+t_x)$,
adding at most $|p_x-b_{Bx}-z_B|_f$~error.

Injectivity and local fit
give total loss times $\sigma^j$ at most $E_0E$. Move only removed
rows' returns by free lists after deletions, skipping dissolving
tables. Recompute from current lower entries, propagating to at
most one slot per higher level. Each row departs once, giving
$ME_0/\sigma$ changes by table births and~\eqref{ma:shape}.

\hd{Projection}
Assign parallel incidences distinct first-array slots locally.
Join each location's slots by Section~\ref{dc:fixed}'s constant
degree graph of expansion at least one and weight zero. Project
both kinds between slots $(v,t_x),(u,t_y)$ to $vu$ of weight
$-t_x+w+t_y$, dropping loops. Constant degree and injective returns
give the degree, loss and edit~bounds.

Even logarithmic expander
overhead fits $\sigma$. Color slots by their physical shore and
locations by majority. Internal expansion bounds minorities by $d'$.
Each meets at most one parallel edge, so at most $2d'$ parallels
join opposite majorities including dropped loops. Every nonexceptional
crossing uses such a family, giving the first cut~term.

\hd{Options}
At a missing arm use the row with zero reading for a row remainder,
column $j$ with $v_{xj}$ for a column remainder. Borrow a distinct
second-array slot there since $O(j_i d_i/h_i)=o(d_i/\sigma^8)$,
using either end at the last level where $d_{m_1}>N^4$ and there
are at most $N$ inputs. From the corresponding original endpoint
follow earlier arms, this reading and the return. From the opposite
end first traverse the original edge. Their losses charge those
of the indicated parts. At~most
\[
    4(m_1+1)C_1^{m_1+1}\nu(v)/\sigma^8\le\nu(v)/\sigma^5
\]
end at $v$.
Table connectivity and same-column pairing keep all readings in
current components, proving the exceptional count by~summation.

Compact each source list by moving its last entry. Choose $h$
distinct representatives for $h$ options per use, by default the
first $h$. For length $u$ raise $h$ at $R_b(h+1)$ and lower below
$hR_b/2$. Thus $h\le u<R_b(h+1)$, proving~\eqref{ma:cut}.
Changes of $h$ require $\Omega(R_b)$ intervening edits. Individual
edits change constantly many representatives. Ordinary table,
second-array and middle-edge edits of~\eqref{ma:shape} cover these
changes including recomputation along the short~chains.

\Needspace{10\baselineskip}
\subsection{Constructing access reports}\label{ma:reports}

\hd{Snapshots}
Share the projection across blocks of a coarse scale. Choose dyadic
$16\le A_0\le Y$ exceeding ten times its degree and loss factors and
absolute cut constants. Start a period on a block of volume $s$
by copying its projection, accepting only deletions including old
versions on changes. Physical cuts update the projection first.
Keep the period on the larger side, freezing departing entries.
Each live edge points to at most one receptive snapshot. Clear
pointers by scanning departures or discarded~snapshots.

Give each snapshot edge $G$ copies, each vertex
$G\ceil{\nu(v)/\sigma}$ extra permanent ports. Converted volumes
(times $\sigma/G$) lie between $\nu(v)$ and $A_0\nu(v)$.
Use Section~\ref{dc:aux} at $\phi'=\phi/C$,
$C=A_0^7$, detaching smaller auxiliary sides.
Write $p'$ for departed physical volume, $j'$ for scheduled snapshot
deletions before replication, $J=\sigma j'+s/\sigma^5$, $b'$ for
cumulative converted detached volume and $h$ for detached physical
volume still in the block. Then $b'\le A_0(h+p')$ and the latter
set has physical boundary at~most
\begin{equation}\label{ma:detach}
                     2A_0^2(4\phi'b'+J).
\end{equation}
Indeed every crossing copy of the detached union in the initial
snapshot was cut or charged to deletion. Apply initial majority
counting with $s/\sigma^5$ exceptions, then restrict to~survivors.

Restart first if $C^3(J/\phi+p')\ge s$. Otherwise split off detached
vertices when $h>0$, $h\ge C(J/\phi+p')$. By~\eqref{ma:detach} their boundary is at~most
\[
 2A_0^2(4\phi'b'+J)
   \le \frac{18 A_0^3}{C}\,\phi h
   \le \frac{\phi h}{100A_0},
\]
since $J\le\phi h/C$ and $p'\le h/C$. Restart there, also restarting
the other side if $h\ge s/C$. Just before first reaching this latter
threshold $b'\le A_0(s/C+p')$, so just after, retained auxiliary
volume is at least $s/3$, leaving at least $s/(4A_0)$ physical volume
after departures. Thus sparsity is at most $4\phi$. Test after each
auxiliary split before path repair. Process one physical cut at a time,
scheduling losses in affected periods before resuming repairs. Read
reports only after all copies of deletions are~processed.

At stabilization zero-weight fit gives connected retained auxiliary
side, intersecting and thus contained in the current physical block
since all departing crossings disappeared. Its surviving snapshot
edges are live. Use auxiliary reports as anchor samples on all retained
ports. Replication, conversion and projection loss bound total anchor
loss against one center by $YE/\phi$. Detached vertices request one
sample per port, with $h\le C(J/\phi+p')\le s/C^2$. Requests only
increase on remaining~vertices.

\hd{Batch routing}
Group $Q_b$ requests per unit per source, dropping incomplete units.
Merge by binary carries on arrivals including interruptions, leaving
withdrawal holes and rerouting only live units. Cap bins at largest
dyadic $D\le s/(2^{15}Q_b)$ (without one no units exist).
Repack occupied top on carry since fewer than $D$ units are live.
One such carry per $D$ arrivals gives $O(L)$ nominal units charged
per arrival. At most $10L$ batches total at most $2DQ_b$ nominal
requests, counting one version during~merges.

For a batch of nominal size $k\le2DQ_b\le s/2^{14}$ use $A_1\sigma/R_b$
units each direction per projection edge with integer $A_1$ exceeding
the cut coefficient. Give $v$ local sinks numbering
$\floor{\ceil{(L^{-2}+8k/s)\nu(v)}/Q_b}$, then one per option.
Use Section~\ref{dc:aux}'s lowest-height excess rule, pushing one
admissible unit or raising by one, filling local sinks first.
Positive height fills at least half nominal local quota by $P\gg L^2Q_b$.
Thus height sets $S_i$ at least $i$ satisfy
$\nu(S_1)\le\min(2L^2k,s/4)$.

For $i\ge2$ edges from $S_i$
outside $S_{i-1}$ saturate outwards. Their capacity plus used
options in $S_i$ is bounded by initial supply there plus inflow
from $S_{i-1}\setminus S_i$. Multiply by $R_b$. Using
$R_b/Q_b=\phi/4$, $R_b/P=o(\phi)$ and degree bounds for intermediate
edges,~\eqref{ma:cut} gives
\[
 |\partial S_i|\le\phi\nu(S_i)+D_1\nu(S_{i-1}\setminus S_i),
                         \qquad D_1=O(A_0).
\]
At height $\ceil{100D_1L/\phi}$ remaining excess forces a nonempty
$S_i$ with second term at most $3\phi\nu(S_i)$ by geometric growth.
It contains all excess and has at most $s/4$ volume, while
the remaining physical volume is at least $(1-C^{-3})s$.
Find $i$ by height counts before scanning incidences. Decompose flow,
remove cycles and register the~cut.

A delivered unit supplies $Q_b$ samples of terminal report minus
signed path reading, appending the representative traversal for
an option. Inverse lists interrupt paths on projection deletion or
option withdrawal. Requeue surviving sources. At cuts paths from
surviving sources to removed excess necessarily break by projection
containment. Restart discards requests. Cache sums up to options,
changing only final readings and dependencies on representative~edits.

For $h$ options take consecutive groups of $10L$ entries each
($h\le2u/R_b$), assigning a different index per batch, releasing
old indices before merging. Changes of $h$ pay $O(L)$ from
$\Omega(R_b)$ edits. Each individual edit affects constantly many
entries and at most one path per entry. Distinct representatives
within each batch preserve both loss and dependency~bounds.

\hd{Work and stabilization}
Smaller volumes sum to $O(ML)$ by halving. Pay restarts from
$C^3(J/\phi+p')$ or $O(C)$ times smaller volume on large detachments.
Since $\sum\sigma j'\le ME_0$ and $C^3/(\phi\sigma^5)=o(1)$,
$\sum s\le MY/\phi$. List vertices and projection edges by pointers,
scanning physical ports only on smaller sides. Section~\ref{dc:aux}
bounds vertex and snapshot work~by
\[
    Y(1/P+G/(\sigma\phi^2))\sum s\le MY(1/(P\phi)+\phi)=o(M).
\]
Lowest-height excess at $v$ is at most $\nu(v)/Q_b$. Each push
decreases excess times height by one, each raise adds local excess.
Positive-height volume $O(L^2k)$ thus gives $O(Yk/(Q_b\phi))$ pushes.
Degree bounds and $P,\sigma\ge Q_b$ cover scans, height buckets,
decomposition and inverse lists with option cursors. Interruptions
cost $O(\sigma L/R_b)$ units per projection loss and $O(L)$ per
option loss. Including carries process at most
$Y(M/R_b+\sum s/Q_b)\le MY/R_b$ units in $O(MY\phi)=o(M)$ work
plus $O(ME_0)$ representative~edits.

Dropping incomplete units loses at most $O(LQ_b)=o(\nu(v))$
samples per vertex, leaving at least $7\nu(v)/8$. Summing the
local quotas over the live batches gives at~most
\[
 (10/L+16DQ_b/s)\nu(v)+10L\le\nu(v)/32 .
\]
Options add $O(LQ_b)\nu(v)/\sigma^5$, so incoming dependencies
have weight at most $\nu(v)/30$. Start at zero, taking
weighted medians after initial routing. Reselect after edits reaching
a quarter of last sample count, counting replacements twice.
Propagate changes immediately and enqueue once while pending.
Each reselection covers $\nu(v)/6$ edits. Changed volume thus costs
a constant times structural sample changes plus $12/30$ of itself
on every prefix, proving~termination.

At least $\nu(v)/6$ samples witness a stable report against any
target. Relative to the anchor center total weighted loss satisfies
$Z\le6(YE/\phi+Q_bYE+Z/30)\le Q_bY'E$ since each projected edge
supports $O(\sigma Q_b/R_b)$ samples per batch and each option $Q_b$.
This gives~\eqref{ma:access} also with zero weights and~estimates.

Anchor changes and initialization cost $O(Ys/\phi)$ volume per
period and each processed unit or representative change $O(Q_b)$.
Changed volume totals $O(MQ_bY)$. With $O(\nu(v)/Q_b)$ weighted
entries including one anchor, selection, propagation and dependencies
cost $O(ME_0)+MY/R_b+Y\sum s/(Q_b\phi)=O(ME_0)$. Reports append
path sums to one earlier report or anchor, preserving polynomial
expression length along the polynomial event~chain.

Over $O(r_0)$ coarse and $O(L)$ fine scales per coarse scale mark
only first cuts, $O(r_0L\phi M)=O(UR_*)$ rows. Keep center names on
larger sides so names change $O(L)$ times per vertex and scale.
Total changed star volume over pairs is at most $MA^{6q_0}Y$,
giving $O(MA^{6q_0}Y/P)=O(UR)$ edits even allowing logarithmic
work per edit. This verifies Section~\ref{ma:paths} and since
$E_0R<N^5$ proves Proposition~\ref{ma:compression}.

\Needspace{10\baselineskip}
\subsection{Returning a flow once at termination}\label{ma:return}

\begin{lemma}[Balanced digits]\label{ma:digits}
On an undirected multigraph of size $s$ with positive integer
masses $l_v$, degree at most $Dl_v$ and cut size at least
$\psi\min(l(X),l(\bar X))$, balanced integer demands
$|a_v|\le H'l_v$ admit signed integral flows of magnitude
$O(H'/\psi)$ in $O((s+\sum l_v)DL^2/\psi)$ work.
Here $H'\ge1$ is dyadic, $D\ge1$, $0<\psi\le1$ and sizes including
$D,1/\psi$ are polynomial in $N$.
\end{lemma}
\begin{proof}
Subtract $+1$ from half the odd entries and $-1$ from the rest,
then halve. After $\log H'$ repetitions the subtracted vectors
and quotient are balanced, bounded by $2l_v$ and reconstruct the
demand with weights $1,2,4,\ldots,H'$.

Route each vector using capacity $\ceil{4/\psi}$ each way.
Partial net outflow of any cut is at most twice its smaller mass,
leaving at least half the outward capacity. This residual capacity
is at most twice the original capacity incident to the next layer.
Thus forward and reverse residual balls from unsent supplies and
unfilled sinks grow by a fraction $\Omega(\psi/D)$ up to half
and meet within $O(DL/\psi)$~layers.

Attach common terminals at
the specified amounts. In shortest-path layers run depth first
search with cursors, pruning dead ends and sending the bottleneck
on each successful path. New reverse arcs go backwards, so pruning
persists and exhaustion strictly increases distance. Each phase
costs $O(s)$ plus path lengths. There are $O(\sum l_v)$ successes
per vector by integrality. Summing and recombining proves both~bounds.
\end{proof}

All fine scales using the same physical reports can return their
star imbalances together. Only the sum at each physical vertex
matters since the centers balance~separately.

\begin{lemma}[Returning star imbalances]\label{ma:route}
At each coarse scale $S_c$, suppose the physical reports satisfy
\eqref{ma:access} at zero weights in every cluster. Forbid at most
$A^{q_0}$ records. On the remaining support we can route demands
balanced per cluster~with
\[
     |d_v|\le W\nu(v),\qquad
     W=\sigma^{2+1/16}\rho/(US_c).
\]
The demands and signed flows use the grid $\delta\mathbb Z$,
$\delta=N^{-2048}$. Total absolute load over the
coarse scales is $A^{-\Omega(q_0)}\mu_e/T_e$ per row, and total
work is $O((m+nP)E_0)$.
\end{lemma}
\begin{proof}
For each cut, apply~\eqref{ma:access} to its indicator. The left
side is at least the smaller port volume for any center. As this
volume is at least $P\gg A^{q_0}Q_bY$, after the exclusions expansion
is at least $\psi=1/(2Q_bY)$ relative to the original~ports.

Here $\sigma^{-4}+R_b/P=o(\psi)$, $E_0L^2=O(\sigma\psi)$ and
$W\ge\delta$ by $Q_b=4A^{6q_0}$, $\sigma=GA^{8q_0}$ and
$S_c\le\sigma H$.
Drop loops and isolated vertices. Construct the projection once
with arbitrary orientations, zero readings and separate owners,
using actual incidence groups. By the construction its slot
arrays, expanders, parallels and one representative per option
cost $O(ME_0)$ in total. Add an edge per option to its
representative, retaining at most $\floor{\nu(v)/\sigma}$ per
source. Since there were at most $2\nu(v)/R_b$ there,
$4\sigma$ per retained option covers the option term of~\eqref{ma:cut}.
At most $\nu(X)/\sigma^5$ options stay within $X$. Thus
\[
 |\partial X|\le4\sigma|\partial_{\rm new}X|+
                        (4/\sigma^4+R_b/P)\nu(X).
\]
Taking the smaller port shore gives expansion $\psi/16$ for
$l_v=\ceil{\nu(v)/\sigma}\le2\nu(v)/\sigma$ and unchanged
components. Both option bounds give degree $O(E_0l_v)$.
Round $\psi$ down dyadically and apply Lemma~\ref{ma:digits}
per component to $d_v/\delta$ with $H'$ the least power of two
covering one and all $|d_v|/(\delta l_v)$. This costs
$O(ME_0^2L^2/(\sigma\psi))=O(ME_0)$ and sends at most
$F=O(\sigma W/(\delta\psi))$ units per~edge.

Identify upper locations separately within each table $B$, and
identify level-zero copies of each physical vertex with that vertex. Expand each traversal by reversing its first
return, taking the generating edge and following its second return.
Internal expander steps vanish. Assign heavy parallels to distinct
current inputs since $7k/8$ of a size-$k$ snapshot survive and
$\ceil{2k/\sigma}\le7k/8$.

Follow option paths including any original
edge, earlier arms, transformed remainder and second-array return.
Each slot receives $O(F)$ local traffic and inherits from at most
one higher slot. Both arrays together use $O(k_{Bx})$ returns through row $x$.
Each owner supplies at most two option paths.
Thus direct real loads are $O(F)$ and temporary row-to-table
loads on $xB$ are $O((m_1+1)Fk_{Bx})$ by the arm and slot~counts.

Work down from a load bound $D_{m_1}=C(m_1+1)F$.
Replace each returned middle edge $VW$ of $xy$ by $V,x,y,W$.
There is at most one per input, leaving balanced demands
$O(D_{i+1}k_{Bx})$ per row at $B$. Surviving bipartite cells
with current multiplicities have constant expansion in initial
degrees by pruning and the quarter rule. Capacity $O(D_{i+1})$
per reading therefore covers each cut, including zero demands at
columns. A failed flow between attached terminals would contradict
this on the reachable~cut.

Aggregate by cell and use the preceding
blocking phases. Each augmentation saturates a layer edge and
there are at most as many phases as vertices, costing $h_i^{O(1)}$
per table, paid by its size. Split integral loads greedily over
the cell lists. Undo pairs through their common column, at most two
children per parent. Combining both orientations gives
$D_i=C'2^{j_i}D_{i+1}$ with sufficiently large integer constants,
so $D_0=O(E_0F)$ by~\eqref{ma:levels}.

All replacements preserve
physical divergences. Store inverse links at construction and scan
each list once per level, allowing $O(m_1+1)$ per option. This
fits $ME_0$. All sums use $O(L)$ bits since the product of load
factors, $1/\psi=O(\sigma^4)$ and all list sizes are polynomial.
Multiply back by $\delta$. Since $T_e\le2S_c$ and
$\mu_e\ge1/(8BJ_s^2)$, the load relative to $\mu_e/T_e$ over all
$O(r_0)$ coarse scales is at~most
\[
 O(r_0 E_0\sigma^{3+1/16}\rho BJ_s^2/(U\psi))=A^{-\Omega(q_0)} .
\]
The same sum of port work costs $O((m+nP)E_0)$.
\end{proof}

\Needspace{12\baselineskip}
\section{A recursive oracle for directions}\label{dc:sparse}

The symbols $H,\phi,J,Q_j$ used for the recursion are local to this section.
Size $S$ counts vertex and arc slots. The positive integer capacities $c$ sum to at most $N^{110}$, and the signed integer coefficients satisfy $|h_e|\le c_e$. We retain $A$ and $X=\exp(O(u))$ of Section~\ref{dc:group}. Let $\|x\|_c=\sum c_e|x_e|$ and $\operatorname{OPT}=\min_p\|w_p\|_c$, attained by fixing one reference per component and bounding potentials along paths on a sublevel~set.

For objective $h^\top x$ we test gradients $x=\nabla p$ or
return an affine direction $x=w+\nabla p$ with a cost bound.
Each recursive level passes explicit arcs and a tree representing
all other arcs to its~child.

\Needspace{10\baselineskip}
\subsection{A tree of weighted partitions}
Maintain one physical partition by Section~\ref{dc:aux} per
capacity scale. Set
\[
 H=AL_+^3,\qquad \phi=1/H,\qquad J=110L+\log H+1,\qquad
 Q_j=2^{J-j},\qquad\omega_j=Q_j/H .
\]
At level $1\le j\le J$ give every nonloop $e$ exactly
$\lfloor H x_{ej}\rfloor$ units, where $x_{ej}=\min(1,c_e/Q_j)$.
Each unit represents capacity $\omega_j$. Provide $1+\deg_{\rm initial}$
extra ports at each vertex. Let $\mathcal P_j$ be the common refinement
of physical partitions $j$ through $J$. These refinements form a tree
with singleton leaves $\mathcal P_0$ and a common~root.

When a live edge first crosses $\mathcal P_{j-1}$, add
$A\lceil H x_{ej}\rceil$ permanent ports per end at level $j$.
Queue each trigger once. An edge is \emph{promoted} to explicit storage if it is live when the physical partition at $j$ separates its endpoints and $x_{ej}\ge1/2$. Keep copies until actual deletion,
marking the arc absent before deleting them. In decremental use delete
promotions immediately until stable. Static comparisons may retain~them.

\hd{Number of promotions}
Write $\Pi=\sum_j M_j$ for cumulative ports over levels.
Sum $x_{ej}$ over live physical separations, counting each pair
$(e,j)$ once, to obtain $Y$. Each promotion adds at least $1/2$.
The cut bound including rounding gives $Y\le JS/H+32L_+\Pi/H^2$.
At $j=1$, $Hx_{e1}\le1$. Every later trigger comes from some
separation $i\ge j-1$ with $x_{ej}\le2x_{ei}$, charged at most
$J$ times. Thus $\Pi\le O(JSH)+4JAHY$. Since $128JL_+A/H=O(1/L)$,
$Y=O(JL_+S/H)=O(S/(AL))$.

Individually $M_j=O(SH^2)$, so $GM_j\le N^8/4$ by the final
parameter choice. On splitting, list the smaller port side and its
initial incidences. Split affected refinements, giving new identifiers
to smaller sides by fixed initial mass. Each initial incidence moves
$O(L)$ times per level. The total work is $SA^{O(1)}$.

\hd{Extending potentials and fitting weights}
Write $\bar G$ for surviving edges, $G'$ for nonpromoted ones and
$U_D=c(\partial_{G'}D)$ for a nonroot node. There are powers of two $1\le K_T,F_s\le X^{O(1)}$ such~that
\begin{align}
 \sum_D U_D|y_D-y_{\operatorname{par}(D)}|&\le K_T\|\nabla p\|_{c,\bar G},\quad y_{\{v\}}=p_v,\label{dc:extend}\\
 \sum_{e\in G'}c_e|w_z(e)|_f&\le F_s\sum_{e\in\bar G}c_e|w_p(e)|_f.\label{dc:robust}
\end{align}
Only $y$ depends on $p,f$. Write $b_j(v)$ for the $G'$ capacity
at $v$ crossing $\mathcal P_{j-1}$. Each such $c_e\le Q_j$ by
nonpromotion or $j=1$. Use $\ceil{b_j(v)/\omega_j}$ positions,
paid $A$ ports each by triggers. Apply~\eqref{dc:fit} with $l=1/A$,
giving $D\in\mathcal P_j$ the estimates $a_D$ and center $y_D$ of
its physical piece. At leaves use $a_{\{v\}}=0$, $y_{\{v\}}=p_v$.
For $\epsilon_D(v)=p_v-a_D(v)-y_D$, scaling by $\omega_j$~gives
\[
 \sum_{j=1}^J\sum_{D\in\mathcal P_j}\sum_{v\in D} b_j(v)|\epsilon_D(v)|_f
 \le X^{O(1)}\sum_{e\in\bar G}c_e|w_p(e)|_f,
\]
since $\omega_j\lfloor Hx_{ej}\rfloor\le c_e$ and
$J(1+1/(A\gamma))=X^{O(1)}$.

At $D$ with parent $P$ take the median $t_D$ of $a_P-a_D$
weighted by leaving capacity, zero for $U_D=0$ including the top.
Its target is $y_D-y_P$ and sample errors are
$\epsilon_D-\epsilon_P$. Errors at $v$ carry weight at most
$2b_j(v)$ across adjacent levels, so
$\sum_D U_D|t_D-y_D+y_P|_f$ obeys the same bound.
Zero weights and absolute loss give $t_D=0$ and~\eqref{dc:extend}.
In general sum $t_D$ down from zero to get leaf labels $z$.
Errors in $\nabla z$ relative to $\nabla p$ telescope along tree
paths with load $U_D$, giving~\eqref{dc:robust}.

Fits take $SA^{O(1)}$ work with $A^{O(1)}$ terms per output and may
be repeated without new promotions. When $S\le A^2$ replace $A$ by
$A^3$ throughout this partition construction. The promotion bound
is then below~one.

\Needspace{10\baselineskip}
\subsection{Recursive compression}
At level $i$ with size bound $S_i>A^2$, divide the updates into blocks of $b_i=\lceil S_i/A\rceil$ structural edits. Each insertion or deletion is one edit and a replacement counts twice. Changes to $h$ alone are counted~separately.

\hd{Explicit arcs and the base graph} At block start apply \eqref{dc:robust} with unit capacities. Put promotions and the largest $\lceil2F_s(b_i+1)\rceil$ remaining absolute residuals, or all if fewer, into an explicit table $H_i$. Let $R_i$ be the maximum left, zero if empty. On this remainder maintain the actual capacity partitions, sending all promotions and insertions to $H_i$. The remaining base graph $L_i$ undergoes deletions alone. On it freeze a fresh fit $z_i$~and
\[
 v_{i,e}=(w_i+\nabla z_i)_e,\qquad E_i=\sum_{L_i} c_e|v_{i,e}|.
\]
Keep $E_i$ unchanged on deletions. Initially
$E_i\le F_sN^{110}R_i$ by comparison with the unit fit.
Throughout $\operatorname{OPT}_i\ge R_i$ on the complete graph.
Indeed for $R_i>0$ compare the unit fit with the current optimum
extended arbitrarily, truncating at $R_i$. Large residuals
contribute at least $2F_s(b_i+1)R_i$. At most $b_i$ missing
edges cost up to $R_i$ each, while surviving arcs have capacity
at least one, giving $2F_s(b_i+1)R_i\le F_s(\operatorname{OPT}_i+b_i R_i)$.

\hd{Maintaining the tree in the child graph}

Mark every vertex touching an explicit arc permanently in the block. Keep the union of marked root paths in the child. For each active nonroot node $D$ use a historical block $D^*$ and integer $b_D$ satisfying, with marks $Z$,
\[
 D\subseteq D^*,\quad D\cap Z=D^*\cap Z,\qquad
 c(\partial_{L_i}D^*)\le b_D\le2U_D .
\]
Set $D^*=D,b_D=U_D$ on creation or reset. A unique active
successor inherits the history. Otherwise unbind before starting
new ones. Reset when $2U_D<b_D$ or before marking in
$D^*\setminus D$. Histories per level stay disjoint by refinement
and their boundaries only decrease. There are $O(|Z|)$ creations
and resets per level from splits and marks since active count
never decreases, with $O(L)$ budget halvings~between.

Keep the identifier at the successor with most marks.
Then $\sum |D\cap Z|\log|D\cap Z|$ increases by $O(L)$ per mark
and drops by at least the number changing identifier per split.
Each surviving child edge changing parent charges a mark moved
there. Thus $O((1+|Z|)L^2)$ tree edits pass~down.

\hd{Lifting a direction}
Explicit child arcs use weights $w_i+\nabla z_i$, retaining coefficients and capacities. Tree edges $D$ to parent have zero weight, capacity $b_D$ and coefficient $h_{L_i}^\top\nabla\mathbf1_{D^*}$, bounded by capacity. Omit zero-budget edges retaining their vertices. Lift a child potential $y$~via
\[
 Y=y_{\rm root}+\sum_{D\ {\rm active}}
 (y_D-y_{\operatorname{par}(D)})\mathbf1_{D^*}.
\]
At marks this telescopes to the leaf label. Thus $w_i+\nabla(z_i+Y)$ copies child direction $g'$ on explicit edges and equals
$v_i+\sum_{D:b_D>0}g'_D\nabla\mathbf1_{D^*}$ on the base. No base edge crosses a zero-budget history. Denote the linear part of this lift by $M_i$. Then $c_i^\top|M_i|\le c_{i+1}^\top$ entrywise and $h_i^\top M_i=h_{i+1}^\top$. These charge paths before cancellation and preserve objectives. Conversely restrict \eqref{dc:extend} for $p-z_i$ to active nodes. Since $b_D\le2U_D$,
\begin{equation}\label{dc:opt}
 \operatorname{OPT}_{i+1}\le K_{\rm rec}(\operatorname{OPT}_i+E_i),
 \qquad K_{\rm rec}=2K_T+1 .
\end{equation}

\Needspace{10\baselineskip}
\subsection{The two queries}

\hd{Gradient test}
At every nonterminal level test one function per nonroot node
of the partition tree. The function and its budget~are
\[
 (\pi_D,J_D)=
 \begin{cases}
  (\mathbf1_D,U_D) & D\text{ inactive},\\
  (\mathbf1_D-\mathbf1_{D^*},U_D+b_D) & D\text{ active}.
 \end{cases}
\]
Both functions vanish at the marks. The base graph pays at
most $J_D$ for $\nabla\pi_D$ and the explicit arcs pay nothing.
Use a heap to test $|h^\top\nabla\pi_D|/J_D$ against $\tau$,
omitting zero budgets. Orient a violation positively and lift
it with all weights and frozen terms set to~zero.

At the last level $d_{\rm rec}$ the size is at most $A^2$.
For $\tau=a'/b'$ give each arc capacity $a'c_e$ in both
directions and put supply $b'(\operatorname{div}h)_v$ at $v$,
where the divergence is the outgoing sum minus the incoming sum.
Attach positive supplies to the source and negative ones to the
sink. If the flow fails to send all supplies, its residual cut~satisfies
\[
              h^\top\nabla\mathbf1_S>\tau c(\partial S).
\]
Otherwise all gradients pass by level sets. Push bottlenecks
in each blocking phase, using at most one path per saturated
arc and at most $|V|$~phases.

A returned gradient has objective above $\tau J_c$ for a positive
budget $J_c$ bounding its pathwise cost. To bound the objective
when all tests pass, let $\alpha_D$ be the tree increments of
\eqref{dc:extend}. After deleting promotions we have $\bar G=G'=L_i$. The local
tests and the child lift~give
\[
 p=Y+\sum_D\alpha_D\pi_D,\qquad
 \sum_D|\alpha_D|J_D\le3K_T\|\nabla p\|_{c,L_i}.
\]
The child pays at most
$\|\nabla p\|_{c,H_i}+2K_T\|\nabla p\|_{c,L_i}$.
Iterating gives $|h^\top x|\le K_c\tau\|x\|_c$ for every
gradient $x$, with $K_c=(5K_T+2)^{d_{\rm rec}}$.

\hd{Affine query}
At level $d_{\rm rec}$ take $L_{d_{\rm rec}}$ to be the whole remaining graph. A fresh fit defines $v_i,E_i$ there by the same formulas as on the preceding levels. All level sums and maxima include this fit. Write $J$ for the root graph and $Q$ for the common multiplier used to make its capacities and coefficients integral. From here on measure costs, energies and objectives after division by $Q$. Thus at a fit $QE_i=\sum_{L_i}c_e|v_{i,e}|$ with integral $c$, and $QE_i$ stays fixed on deletions. For a returned gradient $QJ_c$ is its positive integer budget before division. This convention also scales pathwise costs and both sides of~\eqref{dc:opt}. Store the numerators and clear the common denominator in comparisons. Set
\[
 W=4K_{\rm rec}F_s,\quad Z_0=2W^{d_{\rm rec}},\qquad
 M=\max_i E_i/W^i,\quad B_J=\sum_i E_i\le Z_0M .
\]
The lifted direction has pathwise cost at most $B_J$ and objective $\sum_i\sum_{e\in L_i}h_i(e)v_{i,e}/Q$ using integer coefficients. Maintain sums in balanced trees recomputing from~children.

On a retry with $M>0$ take the first maximizing level $i$.
Unless it is the last or $QE_i\le2F_sR_i$, recompute the base
fit. Commit only if this halves $E_i$, updating frozen terms
and explicit child weights and restarting the gradient test.
The initial bound permits $O(L)$ halvings per block, since $R_i=0$
implies zero~energy.

Otherwise retain the old state. A full fit, the bound from $R_i$
or a failed halving gives $\operatorname{OPT}_i\ge E_i/(2F_s)$
in scaled units. Write $u_j=\operatorname{OPT}_j/W^j$. By~\eqref{dc:opt},
\[
 u_j\ge4F_s u_{j+1}-M .
\]
Thus $u_{j+1}\ge M/(2F_s)$ implies $u_j\ge M$. Starting at $i$
and working back to the root gives $M\le2F_s\operatorname{OPT}_J$.

\Needspace{10\baselineskip}
\subsection{Accumulating changes along the recursion}\label{dc:motion}

Represent the lift by a directed graph of signed dependencies. An explicit row reads its child row. A base row reads its frozen source and the current and historical blocks separating its ends, with incidence signs. Current blocks read local gradient sources. A bound history reads its child tree row if positive-budget and subtracts its local source. Thus a local gradient contributes $\nabla\pi_D$, while a child tree row contributes only through the~history.

Unbound histories read nothing. A final cut connects a temporary signed source to crossing rows. Keep distinct output nodes across replacements. Affine steps run frozen sources on their level clocks. Gradient steps run just the chosen~source.

Maintain $I_v=a_v+\sum_{u\to v}\epsilon_{uv} I_u$ by subtracting each present signed input from $a_v$ upon attachment and adding it back on detachment, clocks stopped. Sources store integrals and clocks at last rate change. Pad by relays so all source-to-output paths have common depth at most $2d_{\rm rec}+2$. For tree height $d=O(L)$, fan-in at most $4d+2$~gives
\[
    P_{\rm path}=(4d+2)^{2d_{\rm rec}+2}=\exp(O(r_0\ell))
\]
possible paths. Expanding these reads instantaneous directions and integrals. Log offsets, predecessor lists, source records and step-end clocks before edits under permanent identities. Binary search gives historical reads in $P_{\rm path} L^{O(1)}$~time.

\hd{Monitoring the outputs}
Enumerate strings choosing one incoming slot at each depth.
Each string defines a forest by retaining the chosen arc at
every node. Missing slots start new roots with no incremental
charge. Since all paths have the same depth, each full source
path occurs in exactly one~forest.

Rates and clocks lie on the grid $1/Z$. Charge absolute
increments in units of $1/Z^2$. Give each copy of output $e$
the~deadline
\[
 k_e=\left\lfloor\frac{Z^2\xi}{2P_{\rm path}C_e}\right\rfloor,
\]
at least half the unrounded value by the choice of grid below.
At zero collect the charge including overshoot and reset that
copy. After settling each step notify if the collected charge
has reached $Z^2\xi/(2C_e)$. A refresh resets all copies and
the collector. In the absence of a notification the total charge
since refresh is less~than
\[
 \frac{Z^2\xi}{2C_e}+P_{\rm path}k_e\le\frac{Z^2\xi}{C_e},
\]
as required. For total capacity-weighted absolute path motion
$V$, disjoint charges bound expirations by $O(P_{\rm path}V/\xi)$
and notifications by $O(V/\xi)$.

Use balanced Euler entry-exit sequences with deadlines at leaf entries. Subtree intervals support cut, link, lazy subtraction and minimum in polylogarithmic time. Push tags before interval changes. When changing predecessors, first settle the old tree to the current tick and start the new dependency at that tick. The deadline stays with the output, so this operation neither discards a partial charge nor repeats~it.

For each clock, heap the roots of nonzero absolute rate with monitored leaves by next due tick, dividing minimum deadline by absolute rate and rounding up. Settle trees before edits and reschedule afterwards. Advances visit only due trees. Polynomial rates, grids and steps give polynomial integrals and offsets by their~identity.

\Needspace{10\baselineskip}
\subsection{Size and cost of the recursion}\label{dc:cost}
Start with $S_0\le N$. The promotion and edit bounds give
$O(F_s(b_i+1))$ explicit arcs over one block. Each endpoint
adds at most $d$ ancestors, so with a large constant $C_5$ we
can~take
\[
 S_{i+1}=\lceil C_5 F_s(d+1)(b_i+1)\rceil\le S_i/\sqrt A .
\]
 Use unused slots until block end, sending deletions before insertions and only completed coefficients. Parent rebuilds are ordinary child edits with independent block counts. The depth is $O(r_0)$. Child capacity sum grows by at most $1+4d$ by counting each boundary twice per level. Even doubling for transitions, $N^{102}$ at root suffices for $N^{110}$~everywhere.

Maintain per level the current partition and a coarser partition containing each bound history as a block. On reset unbind the old history and separate the chosen current block, moving smaller fixed mass. This works by refinement and disjointness. Update boundary and signed statistics by endpoint differences at moved incidences, deletions and coefficient edits. Physical identifiers follow larger fixed mass, child identifiers larger mark count. Binding changes rewire only history nodes. Each initial incidence moves $O(L)$ times per level. One coefficient edit affects $O(d+1)$ child~coefficients.

With $T_i,H_i^\#$ incoming structural and coefficient-only counts, per block structural transmissions number $(b_i+1)X^{O(1)}$ by tree edits, explicit arcs and halvings. Local structural work is $S_iA^{O(1)}$, including path expansion for wiring and histories. Thus
\[
 T_{i+1}\le(S_i+T_i)X^{O(1)},\qquad
 H_{i+1}^\#\le O(d+1)H_i^\#+(S_i+A T_i)A^{O(1)}.
\]
Since $r_0u=O(a)$, we have $X^{O(d_{\rm rec}+1)}=A^{O(1)}$. Thus the total work~is
\[
 A^{O(1)}(S_0+T_0+H_0^\#+1+\#\text{steps}+\#\text{expirations}+\#\text{notifications})
\]
with an absolute exponent. The last graph fits $A^2$, extra attempts commit halvings or end a query, and these estimates apply to prefixes. Only zero and reweighted explicit arcs continue downwards, starting afresh per fit, so expression lengths grow by at most $A^{O(d_{\rm rec}+1)}=N^{O(1)}$. Temporary sums and comparison multiples remain~polynomial.

\Needspace{12\baselineskip}
\section{Slacks and the choice of a step}\label{do:outer}
In the explicit case use Proposition~\ref{ma:compression} directly.
Blocks add shared paths before compression. Success keeps constraints
implying all others, with nonnegative labels~satisfying
\begin{equation}\label{do:cycles}
 \max_{e\in C}L_e\le w(C)\le N^8\max_{e\in C}L_e
 \qquad\text{for every simple directed cycle }C .
\end{equation}
This gives a feasible price. Failure gives a negative~cycle.

\Needspace{10\baselineskip}
\subsection{One row per arc}
Take $G_\lambda=2^{C_\lambda r_0\ell}=A^{o(1)}$ dominating the required
fixed powers of $P_{\rm path},E_0,L$. Give each row $K$ slots initially
$G_\lambda^4$, mean $s_e$, with dyadic $K$ exceeding all walk lengths,
$O(1+\log r_0)$ explicitly or $O(\log(2k))$ with blocks. For compressed
motion $x$ add $K\sigma_{ea}x_a$ to the slot of each occurrence with
sign $\sigma_{ea}=\epsilon_{ea}$ in path matrix $P_w$. A pure gradient
adds its physical restriction to the mean. Affine $x=dv$,
$v=z+\nabla y$, also adds $Kdr_e$ to slot zero and $d$ to cumulative
affine time $\Lambda$. The mean~gains
\[
 d g_e=d\left(r_e+\sum_{a\in P_e}\sigma_{ea}v_a\right)
       =d(w_e+(\nabla y)_e).
\]

\hd{Resets and peaks}
Reset all slots to their mean $a_e$, recording all-time maximum $a_e^+$.
Use $H=N^{60},H_+=N^5H,Q=N^{96}$. Retire rows processed at mean
$\ge H$. Start at price $\lambda_e=1/B$, raising to $G_\lambda/B$
after $G_\lambda^2$ whole-row operations. Permanent marking takes
precedence at $8/U$. Reset at each new price. Take $S_e$ the least
power of $\sigma$ at least $a_e^+$. Resubmit only on triple~changes.

Maintain a power $T$ of $J_s$ with $T\le a\le J_s^2T$, initially
largest admissible. At resets multiply or divide by $J_s$ until
admissible. Let $t$ be its peak at current price. For $z\ge0$ put
$d(z)=L(z/G_\lambda-1)_+$, $\kappa(z)=\lfloor d(z)\rfloor$,
$W(z)=2^{\kappa(z)}(1+d(z)-\kappa(z))$. Use

\begin{equation}\label{do:record}
 F_{T,t}(s)=\ln(sT)-\frac{J_s T}{s}-\int_0^{t/s}W(z)\,dz .
\end{equation}
It is increasing and concave, since
$sF'_{T,t}(s)=1+J_sT/s+(t/s)W(t/s)$ is positive and decreasing.
Also $F_{T,t}(s)\le2\ln s$, by $\ln(T/s)\le T/s$.

At fixed $s=a$, a multiplication when $a>J_s^2T$ gains at least $\ln J_s-1$ in the first two terms. A division when $a<T$ gains at least $J_s-1-\ln J_s$. Increasing the peak costs at most one in total, since a new maximum satisfies $t\le a$. For $J_s=8$, the net gains are at least $\ln8-2$ and $7-\ln8$, respectively. At a price increase first adjust the scale, then set $t=T$, which can only increase the~reference.

\hd{Mass and derivative}
Let $r=t/a$. The algorithm uses the normalized derivative $V=aF'_{T,t}(a)$ to compute the two masses. Put
\[
 V=1+J_sT/a+rW(r),\quad
 \alpha=Q^{-1}\lceil Q\lambda V/a\rceil,\quad
 \mu=T\alpha,\quad b=4\lambda\max\{J_s,t/T\}\,2^{\kappa(r)} .
\]
For fixed price and $r\le G_\lambda$, $b$ is constant between scale changes. Moreover,
\begin{equation}\label{do:bands}
 \lambda V/J_s^2\le\mu\le2\lambda V,\qquad
 \max\{\mu,\lambda\}\le b\le4J_s^2\lambda V\le4J_s^4\mu .
\end{equation}
Indeed $1\le a/T\le J_s^2$ and $2^{\kappa(r)}\le W(r)<2^{\kappa(r)+1}$ give $\lambda V\le b\le4J_s^2\lambda V$, using $r>1$ whenever $\kappa(r)>0$. Rounding preserves $\mu\le b$ since $Qb/T$ is~integral.

\hd{Quadratic potential for a row}
A quadratic in each slot has a derivative that is easy to sum across rows. The gap below $\lambda F_{T,t}$ at the mean slack pays for resetting a row when even one slot has moved far enough. Use $p_*=8$ for $r\le G_\lambda/2$ and $p_*=p_{\max}=8L$ otherwise. Put
\[
 x_i=s_i/a-1,\quad y_i=\min\{x_i,1/(4p_*)\},\qquad
 \Phi_e=\lambda\left(F_{T,t}(a)+\frac VK\sum_i(y_i-2p_*y_i^2)\right).
\]
Truncation at the maximum makes each summand nondecreasing. Multiplying the slot derivative by $K$~gives
\begin{equation}\label{do:der}
 h_i(s_i)=\frac{\lambda V}{a}(1-4p_*y_i).
\end{equation}
Use $\eta$ for the accuracy of the row. At every query~require
\begin{equation}\label{do:range}
 |s_i-a|\le\eta a/p_*,\qquad 1\le T\le a<H,\qquad
 a\le J_s^2T,\qquad r\le 2G_\lambda,\quad V\le N^{3/4}.
\end{equation}
Then $|h_i-\alpha|\le8\eta\alpha$ since the relative rounding error is at most $BH/Q$.

\Needspace{4\baselineskip}
\begin{lemma}\label{do:reset}
For $r\le4G_\lambda$ and all $x_i\ge-1/(4p_*)$, $\Phi_e\le\lambda F_{T,t}(s_e)$. If any $|x_i|\ge\eta/(2p_*)$, resetting gains at least $\lambda V\eta^2/(4Kp_*)$ in addition to the gains from scale~changes.
\end{lemma}
\begin{proof}
For $u=J_sT/a$~write
\[
 D(z)=\frac{d}{dz}F_{T,t}(az)=z^{-1}+\big(u+rW(r/z)\big)z^{-2}.
\]
On $|z-1|\le1/(4p_*)$ we have $z\ge31/32$ and $|D'|\le p_*D$ between knots. Indeed $W$ stays constant for $p_*=8$. Otherwise $W'/W\le L/G_\lambda$ and $r\le4G_\lambda$ even at proposed resets, giving $2/z+rL/(z^2G_\lambda)\le8L$. Thus $V/2\le D\le2V$. Integrating $|D'|\le2p_*V$~gives
\[
 F_{T,t}(s_i)\ge F_{T,t}(a)+V(y_i-p_*y_i^2)
\]
also beyond the interval by monotonicity. Average and use concavity. This leaves a gain of at least $\lambda Vp_*\sum_i y_i^2/K$ before changing~scales.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Choosing a direction}\label{do:choice}
Submit capacities and signed coefficients multiplied by $Q$, reporting energies divided by $Q$. Write $\|x\|_C=\sum C_a|x_a|$. In the explicit case paths have distinct coordinates of level
$T_e$, so~\eqref{ma:cap} gives
\begin{equation}\label{do:walk}
  \sum_{a\in P_e}|x_a|\le U T_e\|x\|_C,\qquad
  \sum_{e:a\in P_e}\alpha_e\le C_a/128 .
\end{equation}
Let $k$ control the precision of the trial. In the explicit case
take $k=2^{c_1 r_0}$, where $c_1$ is a sufficiently large absolute
integer so that $Y_1=Y_{\rm fit}\le k$ and the return constant
$D_0$ of Section~\ref{ma:failure} is at most $k/8$. Use one stream,
numbered $1$, with
\[
                  d_1=k^{-2},\qquad \eta=\eta_1=k^{-4}.
\]
No blocks are allocated in this case. In the block case $k$ is
the actual width and Section~\ref{app:midparams} sets the parameters
per stream. In either case $d_i$ bounds the fraction of capacity
used for a return and $Y_i$ bounds the extension loss.
With $L_+=2^\ell$, take dyadic roundings down~in
\[
 \tau=\frac{(kL_+)^{-40}}{K_c F_s Z_0},\qquad
 \nu=\tau(kL_+)^{-400},\qquad U\gamma=\nu(kL_+)^{-40},
 \qquad \theta=\nu^3(kL_+)^{-40},\qquad J_r=G_\lambda^{10}/\theta .
\]
Round the oracle constants in the denominator up to powers of two.
By Section~\ref{dc:cost}, each of $\tau^{-1}$, $\nu^{-1}$,
$(U\gamma)^{-1}$, $\theta^{-1}$ and $J_r$ is $A^{O(1)}$. Fixed powers of $k$ here cost at most
$A^{o(1)}$. The exponents of $A$ are independent of $q_0$.
Choose $q_0$ with enough room that all five reciprocals or bounds
are below $A^{q_0}$, in particular $\gamma^{-1}\le B$.

\hd{Quantities used by the tests}
For the explicit case write $x_e=|r_e|/T_e$ and
$R_I=\sum_{e\in I}\alpha_e|r_e|$ on the set $I$ retained below.
For the affine cost bound $B_J$ put $W(I)=B_J+R_I$.
Use exact masses $\mu_e$. The estimates
of Section~\ref{ma:clocks} satisfy
\begin{equation}\label{do:errors}
 \left|\widehat H_a-\sum_{e:a\in P_e}\sigma_{ea}h_{e,a}\right|\le\theta C_a,
 \qquad
 \left|\widehat J_I-\sum_{e\in I}h_{e,0}r_e\right|\le\theta W(I) .
\end{equation}
Here slot zero holds the residual. In particular $|\widehat H_a|\le C_a$.

\hd{Gradient test}
Ask the sparse structure for a pure gradient $v$ with positive cost bound $J_c$ and $\widehat H^\top v>\tau J_c$. If found, take the displacement $(\gamma\theta/J_c)v$. Otherwise we~have
\begin{equation}\label{do:balanced}
       |\widehat H^\top x|\le K_c\tau\|x\|_C
        \quad\text{for every pure gradient }x .
\end{equation}
In that case obtain $v=z+\nabla y$ with $\|v\|_C\le B_J\le Z_0M_{\rm fit}$, writing $M_{\rm fit}$ for the maximum in the affine query. Both cost bounds cover contributions before~cancellation.

\Needspace{10\baselineskip}
\subsection{A step chosen from whole buckets}\label{ma:step}
Take keys and masses $(x,\mu)=(|r_e|/T_e,\mu_e)$ explicitly,
or Section~\ref{mw:trial}'s replacement table. Total mass is at most
$N^3$, positive masses at least $1/Q$. At $B_J=0$ with nonzero
keys of mass at most $\gamma$ stop directly, putting those over
threshold. Otherwise $D^\circ>0$ is the larger of $B_J$ and
the descending key where cumulative mass first exceeds $\gamma/2$
(zero if absent).

Set $M=N^{384}$. Use reference $R_0$ with $D^\circ\ge R_0/(2M^2)$
and $R_0/2\le D^\circ\le2R_0$ just after a change. Keys
$\ge R_0/M^6$ are visible with finite endpoints $x\le y\le4x$
except that on changes keys $>MR_0$ may share an infinite bucket.
These have mass at most $\gamma/2$ and exceed $k^6t$ below, so
expand if continuing. For maxima take largest visible endpoint
or zero, giving $y\le4x$, $x\le\max(y,R_0/M^6)$ when finite.
Take longest descending prefix $P$ of whole visible buckets of mass
at most $\gamma/2$. With next endpoint $y_+$ or zero~put

\begin{equation}\label{ma:threshold}
 \begin{gathered}
 W^+(D)=2\left(B_J+\sum_{\substack{e\in D\\ e\ {\rm visible}}}\mu_e y_e\right),
 \quad t=\max\{y_+,2W^+(\overline P)/\gamma\},\qquad d=\theta/t .
 \end{gathered}
\end{equation}
Only $y>t$ counts as over threshold. Use $W^+$ only for finite
endpoints. A determining crossing is visible so $t\ge D^\circ$.
At creation $y_+\le4D^\circ$, hence $t\le N^{105}R_0$ by mass
and $\gamma^{-1}\le B$. For $D=\overline P$, $W^+(D)/2\ge t/Q$
when $y_+$ determines, otherwise it equals $\gamma t/4$.
Hidden cost $\le N^3R_0/M^6$ is negligible even against
$\theta\gamma t/J_r$. Thus $W^+(D)$ lies between one and eight
times $B_J+\sum_D\mu x$. In~particular

\begin{equation}\label{ma:budget}
    \gamma t/16\le B_J+\sum_{\rm table}\mu\min\{x,t\}
                                      \le\gamma t .
\end{equation}
For the upper bound $P$ contributes at most $\gamma t/2$ by
mass. Its complement, including $B_J$, contributes at most
$W^+(\overline P)\le\gamma t/2$. If $t=2W^+(\overline P)/\gamma$,
the same complement contributes at least $W^+(\overline P)/8$,
since all its keys are at most $t$. Otherwise $t=y_+$,
and $P$ together with the next bucket has mass above $\gamma/2$
and pays at least $t/4$ per~unit.

Use Section~\ref{mw:trial} for decisions and removals, stream $1$
alone explicitly. It gives return paths, omission implications and
at each new reference one physical price $p$~with
\begin{equation}\label{ma:cal}
              |w_p(e)|\le N^{307}R_0
\end{equation}
on surviving rows. This persists by deletions. Use
Section~\ref{mf:reject} on rejection without halving and
Lemma~\ref{ma:exits} with Sections~\ref{mc:history}--\ref{mc:closure}
on~success.

\Needspace{10\baselineskip}
\subsection{Settling explicit rows}\label{do:progress}
A gradient step has pathwise cost at most $\gamma\theta$ and
linear gain at least $(\tau-\theta)\gamma\theta$ by~\eqref{do:errors}.
In either kind of step the compressed movement on a row is at most
$KU\gamma\theta T_e$. The shortened displacements in
Section~\ref{mw:trial} are $O(K\theta a_e)$ per slot, so
\eqref{do:der} charges $O(Kp_{\max}\theta^2\gamma)$ for~curvature.

Errors of $1/Q$ per slot cost less than $N^{-60}$ in all.
Consequently each movement gains $\Omega(\tau\gamma\theta/k^{12})$
before resets. Continuing explicit slots stay above
$(1-2\eta/p_*)a_e$ since a retained rate is $O(k^6tT_e)$ and
$K k^6\theta\ll\eta/p_{\max}$. Freeze potentials of deleted rows
after the shortened motion, or at their old values without a~step.

Complete the movement before changing assignments. Process a whole
row on a deviation, a permanent mark or a change of path or residual.
Detach once and hold the settled values until the final assignment.
Test retirement at $H$ first. Otherwise apply a permanent mark, an
intermediate increase or a reset for deviation at least
$5\eta a_e/(8p_*)$, in this~order.

Retain the slots on a mere
reassignment below this deviation. Recompute both masses at a
reset and submit any new triple. Process all resulting events,
including later marks on held values, before reattaching. A
crossing of $H$ due solely to the last attachment can wait until
the next operation, since the mean stays below $2H$~meanwhile.

\hd{Mass bounds}
For $h,h_1$ permanent and intermediate increases put
$R_\lambda=m/B+8h/U+h_1G_\lambda/B$ and $R=R_*+\sum b_e$,
counting both sides of resets even unchanged, setup and~deletion.

On prefixes of at most $N^2$ steps induct on resets that
$t/a\le2G_\lambda$. A proposed mean retains at least half the
last reset by the slot bound. Period peak mean is $\le J_s^2t$,
so each of at most three price periods loses at most a factor
$4J_s^2G_\lambda$. Thus
\[
    a^+/a\le(4J_s^2 G_\lambda)^3\le G_\lambda^4
\le\sigma/J_s^2,
\]
giving $a\ge G_\lambda/(64J_s^6)>2J_s^2$
and $S_e/(4\sigma^2)\le T_e\le S_e$.

At new prices $t=T$ gives reference at least
$2\ln(a/J_s)-J_s-1>0$, preserving gains and total nonnegativity.
Even with~overshoots
\[
 \Phi_e\le2\lambda(\ln H+1),\qquad
 2(\ln H+1)-F_{T,t}(a)\ge V/(8p_*).
\]
Indeed integrate normalized derivative $\ge V/2$ to
$a(1+1/(4p_*))<eH$ and use $F(s)\le2\ln s$,
$y-2p_*y^2\le1/(8p_*)$. The gap gives
$V=O(BR_\lambda L^2)<N^{3/4}$ at resets since $R_\lambda\le3m$.
Proposed ratios are at most $4G_\lambda$ by slots, so the
derivative estimate applies and $W(2G_\lambda)=N$ closes induction.
At ordinary resets $V_{\rm new}=O(V_{\rm old})$ since $J_sT/a$
at most doubles or is at most one after scale increase. A new peak
gives $r\le1$, otherwise $r_{\rm new}\le r_{\rm old}/(1-2\eta/p_*)$
so $d(r)$ increases by at most~one.

The gain budget $O(LR_\lambda)$ bounds step count and compressed
motion before cancellation at current capacities~by
\begin{align}
 t_{\rm mov}&=O(k^{12}R_\lambda L/(\tau\gamma\theta)),&
 V_{\rm mov}&=O(k^{12}R_\lambda L/\tau), \label{do:mov}\\
 \sum_{\text{ordinary resets}}\lambda V_{\rm old}
 &\le O(KL^2 R_\lambda/\eta^2),&
 R-R_*+\sum_e\max\mu_e&\le R_\lambda L^4\exp(O(r_0)).\label{do:res}
\end{align}
The second line follows by Lemma~\ref{do:reset} and~\eqref{do:bands},
charging $b$ at birth since at new prices $b=4J_s\lambda$ and
$\eta^{-1}=E_0$. By~\eqref{ma:edits} whole-row operations cost
$E_0R$ mass, and each intermediate increase requires $G_\lambda^2$
operations at $b_e\ge1/B$. Thus
$R_\lambda\le O(R_*)+E_0R/G_\lambda=O(R_*)$ by absorption and
$R\le R_*L^4E_0$.

Ordinary resets with old $p_*=8L$ number
$O(BR_*L^2E_0/G_\lambda)=O(BR_*)$ since $V/p_*=\Omega(G_\lambda/L)$.
Only these can change $b$ at fixed price and scale. Others number
$O(BR_*LE_0)$ by reset gain. Fine moves pay $\Omega(1/B)$ and
coarse scales are monotone. Hence $S'=O(BR_*L)$ and $W\le BR_*LE_0$
even through unfinished settlements, excluding infinite~queues.

\Needspace{16\baselineskip}
\section{Implementing the steps}\label{do:maintenance}
\Needspace{10\baselineskip}
\subsection{Clocks and changes of reference}\label{ma:clocks}
Here we implement the explicit case. Section~\ref{mw:search}
uses the same two assignments with a block reference and extra
rules for finding large hidden entries.
A moving slot is affine in a shared clock between changes to its~record.

Schedule a report just before it would leave its allowed
range. A compressed clock can move either way. Residual clocks
advance on affine steps~alone.
\hd{Compressed coordinates}
Keep a cache $\bar X_a$ of the integral $X_a$ in
Section~\ref{dc:motion}. As in Section~\ref{dc:sparse}, $E_i$
is the cost after division by $Q$ and the stored energy is $QE_i$.
For an affine step of length $d$, round up the two~quantities
\[
              \frac{|v_{i,e}|}{QE_i},\qquad dQE_i
\]
on the grid $1/Z=Q^{-3}$, restoring the sign of the first.
Take both zero at zero energy. The first is at most one since
positive integral capacities are at least one. The second is
at most $Q$ since $dB_J\le\gamma\theta$ by~\eqref{ma:budget}.
For a gradient step, round only the common multiplier
$Q\gamma\theta/(QJ_c)$. Each dependency path transmits its source
with a sign. The error per product is at most $(Q+1+1/Z)/Z$,
so the error per arc per step is at most
$P_{\rm path}(Q+2)/Z<Q^{-3/2}$, negligible in \eqref{do:mov}
since $\sum C_a\le N^5$.

Use a single precision parameter $J_r=G_\lambda^{10}/\theta$ for both the caches and the residual ratios below. Set $\xi=1/(U J_r)$ and use the notification structure of Section~\ref{dc:motion} with tolerance $\xi/C_a$. Thus
\begin{equation}\label{do:cache}
 |X_a-\bar X_a|\le \xi/C_a\le T_a/J_r,\qquad
 KT_a/J_r\le\theta a_e/(512p_{\max})\le\eta a_e/(64p_*).
\end{equation}

At the initial price attach and detach using the cached value,
adding $KT_a/J_r$ each time in the explicit case. Each operation raises the slot by
an amount in $[0,2KT_a/J_r]$. Use exact integrals after a price
increase. Refresh notified caches before removing slots, preserving
integrals through the~settlement.

For $x_e=|r_e|/T_e$ visible at birth reference $R'$ store
a dyadic upper endpoint $x_e\le y_e\le2x_e$ and, for finite
buckets, $q_e$ with $|R'q_e-x_e|\le x_e/J_r$.
A visible residual uses a clock per birth reference, with increment $dR'$ rounded down on the grid
$M^{-20}$. Read its slot~as
\[
 s_i^0+K\sgn(r_e)T_eq_e(X-X^0).
\]
Use ratios rounded on the same grid to absolute error $2M^{-20}$,
upwards for positive and downwards for negative residuals. For immediate removals read only the old value. These are the
individual expansions of Section~\ref{mw:trial} with $y_e>k^6t$. If no visible entry of a birth
survives the immediate removals, skip its advance before evaluating
$dR'$.

For a surviving visible row, $R'/M^6\le x_e\le k^6t$ gives
$dR'\le k^6\theta M^6<M^8$ and $q_e\le M+1$. Hidden entries do not move,
omitting at most $2K\theta T_e/M^4$. Either error is below $1/Q$ per
slot per step. Use grid $M^{-40}$ for slots. Every increment and
attachment offset is a multiple of $K$ grid units, so the next mean
is exact. At most $G_\lambda^2$ initial-price operations add at most
$O(KG_\lambda^2a_e^+/J_r)\le s_e/20$ to the mean. Thus
\begin{equation}\label{ma:slack}
 s_e=G_\lambda^4+\Lambda w_e+(\nabla p)_e+\Delta_e,\qquad
 |\Delta_e|\le s_e/20+N^{-30}\le s_e/10
\end{equation}
for the common accumulated ideal price and sum of affine step lengths,
on active rows and at ordinary retirement. No such identity is
needed after an immediate~removal.

Set two deadlines at deviation $\pm3\eta a_e/(4p_*)$, rounding
outwards. Use spacing $\eta T_a/(1024Kp_{\max})$ on the compressed
cache and $\eta/(1024Kp_{\max}u)$ on a residual clock with
$u\le q_e<2u$ dyadic. Rounding costs at most $\eta a_e/(256p_*)$,
so a reported deviation still exceeds $5\eta a_e/(8p_*)$ at settlement
and unreported slots satisfy~\eqref{do:range}. Reattachment starts
strictly inside both deadlines. Use circular arrays of lists with
crossed pointers. Removing a slot or attaching it at its two
indices takes constant~time.

On reporting remove the opposite entry
as well. Scan in the direction of motion, visiting $O(LJ_s^2)$
indices even on large jumps, since no live deadline is farther
away. Charge scans only to cache notifications, structural changes
of a clock and actual advances. For aggregation use
$\widetilde h_i(s)=\alpha(1-4p_*(s-a)\floor{Q/a}/Q)$,
within $\alpha/J_r$ of~\eqref{do:der}. Sum slopes and intercepts
exactly as words. Round the compressed coefficient to the $1/Q$ grid
after cache~updates.

By~\eqref{do:cache},~\eqref{do:walk} and
$1/(QC_a)\le2UH/Q$, error is below $\theta C_a/32$. Submit on
structural changes and when the difference from the last submission
exceeds $\theta C_a/2$. In a visible bucket sum
$\sgn(r_e)T_eq_e\widetilde h_{e,0}$ and multiply by $R'$.

The ratio
and derivative errors total at most $3R_I/J_r$ and the hidden mass
estimate after~\eqref{ma:threshold} pays for the rest. This proves
the promised objective estimates. Keep $Q$ times the energy and
reference columns and prepare powers of two from $M^{-7}$ to $2M$
once per reference. A common multiplier $Q'=M^{100}$ clears dyadic
denominators in $t$, $1/d$, objective comparisons and labels.
Always form new multiples from their direct~inputs.

\hd{Finding the reference}
Initially hide all nonzero keys. For new assignments thereafter use
threshold $R_0/M^6$. Test direct stopping first. Let $D_v$ be the
larger of $B_J$ and the visible upper endpoint crossing mass $\gamma/2$,
default zero. If $R_0$ exists and $D_v\ge R_0/M^2$, keep it. Otherwise
hold both assignments fixed. Maintain $\Sigma=\sum_{\rm hidden}|r_e|$.
Use a temporary balanced tree with subtree masses, starting with visible
buckets at their upper~endpoints.

Let $D'$ be the larger of $B_J$ and
the tree crossing key. While $\Sigma>D'$ test a batch as below,
temporarily removing untested hidden nonzero rows in it from $\Sigma$
and putting their actual keys in the tree. At termination
$D^\circ\le D'\le2D^\circ$ since untested keys are at most $D'$.
Take the new reference $R_j=B_J$ if it sets $D'$, otherwise use the
exact key of a crossing representative. Thus
$R_j/2\le D^\circ\le2R_j$, and after the first change
$R_j<R_{j-1}/M^2$. Continue testing until $\Sigma<R_j/M^6$, now
keeping $R_j$ fixed. Expose tested keys reaching this threshold,
rehiding the others. Old visible ratios and clocks remain~unchanged.

After associated removals,~\eqref{ma:cal} and~\eqref{ma:loss} with
no truncation give $\mu_ex_e\le Y_{\rm fit}N^3N^{307}R_j$, hence
$x_e\le MR_j$. Thus any live birth reference is at most $M^7 R_j$.
Only constantly many coexist, including the transition. Use doubly
linked buckets by sign, $T_e$ and upper endpoint, each storing mass,
negative count, objective coefficients and a representative. Sorting
all $O(L^2)$ buckets at a trial is~affordable.

\hd{Two assignments}
Add a reference copy of the compression at the highest coarse scale,
$T=H$, $b=1/B$, on all rows until retirement or permanent marking.
Use independent auxiliary vertices, with physical vertices shared.
Each row enters once and leaves once, so this copy makes
$O((m+nP)E_0)$ assignment changes by~\eqref{ma:shape}--\eqref{ma:thin}.
Write $\bar r=w-z(\bar P)$ for its residuals. For non-dedicated
coordinates in both copies give a private coordinate count
$d_a=C_aT_a/b$ and a shared star count $d_a=UT_aC_a$.
These integers are at least $A$ and dominate actual use. For any
$p$ and $F_D(x)=\min(|x|,D)$ there is a simultaneous extension~with
\begin{equation}\label{ma:both}
 \sum_a d_aF_D(z_a+(\nabla y)_a)+\sum_e(F_D(r_e)+F_D(\bar r_e))
 \le E_0\sum_{e\in E}F_D(w_p(e)).
\end{equation}
Use the level proof without multiplying back by $b$, with common loss
$F_D$. Each input contributes once per copy. The initial star factor
is $O(\rho Q_bYr_0L)=o(1)$ even after multiplying by $E_0$. Dedicated
copies have zero residual and can be~omitted.

Keep a binary max-heap of $|\bar r_e|$, independent of the active
assignment, and inverse user lists for every coordinate. Store
$\Sigma$ in an $A$-ary equal-depth tree on physical identifiers.
Updates use $O(r_0)$ additions from old and new leaf values. Descending
by maximum child sum takes $O(Ar_0)$ and finds a row with
$|r_e|\ge\Sigma/(Am)\ge\Sigma/N^2$. In either testing phase start a
coordinate with remaining count $d_a$ on first~use.
\begin{enumerate}
\item If the heap maximum is at least $\Sigma/N^4$, remove it temporarily
and test its row even if it has already been processed.
\item Otherwise descend. The selected untested row still has a heap
entry, so $|r_e-\bar r_e|\ge\Sigma/N^3$. On the closed walk formed by
$P_e$ and the reverse of $\bar P_e$, subtract the smallest remaining
count $q_C$ from all its coordinates. Test every user of each newly
exhausted coordinate. This minimum is positive since the two paths
have disjoint coordinate names and an exhausted coordinate would have
already caused the row to be~tested.
\end{enumerate}
Restore temporary heap entries and clear touched records only. Each
iteration has $\Sigma/N^4\ge D_j=R_j/M^7$. During the first phase this
uses $D^\circ\le\Sigma$, and during the second it follows directly.
Let $b_j$ count heap removals and $s_j$ sum $d_a$ over exhausted
coordinates. Telescoping on each walk, multiplying by $q_C$ and using
$s_j\le2K\sum_Cq_C$ gives for any~price
\[
 (b_j+s_j/(2K))D_j\le E_0\sum_{e\in E_j} F_{D_j}(w_p(e)).
\]
Use the calibration price five changes later. Surviving rows cost at
most $N^{307}R_j/M^{10}$ each, negligible after division by $D_j$
and summation over fewer than $N^{20}$ states. Departures occur in
at most six windows. Pay directly for the final six windows.
Consequently $\sum_j(b_j+s_j)=O(mE_0)$. Each descent exhausts at least
$A$ count, and each inspected row costs $O(K+L)$ including the temporary
tree and direct ratio computation. All searches cost $O(mLE_0)$ plus
$A^{O(1)}$ per trial. The reference heap costs $O((m+nP)LE_0)$ over
its~lifetime.

\Needspace{10\baselineskip}
\subsection{Comparing paths through their stars}\label{ma:quant}
Set $R=R_j$, $q=30$. A new nondedicated assignment~needs
\begin{equation}\label{ma:quantized}
       |z(\bar P_e)-z(P_e)-lR/M^q|\le R/M^{q-2}
\end{equation}
for an integer $l$ in $O(K+r_0)$ work. Blocks use $q=100$.

Write $s_x$ for the fallback weight from physical or private $x$
to its center $C$, with $s_C=0$. Each nondedicated coordinate
$xy$ belongs to one such cluster by table connectivity. Store
$u_{xy}=z_{xy}-s_x+s_y$, zero on stars. In each intersection of
working and highest reference clusters, per working star copy,
order common physical vertices by identifier. Store adjacent
differences of $h_v=\bar s_v-s_v$ using reference stars $\bar s$.
An unmarked $e=vw$ has ends together in both partitions, so
\[
 z(\bar P_e)-z(P_e)=u(\bar P_e)-u(P_e)+h_v-h_w .
\]
This uses one range sum besides the signed~traversals.

Let $\rho_0=\rho$ here and $\rho_s$ for blocks. At a level-$i$
name put $t_i=d_i/h_i^{120}$. Incident nonstars number
$O(d_i/t_i+h_i^{40}+1/\rho_0)$ besides incoming arms,
by the minimum live row, heavy-cell and bundle sizes and two
groups per row. Incoming arms at $i>0$ add $O(1+d_i/t_{i-1})$
by the two boundary rows. This totals $O(\rho_0d_i/A^{2q_0})$,
since $t_i\ge d_i^{1-120/c_0}$ and both $t_i,\rho_0 d_i$
exceed $A^{2q_0}/\rho_0$ already at $d_0$ in either~construction.

Summing level-zero slots at a shared star shows every coordinate
of count $d_a$ occurs in $O(d_a/A^{2q_0})$ stored differences,
including $L^{O(1)}$ possible neighbors at a physical point.
Indeed star counts are $\Theta(\rho_0d_i)$ or
$\Theta(\rho_0\nu(v))$, and nonstar counts exceed $A^{2q_0}$.
Use original counts before rescaling the top~graph.

Maintain inverse lists and update only final assignments.
Star changes cost $O(UC_aT_a)$ differences apiece since
$UC_aT_a\ge d_a/(8A^{q_0})$ by the minimum stream unit.
Charging both sides at creation, the total edits including
structural changes are $O(UR_*L^{O(1)}E_0)$ by~\eqref{ma:edits},
\eqref{do:res} and, for blocks, Section~\ref{mc:sparse}.

Round each difference towards zero on grid $R/M^q$. On a reference
change descend a binary max-heap by absolute value only through
entries reaching one new unit. All others were zero already. Replace edited values
or changed neighbors by deletion and insertion.
After associated removals~\eqref{ma:cal} and~\eqref{ma:both}
give a simultaneous extension with reduced weights bounded by
$MR$.

Each difference sums three or four reduced weights with
prices cancelling, so $O(L)$ integer-multiple comparisons suffice.
Store the resulting $O(L)$-bit integers, each for the difference
to the successor or zero at the last point, at leaves of sparse
$A$-ary trees on vertex identifiers, with counts and prefix sums
of child totals. Neighbor search and updates cost $O(Ar_0)$,
range sums $O(r_0)$ by indexing on $a$-bit chunks. The $n+2K$
rounding errors suffice for~\eqref{ma:quantized}.

At a change put $D_j=R_j/M^q$. By the incidence counts
and~\eqref{ma:both}, the sum of absolute differences truncated
at $D_j$, multiplied by $A^{2q_0}$, costs $O(E_0)$ times
physical truncated loss. Use the calibration price $q$ changes
later. Survivors cost at most $N^{307}R_j/M^{2q}$ each, negligible
after division by $D_j$ even over $N^{20}$ states. Departures
pay in at most $q+1$ windows. Pay one per row directly in the
last $q+1$. Thus qualifying visits number $O(mE_0/A^{2q_0})$.
With $O(L+Ar_0)$ work per visit or edit this fits $UR_*A^{O(1)}$
independently of $q_0$. Section~\ref{mw:conversion} checks the
block~variant.

Cache $\bar r_e$ on this grid, using zero below one unit by a
single comparison. Nonzero first reads cost $O(L)$ each, charged
to births or the same window argument without $A^{2q_0}$,
hence $O((m+nP)LE_0)$ in total. Test visibility by a stored
multiple. Adding~\eqref{ma:quantized} to the cached value gives
$x_e/R$ after absolute value and division by $T_e$, to $M^{-27}$.

Locate the leading bit in $O(1+r_0)$ with an $A$-entry chunk
table. Check adjacent buckets by actual comparisons, carrying
$QM^7$ multiples of inputs through all additions after $O(mL)$
preparation. Add $M^{-26}$ and round up on grid $M^{-20}$ for
positive residuals, subtract and round down for negative ones.
Only settled paths need clocks. The change batch itself uses direct~comparisons.

\Needspace{10\baselineskip}
\subsection{Failure without a halving}\label{ma:failure}

We give the sparse optimization used in Section~\ref{mf:reject}
and show how to return imbalances through the two compressions.
All calls use the trial state before any~movement.

\begin{lemma}\label{ma:dual}
Consider a graph of size $s\le N$ with nonnegative integer capacities
$c$ of sum at most $N^{101}$. Discard arcs of zero capacity,
setting both returned flows to zero there. Let $F=\min_p\|v+\nabla p\|_c$ and
$\|v\|_c\le B'\le W F$, $B'>0$, $1\le W\le A^{O(1)}$.
In $sA^{O(1)}$ time one can find an affine representative of cost at
most $2F$ and a signed circulation $l$ with $|l|\le2c$ and
$l^\top v\ge F/2$ on grid $N^{-256}$.

The following correction uses only the graph and capacities, with no
hypothesis on $v,F,B'$ or $W$. For a power of two $\epsilon\in[N^{-1},1]$
and $|b|\le2c$ on grid $N^{-128}$ satisfying
$|b^\top x|\le\epsilon\|x\|_c$ on all gradients, one can find
$d$ on grid $N^{-256}$ in $sA^{O(1)}$ time~with
\[
            \operatorname{div}d=\operatorname{div}b,\qquad
            |d|\le9\epsilon c .
\]
\end{lemma}

\begin{proof}
Put $R=B'/(8W)$ and $\lambda_e=R/(sc_e)$, taking $W$ a power of two
by rounding up. The correction on an empty graph is zero.
Here the gradient oracle uses integer capacities directly, so its
own common multiplier is one. Use the function $\psi_\lambda(t)=t^2/(2\lambda)$
for $|t|\le\lambda$ and $|t|-\lambda/2$ otherwise. For
$E(u)=\sum c_e\psi_{\lambda_e}(u_e)$, $g_e=c_e\psi'_{\lambda_e}(u_e)$,
\[
 E(u+dx)\le E(u)+dg^\top x+(sd^2/(2R))\|x\|_c^2 .
\]
Take $K'=\roundup{K_c}$ for the gradient constant $K_c$ of
Section~\ref{dc:sparse}. Put $\tau_0=1/(64K')$ and $M'=64/\tau_0$.
Since $K_c=A^{O(1)}$, the choice of $c_a$ ensures $M'\le N^{1/2}$. Use the gradient oracle on
$M'c$ with zero weights and integer coefficients satisfying
$|h/M'+g|\le(\tau_0/16)c$, $|h|\le M'c$. Start at $u=v$.

For a direction $x$ with $h^\top x>\tau_0 J$ and cost bound $J$,
take $d/R$ the largest power of two at most $\tau_0M'/(8sJ)$.
Energy drops by at least $\tau_0 dJ/(2M')\ge\tau_0^2 R/(32s)$.
Thus there are $O(sW/\tau_0^2)$ steps and total normalized pathwise
motion $\sum dJ/(M'R)=O(W/\tau_0)$. At termination $|g^\top x|\le
(K'+1/16)\tau_0\|x\|_c\le\|x\|_c/8$. Applying this to $u-u^*$ at
an optimum gives $\|u\|_c-R\le g^\top u\le F+(\|u\|_c+F)/8$, so
$\|u\|_c\le2F$.

Use Section~\ref{dc:motion} on $(u-v)/R$ with tolerance $\xi/c_e$ where
$\xi$ is the largest power of two at most $\tau_0/(64s)$. At a
notification reconstruct $v_e+R\bar q_e$ from the exact normalized
integral, clip its ratio to $\lambda_e$ to $[-1,1]$ and round toward
zero on grid $1/M'$. Multiplying by $-M'c_e$ gives the required
coefficients since $s\xi+1/M'<\tau_0/16$. Only comparison of integer
multiples is~needed.

The budgets are polynomial integers, so all
chosen dyadic steps fit a fixed polynomial grid exactly, with expiration
thresholds at least half their unrounded values. Expirations and
notifications number $O(P_{\rm path}W/(\tau_0\xi))=sA^{O(1)}$.
Rebuild each real column from the original $v_e$ and one rational
multiple of $R$. Only the analysis uses $E$. The algorithm needs
the rounded derivatives, obtainable by the comparisons~above.

\hd{Correcting the divergence}
For divergence correction set $b_0=b$, $\epsilon_i=2^{-i}\epsilon$.
Maximize over gradients from~zero
\[
       b_i^\top u/(4\epsilon_i)-\sum c_e\psi_{1/(sc_e)}(u_e).
\]
By the induction hypothesis on gradient pairings this is at most
$1/2-3\|u\|_c/4$. Apply the same steps with $R=1$ and objective
$b_i/(4\epsilon_i)-g$, rounding the fixed term to the same grid.
Rounding the fixed term costs at most another $c_e/M'$
per edge. Thus the coefficient after division by $M'$ has
error at most $(s\xi+2/M')c_e<(\tau_0/16)c_e$.
Here objectives may exceed capacities by a polynomial~factor.

The gradient proof in Section~\ref{dc:sparse} remains valid because
the lifting matrix satisfies the entrywise capacity inequality, so
the same multiplier bounds all child coefficients. Zero-budget cuts
remain zero, and terminal blocking phases depend only on graph order.
Only word constants increase. Each round costs $sA^{O(1)}$.

At termination the gradient pairing error is at most
$(K'+1/16)\tau_0\|x\|_c\le\|x\|_c/32$. Read all terminal
integrals once by Section~\ref{dc:motion}, in $sA^{O(1)}$ time.
Round the exact terminal derivatives $\psi'$ toward zero to $q$ on
grid $1/M'$ and set $b_{i+1}=b_i-4\epsilon_i cq$. Thus
\[
 |b_{i+1}^\top x|\le4\epsilon_i(1/32+1/M')\|x\|_c
                  \le\epsilon_{i+1}\|x\|_c .
\]
Total sent magnitude is at most $8\epsilon c$.
After $128L$ rounds route the last imbalance along a spanning forest
by subtree sums. Each subtree cut needs at most
$N^{-128}\epsilon\sum c_e\le\epsilon$. The total correction is
bounded by $9\epsilon c$ and lies on the stated grid since
$M'\le N^{1/2}$.

Finally the first optimization has terminal
$(K'+1/16)\tau_0\le17/1024$. Its rounded $b=cq$ satisfies the
correction hypothesis with $\epsilon=1/32$. Thus $l=b-d$ is a
circulation and
$l^\top v=l^\top u\ge(1-1/M'-9/32)\|u\|_c-R\ge F/2$.
\end{proof}

\Needspace{10\baselineskip}
\hd{Reverse routing with a cost bound}
Choose a power of two $D_0=E_0$ sufficiently large in the argument
below. Suppose $d$ is on grid $N^{-2048}$, balanced at every auxiliary
vertex, and $|d|\le b_0 C$ with $N^{-3}\le b_0\le1/D_0$ a power of
two. For any $g=w+\nabla p$ with $A_I(g)\le2T_0$, $T_0>0$, we construct
without reading $p,g,T_0$ a signed flow $f$ supported on $I$ such~that
\begin{equation}\label{ma:back}
 \operatorname{div} f=(\operatorname{div}d)|_V,\quad
 |f_e|\le\alpha_e/4,\qquad f^\top w\le d^\top z+A^{-\Omega(1)}T_0 .
\end{equation}
Here $V$ denotes physical vertices. Since
$|S|\le8BJ_s^2\gamma\le8BJ_s^2\eta/U<A^{q_0}$ and $b_e\le4J_s^4\mu_e$, no prefix
row uses a dedicated coordinate for sufficiently small $\eta$.
Forbid its owner at every level and every difference with a forbidden~parent.

At level $i$ there are at most $2^{O(j_i)}A^{q_0}$
forbidden readings, negligible compared with $t_i=d_i/h_i^{120}$,
$\rho d_i$ and $d_i/h_i^{40}$. In each retained snapshot median at
least one eighth of the original multiplicity is still available on
either favorable side, at most the median for forward use and at least
the median for backward use. Retain a pointer or multiplicity count
for unchanged snapshot members at each~refresh.

Go down the levels in reverse. In units $b/T$ suppose returned middle
edges carry at most $\delta$ apiece and upper fallback stars at most
$\delta\rho d_{i+1}$, starting with $\delta$ a constant times $b_0$.
Load the original $d$ on this level's coordinates. Distribute a large
middle bundle to its favorable current readings at $O(\delta)$~apiece.

Replace each middle traversal by the reverse first arm, the true edge
and the forward second arm using $w'=w-z_x+z_y$. Replace heavy medians
by favorable readings. Next distribute column bundles and replace each
choice by its transformed reading and a fallback star. A star receives
$O(\delta j_i d_i/h_i^2)=O(\delta\rho d_i)$, and small bundles and row
remainders have the same~bound.

Collapse all upper vertices of one table. They were balanced separately.
Distribute their total fallback flow on favorable samples $a_x+b_{Bx}$,
each taking $O(\delta\rho)$ since upper slots sum to at most $2k_B$.
This uses the reverse table arm and the lower fallback. Each lower
row supplies at most $d_i$ samples in all tables. Remaining table arm
loads $l_x$ sum to zero with $|l_x|\le C_1\delta k_{Bx}$.

Use the
surviving directed residual graph of the circulation in
Lemma~\ref{ma:local}, multiplying capacities by $C_2\delta t_i$.
Both directions expand relative to the original degrees $k_{Bx}/t_i$,
so the cut condition routes demands $l_x$ with zero at columns.
On a surviving direction $ij$ its original median is at most
$b_{Bj}-b_{Bi}$ by~\eqref{dc:localfit} and the defining reduced
cost inequality. Distribute to favorable readings at $O(\delta)$
each. The total cost is at most $-\sum_xl_x b_{Bx}$, the old arm~cost.

Expand paired differences in reverse. Both parents are allowed and
each receives at most two child flows. The level multiplier is
$\exp(O(j_i))$, giving total $E_0$. Use power-of-two upper bounds
and send the lesser of remaining demand and allowance, all on the
prescribed grid since $b_0\ge N^{-3}$, $b\ge1/(8B)$ and $T\le2N^{60}$.
By taking $D_0$ large enough, returned real loads including dedicated
copies are at most $\alpha_e/8$.

The combined level-zero stars
including their original loads carry balanced demands at each center
bounded by $\rho\nu(v)/(UT)$. Pool by coarse scale $S_c$.
The dyadic sum of $1/T$ for $T\ge S_c/(4\sigma^2)$ is at most
$8\sigma^2/S_c$, so Lemma~\ref{ma:route} applies after deleting $S$.
Its output $f_1$ has $|f_{1,e}|\le A^{-\Omega(1)}\alpha_e$.
By the initial-star fit with truncation $UT_0$, the total star
loss weighted by capacity times scale is at~most
\[
    A^{-\Omega(1)}(A_I(g)+\mu(S)UT_0)=A^{-\Omega(1)}T_0.
\]
No term can be truncated since that would cost at least $T_0$.
Subtracting the common divergence pairing and canceling the center
prices bounds the cost increase by this loss plus
$\sum_I|f_{1,e}g_e|=O(A^{-\Omega(1)}T_0)$. This proves~\eqref{ma:back}.
The small flow computations take $h_i^{O(1)}$ per table, paid by its
surviving records. All scans and the final return take $O((m+nP)LE_0)$.

For the common certificate of Section~\ref{mf:reject} take
$b_0=8d_1$ and $T_0$ a sufficiently large constant times
$T^\circ/d_1$ in~\eqref{ma:back}. Here $8d_1\le1/D_0$ and
$1/d_1=k^2=A^{o(1)}$, so the error is $o(T^\circ)$.
All its sparse inputs are on the required grid by the choices
of $Q,d_1$ and the output grid of Lemma~\ref{ma:dual}.

\hd{Rounding a negative circulation}
To find a cycle, clear the common
denominator. Odd edges have even undirected degrees. Decompose them
into Euler tours and orient each tour to make its signed original cost
nonpositive. Add one on agreeing edges and subtract one on opposing
edges. The circulation stays nonnegative, cost does not increase, and
all values are even. Halving preserves strictly negative cost,
introduces no new edge and reduces the maximum to at most half its
old value rounded up. Repeat until the maximum is at most one.
This takes $O(L)$ linear scans. Directed cycle decomposition now finds
a negative cycle using only sums and~comparisons.

\Needspace{10\baselineskip}
\subsection{Recovery and the polynomial-density time bound}\label{ma:basecost}

\hd{Exit labels for both constructions}
We use one recovery argument here and in Section~\ref{mc:graph}.
Write $a_0=G_\lambda^4$ and $z_e(t)=\Lambda_t w_e+(\nabla p_t)_e$
for the accumulated ideal motion, including pure steps. The recovery
graph keeps ordinary exits and the final $I$.

\begin{lemma}[Exit labels]\label{ma:exits}
Start from the strongly connected graph of Lemma~\ref{lem:size}.
Suppose that at every affine trial, including the direct stop,
$I$ connects the ends of every present arc in both directions.
Each omission is implied by its witnessing $I$, which contains
no earlier or simultaneous omission. The final $I$ has a price
making all its costs zero. On recovery rows through their exits~assume
\[
        -2a_0\le z_e(t)\le O(H_+),\qquad
        z_e(t)\ge 4H/5\quad\text{at an ordinary exit}.
\]
With at most $N^2$ steps, give ordinary exits the label
$L_e=HV_* /(2N^2)$, where $V_*$ is the least inverse accepted
affine step so far, and give the final $I$ label zero.
Then the recovery constraints imply the input constraints,
\eqref{do:cycles} holds, and $l_e=L_e$ in Section~\ref{do:win}.
At the first ordinary exit among rows of label at most a positive
top label $T$, the readings on all such rows~satisfy
\begin{equation}\label{ma:exitprice}
       \Lambda T\ge H/(2N^2),\qquad
       z_e/\Lambda\ge -T/K_f^2,\qquad K_f=N^{16}.
\end{equation}
\end{lemma}
\begin{proof}
Delete omissions in witness order, keeping all ordinary exits.
Each witnessing set consists of recovery rows and strictly later
omissions. Hence both replacement paths survive until the deletion.
In reverse order any price feasible on the recovery graph therefore
satisfies each omitted constraint. In particular every ordinary exit is on a recovery
cycle since the input is strong. At the first exit on such a
simple cycle $C$, summing the ideal motions~gives
\[
      H/2\le 4H/5-2na_0\le\Lambda w(C)\le O(nH_+).
\]
Thus an affine step has already occurred and $1\le\Lambda V_*\le N^2$.
Since $V_*$ is nonincreasing, the first exit has the largest
label $L_C$ on $C$. Therefore
\[
   \frac{H}{2N^2}\le\Lambda L_C\le\frac H2,\qquad
   L_C\le w(C)\le O(nN^2 H_+/H)L_C\le N^8 L_C ,
\]
where $H_+/H=N^5$ and $n\le\sqrt N$. A cycle with all labels
zero has cost zero by the terminal price. This proves~\eqref{do:cycles}.

At an accepted affine step consider the present rows before
any ordinary exits of the step. They include $I$, which spans
each current weak component strongly. Deleting all remaining
omissions in witness order preserves this property, since every
later witness uses only rows present at this step. The same
argument applies at the direct stop. For threshold $T$ use the
first accepted affine step making $HV_* /(2N^2)\le T$, or the
direct stop if none exists. By monotonicity of $V_*$ the recovery
rows present at that time are exactly those of label at most $T$. Thus each threshold weak component is strong.
Finally, at the exit in~\eqref{ma:exitprice}, $T\ge HV_* /(2N^2)$.
Use $\Lambda V_*\ge1$ and $4N^2a_0K_f^2\le H$ for the two~assertions.
\end{proof}

Process zero labels first and ordinary exits in reverse time,
including within a tie of labels. Kruskal's forest on this order
spans each present component by its still present edges since they
were processed first. Let $P$ make $w_P=0$ on the~forest.

\hd{Recovery in the explicit case}
Omit the positive immediate removals and the over-threshold rows
of the direct stop, before any simultaneous ordinary exits.
The affine test for both representations provides the paths and implication in
Lemma~\ref{ma:exits}. Equation~\eqref{ma:slack} gives
$z_e\ge0.9s_e-a_0$, with $s_e\ge H$ at an ordinary~exit.

Before its last movement $s_e\le2H$ and the last ideal increment
is $O(k^6\theta T_e)$ by the expansion rule, also bounded by
$O(H_+)$ for pure steps. At the direct stop $g$ vanishes on $I$.
Thus the lemma applies. Use its forest for the history queries of
Section~\ref{mc:history} and the bands of Section~\ref{mc:closure},
with work $O((m+nP)L+L t_{\rm mov})$ besides the sparse~work.

\hd{Summing the implementation costs}
Write $M_0=m+nP=BR_*$. The projection, reference heap, searches and
ordinary assignments cost $O(M_0LE_0)$. Each exact integral read is
on a side with $b_e\ge G_\lambda/B$, so at most
$BRE_0/G_\lambda\le M_0L^4E_0/G_\lambda$ such reads occur. Their
$KP_{\rm path}\polylog N$ cost including historical reads totals
$O(M_0)$.

Let $W_{\rm row}$ sum row masses over every slot attachment,
detachment and fine coefficient replacement. By~\eqref{ma:edits}
and~\eqref{do:res}, $W_{\rm row}\le R_*Y$.
During a coordinate lifetime divide its signed derivative sum by
$C_a$. Each replaced occurrence contributes at most
$2\alpha_e/C_a\le2U\mu_e$ to variation. Remaining occurrences in a
step contribute at~most
\[
 \frac1{C_a}\sum_{e:a\in P_e}\frac{16p_{\max}\alpha_e}{a_e}
             K|\Delta X_a|\le256Kp_{\max}UC_a|\Delta X_a|.
\]
A removed occurrence can be charged at its previous value. Objective-only
submissions require variation at least $\theta/4$. Thus
$H_J=O(1+U(W_{\rm row}+KLV_{\rm mov})/\theta)$. With
$S_0=\ceil{AUR_*}+4$,~\eqref{do:mov},~\eqref{ma:edits} and
Section~\ref{dc:motion} give
\[
 S_0+T_J+t_{\rm mov}+H_J+P_{\rm path}(V_{\rm mov}+N^{-60})/\xi
                                  \le UR_*A^{O(1)} .
\]
Here $P_{\rm path},G_\lambda,Y,\eta^{-1}=A^{o(1)}$~and
\[
    \tau^{-1},\theta^{-1},(U\gamma)^{-1},(U\xi)^{-1}=A^{O(1)}
\]
with absolute exponents independent of $q_0$. Section~\ref{dc:cost}
bounds all sparse work, including trials and retries, by
$UR_*A^{O(1)}$. This also pays for bucket scans, quantization,
deadlines, interval trees and the final sparse~optimization.

Finally choose $q_0$ larger than the exponents in the sparse
work with constant room to spare. Choose $c_a$ in~\eqref{eq:fixedA}
large after $p_0,q_0,c$. Since $x_0^4\ge L_n^3$,
$\sqrt L=o(x_0)$ and we have $nP\le m$,
$B\le N^{1/256}$, $G\le N^{1/10}$, $J_r\le B$, $S_0\le N$
and $BmL^2=o(N^{3/4})$. Also $UR_*A^{O(1)}=O(m)$ and capacities
times $Q$ sum to at most $N^{101}$. The prefix estimates give
$t_{\rm mov}<N^2$ and fewer than $N^{20}$ completed states, so no
temporary limit can be reached. The total cost is $O(mLE_0)$
as claimed in Section~\ref{sec:compression}.

\Needspace{12\baselineskip}
\section{Wide blocks and the density exponent}\label{app:midparams}

For the rest of this construction use the reduced graph, put
$D_{\rm in}=\ceil{\log(n^2/m)}$, $R=2^{D_{\rm in}}$,
and require $D_{\rm in}\le c_*L$ with $c_*>0$ sufficiently small.
Take $k$ the largest power of two~below
\[
              \frac{c_{\rm w}L}{D_{\rm in}+L^{2/3}\ell^{C_4}}.
\]
Below the minimum width use the explicit case of
Section~\ref{do:choice} with its own precision parameter $k$. Here
$R$ bounds the inverse density. Use
$N,L,\ell,H,Q$ of Section~\ref{app:midbase}
and $H_+=N^5H$ as in Section~\ref{do:outer}.
Use~\eqref{eq:fixedA} and $G=A^c$. In this range
$x_0=\Theta(\log n)$, so $A=n^{\Theta(1)}$. Use the same two compressions as
there, adding the subscript $s$ to distinguish their parameters
from the block parameters. Put
\[
 \phi=A^{-2q_0},\quad \sigma=GA^{8q_0},\quad \rho_s=\sigma^{-4},\quad
 g_s=\sigma^{16c_0},\quad P=g_s^2,\quad U=P^2,\quad B=UA^{q_0}.
\]
Take $q_0$ large after fixing the exponents of sparse work,
then $c_a$ large and $c_*$ sufficiently small in terms of $c_a$. In particular $B\le N^{1/256}$,
$nP\le m$ and $R\le A$.
Thus $r_0=O(1)$ and the number of coarse scales and length of each
second-compression path are bounded by constants. The slot count for a
physical row will also include a local~path.

\Needspace{10\baselineskip}
\subsection{The scales within a block}
Put $b=\ceil{\log(2k)}$, $B_*=2^{\ceil{c_b\log b}}$ and write
$k^\omega=B_*$. In this part $x\preceq y$ means $x=O(b^c y)$
for an absolute $c$ independent of $c_b$. In particular it does not
hide arbitrary powers of $\ell$. Take $c_b$ large, $C_3>c_b+1$
sufficiently large and $C_4$ last. Choose the minimum dyadic width $k_0$ last so~that
\[
      \omega\le\frac{1+c_b\log(1+\log k)}{\log k}
\]
is sufficiently small for all $k\ge k_0$. In estimates involving
$k$ alone, a term such as $b^c/B_*$ with $c<c_b$ can likewise
be made uniformly small by increasing $k_0$. The width may stay
fixed as $n$ grows.
Use power-of-two roundings within a factor two, rounding precision
grids down. Set
\[
\begin{gathered}
 \psi=1/18,\quad\bar\alpha=7\psi-128\omega,\\
 r_h=\bar\alpha-18\omega,\quad \rho=h=k^{r_h},\qquad
 g=h\roundup{\ell^{C_3}},\\
 w_0=g^2,\qquad
 J=2^{w_0},\qquad p_{\rm lo}=\roundup{16(1+\log\rho)} .
\end{gathered}
\]
Use $h$ as both the number of candidates per block and the
threshold for pending deletions. The group width in binary
levels is $g$ and the peak ratio used for parking is $J$.
In particular $\rho/g=\rho g/w_0=O(B_*^{-1})$ since $b\le\ell+1$.
A subscript on $T_e$ denotes the row's own scale. In expressions for a path sum use $P_e$ for the path,
and in peak tests use $P_e$ for the peak, specifying the interpretation
where~needed.

\Needspace{10\baselineskip}
\subsection{Cuts and the cost of small degrees}\label{sec:masscuts}

At a fine level each edge of a bipartite $k$ by $k$ block needs
one port at each endpoint. Routing uses groups of $H_i$ ports,
padding the last group at each vertex. Accordingly the mass of a
vertex of current degree $d_v$ is $m_v=d_v+H_i$. The additive
term lets us pay for a whole group even at a vertex of small~degree.

Each time a cut separates two sets of vertices, we either
process its crossing edges individually or transfer them to
smaller graphs. There are at most three transfers per edge.
At each transfer we bound the crossings both by the proportions
of the two shores and by the mass separated so far.
For the first bound we increase the cut
capacity at vertices of decreasing degree, keeping just one
port per edge in the routing~network.

\hd{Three transfers}
The left and right shores of a graph have size bounds $A_l,A_r$
with $A_l A_r=k^{2-z}$. Initially both bounds equal $k$.
Each split separates a set $Y$ of at most half the vertices.
The crossing edges form two rectangles, according to the shore
of their end in $Y$. If we transfer the edges, form one new
graph per nonempty rectangle. For the dyadic $u$~satisfying
\[
      1/(2u)<\max_s |Y_s|/A_s\le1/u,\qquad s\in\{l,r\},
\]
divide the bound on the shore in $Y$ by $u$, retaining the
other bound. Thus $z'=z+\log_k u$ in the new~graph.

Send a transfer with $z'\ge4\psi-96\omega$ directly to exceptions.
Among the other graphs the root $\mathrm m$ and those at depths
one and two with $z<2\psi$ are adaptive. The rest are terminal.
Group adaptive graphs by depth and $z$, terminal graphs by $z$.
Depth limits the number of transfers. The same rule sets the
parameters at both intermediate~depths.

In an adaptive class $i$ put $y=-\psi$ at the root and
$y=\min(z,\psi)$ elsewhere. In a terminal class put $\zeta_i=\max(z,2\psi)$.
Use
\begin{equation}\label{eq:classmass}
 (E_i,\beta_i^0,r_i)=
 \begin{cases}
   (\psi+z+y,\,2\psi+y,\,\psi+z-y) & \text{adaptive},\\
   (2\psi+\zeta_i,\,5\psi-\zeta_i,\,\zeta_i) & \text{terminal}.
 \end{cases}
\end{equation}
The two inequalities used for all six costs in Section~\ref{mc:six} are
\begin{equation}\label{eq:classlimits}
     2\beta_i^0+r_i-E_i\le4\psi,\qquad \beta_i^0+r_i\le5\psi .
\end{equation}
Indeed the left sides are $4\psi,3\psi+z$ for adaptive graphs
and $8\psi-2\zeta_i,5\psi$ for terminal ones. In every class~set
\[
 D_i=z+2\omega,\quad \beta_i=\beta_i^0+40\omega,\quad
 b_i=1-r_i-E_i-32\omega,\quad
 H_i=k^{b_i},\quad\phi_i=k^{-\beta_i}.
\]
Round group sizes, capacities and cut thresholds to powers of
two within a factor two. We will prove that the number
$N_i$ of graphs ever created in the class and their total
initial edge count $p_i$~satisfy
\begin{equation}\label{eq:classsize}
                N_i\le k^{D_i},\qquad p_i\le k^{2-E_i}.
\end{equation}
In particular the total initial mass is $O(k^{2-E_i})$,
since $kH_iN_i\le k^{2-E_i-\omega}$ up to rounding.
There are $O(b)$ classes since $z\log k$ is integral and
$0\le z\le2$. We use the same bounds at intermediate times,
counting all births since initialization.

\hd{Capacities}
In an adaptive class~set
\[
 W_i=\roundup{k^{5\psi-E_i}},\qquad
 Z_s=H_i k^{1+r_i-z}/A_s .
\]
Since $z\le r_i$, we have $H_i\le Z_s\le H_i k^{r_i}$. At a vertex on shore $s$ of
positive degree~use
\begin{equation}\label{eq:vertexcap}
 \kappa_v=\min\{W_i,\max\{1,\roundup{Z_s/d_v}\}\},\qquad
 \kappa_{uv}=\max\{\kappa_u,\kappa_v\}.
\end{equation}
Terminal graphs use $W_i=\kappa_v=\kappa_e=1$.
Delete isolated vertices. Degrees decrease within each graph,
so capacities can only increase. For each dyadic $r\ge2$,
at most $2Z_s/r$ edges remain at a vertex when its capacity
first reaches or passes $r$. Charging every crossed threshold,
including at initialization, bounds the total increases
above one in an adaptive class~by
\begin{equation}\label{eq:lightports}
 O\left(bN_i\sum_s A_sZ_s\right)=O(bk^{2-E_i-30\omega}).
\end{equation}
In this estimate one can use $32\omega$ in place of
$30\omega$ at the root since there is just one~graph.

\hd{Separating a set}
Split whenever a cut has capacity $C$ below $\phi_i$ times
the smaller mass. Recompute degrees and capacities after
each split. Write $X$ for the side smaller in cardinality,
breaking ties consistently. A terminal graph separates $X$
and makes all crossings~exceptional.

In an adaptive graph omit $i$ and put $x_s=|X_s|$, $x=|X|$
and $t=\max_s x_s/A_s$. The degree sum on $X$~gives
\[
 C<\phi m(X)\le\phi(2x_lx_r+C+Hx),\qquad
 C=O(\phi(x_lx_r+Hx)).
\]
From $X_s$ discard the vertices with degree above
$2\max\{x_{\bar s},Z_s/W\}$, where $\bar s$ is the opposite shore.
Separate the remaining set $Y$. A discarded vertex sends more
than half its edges outside $X$, contributing at least
$\max(x_{\bar s},Z_s/2)$ to $C$. Their total degree is at most
$2C$. On shore $s$ the discarded count is both $O(\phi x)$
and $O(\phi A_st)$, by charging the product $x_lx_r$ against
$x_{\bar s}$ and $Hx$ against $Z_s\ge Hk/A_s$.
Hence $|Y|\asymp x$, $t\asymp1/u$ and
$m(X\setminus Y)\le2C+O(\phi Hx)$, so $m(X)=O(m(Y))$.

Write $q$ for the unweighted crossing count at $Y$. Every
discarded vertex loses more crossings than it can add. Thus
$q\le C=O(\phi m(Y))$. For the crossings to the old outside,
each remaining vertex satisfies
$1/\kappa_v\le1/W+2x_{\bar s}/Z_s$. Those to discarded
vertices are at most $\sum_s 2Cx_{\bar s}/Z_s$.
Since $x_{\bar s}/Z_s=O(t k^{E_i+32\omega})$, this~gives
\[
 q\le O(C)\min\{1,1/W+t k^{E_i+32\omega}\}.
\]
For the $Hx$ part of $C$, use $x\le2kt$ and
$H k^{1+E_i+32\omega}=O(k^{2-r_i})$.
For the term involving $x_lx_r$, the bound $1/W\le k^{z-r_i}$ gives
\begin{equation}\label{eq:twopeels}
 q=O\left(\frac{\phi H|Y|}{W}+
 \frac{\phi A_l A_r}{u^2}
 \left(k^{z-r_i}+\min\{1,k^{E_i+32\omega}/u\}\right)\right).
\end{equation}

\hd{Counting the crossings}
Make the crossings exceptional when
$q\le C_0\phi_i H_i|Y|/W_i$ for a sufficiently large
absolute constant $C_0$. Each vertex lies in $Y$ at most
$O(b)$ times by halving. This costs
$O(b kN_i\phi_i H_i/W_i)\preceq k^{2-7\psi}$
per adaptive class, using $r_i+\beta_i^0-z\ge 2\psi$. All other crossings
are transferred. For them the second term of~\eqref{eq:twopeels}
alone bounds $q$ up to a~constant.

For a fixed $u$ charge the shore attaining the maximum in
its definition. Halving gives $O(bu)$ splits per graph.
At any given $z'$ there are therefore $\preceq k^{z'}$
graphs even after summing over all parents. Indeed the product
of the factors $u$ on a branch is $k^{z'}$, there are $O(b)$
possible parent classes per transfer and the depth is at most
three. This proves the graph count in~\eqref{eq:classsize}.

Call $\sigma$ a saving if the initial edge count contributed
to $z'$ is $\preceq k^{2-\sigma-6\omega}$. By
\eqref{eq:twopeels} summed over the $O(bu)$ splits per graph,
using $u=k^{z'-z}$, we obtain the~saving
\[
 z'+\beta_i^0+\min\{r_i-z,(z'-z-E_i)_+\}.
\]
Indeed $k^{D_i}\phi_i A_lA_r/u=k^{2-z'-\beta_i^0-38\omega}$
and the last parenthesis in~\eqref{eq:twopeels} is
$O(k^{32\omega-\min\{r_i-z,(z'-z-E_i)_+\}})$.
Charging $q=O(\phi_i m(Y))$ to the separated mass gives
a second saving of $E_i+\beta_i^0$ by~induction.

At the root the first estimate is $z'+\psi+\min(2\psi,z')$.
It gives $\psi+2z'$ for $z'<2\psi$ and $3\psi+z'$ thereafter.
From any other adaptive graph the saving is at least $2\psi+z'$.
This suffices for the next adaptive class and for every retained
terminal class with $z'\ge2\psi$.

For $z'<2\psi$ a terminal child can occur only on the third
transfer. At depth two the initial edge count has the stronger
saving $2\psi+z$, and so does the initial mass. Indeed
$r_i+E_i=2\psi+2z$ gives $kH_iN_i\le k^{2-2\psi-z-30\omega}$
up to rounding. Charging the separated mass now saves at least
$2\psi+z+\beta_i^0\ge4\psi$, as required. The margins absorb
summation over parents in~\eqref{eq:classsize}.

Finally suppose $z'\ge4\psi-96\omega$. At the root the saving
exceeds $\bar\alpha$. Elsewhere the first estimate gives
$z'+2\psi$ plus at~least
\[
 y+\min\{\psi-y,(z'-\psi-2z-y)_+\}\ge\psi-32\omega .
\]
This is immediate for $y\ge\psi-32\omega$. Otherwise $z=y$
and the positive part is at least $3(\psi-32\omega-y)$.
The saving is therefore at least $\bar\alpha$. Terminal cuts
charged to separated mass save $E_i+\beta_i=7\psi+40\omega$.
All exceptions together cost $\preceq k^{2-\bar\alpha}$ per
block and fine~level.

\hd{Sharing the physical partition}
Every surviving cut contains
$\Omega(\phi_i H_i/W_i)\gg k^{\bar\alpha}$ edges.
After temporarily excluding up to $k^{\bar\alpha}$ positions we can
still connect all endpoints inside the component. Two uses of
this fact are important. The connectivity thresholds of just
$2k$ columns cover all active scales by~\eqref{mg:window}.
Also each component at fine scale $T$ lies in a single physical
cluster at a coarse scale $S(T)=O(\sigma^2T)$, where $\sigma$
is the coarse scale ratio. Section~\ref{mg:46} uses the same
physical reports for all these levels, and Section~\ref{mf:stars}
returns their pooled imbalances in one call per coarse~scale.

\Needspace{10\baselineskip}
\subsection{Capacity and precision in each class}
All class comparisons reduce to fixed integer powers of $k,B_*$
and dyadic shore bounds. No logarithm of an input length is used.
Reserve $1$ for the explicit stream and~put
\[
  \xi_{\mathrm m}=0,\qquad \xi_i=E_i-5\omega\ (i\ne\mathrm m),
  \qquad Q_i=\roundup{k^{\xi_i}}.
\]
For fit and diameter respectively use $f_i=\beta_i+\omega$
and $s_i=f_i+r_i$ throughout. Write $s_{\max}=\max_i s_i$. Substitution~gives
\begin{equation}\label{mw:powers}
\begin{gathered}
 s_{\max}<3/10,\qquad \beta_i\ge32\omega,\qquad
 W_iQ_i=o(\rho),\qquad \xi_i\le\bar\alpha-21\omega\quad(i\ne\mathrm m),\\
 f_i-\xi_i\ge-\bar\alpha+54\omega,\qquad
 W_i k^{\bar\alpha+f_i+93\omega}=o(k^{b_i}).
\end{gathered}
\end{equation}
Indeed $E_i\le6\psi$, $\beta_i^0\ge\psi$ and
$s_i\le5\psi+41\omega$ by~\eqref{eq:classlimits}.
In adaptive classes $W_iQ_i=O(k^{5\psi})$ and
$b_i-f_i-\log_k W_i\ge8\psi-73\omega$ before rounding.
In terminal classes $W_i=1$ and $b_i-f_i=11\psi-\zeta_i-73\omega
>7\psi+23\omega$. These estimates also give the stated cut size.
For all classes~take
\begin{equation}\label{mw:params}
\begin{gathered}
 v_i=\bar\alpha+\beta_i-16\omega-\xi_i,\qquad Y_i=k^{v_i},\\
 (1/d_i,1/\eta_i,1/\delta_{R,i},1/\delta_i)
       =Y_i(B_*,B_*^2,B_*^3,B_*^4).
\end{gathered}
\end{equation}

The explicit stream uses fixed constants $Y_1,d_1,\eta_1$, with $d_1$
small and $\eta_1/d_1$ smaller still. The top reference and the coarse
physical graphs use only one level, with cut threshold
$k^{-\bar\alpha+16\omega}$ and group width $k$. Their fit exponent is $\bar\alpha-15\omega$.

Each proxy has a path in the second compression. A local row concatenates
$O(b)$ such paths, so a common power of two $K=O(b)$ suffices for all
slots including the residual. Each local path uses a given proxy at most
once. For compressed coordinates count occurrences with multiplicity.
In the first inequality of~\eqref{do:walk} use $KU$ instead of $U$
for the path bound. Its second inequality follows by summing the load
on each proxy before summing its occurrences. Keep the sparse parameter
$U$ unchanged. This distinction will also be used for the terminal~flow.

\hd{Charging a return to a level}

The scale term in a row's potential is repeated for nearby support levels in
nonroot classes and for positions of increased capacity at the root. The sum is computed from the current groups.
Returning to a level earns an amount proportional to
$Q_i\kappa_e$.
This gives the factor $k^{-\xi_i}$ in~\eqref{mc:attach} and
in the extension bound via~\eqref{mw:support}. Clocks on a shared
coordinate now need to report according to the change of the sum
of derivatives. Section~\ref{mw:sparseclocks} implements this
by correcting the potential between two reports.
Section~\ref{mc:six} checks the six costs depending on a~class.

\Needspace{12\baselineskip}
\section{Local graphs and proxy paths}\label{app:midgraphs}

\Needspace{10\baselineskip}
\subsection{Physical reports with changes of weight}\label{mg:40}\label{mg:42}
A physical arc is a row. Ordinary rows use signed paths of local
proxies with physical endpoints, integer bases $b_a$ and readings
$z_a$. Section~\ref{ma:paths} compresses the proxies or, in the
explicit stream, the rows themselves. Multiply traversal signs on
concatenation. Only physical points are shared. We use one physical
partition per coarse scale for all these~paths.

\begin{lemma}\label{mg:physical}
Apply Sections~\ref{ma:project}--\ref{ma:reports} to decreasing
physical support with $O(mk^2)$ edits including setup and both
sides of weight replacements. Given the blocks of
Section~\ref{mg:44}, the work per coarse scale is
$O(mk^2+mL/k)+n2^{O(k(D_{\rm in}+\ell))}L$.
For $\nu(v)=P+\deg_{\rm initial}(v)$ the reports $b_v$ satisfy,
in each cluster $C$, for every $p,f$ of~\eqref{ma:access}
and some $z_C$,
\begin{equation}\label{mg:stars}
 \sum_{v\in C}\nu(v)|p_v-b_v-z_C|_f
     \le Q_bY\sum_{uv\ {\rm in}\ C}|w'_{uv}+p_u-p_v|_f
\end{equation}
with current record weights $w'$ and $Q_b=4A^{6q_0}$, also with
zero weights and reports. Crossing rows marked on splits number
$O(m\phi L)$. Report and center changes have $\nu$-volume
$O(m Q_bY)$, where $Y=L^{O(1)}$.
\end{lemma}
\begin{proof}
Use fixed incidence slots. Within a batch process deletions before
insertions at each level and test cuts only on the completed projection.
Only weights can be replaced. Lemma~\ref{ma:local} and the heavy
rule allow insertions, upper groups only lose members and return
changes propagate once per~level.

Let $Z$ be $m$ plus the number
of input edits, so $Z=O(mk^2)$. Then
\eqref{ma:shape} gives $O(Z)$ ordinary work and representative
edits, $O(Z/\sigma)$ projection edits and $O(Z/R_b)$ option
changes. Individual representative edits cost constant time
by the distinct batch assignments of Section~\ref{ma:reports}.
Snapshots ignore insertions, dropping old versions on~replacement.

Equation~\eqref{ma:detach} uses the initial boundary restricted to
survivors, valid since no physical pair enters. Routing cuts use
the current~\eqref{ma:cut}. Consequently the proof of
Section~\ref{ma:reports} gives~\eqref{mg:stars} and the volume
bounds with $Z=O(mL^{O(1)})$ in place of $M$ in edit charges.
In particular the remaining work
$O(ZY(1/(P\phi)+\phi+1/R_b))$ is $o(m)$.

To list crossing rows, visit the smaller side. For each vertex
visit each incident initial full block once, setting its bit in
a temporary word of that block. Extract the crossing mask by lookup
against the current support, list its bits and clear touched words.
Other clusters
have no live edges to this cluster. Scan remainder arcs individually.
Each vertex is visited $O(L)$ times by halving of port volume.
Each block has $2k$ incidences for $k^2$ arcs, giving the stated
cost by the remainder bound in Section~\ref{mg:44}. The report
structure itself uses the projected incidences and the weighted
sample lists of Section~\ref{ma:reports}.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Coarse stars}\label{mg:43}
At each power $S$ of $\sigma$ keep all present rows with
$S_e\le S$ regardless of representation, subject to local removals.
Use a nondecreasing index~satisfying
\begin{equation}\label{mg:coarse}
 S_e/(4\sigma^2)\le T_e\le2S_e,\qquad\mu_e\ge1/(8BJ_s^2).
\end{equation}
Round the running maximum of a large constant times the peak of
Section~\ref{mw:rows} up to a power of $\sigma$, minimum one,
capping at the least such power at least $H$. Here $T_e\le2H$
even for a parked row by the exit forecast.
During parking use entry peak times $\Lambda/\Lambda_{\rm in}$
by Section~\ref{mw:parking}, using the final state on release
or witness~changes.

Entry peak is comparable to $T_e=M_e$,
which grows by this ratio. After price increase use the usual
scale peak. Only forecast crossings and witness changes require separate work.
Historical peaks exceed current scales by at most
$L^{O(1)}$ by the price bounds, proving~\eqref{mg:coarse}
with constant forecast margins and constantly many coarse~levels.

Use Lemma~\ref{mg:physical} with one record per physical arc
on its own endpoints. In each full block run Section~\ref{mg:44}'s
one-level construction at each $S$. Use $w'_e=q_v-q_u$ for
a locally served $uv$ and $w_e$ otherwise. Permanently reserve
the initial remainder and every local exception on first occurrence
at any scale. A reservation prohibits masking and keeps the price.
There~are
\[
    O(m k^{-\bar\alpha+16\omega}b)+n2^{O(k(D_{\rm in}+\ell))}.
\]
Withdraw a reserved, permanently marked or raised-price row from
local service at every coarse scale, using its direct reading
wherever its physical record remains. Repeat to stability. Thus
the highest coarse instance serves exactly the top support of
Section~\ref{mw:mask}. Explicit submissions always use $w_e$.
Each arc departs local service at most once per scale, paying
for recomputing its block's $O(k^2)$ differences. This gives
$Z=O(mk^2)$.

Section~\ref{mg:47} charges record losses to
unmasked support with factor $k^{O(1)}$ and connects every masked
pair within its unmasked block. First reports permanently mark
$O(m\phi L)=O(UR_*)$ rows, prohibiting masking and requiring
dedicated service. Compare successive $O(k^2\ell)$-bit index and
mask words by lookup listing departures and increases, separately
outside blocks. Remove marked users before the next~trial.

Give each $(S,T)$ and each class and reference copy separate
centers and stars of weight $-b_v^S$, capacity
$C_*\rho_s\nu(v)/(UT)$. Unmarked submissions have both ends in
one cluster. For repeated copies use identical reports. In
\eqref{ma:loss} the physical star factor by~\eqref{mg:stars} is
\[
       O(\rho_s\sigma^2 Q_b Y J_s^2B/U)=A^{-\Omega(q_0)}
\]
whenever $S=O(\sigma^2T)$, since $T_e\le2S$ on its support.
Here $Y=L^{O(1)}$ also absorbs all copies and block factors.
Unweighted and unscaled the star factor is $O(\rho_s Q_b Y)$.
The total report and center volume including copies is
$O(mQ_bY)$, so there are $O(m Q_bY/P)$ such operations.
As in Section~\ref{ma:paths}, $\rho_s\sum V_0=O(m\rho_s Q_bY)$.
Weighting by stream units below $1/U$ gives $O(m\rho_s Q_bY/U)$
also covering created stars. Thus~\eqref{ma:edits} applies to
actual submissions, counting both sides of stream~changes.

\Needspace{10\baselineskip}
\subsection{The local paths at one fine level}\label{mg:44}

\hd{Blocks and classes}
In each consecutive interval of $D_0=\ceil{k^5 2^{D_{\rm in}}}$
tails, group neighbors of each head into ordered $k$-tuples,
then group equal tuples by $k$ heads. Each full group gives an
arc-disjoint complete directed $k$ by $k$ block with disjoint
shores since loops are absent. Both remainders total at~most
\[
 nk(1+n/D_0)+(1+n/D_0)D_0^k k^2
       =O(m/k^4)+n2^{O(k(D_{\rm in}+\ell))}.
\]
Do this once in $O(n+m)+n2^{O(k(D_{\rm in}+\ell))}$ by integer
sorting, packing tuple offsets in $O(k(D_{\rm in}+\ell))$ bits
(one word by small $c_{\rm w}$).

Within each graph of a fine class $i$ apply the cut,
transfer and exception rules of Section~\ref{sec:masscuts} to
stability, using fixed ties. Write $d_v$ for current degree~and
\[
             m_v=d_v+H_i,\qquad m(X)=\sum_{v\in X}m_v
\]
for the mass on surviving vertices. An initial graph with $p$
edges on $r$ vertices has mass $M_0=2p+rH_i$. By
\eqref{eq:classsize} this sums to $O(k^{2-E_i})$ over a class.
The number of exceptions per fine level in a block is
$\preceq k^{2-\bar\alpha}$ and each position undergoes
at most three transfers. For coarse and top instances take one graph
with the corresponding parameters from Section~\ref{app:midparams}.
Here $H_i=k$, $W_i=1$, $\kappa_e=1$ and $M_0\le4k^2$.
Separate the smaller side and make all cut edges exceptional.
The same mass charge gives
$O(bk^{2-\bar\alpha+16\omega})$~exceptions.

Start epochs on the surviving components. After separating $Y$ as in Section~\ref{sec:masscuts},
start a fresh epoch on the side smaller in mass. Continue on the larger
mass side. Restart an epoch if current mass falls below $3M/4$
for starting mass $M$. A vertex or edge belongs to $O(b)$ successive epochs
by geometric shrinkage of starting mass. Hence $\sum M=O(bM_0)$
in one graph. Isolated vertices disappear before the next stable
state and never~reenter.

\hd{Stable readings}
Visit successive distinct stable states of each epoch at successive
leaves of a complete binary tree of depth $l=\ceil{\log(2+k^2+2k)}$.
The state changes only at edge deletions or departures, including
the resulting changes of capacity. Count departures as deletions. At each node's first visit, depth
$j$, minimize signed circulation cost at weights $w$ and capacities
$\kappa_e$, adding off the root a vertex $o$ and arcs $v\to o$ at costs
$-q_v$ from parent readings and capacities $\alpha_j m_v$, where
$\alpha_j=j\Delta$, $\Delta=\phi_i/(16l)$.

On the cleared grid zero
is feasible and negative residual cycles permit unit improvements.
Their absence proves optimality by decomposing competing differences
into residual cycles. Signed residual capacities $c-g,c+g$ give
outward capacity equal to total capacity across any cut by balance,
so all vertices are reachable from $o$. Take residual distances
$q'$ from $o$ (a zero source at the root), with predecessor forest
breaking ties by path length. Reduced costs and conservation~give
\begin{equation}\label{mg:subgradient}
 -g'_e\in\kappa_e\operatorname{Sgn}(w_e+(\nabla q')_e),\qquad
 (\operatorname{div}g')_v\in\alpha_j m_v\operatorname{Sgn}(q'_v-q_v)
\end{equation}
on original edges, outflow positive, with $\operatorname{Sgn}(0)=[-1,1]$
and root divergence~zero.

Let $D$ be the sum of the capacities lost to deletions and
the increases on surviving edges since the parent. With old and new masses
$m^-,m^+$ (zero after departure), take $X=\{v:q'_v>q_v\}$ among
survivors. On each surviving outward boundary step the reduced cost strictly
increases. By the sign relation its outward signed flow can
increase by at most the increase of its capacity. A deleted
step can contribute at most its old capacity. Hence
$\alpha_jm^+(X)\le\alpha_{j-1}m^-(X)+D$.

On survivors the
additive $H_i$ cancels, so $m^-(X)-m^+(X)\le2D$ and
$\Delta m^+(X)\le(1+2\alpha_{j-1})D$. Reverse signs for decreases.
Thus changed survivors cost $O(D/\Delta)$ mass on either side.
Departures are charged once at their initial mass.
Keep all capacity thresholds across~epochs.

At fixed depth a
deletion or increase belongs to at most two
parent intervals. Traverse each tree edge at most once each way,
restoring only survivors on ascent. Restore the ancestor's
symbolic forest for later comparisons even when equal readings
allow a numerical column to be reused. If $P$ is the sum of the
largest capacities of the edges in this epoch, changed mass is
$O((M+P)l^2/\phi_i)$ including the root and departures.
Each edge belongs to $O(b)$ epochs. In an entire class
$\sum P=O(bk^{2-E_i})$ by~\eqref{eq:classsize}
and~\eqref{eq:lightports}.

\hd{Cuts after exclusions}
At a leaf with readings $q$ remove any set $H'$ of at most
$k^{\bar\alpha}$ nominal positions from the residual graph,
keeping the readings fixed. For either direction of a cut with
smaller mass side $Y$ the remaining residual capacity is at~least
\[
 \kappa(\partial Y)-|\operatorname{div}g(Y)|-2\sum_{e\in H'}\kappa_e
                  \ \ge\ \phi_i m(Y)/2.
\]
Indeed the divergence is bounded by $\phi_i m(Y)/16$ and
$W_i k^{\bar\alpha}=o(\phi_i H_i)$, also at the coarse and
top levels. In particular every such residual graph is still
strongly~connected.

To control diameter put $R_i^*=k^{r_i}$ on fine levels
and $R_i^*=1$ otherwise. In a breadth-first search write $X_j$ for the ball through layer $j$,
with $X_{-1}=\varnothing$. Outgoing residual capacity crosses
from layer $j$ to layer $j+1$. Charge each crossing to an endpoint
attaining its original capacity. Each edge pays at most twice
that capacity. Each vertex is charged at most
$2d_v\kappa_v\le4R_i^*m_v$ by~\eqref{eq:vertexcap}. Thus
while $X_j$ has at most half the~mass,
\[
       \phi_i m(X_j)/2\le4R_i^*\big(m(X_{j+1})-m(X_{j-1})\big).
\]
Mass grows by a factor $1+\Omega(\phi_i/R_i^*)$ every two layers.
The same holds in reverse, giving directed diameter $O(bR_i^*/\phi_i)=O(k^{s_i})$ on fine~levels.

For $y=p-\lambda q$, $\lambda\ge0$, take mass median $z$.
Apply the residual cut bound to outgoing $\{y>z+t\}$ and incoming $\{y<z-t\}$
for $0<t<D$. Each residual step $u\to v$ contributes on each
side for length at most $\min((y_u-y_v)_+,D)$, bounded by
$F_D(\lambda w_e+(\nabla p)_e)$ by nonnegative residual reduced
cost, where $F_D(x)=\min(|x|,D)$. Opposite capacities sum to $2\kappa_e$.
Integration gives, also by taking $D\to\infty$,
\begin{equation}\label{mg:median}
       \sum_v m_v F_D(y_v-z)
            \le(8/\phi_i)\sum_{e\notin H'}\kappa_e F_D(\lambda w_e+(\nabla p)_e).
\end{equation}

\hd{Binary routing}
Give each edge exactly one port per endpoint throughout its
life, regardless of changes to $\kappa_e$.
At an epoch's start split the ports of each vertex into groups of
$H_i$, padding the last with dummies. Increase both shore counts
of groups to the same power of two $P_0$, the upward rounding of
the larger count. Match surplus dummies arbitrarily to dummies
opposite them. Real edges and paired dummies specify a permutation,
with $P_0 H_i=O(M)$. Use the following network for this~permutation.

The demands form an $H_i$-regular bipartite multigraph on the
groups. For a single pair connect them at capacity $H_i$.
Otherwise split the demands equally at every group by alternating
two colors on closed trails. Such trails exhaust the graph
since $H_i$ is even, and each has even length by bipartiteness.
Pair consecutive groups on each shore. For each color give every
pair a new group and join both old groups to it at capacity $H_i/2$.
The demands of that color are again $H_i$-regular on half as many
groups per shore. Recurse independently. The resulting paths and
groups stay fixed throughout the~epoch.

At a vertex $v$ make its original groups the leaves of a fixed
balanced binary tree. Give every tree edge capacity $H_i$.
Link $v$ at the same capacity to the roots of the maximal subtrees
with at most $H_i$ live ports. Route from $v$ down these subtrees
on the left shore and in reverse on the right. All loads~fit.

The nodes with more than $H_i$ live ports form a rooted
subtree with at most $d_v/H_i$ nodes at each depth. Its frontier
has one more node than the subtree, including the root alone
when the subtree is empty. Thus $v$ has $O(1+bd_v/H_i)$ links. As ports disappear, subtrees only merge. Each
link is inserted and removed at most once. Remove all links on
departure. Thus link edits cost $O(M)$ capacity in the~epoch.

There are $O(bM/H_i)$ groups in all, including internal tree
nodes and padding. Each has incident capacity $O(H_i)$.
Represent them by surviving vertices on either shore, giving
$v$ at most $\ceil{Cbm_v/H_i}$ groups. This suffices for a large
constant $C$ since at least $3M/4$ mass survives. Move only
groups in excess of a decreased limit, counting departure as
a decrease to zero. Monotonicity bounds the total capacity moved
by $O(bM)$. Including the links, $v$ has incident capacity
$O(bm_v)$. On the physical vertices omit loops, whose readings vanish.
Count even the changes to these unused connections before~omission.

\hd{Proxy bounds}
Use distinct names on parallel connections. Orient
along the route with $z_{uv}=q_v-q_u$. A surviving row uses $O(b)$
distinct proxies, with load at most assigned capacity
$c k^{b_i}\le b_a\le C H_i$. Telescoping gives
$r_e^\circ=w_e+(\nabla q)_e$. 
\begin{lemma}[Fit after exclusions]\label{mg:robust}
On the served set $U'$ put $u_e=\lambda w_e+(\nabla p)_e$ and
$u'_a=\lambda z_a+(\nabla p)_a$ for $\lambda\ge0$. For every
allowed $H'$,
\begin{equation}\label{mg:fit}
 \sum_a b_a F_D(u'_a)+
 \sum_{e\in U'\setminus H'} F_D(\lambda r_e^\circ)
 \le k^{f_i}\sum_{e\in U'\setminus H'}\kappa_e F_D(u_e).
\end{equation}
Moreover $\sum_{e\in U'} F_D((\nabla(p-\lambda q))_e)$
is at most the first sum on the left, even on excluded~routes.
\end{lemma}
\begin{proof}
Each proxy error is a difference of two values of $p-\lambda q$.
In the residual sum add the physical error $u_e$ to the reversed
difference. The total charge at a vertex relative to its component
median is $O(bm_v)$, so~\eqref{mg:median} gives the first assertion
since $O(b/\phi_i)\le k^{f_i}$. At one level take
$f_i=\bar\alpha-15\omega$ and $b_i=1$.
The second assertion follows by telescoping and counting~users.
\end{proof}

Charge actual changes of estimates by incident capacity and
charge network and representative changes as above. Summing over epochs gives total edited
capacity $O(k^{2-E_i} b^4/\phi_i)$ in the class, counting
both sides of value, endpoint or identity changes even on unused
proxies. Thus by~\eqref{eq:classsize} the class costs
$O(k^{2-E_i+f_i})$ edited capacity or $O(k^{2-E_i+f_i-b_i})$
changes, with $O(b k^{2-E_i-b_i})$ proxies~present.

Every surviving route change crosses a changed connection
in at least one of its two network versions, including omitted
loops. Thus the number of affected users is bounded by the edited
capacity. Transfers between classes are charged on both sides,
with $O(k^2)$ position transfers per block and fine~level.

\hd{Deletion words}
Use Section~\ref{mw:signs}'s common block code to enumerate grid
circulations by simple negative-cycle tests and compare simple
paths. A path from $o$ uses at most one parent anchor, hence
$O(kb)$ original terms through all ancestors, and a cycle at most
two anchors. Capacities and denominators are polynomial in $k$,
so enumeration costs $2^{O(k^2\ell^{O(1)})}$ per~state.

The at most four graphs per position, forest pointers per vertex and
depth, and assignments per port and layer take $O(k^2\ell^{O(1)})$
bits. Indeed the initial masses including dummy allowances sum
to $O(k^2)$ over classes by~\eqref{eq:classsize}, since every
nonroot class has $k^{E_i}\ge B_*^{32}$ and there are $O(b)$
classes.
Thus all states and deletion masks through stabilization fit
$2^{O(k^3\ell^{O(1)})}$ preparation including signs once per~block.

Evaluate actual root columns along the forest. On descent save
changed values and visit only changed vertices in forest order,
using old anchors at $o$ and available predecessors elsewhere.
On ascent restore actual ancestor expressions for survivors,
preserving length bounds (equal values may keep old columns).
Skip empty transitions by lookup. Each read costs constant work
charged to changed mass divided by $H_i$, each proxy just an
endpoint difference. Beyond exceptions and these operations each
deletion word costs constant~time.

\Needspace{10\baselineskip}
\subsection{Parking by lower peaks}\label{mg:45}

Write $\Lambda$ for accumulated affine time, $p$ for accumulated
ideal price motion, $z_e=\Lambda w_e+(\nabla p)_e$ in this
subsection and $a_0=G_\lambda^4$ for the initial mean. A pure
step changes $p$ only. In a block keep the original nominal rows
still at initial price, including masked and parked rows. All
other positions have peak $+\infty$ for this purpose. Use the
nondecreasing dyadic peak $P_e$ of Section~\ref{mw:rows}.
Up to fixed rounding factors the inequalities needed at the
end of a settlement~are
\begin{equation}\label{mg:peaks}
 |\widehat z_e|\le C P_e,\qquad L^{-C}P_e\le s_e\le C P_e,
 \qquad s_e\le a_0+\widehat z_e+N^{-10}.
\end{equation}
Outside masking $\widehat z_e=z_e$. During a masked interval
$\widehat z_e=z_e-Q_e$ with the deferred positive displacement
$Q_e=(\Lambda-\Lambda_{\rm in})\chi_e$ of
Section~\ref{mw:mask}. Here $s_e$ is the actual mean, with
the parked convention below. These estimates follow by adding
the slot movements up to the last reset and including the
committed and pending downward allowances of Section~\ref{mw:rows}.
The loss from scale and price changes is bounded by the scale
peak and the derivative wall as in~\eqref{mc:lower}. In
particular the value and the accumulated allowances since a
restart are each $O(P_e)$. We will check the new convention
at parking and release~directly.

For $e=uv$ put $q=h+1$ and let $\tau_e$ be the least threshold
$D$ such that every undirected cut separating $u,v$ in the
graph of peaks at most $D$ contains at least $q$ edges. Use
infinity if absent. Thus $\tau_e$ is nondecreasing and may
exceed $P_e$. The definition uses all nominal positions even
during masking. Every cut decision uses only discrete~data.

\hd{Genuine paths}
When $\tau_e<\infty$, the removal of all at most $h$ masked
edges still leaves a path of peak at most $\tau_e$. A parked
edge $f$ always satisfies $\tau_f<P_f$. Replace it by a path
of strictly lower peak after the same mask removal. Induction
on peak and removal of undirected cycles give a simple path
$F_e$ using only unmasked, nonparked rows. One minimum spanning
forest of these usable edges realizes all the bottleneck upper
bounds, by the cut property. No logically removed edge can
serve as evidence during a deferred~interval.

For any $f$ usable at a later completed state $t_2$, and an
earlier state $t_1$ at which it was still~present,
\begin{equation}\label{mg:earlier}
                     |z_f(t_1)|\le C'P_f(t_2).
\end{equation}
Outside masking at $t_1$ this follows from~\eqref{mg:peaks}.
Otherwise that interval has ended by $t_2$ without a logical
removal. Its nondecreasing $Q_f$ has been paid into the mean
with a small relative allowance by Section~\ref{mw:defer}.
The ending peak dominates $Q_f(t_1)$ up to a constant factor.
Use only the interval containing $t_1$ in this~argument.

\hd{Entry and the fixed expression}
After the physical changes and resets in the batch, test a
still unmasked, unmarked initial-price row eligible for ordinary
service with $P_e\le C a$ before any exceptional opening.
If $\tau_e\le P_e/J^6$ park it. The same test precedes a return
to ordinary service. A masked interval ends before any such
entry. Choose $F_e$ as above, using signed readings for reverse
traversals, and~fix
\[
 r_e^p=w_e-w(F_e),\qquad M_e=\Lambda r_e^p,\qquad
 \Phi_e=(2/B)\ln M_e,\quad
 T_e=M_e,\quad \mu_e=2/B,\quad \alpha'_e=2/(BM_e).
\]
These products are analytical. Section~\ref{mw:parking} describes
their implementation. At entry $a_0\le\tau_e$ and
$|\sum_{f\in F_e}\epsilon_{ef} z_f|\le2kC\tau_e$. Hence
$M_e\ge s_e-O(kC\tau_e)-N^{-10}>0$ and $M_e=\Theta(P_e)$
by the entry condition. In particular no entry occurs before
the first positive affine step. Simultaneous entries can first
be sorted by peak, or the new parked edges can all be replaced
by lower paths before fixing the expressions. Raise the parked
peak as $M_e$ rises, keeping it within a fixed factor of $M_e$.
Keep the original expression until a release or a large growth
step even if its defining path later~disappears.

\hd{Drift of the expression}
Continue while $\tau_e\le M_e/J^3$, with a factor-two window
permitted at the boundary. Classify a change of $\Lambda$ as
regular for a ratio below $J/2$, large above $2J$, with either
choice between. This includes pure steps among regular changes.
Consider a run of regular changes. Any two paths of the current
bottleneck used within a constant-$\tau_e$ interval have
endpoints fixed. Evaluate their difference at the interval's~start.

By~\eqref{mg:earlier} it is bounded in accumulated units
by $4kC'\tau_e$. The price cancels, so its ratio to $M_e$ is
unchanged at later affine times. Across an increase of $\tau_e$
with continued parking, compare the old and new paths immediately
before the step. The new threshold is at most $O(M'_e/J^3)$
where $M'_e/M_e\le2J$. Thus the relative discrepancy is
$O(kC'/J^2)$. There are $O(L)$ different finite thresholds.
Since $J$ exceeds every fixed power of $L$, on the whole run
and every current genuine~path,
\begin{equation}\label{mg:parkfit}
 \big|w_e-w(F_e)-r_e^p\big|\le J^{-3/2}r_e^p,\qquad
                     |z_e-M_e|\le2J^{-3/2}M_e .
\end{equation}
The second inequality adds the current signed path error.
Use $s_e=(1-2J^{-3/2})M_e$ for~\eqref{mg:peaks}.
The estimate continues through changes of masking status of
other rows without paying once per status~change.

\hd{Trials and direct evaluation}
On a trial with physical direction $g=w+\nabla y$ write
$\xi_f=r_f/T_f$ for the signed rate on a genuine path. Then
\[
 g_e=w_e-w(F_e)+\sum_{f\in F_e}\epsilon_{ef} g_f,\qquad
       |g_f-T_f\xi_f|\le K U T_f B_J .
\]
Each $T_f\le O(P_f)$, whence
$\sum_{f\in F_e}T_f\le O(kJ^{-3})M_e$. Therefore
\begin{equation}\label{mg:parkdir}
 \left|\frac{g_e}{M_e}-\frac1\Lambda\right|
 \le\frac{J^{-3/2}}{\Lambda}
       +O(kJ^{-3})\left(\max_{f\in F_e}|\xi_f|+KU B_J\right).
\end{equation}
For pure motion the weight difference is absent, so the
displacement is simply the sum along the genuine path. The
threshold tests in Section~\ref{mw:trial} bound the parenthesized
quantity by $O(k^6t)$ whenever the block is unexpanded. Its
common key is then at most $k^6t$ as well, giving error
$O(J^{-1}t)$ and a lower bound $1/(2\Lambda)$ if the common
key exceeds the trial threshold up to a constant. Even on an
expanded block substitution of $r_f$ for $g_f$ costs at most
$O(kJ^{-3})M_e KU B_J$.

Compute all those signed sums by
two root-prefix traversals on the current genuine spanning
forest, once with original weights and once with actual
residuals. Differences at endpoints recover both sums.
This costs $O(k^2)$ after reading the needed columns, with at
most $O(k)$ further expression length. Only the $O(k)$ forest edges need their actual residuals
formed for this computation. Even reading $O(K)$ columns on
each of them adds just $O(kK)$~operations.

\hd{Release and large growth}
If a row cannot continue, or the step is large, read the
pre-step expression and the actual movement to obtain
$m'_e=M_e+d g_e$ at relative precision $L^{-C_2}$ for a
sufficiently large fixed $C_2$. Here $d g_e$ denotes just
the displacement for a pure step. Use zero movement in a
structural update. Tests exclude significant negative motion
on continuing rows. Thus $m'_e\ge(1-O(\theta))M_e$ and
$|z'_e-m'_e|\le2J^{-3/2}M_e$.

On a regular unexpanded step
use the forecast of Section~\ref{mw:parking}, whose omitted
terms by~\eqref{mg:parkdir} are smaller than any chosen
inverse polynomial in $L$ in relative units. On expansion
use the direct reading, with $KU\gamma$ chosen small for this
precision. Subtract a sufficiently large constant multiple
of the error allowance. This gives a reading at most $z'_e$
and at least $(1-O(L^{-C_2}))m'_e$. Test the ordinary exit
at $H$~first.

Otherwise use the reading for the restart mean,
clear the old downward account, restart at the largest legal
power of eight and take $t=\max(T,P_e)$. This reestablishes
\eqref{mg:peaks} since the historical peak is at most a constant
times the restart mean. If the new bottleneck is at most
$m'_e/J^4$ on a large step one may instead start a new fixed
expression immediately. The entry argument applies with this
threshold. For every actual expansion first release all parked
rows as specified in Section~\ref{mw:trial}.

At a large step either the row is removed,
$m'_e\ge J^{1/2}M_e$, or $\tau'_e>M_e/J$. Indeed if the last
inequality fails, use the new genuine path at the old state.
Its fixed difference agrees with the old expression to relative
$O(kC'/J)$ by~\eqref{mg:earlier} and~\eqref{mg:parkfit}. Evaluating
after the increase gives
$z'_e\ge(1-O(kC'/J))JM_e/2-O(kC'M_e/J)$, proving the claim.
Thus such events can be paid for by factors at least $J^{1/3}$
in the peak or the finite bottleneck, or by the single final
loss of a finite~bottleneck.

After a regular release for failure
of the low-path condition, another entry requires growth of at
least $J$ in the peak from just before that release. This follows
from monotonicity of $\tau_e$ and the exponents $3,4,6$ in the
tests. The charged intervals overlap at most twice. There are
therefore $O(1+L/w_0)$ entries, releases and large-step readings
per row apart from separately charged expansions, each of which
can interrupt the schedule once. In a block at most $k^2$
interruptions are possible since each expansion preceding a
further trial deletes a~position.

The old slot potential on entry is at most $2\ln s_e/B$.
On release the restart potential before a new opening is at
least $(2\ln m'_e-O(\rho))/B$ by the fixed scale ratio,
$t=O(m'_e)$, and $\mathcal R\le\rho$ in Section~\ref{mw:rows}.
Old nonpositive record penalties may be cleared. Entry, release,
and restarting an expression thus cost $O(\rho/B)$ each,
including truncation of a single step's gain to $O(1/B)$.

Since all cut tests use nominal peaks, settle exits, permanent
marks, price changes and peak jumps before fixing the new paths.
Test older parked rows in increasing order of their nominal
amounts. When testing a threshold below such an amount by a
factor $J^3$, unprocessed larger rows are outside the filtered
graph at their former peaks on a regular step, by the growth
bound $2J$. Handle large jumps directly, using final peaks.
This order avoids any dependence on future path~choices.

\Needspace{10\baselineskip}
\subsection{Grouping levels and charging candidates}\label{mg:57}

For each block initialize a decreasing graph at every dyadic
fine level $T$ on its initial-price rows with $P_e\le C'T$.
The supporting threshold is the same at every class. It may
be crossed early by a grouped deletion but never late in the
set used for comparison. A row that still needs ordinary service
where no route remains must pass through the exceptional opening
of Section~\ref{mw:rows}. The initial block remainder uses
the explicit~stream.

At parking, remove all groups whose first
threshold has been reached and extend the deletions two groups
further at the upper end. While parked, at the first threshold
of a new group remove that whole group, retaining the same
extra margin. A group has $g$ consecutive levels, with the
extreme groups possibly shorter. The two extra groups clear
all possible old records with $T\le C''P_e\rho$, since
$\log\rho+O(\ell)=o(g)$.

Threshold tests may be made
a constant number of levels early. Ordinary jumps crossing
at least $g$ levels list the actual groups crossed.
All these scans use $O(m(1+L/g))$ visits plus the interruptions
already charged, because the peak never decreases. At a normal
release only $O(g+\ell)$ prematurely removed levels can still
be eligible. Hence the extra exceptional positions~cost
\[
 O\big(m(1+L/g)+m(g+\ell)(1+L/w_0+k^2)\big).
\]

\hd{One list of thresholds}
In the graph filtered at peak $D$ the relation of connectivity
at least $q=h+1$ is transitive, since a cut separating the
first and last points separates one consecutive pair. Let $b(D)$
be the number of classes, counting isolated points. For each
successive integer attained or exceeded by $2k-b(D)$ record the
first such binary level, padding missing entries by a final level.
This gives at most $2k$ columns including every finite $\tau_e$,
since at $\tau_e$ two classes coalesce. Each column uses $O(\ell)$
bits and is nondecreasing over time with total increase $O(L)$.
Determination by cut enumeration is part of the transition~table.

Between visits to a block, parked peaks can grow without being
written back. Use their last recorded values. This preserves
every cut size clipped at $q$. Indeed, at a fixed threshold,
among the parked edges that would disappear from a given cut
choose one of least recorded peak. At the last visit its ends
already had connectivity $q$ at a strictly lower peak. The $q$
edges then crossing this cut at that lower threshold are still
present by minimality. Any other change to the filtered data
triggers a block~visit.

Test availability after delivering the due losses of
Section~\ref{mg:48} and before any opening penalty. An available
route at level $T$ has its endpoints in a stable local component.
Every nontrivial cut there has size at least
$\Omega(\phi_i H_i/W_i)$ since either side has mass
at least $H_i$ and an edge has capacity $O(W_i)$.

Removing all pending losses and candidates leaves at least
$q$ edges by~\eqref{mw:powers}, all at peak at most $C'T$.
Thus $\tau_e\le C'T$, even when the position is itself a
candidate. Conversely the test before ordinary service gives
$T\le P_e\le O(J^6\tau_e)$. This lower bound on $\tau_e$
persists for a continuing user at $T$ by monotonicity. Hence
for both current users and proposed openings on available routes
some column $j$~satisfies
\begin{equation}\label{mg:window}
                    |j-\log T|=O(w_0+1).
\end{equation}
Each column covers any fixed group over one interval of the history
even after enlarging its window by a constant number of groups.
The availability test itself uses only the neighboring group words
in Section~\ref{mg:48}, before preparing any group for actual~use.

\hd{Candidates}
The candidates fixed by Section~\ref{mw:mask} do not serve as
ordinary users or as evidence on the right of a fine-level
fit. Keep their nominal positions until a normal deletion.
For an unparked candidate about to use an ordinary path,
finish the reset and instead add $256T$ to $D$ and submit the
explicit record $(S_e,T,\roundup{2\lambda V})$.

The new
$4\rho\le V^0\le V=O(\rho)$ and the level's mean range $[T,64T]$
prevent a second such opening at $(e,T)$ before parking.
A candidate already explicit follows this same test whenever
it would return to ordinary service. Losing candidacy ends its
permission interval. Returning to ordinary service follows
the usual hysteresis, with no additional candidate~clock.

Charge a missing route to the corresponding exception even on
a candidate. For the other openings in a candidate interval $E'$
enlarge each column's range from its initial to its final value
by~\eqref{mg:window} and the adjacent groups. Thus the number of
distinct levels is at~most
\[
 O\left(k(w_0+g)+\sum_j\Delta_{E'}j\right)
\]
for column increases $\Delta_{E'}j$. At most $h$ candidate
intervals cover a given increase, ending old intervals before
starting new ones at ties. Over at most $m/k^2$ blocks and
$A_c$ registrations this~gives
\begin{equation}\label{mg:candidates}
                  O\left(A_c k(w_0+g)+mLh/k\right).
\end{equation}
A repeated opening at the same level requires intervening
parking. At a release the past peak is at most a constant
times the mean, and all eligible earlier levels that could
repeat are within $O(\ell)$ of the release peak by monotonicity
and~\eqref{mg:peaks}. Allow another $O(m\ell(1+L/w_0+k^2))$
for these repetitions. The same argument covers repeated
openings for one local exception. Each opening costs
$O(\rho/B)$ as in Section~\ref{mw:rows}. With $A_c=O(m)$
these costs have the bounds used in Section~\ref{app:midcounts}.

\Needspace{10\baselineskip}
\subsection{Compressing the proxies}\label{mg:46}
Transfer between classes in one batch, repeating local cuts to
stability. Leaving the initial price removes a row everywhere
locally. In a block $C$ let $E_{C,T,i}$ be the nominal class
$i$ support at level $T$ excluding candidates and pending losses,
without changing the paths. These unmarked initial-price rows
satisfy $P_e\le C'T$, $T_e=O(P_e)$ and $\mu_e\ge1/(8BJ_s^2)$,
using nominal parked~data.

\hd{One partition for many levels}
Each coarse index $S_e$ at initial price is at most $C''\sigma P_e$
by the rounding and forecast margins in Section~\ref{mg:43}.
Use for $T$ the least coarse scale $S(T)\ge C'' C'\sigma T$,
capped at the highest coarse scale. Thus
\[
     S_e\le S(T)=O(\sigma^2T)\qquad (e\in E_{C,T,i}).
\]
Every such row belongs to the physical graph at $S(T)$, since
a crossing there would have marked it permanently. By the cut
argument of~\eqref{mg:window}, the retained rows connect each
nominal component even after all exclusions. Consequently the
ends of every proxy, including idle proxies and pairs on the
same shore, lie in a common cluster at $S(T)$. This also holds
at the highest scale. Use these coarse reports directly for
the second~compression.

Per class submit every proxy at $T$ in stream
$b'_a=\roundup{C_*\rho b_a/B}<1/U$ since $\rho H_i=k^{O(1)}$.
Copy the common stars as in Section~\ref{mg:43}. Local proxy
degree at $v$ in each component is $O(bm_v/k^{b_i})=O(d_v)$,
by $d_v=\Omega(\phi_iH_i/W_i)$ and~\eqref{mw:powers}.
Summing over components gives
$O(\deg_{\rm initial}(v)+Lg_s)=O(\nu(v))$ initial slots per
vertex including incomplete groups. The shared star, private
star or bundle, arm and heavy multiplicities have lower bounds~respectively
\begin{equation}\label{mg:minima}
 \rho_s P,\qquad\rho_s d_j,\qquad t_j=d_j/h_j^{120},\qquad d_j/h_j^{40}.
\end{equation}
These exceed $A^{q_0+\epsilon_0}$ for fixed $\epsilon_0>0$.
Thus for small $\zeta>0$,~\eqref{ma:cap} with constant headroom
for temporary users~gives
\begin{equation}\label{mg:loads}
 C_lT_l\ge\max\{N^\zeta/U,\ 128\sum_{a:l\in P'_a}b'_a\}.
\end{equation}
Denominators divide $Q$. Store signed occurrences with inverse
links on constant-length paths $P'_a$ and put
$\bar r_a=z_a-z(P'_a)$. Count occurrences by
$d_l=C_lT_l/b'_a$ privately or $UC_lT_l$ on shared stars.
For dyadic $h^-\asymp k^{b_i}$ below all bases put
$\widetilde n_l=\floor{BC_lT_l/(\rho h^-)}$.
Both counts exceed $N^\zeta$ decreasing $\zeta$, and
$\sum_{a:l\in P'_a} b_a\le h^-\widetilde n_l$ by~\eqref{mg:loads}.

\hd{Two units for the same fit}
Put $u_e=\lambda w_e+(\nabla p)_e$, $\lambda\ge0$,
$\mathcal E_{T,i}=\bigcup_C E_{C,T,i}$ and let $\mathcal H_T$
be all unmasked physical rows retained at $S(T)$. For a class
and scale, multiply the loss recurrence of Section~\ref{ma:paths}
by $b'_a$ per stream. Using only current evidence as in
Section~\ref{mg:47}, the slot count and $b'_a<1/U$~give
\begin{align}
 \sum_l C_lT_l F_D(\lambda z_l+(\nabla y)_l)
 &\le O(1)\sum_a b'_a F_D(\lambda z_a+(\nabla p)_a) \notag\\
 &\quad+O(\rho_s/U)\sum_v\nu(v) F_D(p_v-\lambda b_v-z_{C(v)})\label{mg:level}\\
 &\le O(\rho k^{f_i}/B)\sum_{\mathcal E_{T,i}}\kappa_e F_D(u_e)
    +\frac{A^{-\Omega(q_0)}}{B\sigma^2}\sum_{\mathcal H_T} F_D(u_e).
                  \label{mg:payment}
\end{align}
Use the robust local fit for proxies and~\eqref{mg:stars} for
physical reports, charging the record weights to $\mathcal H_T$
as in Section~\ref{mg:43}. Indeed $\rho_s(B/U) Q_b Y\sigma^2
=A^{-\Omega(q_0)}$ including all copies.
For normalized errors replace the cutoff at level $T$ by $DT$
and divide by $T$, so that $F_{DT}(u_e)/T=F_D(u_e/T)$.
Sum the first term by~\eqref{mw:support} on $I$, counting $D$
per level on $S$.

Since $\rho k^{f_i}/Q_i\asymp Y_i/B_*$
by~\eqref{mw:params}, this costs
$O(Y_i/B_*)A_I(u)+O(L\rho W_i k^{f_i})D\mu(S)$ in the notation
of Section~\ref{mw:trial}. The last term costs
$A^{-\Omega(q_0)}(A_I(u)+D\mu(S))$ since $T_e\le2S(T)=O(\sigma^2T)$
on $\mathcal H_T$ and $1/B=O(\mu_e)$.
The extensions coexist since only physical points~coincide.

Instead use one count per proxy and unscaled loss. Dividing
the basis fit by its minimum basis~gives
\begin{equation}\label{mg:unweighted}
 \sum_l d_l F_D(\lambda z_l+(\nabla y)_l)
 \le O(W_i k^{f_i-b_i})\sum_{\mathcal E_{T,i}} F_D(u_e)
       +A^{-\Omega(q_0)}\sum_{\mathcal H_T}F_D(u_e).
\end{equation}
At the single top level the factor is $O(k^{-1+\bar\alpha})$
plus one per single-row reference, with coarse stars. Top support
paths avoid permanent marks and stay in one highest~cluster.

\hd{Edits}
By Section~\ref{mg:44} both sides of proxy edits by number and
basis obey $Z_i\preceq mLk^{f_i-b_i-E_i}$ and
$Z_{b,i}\preceq mLk^{f_i-E_i}$. Filling holes by
last entries gives $\sum Z_0=O(Z_i)$,
$\sum b'_a Z_0=O(\rho Z_{b,i}/B)$, with star terms already
bounded in Section~\ref{mg:43}. Thus~\eqref{ma:shape}--\eqref{ma:thin}
at constant depth give work and path changes
$O(Z_i+mA^{-\Omega(q_0)})$, changed basis
$O(Z_{b,i}+mA^{-\Omega(q_0)})$ and created $C_lT_l$ totaling
$O((\rho Z_{b,i}+mA^{-\Omega(q_0)})/B)$. Multiplying by $U$
bounds structural edits since every private vertex has a star.
Notify only affected proxy names and~masks.

\Needspace{10\baselineskip}
\subsection{Evidence after excluding positions}\label{mg:47}

Apply Lemma~\ref{mg:robust} separately to each current component.
At $D=\infty$ its right side is at most $O(k^{2+f_i})$ times
the largest unexcluded physical error by~\eqref{eq:lightports}.
For a coarse
physical comparison omit only masked positions, none reserved.
For the top comparison use the exclusions of
Section~\ref{mw:mask}. At a fine level omit candidates and
pending deletions simultaneously. All the sets in these
uses have size below $k^{\bar\alpha}$ since
$5h+1=o(k^{\bar\alpha})$. Apply the physical fit to
its record readings before substituting this bound. No
internal estimate depends on which positions are~excluded.

\hd{Private evidence}
Dedicated inputs are never masked. For each other stream keep the
readings of every heavy unordered cell (consistently oriented), retained
local cell of Lemma~\ref{ma:local}, large row bundle of column remainders
$v_{xj}+a_j$, and large middle bundle from a group vertex $V$ to its center.
Record owners in both directions with multiplicity. Both orientations
have the same owner, paired children inherit both parent lists,
remainders inherit from $v_{xj}$ and a middle reading $w-z_x+z_y$
passes just the owner of $w$ to the next level. Stars and arms,
including samples $a_x+b_{Bx}$, have separate~guarantees.

At constant total depth each reading and each owner has constantly
many incidences. Update by inverse pointers on actual edits, including
propagations in Lemma~\ref{ma:local}, table extractions and releases,
and actual column users of changed stars. Heavy and bundle refreshes
can rescan by the eighth rule. Thus~\eqref{ma:thin} covers list changes
and work, including weighting by stream~unit.

Count a reading separately in each list, requiring every owner available.
A live size-$m_0$ snapshot now has between $3m_0/4$ and $2m_0$ entries~and
\[
    m_0=\Omega(\min_j\{\rho_s d_j,t_j,d_j/h_j^{40}\})\ge N^\zeta
\]
by~\eqref{mg:minima}, reducing $\zeta$ if necessary.
Section~\ref{mw:mask} forbids $O(B_*^{-1/2})$ of each explicit list.
Fine inputs are proxies, with physical exclusions already covered by
Lemma~\ref{mg:robust}. Another $O(N^{\zeta/8})$ expired names and, for
the return in Section~\ref{app:midflow}, up to $A^{q_0}$ forbidden
owners cost $o(m_0)$ entries since the minimum is
$\Omega(A^{q_0+\epsilon_0})$. On either closed side of a median at least
$m_0/2-m_0/4-O(B_*^{-1/2}m_0)-o(m_0)\ge m_0/8$ unchanged readings survive.
For a snapshot median $z$ and a common price shift $a$, use the
upper side if $z+a\ge0$ and the lower side otherwise. Thus
\[
        m_0 F_D(z+a)\le8\sum_{y\ \mathrm{usable}} F_D(y+a),
\]
where $y$ ranges over usable readings with~multiplicity.

For forward comparison omit the special return prohibitions. A usable
difference has usable parents so both surviving children together cost
at most twice their parents' loss. With $E_j^+$ the usable input loss at
level $j$, the same retained cells give~\eqref{dc:localfit} by the preceding
median estimate. At pairing depth $r$ even arms of masked users therefore
cost $\exp(O(r))E_j^+$ in the units of Section~\ref{ma:paths}.

Charge
heavy cells directly, column bundles to usable remainders and fallback
stars, new fallback samples to stars and arms, and usable middle readings
to usable inputs and two arms, including transfers to the next level.
This proves that section's recurrence also with zero readings and
estimates. Hence~\eqref{mg:level} and the explicit~\eqref{ma:loss} hold
with all coordinates on the left, only unmasked user residuals and
only unmasked support on the right. Path identities hold even on masked
rows. For reversal choose the favorable side first. The inherited owners
are then permitted and the arms separately controlled, with no further
grid~division.

\Needspace{10\baselineskip}
\subsection{Deferring deletions and structural batches}\label{mg:48}

\hd{Physical support}
At each fine block level keep one pending list across classes.
An ordinary loss of support immediately disallows use as user, witness
or comparison term, leaving the nominal position until $h$ such
losses accumulate. Then deliver one deletion word and drain all cuts,
exceptions and reports. Form a larger batch directly from old and new
peak~intervals.

Flush touched groups also on grouped parking deletions,
large jumps, exits, price increases, permanent marks and reported
crossings, so required top references persist. Coarse and top deletions
are immediate. Lemma~\ref{mg:robust} and the diameter bound of
Section~\ref{mg:44} allow all pending and candidate exclusions together
for maxima, paths, losses and reversal. As in Section~\ref{mg:46},
the second compression can keep the nominal proxies in their
coarse clusters. One loss per position per level gives $O(mL/h)$
threshold visits. Other deliveries share charged visits, even scanning
all groups on price increase or final exit costs $O(m(1+L/g))$.

\hd{Group storage}
Per external group of $g$ levels store a batch number or unremoved
flag per position and level. The common sign code and deterministic
replay recover graphs, epochs, anchor forests, assignments and permutations
in the table from $O(k^2g\ell^{O(1)})$ bits. Retain external addresses
and columns also while inactive. Only changed columns need real~work.

Cache in the block word each initial-price row's availability, path codes
and weights $\widehat Q$ of Section~\ref{mw:rows} at its saved peak group and three groups on either side. Reload
these from constantly many final words after each advance of $g$ levels
or parking transition. This costs $O(m(1+L/g))$ visits plus transitions.
In ordinary service the fine level and first crossed threshold are within
$O(\ell)=o(g)$ of the peak, so moves, reattachments and tests use the
cache. On a group edit refresh affected rows by~mask.

Prepared groups keep per proxy endpoints, local identity, usage, clock,
precision, visibility, short cached slots and values. Invert row codes
by table. Retain stacked epoch predecessor forests including departed
ancestors with anchors and stops. Per class and level keep the first
$5h+1$ nominal positions by decreasing $|r_e^\circ|$ with fixed
ties, or all if fewer. Refresh on graph or reading changes~only.

Filtering by pending list and candidate mask gives the actual maximum
and witness (zero if empty). These block summaries govern changing
short data until written back on departure. Path queries read the
group with exclusions. Outside the prepared range explicit users,
jumps and forced edits pay separately, while hidden and idle
registrations can persist. See Section~\ref{mc:six} for storage and~reentry.

\hd{Private batches}
Handle dedicated coordinates immediately. For other explicit inputs
and ordinary proxies renew an identity on any change of endpoints,
level, reading or price stream. Deliver at initialization, on request,
on accumulating $J_*=\floor{N^{\zeta/8}}$ insertions and deletions
(across steps and streams sharing physical stars), or on any relevant
star or cluster change. Deliver large changes before the next
completed~state.

Until delivery remove expired users and forbid their
old names, retaining even idle stars. Route a new input by tail star
and reversed head star (empty on loops). Both ends remain in
one cluster since splits or report changes trigger delivery. Use actual
paths in clocks, residuals, inverse lists and tests. Withdraw a departing
temporary path directly. At delivery remove expired old identities,
insert surviving new ones, and propagate final fallbacks with final
centers~only.

An individual star receives extra mass at most $2J_*/U=o(C_lT_l)$ by
\eqref{mg:loads} or its explicit counterpart. Capacity constants allow
$2J_*$ extra users also weighted by $B/(\rho h^-)$. Even masking every
temporary explicit input adds just $O(J_*N^{-\zeta})C_l$ to its
coefficient, so permit these directly. Frozen evidence keeps its old
permissions with $O(J_*)$ additional expirations as above. This compares
all old coordinates to surviving inputs and current stars and permits
reversal to those inputs and stars. Temporary paths add no private
demand or coordinate and residuals cancel on actual paths. Neither
trials nor terminal projection need~delivery.

On delivery fill vacancies with final owners of the same stream, one
owner per initial edge. The delivered edits obey~\eqref{ma:shape}
and~\eqref{ma:thin}, since temporary edits can only disappear. For $Z$
actual edits of mass $Z_b$ in $b_e$ or $b'_a$, temporary attachments,
withdrawals and conversions add $O(Z)$ changes of mass $O(Z_b)$,
also in proxy basis units since $b'_a=\Theta(C_*\rho b_a/B)$.
Process only affected~lists.

\hd{Zero-time settlement}
Keep old integrals, cached origins, last reports and pending charges
until the final reference ends, recording final values before reuse.
At first touch settle old slots once, reserving both attachment
allowances of Section~\ref{mw:sparseclocks} with old scale before
conversion. The lower values, new scale and class determine resets
before reading any new slope. Discard provisional paths on transfers
or splits without additional deduction or~movement.

Structural choices,
including medians, pairing and residual construction, use endpoint
columns, signed expressions, versions and owners, independent of bins.
Thus batch ratio reads only on final paths, installing bins, origins
and deadlines before asking for a direction. Section~\ref{mw:defer}
still makes its explicit settlements and large-jump reads, and counts
additional physical, batch and permission~boundaries.

\Needspace{12\baselineskip}
\section{Aggregating updates and testing a direction}\label{app:midwide}

Section~\ref{mw:trial} gives the trial for both cases. The other
subsections implement the additional block operations, using
Sections~\ref{app:midparams} and~\ref{app:midgraphs}.
The calculations below distinguish operations performed on the full
sparse graph, on a sequence of batches, on a block word and on a single
row. A factor polynomial in $L$ on an individual row or block would
invalidate the bound for bounded but large $k$.

Put $M=N^{384}$.
Use $R_j$ for a positive reference for real comparisons and $R$ for it
locally. Distinct consecutive references decrease by a factor exceeding
$M^2$. We first give the real comparison procedures independently of the
choice of these~references.

\Needspace{10\baselineskip}
\subsection{Reading many real columns}\label{mw:real}

Given unscaled nonnegative columns $u_i$ and power-of-two denominators
$T_i$ in polynomial range, compare $u_i/T_i$ to one threshold in
$O(s+L^{O(1)})$ operations for $s$ columns. Group by the $O(L)$
denominators. Select the median in each group by comparisons of unscaled
columns. One comparison by clearing denominators classifies at least
half the entries. Recurse on the others. There are $O(L)$ rounds,
with a geometric sum of linear costs. A sorted polynomial-in-$L$ list
of thresholds costs $O(s\ell+L^{O(1)})$ by binary subdivision of the
list, since each entry visits just one node per~depth.

In a known dyadic bin $[2^jR,2^{j+1}R)$ at fixed $T$, take the minimum
unscaled column $u_*$. Write
\[
             u_i/(TR)=2^j\,(u_* /(2^jTR))\,(u_i/u_*).
\]
The last two factors are in $[1,2)$. To get relative error $2^{-q}$
from either side, compute the first mantissa once by integer multiple
comparisons, then each second mantissa in $O(q)$ additions and
comparisons. Rounding outwards with $q+4$ bits bounds the error by
$5\cdot2^{j-q-4}$. This takes $O(sq+L^{O(1)})$ time plus bin location
if needed. Arbitrary fixed polynomial bin ranges are allowed.
Use a sufficiently fine common dyadic grid, or direct comparison in
$O(L)=O(q)$ when $q=\Omega(L)$.

\hd{Selecting among maxima}
One record may consist of many candidates, its key their maximum, its
word mass counted only once. Find the key crossing a prescribed descending
mass in $O(s+L^{O(1)})$ for $s$ candidates. Use as pivot a weighted
median of the ordinary group medians, weighted by group sizes, treating
any $L^{O(1)}$ special keys as singleton~groups.

At least a quarter
of all candidates lie on either closed side. Compare all to the pivot
as above. For each record combine the two bits indicating some entry
strictly above, or at least at, the pivot. If the answer is larger,
discard all candidates no larger, dropping empty records. If smaller,
discard whole records reaching the pivot and subtract their mass.
Otherwise return the pivot. Ties cause no extra~iterations.

\Needspace{10\baselineskip}
\subsection{Short forms and their signs}\label{mw:signs}

For a block of $d\le k^2$ fixed original weights $w$, encode signs of
integer forms $a\cdot w$ with support $O(kb^2)$ and coefficients of
$O(\ell)$ bits. This includes differences of a constant number of such
forms. A local estimate is reconstructed on a path of at most $2k$
steps, with $O(b)$ successive ancestors. Sign tests for a local
integer circulation can use simple residual cycles in place of total
cost~comparisons.

If a negative cycle exists, augment one grid unit,
and otherwise every competitor differs by nonimproving residual cycles.
Enumerate in fixed order and take the first optimal flow. A simple
cycle meets at most two edges to a common anchor. The predecessor
paths, comparisons of estimated and original readings, parked witnesses
and local routing tests therefore have this support, allowing $O(b)$
pieces in a concatenation. Sparse paths outside the block are kept~separately.

\hd{A deterministic comparison tree}
Let $\mathcal H$ be the finite family of needed forms including the
additional comparisons below, $H'=|\mathcal H|$. For $S\subseteq\mathcal H$
write $I(S,w)$ for forms whose signs are determined by the signs
and weak order on $S$, recording equalities. Some $q=O(d\ell)$ has the
property that in every set of at least $q$ forms, one is inferred by
the rest. Indeed take $t=\ceil{Cd\ell}$ same-sign forms for $q=3t$,
reverse signs if needed and order them $u_1,\ldots,u_t$ by increasing
value, either all positive or all~zero.

With coefficient bound $B_0$
there are fewer than $(4tB_0+1)^d<2^{t-1}$ possible subset sums of
$\Delta_i=u_{i+1}-u_i$. Cancel a pair of equal sums and use the largest
differing index $j$ to get $\Delta_j=\sum_{i<j}\epsilon_i\Delta_i$
with $\epsilon_i\in\{-1,0,1\}$. Under any compatible order on the first
$j$ forms, $u_{j+1}\cdot w\ge u_1\cdot w$ by telescoping. If they are
all zero the relation also forces equality. Successively removing an
inferred item shows that in a set of size $a$ at least $a-q$ items are
individually inferred by all the~others.

For every current set $X$ there is a subset of at most
$s=\ceil{C_0q\log(2q)}$ forms inferring at least $|X|/16$ for every
input. Use all of $X$ if smaller. Otherwise sample $S$ of size $s$
without replacement, then a uniform $T\subset S$ of size $2q$.

For fixed $S,w$, a uniform extra element in $S\setminus T$ is inferred
by $T$ with probability at least $1/2$ since it is uniform in their
union. Consequently with probability at least $1/3$ at least $s/4$
elements of $S$ are inferred by $T$. For a failing $S$ fix a bad
input. Since $I(T,w)\subset I(S,w)$, failure probability is at most
three times the probability that some input has
$|I(T,w)\cap X|<|X|/16$ and $|I(T,w)\cap S|\ge s/4$.

To bound this last probability sample $T$ first. The number of possible
inferred sets is $(2q)^{O(d)}$. Here is a direct enumeration argument
for this and the preprocessing. For $p$ integer normals adjoin all
coordinate normals. Require zero on equalities and signed value at
least one on all other normals, feasible by scaling any realizing~input.

If the tight normals lack full rank, move orthogonally to them toward
a zero value of a nonzero coordinate. Such a coordinate exists because
zero coordinates are fixed. A new independent constraint becomes tight
in finite distance. Thus enumerating $d$ independent normals and right
sides $0,\pm1$ covers all sign vectors, at most $(3p+3d)^d$.

Apply to
the $O(q^2)$ comparisons on $T$. Each small inferred set contains $T$
so occupies at most $1/16$ of $X\setminus T$. With $s\ge48q$, at least
$a=\ceil{s/5}$ further samples must belong to it. The probability is at
most $\binom{s}{a}16^{-a}\le(5e/16)^a$. Summing over the possible sets
and multiplying by three gives less than one for large $C_0$.

In preprocessing enumerate all sign records of forms, pairwise
differences and coordinate normals. At each reachable comparison
prefix enumerate choices of $S$ and group the records by the signs
and weak order on $S$. Test inference by constancy in a group. Choose
the first set satisfying the preceding guarantee. Query its signs,
merge-sort it and drop inferred~forms.

At most
$O(s\log(2s)\log(2H'))$ actual comparisons are used. Since
$\log(2H')=O(k\ell^{O(1)})$, the record enumeration, subsets, rational
linear systems and tree require $2^{O(k^3\ell^{O(1)})}$ discrete work.
Even simulating the reachable prefixes separately per sign record
fits this bound. Each queried form is reconstructed directly from
the original columns in $O(k\ell^{O(1)})$ operations, so a block costs
$O(k^4\ell^{O(1)})$ and its terminal code uses $O(k^3\ell^{O(1)})$~bits.

\hd{Separated representatives}
For local forms with coefficients bounded by $U_0=k^{O(1)}$, add to
the tree signs of sums, differences and
$2^{q'+12}a-t a'$ for signed forms and $|t|\le2^{q'+14}$ with
$q'=O(\ell)$ sufficiently large. Sort nonzero absolute values descending.
Choose the first representative $P_1$, remove values above half of it
and repeat. Group members are in $(P_j/2,P_j]$ and the extra comparisons
give relative brackets of width $2^{-q'-8}$. Representatives decrease
by at least two, so their subset sums are distinct by strict domination
of any finite tail. Thus $2^v\le(2vU_0+1)^d$ and $v=O(d\log(2k))$.
Reconstruct the actual representatives~once.

At reference $R$ only representatives in $[M^{-65}R,M^{15}R]$ need
processing. Two parallel binary searches among representatives use
$O(b)$ per visited block plus $L^{O(1)}$ per batch. Each fixed
representative is near only constantly often. Compute its bin and
mantissa by Section~\ref{mw:real}. Exact positions at dyadic boundaries
are also needed. Within a group, the code determines the ordered forms
and their equality~ranges.

For the constantly many nearby powers of
two times $R$, binary search their first weak and strict crossings,
rebuilding each pivot directly. The depth and pivot cost are each
$O(k\ell^{O(1)})$, comparing each round in batches with a common
threshold. All near searches thus take $O(k^4\ell^{O(1)})$ per block
plus batch charges. Storing indices, mantissas and ranks fits
$O(k^3\ell^{O(1)})$ bits. Dividing by a power-of-two scale merely
shifts the exponent. These data answer local sign, visibility and bin
queries by lookup, including ties. Separate temporary and permanent
reference sequences can use separate~caches.

\hd{A fixed column plus a variable offset}\label{mw:predict}
Suppose a named column $b'$ is fixed throughout the history and a query
gives a direct real column $y=b'+s$ with $|b'|,|y|\le M^{12}R$ and
a discrete $\widehat s$~satisfying
\[
             |\widehat s-s/R|\le M^{-50}+k^{-500}|y|/R .
\]
For $|y|\ge M^{-12}R$ we need the exact sign, dyadic bin, any fixed
number of subdivisions and relative error $k^{-320}$ from either side.
Given $A'$ possible names and $q$ actual queries, with polynomially
many in $L$ per name per batch, this~takes
\begin{equation}\label{mw:predictcost}
 O\big(qb+q\log(2+A'L/q)+\#\text{batches}\cdot L^{O(1)}\big).
\end{equation}
A zero count has zero query cost. First test the lower cutoff. When
$|b'|\le2M^{-45}R$ the supplied approximation suffices. Otherwise
$|b'|\ge M^{-45}R/2$ and the name meets only constantly many such
references. For each touched pair keep center $u$ and dyadic radius
$E$ enclosing $b'/R$, initially $0,M^{12}$. If
$E\le k^{-330}|u+\widehat s|$, return from this enclosure. A constant
number of direct threshold comparisons corrects the bin. Else
$|y|/R\le k^{332} E$.

Search downward from that exponent by distances
$1,2,4,\ldots$ and bisect the last interval, obtaining the upper
power $Y$. In this bin compute $y/R$ to $Yk^{-360}$ by the mantissa
rule, subtract $\widehat s$ and round the new center on grid $M^{-40}$.
The new radius $E'=\roundup{Yk^{-350}}$ is valid. Its bit decrease
$v=\log(E/E')\ge1$ costs $O(b+\log(2+v))$~comparisons.

Total decrease
per pair is $O(L)$ since radii stay above $M^{-14}$. Concavity gives
\eqref{mw:predictcost}. Group direct comparison rounds by threshold,
ordering repeated queries at one name sequentially. Section~\ref{mw:real}
pays linear cost in actual participants per round with polynomial-in-$L$
batch overhead. No bit of an input real column is read~directly.

\Needspace{10\baselineskip}
\subsection{Rows, prices and support}\label{mw:rows}

Use the following three states of a physical~row.
\begin{enumerate}
\item An ordinary row has initial price $\lambda=1/B$ and a local path
$P_e^\circ$ of distinct proxies. Each proxy $a$ of capacity basis
$b_a$ and weight $z_a$ is submitted with
$b'_a=\roundup{C_*\rho b_a/B}$ even without current users. Its sparse
path $P'_a$ has residual $\bar r_a=z_a-z(P'_a)$. Use a single residual
slot for the concatenation, with
\[
 r_e=r_e^\circ+\sum_{a\in P_e^\circ}\epsilon_{ea}\bar r_a,\qquad
 r_e^\circ=w_e-\sum_{a\in P_e^\circ}\epsilon_{ea} z_a .
\]
A fine level is active for a class when it has ordinary users.
\item Explicit rows use the individual stream. These include raised
prices, high derivatives and nonparked candidates. Once the initial
price is left, delete the row from all local supports and low forests.
A dedicated coordinate has zero residual.
\item A parked row uses the low path of Section~\ref{app:midgraphs}.
Its nominal amount is $M_e$ and its nominal derivative is
$\alpha'_e=2/(BM_e)$. It has no dedicated sparse path or derivative
slots. In expressions involving its scale use $T_e=M_e$.
\end{enumerate}
The graphs have common physical vertices only. Distinguish their
sparse coordinates by class. Use $\alpha'_e=\alpha_e$ for nonparked
rows. With a sufficiently large $C_*$,
\begin{equation}\label{mw:loads}
 C_j\ge128\sum_{a:j\in P'_a} b'_a/T_j,\qquad
 \sum_{e:a\in P_e^\circ}\alpha_e\le b'_a/(16T_a).
\end{equation}
The first sum counts occurrences and is bounded by~\eqref{mg:loads}.
The second follows from the proxy load bound in Section~\ref{mg:44} and the upper derivative bound below, since each row uses
a given proxy at most once. All classes together share one sparse
direction~oracle.

\hd{A reference with bounded growth}
During the initial price keep the peak $t$ of the row scales and a
nonnegative penalty $D$. Charge each downward rounding or reserved
attachment loss by adding an upper bound to a pending amount, taken
into $D$ at the next reset. The additional constants $C_e,Z_e$ below
start at zero. Set $j=\log\rho$~and
\[
 u(z)=j\min(1,(z-1)_+),\qquad
 \mathcal R(z)=2^{\floor{u(z)}}(1+u(z)-\floor{u(z)}).
\]
With $W$ as in~\eqref{do:record}, use
\begin{align*}
 F(s)&=\ln(sT)-C_e-(J_sT+Z_e)/s
             -\int_0^{t/s}\mathcal R(z)W(z)\,dz
             -\int_0^{D/s}\mathcal R(z)\,dz ,\\
 V&=1+(J_s T+Z_e)/a+(t/a)\mathcal R(t/a)W(t/a)+(D/a)\mathcal R(D/a).
\end{align*}
The algorithm never integrates. At a rational grid point, the integer
part of $u$ and a fixed number of rational operations suffice, using
$O(b)$ extra bits in ordinary normalized slots. Use the original
reference after a price increase. In all prices the mild branch now
takes $p_*=p_{\rm lo}$ and the steep one $8L$.

Here $sF'(s)$ is positive decreasing, $F(s)\le2\ln s$, and refreshing
a peak costs at most one since the new ratio is at most one. From
$0\le z\mathcal R'/\mathcal R\le2j$, the logarithmic derivative of
$\frac{d}{dv}F(av)$ in the neighborhood of Lemma~\ref{do:reset} is
at most $(2+2j)/v$, plus $4L/v^2$ only on the steep branch.
Thus the same reset and scale gains apply. Use $\alpha,\mu$ as in
\eqref{do:bands}, with $b_e=\roundup{2\lambda V}$ on an initial-price
explicit~submission.

For choosing the stream write $V^0$ for $V$
with $Z_e=0$. After checking parking, send $V^0\ge\rho$ to the
explicit stream and keep it there until a reset with $V^0<\rho/2$.
When an ordinary route is unavailable or a candidate must enter the
explicit stream, charge $D\leftarrow D+256T$ at reset. The resulting
$4\rho\le V^0=O(\rho)$ prevents a second such opening at $(e,T)$ before~parking.

An ordinary row has $V^0\le\rho$, hence $t,D<2a$.
The historical peak $P_e$ is the upward dyadic rounding of the largest
initial value, reset mean, committed plus pending penalty and parked
amount. The ordinary and parking entry tests require $P_e\le Ca$,
and a supporting level requires $P_e\le C'T$. Take $C$ large
enough to include every ordinary reset. Earlier reset means are
at most $64t$, $D$ is nondecreasing between restarts, and a
restart includes the historical peak in $t$. On release restart $T$
at its largest legal power of eight and take $t=\max(T,P_e)$.
The fixed peak ratio on release and $\mathcal R\le\rho$ give cost
$O(\rho/B)$ for an opening or~release.

Force a reset at pending amount $a/(64p_{\rm lo})$, testing also a
half threshold before the last move. A continuing row has
$a'\ge(1-2\eta/p_*)a$. Its added pending amount $d$ other than openings
satisfies $d/a'=O(1/p_{\rm lo})$. Indeed the last ordinary movement
and attachment add at most $O(K^2\delta_{R,i}a+k^{-40}a)$ to the
reserved loss, explicit and directly evaluated last steps have smaller
errors, and a large deferred positive addition is charged relative to
the new~mean.

The two factors $\mathcal R$ can therefore increase only
by a constant, and $W$ has the previous neighborhood bound. Thus a
reset has $(V^0)'=O(V^0)$ and the cost of committing $d$ is
$O(\lambda Vd/a')$, separately from any opening or release. At zero
elapsed time reserve for a single detachment and~reattachment.

\hd{A sum over neighboring levels}
For each nominal position of $e$ at level $T$ in class $i$
write $\widehat Q=Q_i\kappa_e$, using its current capacity
there. At initial price use an extra copy of the scale term for
each nearby position with $\widehat Q>1$. Specifically, sample the following set
at each reset and in each delivered ordinary state, after all
choices of scales and streams. Use the nominal fine classes, with
\[
 \mathcal I_e=\{(T,i): \widehat Q>1,\ e\text{ in nominal class }i
     \text{ support at }T,\quad t/C'\le T\le \rho t\}.
\]
Use the empty set on parking or price increase. Between samples
hold the set fixed. The peak $t$ is nondecreasing, including
across a release since then $t$ incorporates the historical peak.
A position qualifies at the root from its first capacity
increase above one, and in every other class from arrival.
In every adaptive class its weight may increase dyadically. Treat each weight change as a~replacement.

Membership of a graph is an interval, also in a terminal
class since it never transfers. The time condition is an interval. Parking removes
every previously sampled position permanently by the two extra
groups in Section~\ref{mg:57}, since $t\le P_e$. Thus each pair
at each weight enters at most once. The sum of weights of its
successive records is at most twice the last weight. Counting
both insertions and removals~gives
\begin{equation}\label{mw:H}
 H_{\rm rec}\preceq mL\left(B_*^{-32}+\sum_{i\ne\mathrm m}k^{\xi_i-E_i}\right)
                   \preceq mL/B_*^5
\end{equation}
by~\eqref{eq:classsize} and~\eqref{eq:lightports}. A capacity
increase is determined by the nominal deletion word. The same
lookup updates all affected positions by a mask, including those
whose assigned route has not~changed.

For a pair take $l,u$ the powers of eight rounding
$T/(1024\rho)$ down and $8C'T$ up. Writing
$x=\min(u,\max(l,T_e))$, add to $F$ the~term
\[
       -\widehat Q\left(2\log_8(u/x)+8(x-l)/s\right).
\]
These terms give $-C_e-Z_e/s$. Only
$Z_e=8\sum_{\mathcal I_e} \widehat Q(x-l)$ is needed by the algorithm.
The interval $[t/C',\rho t]$ spans $O(b)$ binary levels.
Even on an initial-price explicit reset its location is within
$O(\ell)$ levels of $P_e$. Indeed $P_e=O(G_\lambda^2 t)$
by the price counter. Each earlier mean was at most $64t$,
each of at most $G_\lambda^2$ resets adds $O(t)$ to the
penalty including openings, and releases incorporate earlier
parked peaks into $t$.

Also $t/T_e=O(G_\lambda)$ by the wall
estimate in Section~\ref{mc:progress}, valid up to a constant
factor even on its first proposed violation. Thus the neighboring
group words of Section~\ref{mg:48} suffice. Recompute $Z_e/T_e$
in one lookup there, including on explicit resets, holding the
result between samples. Each normalized summand takes $O(b)$ bits
since $x-l=0$ for $T_e\le l$ and otherwise
$T_e/l\le C'T/l=O(\rho)$. Only the usual short column is~needed.

On a reset first change scales in the old terms, then change
membership. At a crossing $y\to8y$ within $[l,u]$ the new mean
$a'>64y$ gives gain $\widehat Q(2-56y/a')>\widehat Q$ in $F$.
On the reverse crossing $a'<8y$ gives gain greater than $5\widehat Q$.
Other crossings have zero effect. Both boundaries of scale $T$
are covered when $T$ is a power of eight. Clearing a term can
only help, and insertion costs $O(b\widehat Q)$ since
$0\le x-l\le T_e\le a$.

Each term adds at most $8\widehat Q$ to $V$, in total
$\preceq\max \widehat Q=o(\rho)$. For an ordinary row $t<2a\le128T_e$,
so $l\le T_e/8$ and $x=T_e$. Each term contributes at least
$7\widehat Q/64$. Thus retained terms preserve $V'=O(V)$ at resets,
also from explicit states where $V\ge\rho/2$. An ordinary row
always has $V\le2\rho$.

At fixed scale the extra normalized
derivative $(Z_e/a)v^{-2}$ at $s=av$ preserves the reset proof.
A membership change at the same scale alters $V$ by at most
$|\Delta Z_e|/a$ at fixed mean. This also pays for previously
reserved losses of size $O(a)$ at the altered derivative. On the
threefold clock interval the derivative discrepancy and potential
loss of all changes of membership cost $O(Kp_{\rm lo}H_{\rm rec})$
in units multiplied by $B$, negligible by~\eqref{mw:H}.

For a row $e\in I$ (the unomitted, unmasked rows of a trial) we~have
\begin{equation}\label{mw:support}
  \sum_{T:e\text{ in actual class }i\text{ support}}\frac{\kappa_e}{T}
                 \le O\big(B\mu_e/(Q_iT_e)\big).
\end{equation}
There are no candidates or pending deletions in this sum.
The levels $T>\rho T_e$ contribute $O(W_i/(\rho T_e))$,
which suffices since $W_i Q_i\le\rho$ and $\mu_e=\Omega(1/B)$.
Consider the remaining levels, where $T_e=O(T)$.
If the row is ordinary, $T_e\le t\le P_e\le C'T$.
For every $\widehat Q>1$ the record is then present, so
$B\mu_e=\Omega(V)=\Omega(Q_i\kappa_e)$. The basic derivative
gives the same conclusion for $\widehat Q=1$.

An explicit row at initial price has $V\ge\rho/2$, and other
prices have been deleted. A parked row cannot have support at
these levels by the extra group deletions. Thus
$\kappa_e=O(B\mu_e/Q_i)$ on every remaining level. Sum $1/T$
geometrically. We use this estimate separately in each~class.

\Needspace{10\baselineskip}
\subsection{Masking a positive residual}\label{mw:mask}

Write $E$ for nominally present rows, $G$ for those whose positive
residuals are deferred, $E^-=E\setminus G$. Here the local set $G$
is distinct from the label group size. A masked row retains its
physical weight and sparse path. Throughout its interval
$\chi_e=r_e>0$ is fixed. Its residual slot is stationary and its other
slots receive the displacement corresponding~to
\[
    \widehat g_e=g_e-\chi_e=\sum_{j\in P_e}\epsilon_{ej}v_j.
\]
At stationarity $|\widehat g_e|\le KU T_e B_J$. Gradient steps are
unchanged. Only nonparked initial-price explicit candidates with the
permissions below may be~masked.

\Needspace{9\baselineskip}
\hd{Top support and witnesses}
Use the highest coarse local graph of Section~\ref{mg:43} in each
block, with its current readings and proxy paths. Reserved,
raised-price and permanently marked rows are outside this graph
and cannot be masked. Unless permanently marked, give them
a single-row reference path. The cumulative
number needing such a reference is at~most
\begin{equation}\label{mw:single}
 M_1=O(mk^{-\bar\alpha+16\omega}b+mL^{O(1)}/G_\lambda)
                   +n2^{O(k(D_{\rm in}+\ell))}.
\end{equation}
This uses the reservation bound and the price charge proved below.
Submit each top proxy once per lifetime and each single-row reference
to its own highest coarse stream at $T=H$, $b_e=1/B$. Top proxy
endpoints are joined by the remaining undirected physical support,
so the physical stars are available. Keep
$\zeta_a=z_a-z(P_a^0)$ or $\zeta_e=w_e-z(P_e^0)$ respectively.
Top proxy changes are $\preceq mk^{-1+\bar\alpha}$ by dividing the
capacity-weighted changes by the minimum basis. The second compression
adds a constant factor and a negligible star term by~\eqref{ma:thin}.
These columns can afford $O(L)$ per change in a global ordered~table.

At initialization and after every $h/16$ losses of top support in
a block, start one new batch at the final support $F$. Freeze its local
price $q^*$ and $\xi_e=w_e+(\nabla q^*)_e$ for $e\in F$. Use as
candidates the first $h$ positive values in decreasing order, or all
if fewer, with fixed ties. They remain candidates while still in this
batch's support. All occur in the explicit stream whenever unparked,
using the opening rule of Section~\ref{mw:rows}.

Keep two sentinel
values, if present, the largest magnitude of a negative $\xi_e$ and
the $h$-th positive $\xi_e$. They remain fixed even if their providers
leave. The $O(m/h+m/k^2)$ batches have $O(m)$ candidate registrations
and withdrawals. Use a balanced search tree with an inorder linked list,
storing all $|\zeta|$, both sentinels and the segment sentinels below.
Prepare each required polynomial comparison multiple once per~insertion.

By the robust local fit of Section~\ref{app:midgraphs}, if all but
$3h$ rows of $F$ satisfy $|w_p(e)|\le x$, then
\begin{equation}\label{mw:fixed}
                 |w_p(e)-\xi_e|\le k^4x\qquad(e\in F).
\end{equation}
Use the undeleted rows for the fit and telescope along each initial
local proxy path. The homogeneous case also shows that the endpoints
of every batch-start row remain weakly connected in $E^-$, since fewer
than $h/16$ positions have been lost and at most $h$ are~masked.

\hd{Permissions in the explicit stream}
Register a candidate at every evidence position of its compression and
each actual sparse coordinate use, grouping the latter by submitted
power $b_e$. A candidate has a constant number of positions in total.
Divide each list into segments of size $W$ except its last, moving the
last entry on deletion. Take $W$ the largest power of two at most
$N^{\zeta/8}$ for the common lower exponent $\zeta$ on the sparse
multiplicities of Section~\ref{app:midgraphs}.

Choose $a'$ dyadic
with $W/a'=\Theta(B_*)$. A new or changed position gets permission.
Every $a'/16$ position edits reselect the first $a'$ positions by
decreasing frozen $\xi_e$, or all if fewer. If full, the last selected
value becomes the segment sentinel until reselection. All unpermitted
values are below or equal to it and at least $a'/2$ live positions
are above or equal to~it.

For $d=a',2a',\ldots,W$ cache the top $d$ every $d/16$ edits in
descending order of cache size. Recompute a smaller list by linear
selection from the last $2d$ cache and subsequent new entries.
Fewer than $d/8$ cached entries have disappeared, or that cache contained
the entire~list.

Use birth identifiers to reject replaced positions.
Thus the amortized work per edit is $O(1+\log(W/a'))=O(b)$.
A segment reselection pays for its $O(a')$ permission changes and
$O(L)$ sentinel update. In a cell with fixed $b_e$ the same accounting
holds by submitted mass. Top batch changes add $O(m)$ registrations,
or a factor $O(k^2)$ for weighted accounting since one unchanged
submission meets at most this many top~batches.

Intersect permissions over all positions. At each completed state
mask exactly the nonparked initial-price explicit candidates with
all permissions and $\chi_e>0$. Permission changes alone do not alter
other lists, the submission or the sparse path. Pending withdrawn
positions remain forbidden and temporary two-star paths can be permitted
directly, with relative additional load $O(N^{-7\zeta/8})$. The number
permitted in any cell is $O(a'/W)$ times its current population plus
$O(W)$.

Evidence cells have at least $N^\zeta$ multiplicity and
the incomplete group loads at an actual coordinate sum to $O(LW/U)$
against $C_jT_j\ge N^\zeta/U$. Thus the masked fraction in each
evidence cell and the coefficient fraction at each explicit coordinate
are $O(B_*^{-1/2})$. The robust fit can omit all of $G$ on its right.
No ordinary proxy has a masked user. A change of path, residual, price,
parking, actual reset, withdrawal or permission loss settles the old
interval before the change. A clock inspection alone leaves it~open.

\Needspace{16\baselineskip}
\section{Choosing and checking a direction}\label{mw:checkstep}
\Needspace{10\baselineskip}
\subsection{The affine test for both representations}\label{mw:trial}\label{do:comparison}

Use Section~\ref{do:choice} with the coefficients of
Section~\ref{mw:sparseclocks} for blocks. In the explicit case use
Section~\ref{ma:clocks} alone, with $E^-=E$, $G=\varnothing$,
$\alpha'_e=\alpha_e$, only type $1$, and reference paths used only
for residuals. After a failed gradient test take the affine answer
$v,B_J,y$ and put $g=w+\nabla y$.

\hd{Replacing rows in the threshold table}
On $E^-$ set $x_e=|r_e|/T_e$, using $x_e=1/\Lambda,\mu_e=2/B$
when parked. In~\eqref{ma:threshold} keep unmasked explicit records,
combine parked records at their common key and, for each block with
ordinary or parked rows, include $(b_C,k^5/B)$~where
\[
 b_C=K\max\{|r_e^\circ|/T,\ |\bar r_a|/T,\ x_f\}.
\]
Use actual noncandidate support and proxies of active levels and
classes, and nonparked explicit $f\in C\cap E^-$, with empty maximum
zero. Include their explicit endpoints in the maximum for the upper
endpoint, with the same factor $K$. The mass bounds of
Section~\ref{ma:step} follow by~\eqref{do:range}, $m\le\sqrt N$,
$B\lambda\ge1$, $\lambda\le1$.

Form $S$ from explicit overflows,
all parked rows on common overflow, and ordinary and parked rows of
overflowing blocks. Hence $I=E^-\setminus S$ contains the low paths
of its parked rows. Block records dominate ordinary keys by path
addition and ordinary and parked mass $O(\rho k^2/B)$. Thus by the
prefix and~\eqref{ma:budget},
\[
 \mu(S)\le\gamma,\quad T_*:=B_J+\sum_I\mu_ex_e\le\gamma t,\qquad
 R_S:=\sum_S\mu_e\min(x_e,t).
\]
At direct stops put $T_*=0$ and omit terms using $t$. Otherwise
\begin{equation}\label{mw:realbudget}
                          T_*+R_S\ge\gamma t/k^{12}.
\end{equation}
Indeed let $M_C$ be the maximum on $C\cap E^-$ of real keys $x_e$
and of sums of absolute sparse readings divided by scale on nonparked
users and active proxies. Then $|g_e|/T_e\le2M_C$ even on parked
rows by~\eqref{mg:parkdir}. Actual support has $T_e=O(T)$.
Untruncated local fit and telescoping give $b_C\le k^3M_C$ since
$Kk^{2+s_{\max}}=o(k^3)$ by~\eqref{eq:lightports}. After truncation the block records cost
$O(k^8)(\sum_{E^-}\mu_e\min(t,x_e)+B_J)$ by summing sparse path
terms with~\eqref{mw:loads} and~\eqref{do:walk} before bounding by
$B_J$. This and~\eqref{ma:budget} prove~\eqref{mw:realbudget}.

\hd{Extensions}
For $u=\lambda w+\nabla p$, locally $\lambda\in\{0,1\}$, write
\[
 a_*=A_I(u)=\sum_I\alpha'_e|u_e|,\qquad D_I(u)=\sum_I\alpha'_e(-u_e)_+.
\]
Minimize sparse extension cost independently per type (a norm on a
nonempty closed affine space). The minimizers~satisfy
\begin{equation}\label{mw:extend}
 \|v_i^*\|_{C_i}\le2Y_i a_*,
 \qquad |u_e-\lambda r_e|\le2KUY_i T_ea_*
                 \quad(e\text{ nonparked of type }i).
\end{equation}
The first inequality is immediate when the minimum vanishes.
Otherwise clip at $D=U\|v_i^*\|_{C_i}$ in normalized units.
Every extension still costs at least the minimum, since any
clipped coordinate alone costs at least $D/U$ by~\eqref{ma:cap}. For type $1$,~\eqref{ma:loss} with
Section~\ref{mg:47} if needed gives the upper bound
$Y_1(a_*+D\mu(S))$, and $Y_1U\gamma<1/2$. For private classes the
summation following~\eqref{mg:payment} gives
$O(Y_i/B_*)a_*+O(L\rho W_i k^{f_i})D\mu(S)$, absorbing the latter by
$U\gamma\le(kL_+)^{-480}$. The path for a nonparked row of type $i$ uses at most $K$
occurrences, each with $C_j\ge1/(UT_e)$. Summing their absolute
readings proves the second bound even for masked~rows.

Write $R_i,R_p$ for $\sum_I\mu_ex_e$ restricted respectively to
nonparked type $i$ and parked rows. Path loads imply
$\lambda R_i\le(1+2Y_i)a_*$. For parked rows~\eqref{mg:parkfit}
gives
\[
 |u_e-\lambda M_e/\Lambda|\le
       \lambda J^{-3/2}M_e/\Lambda+\sum_{f\in F_e}|u_f|
\]
on the current low path. Each $f$ occurs at most $k^2$ times and
$\alpha'_e=O(J^{-3})\alpha'_f$, giving $\lambda R_p\le2a_*$.
The homogeneous path estimate extends to parked rows since
$\sum_{F_e}T_f=O(kJ^{-3})M_e$.

For blocks add the top reference graph with zero objective, no
user clocks and capacities $d_a/(BH L_+^{C_7})$, $L_+=2^\ell$,
rounding counts of~\eqref{ma:both} up to powers of two. Polynomial
room above $B/U$ ensures $C_aH\ge1/U$ and grid $1/Q$. Apply the
top comparison following~\eqref{mg:unweighted} at unscaled height
$UH\|v_{\rm ref}^*\|_C$. Since $T_e\le2H$ and
$\mu_e\ge1/(8BJ_s^2)$,
\[
 \|v_{\rm ref}^*\|_C\le O(k^{C_6}L_+^{-C_7})
      (a_*+U\mu(S)\|v_{\rm ref}^*\|_C)\le L^{-C_8}a_*
\]
for arbitrary fixed $C_8$ by choosing $C_7$ large. Conversely working
gradients $x$ have $a_*\le2\|x\|_C$ by loads and the parked estimate.
Extending to the top shows~\eqref{do:balanced} on working graphs
alone, doubling $K_c$ before choosing $\tau$.

\hd{Stationarity and return paths}
Put
\[
    J_{\rm nom}=\widehat H^\top v+\sum_{I\ {\rm nonparked}}h_{e,0}r_e+R_p.
\]
The submitted $\widehat H_i$ differs from the signed sum of
$\alpha'_e$ on actual nonparked $I$ paths by $O(\eta_i)C_i$.
Indeed slots differ by relative $O(\eta_i)$ from reset coefficients,
$S$ loads cost at most $KU\gamma C_i$, masks cost
$O(B_*^{-1/2})C_1=o(\eta_1)C_1$ only for type $1$, and proxy
correction costs $O(\eta_i+\delta_i)C_i$. Apply~\eqref{do:balanced}
to $\lambda v-v^*$, then~\eqref{mw:extend} per type, charging
$O(\lambda\eta_iR_i)$ for residual coefficients and $O(J^{-1})a_*$
for parking. This~gives
\begin{equation}\label{mw:stationary}
 \left|\lambda J_{\rm nom}-\sum_I\alpha'_e u_e\right|
       \le\lambda K_c\tau B_J+a_*/16 ,
\end{equation}
since local $\sum_i\eta_iY_i=o(1)$, $\eta_1Y_1$ is small
($\le k^{-3}$ without blocks), and $K_c\tau\sum_iY_i\ll1$.

Loads and the parked estimate~give
\[
    A_I(g)\le T_*+J^{-3/2}R_p+O(k^2J^{-3})A_I(g)\le2T_*.
\]
For $p(v)=\min\{a,\dist_{I,|g|}(x,v)\}$, $a>0$, the gradient
$u=\nabla p$ satisfies $(-u_e)_+\le|g_e|$ on $I$.
Since $\sum_I\alpha'_e u_e=A_I(u)-2D_I(u)$,
\eqref{mw:stationary} gives $A_I(u)\le(32/15)D_I(u)\le(32/15)A_I(g)$.
Choose either endpoint of any live edge as $x$ and let $a$ grow.
By~\eqref{mw:extend} and its parked counterpart there are paths in
both directions of length $O(KU\max_iY_i)T_eT_*$, even for
masked rows. At a positive threshold this is below $\nu tT_e/100$.

For an $I$-feasible price $p$ the same proof
bounds $|\nabla(p-y)_e|$ since $\nabla(p-y)_e\ge-g_e$ on $I$.
Thus $g_e<-\nu tT_e/4$ gives a negative cycle and
$g_e>\nu tT_e/4$ permits independent omission. At a direct
stop $T_*=0$, so $g$ vanishes on $I$ and both paths have length
zero. Thus $\nabla(p-y)$ vanishes on every live row for every
$I$-feasible $p$. Test all $S$ once, obtaining a cycle for
negative values and implication even for zero. A masked row has
$g_e=\chi_e>0$ since $B_J=0$, so it too is implied.

To close a negative row, integrate $g_f-w_f$ on a spanning forest
of $I$ to recover $y$ up to component constants. Read those $g_f$
by Section~\ref{dc:motion}, restoring the residual on parked low paths.
Scan for $|g|$ and find a shortest simple return, since $g,w$ agree
on cycles. Binary heaps with settlement ties cost
$O((m+n)L+nKP_{\rm path}L^{O(1)})$ including forest reads.
With blocks use Lemma~\ref{mc:rect} at $\Delta=1$ and zero offsets
for one closure in~\eqref{mc:finalwork} plus indexing and $nL^{O(1)}$
for forest~reads.

\hd{Reading budget and test}
On nonterminal trials~put
\[
 A_0=\sum_{I\ {\rm explicit}}\mu_ex_e+R_p+
       \frac{k^5}{B}\sum_{C:C\cap S=\varnothing}b_C,\qquad
 P_0=t\sum_{\rm parked}\mu_e
\]
using existing entries only and setting $P_0=0$ absent common
overflow. Then $P_0\le4R_S$~and
\begin{equation}\label{mw:A0}
 A_0+P_0+R_S+B_J=O(\gamma t),\qquad
 \sum_I\mu_ex_e\le A_0+k^5P_0,\qquad
 A_0\le k^{10}A_I(w+\nabla p).
\end{equation}
The table budget gives the first. A block meeting $S$ but retaining
ordinary rows requires common overflow, so one parked row pays after
the factor $k^5$. For the last use~\eqref{mw:extend} at $\lambda=1$.
On blocks disjoint from $S$ the local fit bounds scaled residuals and
reduced proxies by $O(W_i k^{f_i})\sum_{C\cap I}|u_e|/T_e$. Add absolute
minimizing path sums for proxy residuals. By~\eqref{mw:loads} this
charges $O(k^{6})a_*+O(k^5)\sum_i(\|v_i^*\|_{C_i}+R_i)$
for blocks, proving the~claim.

Take $A_0^+$ between $A_0/2$ and $8A_0$ up to $\theta\gamma t$,
\[
    |\widehat J-J_{\rm nom}|\le\theta\gamma t+k^{-120}(A_0+k^5P_0).
\]
Accept precisely~when
\begin{equation}\label{mw:reject}
          \widehat J\ge4\tau B_J+k^{-30}A_0^+
                              -k^{-60}P_0-\nu\gamma t .
\end{equation}
On rejection retry unchanged. A committed halving makes no movement
and restarts after the deletions below. Otherwise the oracle and
extensions give $B_J\le O(Z_0F_s\sum_iY_i)a_*$. By~\eqref{mw:stationary}
and~\eqref{mw:A0}, since the net $P_0$ coefficient is~nonpositive,
\[
 a_*-2D_I(u)<(4+K_c)\tau B_J+a_*/16+O(k^{-20})a_*-\nu\gamma t/2
\]
for every $u=w+\nabla p$. Thus $a_*>0$, $D_I(u)>2a_*/5$ and
Section~\ref{mf:reject} extracts a~cycle.

Without blocks $A_0=R_I$, $P_0=R_p=0$. Use visible upper endpoints
times masses on $I$ and $\widehat J=\widehat H^\top v+\widehat J_I$.
The hidden cost bound of Section~\ref{ma:step} and~\eqref{do:errors}
suffice since $W(I)=T_*\le\gamma t$.

\hd{Expansions}
On acceptance or a reference change with committed halving expand
each explicit or block record with upper endpoint above $k^6t$ and
all blocks with parking if the common endpoint exceeds that cutoff.
Merge overlaps. Each expansion contains $e\in S$ with $|g_e|/T_e>4t$.
Indeed the $M_C$ argument gives
$b_C\le k^3(\max_{C\cap E^-}|g_e|/T_e+KU B_J)$, explicit error is
$\le KU B_J$ and $1/\Lambda>k^6t/4$ forces such a witness by
\eqref{mg:parkdir}, possibly on the low~path.

On $I$ nonparked rates
are at most $t+KU B_J$ and parked rates at most
$(1+O(J^{-3/2}+kJ^{-3}+KU\gamma))t$ by low-path closure.
Outside blocks use whole buckets by residual sign, which determines
the direction sign, also for infinite endpoints with key $>MR_0>k^6t$.
Negative gives a cycle, positive~deletes.

Inside blocks expand $E^-$ only. A mask keeps the residual slot
stationary, taking sparse motion on acceptance and settling only by
Section~\ref{mw:defer}. Read $g_e/(tT_e)$ using $r_e$ or
$w_e-w(F_e)+\sum_{f\in F_e}\epsilon_{ef}r_f$ on parked rows via the
two forest traversals after~\eqref{mg:parkdir}. Error is $O(KU B_J/t)$
plus rounding by Section~\ref{mw:real}.

For blocks $r_0=O(1)$,
so $X=L^{O(1)}$ in Section~\ref{dc:group} and
$K_c F_s Z_0=L^{O(1)}$ by Section~\ref{dc:sparse}. Thus
$\log(1/\nu)=O(\ell)$. Since $KU B_J/t\le KU\gamma=o(\nu)$,
$O(\ell)$ significant bits give error below $\nu/8$ at bounded
magnitude. Beyond this range only sign and threshold matter.
Detect any $S$ value below $-\nu$ by reporting one below $-\nu/4$
and extracting a cycle. Otherwise delete all above $3$, allowing
deletion down to $2$. These are in $S$, so each expansion charges a
deletion except possibly one final~scan.

\hd{Other readings}
Unexpanded local, proxy and explicit rates are at most $k^6t$ in
magnitude. Parked rates differ from $1/\Lambda$ by at most $J^{-1}t$
and on common overflow are at least $1/(2\Lambda)$. Combine signed
nonparked rates to relative precision $k^{-300}$ per summand, allowing
$k^{-300}t$ each for sparse paths, hidden rates and grid errors.
Total error is below $k^{-280}t$.

For $\epsilon_1=k^{-100}$ query
the minimum in each included part of $S$ at $-3\epsilon_1t/4$.
A rate below $-\epsilon_1t$ forces a report below $-\epsilon_1t/4$,
still yielding a cycle. Keep small negatives. Without blocks every
remaining prefix key exceeds $t/4$, so use just signs and the clocks
of Section~\ref{ma:clocks}.

We~have
\begin{equation}\label{mw:small}
             t\mu(S)\le k^{10}(A_0+R_S).
\end{equation}
Individual and common overflows cost at most $4R_S$. For any other
block with $b_C>t/4$, $KU B_J=o(t/k^5)$ and the $M_C$ bound force
a real key at least $t/k^4$. It pays in $R_S$ or, for explicit $I$
rows, in $A_0$, since minimum mass is $1/(8BJ_s^2)$ and ordinary
and parked block mass is $O(\rho k^2/B)$.

With blocks round motion downward, using lower magnitudes for
positive explicit slopes and upper for negative. Preserve high
precision for steep or raised-price rows. Ordinary rows keep signed
sums and a separate error clock. Tiny proxy readings allow additive
$k^{-320}$ times the largest unscaled local residual of rate bounded
by $b_C$. Up to polynomially small absolute errors this loses per
unit affine time, in units $T_e$, at most $k^{-280}b_C$ on ordinary
and $k^{-280}x_e$ on mild explicit~rows.

Use $O(\ell+b)$ or more
significant bits for integral coefficients and pending charges without
new real reads. By block mass and~\eqref{mw:A0}, weighted error costs
$k^{-120}(A_0+k^5P_0)$ on $I$, as needed for~\eqref{mw:reject}, and
$k^{-270}t\mu(S)$ on $S$. Sum visible upper endpoints with mass
for $A_0^+$, separating blocks with parked rows since common overflow
excludes just these beyond block~overflows.

\hd{Expanded survivors and exits}
On acceptance directly read $dr_e$ on expanded nonparked survivors
within $N^{-C}T_e+L^{-C'}|dr_e|$ for large constants, using zero for
tiny columns. Settle clocks before the step and reconnect afterwards,
at most $mk^2$ times. Release expanded parked rows even on committed
halvings with zero displacement. Freeze deleted amounts and otherwise
use $M_e+dg_e$ with normal downward allowance, a relative $O(\theta)$
change since $-\nu t\le g_e/M_e\le3t$. Charge these interruptions,
truncated gains, corrections and restarts separately at $O(\rho/B)$
each, at most $k^2$ per row and $O(mk^2\rho/B)=o(mL/B)$ in~total.

For deleted nonparked rows analytically retain sparse motion,
truncate positive residual rates at $t$ and freeze the potential
there (at the old value on halvings). The usual exit bound applies
and later columns never use these slots. Dismantle paths after
movement. All deletions follow from $I$ alone. Continuing unmasked
rates are $O(k^6t)$, giving~\eqref{ma:cal} after changes including
halvings since $t\le N^{105}R_0$, $T_e\le2H$.

\hd{Net gain}
Use~\eqref{do:errors} or the correction of Section~\ref{mw:sparseclocks}.
By~\eqref{do:range} the residual derivative before division by $K$
is within a small constant fraction of $\alpha_e$. In $S$ shorten
positive displacements by monotonicity to $dT_e\min(x_e,t)$ before
the slot multiplier. Including negative residual magnitudes in $R_S$
costs $O(\epsilon_1t\mu(S))$. Normalized displacements for the lower
bound are $O(K\theta)$ with weighted sum $O(\gamma\theta)$ by budget
and loads, so Taylor loss is $O(Kp_{\max}\theta^2\gamma)$.
By~\eqref{mw:reject} gain apart from separately charged releases is
at~least
\[
 d\left(4\tau B_J+\frac{A_0}{2k^{30}}-\frac{P_0}{k^{60}}+
 \frac{R_S}{3}-O\left(\nu\gamma t+k^{-120}(A_0+k^5P_0)
       +\epsilon_1t\mu(S)+Kp_{\max}\theta\gamma t\right)\right).
\]
Use $P_0\le4R_S$,~\eqref{mw:small}, $T_*\le B_J+A_0+k^5P_0$
and~\eqref{mw:realbudget}. Since $\tau k^5\ll k^{-30}$ and
$\nu+Kp_{\max}\theta\ll\tau/k^{12}$ this leaves
$\Omega(\tau\gamma\theta/k^{12})$ and $k^{50}$ times downward
slope errors in reserve. Pure steps use Section~\ref{do:progress}
since residual motion~vanishes.

\Needspace{10\baselineskip}
\subsection{Settling a deferred positive displacement}\label{mw:defer}

For a fixed interval with $\chi=\chi_e>0$, let $\mathcal T$ comprise
all affine trials with a positive threshold in the interval and let
$\mathcal D$ comprise the accepted ones. Record the threshold even
when a retry commits a halving. Only an accepted trial contributes
time, and pure steps contribute to neither list. With no threshold
the interval costs~zero.

At successful direct stopping omit all
still masked rows. On terminal failure keep the trial state for
the certificate and end the computation with no further payments.
For a continuing computation it suffices to decide at the end
whether to omit the row or add a lower approximation of
$X=\chi\sum_{i\in\mathcal D}d_i$ to its mean. Indeed, if
$\chi\ge N^2Ht_i/2$ on some trial, then for any $I_i$-feasible price~$p$
\[
    w_e+(\nabla p)_e\ge
       \chi-O(KU\gamma(1+\max Y_i))t_iT_e>0 ,
\]
and its endpoints are strongly connected in $I_i$. Allow either
decision when $\max_{\mathcal T}\chi/t_i$ lies between $N^2H/2$ and
$2N^2H$. If kept, $X\le2N^4H$ on every prefix of at most $N^2$~steps.

\hd{Computing the payment}
Use $R$ of the last trial and $c=3000$. The reference rules give
$t_i\ge R_i/N^{800}$ and $t_i\le N^{106}R_i$ at creation.
If $\chi<N^{-c}R$ use zero and keep the row. If $\chi>N^cR$ omit it.
Indeed, if the interval includes the creation of $R$ the threshold
is forced there. Otherwise, when it began, the row still satisfied
\eqref{ma:cal}.

For the same physical price extend the unmasked
support without truncation. The sparse path and hence its residual
are bounded by $N^{c-2}R$ since the capacities, scales and total
physical mass have the polynomial bounds of~\eqref{ma:cap} and
\eqref{do:range}. Consecutive intervals use this argument only after
the preceding one was settled and the row~kept.

For the intermediate range get a relative $k^{-310}$ lower bound
$v$ for $\chi/R$ by the fixed-column procedure below, using higher
precision as required on steep rows. In the period using $R_i$ keep
prefix sums of $R_i d_i$ with zero on retries, and range maxima of
$R_i/t_i$, rounding the entries down to grid $N^{-4c}$. On appending
an entry store maxima of all power-of-two length intervals ending
there by joining the two halves. Two overlapping such intervals cover
any queried subinterval. Use only the last $c$ reference periods,
each with a common rounded-down ratio $R/R_i$. By taking the maximum
and the sum over the nonempty intersections, obtain
\[
  A\le\max_{\mathcal T} R/t_i,\qquad
  F\le\sum_{\mathcal D} R d_i
\]
within $N^{-2c}$ of each. This follows from $R/R_i\le M^{-2c}$ for
the omitted periods, the bound $N^{800}$ on factors other than the
ratios and the step count. Use $Av\ge N^2H$ to omit, otherwise pay
$\widehat X=Fv$. Hence the two decision margins hold~and
\[
                 0\le X-\widehat X\le k^{-300}X+N^{-40}.
\]
For larger requested precisions, truncate at $120L$ significant bits,
as the remaining error on kept rows fits the absolute term. Interval
statistics take constant word work per ending. A single high precision
row can use $O(L)$ by direct~comparisons.

\hd{Logical order and calibration}
Freeze the old slots of an omitted row and withdraw it without
allowing it to reenter $E^-$. Associate its omission with the first
trial witnessing $\chi\ge N^2Ht_i/2$ or the direct stop. In every
unfinished history prefix regard a row crossing the forced threshold
as already deleted for analysis. Any later backdating in the optional
range can only shrink the analysis graph, retaining all intervening
unmasked rows. When creating $R$, each remaining masked row~satisfies
\[
              |g_e|\le2N^2Ht+KU\gamma tT_e<N^{307}R .
\]
Thus~\eqref{ma:cal} holds for all logically surviving physical weights
with the same price. Later unmasked support is drawn from those weights.
This closes the induction used in the large-$\chi$ test, without a
lower bound on the ratio of consecutive trial~thresholds.

For a kept row, before any reset or route change add $K\widehat X$ to
the residual slot. Test exit, reset, peak, parking and price on this
new state. During the interval this slot was stationary. Over at least
the initial displacement $\min\{K\widehat X,c_1 a/p_{\rm lo}\}$ on a
mild row its derivative before division by $K$ is
$\Omega(\lambda V/a)$. Hence an actual addition gains at~least
\[
          \Omega\big(\lambda V\min\{1/(Kp_{\rm lo}),\widehat X/a\}\big).
\]
It is independent of the step gain and of the subsequent reset gain.
Charge the discrepancy to the pending penalty. On a large payment
measure it against the new mean. On ordinary fixed-mean intervals
use the old $a$. Let $Z$ denote the bound on total gains in units
multiplied by $B$, on any prefix, as defined in
Section~\ref{app:midcounts}. The new low-precision pending increments
alone~satisfy
\begin{equation}\label{mw:penalty}
         \sum V\frac{\Delta D}{\max(a,\widehat X)}
                          =O(k^{-39} Z)
\end{equation}
up to the initial polynomially small absolute allowances. For
payments this follows from the preceding gain and relative precision.
For motion use $V/a\le B\mu_e/T_e$ and the $k^{50}$ reserve in the
step proof. A surviving nonpayment displacement is at most
$O(k^6\theta)T_e$. Between readings of a fixed explicit slope its sign
is fixed, so before the last move the new pending loss is at most
$O(k^{-300}a)$. Ordinary rows use the extra error clock~below.

Only one downward correction is applied to a cached value.
Before an actual reset the mean and $V$ are fixed apart from charged
record changes. At the pending threshold, old cache and grid errors
alone are below half that threshold by the price rule. Thus explicit
resets forced solely by these new losses have
$\sum V=O(k^{-38}Z)$, absorbing $p_{\rm lo}=O(b)$.
A large payment triggering an actual slot deviation uses its own gain.
Steep intervals keep the previous~precision.

\hd{Concurrent endings}
A settlement is the work between a step, delivered halving or external
batch and the next query. Save the old version at the start by copying
each word or real column just before its first write, stamping by
settlement number. Copy also on reclamation and mark new records absent
in the old~version.

On a miss use the current unmodified entry.
Discard the log by its written entries. Each old interval keeps its
exact $\chi$, a signed sum of original and actual route columns, with
the first trial number. Its terminal reference, path and top state are
read on the old version, even if other blocks have already changed.
A newly installed interval within a settlement has no payment. A
continuing old interval can use the next settlement's version since
its route and weights did not~change.

Separate block work at the following actions, putting each resulting
list of notifications on the destination work~lists.
\begin{enumerate}
\item A physical split, delivered star report, center change or
permanent mark. All cut notifications from one split count once.
Changes of local record weights affect other blocks only through
these actions. Lemma~\ref{mg:physical} gives $O(n+m/A^{q_0})$
actions, since a report has volume at least $P$.
\item An actual second-compression batch. Apart from initialization and
the previous actions, wait for $J_*=\floor{N^{\zeta/8}}$ real input
edits, carrying the count across settlements. Pending owners are
forbidden and new inputs use temporary stars. Moving a last entry,
breaking pairs and finding new medians are confined to these batches.
Heavy direct edits may be separate actions. Their count is bounded
by $U R_*L^{O(1)}$, where $R_*=O(m/B)$.
\item A permission reselection affecting other blocks. A segment pays
for this by $\Omega(W/B_*)$ position edits. A withdrawal from another
segment does not cause a reselection~here.
\end{enumerate}
The polynomial-in-$L$ edit bounds below thus give
$O(n^{2-\epsilon})$ boundaries for fixed $\epsilon>0$ by the choices
of $c_a,c_*,\zeta$ in the partition. Between boundaries all new
work in a block is local. No clock moves and new derivatives are only
used after settlement. Run each block until finished or about to end
an actual old interval. Suspend it on exactly that request. When no
block can advance, batch one request from each waiting block, settle
these and resume. At a global action carry over waiting records without
a fresh search. A speculative lookup causes no request. The waiting
set can only shrink between boundaries and a continuing member has
used up one of at most $h$ old intervals. Thus at most $h$ rounds
suffice per boundary or settlement, each with polynomial-in-$L$ fixed
work. Charge the variable work only to actual endings. Steep or raised
rows use individual direct readings only when~needed.

\Needspace{16\baselineskip}
\section{Selection and precision for wide blocks}\label{mw:precision}
\Needspace{10\baselineskip}
\subsection{Hidden sums and selection}\label{mw:search}

\hd{Prepared groups}
Prepare the groups meeting the windows of~\eqref{mg:window}
and a constant number of adjacent groups on either side.
They cover every ordinary user. Thus
$O(k(w_0+g))=O(k^{1+2\bar\alpha}\ell^{O(1)})$ levels
are prepared. Each column visits a group once, giving
$O(k(1+L/g))$ changes per block. On jumps enumerate only
list differences by lookup. Unprepared groups retain networks,
paths, sparse clocks and~history.

Per active $(T,i)$ retain maximizers of $|r_e^\circ|$ on actual
noncandidate support and $|\bar r_a|$ on all proxies, plus ordinary
users' residuals and route proxies. These $O(Kk^2)$ positions
(each active pair has a user) and separate explicit records preserve
block maxima and nonzero tests. Order local magnitudes by sign code
and proxies by balanced trees of unscaled columns with fixed ties
and $O(b)$ work per permanent~edit.

Sum \emph{all} hidden unscaled proxy magnitudes in prepared groups
even when idle. Add per block its largest hidden retained local
magnitude and each unmasked hidden explicit magnitude. Multiply
by $K$ for $\Sigma$, treating the parked key directly. Aggregate
in group and block words then in an equal-depth degree
$D_*=\floor{N^{\zeta'}}$ tree for small $\zeta'>0$. Each edit
updates ancestors by old and new columns, attaching or withdrawing
whole group sums in constant~time.

Reconstruct changed sums from
components, avoiding iterated cancelled differences, so expansions
grow by at most a fixed power of edit count. Largest-child descent
gives a column at least $\Sigma/N^3$ by compact equal-depth ranges
with at most $D_*$ padding factor per grouping layer (group and
block sizes are polynomial in $L$). Every hidden key contribution
is at most $\Sigma$.

On edits expose final proxy magnitudes at $R/(KM^6)$ unscaled and
other positions at that threshold normalized. Defer unprepared
proxies until reentry. Exposure persists while path and weight
persist. Idle proxies need only a bit until first use, whose rate
is at least $R/M^7$. Store short values, bins, births, origins and
signs as in Section~\ref{mg:48}. Update simultaneous local masks
by lookup. External addresses and real columns use sparse trees
of present identifiers with empty roots per group and level and
$O(b)$~access.

\hd{Reentry}
Order hidden proxy magnitudes separately with identifier ties.
Use unordered buckets of size at most $d=\max(8,\ceil{g/k})$
among at most $G_0=gk^{C_9}$ entries for fixed $C_9$. Index intervals
by balanced tree with nonempty flags. On overflow split by median,
saving the boundary column and tie even on withdrawals. Beyond
$8+8G_0/d$ buckets rebuild recursively to sizes at most $2d/3$.

New nontrivial buckets have size at least $d/4$. Thus a split costs
$O(d)$ after $\Omega(d)$ insertions and rebuilds require
$\Omega(G_0)$ insertions. Height is $O(b)$ since $G_0/d=k^{O(1)}$.
At reentry use synchronized single-threshold comparisons for the
first equal or larger element, scanning only its bucket and
enumerating larger nonempty buckets by flags. Pay $O(d+b)$ per
reentry and $O(b)$ per exposure. Temporary removals leave buckets~unchanged.

\hd{Two crossings}
Write $D^\circ$ for the maximum of $B_J$ and the true descending
mass-$\gamma/2$ crossing (zero if absent) in the replacement table.
Check direct stopping first by exact indicators. Retain an existing
$R$ when the same statistic on visible upper endpoints is at least
$R/M^2$. Use factor-two endpoints throughout selection, keeping
tighter ones alongside trial endpoints if needed. Without a reference
only the common key can be~visible.

Otherwise freeze and temporarily test hidden entries by the next
subsection. A block test disconnects its sum, listing retained
positions once. Individual tests disconnect just their leaves.
Mark both to prevent duplicates. Replace each changed block's old
visible statistic by the maximum including new candidates, counting
explicit positions also at individual mass and ignoring idle entries.
Use temporary lower keys $v$ equal to unscaled magnitude divided by
$C_*=2H$, including $K$ on block terms. Since $v\le x\le C_*v$,
the corresponding statistic $D_0$~satisfies
\[
 D_0\le2D^\circ,\qquad D^\circ\le\max(C_*D_0,\Sigma).
\]
At $\Sigma\le D_0$, $D_0>0$, recompute using actual candidate keys.
The new crossing statistic $D'\ge D_0$ dominates unseen keys,
so $D^\circ\le D'\le2D^\circ$. Take $R_j=B_J$ if determining,
else the actual key of a crossing representative. Thus
$R_j/2\le D^\circ\le2R_j$ and $R_j<R_{j-1}/M^2$ when applicable,
since newly tested keys were below $R_{j-1}/M^6$.
Section~\ref{ma:step} then gives $t\ge R/N^{800}$ throughout use
and $t\le N^{106}R$ at~creation.

Continue until $\Sigma<R_j/M^6$. Restore marks, testing actual
exposure individually or, in disconnected blocks, by lookup on
retained locals and bucket search in every prepared group including
idle proxies. The stopping condition covers the rest. Masks and
support stay fixed. Old endpoints coalesce to polynomially many
in $L$ distinct keys as shown below. Thus Section~\ref{mw:real}
recomputes crossings in linear temporary size plus $L^{O(1)}$.

In stage one batch tests up to the previous total size or one,
recomputing at exhaustion or empty sum. Before exceeding budget
recompute, saving the proposed descent. If still needed execute
it and end the batch. Cumulative size thus at least doubles except
at termination, giving linear total recomputation input plus one.
Batches ending without stopping have $\Sigma>D^\circ/C_*$
throughout by monotonicity. An oversized final test is checked
before execution. Thus except for at most the preceding total size
plus one, work is charged~at
\begin{equation}\label{mw:eligible}
                     x:=\Sigma/N^{10}\ge D_j:=R_j/M^7.
\end{equation}
Stage two satisfies this~directly.

\Needspace{10\baselineskip}
\subsection{Short witnesses for hidden sums}\label{mw:witness}

At each test take the largest unvisited top residual magnitude or
sentinel of Section~\ref{mw:mask} if at least $x$, even on a tested
block. For a residual test its whole block, even for a single-row
reference within a block. Outside blocks test the row alone.
For a sentinel test its block or all live blocks of its segment.
Advance the linked pointer until both stages finish since $x$
never increases. Otherwise descend to a hidden position $a$ of
magnitude $\ge\Sigma/N^3$ in block $C$. We give a set of coordinates
satisfying, for every simultaneous price $y$,
\begin{equation}\label{mw:wit}
             \sum_{j\in D(C,a)} F_x(z_j+(\nabla y)_j)\ge x,\qquad
             F_x(s)=\min\{|s|,x\},
\end{equation}
using at most $p=O(k^{s_{\max}})$ top coordinates and $K$~others.

Suppose every selected reduced length is below $x$ in magnitude.
For each selected row $f$ include its single top path or concatenated
top proxy paths. Unvisited residuals $\zeta$ give reduced single
or proxy costs at most $(K+1)x$ at physical price $p'=y|_V$.
For local top routes compare current $q$ to $q^*$ by robust fit
at $q^*$ dropping candidates. Remaining $|\xi_e|\le x$ by the
block sentinels, hence $|(\nabla(q^*-q))_f|\le k^4x$ even on
candidates. Telescoping gives
$|w_{p'}(f)-\xi_f|\le2k^4x$ and $|w_{p'}(f)|\le3k^4x$ on
noncandidates, the first bound also on~candidates.

For an explicit residual select its top and actual paths.
Cancellation rules out descent on noncandidates. Candidates have
$\xi_e>0$ and $|r_e-\xi_e|\le(K+2k^4)x$, ruling out large negative
residuals. A positive unmasked candidate lacks permission on a live
segment whose unvisited sentinel forces $\xi_e<x$. Direct copies
have zero~residual.

For local or proxy tests use a breadth-first tree in the current
leaf after dropping pending and candidate positions, of depth
$H_0=\ceil{C b R_i^*/\phi_i}$ by the residual cut bound. At a price
$p^\circ$ zeroing tree costs choose a maximizer of $|w_{p^\circ}(f)|$
on remaining support. Select its top route and those on both tree
paths to the~root.

For a proxy add the routes on both endpoint
paths and its actual second-compression path. Choices use the sign
code. Fundamental-cycle cancellation gives
$\max |w_{p^\circ}(e)|\le(2H_0+1)3k^4x$. Untruncated robust fit
bounds local residuals and reduced proxies at $p^\circ$ by $k^8x$.
The extra paths give $|\bar r_a|\le k^9x$, contradicting descent
even for idle proxies. Top count is $O(KH_0)=O(k^{s_i})$
since $B_*$ covers $b^2$.

\hd{Saturation}
Denote top, ordinary-proxy and explicit coordinates by
$\mathcal B,\mathcal V,\mathcal E$. For nondirect coordinates use
$d_a$ of~\eqref{ma:both} and~\eqref{mg:unweighted}, dominating
registrations and polynomially larger than $D_*$. Set
$P_{\rm scan}=\ceil{k^2\ell^{C_{12}}}$, starting counts at
$P_{\rm scan}p d_a$ on $\mathcal B$ and $d_a$ elsewhere. Deduct
the minimum remaining count $q$ from every witness~coordinate.

On reaching zero test inverse lists, whole incident blocks on
$\mathcal B$, individual explicit positions on $\mathcal E$ and
prepared hidden proxies individually on $\mathcal V$. Register
temporary paths too. All top choices of a local test lie in one
block and unparked candidates use explicit paths. Thus no saturated
coordinate recurs in a witness and $q>0$.

Count $P_{\rm scan}$ per inspected block, $WP_{\rm scan}$ per
segment. Saturated lists cost at~most
\[
    P_{\rm scan}\sum_{\mathcal B\ {\rm sat}}d_a+
\sum_{\mathcal V\cup\mathcal E\ {\rm sat}}d_a\le(1+K)\sum q
\]
by dividing top deductions by $p$. A block needs
$O(Kk^2\ell^{O(1)})$ for retained positions and
$O(k^{1+2\bar\alpha}\ell^{O(1)}(1+g/k+b)/g)$ for reentry besides
first exposures. This fits $P_{\rm scan}$ with $C_{12}$ fixed
large, since $K=O(\ell)$ and $1+2\bar\alpha<2$. A descent including
witness costs $O(D_*)$ paid by one exhausted count. Even one
unused proposal per trial totals $O(m)$ by small $\zeta'$~below.

For eligible descents lower $x$ to $D_j$ in~\eqref{mw:wit},
multiply by $q$ and sum. Each coordinate pays at most its starting
count times truncated loss. Use the physical price $y_{j+5}$ of
the fifth subsequent change and~\eqref{ma:both} with robust fit.
For unmasked and single-reference sets $E_j^-,E_j^1$ at change $j$,
\begin{equation}\label{mw:hist}
 \sum_j\sum_{e\in E_j^-}\frac{F_{D_j}(w_{y_{j+5}}(e))}{D_j}=O(m+1),
 \qquad
 \sum_j\sum_{e\in E_j^1}\frac{F_{D_j}(w_{y_{j+5}}(e))}{D_j}=O(M_1+1).
\end{equation}
Charge one per row on the last six changes and whenever its first
actual or logical deletion lies in the window. Each deletion
meets at most six windows and the row never reappears unmasked.
For all other incidences $R_{j+5}\le R_j/M^{10}$, so
\eqref{ma:cal} bounds the normalized loss by $N^{307}/M^3$.
These incidences contribute less than one even at the stopping
limits of Section~\ref{mc:progress}.

Explicit fit costs a constant. Fine proxies cost $O(W_i k^{f_i-b_i})$
by minimum basis and one copy each, allowing full physical loss
at every one of $O(L)$ levels even for small classes. Top proxies
cost $O(k^{-1+\bar\alpha})$ plus one copy on $E_j^1$. Star factors
are negligible even times $P_{\rm scan}p$ by~\eqref{mg:payment}
and~\eqref{mg:unweighted}. Top $|\zeta|$ entries charge input
and path losses with ordinary counts. Thus up to powers of $b$
the size for descents and top residuals is bounded~by
\begin{equation}\label{mw:searchcost}
 P_{\rm scan}p(M_1+1)+(m+1)\left(
 1+P_{\rm scan}p k^{-1+\bar\alpha}
             +L\sum_i W_i k^{f_i-b_i}\right).
\end{equation}

\hd{Sentinel deadlines}
At each stationary trial with reference $R$ test the largest negative
sentinel $-\xi_f$ against $N^{315}R$. Exceeding it implies
$w_y(f)<-N^{314}R$ by~\eqref{mw:fixed} and~\eqref{ma:cal} at
calibration. The ends remain weakly connected by $E^-$. Each weak
component is strong by homogeneous~\eqref{mw:stationary} with
$S=\varnothing$ (only mass and low-path closure are needed).

Otherwise a proper sink indicator gives nonpositive gradients with
one strictly negative, impossible at positive coefficients.
Unweighted search therefore gives a simple return of at most $n$
steps of magnitude $\le N^{307}R$, yielding a negative cycle with
original $f$ even if gone. A negative sentinel reached at $\ge D_j$
cannot persist past the first stationary trial after change $j+5$.

For a positive sentinel visited at $\ge D_j$ list selected live
candidates at or above it (first $h$ in a block, all qualifying
in a segment) by prepared comparison multiples. Deduplicate identifiers
and top batch numbers per change. At the end of change $j+5$ discard
if gone or batch ended. Otherwise~\eqref{mw:fixed} gives reduced
weight above $N^{315}R_{j+5}$ since $D_j\ge M^3R_{j+5}$.
By~\eqref{ma:cal} logical deletion has~occurred.

End the mask
and withdraw during settlement. Check batches before replacement
including expiry after $h/16$ losses. Keep deadlines even after
segment dissolution. Each candidate registration pays on at most
six changes with constant occurrences per change. Block and segment
sentinels designate at least $h-h/16$ and $a'/2$ candidates
respectively. Eligible sentinel work including deadlines totals
$O(m P_{\rm scan}(1+W/a'))$. Delayed recomputation covers the rest
up to constant factors and trial~count.

\Needspace{10\baselineskip}
\subsection{Converting actual readings to short coefficients}\label{mw:conversion}

Apply Section~\ref{ma:quant} with $q=100$ to top proxies and single
references using one fixed copy of highest stars for adjacent
differences. Highest reports and weights agree across copies and
each referenced row lies in one highest cluster. Thus intermediate
physical star terms cancel even on concatenations, requiring one
range sum. Section~\ref{mg:48} forces delivery on star or cluster
changes, preserving common centers even in temporary~paths.

Start at the stationary graph after selection before motion.
$B_J\le2R$ gives $|z_j+(\nabla y)_j|\le2UT_jR<MR$ on all graphs.
Later simultaneous extensions obey $MR$ by~\eqref{ma:cal} and
untruncated fits. For repeated heap visits at $D_j=R_j/M^{100}$,
\eqref{mg:unweighted}, its top version and unweighted explicit
fit cost $L^{O(1)}$ times unmasked loss across all~levels.

Equation~\eqref{mw:hist} holds using $100$ subsequent changes since
$D_j/R_{j+100}\ge M^{100}$ and each removal costs at most $101$
windows. Thus visits total $O(mL^{O(1)}/A^{2q_0})$. Use unscaled
top counts before rescaling for incidence and edits. Since $r_0=O(1)$
this gives error $M^{-95}R$ on walks of length $k^{O(1)}$ in
linear~work.

\hd{Fixed columns}
Cache $\zeta/R$ on grid $M^{-80}$ for
$M^{-80}R\le|\zeta|\le M^{10}R$, smaller values as zero.
Use stored multiples and single-threshold comparisons. An unchanged
reading needs $O(L)$ work at constantly many references, covered
by ordered-table costs. For explicit $f$ concatenate its current
top paths $P_f^0$ (one for single references). Then
\[
 w_f-z(P_f^0)=c_f\cdot w+\sum_\alpha\epsilon_\alpha\zeta_\alpha ,
\]
with local top residual $c_f\cdot w$, zero on singles. Add calibrated
closed walk $z(P_f^0)-z(P_f)$ and use Section~\ref{mw:predict}
with $b'=c_f\cdot w$. Direct paths have zero~residual.

At first proxy reading choose by sign code a simple signed path $F$
of length at most $H_0$ minimizing $|u|=|z_a-w(F)|$ between its
ends (empty for equal ends), over all present block rows with top
references including candidates and singles. While $z_a,P'_a$
remain~fixed,
\begin{equation}\label{mw:path}
 |u|\le H_0D_{T,i},\qquad
 D_{T,i}=\max_{e\ {\rm in\ actual\ support}} |r_e^\circ|.
\end{equation}
Indeed a current noncandidate support path this short exists by
expansion, was eligible initially and its current price differences
sum to $z_a$. The chosen $F$ need not~persist.

If $k^{330}|\bar r_a|<|u|$ by direct test, omit from maxima and use
zero signed rate with a factor-two upper estimate on $k^{-330}|u|$.
This is below $k^{-320}D_{T,i}$ and preserves maxima and nonzero
tests, including hidden local coverage by $\Sigma$. Otherwise use
first-reading~data
\[
 \bar r_a=u+\sum_{f\in F}\epsilon_f(w_f-z(P_f^0))
                 +\left(\sum_{f\in F}\epsilon_f z(P_f^0)-z(P'_a)\right),
 \qquad b'=\sum_{f\in F}\epsilon_f c_f\cdot w .
\]
Calibrate the parenthesis as a closed walk. Relative $k^{-900}$
accuracy on $u$ (zero below $M^{-60}R$) suffices for the offset
since $|u|\le k^{330}|\bar r_a|$. Use separated representatives
for $u$ and single local values, forming $b'$ directly by summing
maintained residuals and testing small cutoffs in batches.
Name by block, local top state and row or signed $F$.

Only permanent
top changes alter local coefficients, giving $O(k^2+1)$ states per
block, $mk^{O(1)}$ explicit names and $mk^{O(H_0)}$ proxy names,
polynomial since $H_0 b=o(L)$. Store touched names and frozen states
for pending settlements. Beyond~\eqref{mw:predictcost} and one-time
representatives pay $b^{O(1)}$ per explicit and $H_0 b^{O(1)}$
per proxy~query.

\hd{Arbitrary jumps}
Calibrated columns are bounded by $M^4R$ by fits,~\eqref{mw:path}
and path comparison. Intermediate deferred endings use $N^{3000}R<M^8R$
for residuals and $M^{10}R$ overall. Initially put residuals above
$M^8R$ into an infinite bin. If required $|u|$ or $|\zeta|$ exceeds
that cutoff, read retained block positions directly in batches.
Also close old assignments directly before converting finite old
upper endpoints above $N^{330}R$.

Without unmasked departure on a continuing trial,~\eqref{ma:cal}
holds on all such rows. Local and top fits dropping candidates,
\eqref{mw:path} and $B_J\le2R$ bound required residuals by
$N^{320}R$. Thus exceptions charge departures or the terminal scan.
After settlement even idle proxies satisfy $|\bar r_a|\le MR$
by the same fit and extension. Each retained birth $R'$ has
magnitude at least $R'/M^7$, so only constantly many recent births
coexist and finite ratios lie in $M^{\pm O(1)}$. Keep preceding
births during closing, also for frozen deferred versions. Synchronized
comparisons take $L^{O(1)}$ batches per trial or boundary by the
same bound on within-block~chains.

\Needspace{10\baselineskip}
\subsection{A common key for parked rows}\label{mw:parking}

Represent every accepted affine length as $d_i=1/h_i$, with
$h_i=t_i/\theta$ a direct column divided by a polynomial positive
integer. Write $V_*=\min_i h_i$ and $A=\Lambda V_*$ after the first
affine step. No row is parked before then. Here $1\le A\le N^2$.
Store a lower value $\widehat A$ on grid $N^{-c}$ for a sufficiently
large fixed $c>200$, initially one. On accepting $h$ update~by
\[
      V_*'=\min(V_*,h),\qquad
      A'=A(V_*'/V_*)+V_*'/h .
\]
Round both ratios and the result down. Both ratios lie in $[0,1]$
and one equals one. Per-step additional error is at most
$(N^2+2)N^{-c}$, hence $1\le\widehat A\le A\le\widehat A+N^{5-c}$.
The ratios are found by integer multiples and comparison, allowing
an arbitrary decrease of $V_*$.

When a parked row exists take any one and reconstruct its positive
witness $r=w_e-w(F_e)$ from the original weights, using the retained
witness or its current low path. The parked bounds give
$N^{-2}\le\Lambda r\le N^{63}$ and $N^{-4}\le r/V_*\le N^{63}$.
From $\widehat A$ and $r/V_*$ rounded down to grid $N^{-c}$ obtain a
lower $D$ with $\Lambda r-D\le N^{70-c}$. Use
\[
              r\,N^{-c-100}\ceil{N^{c+100}/D}
\]
as the common upper representative. Its relative excess is below
$N^{76-c}$. A lower representative follows using $D+N^{70-c}$ and
a floor. Treat this tiny outward interval as one more bin in
selection and budget~estimation.

If it wins, store the displayed
direct column as the reference. The factor-two selection bounds
hold by using a factor strictly below two for other finite endpoints,
for instance subdividing each bin at $3/2$. Every creation uses a
fresh original witness. The previous column $V_*$ is used only for
comparisons. Thus denominators in the step, label and reference
columns are cleared by a fixed $N^{O(1)}$, with polynomially bounded
expansions before~cancellation.

\hd{Reading parked amounts}
Keep a separate unit $V^\circ$, starting with $V_*$ and replaced
only when $V_*<V^\circ/M^2$. Read $V^\circ/V_*$ to relative
$N^{-100}$. For the fixed positive witness $r_e^p$~use
\[
            M_e=(r_e^p/V^\circ)(V^\circ/V_*) A.
\]
A retained or newly needed witness has
$r_e^p/V^\circ\in[N^{-5}/M^2,N^{64}]$ by the bounds on $M_e$ and $A$.
Before-step values use the old unit, even on a jump. For a new
witness use the new one. The separated representatives of
Section~\ref{mw:signs} supply these forms with coefficients $0,\pm1$
and $O(\ell)$ significant bits to relative precision
$G_\lambda^{-50}\theta^4$ by increasing the grid constants. Use
the first request of a block to prepare both old and new units in
the waiting-list procedure of Section~\ref{mw:defer}. Later requests
in the same settlement have no further batch~cost.

Schedule each parked row at its next group and exit thresholds. To see that these schedules use short integers, record
each factor of increase in $\Lambda$ by a dyadic exponent and
mantissa from the two $A,V_*$ states. For a factor exceeding $N^{500}$
clip it there. Such a step with parked rows expands all of them.
Otherwise multiply normalized mantissas to relative precision
$N^{-20}$, keeping the summed~exponent.

On every interval of a
retained witness the resulting growth ratio has relative error
$O(N^{-8})$. Taking a running maximum preserves the estimate by
monotonicity. Partition each mantissa interval into $1024$ equal
pieces and use the exponent and piece number as one monotone clock.
Ratios then have relative error below $1/128$. Schedule two pieces
early and allow a threshold to be processed at $31/32$ of its~value.

After processing, advance to the next threshold, deduplicating a
large jump and applying its actual group changes together. Use
$3H/2$ as the exit forecast. A step scans $O(L)$ clock indices,
with constant work per listed event besides the block operations.
Use the monotone clock also to forecast peaks. Multiply an upper
entry reading by the growth ratio from the two clock indices, enlarged
by $33/32$, and round the running maximum up to a dyadic peak.
This gives a nondecreasing upper bound within a constant factor of
the nominal~amount.

For a retained witness the exponent difference
is $O(L)$, so keeping the entry index modulo a sufficiently large
multiple of $L$ costs $O(\ell)$ bits. At the next block event restore
all these peaks by one lookup before testing cuts. Section~\ref{mg:57}
justifies the use of the older group lists until~then.

At an unexpanded step the relative increase $1+d/\Lambda\le1+\theta k^6$
gives $M_e+dg_e$ to relative $O(J^{-3/2})$ by the low path bound.
Use the release allowance of Section~\ref{app:midgraphs}. On a step
with clipping use the direct release instead. Even when no reference
is changed,~\eqref{ma:cal} and the untruncated comparisons bound
all current unmasked rates by $MR$ before the block factor. On the
low path they give $r_e^p\le4kN^{307}R$, hence $1/\Lambda\le N^{312}R$.
Consequently any trial requiring an expansion has $t\le N^{400}R$.
For larger $t$ read only $R/t$ to fixed absolute precision, with no
upper-range search in $t/R$.

\Needspace{16\baselineskip}
\section{Maintaining the clocks}\label{mw:timers}
\Needspace{10\baselineskip}
\subsection{Clocks for sparse coordinates}\label{mw:sparseclocks}

Use the accurate coordinate integrals $X_j$ and notified caches of
Section~\ref{do:maintenance}, decreasing their grid and tolerance
by fixed powers of $L$ when necessary. A class $i$ proxy $a$ keeps
one clock per occurrence $j$ on $P'_a$, whether or not it has users.
Let $T=T_a$ and $x_0$ be the integral at the last opening.
Reopen when $|X_j-x_0|$ reaches $\delta_i T$. Cache uncertainty and
the last step $O(U\gamma\theta T)$ are so small that at a genuine
report the absolute deviation lies between $\delta_i T/2$ and
$2\delta_i T$. In the analysis add to the potential of the~slots
\begin{equation}\label{mw:quadratic}
 -\frac{\eta_i b'_a}{2\delta_i T^2}(X_j-x_0)^2+
          \int_{x_0}^{X_j}\big(H^o(u)-H(u)\big)\,du .
\end{equation}
Here $H(u)$ is the sum of current signed slot derivatives on this
occurrence, including the factor $K$ from slot motion. It is affine
on the interval $|u-x_0|\le3\delta_i T$ by~\eqref{do:der}, since
$6K\delta_i T=o(\eta_i a_e/p_{\rm lo})$. The affine function at last
upload is $H^o$. Upload the current function at every reopening and
at the early synchronizations below. Between edits the true derivative
of the combined potential on this occurrence is~exactly
\[
                H^o(X_j)-
           \frac{\eta_i b'_a}{\delta_i T^2}(X_j-x_0) .
\]
Send this expression only once, with no second contribution from
the individual users. At a genuine report dropping the quadratic
gains $\Omega(\eta_i\delta_i b'_a)$. The extra curvature is a factor
$O(\eta_i/\delta_i)=O(B_*^2)=o(L)$, covered by $p_{\max}$. Use
the analogous original clocks directly on explicit rows, reversing
the cache offsets of Section~\ref{do:maintenance} to round the slots
down. After a price change use exact~integrals.

\hd{Detecting and resetting a group}
An attached ordinary slot is always
$s_{ej}^0+K\epsilon_{ej}(X_j-X_{ej}^0)$ with its own attachment
origin. Merely checking a block does not change this origin.
The occurrence header has the last available reading $\widehat X_j$.
At detection write the actual slot as
$\widehat s_{ej}+\xi_{ej}$ with
$\xi_{ej}=K\epsilon_{ej}(X_j-\widehat X_j)$, of absolute value
$O(K\delta_i T)$.

For the residual slot read the short clock below
and set $\xi=0$ apart from independent small grid errors. Keep each
normalized origin and header modulo $2^{12}K$ on a dyadic grid
of spacing at most $G_\lambda^{-20}\theta^2$, made finer if needed.
The allowed slot range makes the true signed displacement smaller
than half a period. The low bits thus recover it uniquely. Only a
real clock header needs full words for~scheduling.

The residual
clock interval below gives maximal uncertainty $O(K^2\delta_{R,i}T)$
before the last step. By~\eqref{mw:params},
$K^2p_{\rm lo}\delta_{R,i}/\eta_i=O(b^3/B_*)=o(1)$.
Thus testing at $3\eta_i a/(4p_{\rm lo})$ with
a preliminary margin $10K^2\delta_{R,i}T$ captures all deviations
in time, and a deviation report that triggers a reset has a true
deviation at least $\eta_i a/(2p_{\rm lo})$.

At a reset take $A$ the mean of cached slots rounded down on the fine
grid and use $a'=A-C_1K\delta_i T$ as the common lower reference, with
$C_1$ sufficiently large and an extra downward grid allowance below
$k^{-100}T$. Use this $a'$ in all tests even before it is known whether
the route can stay. Process earlier pending amounts~first.

With an
actual change of route, level or status use $a'$ for all slots
before the new attachment and reserve the old $O(K\delta_i T)$
error in the next interval.
A transition to initial-price explicit carries this first allowance
separately from the much smaller explicit cache errors. Close old
accounts on parking, price changes, permanent marking or~exit.

In particular when the final attachment has ordinary class $i'$
and scale $T'$, use each new header $\widehat X_j$ as origin.
Subtract $C_2 K\delta_{i'}T'$ from its slot there, choosing $C_2$
to dominate $|X_j-\widehat X_j|/(\delta_{i'}T')$. The actual
slot therefore decreases by between zero and $2C_2K\delta_{i'}T'$.
The same rule works on a reassignment without a reset, starting
each slot from its lower settled~value.

Reserve this additional
loss on the new side. The two allowances use their respective
classes even when $\delta_{i'}/\delta_i$ is large. Each fits the
preliminary deviation margin on its own side and costs
$O(\lambda V K\delta)$ in potential there. Use a preliminary
pending check before a reassignment so that a fresh attachment
alone never forces another reset. A provisional assignment uses
neither allowance a second~time.

On a genuine slot deviation with the same level, route and status
set the new slot values to $A+\xi_{ej}$. This is implemented by
using the cached readings as origins with slot values $A$ there.
The mean is preserved up to the small grid allowance. No new cost
of size $\delta_i T$ is incurred. Every slot differs from $a'$ by
$O(K\delta_i T)$. Comparing the quadratic at these slots with the
tangent bound on the reference at their mean leaves an~error
\[
        O(\lambda Vp_{\rm lo} K^2\delta_i^2)
                  =o(\lambda V\eta_i^2/(Kp_{\rm lo})) .
\]
This comparison retains the linear term even when all $\xi_{ej}$
have the same sign. By Lemma~\ref{do:reset} at least a fixed fraction
of the deviation gain remains besides the separately charged pending
cost. A later actual detachment in the same zero-time sequence pays
only once. The mean used for the physical inequality is always the
actual average, which a reset never~increases.

\hd{Early synchronization}
Charge the counter of an occurrence by the sum of the following
amounts from actual changes, separately per~side.
\begin{itemize}
\item For an attachment or withdrawal charge the side's $V$.
\item For a retained-route reset as above charge
$V_{\rm old}(\eta_i+p_{\rm lo}d/a)$ where $d$ is the newly committed
pending amount.
\item For a retained occurrence add $|\Delta Z_e|/T_e$ for a
change of membership or weight, even without a reset. Charge
this to~\eqref{mw:H} and update $V,\alpha,\mu$ before the next~trial.
\end{itemize}
Upper dyadic approximations suffice. Synchronize as soon as the counter
reaches $\eta_i\rho b_a$, before the next motion. Clear the counter
and update $H^o$ but leave the anchor and deadlines unchanged.
The choice is justified as follows. A slot derivative on the threefold
interval is $O(V/(BT))$ and its slope times $T$ is
$O(Kp_{\rm lo}V/(BT))$. At a retained-route reset,
$|a'/a-1|=O(\eta_i/p_{\rm lo})$, $T,t$ are unchanged, and the
piecewise formula for $\mathcal R$~gives
\[
       |V'-V|=O(V)(\eta_i+p_{\rm lo}d/a)
\]
apart from charged records. Both normalized deviations throughout
the interval are $O(\eta_i/p_{\rm lo})$. Thus the difference of
the two affine functions is bounded by the counter increment times
$O(1/(BT))$, without a slope factor. Between synchronizations this~gives
\[
       \sup_{|u-x_0|\le3\delta_iT}|H^o(u)-H(u)|
                       =O(\eta_i b'_a/T).
\]
It also bounds the integral jump in~\eqref{mw:quadratic} by the
increment times $O(\delta_i/B)$. Reserve the same bound again for
cancellation at synchronization, reopening, withdrawal or termination.
Repeated reports with no intervening edit have no such~loss.

All counter increments and new functions are computed from old and
new short records by lookup, obtaining a mask of due uploads. Use
$O(\ell)$ significant bits in the ordinary short arithmetic. For
example choose the grid so value and slope errors after multiplication
by $BT$ and $BT^2$ respectively are below $G_\lambda^{-4}\theta^2$.
Maintain the signed sums, including the quadratic correction, in full
words at the sparse~coordinate.

The loads~\eqref{mw:loads} imply both
the capacity bound and the $O(\eta_i)C_j$ discrepancy used at
stationarity. Relative to the actual \emph{corrected} derivative,
the remaining cache, approximation and last-upload errors are below
$\theta C_j$ using the submission rule of Section~\ref{ma:clocks}.
This last comparison controls pure as well as affine~progress.

\Needspace{10\baselineskip}
\subsection{One signed residual clock per ordinary row}\label{mw:rate}

On attachment or a genuine component change choose a birth $R_j$ of
a visible nonzero component. With none, use zero and no clock apart
from a possible error rate. Convert all visible scaled components
to this unit with outward mantissas of $q+O(b)$ bits, $q=C\ell$.
Ratios of finite live births are bounded by $M^{O(1)}$ and take
polynomial-in-$L$ work once per~pair.

If $2^d$ is the upper power
of the largest absolute component in this unit, round the signed
lower endpoints down on grid $2^{d-q}$ and sum to
$q_e=c_e2^{d-q}$ with $|c_e|=O(K2^q)$. The actual rate in units
of $T_e$ is $R_j q_e$. Use the error allowance on individual
components before cancellation, even if the sum is zero. Keep this
representation as long as the components and visibility are unchanged.
An exposure of a single proxy changes all concerned short origins
and rates on the block word through its user mask, after closing the
old formula. No other real rate need be~read.

Maintain $X_j$ by adding $d_{\rm step}R_j$ on a grid at least as
fine as $M^{-100}$. A slot adds $KT_eq_e(X_j-X_{j0})$. The cumulative
quantity $|q_e(X_j-X_{j0})|$ is bounded by a constant until a report.
In case of a crossing read the pre-step difference and add the last
increment separately. A finite pre-step amount, even for a nearly
cancelled sum, can be recovered as follows. For $q_e\ne0$ keep~only
\[
                \floor{2^{q+d}X_{j0}}\pmod{2^{2q+c_2}}
\]
for a sufficiently large constant $c_2$, using the truncated origin
with a single $O(K^2 2^{-q}T_e)$ downward allowance at attachment.
Since $|q_e|\ge2^{d-q}$ the difference
$D_e=\floor{2^{q+d}X_j}-\floor{2^{q+d}X_{j0}}$ is $O(2^{2q})$.
Its low bits determine the whole signed value. The operational origin
is exactly $2^{-q-d}(\floor{2^{q+d}X_j}-D_e)$.

Divide each long clock into a fixed number of chunks of $\chi' L$
bits. With a chunk and the short records as the address, a lookup
extracts all needed low pieces, including the two parts of any
piece crossing a chunk boundary. Join them by another lookup.
To subtract the exact old intercepts in a batch, the $D_e$ terms
are available from short data. The full
$\floor{2^{q+d}X_j}$ is the sum of the separately shifted and
truncated disjoint~chunks.

Each chunk and the short data produce
one long contribution to a sum of coefficients, accumulated in
constant words on a common power-of-two grid. This accounts for
the high bits even when many clocks are closed at once. Use
$N^{O(\chi')+o(1)}$ preprocessing with $\chi'$ small enough.
After substitution in the affine derivative, the entire ordinary
contribution is of the~form
\[
                      \sum_j R_j(A_j+B_j X_j)
\]
with a constant number of live births. At the block upper-endpoint
tuple keep this vector, absolute budgets, signs and minima of
negative signed rates with a realizing identifier. Sums and extrema
are first taken separately per birth and exponent. The upper tuple
also includes the current maximum explicit endpoint in the block.
Move the block vector as a unit between tuples. Individual explicit
objectives stay in their own~buckets.

For a minimum needed in the negative test, it suffices to keep
the negative rate of largest magnitude in each birth rounded down
in magnitude to a bin with ratio at most $5/4$. Include the indices
of these bins in the tuple, so polynomially many in $L$ tuples cover
all blocks. Use an additional fixed subdivision if needed. A test at
$3\epsilon_1t/4$ on these downward endpoints still detects every
required negative direction with the stated margin. Use the same
construction in the separate explicit~table.

At a direct stop read
the physical support of $S$ directly. The table for a common parked
overflow uses the parked-presence bit only. Thus no ordered real
structure changes on a mere short-record update. Table headers are
scanned in polynomial-in-$L$ work per trial and crossed pointers
allow constant-time~removal.

\hd{Simultaneous deadlines}
Use one deadline per block per live birth, dividing each rate by
its class threshold $\delta_{R,i}$ before taking maxima. Include
the following rates on active pairs, normalized by $T$.
\begin{enumerate}
\item The local maximum $D_{T,i}/T$ of~\eqref{mw:path} when visible.
\item The absolute value of the actual signed short rate of every
ordinary user.
\item Its nonnegative error rate multiplied by $k^{50}$, including
tiny proxy allowances even for zero signed~rate.
\end{enumerate}
Terms with separate births may be kept on their own birth clocks.
For a maximum upper power $2^dR_j$ report near $2^d\Delta X_j=1$.
Round out to spacing $2^{-d}/16$ in $X_j$. Keep in each exponent
a circular list covering the current and next twenty indices, with
cross pointers for removal. On a large jump inspect all occupied
positions and restart from the new index. This costs polynomially
many in $L$ per step for empty lists and constant work per actual
event. At a true report an unchanged rate times elapsed affine
time is $\Omega(\delta_{R,i})$. Every other block test also checks
the current short deviations and reschedules. Count no report on
a truncated interval. A proxy structural edit may always induce such
a check. Simultaneous expirations require only one check. The
uncertainty before the final step is $O(K\delta_{R,i}T)$ in the
residual motion, with pending growth at most
$O(k^{-50}\delta_{R,i}T)$ plus absolute grid errors. A detachment
uses the actual short formula to original grid accuracy. It has
no additional error of order $\delta_{R,i}T$.

\hd{Counting with a single maximum}
Let $A_i$ count proxy births, deaths, endpoint or weight changes
and actual second-compression reassignments for class $i$. Let
$J_i$ count its sparse clock reports, excluding synchronizations.
The number of actual block reports attributable to this class,
apart from separately charged expansions and the final scan, is
\begin{equation}\label{mw:reports}
 O\left(\frac{m}{k}\frac{k^{s_i}}{\delta_{R,i}}
              (L+k^2 b(w_0+\ell))
              +\frac{(A_i+K\delta_i J_i)b}{\delta_{R,i}}\right).
\end{equation}

To prove this, use the common affine time $\Lambda$ and ideal physical
price $p$. For a surviving initial-price row outside a deferred
interval, $|\Lambda w_e+(\nabla p)_e|=O(P_e)$. Its slot readings
equal the initial mean plus this quantity up to the charged offsets,
bounded by $D$, pending amounts and grid errors. A release restores
the same bound from the parked~witness.

At an earlier point inside a deferred interval that has since
closed without deletion,~\eqref{mg:earlier} permits the same bound
using the later peak. On actual support $P_e=O(T)$.
With $q$ the local price, positive residual paths compare
$p-\Lambda q$ at any two endpoints by at most $O(T)$ per hop.
Indeed nonnegative reduced length on such a residual arc bounds one
signed difference by the corresponding physical reading, and the
reverse path gives the other bound. By the diameter estimate in
Section~\ref{app:midgraphs},
\begin{equation}\label{mw:point}
 \frac{\Lambda D_{T,i}}{T}
   +\max_a\frac{|\Lambda z_a+(\nabla p)_a|}{T}
                 =O(bR_i^*/\phi_i)=O(k^{s_i}).
\end{equation}
Here and in this counting argument real logarithms and integrals
are used solely for~analysis.

Fix a block and pair $(T,i)$. Split time whenever any of its proxies
or its sparse path actually changes. Omit zero-time pieces and periods
without proxies. There are $O(A_i)$ pieces globally. On a piece put
$M_T=\max_a|\bar r_a|/T$, constant, and let $J_T$ count its sparse
clock reports. Put $u=\Lambda-\Lambda_{\rm in}$ from its start.
Set aside the last step of the piece, charging at most one block
report, and let $U'$ be the remaining duration. Using a proxy attaining
$M_T$, subtract its readings~\eqref{mw:point} at the two endpoints.
Each coordinate of its fixed sparse path moves by at most
$O(\delta_i T)$ per clock interval including partial intervals. Thus
\begin{equation}\label{mw:product}
                      M_T U'=O(k^{s_i}+\delta_i J_T).
\end{equation}
Now suppose a report comes from a user $e$ on $[v,w]$ in the
$u$ variable. The actual route and signed residual stay fixed from
the last block check. At the start of the piece and just before the
last reporting step its physical reading is $O(T)$ by the later
peak argument. The same signed route is available at both times,
even if it had no such user earlier. Subtracting along that route
and using all at most $K$ proxy paths~gives
\[
                  |r_e|w/T=O(1+K\delta_i J_T).
\]
For the last step use $|r_e|\Delta\Lambda/T=O(k^6\theta)$ on an
unexpanded row. It is immaterial whether the row remains ordinary
after that~step.

By the component precision and~\eqref{mw:path}, at least one~of
\[
    D_{T,i}/T,\qquad k^{-199}M_T,\qquad |r_e|/T
\]
times $w-v$ is $\Omega(\delta_{R,i})$. Hidden components cost
negligible absolute error over the entire history. Put
$H_T=1+K\delta_iJ_T$. Since the reporting intervals are disjoint,
the middle case gives at~most
\[
 O(k^{-199}M_T U'/\delta_{R,i})=O(H_T/\delta_{R,i})
\]
reports by~\eqref{mw:product}. The last case reduces to the
first when $|r_e|\le2D_{T,i}$. Otherwise $|r_e|/T\le2KM_T$
by the decomposition of $r_e$ into local and proxy residuals.
Thus on $v<u\le w$ we have $|r_e|/T=O(\min\{KM_T,H_T/u\})$~and
\[
 \int_0^{U'}\min\{KM_T,H_T/u\}\,du
     \le H_T(1+\ln(1+KM_TU'/H_T))=O(H_T b).
\]
Here $M_T U'/H_T=O(k^{s_i})$ by~\eqref{mw:product}.
The bound uses the same $M_T,H_T$ regardless of which user
reported. Hence these two cases and the last step cost
$O(H_T b/\delta_{R,i})$ reports per piece. Summing over
$O(A_i)$ pieces with $\sum J_T\le J_i$ gives the second term
of~\eqref{mw:reports}.

For the first case take a column $j$ covering the active pair
by~\eqref{mg:window}. During a reporting interval set
$r=D_{T,i}>0$, constant since a
change would cause another check. On the axis $x=\log\Lambda$ use
the pre-step state throughout a step. Discard the beginning until
$\Lambda r/T$ exceeds a sufficiently small multiple of $\delta_{R,i}$
and truncate above twice the upper bound in~\eqref{mw:point}.
Only the final step can cross the latter~bound.

The retained increase
is $\Omega(\delta_{R,i})$ and its derivative in $x$ is
$O(k^{s_i})$, so it occupies length
$\Omega(\delta_{R,i}/k^{s_i})$. The separated representatives
cover all possible $\log r$ in the block by $O(k^2 b)$ intervals
of length one. Thus $j-x$ on that part is in their union enlarged
by $O(w_0+\ell)$ on each~side.

Each column minus $x$ decreases at
speed one with total upward jumps $O(L)$. Its time inside this union
is at most the union length plus $O(L)$, by integrating the indicator
from $-\infty$ to its current value. Different reports of the block
have disjoint interiors. Multiply by $2k$ columns and at most $m/k^2$
blocks. This proves the first term of~\eqref{mw:reports} with no
multiplicity for neighboring~groups.

\hd{Order of settlement}
List old notifications, expansions and scheduled exits first.
Apply all old-slot checks together with the preliminary threshold
$2\eta_i a/(3p_{\rm lo})$, leaving the stated margin for reattachment.
An additional test on a proposed lower allowance or opening may
force a reset. A row outside the preliminary mask otherwise stays
inside the outer deviation threshold through the settlement. Use
the first old and last delivered routes only during a zero-time~cascade.

Test the physical exit before reset, insert any deferred
addition before changing its interval, and close departing assignments
at pre-step origins with the actual last motion. Group changes and
neighboring reattachments are masks on the block word. List separately
only true external edits, forced changes, pending removals, explicit
events and large jumps. A jump crossing at least $g$ levels costs
one listing per $g$ crossed levels. Intermediate arithmetic uses
short normalized $a,D,t$ and slot values, rounding pending losses~outwards.

On an ordinary state $D/T=O(1)$, and an overflow can use
the new scale or the explicit record. A single change of block state
updates its summaries and all affected group masks by one discrete
lookup. This makes the operation count depend on actual reports and
external edits, even if many ordinary rows reset at the same~instant.

\Needspace{12\baselineskip}
\section{Returning flows and certifying a rejection}\label{app:midflow}

Use grid $N^{-2048}\mathbb Z$ throughout, divergence positive for
net outflow. In the explicit case use Section~\ref{ma:failure}
and proceed directly to Section~\ref{mf:reject}.

\Needspace{10\baselineskip}
\subsection{Returning star imbalances}\label{mf:static}\label{mf:stars}

Write $I=E\setminus(G\cup S)$ as in Section~\ref{mw:trial}.
For sparse amounts bounded by $8d_i C$ and balanced at auxiliary
points, reverse the private levels as in Section~\ref{ma:failure}.
Exclude $S$ in the explicit stream and all proxies of blocks
meeting $S$. There are at most $8BJ_s^2\gamma$ such blocks.
Each has $O(k^2b)$ proxy names per level by the incident capacity
bound in Section~\ref{mg:44}. Thus $O(BJ_s^2\gamma k^3 L)\le A^{q_0}$
names are excluded by $B/U=A^{q_0}$, $U\gamma\le(kL_+)^{-480}$
and Section~\ref{do:choice}.

Forbidden proxies have $b'_a<1/U$ by Section~\ref{mg:46} and
explicit rows $b_e\le4J_s^4\mu_e<1/U$ by~\eqref{do:bands}.
Propagate flags from parents to children before reversal. Sections~\ref{mg:47}
and~\ref{mg:48} preserve the required eighth of either median
side even with masked and expired owners. Temporary paths use
only stars. Thus without increasing cost we return
$O(d_i b'_a/T_a)$ per proxy and at most $\alpha'_e/8$ per
explicit row by small $d_1$.

Total pairing depth is constant.
Scan each current list once, pooling the samples of a table
over all groups. The surviving half pays its small flow and
each input has constantly many current descendants, so work is
linear in sparse size and current inputs including delayed names,
plus $O(nL b^{O(1)})$ for stream~headers.

\hd{Pooling by coarse scale}\label{mf:route}
Physical stars carry $O(\rho_s\nu(v)/(UT))$ per copy. Pool at
$S_c$ as in Section~\ref{ma:failure}. Since $S_c=O(\sigma^2T)$
and there are $O(b)$ classes, the sum is
$O(b\rho_s\sigma^2\nu(v)/(US_c))$. The centers balance~separately.

Apply Lemma~\ref{ma:route} to~\eqref{mg:stars} with $\rho=\rho_s$,
excluding blocks meeting $S$ and individual $S$ rows, at most
$A^{q_0}$ records by the same count as for proxy names. Replace all
masked flows by subtree sums on the unmasked forest of their block
in this support (Section~\ref{mg:43}). The factor $1+k^2$ on load
preserves the bound $A^{-\Omega(q_0)}\alpha'_e$ since
$\mu_e/T_e=\alpha'_e$. The forest replacements take $O(m+nP)$~work.

\Needspace{10\baselineskip}
\subsection{One signed flow per block}\label{mf:blocks}

\begin{lemma}\label{mf:signed}
On a graph with $s=O(k)$ points and $p'=O(k^2)$ arcs let $c\ge0$
and $\mathbf b$ be capacities and demands on a common polynomial
grid. Suppose for every price $p$
\begin{equation}\label{mf:dual}
      -\mathbf b^\top p-\sum_e c_e|w_e+(\nabla p)_e|\le D'.
\end{equation}
Then there is a grid flow $f$ of divergence $\mathbf b$ with
$|f_e|\le c_e$ and $f^\top w\le D'$. Given the short-form signs
of Section~\ref{mw:signs} it can be found in $O(k^4)$ time, with
$2^{O(k^3\ell^{O(1)})+O(\epsilon L)}$ common preparation for any
sufficiently small fixed $\epsilon>0$. The procedure does not read $D'$.
\end{lemma}
\begin{proof}
Testing both signs of arbitrarily large cut indicators gives
$|\mathbf b(X)|\le c(\partial X)$.

With capacity $c_e$ each way,
augment grid bottlenecks between terminals attached at the demands.
Failure contradicts this inequality on the reachable cut. Subtract
opposite amounts. A minimum-cost signed grid solution exists and
admits no negative residual cycle (augment one unit). Distances from
a zero source give prices with nonnegative residual costs, hence
$f_e(w+\nabla p)_e=-c_e|(w+\nabla p)_e|$. Sum and apply~\eqref{mf:dual}.

To find it, conceptually add distinct positive powers of one
sufficiently small positive number to the costs. Nonzero signed
simple cycle signs persist and ties use the least exponent.
The zero reduced costs at a perturbed optimum form a forest.
Translate one tree towards tightness on an external edge until the
first new equality, preserving residual inequalities,
and repeat to~span.

For any proposed spanning forest, nontree
reduced signs $\sigma_e$ are known from fundamental cycles.
Set nontree flows to $-\sigma_e c_e$. Each tree flow is the
corresponding cut demand less signed nontree crossings. Its two
capacity tests have coefficients $0,\pm1$ on $(c,\mathbf b)$.
Some forest passes by construction. Any passing forest also
minimizes original cost, since at the original tree prices
every strict sign still gets the minimizing~endpoint.

After clearing denominators, put $d'=p'+s$, returning immediately
on empty input. Over all forests at most $H'=2^{O(k\log(2k))}$
tests arise by choosing at most $s$ arcs. Read signed magnitudes
from high bits with zero padding in chunks of
$a=\floor{\epsilon L/d'}\ge1$ bits. On updating a prefix vector
$x$ to $2^a x+y$, retain each test $ux$ exactly for $|ux|\le2d'$
and just its sign otherwise, permanent since
$|uy|\le d'(2^a-1)$.

Number the joint states by comparing
all $ux$ with integers in $[-2d',2d']$. Appending coordinate one,
Section~\ref{mw:signs} enumerates at most $(2(H'+1)d')^{O(d')}$
patterns in that much work. Keep integer or strict outside results.
Precompute transitions for the $O(\epsilon L+d')$ next bits,
including signs, and the first passing forest and signs in terminal
states. Unreachable cases are immaterial. Including masks and
short-form codes gives the stated preparation. The $O(d')$
rounds on $O(L)$-bit integers take $O(d')$ each. A final postorder
recovers the grid flows with polynomially bounded~sums.
\end{proof}

\hd{Replacing all proxy flows together}
Use $\widetilde\alpha_e=\alpha'_e$ except for parked rows in
$I$, where we approximate $2/(BM_e)$ to relative $k^{-10}$ on
grid $1/Q$. With $V_*$ from Section~\ref{mw:parking}, the stored
witness $\mathrm{rep}_e=M_e/\Lambda$ satisfies
$N^{-4}\le\mathrm{rep}_e/V_*\le N^{63}$ since $1\le\Lambda V_*\le N^2$.
Read this ratio to $16\ceil{\log k}+O(1)$ significant bits
by Section~\ref{mw:real}, multiply by the stored approximation to
$\Lambda V_*$ and round the resulting coefficient. This suffices
since $M_e\le2H$, $Q\alpha'_e\gg N$. Locating $O(L)$ bins and
even regenerating the paths costs $O(m(k+\ell)+L^{O(1)})$.

In a block $C$ outside $S$, let $d_a$ be all returned proxy
amounts with divergence $\mathbf b$. For $g=w+\nabla p$ the
actual-support fit and~\eqref{mw:support} give
\[
 \sum_{a\in C,\ i(a)=i}\frac{b'_a}{T_a}|z_a+(\nabla p)_a|
 \le O(\rho k^{f_i}/B)\sum_{e\in C\cap I}|g_e|
       \sum_{T:e\in E_{C,T,i}}\frac{\kappa_e}{T}
 \le O(Y_i/B_*)\sum_{e\in C\cap I}\widetilde\alpha_e|g_e|.
\]
As $|d_a|\le O(d_i b'_a/T_a)$, $d_iY_i\asymp1/B_*$ and
there are $O(b)$ classes, this bounds
$|\sum_a d_a z_a+\mathbf b^\top p|$ by
$\sum_{C\cap I}\widetilde\alpha_e|g_e|/32$.
Lemma~\ref{mf:signed} with $D'=\sum_a d_a z_a$ and capacities
$\widetilde\alpha_e/32$ on $C\cap I$ therefore replaces them
without increasing cost. Blocks meeting $S$ have no proxy amounts.
Use two endpoint additions per proxy and $O(mk^2)$ local~work.

Let $d_{\min}=\min_i d_i$ including stream 1 and assume
$T^\circ>0$, $A_I(g)\le O(T^\circ/d_{\min})$ for some $p$.
At $D=UT^\circ$ the star parts of Section~\ref{mg:43} and
\eqref{mg:payment} give, for the center extension $y$,
\[
 \sum_{j\ {\rm physical\ star}} C_jT_j
       \min(D,|z_j+(\nabla y)_j|/T_j)
 \le A^{-\Omega(q_0)}(A_I(g)+L\mu(S)D)=o(T^\circ).
\]
Indeed for each copy use $T_e=O(\sigma^2T)$ on its unmasked
physical support, paying the cap per level on $S$. The coarse
comparison already includes $\sigma^2$. No term clips since
$C_jT_j\ge1/U$. The replacements have the same small reweighted
cost by the pooled load ratio. The price terms
cancel at balanced centers and unchanged physical divergences.
Neither this price nor the bound is needed by the algorithm.
Thus for sparse $d$ balanced at auxiliary vertices we~have
\begin{equation}\label{mf:back}
\begin{gathered}
 |d_j|\le8d_{i(j)}C_j\quad\Longrightarrow\quad
 \operatorname{supp} f\subseteq I,\quad
 \operatorname{div}f=(\operatorname{div}d)|_V,\\
 |f_e|\le\widetilde\alpha_e/4,\qquad f^\top w\le d^\top z+o(T^\circ).
\end{gathered}
\end{equation}

\Needspace{10\baselineskip}
\subsection{Certifying a rejection}\label{mf:reject}

Restrict $v$ to working graphs. With individual records only,
$i=1$, $d_{\min}=d_{\mathrm m}=d_1=k^{-2}$,
$\widetilde\alpha=\alpha'=\alpha$, parked terms vanish and
\eqref{ma:back} gives~\eqref{mf:back}. Put
\[
 \widetilde C_j=Q^{-1}\ceil{Qd_{i(j)}C_j},\quad
 F'=\min_y\|z+\nabla y\|_{\widetilde C},\quad
 W^\circ=d_{\mathrm m}R_p+\sum_i d_iR_i,\quad T^\circ=F'+W^\circ .
\]
Since $C_jT_j\ge1/U$, $T_j\le2H$ and $d_{\min}\ge k^{-2}$,
$d_i C_j\le\widetilde C_j\le2d_i C_j\le C_j$ in type $i$.
At an optimizer with physical reduced costs $g^*$, the nonparked
part of $A_I(g^*)$ is at most $\sum_iR_i+F'/d_{\min}$ by path
loads. Low paths add at most $2R_p$ plus $O(k^2J^{-3})$ times
that part. Thus by Section~\ref{mw:trial}'s strict rejection
inequality and failed~halving,
\begin{equation}\label{mf:budget}
 0<A_I(g^*)\le O(T^\circ/d_{\min}),\qquad
 F'\le B_J\le O(Z_0 F_s/d_{\min})F'+W^\circ/100 .
\end{equation}
For the second bound, evaluating the working objective at $v$
gives $F'\le B_J$. Conversely the minimizer for $F'$ has working
cost at most $F'/d_{\min}$ in the original capacities. Its
physical price extends to the top graph, when present, at cost
at most $L^{-C_8}A_I(g^*)$. Thus the failed halving~gives
\[
 B_J\le 2Z_0F_s\big(F'/d_{\min}+L^{-C_8}A_I(g^*)\big),
\]
omitting the second term without blocks. With blocks
$Z_0 F_s/d_{\min}\le L^{O(1)}$, so take $C_8$ large enough that
the second contribution is at most $T^\circ/100$. This gives
\eqref{mf:budget} with coefficient $3Z_0F_s/d_{\min}$ on $F'$.

Estimate $W^\circ\le W^+\le2W^\circ$ by rounding $d_i\alpha'_e$
up to powers of two and using the common upper parked key times
$d_{\mathrm m}$ and parked mass. Sum actual absolute residuals
within each of $O(L)$ exponents before doubling, in
$O(mK+L^{O(1)})$ besides local reconstruction.

If $B_J\le W^+/8$
take $\xi=0$, so $F'\le W^\circ/4$. Otherwise
$W^\circ<8B_J$, so $0<B_J\le4Z_0 F_s F'/d_{\min}$.
Apply Lemma~\ref{ma:dual} on the working graph to
$v,Q\widetilde C,QB_J$ with $W=\roundup{4Z_0F_s/d_{\min}}$.
Indeed the input cost is at most $QB_J$ and its minimum is $QF'$.
Divide the returned circulation by $Q$ to obtain $|\xi|\le2\widetilde C$,
$\xi^\top v\ge F'/2$. In both cases use the same lemma for
$Q\widehat H,QC$ with $\epsilon=\roundup{K_c\tau}$ by the
restricted~\eqref{do:balanced}. Dividing gives $|a|\le18K_c\tau C$
with $\widehat H-a$ a circulation. The factors are $A^{O(1)}$,
polynomial in $L$ for blocks, with $1/\epsilon\le N$.

Use signed path matrix $P_w$ on $I$, concatenating paths along
$F_e$ on parked rows. Write $r^*=w-P_w z$. On parked rows
$r_e^*=w_e-w(F_e)+\sum_{f\in F_e}\epsilon_{ef}r_f$. By
\eqref{mg:parkfit}, $F_e\subseteq I$, at most $k^2$ uses per
$f$ and $\alpha'_e=O(J^{-3})\alpha'_f$ on~it,
\[
 \sum_{I\ {\rm parked}}\widetilde\alpha_e|r_e^*-M_e/\Lambda|
 \le O(J^{-1})(R_p+\sum_i R_i)=o(T^\circ).
\]
These paths add only $O(k^2J^{-3})C_j$ load. Accumulate their
coefficients on the physical rows before applying the nonparked
transpose. Thus for $H'=P_w^\top(\widetilde\alpha|_I)$ the
comparison before~\eqref{mw:stationary} gives
$|H'_j-\widehat H_j|\le O(\eta_i)C_j$. Rejection~gives
\[
 (\widehat H-a)^\top v+\sum_I\widetilde\alpha_e r_e^*
 \le O(K_c\tau B_J+\sum_i\eta_iR_i+k^{-10}R_p+k^{-30}A_0)
       +o(T^\circ)\le T^\circ/16 .
\]
Indeed $|a^\top v|\le18K_c\tau B_J$, residual derivative errors
cost $O(\eta_i R_i)$, parked rounding costs $k^{-10}R_p$, and
the reading errors leave nonpositive coefficients on $P_0$ and
$\gamma t$. Use~\eqref{mw:A0} at $g^*$,~\eqref{mf:budget},
$K_c\tau Z_0 F_s/d_{\min}\ll1$, $\eta_i/d_i=O(1/B_*)$ in ordinary
classes and sufficiently small $\eta_1/d_1$.

On nonparked $I$ set $t_e=-d_i\widetilde\alpha_e\sgn r_e$, on
parked $I$ use $-d_{\mathrm m}\widetilde\alpha_e$, elsewhere zero.
Then $d=\widehat H-a-H'-\xi/4-P_w^\top t$ balances at auxiliary
points because paths have physical ends. The bounds on $\xi,a$ and the path loads~give
\[
 |d_j|\le\big(O(\eta_i+K_c\tau)+2d_i+O(k^2J^{-3})\big)C_j
       \le8d_iC_j,
\]
with the parking term absent for individual records. Apply~\eqref{mf:back} to get $f$.
Then $F=\widetilde\alpha|_I+t+f\ge0$ is a circulation since
$H'+P_w^\top t+d=\widehat H-a-\xi/4$ is one. Pair the latter
circulation with $v$ in place of $z$. Using $w=P_w z+r^*$ on $I$
and~\eqref{mf:back} gives
\[
\begin{aligned}
 F^\top w
 &\le(\widehat H-a-\xi/4)^\top v
      +(\widetilde\alpha|_I+t)^\top r^*+o(T^\circ)\\
 &\le T^\circ/16-\xi^\top v/4-(1-k^{-10})W^\circ+o(T^\circ)<0 .
\end{aligned}
\]
Indeed either $F'\le W^\circ/4$ with $W^\circ>0$, or the
circulation pays at least $F'/8$. This argument needs no
comparison of weighted total costs. Lemma~\ref{ma:dual} after
division uses denominator at most $N^{352}$, leaving room for
all dyadic factors and grid splits within $N^{2048}$.

\Needspace{10\baselineskip}
\subsection{Extracting a simple cycle}\label{mf:cycle}
Use Section~\ref{ma:failure}'s circulation rounding directly for
individual records, costing $O((m+n)L)$. With blocks first clear
denominators. On the positive support of each original rectangle,
find undirected cycles by depth first search. Traverse each with
nonpositive signed weight and add the minimum opposing amount with
traversal~signs.

The bipartite orientation ensures opposing edges
and constant total amount. This preserves divergence, never raises
cost and removes a positive edge. After $O(k^4)$ work per block
at most $2k-1$ edges remain there. Rounding takes $O(L)$ scans
of this support and the initial remainder. Total work is
$O(mk^2+(m/k+n^{3/2})L)=O(mL/k)$ since $k^3\le L$ and $c_*$
is small. Return the simple negative cycle and its recorded access~path.

\Needspace{12\baselineskip}
\section{Recovery and the cost of wide blocks}\label{app:midcounts}

With blocks use one oracle on all streams including the top
reference, identifying only physical vertices. On delivered
states test gradients, negative sentinels, direct stopping and
the reference in that order. Retry a rejection before changing
the trial. A committed halving moves no clock but uses expansions
and early omissions after a reference change. Without a halving
use Section~\ref{app:midflow} on the frozen state. On acceptance
test negatives before moving. Settle old readings and omissions
before ordinary exits, then marks and prices before assignments.
Process only queued blocks. Permission changes alone do not
resubmit a~triple.

\Needspace{10\baselineskip}
\subsection{The recovery graph}\label{mc:graph}
Keep ordinary exits and the final $I$. Order omissions including
logical removals before simultaneous exits. Logically omitted rows
remain masked until withdrawal and never enter later witnessing
sets. Thus by Section~\ref{mw:trial} all omissions are implied by
their $I$, their ends remain mutually reachable while present and
the trial price makes all final $I$ costs zero as in Lemma~\ref{ma:exits}.
No logical dates need be~found.

For a kept row through exit put $z_e=\Lambda w_e+(\nabla p)_e$
for the accumulated ideal motion. With $a_0=G_\lambda^4$ we~have
\begin{equation}\label{mc:lower}
 z_e\ge s_e-a_0-N^{-10},\qquad |z_e|\le L^{O(1)}s_e+2N^4H .
\end{equation}
Indeed the deferred amount is positive and at most $2N^4H$ on a
kept row. After payment its error enters pending losses. All cache
and rate allowances are downward up to absolute grid error. Use
$s_e=(1-2J^{-3/2})M_e$ during parking and the low path bound at
release. The wall proof below gives $t/a\le2G_\lambda$.

At initial price $D/a$ is polynomial in $L$ since openings add
$256T$, other reservations cost $O(a)$ per reset, earlier means
are $O(t)$ and there are at most $G_\lambda^2$ operations.
Carry previous offsets through at most three prices using the
same peak ratio and exact coordinate reads after the first.
Thus $z_e\ge-2a_0$ and at least $4H/5$ at ordinary exit including
the parked forecast margin. Before the last movement the upper
bound is $L^{O(1)}H+2N^4H$, and the last retained increment
is $O(H_+)$ by the trial and kept-payment bound, counting deferral
once. Lemma~\ref{ma:exits} applies.

\Needspace{10\baselineskip}
\subsection{Historical readings on the recovery forest}\label{mc:history}
Only the final forest and at most two queries per edge are needed.
Use a nonparked row's actual signed path even under masking.
For a parked edge choose any simple undirected path of unmasked
nonparked initial-price rows within the block by Section~\ref{mg:45}
and concatenate their assignments. Peak changes alone do not
affect this~identity.

Timestamp by completed movements. Preserve columns and path
identities on replacement. Append each write of path data,
including external proxy pointers, to a doubling array per
address in constant amortized work. Binary search for the last
version before the next motion discards provisional values.
Keep Section~\ref{dc:motion}'s histories, preserving the integral
just before first use and immediately after last motion before~disconnecting.

At stopped clocks combine, per touched block, masks
of initial-price entries and departures, route or residual changes,
parking, masking, price changes and exits. Group lookups and the
inverse masks of actual users give these with constant extra work
per word or event. Append times only for delivered changes, excluding
forecasts, slot-only changes and idle proxies. Individual rows
have separate~lists.

By the price counter of Section~\ref{mc:progress} and parking
bound each block list has length
$O(k^2(G_\lambda^2+1+L/w_0+k^2))$. Read versions only in the
at most $n-1$ blocks meeting the forest. One search per parked
forest edge per interval suffices since the available graph is
fixed. Including historical reads this costs $nL^{O(1)}$ as
$k,G_\lambda,P_{\rm path}$ are polynomial in $L$ with~blocks.

Outside blocks at most $G_\lambda^2+1$ initial intervals per
forest edge cost $nG_\lambda^2 KP_{\rm path}L^{O(1)}=O(nP)$.
After a price increase use the individual list, charging
$KP_{\rm path}L^{O(1)}$ per interval to the raised-price counts
of Sections~\ref{ma:basecost} and~\ref{mc:progress}.

For a fixed path $P$ put $r=w_e-z(P)$, $d_j=0$ on pure steps.
Telescoping prices gives the ideal~increment
\[
 \sum_{a\in P}\epsilon_{ea}\Delta X_a+r\sum_j d_j
\]
counting occurrences. Two reads per occurrence incur at most
$Q^{-3/2}$ error per step by Section~\ref{ma:clocks}.
Even with deferral $d_j|r|=O(H_+)$, since the kept row's
increment is $O(H_+)$ and each of at most $2kK$ coordinates
contributes at most $UT_a d_j B_J\le2HU\gamma\theta$.

In a binary interval tree of affine steps store $Q'h_j$ for
$h_j=1/d_j$ using Section~\ref{mc:closure}'s multiplier. Combine
$V=\min h_j$, $s=\sum V/h_j$ by scaling each child sum by
parent over child minimum. The residual contribution is $(r/V)s$,
zero for an empty range. With $V_*,s_*$ for the whole prefix
multiply accumulated $z_e$ by $(V_*/T)/s_*$ to get
$z_e/(\Lambda T)$. Round ratios by integer multiples and sums
to grid $Q^{-3}$, clipping $s_*$ below at~one.

The tree factors
are at most one, $s\le N^2$, $|r/V|=O(H_+)$ by the minimizing
step, $V_*/T\le2N^4/H$ by~\eqref{ma:exitprice}. Thus a range
sum loses $O(N^4Q^{-3})$ over $O(N^2)$ nodes. Across at most
$N^2$ nonempty intervals including final division with $|z_e|=O(H_+)$,
normalized error is
$O(N^6H_+Q^{-3}+kK N^4 Q^{-3/2})<1/(4K_f^2)$.
All numerator bounds are polynomial. Nodes cost $O(L)$ and
range queries $O(L^2)$. Round to the nearest multiple of
$1/K_f^2$ for Lemma~\ref{lem:history}, using zero on final zero~components.

\Needspace{10\baselineskip}
\subsection{Closures with a common denominator}\label{mc:closure}
In the explicit case multiply each column by $\Delta$ in $O(L)$
additions, scan for thresholds and incoming minima and use binary
heaps for closures, retaining parents on ties. The band counts
below give $O((m+nP)L+L t_{\rm mov})$. Blocks need the following
faster comparison. Write $R=2^{D_{\rm in}}$ and $R'$ for the band~parameter.

\begin{lemma}\label{mc:rect}
Consider a sequence of simple directed graphs with a total of
$O(n)$ vertices and $m'$ edges. Each edge has an unscaled real column
$x_{ij}$. For a positive integer $\Delta=N^{O(1)}$ and scaled vertex
offsets $\widehat f_i,\widehat g_j$ the following tasks, one per
graph, cost in~total
\[
 O\big(m'k\ell+(m'+n^2/R)Lb/k+n2^{O(k(D_{\rm in}+\ell))}L^{O(1)}\big).
\]
They are the exact multisource shortest-path closure with arbitrary
scaled initial labels and a realizing forest when lengths
$\Delta x_{ij}+\widehat f_i+\widehat g_j$ are nonnegative, the
edgewise threshold test on these lengths, and incoming minima with
witnesses when arcs point from earlier to later groups and a tail
offset becomes known only after its group is~processed.
\end{lemma}

\begin{proof}
On a graph of size $s$ by vertices group columns in widths $B'=k^2R$
and rows in widths $C'=k^2(B')^k$. In each column group divide the
neighbors of each row in order into segments of $k$, handling a short
last segment directly. In a pair of wide groups classify the complete
segments by their ordered column lists and place every $k$ of a kind
in a complete rectangle. The rows are distinct by simplicity. Handle
the incomplete last bundle of each type directly. At~most
\[
        sk\ceil{s/B'}+k^2(B')^k\ceil{s/B'}\ceil{s/C'}
           = O(s^2/(kR))+s2^{O(k(D_{\rm in}+\ell))}
\]
arcs are direct. Stable counting sorts and direct addressing by
column lists, clearing touched cells only, perform this construction
in linear time plus the stated indexing term. The list fits in a
word by the width~choice.

For a fixed pair of rows store the unscaled differences
$x_{ij}-x_{i'j}$ in common columns of their rectangles. Do the
analogous operation for column pairs. There are $O(m'k)$ positions
with cross pointers and $O(n(B'+C'))$ tables since pairs belong to
one wide group. Split each table at its median recursively for $6\ell$
levels, separating equality as a single class each time. A median
costs linear comparisons by sorting fives, recursively selecting the
median of their medians and recursing into at most seven tenths plus
a constant of the entries. The two recursive sizes sum to at most
nine tenths plus a constant. Total preparation costs $O(m'k\ell)$.

When both row offsets $r_i,r_{i'}$ are known and fixed, search once
for $r_{i'}-r_i$ against the scaled differences. Only the medians
on one path need actual multiplication by $\Delta$, costing $O(L)$
each. Multiply the remaining undecided open interval directly.
It contains at most $2^{-6\ell}$ of the table, so total additional
work is $O(m'kL2^{-6\ell})$ besides the indexing term. Propagate
results to all positions by a linear pass. The column-pair version
uses the fixed $\widehat g_j$'s. Break ties deterministically.

For threshold tests, column pairs give the order in each row of a
rectangle. Binary search with at most $1+\log k$ true multiplications
there. For grouped minima, all relevant rows are activated when a
column requests an incoming value. Identify its best row in each
rectangle by the pair comparisons and scale only the~winner.

For the closure, heap only finite tentative labels, retaining
infinity for any vertex left when the heap empties.
When vertex $i$ is settled, close column $i$, then activate row $i$
with $r_i$ its settled label plus $\widehat f_i$. Relax direct edges.
Within each rectangle keep activated rows in groups of distinct
power-of-two sizes, merging equal~sizes.

On creating a group choose
the minimizing row for each open column by row-pair comparisons,
then link the columns owned by each row in their known order. The
first open column of each nonempty list receives an actual proposal,
with its tail and edge identifier, requiring one multiplication.

On column closure remove its entries by pointers, proposing the new
first entry if needed. Retain earlier valid proposals through a merge.
Every tentative value thus has a realized path and the minimum
remaining candidate in each group has been proposed to an open
column. Consequently the heap minimum agrees with full relaxation,
which proves correctness by nonnegativity. Use strict improvements
so a predecessor always settles~first.

A row participates in at most $1+\log k$ group constructions. Forming
a group of size $a$ uses $O(ak)$ discrete work to choose owners and
form lists by the row orders. Closing one column acts on $O(b)$
groups. Thus each rectangle needs $O(k^2 b)$ discrete work and
$O(kb)$ proposals and heap changes. The order of columns in every
row can be obtained from the pair records by sorting in $O(kb)$
comparisons. The claimed cost follows including the $O(L)$ work
per actual proposal or direct edge. Only original columns and their
differences undergo the multiplication. Every tentative value extends
one settled path or initial value, preserving polynomial~expansion.
\end{proof}

\hd{Application to bands}
In Section~\ref{do:win} use $\Delta=K_f^2Q'$ with $Q'$ a fixed
power of $N$ clearing inverse steps and labels. Prepare $Q'V_*$
and scaled ordinary labels per step~and
\[
    \Delta T,\Delta R',\Delta h,\Delta u,\Delta R'/N,\Delta R'/N^2
\]
per band, at most $t_{\rm mov}$ since positive top labels have
distinct prefix minima. Binary search bands on the reverse exit
list starting with zeros. Scan increasing contraction thresholds
$h$, relabeling smaller sides on merges, saving quotient endpoints
and merger-tree leaf intervals for decreasing~order.

Keep $x=w+\nabla P$ unscaled. By Section~\ref{do:win}'s internal
joins quotient loops satisfy $x+u\ge0$ and upper-band loops fail
the small-slack test. Keep minimum $x$ per ordered pair with
witness by counting sorts. This preserves selected directions,
and a nonminimum selected upper-band edge inside a selected strong
component lifts with its return to the same forbidden cycle.
The retained forest spans each incident component. Since each
arc appears at most twice, at most $4n$ quotient vertices are
incident to nonloops over all bands. Isolated blocks retain labels,
so interval-tree costs total $O(nL)$.

Integrate history for $\Delta z$ on the forest by
Lemma~\ref{lem:history}. Use Lemma~\ref{sr:prefix} in common units
with $O(nL)$ total sorting and assignments. Use explicit scans or
Lemma~\ref{mc:rect} at offsets $\Delta b'_i,-\Delta b'_j$ and
threshold $\Delta R'/N$. Component order and shifts in multiples
of $\Delta R'/N^2$ give Lemma~\ref{lem:bands}'s permanent~margins.

Multiply $P$ only in assigning final vertices. In original condensation
order compute each shift $\widehat b_C$ as the minimum of zero and
incoming values using offsets $\widehat p_i+\widehat b_{C(i)},-\widehat p_j$
for scaled internal prices $\widehat p$. Close from the source at the
global feasible price and sum original weights on the realizing tree.
Besides sparse history and indexing $O(n^{3/2})$ by small $c_{\rm w}$,
recovery with blocks~costs
\begin{equation}\label{mc:finalwork}
           O\big(mk\ell+(m+n^2/R)Lb/k+L t_{\rm mov}+nL\big).
\end{equation}

\Needspace{10\baselineskip}
\subsection{Bounding the total progress on every prefix}\label{mc:progress}

The remaining estimates concern blocks. The corresponding counts
for individual records are in Sections~\ref{do:progress}
and~\ref{ma:basecost}.

Use the prices of Section~\ref{do:outer}. Count actual initial-price
attachments, detachments, resets and mask openings and endings toward
the limit $G_\lambda^2$ per row, where $G_\lambda=2^{C_\lambda r_0\ell}$.
At this limit use price $G_\lambda/B$. A permanent mark takes
precedence and uses $8/U$. A change of price ends the old interval,
clears the initial penalty and records, and starts with $t=T$.
Let $h_0,h_1$ count permanent and intermediate increases. Put
\[
 R_*=(m+nP)/B,\qquad R_\lambda=m/B+8h_0/U+h_1G_\lambda/B,\qquad
 M_\lambda=BR_\lambda L .
\]
We retain the convention $x\preceq y$ of Section~\ref{app:midparams}.
In this subsection write $\varepsilon_*$ for an arbitrarily small
fixed positive constant. Choose the width and input cutoffs so that
each absorption below holds with this constant.
All estimates here apply to a partially completed settlement. Temporarily
stop short of $N^2$ actual movements or $N^{20}$ structural changes
and completed~states.

In units multiplied by $B$ let $\mathcal J$ be the sum of credited
positive gains, including the retained step gains, genuine resets,
changes of scale, class crossing gains, proxy reports and the reserved
part of the step and deferred-payment gains. Use disjoint fixed
fractions when two estimates share a gain. Let $\mathcal C$ include
all losses and reservations for pending penalties and uncancelled
integrals in~\eqref{mw:quadratic}. Count each reservation and its
eventual use only once. Set
\[
                    Z=1+M_\lambda+\mathcal J+\mathcal C .
\]
Thus $Z\ge mL$ without assuming any upper bound on $Z$. At termination
freeze final potentials, charging outstanding corrections at their
reserved bounds. A parked row uses potential $2\ln M_e/B$. At entry
$M_e\ge(1-o(1))a$ by the witness inequality, $P_e\le Ca$ and
$P_e\ge J^6\tau_e$.

At a normal release the new lower mean is within
a fixed factor of the former peak from below. Therefore switching
between the parked potential and the initial reference, even with
a new peak, costs $O(\rho/B)$ per switch. Its increments on ordinary
unexpanded steps are $2\ln(1+d/\Lambda)/B$, which give the nominal
derivative used in Section~\ref{mw:trial} with the stated curvature.
Pure steps leave the parked amount fixed until a~release.

\hd{Openings and switches}
The exceptional positions in Section~\ref{sec:masscuts} number
$\preceq mL k^{-\bar\alpha+16\omega}$. The grouped support
deletions, partition remainder and repeated
openings after parking add a count $E_{\rm extra}$~satisfying
\[
 E_{\rm extra}\preceq mL\left(g/w_0+\ell/w_0+1/g+k^{-4}\right)
            +O(m k^{5/2}\ell^{O(1)})+O(n^{3/2}L^{O(1)}).
\]
Here and below a bound preceded by $\preceq$ allows the stated powers
of $b$ alone. To see the separate grouped costs, each peak crosses
$O(1+L/g)$ groups. Complete the groups passed during parking, with
at most $O(g)$ extra positions at the end, and allow $O(\ell)$ levels
on which an opening at the same scale can recur after a restart.
Only $O(1+L/w_0)$ ordinary parking intervals occur per row.
The additional $O(k^2)$ interruptions per row contribute
$O(mk^2(g+\ell))$ to the one-time term. Use the block
remainder bound of Section~\ref{app:midgraphs}
for the $k^{-4}$ and indexing terms. Rows outside the complete
blocks use the same opening rule at each eligible~level.

There are $A_c=O(m)$ top candidate intervals. Applying
\eqref{mg:candidates} gives
\[
 O\left(mk(w_0+g)+mLh/k\right)
\]
distinct level visits, besides repeated levels after parking as
above. At each such level open only if the row would
otherwise be ordinary. Losing candidacy ends the old mask but does
not by itself end the explicit assignment. A lost ordinary route or
new candidacy may force a reset before charging the opening. Thus
the $256T$ increment in Section~\ref{mw:rows} occurs at most once
per such position and nonparked~interval.

Multiplying all these counts by $\rho$ gives at most $\varepsilon_*mL$.
Indeed, ignoring fixed powers of $b$, the leading coefficient is
bounded~by
\[
 \rho\left(k^{-\bar\alpha+16\omega}+g/w_0+
             \ell/w_0+1/g+k^{-4}+h/k\right)
                         =O(B_*^{-1}).
\]
The one-time bound uses $k^{5/2}\ell^{O(1)}\rho=o(L)$ since
$k^3\le L$ and $\rho\le k^{7/18}$. This covers all openings and parking costs,
including forced expanded releases. The extra scale records of
\eqref{mw:H} similarly cost at most $\varepsilon_*mL$.

\hd{Operations with and without a real detachment}
Let $F$ count resets forced by pending losses only and $W_1$ the
explicit edits on both sides, including masks. A genuine explicit
reset on the mild branch at initial price pays
$\Omega(\rho/(Kp_{\rm lo}))$ in the units of $Z$ because $V\ge\rho/2$.
On the steep branch $V/p_*\ge G_\lambda/(16L)$, and at a raised
price $B\lambda\ge G_\lambda$. Thus the count of genuine explicit
resets is $\preceq Z/\rho$.

If a deviation ended a mask, it occurred
on a sparse slot and survives the positive residual payment. If only
the payment causes a deviation, the original reason for ending was
already charged. Each nonfinal explicit period ends at a reset,
an exit, a price change or parking. Each switch into the explicit
stream can therefore be paired with such an end or the last period
of its row. The explicit compression charges actual reassignments
to submissions, and the permission lists charge changes to these
and the candidate registrations. Consequently
\begin{equation}\label{mc:explicit}
                        W_1\preceq Z/\rho+F .
\end{equation}

Let $M_i$ count actual ordinary attachments and withdrawals in class
$i$, charging the old and new sides separately across classes. The
capacity-weighted proxy edits in class $i$ are
$\preceq mL k^{f_i-E_i}$. Sum the per-graph bound over the
$O(k^{2-E_i})$ initial mass per block and level, including the
additive vertex~terms.

In adaptive classes the capacity increases enter
the changed-mass estimate once via~\eqref{eq:lightports}. Routing
groups still count actual ports. Then apply the weighted changes bound of the second
compression, with its negligible star term. Each proxy change moves
at most its basis in users. A transfer within a fine level also
charges the affected initial positions, each entering and leaving
this class at most once. We~obtain
\begin{equation}\label{mc:attach}
 M_i\preceq mL k^{f_i-E_i}+Z k^{-\xi_i}
            + W_1+F+mk^2+m(1+L/w_0).
\end{equation}
For the second term, the root uses the constant gain per scale change.
For a nonroot class an ordinary departure by scale change
has the old level in $\mathcal I_e$. An ordinary arrival by scale
change is either the first use of the position, charged to initial
positions, or has that level already in the previous sample.
Indeed the pair belongs at each use and membership is an~interval.

Each crossing thus pays at least $Q_i$ in the units of $Z$,
used at most once per side per class. This proves the saving also
when $f_i<\xi_i$.
The last terms include interruptions, parking, actual price changes
and candidate registrations. A retained-route reset is excluded.
A zero-time cascade counts the two delivered~ends.

On a fixed-mean interval the pending threshold costs
$\Omega(1/p_{\rm lo})$ normalized by that mean, even with the
half-threshold test. A genuine detachment reserves $O(K\delta_i)$
on its side. A retained-route reset has only a short-grid error,
and a mere report or synchronization none. The number of genuine
ordinary resets of class $i$ is $\preceq Z/\eta_i^2$ by the strict
slot-deviation gain. Hence all short-grid errors can be made
$\preceq k^{-1}(Z+F)$ by fixing their polynomial precision.
Use~\eqref{mw:penalty} for motion and payments. Together with
\eqref{mc:explicit} and~\eqref{mc:attach} this~gives
\[
 \begin{split}
 M_i&\preceq Z k^{f_i-\xi_i}+F,\\
 F&\preceq\sum_i\delta_i M_i+k^{-1}(Z+F).
 \end{split}
\]
Here $\xi_i\le E_i$, $\rho^{-1}\le O(k^{f_i-\xi_i})$,
$k^3\le L$ and $1/w_0\le O(1/\rho)$ account for the smaller terms.
Because $v_i\ge37\omega$, $\delta_i\le O(B_*^{-41})$ and
$\delta_i k^{f_i-\xi_i}\asymp k^{-\bar\alpha+13\omega}$,
absorption~yields
\begin{equation}\label{mc:forced}
       F\preceq k^{-\bar\alpha}B_*^{13} Z,\qquad
       M_i\preceq Z k^{f_i-\xi_i},\qquad W_1\preceq Z/\rho .
\end{equation}
For the second conclusion use
$f_i-\xi_i\ge-\bar\alpha+54\omega$ from~\eqref{mw:powers}.

\hd{Variation and losses}
Let $W_{V,i}$ sum the increments to the early synchronization
counters of class $i$. Genuine detachments contribute
$\preceq\rho M_i$. For other genuine resets,
$\sum\eta_i V\preceq Z/\eta_i$ by the slot-deviation gain.
The term $\sum Vd/a$ is covered by actual detachment reservations,
\eqref{mw:penalty} and the short-grid bound. A carried allowance
from a different class adds in total at most
$\preceq\rho\sum_i\delta_iM_i\le\varepsilon_* Z$, including the first attachment
to the explicit stream. With~\eqref{mw:H} we~obtain
\[
 W_{V,i}\preceq\rho M_i+H_{\rm rec}+Z/\eta_i\preceq Z/\eta_i,
 \qquad
 \sum_i\delta_i(W_{V,i}+\rho M_i)\preceq Z/B_*^2 .
\]
This last sum pays for the synchronization corrections and ordinary
detachment losses including their later commitment. The estimate
uses $\rho k^{f_i-\xi_i}\le O(1/\eta_i)$ and
$\delta_i/\eta_i\asymp B_*^{-2}$.

Let $W_b$ count the explicit edits weighted by their submitted
$b_e$, including both sides. On genuine resets
$\sum B\lambda V_{\rm old}\preceq L Z$ in the explicit stream.
The ratio bound of Section~\ref{mw:rows} applies at the new end,
with extra openings, record changes and price increases counted~separately.

At a pending-only forced reset, the explicit cache
errors below $G_\lambda^{-8}$ per edit cannot reach half the
threshold in $G_\lambda^2$ operations. A carried ordinary allowance
was already charged and is smaller than half this threshold.
Thus forced explicit weights are covered by~\eqref{mw:penalty}.
Using the weighted second-compression estimate, and counting a
segment reselection by its fixed submitted mass, gives
\[
          BW_b\le L^{O(1)} Z .
\]
Even if a persistent high-mass position is registered anew at every
top batch in its block, the factor is only $O(k^2)$ here. Consequently
the explicit cache loss is $O(G_\lambda^{-8}BW_b)=o(Z)$ in these
units. The number of true operations involving a steep or raised
side is $O(L^{O(1)}Z/G_\lambda)$. This includes actual high-precision
interval endings. Fix their work exponent before choosing $C_\lambda$.
Each can afford a direct $O(L)$ read and the required exact sparse
integrals. No high-precision reading is made on a permission~probe.

\hd{Closing the induction}
Before installing a possibly out-of-range new record, include only
its old side and its reference value at the proposed mean $a'$.
All losses above use previous installations, the current lower
allowance and previously established openings. In particular no
weighted submission bound assumes the legality of the new record.
When several changes coincide, check proposed records successively,
leaving the other old potentials in place. The slot reset gain is
used before applying a new penalty. All final frozen values are at
most $2\lambda(\ln H_++O(1))$, the clock quadratics are nonpositive
and uncancelled integrals are reserved. Thus
\[
              \mathcal C\le O(M_\lambda)+Z/16,\qquad
              \mathcal J\le O(M_\lambda)+2\mathcal C .
\]
The first bound includes opening, record, payment, synchronization
and all grid costs. For the terms proportional to $Z$, the factors
$k^{-39}$, $k^{-1}$ and $B_*^{-2}$ absorb all the indicated powers
of $b$, and the cache loss tends to zero relative to $Z$.
Choose $\varepsilon_*$ small enough that their combined coefficient
is at most $1/16$. The second sums the lower bounds for actual
gains and uses the upper bound on total potential. It follows first
that $Z=O(M_\lambda)$, independently of a sharp price~bound.

Retaining the candidate's gap in this comparison~gives
\[
 B\lambda\big(2(\ln H+O(1))-F(a')\big)\le O(M_\lambda).
\]
The old bounds and last-step negative displacement give $a'\ge a/2$
before a change of level and $t/a'\le4G_\lambda$. A fresh ordinary
peak instead has ratio at most one and a release has bounded ratio.
The derivative estimate for the candidate therefore applies.
Integrating on $[a',a'(1+1/(4p_*))]$ lower bounds the gap by
$B\lambda V'/(8p_*)$. As $R_\lambda\le3m$ even before~absorption,
\[
                    V'=O(BR_\lambda L^2)<N^{3/4}.
\]
Since $W(2G_\lambda)=N$, this implies $t/a'\le2G_\lambda$.
The peak $t$ restored on a release includes all previous initial-price
means up to the scale factor, so successive releases do not multiply
the allowed drop. By the at most three price periods the historical
mean ratio is bounded by $(4J_s^2 G_\lambda)^3$. Hence a proposed
mean before exit stays above
$G_\lambda^4/(4J_s^2G_\lambda)^3>2J_s^2$.

At a new price the reset
with $t=T$ and cleared penalties has positive reference by this
bound. It preserves the gains. This proves the range conditions and
justifies the new submission. New scale records are charged by
\eqref{mw:H} after this check and increase an ordinary derivative
by $o(\rho)$.

Finally, the total number of ordinary operations, including
retained-route resets, and of explicit operations and mask changes
is at most $L^{O(1)} Z$ by~\eqref{mc:forced} and the strict reset
gains. Every intermediate increase consumes $G_\lambda^2$ operations.
Permanent markings number $O(UR_*)$. Hence
\[
 R_\lambda\le O(R_*)+\frac{L^{O(1)} Z}{BG_\lambda}
        \le O(R_*)+o(R_\lambda),\qquad
                 R_\lambda=O(R_*),\qquad Z=O(mL).
\]
All fixed logarithmic powers in this absorption precede the choice
of $C_\lambda$. This proves the prefix estimates even if the proposed
state is the first one at a temporary stopping~limit.

\Needspace{.79\textheight}
\subsection{Work on the sparse graphs}\label{mc:sparse}
Fix $q_0$ large after recursive work exponents, then $1/c_a,c_*$
successively small as in Section~\ref{app:midparams}. In particular
$nP\le m$ and $P\gg A^{q_0}$.
Here $r_0=O(1)$ so $P_{\rm path},K_cF_sZ_0\le L^{O(1)}$.
Gain and path loads~give
\[
 t_{\rm mov}=O(Z k^{12}/(B\tau\gamma\theta))=O(UR_*L^{O(1)}),
 \qquad V_{\rm mov}=O(\gamma\theta t_{\rm mov})=O(R_*L^{O(1)}).
\]
Sections~\ref{mg:43} and~\ref{mg:46} on actual submissions including
reference copies of total mass $O(R_*L^{O(1)})$ give
$T_J=O(UR_*L^{O(1)})$ and created $C_aT_a$ totaling $O(R_*L^{O(1)})$.
Take $S_0=\ceil{AUR_*}+4\le N$. Since scales are at least one
and $R_*L^{O(1)}<N^5$, capacities times $Q$ total at most
$N^{101}$ for both calls to Lemma~\ref{ma:dual}.

In Section~\ref{ma:basecost}'s variation argument charge explicit
replacements on both sides. Occurrence reopening costs $O(b'_a/T)$
per coefficient, paid by structural mass or $\Omega(\eta_i\delta_i b'_a)$
report gain after scaling by $T$ and polynomial factors in $L$.
Early synchronization costs $O(1/(BT))$ times its counter.
Thus scaled variation costs $R_*L^{O(1)}$. Between edits summed
absolute slopes are $O((Kp_{\max}+\max_i\eta_i/\delta_i)C_a/T_a)$
by~\eqref{mw:loads}. Use $C_aT_a\ge1/U$, normalized variation
$\theta/4$ per coefficient-only upload and $\xi=1/(UJ_r)$,
enlarging $J_r=G_\lambda^{10}/\theta$ by a fixed power of $L$.
Thus
\[
    H_J+O(1+P_{\rm path}V_{\rm mov}/\xi)=O(UR_*L^{O(1)}).
\]
Section~\ref{dc:cost}, replay, calibration and retries take
$UR_* A^{O(1)}$ with exponent fixed before $q_0$, absorbing later
logarithmic factors into another $A$. Since $UR_*=(m+nP)/A^{q_0}$
this is $O(m/n^\epsilon)$ including $L^{O(1)}$ and one $D_*$
descent per trial by small $\zeta'$. Section~\ref{mw:defer}'s
boundaries with synchronized comparisons~cost
\[
 (n+m/A^{q_0}+1+mL^{O(1)}(1/J_*+1/W))L^{O(1)}
       =O(m/n^{\epsilon'})
\]
for possibly smaller $\epsilon'>0$. These prefix bounds include
the current batch and one final assignment within $N^2,N^{20}$.
Every internal list advances by an operation, paid event or final
lookup, excluding infinite zero-time~processing.

\Needspace{.79\textheight}
\subsection{Six costs for each class}\label{mc:six}
Write saving $s$ for a bound $\preceq mL k^{-s}$. With
$\Delta_i=E_i+b_i-f_i$, Section~\ref{mg:46}'s weighted edits and
minimum basis give $A_i\preceq mL k^{-\Delta_i}$ including
reassignments and $O(m)$ since $\Delta_i<3$, $k^3\le L$.
By~\eqref{mw:quadratic} and the synchronization threshold,
$J_i\preceq Z/(\eta_i\delta_i\rho k^{b_i})$ and early synchronizations
number $\preceq W_{V,i}/(\eta_i\rho k^{b_i})$. Substitute
\eqref{mw:params} and~\eqref{mc:forced} here, in the $L$ terms
of~\eqref{mw:reports} and in first proxy reading~costs.
\[
\begin{array}{@{}l@{\qquad}l@{}}
 \text{Count} & \text{Saving} \\[2pt]
 \hline
 J_i & b_i+r_h-2v_i-6\omega \\
 W_{V,i}/(\eta_i\rho k^{b_i}) & b_i+r_h-2v_i-4\omega \\
 (mL/k)k^{s_i}/\delta_{R,i} & 1-s_i-v_i-3\omega \\
 A_i/\delta_{R,i} & \Delta_i-v_i-3\omega \\
 \delta_i J_i/\delta_{R,i} & b_i+r_h-2v_i-5\omega \\
 A_i k^{s_i} & \Delta_i-s_i .
\end{array}
\]
Write $s^{(j)}$ for the saving in row $j$ and put
$e_i=E_i-\xi_i\in\{0,5\omega\}$. Only the first and last rows
need checking. Indeed rows two through five exceed the first by
$2\omega$, $36\omega+e_i$, $4\omega+e_i$ and $\omega$,
respectively. By~\eqref{eq:classlimits},
\[
\begin{aligned}
 s^{(1)}&=11\psi-(2\beta_i^0+r_i-E_i)+24\omega-2e_i\ge7\psi,\\
 s^{(6)}&=1-2(\beta_i^0+r_i)-114\omega\ge8\psi-114\omega\ge7\psi.
\end{aligned}
\]
Thus every saving is at least $7\psi=\bar\alpha+128\omega$.
For the term in~\eqref{mw:reports} independent of $L$, the
exponent per arc up to fixed powers of $\ell$~is
\[
 1+2\bar\alpha+s_i+v_i+3\omega
      =2+2\bar\alpha-s^{(3)}\le2+7\psi<5/2.
\]

\hd{Search and readings}
By~\eqref{mw:powers} frequent~\eqref{mw:searchcost} work is
$\preceq mL k^{-\bar\alpha}B_*^{-93}$ since temporary proxy tests
use only inverse positions and existing columns. The other terms
for top residuals, single references and sentinels use
$P_{\rm scan}=O(k^2\ell^{C_{12}})$, $p=O(k^{s_{\max}})$ and
$W/a'=O(B_*)$. Even taking $M_1\le m$, their cost is
$O(mk^{23/10}\ell^{O(1)})$.
Top order, caches and sentinel insertions
cost $O(L M_1+mL k^{-1+\bar\alpha}b^{O(1)}+mL/h)$ beyond paid
segment edits, allowed since $1-\bar\alpha>\bar\alpha$.

For explicit queries and payments $q_1$, first actual proxy readings
$q_{2,i}$ and $q=q_1+\sum_i q_{2,i}$,~\eqref{mw:predictcost} yields the estimate
\[
 W_{\rm pred}\preceq q+\sum_i q_{2,i}k^{s_i}+q\log(2+mL/q)
\]
beyond synchronization and one-time representatives. Indeed use
$\log(2+Ax)\le\log A+\log(2+x)$ for $A\ge1$ and concavity across
classes. Here $q_{2,i}=O(A_i)$ and $q_1\preceq Z/\rho+Z/w_0$
besides one-time work and high precision ($O(m)$ by $C_\lambda$).
The increasing logarithmic term at frequent counts costs
$\preceq mL/\rho$. Only additional one-time counts need another
factor $\ell$, essential when $k$ grows~slowly.

\Needspace{.78\textheight}
\hd{Tables and groups}
Per fine level class $i$ has $\preceq k^{D_i}$ graphs and
$\preceq k^{2-E_i-b_i}$ proxies. Their respective totals~are
\[
          \preceq k^{4\psi}\qquad\text{and}\qquad
          \preceq k^{1+4\psi}.
\]
Indeed $z\le r_i<4\psi-96\omega$ and
$2-E_i-b_i=1+r_i+32\omega$ in every class.
Section~\ref{mg:48}'s summaries need $O(k\ell^{O(1)})$ bits per
forest stack, $\ell^{O(1)}$ per proxy (invert masks from rows),
with maxima and pending positions within these bounds.
Over $O(k^{1+2\bar\alpha}\ell^{O(1)})$ prepared levels this is
$O(k^3\ell^{O(1)})$ since $2+2\bar\alpha+4\psi=3-256\omega$.

The three possible transfers per position and Section~\ref{mg:44}'s enumeration
give $O(k^2g\ell^{O(1)})$ bits for external histories and neighboring
row caches. Signs, ranks and terminal flows fit the same block
allowance by Section~\ref{mw:signs} and Section~\ref{app:midflow}.
Tables take constantly many words plus one small chunk, costing
$2^{O(k^3\ell^{O(1)})+O(\chi'L)}$ preparation for small $\chi'$
and large $C_4$. Actual representatives cost $O(mk^2\ell^{O(1)})$.
Each expansion charges a departure or final scan, using
$O(k^2\ell^{O(1)})$ including one traversal for tree~sums.

Reentries including bucket searches cost
$O((m/k^2)k(1+L/g)(1+g/k+b))$, frequent part
$\preceq mL k^{-\bar\alpha}$. Lemma~\ref{mg:physical} costs
$O(mk^2+mL/k)$ besides indexing. Disjoint withdrawals force
$O(mL/h)$ pending lists. Center jumps, coarse peaks and parking
cost $O(m(1+L/g+L/w_0+k^2))$ beyond openings. Large $C_3$
allows $\ell^{O(1)}$ per real group~transition. \hd{Recovery and total time}
Section~\ref{mw:rate} uses $b^{O(1)}$ per external event for
neighboring moves, short deadlines, masks, pending tests and~coefficients.

Internal resets and the individual contributions
to $\sum M_i$ require no external scan. Including
\eqref{mc:forced} and the permission changes, the recurring work
is at most $mL k^{-\bar\alpha} B_*^{18}$ up to the powers of $b$
hidden by $\preceq$. The failure computation per proxy in
Section~\ref{app:midflow} has saving $\min_i b_i>\bar\alpha+93\omega$
besides one-time~work.

In~\eqref{mc:finalwork} use $n^2/R\le m$ and the bound on
$t_{\rm mov}$ in Section~\ref{mc:sparse}. Recovery~costs
\[
        O\big(mk\ell+mLb/k+L t_{\rm mov}+nL\big).
\]
The first term fits the one-time work, the second has saving one
up to a factor $b$, and the last two are covered by the work on
the sparse~graphs.

\begin{proposition}\label{mc:cost}
Under the density and width conditions of Section~\ref{app:midparams},
the deterministic running time including exact recovery~is
\[
                O\bigl(n+mL k^{-7/18}\log^{O(1)}(2k)\bigr).
\]
\end{proposition}
\begin{proof}
The powers of $b$ hidden by $\preceq$ are bounded independently
of $c_b$. There are $O(b)$ classes and $K,p_{\rm lo}=O(b)$.
Choose $c_b$ large enough that one further factor $B_*$ pays
for these powers. The recurring work is~then
\[
        O(mL k^{-\bar\alpha}B_*^{19})
           = O\bigl(mL k^{-7/18}\log^{O(1)}(2k)\bigr)
\]
by $k^\omega=B_*$ and $\bar\alpha=7/18-128\omega$.
Choose $C_3$ for group transitions and $C_4$ for the common table
preparation. The one-time work fits since $k\le L^{1/3}$ and
$k^{5/2+7/18}\ell^{O(1)}=o(L)$. The sparse computations cost
$O(m/n^{\epsilon'})$ for a fixed $\epsilon'>0$.
\end{proof}

\bookmarksetup{startatroot}
\partline{Part VI}{Deterministic search on dense graphs}
\renewcommand{\runningpart}{Dense deterministic search}

\Needspace{12\baselineskip}
\section{Two deterministic passes}\label{app:detbase}
Write $\Lambda=2^\ell$, with $\ell$ rounded up, and~put
\[
                       V_r=\ell^3 z,\qquad V=\ell^3\big(z+\log^2(2R)\big).
\]
The first encoding costs $V_r$ per position besides the
quadratic term. At the first change of encoding each surviving
position costs $O(\ell^{15/8}/z)$, including the quadratic~term.

\begin{proposition}\label{prop:dense-det}
On the reduced graph with $R\le L^2$, put
\[
 R_r=L^{3/2}/\ell^{97/16},\qquad
 J_r=\log(2+R_r/R),\qquad
 K_r=(R\ell^{47/8}/J_r)^{1/3}.
\]
The deterministic dense algorithm takes
$O(n+m+(n^2/R)(V+K_r+R\ell^6/L))$~time.
\end{proposition}

We adapt the tree and the local price computations of Part~II. The main
change is that a search now handles several offers in one word.
We describe the two passes first. Sections~\ref{db:rowprep}
and~\ref{db:colgroups} construct and maintain the words.
Section~\ref{db:integer} uses them for integer distances.
Sections~\ref{db:samplework} and~\ref{db:rootwork} explain how to
share them across searches and how to select roots. We combine
the costs in Section~\ref{db:detend}.

For explicit solves we use the compression algorithm of Section~\ref{sec:compression}.
On $u$ vertices with $e$ arcs this gives
$O(e\log^3(2+u)+u^{7/4})$ time. Indeed above $e=u^{3/2}$
the exponential in the vertex-budget estimate is bounded,
and below that threshold its $\exp(O(\sqrt{\log(2+u)}))$
upper bound still gives $O(u^{7/4})$ total time.
For polynomially bounded integers we can simulate its real registers
by integers of a constant number of words, by the multiplicity~bound.

\Needspace{10\baselineskip}
\subsection{Mass and the tree invariant}\label{db:mass}
Round $R$ up to a power of two at least two, let
$M=\roundup{2n^2/R}$ and $N=\roundup{2^{16}(n+M+1)^2}$. Locally
$L=\log N$, $\ell=\ceil{\log L}$, $\Lambda=2^\ell$ and
$A=\log R+40\ell$. We only need $R\le\Lambda^2$.
Use $n_0$ for the number of retained vertices and $w^0$ for the
original costs. Put
\[
 H=\Lambda^{10},\quad J=8H,\quad \Gamma=\Lambda^{32},\quad
 B_1=J^4,\quad B=(2M+1)\sum_e |w^0_e|.
\]
Here $J$ is a step bound. Use the round weights $w$, marks $K$, step counts and
bounded-step columns of Section~\ref{ra:start}. In particular
$\sum |w_e|\le B$. Call simultaneous relaxation of a set of arcs
a snapshot. Each column uses a snapshot on $K$ and an ordinary
closure with any known feasible price, retaining~predecessors.

\hd{Segment widths}
For the segments of Sections~\ref{db:rotation} and~\ref{db:many} take
\[
 f\asymp\ell/z,\quad G=\ell^{15/8}/z,\quad
 F_0\asymp\max\{V,K_r\},\quad
 q=\max\{2,2^{\lceil\frac12\log(R_r/R)\rceil}\},\quad J_q=\log q .
\]
Take $f$ dyadic and set $Z=\roundup{\ell^{9/8}z^2}$. Choose the two stage indices~by
\[
       2^{j_0}\asymp LG/F_0,\qquad j_*=j_0+\log Z .
\]
The first index starts a cheaper encoding on subsets. At the
second, we can afford to encode the surviving rows from scratch.
Here $J_q\asymp J_r$. These quantities remain fixed across~rounds.

\hd{Marked ends}
Write $a_v$ for the number of marked ends at $v$ and~put
\[
 \mu_v=1+\deg(v)+\ceil{M/n_0},\quad
 \mu_*=\sum_v\mu_v,\qquad h_v=k\mu_v+\mu_*a_v,\qquad H_*=3k\mu_* .
\]
Degrees count both directions. Registering vertices of mass $W$ omits
at most $W/\mu_*$ marks incident to them. The first pass continues to
use all marks in its calculations. Use the targets of Proposition~\ref{ra:treegoal} for this $H$,
including zero-step walks meeting a surviving~terminal.

The tree has one designated leaf per vertex. Each edge records walks
in both directions of nonnegative total cost bounded by its scale.
Writing $d_T$ for the largest scale on a tree path, we~require
\begin{equation}\label{db:tree}
 \begin{gathered}
 \text{the round trip on the tree between }u,v
       \text{ costs at most }8d_T(u,v),\\
 w(Q)\ge0,\qquad d_T(u,v)\le B_1 w(Q)
            \quad (Q\text{ a target},\ u,v\in Q).
 \end{gathered}
\end{equation}
Initialize with the two directed trees of Section~\ref{ra:tree}.
The paths to and from their common root have total cost at most
$2B$ for each vertex. A negative closed walk ends the~computation.

\hd{Length and price operations}
For costs $x\ge-D\ind_I$ and a scale $\beta>0$ with
$D/\beta$ a power of two between 1 and $L^{O(1)}$, we use a
reweighting $x'=x+\nabla q$, $\nabla q(uv)=q_u-q_v$, and lengths $l$
satisfying, with $\sigma=\beta/(256J)$,
\begin{equation}\label{db:length}
 \begin{split}
 x'&\ge-\sigma\ind_I,\qquad
 \beta\ind_I\le l\le x'+(\beta+\sigma)\ind_I,\\
 x'(P)&\le(1+4/\Gamma)l(P)-\beta j(P)+2|P|\beta/N^4
                                  \quad(l(P)\le N\beta).
 \end{split}
\end{equation}
Here $j(P)$ counts uses of $I$ and $|P|$ counts all arcs.
Section~\ref{db:grid} constructs these labels or finds a negative~cycle.

Use the preparation and final closure of Lemma~\ref{ra:mixed}
at range $D$ and precision $\rho$ with $D/\rho$ of the same kind.
Compute the zero-source distances $p$ off $I$ and test the
minimum of $x+\nabla p$ by snapshot. By~\eqref{eq:prefix}
we obtain a certificate or $x+\nabla p\ge-D\ind_I$.
Apply~\eqref{db:length} to these costs with $\beta=\rho$ and
bound $D$. Round the correction $q$ down to multiples of $\rho/4$
and close $p+\lfloor q\rfloor_{\rho/4}$ off $I$. By feasibility
there the result lies between $p+q-\rho/4$ and $p+q$. Thus it is
feasible for $x+\rho\ind_I$, whose zero-source closure gives the
answer with realizing~paths.

\Needspace{10\baselineskip}
\subsection{Building the tree}\label{db:build}
At stage $j=0,\ldots,32\ell$, disjoint blocks carry an arc set $E_j$
of size at most $m_j=M2^{-j}$, beginning with all arcs. Use
$k_j=2^jk$, $R_j=2^jR$, $A_j=A+j$,
$h_j(v)=h_v+k_j\deg_{E_j}(v)$ and $H_j=\sum h_j(v)=\Theta(k_jm_j)$.
For a block $U$ of stage mass $W$,
\begin{equation}\label{db:sizes}
 |U|=O(n_0 W/H_j),\quad
 |E_j[U]|+|U|^2/R_j=O(W/k_j),\quad
 \sum_{v\in U}(1+\deg(v)+n_0/R)=O(W/k).
\end{equation}
These follow from the per-vertex floor and $n_0^2/R\le M$.

Each stage starts with $\beta=N^3B$, $l=\beta\ind_K$, where $K$
is the set of marks. Subsequently use~\eqref{db:length}. Two facts
hold also at initialization. A pair of simple paths forming a closed
walk of length at most $1024J\beta$~satisfies
\[
             j(Q)+\max\{0,w(Q)\}/\beta\le l(Q)/\beta+1 .
\]
Also, on a closed walk of at most $20J$ steps and cost below $\beta/4$,
the sum of $l-\beta\ind_K$ is below $\beta/2$. Thus every mark
and every uninterrupted ordinary stretch has length less than $2\beta$.
Keep a decreasing set of low arcs, initially $E_j$, restricting to
children and intersecting with $\{l<2\beta\}$ at each length change.
If it is empty stop the~block.

If its count $e_U$ is at most
$Wm_j/(2H_j)$ pass just these arcs to the next stage. These transfers
sum to at most $m_j/2$. Otherwise call $U$ active. Then
$W/H_j=\Omega(1/R_j)$ by $e_U\le |U|^2$.
The length searches on $U$ use all of $E_j[U]$, including
arcs that are no longer low. The auxiliary path search
in Section~\ref{db:peel} also retains paths in the block
at the start of the current~segment.

\hd{Cuts and full calls}
Use the peeling procedure of Section~\ref{db:peel} with the budget
of Section~\ref{db:rootbudget}. A cut uses concentric closed balls
$B^-,B^\circ,B^+$ at radii spaced by $2\beta$, in either direction,
possibly about a set. Register $B^+\setminus B^-$ and separate
$B^\circ$ from its complement. A target costing less than $\beta/4$
cannot be~split.

From a visit to the middle ball follow the search
direction to the next mark endpoint, or a surviving terminal if
there is no mark. That endpoint lies in the outer ball and is
unregistered, hence is in the inner ball. Continue around the walk,
one ordinary stretch or one mark at a time. Each such piece stays
in the middle ball and ends in the inner~ball.

A full call finds a center whose two balls of radius $b\beta/8$
have mass greater than $(1-\theta)W$, with $\theta$ a small absolute
constant and $b=b_X$. Try this center and the candidates of
Section~\ref{db:roots}. Compute the two last columns $A_v,D_v$
through $4b$ steps at each root. Test all sums $\nu_v=A_v+D_v$
for negativity. Minimize over roots the $(1-10\theta)$ mass
quantile $M_0$ of $\nu$. The first center's two balls give
$M_0\le(b/4+1)\beta$ by the simple path bound. On
$C=\{\nu\le M_0\}$ use the $b$-step test of~\eqref{ra:exc},
which gives a certificate~or
\begin{equation}\label{db:exit}
 A_x+w(P)-A_y\ge-M_0\qquad(x,y\in C,\ P:x\to y,\ j(P)\le b).
\end{equation}

\hd{Exterior and attachment in both dense algorithms}
We use the structural and mass estimates of Lemma~\ref{ra:outside}.
Each dense algorithm accounts separately for its searches.
Contract $C$ as in Section~\ref{ra:tree}, minimizing incident
root arcs by direction, other endpoint and step class by snapshots,
with witnesses. Use Lemma~\ref{ra:outside} at
\[
 \lambda=512J/b_{\min},\qquad T=\lambda M_0,\qquad B_p=J^3.
\]
For the deterministic algorithm take $b_{\min}=\roundup A$
and exterior step budget $b'=b_e$ or $b_e\Lambda$ as in
Section~\ref{db:rootbudget}. For the randomized algorithm take
$b_{\min}=b$ with $b'$ as in Section~\ref{rb:first}.
Only $b,b'\ge b_{\min}$ and $b,b'=o(J)$ are needed.
Keep $\lambda$ fixed in the exterior~recursion.

Use the entrance root tables without internal root visits
and keep complete pairs of stored paths as in~\eqref{eq:pairclose}. A projected walk requires unregistered nonroot ends
of every step and, at zero steps, a visit to the root or a
surviving terminal. At an upper contraction with median $M'$
and $T'=\max(4T,\lambda M')$, minimization preserves step class
and nonroot endpoint. Thus for each projected excursion $P:x\to y$
the induction~gives
\[
 -T'/\lambda\le z_P\le A_x+w(P)-A_y+\nu_y .
\]
The left inequality holds also when $z_P>T'$. Consequently a long
excursion contributes at least $-T'/\lambda-M'$ in the telescoping
sum. Short pieces satisfy~\eqref{db:exit} with $M',b'$.
Thus~\eqref{ra:X} has error at most
$(2+40J/b')(M'+T'/\lambda)\le T'/4$. This proves the same upper
split bounds, including at the original~contraction.

For every scale change put $x=w+\nabla a$ as in~\eqref{eq:pairclose}.
At zero range test $x\ge0$ by snapshot. Otherwise use the
range $A_*$ of Lemma~\ref{ra:outside}. In the deterministic
algorithm prepare $x$ as above and apply~\eqref{db:length} to
$x+\nabla p$ with bound $A_*$ and base $\beta_0$.

In the randomized
algorithm use Section~\ref{rb:first}. Every low walk closes
by~\eqref{eq:pairclose}. Both rules
satisfy the two walk estimates above. Thus when $M'>JT$, at
$\beta_0=M'/(128b')$ the simple round trips cost at most
$(2b'+1)\beta_0<M'$, so the lower child lies strictly below
the median. A split costs at least $\beta_0/4>T$ and
$8T'=8\lambda M'\le B_p\beta_0/8$.

Otherwise at
$\beta_0=T/(256J)$ the simple round trips cost less than $4T$.
Through the root a walk of cost at most $T$ has length below
$320J\beta_0$ and cost at least $-20J\beta_0/(256J)\ge-T/\lambda$.
These are precisely the remaining inequalities in the induction.
Both children have at most half the entering nonroot~mass.

Return each released block at its old lengths. In the complement
use the stored pairs of bound $8\lambda M_0$, finishing at zero
or taking $\beta'=M_0/(128J)\le\beta/32$ and new lengths at
starting bound $8\lambda M_0$. Intersect the low list as above.
Use the anchor changes of Section~\ref{ra:tree} from initial
bound $2B$, attaching leaves directly on~finishing.

The inherited
bound after an update is at most
$16\lambda M_0=O(J^2\beta')$. Thus the bound stays below
$J^3\beta$, also under a restart at the initial scale. The scales halve on changes. The verification there gives
\eqref{db:tree}, since touched blocks at a split of a cheaper
target share the new anchor or inherit a bound below twice
$B_p w(Q)$. Our $B_1$ dominates both factors, including the
factor four for targets already costing $\beta/4$.

\Needspace{10\baselineskip}
\subsection{The last stage}\label{db:last}
At $j=32\ell$ obtain a feasible price or negative cycle on $E_j$
by explicit compression. Use the nonnegative reweighted costs $c$
as lengths. Work in each strongly connected component $U$ separately,
with $W=h_j(U)$ and work weights $a_v=1+\deg_{E_j[U]}(v)$.
A singleton or a zero-bound block is~finished.

Use one probe both to locate the scale and to partition $U$.
For a spacing $q\ge0$ start with $Y=U$. While $h_j(Y)>7W/8$,
grow balls in both directions in $Y$ from any center, at radii
$iq$, $0\le i\le P=16\Lambda^7$. For consecutive balls $S,T$
accept a cut~when
\[
 h_j(T)\le7W/8,\qquad h_j(T\setminus S)\le\Lambda^{-6}h_j(T),
               \qquad a(T)\le2a(S).
\]
Record the shell $T\setminus S$, remove the ball at the
midpoint radius $(i+1/2)q$ for inner index $i$ and continue.
If neither direction gives
a cut, both final balls exceed $7W/8$, since each failed light
test multiplies the product of the two masses by at least
$(1-\Lambda^{-6})^{-1}$. Return their center as a success.
If the loop ends at mass at most $7W/8$ the probe fails.
In this case the removed balls and the final $Y$ partition
$U$ into sets of mass at most $7W/8$.

Bisect the sorted list $\{0\}\cup\{2^ic_e:0\le i\le L+1\}$
between a virtual failure on the left and the largest entry on
the right, which succeeds by strong connectivity. Keep endpoints
of opposite outcomes until adjacent, with final success $q_*$.
Only the two endpoint outcomes enter this argument. At its center compute the
exact round trips $d_v$ in $U$. Their three-quarter mass
quantile satisfies $M_0\le2Pq_*$ by~intersection.

When $M_0>0$ we have $q_*>0$, so the preceding failure at
$q_-$ is an actual probe. Keep its partition and register its shells. A target crossing this partition
costs more than $q_*/4$. Indeed at the first removal meeting
it, the walk still lies in the remainder and its surviving
terminal lies in $S$ or outside $T$. The crossing vertex on
the other side of the midpoint differs in distance by more than
$q_-/2$. The subwalk in the search direction costs at least
this~difference.

If $q_-<q_*/2$, every arc with $c_e<q_*$ has
$2^{L+1}c_e\le q_-$, since the last doubling below $q_*$ would
otherwise lie in $[q_*/2,q_*)$. A closed walk using only these
arcs cannot cross this cut. Between its vertices erase cycles in
the remainder, obtaining paths of cost at most
$n_0q_-/2^{L+1}\le q_-/2$ in either~direction.

Let $B'=\Lambda^9$. Starting at $r=M_0>0$, register the lightest
of $B'$ equal intervals partitioning $(r,2r]$ by $d_v$.
Take the remaining vertices up to the midpoint of that interval
as a block, including registered vertices on that side. Repeat
at twice the smallest remaining $d_v$. If $M_0=0$, first take
the zeros, then start at the smallest positive value. The intervals
tested are disjoint, costing $W/B'$ in~registrations.

On a closed walk of cost $z'$ the spread of $d_v$ is at most $z'$
by the two directed triangle inequalities. Crossing a midpoint
forces $z'>r/(2B')$ since a surviving terminal lies outside the
registered interval. The maximum visited value is at most
$(4B'+1)z'$, and the last block touched has maximum at most
four times this value if it is not the first. Crossing the zero
boundary costs at least the maximum visited~value.

Only the first block can exceed $7W/8$. If $M_0=0$ finish
this block at zero. Otherwise intersect it with the saved
partition. A target split inside the first block costs more than
$q_*/4$, while every child there has maximum at most
$2M_0\le4Pq_*$. Thus at any split twice the largest touched
bound is at most $Jz'$ since $32P,8(4B'+1)=o(J)$.
Recurse by the attachment rule using each child's maximum
$d_v$ as candidate bound. Every unfinished child has mass at
most $7W/8$.

Over $O(L)$ levels the registered mass is
$O(H_jL(\Lambda^{-6}+1/B'))$: in each saved probe the inner
balls are disjoint and the outer masses sum to at most $2W$.
Interleave directions by work, pausing each on overflow.
For a cut, charge both searches to the winning outer ball,
including any paused work. By the doubling test this costs
$O(L)$ per unit of removed work weight. Two overflows cost one
further pair of searches in the domain per~probe.

An empty
layer gives a cut unless already
above the cap. Sort the probe list and use binary search for
radii and nonempty intervals. The $O(L)$ probes and exact
searches cost $O((|U|+|E_j[U]|)L^2)$ per domain.
Total work after the explicit solve is $O((n_0+m_j)L^3)$.

\Needspace{10\baselineskip}
\subsection{Recovering exact prices}\label{db:second}
Use the central component and entering-arc test of
Section~\ref{ra:pass2}, with mass $h$, component intersection
$C$, $d_0=8a$ and $B$ in place of the sum of absolute arc costs
in the fallback. Use the same disjoint children. Thus zero scale
finishes and a walk below $-d_0$ in $g=w+\nabla p_*$ certifies~negativity.

For $a>0$ put $T=a/(B_1H)$, $\rho=T/\Lambda^2$
and $H_0=H/64$. Use the first mixed computation of
Section~\ref{ra:central} at $d_0,\rho$ by Section~\ref{db:mass}.
We obtain $w_1=w+\nabla p_1\ge-\rho\ind_K$ with
$-d_0\le p_1-p_*\le0$. By~\eqref{eq:prefix} the same range suffices
in $w_1$.
Round down by the grid of
Section~\ref{db:grid} at base $\rho$ with $g=\Gamma$, taking discarded values
as infinity, and~set
\[
                 z_e=T\ind_K(e)+\mathcal R(w_{1,e}+\rho\ind_K(e)).
\]

\hd{Ordered cover}
Apply the exact ball rule in the proof of Lemma~\ref{rs:cover}
with lengths $z$, walk budget $3T$, mass $h$ and height $H_0$.
Use the packed searches of Section~\ref{db:total} directly on
these lengths. Thus walks of length at most $3T$ respect the
order and each piece has directed diameter at most $12H_0T$
in the input to the cover. The same mass calculation bounds
the occurrence counts~by
\[
     \sum_{c_v>1} c_v h_v=O(L^2h(X)/H_0)\le h(X)/\Lambda^5 .
\]

Every ordinary walk of cost at most $T$ in $w_1$, and every
single mark of cost at most $T$, fits this cover. In a piece
containing a terminal, take simple witnesses from that terminal
to any point and back. Their combined length is at most
$24H_0T$, and each step contributes at least $T$. The grid error
bounds the cost by $(1+4/\Gamma)24H_0T+4n_0\rho/N^4<a/(2B_1)$.
By~\eqref{db:tree} the piece lies within a tree component at
scale $a/2$. Omit marks incident to repeated vertices.
Each piece with an internal mark inherits a solved child's price.
The other pieces use zero in $w$.

\hd{Joining pieces}
Use the graph of occurrences and the second mixed computation
of Section~\ref{ra:central} at $d_0,\rho$. The same greedy lift
gives \eqref{ra:D} with $\theta=\rho$, and $|q|/\rho\le
d_0/\rho=L^{O(1)}$. Apply Lemma~\ref{ra:period} with $b=\Lambda^2$,
add $p_1$ and close zero in $w$ on return. Disjointness bounds
each level by $H_*$. Over $O(L)$ levels at most
$O(LH_*(\Lambda^{-5}+2\Lambda^{-2})/\mu_*)=o(k)$ marks are~lost.

\Needspace{10\baselineskip}
\subsection{Charging the root searches}\label{db:rootbudget}

For the round-mass test of~\eqref{db:cuts} put $R_j=2^jR$,
$D_j=\log(2R_j)$ and $A=\Theta(\ell)$ as in Section~\ref{db:mass}.
At stage $j$~set
\[
       g_j(d)=\min\{d^2,(1+j)^2\ceil{D_j}\}.
\]
At segment start $X$ put $d_X=1+\ceil{\log(H_*/h(X))}$,
$H_*=h(V(G))$. Bound the annulus by $1/(c_sg_j(d_X))$ times
the smaller tested side, retaining the stage-mass test. Charge
to the smaller actual side of at least half that mass. Each
charge halves the block mass for the charged vertex, while
a segment retains half its starting mass. Thus each $d_X$
occurs $O(1)$ times across stages and activity permits
$O(D_j)$ indices at stage $j$. The reciprocal of the minimum
is at most the sum of the two reciprocals. Thus a vertex pays
at most a constant~times
\[
 \frac1{c_s}\left(\sum_{d\ge1}d^{-2}
                 +\sum_{j\ge0}\frac{D_j}{(1+j)^2\ceil{D_j}}\right)
                       =O(1/c_s)
\]
per unit, giving $O(H_*/c_s)$ total registered~mass.

In Section~\ref{db:peel} take $a_X\asymp Ag_j(d_X)$ and $b_X\asymp a_X$, rounding
up to powers of two. Each failed round-mass test now gives a growth
factor $1+\Omega(1/g_j(d_X))$ on one side. The initial mass fraction
is $2^{-O(A)}$ or larger, so $O(a_X)$ radii suffice. Since
$g_j(d)\le d^2$, the weighted sum in~\eqref{db:rootcount} applies.
The segment parameter stays fixed while $d_X$ is unchanged, as
required in~\eqref{db:progress}. Set $b_{\min}=\roundup A\le b_X$.

In
Section~\ref{db:build} use the common projection factor
$\lambda=512J/b_{\min}$, where $J$ is the step limit in
Section~\ref{db:mass}. This lets us choose the exterior budget
independently of the depth of the main calls. Take
$b_e=\roundup{c_eA(1+j)^2}$ and use $b'=b_e$ on nonsmall
domains and $b'=\Lambda b_e$ on small ones. Both $b_e$ and
$b_X$ are at least $b_{\min}$.
Section~\ref{db:total} sums exterior mass across the entire
stage to pay for the corresponding~registrations.

\Needspace{12\baselineskip}
\section{Encoding a row}\label{db:rowprep}
\begin{lemma}[Signs of differences]\label{lem:difference}
The signs of $r$ tests $X_i-X_j-c$ on $p$ real coordinates, including
ties, admit at most $(2r+1)^p$ patterns. They can be listed with
polynomial work per~candidate.
\end{lemma}
\begin{proof}
For a realizable pattern orient $X_i-X_j<c$ from $j$ to $i$ with
lexicographic weight $(c,-1)$. Reverse a greater sign and negate $c$.

For equality use both directions with second coordinate zero. There is
no negative cycle by summing the constraints. Shortest paths from a new
zero source realize all signs. Minimize hops on ties to obtain a tree.
Each coordinate has at most $2r+1$ parent choices. Enumerate these
trees and read the signs on their path sums. Each lexicographic outcome
is realized over the reals by giving the second coordinate sufficiently
small positive weight in all finitely many~tests.
\end{proof}

\begin{lemma}[Row preparation]\label{lem:dense-row}
Consider $s=2^{O(L)}$ nonempty rows, each with $d\le L^3$
distinct names from a common universe of size at most $\Lambda^{80}$.
Allow $\Lambda^{O(1)}$ supplied thresholds per pair, or request
landmarks leaving at most $s/Q$ true differences in each open
gap, $1\le Q\le\Lambda^{O(1)}$. The amortized cost per row~is
\[
                     O(dV_r+d^2\ell^2/L^2).
\]
The code at each position uses $O(\ell^3)$ bits. For a family
of rows with the common name universe and threshold lists, or
one joint landmark computation, allow $2^{\epsilon L}$ shared
work for any fixed $\epsilon>0$.
\end{lemma}

\begin{proof}
For each pair present in a row the code locates $X_u-X_v$
among its thresholds, with equalities recorded separately.
Reverse orientations negate the thresholds. In the landmark
problem include the two unbounded gaps in the~requirement.

\hd{Selection rule}
We use the following counting rule, proved in
Section~\ref{db:code}.
On at most $2^{r-1}$ vertices give the pairs nonnegative scales.
Set $q=64r\lceil\log(2+r)\rceil$. A requested pair must have a
proxy of length at most $A t$ whenever its endpoints are connected
by at most $2q$ edges of scale at most $t$. A pair of scale $t$
may be selected only in the absence of a path of at most $2r$
previous proxies of length at most $A t$~each.

Request the pair
and append the new neighbor at both ends. Partition each neighbor
list in arrival order into groups of $32r$ entries. Immediately
request all pairs between a new entry and its predecessors in that
group. For $p$ vertices there are at most $6pr$ selections in any
prefix. This formulation allows any common $A>0$.

Take $r=\ceil{4\ell}$, covering $d\le L^3$. A requested
pair stores an atom $c$, sign and length $|X_u-X_v-c|$.
Including directly selected pairs as two-name groups gives
$O(dr)$ name occurrences and $O(dr^2)$ requests per~row.

\hd{Simultaneous location in small groups}
Put $\kappa=\ell^2 z$. Synchronize by top query number
(at most $L^6$), end of the selected pair, predecessor index,
direct or supplementary status and requested name pair.
This gives at most $\Lambda^{240}$ classes, with at most
one request per row in each. Process in query order, after
the top decision, obtaining atoms before~lengths.

In a class locate the differences or lengths among supplied
cuts of size $2^{O(\kappa)}$, or bracket them with overlap at
most $s/Q'$ for $Q'=2^{C\kappa}$ and arbitrary fixed $C$.
Overlap counts open intervals only. Brackets have finite ends
and need not be cells in the eventual union of~cuts.

Bucket active groups by history, starting with their birth
index and appending names, request times, splits and replies.
Take a median in each bucket. Use the supplied cuts or take
$Q'L^2$ quantiles of these medians weighted by bucket size,
including extremes and any required fixed cuts. At order $a$
take successive multiples of total weight divided by $a$, so
each open gap has at most that weight fraction. Coalesce ties.
Report the median's cell for items in it and equality at any
finite boundary, using just a singleton at a median~cut.

For differences use the nearest finite endpoint as atom,
breaking ties downwards. Repeat on the two outside sets
separately, remaking the common cuts on all unresolved buckets.
Each outside set has at most half the old size. At a point
inside reported brackets only medians in its own open gap
contribute, at most $s/(Q'L^2)$ weight per iteration for
constructed cuts. There are at most $L^2$~iterations.

\hd{Counting histories}
In a fixed execution all cuts, signed offsets for lengths and
midpoints number $2^{O(\kappa)}$. On $p\le32r$ coordinates
their joint signs have $2^{O(p\kappa)}$ possibilities by
Lemma~\ref{lem:difference}. Names and request indices cost
$O(p^2\ell)=O(p\kappa)$ bits. Together these determine every
partial history since prior replies fix the next~boundaries.

Internal median comparisons are irrelevant. Inactive copies
retain their histories and distinct request times prevent
coalescence. Thus even processing all history nodes each
iteration, including sorting and locating their medians, takes
$2^{\ell^{O(1)}}$ total work plus linear work on participating
items. Use integer pointers to history~nodes.

A copy ending in a bucket of size $h$ pays at most $\log(s/h)$
unsuccessful halvings over its lifetime. By concavity $n_p$
copies of final length $p$ pay together at most
$O(n_p p\kappa)+n_p\log(s/n_p)$ when $n_p>0$. The last term
is $O(s)$ per length, so including final replies the total is
$O(\sum_{\rm rows}dr\kappa)$.

\hd{Using the records}
Let $T$ be the supplied thresholds, padded by zero where
empty, or the analysis thresholds specified below. Reverse
orientations negate them. For each pair take $S$ to be the
sums along all walks of at most $2q$ threshold steps through
any names. There are $2^{O(\ell q)}=2^{O(\kappa)}$ choices.
Use the distance $A_{uv}$ of the true difference to $T$ as
its scale. Require every record length to be at most the
distance to $S$. Thus a $2q$-step connection at scale $t$
gives length at most $2qt$ by~telescoping.

Query one block pair at a time. For each position pair obtain
a path with bottleneck $W$ at most the optimum over paths of
$b=2r$ or fewer records by Section~\ref{db:code}. Select one
missing path's pair, or one flagged below, and insert all its
records before repeating. With none, archive and advance.
Never flag $W=0$. For $\eta=\Lambda^{-10}$ a valid flag
satisfies $A_{uv}\le4\eta W$. A prior qualifying path would
give $0<W\le2q A_{uv}\le8q\eta W<W$, so the rule applies
with factor $2q$. Stop exceptional rows before a repeated
selection or more than $100dr$ selections. Neither guard
fires under the stated~guarantees.

For supplied thresholds locate atoms in $S$, then lengths
against the static scales of Section~\ref{db:code} divided
by $\Lambda^{16}$. Both lists have size $2^{O(\kappa)}$.
Other fields cost $O(\ell)$ per record. The relative test there
decides the sign directly or estimates the signed residual
in units of $W$ to error below $\eta/4$. Flag estimates of
magnitude at most $2\eta$. All remaining signs are~exact.

\hd{Constructing landmarks}
Write $\Pi$ for the square of the size of the name universe,
rounded up to a power of two. Thus $\Pi$ bounds the number of
ordered pairs. Set $Q_0=\Lambda^{20}\Pi Q$.
For analysis only, take $T$ to
be $Q_0^4$ quantiles of each pair's true differences, again
including extremes. Use simultaneous brackets with
$Q'=2^{C_4\kappa}$ on the requested differences for the
atoms, then with $Q'=2^{C_5\kappa}$ on their lengths, isolating~zero.

Take $C_4,C_5$ sufficiently large in that order. A
record longer than the distance to a member of $S$ places
that member strictly inside its difference bracket. The
overlap bound summed over members and classes excludes at
most $s/Q_0^2$~rows.

For a path with $W>0$ write $P'$ for its signed atom sum
and let $a'$ approximate $(X_u-X_v-P')/W$ to error $\eta/2$
on a fixed dyadic grid, using only the ratios of the residuals.
Report the union~of
\[
       [P'+(a'-2\eta)y,\ P'+(a'+2\eta)y]
\]
over the closure of the length bracket for $W$. A zero
bottleneck reports the singleton $\{P'\}$. Outside another
$s/Q_0^2$ rows, any $t\in T$ in a nonsingleton report
satisfies $|P'-t+a'W|\le3\eta W$. To see this, first discard
open length brackets touching zero. In each iteration of a
class these all use the same first gap, of small total~weight.

For a violation take $\sigma=\sgn(P'-t+a'W)$. Then
$\sigma(P'-t)+(\sigma a'-5\eta/2)v$ has opposite signs at
$W$ and the witnessing $y$, with margins at least $\eta v/2$.
Approximating the constant term to relative error
$\Lambda^{-40}$ preserves the signs. For $|P'-t|>4\Lambda v$
the constant dominates since $|a'|\le2\Lambda$. Otherwise
the perturbation is at most $4\Lambda^{-39}v<\eta v/2$.

By the scale bound of Section~\ref{db:code}, all such constants
are sums of $\ell^{O(1)}$ terms from $2^{O(\kappa)}$ atoms and
thresholds and admit a list of $2^{O(\kappa)}$ approximants
independent in size of $C_5$. There are $\Lambda^{O(1)}$
possible dyadic slopes. Each resulting isolated root is
strictly inside the length bracket in question. Sum the
overlap bound over classes and roots. This argument uses
only the total number of atoms in the finished computation,
even when later choices depend on earlier~brackets.

In one query mark missing paths and leave singletons
unmarked. For each requested pair repeatedly remove and mark
the nonsingleton intervals covering a left endpoint covered
by more than $s/Q_0$ intervals. At most $Q_0$ endpoints are
used and the remaining overlap is at most $s/Q_0$. A marked
interval missing the analysis quantiles puts its true value
and the chosen endpoint in one open~gap.

This excludes at most
$s/Q_0^3$ rows per pair in this query. Over all pairs and
queries this is at most $\Pi L^6s/Q_0^3\le s/Q_0^2$. Thus outside the exclusions a marked pair
satisfies the required selection inequality. Select one if
present and otherwise complete the block pair. Take $4Q$
quantiles of the archived left endpoints, including
singletons. An open gap contains at~most
\[
             s/(4Q)+L^6s/Q_0+4s/Q_0^2\le s/Q
\]
true values, by counting endpoints in it, intervals crossing
its left boundary and excluded rows. Here the number of queries
is below $L^6$ for large $L$ by the block widths below.
Encode all rows again with the final supplied~landmarks.

\hd{Implementation and cost}
Count equal discrete query codes, evaluating and sorting their
report endpoints once per query. Sweep left endpoints, removing
ends strictly earlier. On exceeding the cap mark and delete
all covering intervals, canceling their end counts. Each code
enters and leaves once. Return marks by code lists and use the
same weights for final quantiles. Read actual rows once per
query, skipping empty classes. All work on discrete codes,
including pair enumeration, fits shared preparation. It is
polynomial in $2^{\epsilon' L}$ and $2^{\ell^{O(1)}}$ with
$\epsilon'$ arbitrarily small by the packing constants.
Section~\ref{db:rotation} pools the~rows.

At the top use the batches of Section~\ref{db:code} of width
$g=\Theta(L/\ell^7)$ and blocks of width $h=\Theta(L/\ell^6)$.
With $b=2r$, the concatenated path has at most
$2(r+1)b^2$ steps. Each old vertex code has
$O(\ell^2 b\kappa)=O(\ell^6)$ bits and a batch touches $O(g\ell)$
endpoints. Apply the common-vertex construction there to edge numbers and pointers.
Attach the $\kappa$-bit fields separately by the packed joins there, for $O(\ell+(d\ell^2 b+e)\kappa\ell/L)$ per batch with
$e=O(d\ell^2)$~records.

One selection inserts at most
$O(\ell)$ records. Locating each among the current lengths by
binary search and computing its two adjacent ratio fields costs
$O(\ell)$, hence $O(d\ell^3)$ for the row. Inside a batch keep
the insertions in a packed sorted string. They and their incident
endpoints fit alongside the queried blocks by the choices of
$g,h$. Rebuild old paths only after $g$ complete selections,
so there is no initial or last partial rebuild. Thus the cost~is
\[
 O\left(dV_r+\frac{d\ell}{g}(\ell^4+d\ell^7/L)+(1+d/h)^2\right)
                  =O(dV_r+d^2\ell^{15}/L^2).
\]
Rebuild the retained paths from the original thresholds as in
Section~\ref{db:code}, so the final position codes have $O(\ell^3)$
bits. Each reduction in Section~\ref{db:reduce} uses total
recursive row length $O(d)$, adds $O(d\ell^3)$ linear work and
saves a factor $\ell^{1/3}$ in the quadratic term until the
exponent reaches 2. This gives the claimed cost. The expansions of the new
atoms use only $\ell^{O(1)}$ summands and polynomially bounded
dyadic~factors.
\end{proof}

\hd{Reusing a row on subsets}
Consider the jobs of Section~\ref{db:rotation} on rows obtained
by taking subsets of $F\le\ell^{7/6}$ old rows in one physical
group. Two additional landmark lists on the old rows give the
same comparison and landmark guarantees in amortized~time
\begin{equation}\label{db:renew}
             O\left(dF\ell^{11/6}z+\frac{d^2\ell^{47/8}}{L^2z^2}\right)
\end{equation}
per new row, plus $O(s_0/L^2)$ over all jobs of one stage on
$s_0$ old rows. Section~\ref{db:reduce} proves this by reducing
to representatives twice and storing the exceptions directly.
We group old positions twice, first by their old row for finding
representatives and then by their final representative to share
its~code.

\Needspace{10\baselineskip}
\subsection{Path records for comparison codes}\label{db:code}
For Lemma~\ref{lem:dense-row} pack $cL/w$ records of
$w=\ell^{O(1)}$ bits per word. Stable binary partitions sort
$p=L^{O(1)}$ records on $O(\ell)$-bit keys in
$O((1+pw/L)\ell)$ time. Each bit forms two streams by lookup,
carrying one tail each. Segmented prefix sums likewise carry
the unfinished segment. Sorting, broadcasting and restoring
order implement joins. For fixed capacity per key insert dummy
records and truncate after real ones. Charge the full capacity.
Choose $c$ last so all local tables fit $2^{\epsilon L}$.

\hd{Counting selections}
For the rule of Lemma~\ref{lem:dense-row} let $p$ be the
number of vertices, $r\ge\ceil{\log(2p)}$, $m$ the selections,
$d_v$ their degrees, and $\mu_v=1+d_v$ of sum $W=p+2m\le p^2$.
The last inequality follows because a selected edge supplies
its own proxy, so it cannot recur. Construct a binary tree on
the vertices for analysis. At a connected node $X$ take the
least scale $t$ at which its induced hop diameter is at most
$2q$, or infinity if none~exists.

At strictly smaller scales two
radius-$q$ balls are disjoint, so take one of mass at most
$\mu(X)/2$. Its nested masses $m_j$ have
$y_j=\log(\mu(X)/m_j)\in[1,2r]$. At some $j<q$,
$m_{j+1}-m_j\le m_jy_j/(32r)$, since otherwise
$y_q\le2r\exp(-q/(32r))<1$. Split at the inner ball. Charge
crossing selections of scale below $t$ to the boundary mass
$m_{j+1}-m_j$. Each such selection contributes to the degree
of a vertex there. Distribute this bound on the inner ball.
The logarithms telescope along each root-to-leaf path, so
these exceptions total at most $W/16$. A disconnected node
splits by components with no crossing~selections.

Make a second binary tree by repeatedly taking a subtree of the
first tree containing between one third and two thirds of the
present leaves, found by descending a heavier child. Its depth
is at most $2r$. At each node count nonexceptional selections
$wv$ across its two sides $Y,X$, with $X$ the subtree side.
At the scale of $wv$ all existing proxies on $X\cup\{w\}$ qualify,
since the first-tree least common ancestor contains this set.
The first $X$-neighbor in each group of $w$ costs at most
$1+d_w/(32r)$ altogether per $w$.

For every other one record
the newly requested shortcut $uv$ to an earlier $X$-neighbor
of that group. The shortcuts recorded at this node have girth
above $2r$, since a previous path of at most $2r-1$ edges plus
$wu$ would forbid the selection. There are at most $2|X|$
shortcuts. Otherwise peeling degree at most two leaves minimum
degree three. The nonbacktracking paths of length at most
$r$ from one vertex then have distinct endpoints, more than
$2^{r-1}$ in all. Summing over the levels~gives
\[
 m\le W/16+2r\big(2p+2m/(32r)\big)
     =4pr+p/16+m/4,
\]
so $m<6pr$.

\hd{Paths through common vertices}
Given $e=O(d\ell^4)$ ordered edges and a hop budget
$b=O(\ell^2z)$, store at each vertex $O(\ell)$ paths of at most
$(\lambda+1)b$ edges, $\lambda=\ceil{\log(2d)}$. For any
edge prefix and any pair at distance at most $b$ in that prefix,
two stored paths in the prefix have the same~endpoint.

Begin with all vertices in $A_0$. At level $i$ each vertex has
one initial path to $A_i$ or none, starting at level zero with
the empty path. Extend by up to $b$ edges before such an
initial path and keep the $h=256\lambda$ distinct endpoints
of least bottleneck rank, or all if fewer. Choose $A_{i+1}$
as below. Keep the entries strictly before the first hit on the
new set and forward that hit as the next initial path. At a
given edge threshold use the last level at which either queried
vertex has a qualifying initial path. Both can reach its endpoint
by the rule, and neither has a qualifying hit. Since full lists
are hit, both keep that~endpoint.

To choose the new set let $r_v$ count paths already kept and
$\Psi=\sum_v2^{\lfloor r_v/16\rfloor}$. With $h$-wise independent
inclusion of probability $1/8$, the added count $p_v$ has
$\Pr(p_v\ge j)\le(7/8)^j$. Since $2^{1/16}<17/16$, the expected
new potential is at most $32\Psi$. Choose an outcome with
$\Psi_{\rm new}+128\Psi |A_{i+1}|/|A_i|\le48\Psi$.
Then sizes halve and every accumulated count is below
$16(1+\log d+(\lambda+1)\log48)<h$, proving the full-list~condition.

For determinism assign each vertex a binary vector
of length $\ceil{h\log(2d)}+1$ avoiding sums of fewer than $h$
earlier vectors, by exhaustive common precomputation. Three
uniform linear forms all zero give the required sample. Fix
their bits by conditional expectation. The ordered list, counter
and current seed prefix fit $O(\ell^2)$ bits. Enumerating all
continuations in the common table gives exact conditional means
after multiplying by $|A_i|$ times the number of~seeds.

Each relaxation combines old lists and those of neighbors after
prefixing an edge, keeps a minimum for each destination and
truncates. If a qualifying endpoint is missing at the source of
a transition, there are already $h$ qualifying distinct endpoints
there. This proves truncation by induction at every threshold.
Packed joins with back pointers cost $O((1+(d+e)\ell^2/L)\ell)$
per step. The $O(\ell)$ levels of $b$ steps and the $O(\ell^2)$
bit choices per level~cost
\[
            O(b\ell^2+(d+e)b\ell^4/L+\ell^4+d\ell^5/L).
\]
Trace retained paths in reverse layer and step order by packed
joins. A request passes to a single predecessor, so there are
$O(d\ell)$ per step. Pad paths and attach the fields as in
Lemma~\ref{lem:dense-row}.

\hd{Scales and batches}
Among absolute values of signed sums of at most $K$ terms from
$M'$ constants there is a list of $O(M'\log(2+M'K))$ positive
scales approximating from below within factor two. Select the
least remaining value exceeding twice the previous selection.
Each selected value exceeds the sum of its predecessors. Thus
$m'$ selections give $2^{m'}\le(2m'K+1)^{M'}$ by their distinct
subset~sums.

For factor $1+\xi$ the same greedy construction
costs $O(1/\xi)$ times as many by taking subsequences. Include
zero and write $\Delta(v)$ for the largest listed value
at most $v$. For
$W>0$ store $\delta=\Delta(\Lambda^{16}W)$ and, if
$\delta>W/\Lambda^{100}$, the integer
$\lfloor\Lambda^{300}W/\delta\rfloor$. For an admissible
constant $v\ge0$, $\Delta(v)>\delta$ implies $v>\Lambda^{16}W$.
Otherwise $v\le2\delta$ and these fields determine $v/W$ to
error $\Lambda^{-90}$ by lookup, using zero when the integer
is absent. Integer multiples and dyadic comparisons suffice.
Precision exponents may be increased by fixed~factors.

For a sorted list of up to $M_*=L^{O(1)}$ positive actual
lengths, approximate each adjacent ratio $b/a\le1$ by
$(1-1/T)^p$, $0\le p\le T^2$, with
$T=\roundup{100(M_*+1)\Lambda^{200}}$. Locate
$\lfloor T^2b/a\rfloor$ by doubling and comparison and choose the
power in a common rational table. Error is at most $2/T$,
so prefix sums of exponents recover all ratios up to error
$\Lambda^{-200}$ by telescoping~products.

In a batch of insertions
keep the new sorted list in a short word and record for each
insertion its adjacent old items, their prefix sums and the two
connecting exponents. Old-new queries use the old neighbor in
the required direction. Merging the lists inherits every adjacent
exponent and recomputes prefixes by packed operations. Zeros
are~separate.

For the top block algorithm of Lemma~\ref{lem:dense-row} the
endpoints available at a query are the two blocks and endpoints
of current-batch edges. A path of at most $b$ records alternates
new edges and old subpaths. Replace each old subpath by two
stored paths to a common vertex with no larger bottleneck. A
lookup minimizes the bottleneck over up to $b$ such transitions.
There are at most $2(\lambda+1)b^2$ underlying steps, below
$\Lambda$ for large~inputs.

With $P$ their signed atom sum and
$W$ the greatest length, the signed residual sum divided by $W$
is obtained to error $\Lambda^{-80}$ by the ratio table. This
justifies the relative comparison in the selection rule, including
the case $\Delta(|P-t|)>\Delta(\Lambda^{16}W)$ where the
constant alone decides. At a completed block pair add the final
rank of each possible bottleneck by a join after sorting the
actual lengths. There are $O(h\ell)$ such fields per block pair
for top block width $h$, and they take $O(\ell)$ bits~each.

\hd{Short final codes}
For a pair set $A_{xy}$ equal to its distance from the given
threshold set. The archived path has $W\le\Lambda^{10}A_{xy}$.
Give the pair comparison length
$2\max\{\min_t\Delta(|P-t|),\Lambda^{16}W\}$,
between $A_{xy}/2$ and $\Lambda^{28}A_{xy}$.
These lengths can be ordered by scale predecessor and the
final ranks just described. Run the common-vertex construction
with $b=1$ on this implicit complete graph. A block-pair lookup
updates all truncated lists in a receiving block from the
sending block and its archived~code.

Each vertex's temporary
list uses $O(\ell\kappa)$ bits, and each step reads the preceding
step's lists. The cost is $O((1+d/h)^2\ell+d\ell^3)$ including
the seed choices. On retained paths only, recompute the nearest
original threshold per step by binary search, obtaining a true
signed residual. The stitched path of minimum comparison
bottleneck has all residuals at most $\Lambda^{30}A_{xy}$.

Store per step its threshold name, sign, order and ratio data
in $O(\ell)$ bits and per path its bottleneck order and a scale
for the maximum true residual in $O(\ell^2)$ bits. The scale
list now uses only $O(\ell)$-term sums of original~thresholds.

At an endpoint lookup choose the largest true residual as unit.
A nonzero unit makes the normalized absolute difference from
each threshold at least $\Lambda^{-30}$, so the preceding
ratio test is exact. For zero use only the atom sum. The same
argument with increased fixed precision works on six concatenated
paths whenever the corresponding residual bound holds. Sorting,
binary searches and scales on $O(d\ell^2)$ retained steps cost
$O(d\ell^3)$.

\Needspace{10\baselineskip}
\subsection{Reducing the quadratic row cost}\label{db:reduce}
We finish the proof of Lemma~\ref{lem:dense-row} by reducing
the exponent in the quadratic term $d^2\ell^{g_i}/L^2$.
Start with $g_0=15$ and set $g_{i+1}=g_i-1/3$ until $g_i=2$.
Each reduction divides the row into $\Theta(\ell^{1/3})$ groups.
We compute a code inside each group, then a common code on a
small set of representatives. Pairs unresolved by these codes
are sparse enough to handle in small~rows.

\hd{Induction hypothesis}
The code gives a signed sum of $O(\ell)$ thresholds
and $O(\ell)$ true residuals, each at most
$\Lambda^{c_i}A_{xy}$ in magnitude, $c_0=70$,
$c_{i+1}=3c_i+40$. Each stored step uses at most five original
thresholds. We also maintain an approximate length table, with
one ordinary and at most one supplementary edge per pair, whose
minimum lies in $[A_{xy}/2,\Lambda^{c_i}A_{xy}]$.

Order keys use $O(\ell)$ bits. Ordinary edges are implicit
between blocks of width $w_0=\Theta(L/\ell^3)$ initially,
$w_1=\Theta(L/\ell)$ thereafter. At level zero use the
short final codes with comparison lengths defined as above
using $\Lambda^2$ instead of $\Lambda^{16}$. All required
scale keys now have $O(\ell)$ bits by the scale count.
Rows of length at most $8\ell^3$ can always use level~zero.

On rows of at most $O(\ell^3)$ positions a useful
auxiliary construction costs $O(d\ell z^8)$. Use the single
selection rule directly with $r=\ceil{\log(2d)}=O(z)$ and
$q=O(z^2)$. There are $O(dz^2)$ records with
$O(\ell z^2)$ bits per atom or length cell. Here even separate
binary searches or ordinary recursive quantiles using linear
selection in each request class fit the displayed~budget.

The entire row fits one short word. Use the path at completion
before rebuilding final codes, with bottleneck at most
$\Lambda^{10}A_{xy}$. In the landmark version one may have
$s\Lambda^4$ such records with a mask permitting at most $s$
rows per pair. Use the masks only at the last left-endpoint
quantiles. With the same $Q_0=\Lambda^{20}\Pi Q$, the
exception and overlap terms total at~most
\[
        \Lambda^4 s\left(\frac{L^6}{Q_0}+\frac{4}{Q_0^2}\right)
            =o(s/Q).
\]

\hd{Representatives}
For the step from $i$ to $i+1$~put
\[
        f=\roundup{\ell^{1/3}},\qquad k=\roundup{\ell^{8/3}}.
\]
We may assume $d>8\ell^3$. Split the row into $f$ balanced
groups, each of size at least $\floor{d/f}>k$. Within each group take
threshold sets $\mathcal A$ containing zero and all sums of two
target thresholds through any name. Use level $i$ to order the
approximate edges from each position, breaking ties by index
and edge type. Write $w$ for the current block~width.

Fix a rational $0<\varepsilon<1/16$.
At each position we find a prefix of size between
$h=\ceil{k^{1-\varepsilon/2}}$ and $k$. Merge the sending
blocks in a balanced binary tree, including an extra leaf
for supplementary edges. At height $j$ round each prefix count
capped at $k$ down~to
\[
 \{0\}\cup\{\ceil{k^{a/B_j}}:0\le a\le B_j\},\qquad
 B_j=B(j+1)^2,\qquad \sum_{j\ge0}1/B_j<\varepsilon/2
\]
for a fixed integer $B$. Addition and capping preserve a common
factor error. If a positive integer count $n'<k$ rounds to the term
indexed by $a$, take the largest such $a$. Then
$n'<k^{(a+1)/B_j}$, so rounding loses at most $k^{1/B_j}$.
At the $k$th entry the rounded count is at least
$k^{1-\sum_j1/B_j}$ and hence at least $h$ by integrality.
It never exceeds the true count. Take the first key at which
it reaches~$h$.

Store the step function in $O(B_j\ell)$ bits per receiver.
Splitting a receiving block into $O(B_j)$ consecutive parts
permits lookup against two child functions. On a group of
size $d'$ the cost is $O((1+d'/w)^2)$ since
$\sum 2^{-j}B_j=O(1)$. Supplementary edges are sorted by
receiver and key and processed in $O(d\ell^3)$ time. Rescan
block pairs to list the actual prefix members. Removing
duplicates leaves at least $h/2$ distinct~neighbors.

Greedily hit these lists by a most frequent vertex until at
most $d'/k$ lists remain, then hit each remaining list once.
Each greedy step hits a fraction at least $h/(2d')$.
Inverse lists and degree buckets implement this in $O(dk)$.
The representative set $C$ over all groups has~size
\[
 |C|=O(d\log(2k)/h)=O(dk^{-1+\varepsilon})=O(d/\ell^{5/2}).
\]
Write $X_x=X_{a_x}+P_x+e_x$ for a hit $a_x$, nearest
$\mathcal A$ threshold $P_x$ and $\tau_x=|e_x|$, or take
itself for a representative. For any $k$ other same-group
positions $S$, by comparison with their $k$ shortest~edges,
\begin{equation}\label{db:tau}
            \tau_x\le\Lambda^{c_i+4}
                    \max_{y\in S}A^{\mathcal A}_{xy}.
\end{equation}
On $C$ use the preceding complete code with thresholds
$\mathcal C$ containing all $t-P_x+P_y$ for target $t$ and
possible choices of representatives and offsets. Both families
still have $\Lambda^{O(1)}$ thresholds. Write $P$ for the
representative path sum plus offsets and $W$ for the maximum
of $\tau_x,\tau_y$ and its step residuals. Then with $c=c_i$,
\[
        W\le\Lambda^c(|X_x-X_y-t|+\tau_x+\tau_y).
\]
Sort actual residuals and store the ratio fields as above.
Set $\eta=\Lambda^{-2c-14}$. For $W>0$ report a pair if
any normalized estimate is within $2\eta$ of zero, with error
below $\eta$. The remaining signs are exact. A reported pair~satisfies
\[
    |X_x-X_y-t|\le\Lambda^{-c-10}\max(\tau_x,\tau_y),
                   \qquad \max(\tau_x,\tau_y)>0.
\]
For $W=0$ use the exact sum. Group positions by representative,
in batches of $w_0$ representatives and at most $w_1$ positions
per block, repeating codes as necessary. The number of blocks
is $O(1+d/w_1)$ and their pairs are processed by~lookup.

\hd{Handling the reported pairs}
In the undirected graph of reported pairs, repeatedly remove a
vertex $x$ if fewer than $k$ other vertices in its group share
a neighbor with $x$. This counts adjacent vertices as well.
If a nonempty graph remained, take $x$ maximizing $\tau_x>0$.
For each of $k$ such vertices, adding the two witnessing
thresholds gives error at most $2\Lambda^{-c-10}\tau_x$,
contradicting~\eqref{db:tau}.

Charge a removed edge to its surviving endpoint $y$. When $y$
first loses a neighbor $x$ in a given group, all its other
neighbors in that group share $y$ with $x$. Hence $y$ loses
at most $k$ neighbors per group. There are at most $dfk$
reported~pairs.

Separate the edges by unordered group pairs. In each, first
peel degrees at most $D_*=\roundup{\ell^{3/2}}$ and handle
their incident edges individually, $O(dfD_*)=O(d\ell^{11/6})$
in all. Otherwise take a maximum-$\tau$ vertex. Its two-step
neighbors including itself form a set of size at most $k$
by the same argument. Group its neighbors in batches of $k$,
adjoin this set to every batch and remove all its~neighbors.

Every removed edge belongs to a resulting small row. Assign
it once by a mask. Removing $a$ neighbors costs length $O(a+k)$,
so total small-row length is $O(df+dfk/D_*)=O(d\ell^{3/2})$.
Preorder by $\tau$, keep a queue of low degrees and scan
incident lists only on removal using twin pointers. This takes
$O(df\ell+dfk)$ time. Individual binary searches and the
small-row construction together cost $O(d\ell^3)$.

Use ordinary lengths $2\max(\min_t\Delta(|P-t|),\Lambda^2 W)$.
These are at least $A_{xy}/2$ and at most $\Lambda^{2c+18}A_{xy}$
unless reported, by the normalized test. Add one supplementary
edge for a reported pair by exact search or the small-row
formula of the same kind, of length between $A_{xy}/2$ and
$\Lambda^{14}A_{xy}$.

To build the next full code use only
supplementary edges, edges to representatives of length
$\tau_x$ and complete representative edges with the same
formula on their $\mathcal C$ path sums. A nonreported pair
has a three-edge path with each length at most
$\Lambda^{3c+20}A_{xy}$ since $W\le A_{xy}/\eta$.
A reported pair has its supplementary edge. Original thresholds,
offsets and representative thresholds use at most one, two
and five input thresholds. Recover them anew by binary search
only on retained~steps.

The comparison keys come from the common scale table and the
sorted actual lengths, including $O(d\ell^{3/2}z^3)$ small-row
lengths. Positioning and sorting them costs $O(d\ell^3)$.
Use the common-vertex construction with budget three, implicit
updates on representative blocks of width $w_0$ and packed
joins for the other $O(d\ell^3)$ edges. The time~is
\[
 O\big(\ell(1+|C|/w_0)^2+(1+d\ell^5/L)\ell^2+d\ell^3\big)
         =O(d\ell^3+d^2\ell^{g_{i+1}}/L^2).
\]
Indeed $\ell(|C|/w_0)^2=O(d^2\ell^2/L^2)$ at every step.
Actual residuals cost at most twice the lengths. The same scale construction gives the next
codes with the stated $c_{i+1}$ and $O(\ell^3)$~bits.

\hd{Landmark induction}
Use the same pair count $\Pi$ as above. Put
\[
          Q_0=\roundup{16Q},\qquad Q_T=\Lambda^{20}\Pi Q_0^2 .
\]
Use $Q_T$ quantiles of each true difference for the analysis.
Obtain group thresholds by the preceding
landmark algorithm with order larger than the total number of
two-threshold sums times $f\Lambda^{20}$. If the group distance
exceeds the distance to any required sum, that sum shares the
open gap of the true value. Thus at most $s/\Lambda^{20}$ rows
fail simultaneously over all~sums.

After choosing representatives
apply the same argument to their thresholds, with order exceeding
the count of all $t-P_x+P_y$ times $\Lambda^{20}$. Pool the
$\tau_x$ and representative path maxima in $\Lambda^{C'}$
quantiles, splitting out zero. Use the interval construction of
Lemma~\ref{lem:dense-row} on the bracket of $W$, with
$\eta=\Lambda^{-2c-14}$. The static sums use $O(\ell)$ terms
from the lists already chosen. At relative accuracy
$\Lambda^{-2c-40}$ the scale count and the dyadic slopes
give only $\Lambda^{O(1)}$ possible roots independently of $C'$.
Thus, except on $s/\Lambda^{20}$ rows for large $C'$, any
analysis threshold $t$ in a nonsingleton interval satisfies
$|X_x-X_y-t|\le4\eta W$. Substituting the bound on $W$ gives
the same inequality in $\max(\tau_x,\tau_y)$ as for supplied~lists. Mark intervals
of overlap above $s/Q_0$ as there. Each of at most $Q_0$
selected endpoints per pair loses at most $s/Q_T$ rows
to an open gap. Over all pairs the loss is at~most
\[
               \Pi Q_0s/Q_T=s/(\Lambda^{20}Q_0).
\]
Outside these four exceptions the reported-pair bounds follow
verbatim. If the count or a required two-step set exceeds its
bound, handle the row's marked pairs individually. This costs
$O(s)$ in all since a row has at most $L^6$ pairs.
Take $Q_0$ quantiles separately of individually read true values,
of masked small rows and of unmarked left endpoints including
singletons. Unite the three lists. A gap contains at most
$4s/Q_0$ true values, the fourth term for intervals crossing
its left~endpoint.

Aggregate intervals by the multiplicity of
the two-block codes, write back lists of marked indices and
read them in time proportional to actual output. Each step
uses total recursive row length $O(d)$ and sum of squares
$O(d^2/f+|C|^2)=O(d^2/f)$. This saves the required factor
$\ell^{1/3}$ in the quadratic term. The prefix computation costs
$O(d\ell^3+f(1+d/(fw))^2)$, within the same bound since $w=w_0$
only for $i=0$, and $w=w_1$ thereafter. This completes the~induction.

\hd{Reusing old rows}
For~\eqref{db:renew} prepare two complete codes on each old
row, with landmarks $T^0,T^1$ of orders $\Lambda^{b_0}$ and
$\Lambda^{b_1}$, including zero. We choose the exponents below.
Split the chosen positions of each old row as evenly as possible
into $g=\roundup{\ell^{1/8}z^2}$ groups. Apply the representative
step twice with these same groups and $k=\roundup{\ell^{5/8}}$,
then use the ordinary construction. Write $F'=Fg$.
At any depth stop on $d\le8\ell^3$ positions with the small-row
construction above. Rebuilding by the common-vertex method there
uses $O(z^2)$ steps per position since $\log(2d)=O(z)$, so it
also fits the small-row~time.

At depth $\nu=0,1$, use $T^\nu$ on the old group in place of the
recursive code on two-threshold sums. For a pair let $P$ be the
static part of its old path and $W$ the largest residual magnitude.
If $A^\nu_{xy}$ is the distance to $T^\nu$, then
$W\le\Lambda^{c_*}A^\nu_{xy}$ for a fixed $c_*$. Use keys~for
\[
       2\max\left\{\min_{t\in T^\nu_{xy}}\Delta(|P-t|),
                                                   \Lambda^2 W\right\}.
\]
These lengths lie between $A^\nu_{xy}/2$ and
$\Lambda^{c_*+4}A^\nu_{xy}$. On the old row store the predecessor
of $\Lambda^2 W$ in the scale list and the rank of $W$ for every
possible path maximum, including a bit for equality to a scale.
This takes $O(d\ell^3)$ time on an old row of length $d$.
Repack the chosen positions in blocks of width $w_0$. One lookup
gives the required keys for two blocks. Computing prefixes and
hitting them~costs
\[
    O\left(dk+\sum_{D\ne\varnothing}(1+|D|/w_0)^2\right)
       =O\left(dk+\frac{d^2}{gw_0^2}\right)
\]
where $d$ counts positions before either reduction.
Indeed the initial group sizes have sum of squares
$O(d+d^2/g)$ and can only decrease. Use a nearest old
landmark as offset. In a group
of size at most $k$ take one representative and zero offsets
since~\eqref{db:tau} is vacuous there. At a reduction on $d'$
positions the number of representatives~is
\[
 O(d'k^{-1+\varepsilon}+F')=O(d'/\ell^{7/12})
\]
since $d'>8\ell^3$, $F'=O(\ell^{31/24}z^2)$ and
$(5/8)(1-\varepsilon)>7/12$. After two steps the ordinary linear cost
is $O(dV_r/\ell^{7/6})=O(d\ell^{11/6}z)$.

\hd{Storing just the exceptional pairs}
If an old distance exceeds the distance to a required
two-threshold sum, that sum lies strictly inside the old open
gap of the true difference. In the absence of such a coincidence,
\eqref{db:tau} holds with a fixed enlarged exponent. Use the
translated thresholds on representatives and the numerical
reporting test~above.

At either step take $c$ at least the
exponents for the old keys and the representative code. The
bound $3c+40$ still suffices after that step. For landmark jobs
use the interval test and analysis quantiles of the landmark
induction, with the same order of choices for the lists.
There are at most $dF'k$ reported pairs outside the exceptional
rows. Read them individually, taking their true values for
landmark selection. Unreported intervals contribute their left
endpoints as~before.

For the final supplied lists, the same bound holds on every
induced subgraph, with $d$ replaced by its size. Indeed the
two-step deletion proof applies to any subset. Orient the reports
by repeatedly removing a vertex of degree at most $2F'k$ and
pointing its remaining edges outwards. Use degree buckets and
twin pointers in linear time. Store a nearest threshold and the
true signed residual on each outgoing~edge.

All other pairs use
the offsets and the code of the two representatives. Thus a pair of
position codes specifies a sum with $O(\ell)$ terms and residuals
bounded by $\Lambda^{O(1)}$ times the distance to the supplied
list. This follows on unreported pairs from the numerical test,
even if an old gap coincidence went undetected. For a reported
pair it holds by~construction.

For a pair test at either reduction level, trace each position
to its final representative in the ordinary code. Along this
chain the two reductions add only
$O((1+F'k)\ell)=O(\ell^3/\sqrt g)$ bits per position, including
outgoing reports, since $31/24+5/8+1/16<2$.
Order positions by final representative and cut blocks when
either $w_0$ distinct representatives or $\Theta(w_0\sqrt g)$
positions would be exceeded. Store each ordinary code once per
block in which it~occurs.

The final representative count is
$O(1+d/\ell^{7/12})$ even if we stop after one reduction.
Thus there are $O(1+d/(w_0\sqrt g))$ blocks and each fits one
word. A pair of blocks
suffices by lookup for the reporting test, plus time linear
in the output. Keep the same blocks for later prefix computations,
using the comparison length above from the resulting sum and
maximum residual. These operations fit~\eqref{db:renew}.
Restore position order by local indices when copying out
the individual~codes.

Store indices into the common residual list before copying
the codes. Packed joins then attach new ratio fields whenever
the list is merged. Besides block pairs, all binary searches,
sorting and real operations cost $O(dF\ell^{11/6}z)$.
At a reduction we add $O(d(1+F'k))$ distinct residuals at
$O(\ell)$ cost each, with $F'k\ell=O(F\ell^{7/4}z^2)$.
The ordinary final code on $O(d/\ell^{7/6})$ positions contributes
$O(d\ell^{5/6})$ such residuals, and the small rows contribute
$O(dz^2)$. In particular any later operation costing $O(\ell)$
per distinct residual fits the same~bound.

\hd{Choosing old precision}
At each depth bound by $\Lambda^a$ the number of jobs in one
physical group, the multiplicity of any old row in the new rows
and the number of required sums in each job over all names and
pairs. Choose $a$ separately at each depth. The first bound on
the sums uses only the supplied lists or the analysis quantiles.
After choosing $b_0$, include all translations using $T^0$ when
bounding the second family. Translations involving $T^1$ occur
only in the final ordinary construction. Thus the exponent at
each depth is fixed before choosing $b_\nu$.

A job on fewer than $s_0/\Lambda^{a+20}$ rows can use the ordinary
algorithm. Even allowing $L^{10}$ work per row costs $O(s_0/L^2)$
over these jobs. In any larger job of size $s$, at most
$s_0\Lambda^{2a-b_\nu}\le s/\Lambda^{20}$ rows have a coincidence
when $b_\nu\ge3a+40$, by the old open-gap bounds even for adaptive
choices. Check the report count and, for the supplied lists, the
orientation~bound.

On failure take all true differences for
landmark selection or use the ordinary supplied code. These
failures, including the exceptional rows of the landmark induction,
cost $O(s)$ altogether. The ordinary codes on exceptional rows
also fit this allowance for any subsequent processing of their
residuals. This proves~\eqref{db:renew}.

\Needspace{16\baselineskip}
\section{Maintaining packed offers}\label{db:colgroups}
\Needspace{10\baselineskip}
\subsection{Column groups and rotating offers}\label{db:rotation}

In both directions use physical groups of $B_c=\Lambda^{80}$
columns in fixed order. Inside each row and group use the quantities
in Section~\ref{db:mass} to~set
\[
 P_j=
 \begin{cases}
   \roundup{L^2F_0/\ell^2} & j<j_0,\\
   \roundup{L^2z(1+j-j_0)^4/\ell^4} &j_0\le j<j_*,\\
   \roundup{L^2V_r(1+j-j_*)^2/\ell^2} &j\ge j_* .
 \end{cases}
\]
Cut the original row into consecutive segments of width $P_0$,
keeping these boundaries for $j<j_0$. In each intermediate
stage $j=j_0+t<j_*$ group $Z_t=2^t(1+t)^4$ consecutive initial
segments, allowing a last shorter group. Take just their arcs in $E_j$
and cut each resulting list into segments of width $P_j$.
At $j\ge j_*$ cut the row of $E_j$ directly at width $P_j$.
In the search routines an original segment means one of the
current stage's segments before combining adjacent~ones.

An initial segment always means a segment of stage zero.
There is one entry per actual pair. Work with the original
cost $X_{ij}=w^0_{ij}$ throughout. In each group apply
Lemma~\ref{lem:dense-row}, using~\eqref{db:renew} at the
intermediate stages, to its segments as separate rows with
$Q$ a sufficiently large fixed power of $\Lambda$.
Store the resulting cell codes and names
in words of $K_0=\Theta(L/\ell^3)$ slots. A word of names with its
codes is a signature. The stage list uses consecutive tables of
$K_0$ positions of $E_j$ within each segment, with an editable~mask.

Choose the constant for all short words so any fixed number
of them needed together admits exhaustive lookup in $2^{\epsilon L}$
time per group. Polynomial factors in $L$, and fixed powers of
the number of types, fit the~allowance
\[
             P_{\rm pt}=n_0N^{1/16}L^{O(1)}.
\]
As usual the constants are chosen after fixing the exponents
in the construction. All $O(L/\ell)$ slot capacities below can
be taken to be powers of~two.

A threshold and a difference are ambiguous only if they are in
one open gap. With at most $\Lambda^{300}$ adaptive thresholds
per column pair, the total number of affected segments is at~most
\[
 O(n^2 B_c^2\Lambda^{300}/Q)=O(m_j2^{-64A_j}).
\]
Indeed the maximum gap count uses the total number of segments
of the group, even for a pair occurring rarely.
Since $m_j\ge n^2/\Lambda^{34}$ and $A_j\le74\ell$, we choose
$Q$ so the bound still holds after charging
$\Lambda^{500}$ operations per hit. Preparation takes $O(MF_0)$ initially,
$O(m_jV_r(1+j-j_*)^2)$ at each late stage~and
\begin{equation}\label{db:middlecost}
  O\left(m_j\big(G(1+t)^4+Z_t\ell^{11/6}z\big)\right)
             =O\left(m_jG\,2^t/(1+t)^2\right)
\end{equation}
at each intermediate stage, plus point work. Indeed $t=O(z)$
and $Z_t=O(\ell^{9/8}z^6)\le\ell^{7/6}$. Thus
$P_j\ell^{47/8}/(L^2z^2)=O(G(1+t)^4)$ in~\eqref{db:renew},
and $(1+t)^6\ell^{11/6}z=O(G)$. Also $2^j=O(L)$ in this range
since $GZ=O(V_r)=O(F_0)$. Thus the small jobs charged to
initial segments in Section~\ref{db:reduce} fit the~bound.

\hd{Pooling the input to a code}
Pool all nonempty segments of a physical group by orientation,
threshold job and stage of encoding. In Section~\ref{db:reduce}
run the subgroup jobs jointly before constructing representative
rows. Include all possible names and offsets in the common
threshold sets. Pool reported small rows with masks only at
final~quantiles.

Likewise in Section~\ref{db:short} choose
centers before solving the center rows. Bucket actual jobs
by subgroup indices along the fixed-depth descent, length bound
and role, giving $L^{O(1)}$ classes per physical group over
all rounds. The shared work of Lemma~\ref{lem:dense-row}
including dynamic setup fits $P_{\rm pt}$ with $\epsilon<1/16$.

\hd{Passing masks}
Original pair addresses recover actual costs and arc numbers.
Update marked bits of the two stage-zero tables by original arc
number. At a transfer, for every string of column names maintain
the masks for each destination block represented in it, by a sparse
index built from the current vertex destinations. Pay for all
strings and their masks in the point work. Intersect with the
low masks and use the row~destination.

In the early stages the
segment boundaries stay fixed, so compact in order, carrying codes,
names and class bits. Each step uses an input word or fills an
output word. From stage $j_0$ on explicitly regenerate just the
surviving arcs, using their initial segment numbers where needed.
Keep extraction ranges and old masks to scatter
integer-table masks back in the opposite order. Use the same exact
rounding in both~directions.

Let $p$ count all segments of each participating row and physical
group pair before filtering, including those empty after restriction.
Let $p_{\rm row}$ count these participating pairs. Put
\[
 \alpha_j=
 \begin{cases}
  2^j/P_0 & j<j_0,\\
  2^j/(Z_tP_0)+1/P_j & j_0\le j<j_*,\\
  1/P_j & j\ge j_* .
 \end{cases}
\]
For rows of stage mass $W$ and table capacity $w=K_0$ or
$w=k'=\Theta(L/\ell)$, the segment and table counts~satisfy
\begin{equation}\label{db:words}
 \begin{aligned}
 p_{\rm row}&=O(n_0+(W/k_j)R_j/B_c),\\
 p&=O(p_{\rm row}+(W/k_j)\alpha_j),&
 p_w&=O(n_0+W/(k_jw)).
 \end{aligned}
\end{equation}
Apply~\eqref{db:sizes} to full segments and allow one tail per
row and group. In the intermediate stages each $Z_t$ initial
segments can also give one tail, accounting for $2^j/(Z_tP_0)$
by the original degrees. For the last estimate use $R_j/B_c\le
\Lambda^{-46}$~and
\[
       \alpha_j=O\left(\frac{2^{j_0}}{P_0}+\frac{\ell^4}{zL^2}\right)
                  =O\left(\frac{G\ell^2}{LF_0^2}
                            +\frac{\ell^4}{zL^2}\right)=O(1/L).
\]

\hd{One online search}
With fixed column terms $y_v$, activate each row at most once
with arbitrary $x_i$, close each column at most once, and maintain
a minimum of $x_i+X_{iv}+y_v$ over active rows and open legal
positions, with a witness. Skip rows with infinite activation~label.

On activation, send each table's least
open offer and queue the table at that column. Order the entries
by the signature using thresholds $y_a-y_v$ for $X_{iv}-X_{ia}$.
Handle ambiguous tables explicitly. Ties use column name and
then copy number. Copies of one position have difference zero.
Keep a heap of column minima, including explicit arcs and initial
labels. Decreases take constant amortized time and deletions use
point~work.

At closing take all tables queued at that actual column, across
all types, and compute their minima separately at every still
open column. Temporarily omit $y_v$. Start thresholds $b_v$ at
infinity. In a synchronous round bucket the tables by signature
and remaining mask $S$. In each bucket group successive $r=|S|$
tables into cycles of $r$, assigning each slot to exactly one
table. Scan incomplete cycles fully and retire them. Update $b$
from these scans and the assigned offers, then freeze it. Each
represented column of a complete cycle now has a finite threshold.
A strict improvement over $b_v$ in a table assigned $a$~requires
\[
               X_{iv}-b_v<-x_i\le X_{ia}-b_a .
\]
Keep only slots earlier than $a$ in the common order of
$X_{iv}-b_v$. Scan ambiguous tables separately and merge their
minima after filtering. A complete cycle retains at most
$\binom r2$ of its $r^2$ candidates. After $O(\log(2K_0))$
rounds scan all remaining entries, at most the initial number
of tables. Return the column offers with $y$~restored.

The same proof permits up to $r^2/16$ unresolved unordered pairs,
provided the omissions and comparisons are common to the bucket.
Retain both directions of each such pair, obtaining shrinkage
by $9/16$ or better. All excluded offers are dominated at the
same column forever. Until settlement each table still has a
minimum offer at an open column. This proves correctness through
arbitrary interleavings. For a snapshot activate everything,
then repeatedly take and close a minimum. For a nonnegative
reweighted closure close and settle before activating the
extracted row. Restore the initial costs by removing the~price.

Each activated table settles once. Exhaustive type maintenance
covers incomplete cycles, all changes of open masks and
$O(B_c\ell)$ thresholds per pair. Thus the total time~is
\begin{equation}\label{db:direct}
             O(p_{K_0}\ell+m_j2^{-32A_j}+P_{\rm pt}),
\end{equation}
plus actual offers on the explicit arcs. Direct table operations
never accumulate the temporary differences in output~paths.

\Needspace{10\baselineskip}
\subsection{Wide signatures}\label{db:quotes}
Let $k'=\Theta(L/\ell)$ with a sufficiently small packing constant.
Below write $m'$ for the number of positions on a fixed support,
$D_{\rm in}$ for its input word count and
$E_0=P_{\rm pt}+n^2/\Lambda^{500}$. We first assemble the complete
static comparison pattern on $d\le Ck'$ slots of one segment
for any fixed $C$. Include tests of $X_{ia}-X_{ib}$ against
$t'-t$ for $t\in T_{va}$ and $t'\in T_{vb}$, where $T$ denotes
the landmarks, $T_{vv}=\{0\}$. Prepare codes for this enlargement
separately. Put $C_j=\ell^5$ at intermediate stages and
$C_j=\ell^3 z$ elsewhere. The time to assemble a signature~is
\begin{equation}\label{db:sig}
                         O(1+dC_j/L).
\end{equation}
At intermediate stages combine signatures of $K_0$-slot words
by the exclusive-or rule below, spending one lookup per word
pair. This costs $O((1+d/K_0)^2)=O(1+d\ell^5/L)$. Elsewhere
we use the path structure to save work on word~pairs.

Enumerate the names and the trees of Lemma~\ref{lem:difference},
reading the signs on their path sums. Each slot has
$\Lambda^{O(1)}$ choices for its name and parent, for a total of
$2^{O(k'\ell)}$ candidates. For fixed names and $s$ distinct patterns give each triple
$(i,j,v)$ of a slot pair and cell a binary vector of
$\ceil{\log(2+s^2)}$ bits so that the exclusive-or sums identify
the patterns. Assign successively, avoiding one value for each
pair of patterns whose last differing variable is being assigned.
Enumerating vectors and the inverse table uses the same~bound.

Each slot has $O(\ell)$ paths of $O(\ell^2)$ bits each and
an $O(\ell^2)$-bit directory of distinct endpoints and bottleneck
ranks. Indeed level $i$ keeps endpoints in $A_i\setminus A_{i+1}$,
each at most once. Thus a pair assigned to one endpoint contributes
only once to the exclusive-or sum.
Assign a slot pair to a common endpoint minimizing the
maximum rank, breaking ties by name. Equal copies are handled~directly.

Attach the directory and slot name to each path, packing
$w_*=\Theta(L/\ell^2)$ records per word. Sort by endpoint by
merging sorted words. A merge compares the first remaining word
of each input by lookup, emitting a whole word unless both lists
end. The work is $O(A_0\log(2+A_0))$ on
$A_0=O(1+d\ell/w_*)=O(\ell^2)$ words. For endpoints occurring
at most $w_*$ times process all pairs in a word or two neighboring
words, checking the assignment from the directories. Accumulate
their vectors by~lookup.

There are $O(A_0)$ other endpoints. For each slot choose its best
path to such an endpoint if possible. For every pair of such
endpoints find the best two-path connection through a common
slot. The table of these connections has $\ell^{O(1)}$ bits,
so one lookup per input word updates the whole table. If $x,y$
are assigned a frequent endpoint $t$ and choose $a,b$ respectively,
use the paths from $x$ to $a$, from $a$ through $t$ to $b$
by the two connections, and back to $y$.

Slots $x,y$ themselves
witness the existence of these connections with bottleneck no
larger than that of the assignment. Thus the six-path test of
Section~\ref{db:code} applies, with precision enlarged for the
fixed constants of Section~\ref{db:reduce}. Group $w_*$ directories
and chosen paths per word. Enumerating pairs of these words
costs $O((1+d/w_*)^2)=O(1+d\ell/w_*)$. When $d\le K_0$ use a
single direct lookup. This proves~\eqref{db:sig}.

\Needspace{10\baselineskip}
\subsection{Short records for residual offers}\label{db:short}
In a repeated search some positions are returned by a packed index.
We need $\Theta(L/\ell)$ such positions per word even if they belong
to different earlier tables. The following construction explains how
their comparisons can be~recovered.

\hd{Two levels of storage}
Given $\Lambda^{O(1)}$ original thresholds per pair, let
$A_{uv}^{[b]}$ be the distance of $X_u-X_v$ to the sums along
walks of at most $b$ threshold steps through any names. Use zero
for the empty walk to itself and infinity for a missing set.
Write $A_{uv}=A_{uv}^{[1]}$. Let $k_0=2^{\lfloor\ell/8\rfloor}$,
$I=100$, and $B_0=\Lambda^c$ for a fixed $c$ larger than all
approximation exponents of Section~\ref{db:reduce} by at least ten.
Each position has a short record of $O(\ell)$ bits and an
auxiliary record of $O(k_0^2\ell^2)=o(L)$ bits. They have the
following~properties.
\begin{enumerate}
\item There are nested center sets $C_i$, $0\le i\le I$, from
the whole segment to the empty set. At each $i<I$ the short
record gives a center and a threshold sum for budgets $6i$ and
$6i+2$ respectively. Their residual magnitudes
$\tau_i,\tau'_i$ are within factor $B_0$ of the least possible
to $C_i$ at those budgets. The record gives their actual order
ranks. At zero use the position itself and at $I$ use infinity.
\item Position $x$ stores auxiliary lists $H_i(x)\subseteq C_i$
of size at most $k_0$ such~that
\[
     a\in C_i\setminus H_i(x)\ \Longrightarrow\
                 \tau_{i+1}(x)\le B_0 A_{xa}^{[6i+6]}.
\]
\item Given short records of $u,v$, use any two finite choices
of residual magnitudes $a,b$ whose centers coincide or occur
in the union of the lists of a single available auxiliary record.
The original cell is determined, with possible abstention only
if, for an arbitrarily large fixed $C$,
\begin{equation}\label{db:abstain}
           A_{uv}\le\Lambda^{-C}\max(a,b),\qquad \max(a,b)>0.
\end{equation}
\end{enumerate}

For each required budget use the length tables of
Section~\ref{db:reduce} with the corresponding thresholds, omitting
missing pairs. Whenever $x\in C_i$, include its zero self-key
in the prefix computation and count it toward the cap.
Filter sending blocks by center membership to
choose the least key for each of the first two budgets, and
compute the actual nearest threshold there by binary~search.

For budget $6i+6$ take an approximate prefix as in that section
with cap $k_0$, also computing the exact capped size. If it is
short take everything. Otherwise the prefix has between
$k_0/\Lambda^{1/128}$ and $k_0$ edges and at least
$k_0/(2\Lambda^{1/128})$ distinct centers. Use their names as the
list. Keep this output packed, charging one tail per block pair,
then sort by source and target and remove duplicates in
$O((1+dk_0\ell/L)\ell)$ time on $d$~positions.

The cost of
these operations beyond making the tables is
$O(d\ell^3+d^2\ell^2/L^2)$ in the ordinary construction.
For~\eqref{db:renew} use the blocks grouped by final representative
of Section~\ref{db:reduce}, with one key per pair. Center membership
is just another mask. Processing block pairs and sorting the
packed output fit~\eqref{db:renew}.

If $|C_i|\le k_0$ use that entire set for every list and end.
Otherwise hit all full lists with at most $2p_0|C_i|$ centers,
$p_0=2^{-\lfloor(\log k_0)/2\rfloor}$. For 512-wise independent
choices of probability $p_0$, the count $Y$ on a full list has
mean $\mu=\Omega(\Lambda^{7/128})$ and
$\E(Y-\mu)^{512}=O(\mu^{256})$. In the expansion singleton indices
vanish and each other index contributes an absolute moment
at most $2p_0$. Hence $\Pr(Y=0)\le\Lambda^{-10}$.

Minimize the size plus $d$ times the number of misses by bitwise
conditional expectation as in Section~\ref{db:code}. The expectation
is below $2p_0|C_i|<d$. Each list and the $O(\ell^2)$-bit seed
fit one lookup. Pack the lists consecutively. For every seed
prefix a word contributes its total conditional score by lookup.
This costs $O((1+dk_0\ell/L)\ell^2)$ when $d>k_0$, within
both preparation bounds. Use the chosen centers for $C_{i+1}$,
so $I$ layers suffice. A reachable omitted center was preceded by
a hit in the same order used to choose the next first center.
This gives the second~property.

\hd{Joining through centers}
Use one extra path code for a common list $\mathcal Q$ of all
signed sums of at most $12I+5$ original thresholds, including zero.
For two listed centers $a_1,a_2$ the code represents their difference
as $P+\sum z_j$ with $O(\ell)$ signed residuals bounded by
$\Lambda^{c-5}$ times the distance to $\mathcal Q$. Choose
$Q_*\in\mathcal Q$ nearest to $P$ and write $\Delta=P-Q_*$. Then
\[
 X_{a_1}-X_{a_2}=Q_*+\Delta+\sum z_j,\qquad
 \max(|\Delta|,\max_j|z_j|)
       \le\Lambda^c\min_{Q\in\mathcal Q}|X_{a_1}-X_{a_2}-Q|.
\]
For identical centers use zeros. With $G_0=\Lambda^{C+c+10}$
replace $\Delta$ by a same-sign $\widehat\Delta$ rounding down
in magnitude within factor $1+G_0^{-2}$. The scale argument of
Section~\ref{db:code} on all $O(\ell)$-term sums from
$\mathcal Q$ and, at intermediate stages, the old lists $T^0,T^1$
gives a static list of $\Lambda^{O(1)}$ magnitudes.
Include all $|Q-Q'|$.

Give the short residuals, the $z_j$ and the rounded constants
a common rank and ratio fields of error $1/G_0$ in the segment.
For a positive magnitude $s$ also store the cell of $G_0s$
in the list of $|Q-Q'|$ and, for predecessor $v\ge s/G_0$,
$\lfloor G_0^5s/v\rfloor$, using an empty flag otherwise.
These fields estimate a listed magnitude at most $G_0s$ in
units of $s$ to error $2/G_0$, as follows directly by replacing
$s$ by $v\lfloor G_0^5s/v\rfloor/G_0^5$.

For construction, only
the short choices and the retained steps of the extra path code
need real operations, $O(d\ell^2)$ items sorted and located in the
static list. Use the same predecessor fields on the static list
with a larger temporary precision. Merge all rounded constants
by discrete keys. Adjacent ratios are available between real
neighbors from the original sort, between static values by lookup,
and across lists from the temporary fields, taking a reciprocal
only above one and using zero for a sufficiently small~ratio.

The exponent prefix construction of Section~\ref{db:code} with
temporary precision at least the square of its grid parameter
now suffices. The $O(k_0)$ center codes for each position fit
$o(L)$ bits. A single lookup generates all the center-pair records
as static names and indices into the sorted real list. Packed
sorting, prefix sums and joins attach the ratio fields in
$O(d+(1+dk_0^2\ell^{O(1)}/L)\ell)$ time. This is within
$O(d\ell^3)$ including the real operations. With the subset
codes of~\eqref{db:renew} use one copy of each distinct residual
for the real operations. Their $O(\ell)$ cost per residual fits
that bound, and the lookup still uses $O(\ell^3)$ bits per~center.

For choices $X_u-X_{a_1}=P_1+e_1$, $X_v-X_{a_2}=P_2+e_2$
and original threshold $t$, set $Q=t-P_1+P_2$. It follows that
\[
 Z=X_u-X_v-t=Q_*-Q+\Delta+\sum z_j+e_1-e_2 .
\]
The largest magnitude $W$ among the recorded residuals and
$\widehat\Delta$ satisfies $W\le\Lambda^c(|Z|+a+b)$.
If $W=0$ or $|Q_*-Q|>G_0W$ use the static term directly.
Otherwise estimate $Z/W$ with error at most
$(\#\{z_j\}+6)/G_0$, including $G_0^{-2}$ for the rounding.
Accept signs beyond twice this error. Failure implies
$|Z|\le 3(\#\{z_j\}+6)\Lambda^c(|Z|+a+b)/G_0$, which
proves~\eqref{db:abstain}. If both magnitudes vanish this
inequality implies $Z=W=0$, already handled. On success
the representation also gives
$W\le G_0 A_{uv}$ when all tests succeed using these~choices.

\hd{Recovering most pairs}
For $r\le k'$ slots of one segment only a constant number of
auxiliary reads are necessary to determine all but $\delta r^2$
unordered cells, for any fixed $\delta>0$. Equal copies compare
directly. Treat empty threshold lists as a known cell. Initially
assign the other pairs level $I$. A remaining level-$i$ edge
satisfies~\eqref{db:abstain} with $\tau'_i$ at the two ends,
and at $I$ use the infinite~bound.

Take $C>10(c+1)(I+1)$.
If there are too many pairs one level $i\ge1$ has more than
$\delta r^2/I$. Peel vertices of degree at most $\delta r/(2I)$.
Choose a remaining vertex $x$ maximizing $T=\tau'_i(x)>0$.
Its closed two-step neighborhood $Z$ contains at least
$\delta^2r^2/(8I^2)$ level edges, by counting its neighbors'
degrees. Every $u\in Z$ is linked to $x$ by a threshold sum of
at most two steps with finite error at most $2\Lambda^{-C}T$.

Read the auxiliary record of $x$. For finite $T$ choose, scanning
down from $i-1$, the first $a$ with
$\tau_a(x)<\tau_{a+1}(x)/H_0$, $H_0=\Lambda^{4c+4}$.
Since $\tau_i(x)\ge T/B_0$ and $\tau_0(x)=0$, this exists
and $\tau_{a+1}(x)\ge T/(B_0H_0^I)$. Thus
\[
 \tau'_a(u)\le B_0(\tau_a(x)+2\Lambda^{-C}T),\qquad
 2\Lambda^{-C}T+\tau'_a(u)<\tau_{a+1}(x)/B_0 .
\]
The second choice of each $u$ therefore lies in $H_a(x)$,
using at most $6a+4$ steps. For infinite $T$ take the least
$a$ with $\tau_{a+1}(x)$ infinite and use finiteness of both
concatenations. It suffices to try all $a<i$ and check membership.
Resolve all possible edges in $Z$ at this level and move the
rest down to $a$.

The sum of remaining level indices drops by
$\Omega_\delta(r^2)$ on each read. A common identifier consists
of the short records and the ordered sequence of auxiliary
records, without any long address. A lookup supplies the next
read index and eventually all resolved cells. Apply the partially
resolved rotation of Section~\ref{db:rotation} with $\delta=1/16$.
On each new mask recompute this identifier. A first offer will
use the already sorted position~order.

\hd{Combining adjacent segments}
Combine consecutive groups of $f\asymp\ell/z$ original segments
within each row and physical group, permitting a short tail.
Include zero in the original landmarks, called the lower~list.

Use a larger prefix than the number of segments combined.
Put $k_c=\roundup{\ell^{3/2}}$. In an original segment of
size $d>k_c$ take the budget-six prefix of
Section~\ref{db:reduce} at cap $k_c$, excluding self-pairs.
Bucket by source, marking names with the source index to remove
duplicates in $O(dk_c)$ total time. Each list contains at least
$k_c^{1-\varepsilon/2}/2$ distinct positions. Greedily hit the lists
as in that section in $O(dk_c)$ time. For a hit $a(x)$
choose the nearest budget-six threshold sum $P_x$ and~write
\[
 X_x-X_{a(x)}=P_x+e_x,\qquad \sigma_x=|e_x|.
\]
At $d\le k_c$ take every position itself. If $k_c$ other
positions are reachable in six steps within residual $\xi$,
the hit has key at most the largest of their minimum keys,
so $\sigma_x\le B_0\xi$.

Make one row of centers per group. Take finer landmarks
including zero, called the upper list, and use the ordinary
construction throughout for its short and auxiliary records.
On segments of size greater than $k_c$ the center fraction
$\rho=O(k_c^{-1+\varepsilon})=O(\ell^{-7/5})$
gives $O(\rho V_r)=O(G)$ linear work per original position
even at intermediate stages. The sum of squared row sizes
increases by at most a factor $O(f\rho^2)=O(1)$ by
Cauchy--Schwarz, and the ordinary quadratic coefficient
$\ell^2/L^2$ fits both row~bounds.

A short segment may contribute $k_c$ extra centers. At the
intermediate stages there is at most one such segment per
$Z_t$ initial segments, plus a tail in each row and physical
group. Otherwise only the latter tail is possible.
Their extra cost, using $(a+b)^2\le2a^2+2b^2$, is at~most
\[
 O\left((n_0+n^2/B_c+\ind_{\{j_0\le j<j_*\}}M/P_0)
                                      \ell^{O(1)}\right)
\]
per construction. This fits the linear and point terms since
$m_j\ge n^2/\Lambda^{34}$ and $M/m_j=O(L)$ at intermediate~stages.

Store each center's short record, $P_x$, local addresses and
the numerical record of $e_x$ at $x$. Merge $\sigma_x$ into
the center row's real list at ratio precision $1/G_2$,
$G_2=G_0\Lambda^{2c+10}<G_0^2$, retaining the old rounded
constants. Sorting, merging and taking the quantiles below
cost $O(\ell)$ per distinct real-list entry. For entries
inherited from the center row this is already covered by its
preparation bound. Beyond the block pairs the extra entries, prefix
and chosen offsets cost $O(d(k_c+\ell))=O(dG)$ on an original
segment of size $d$. This proves the same
preparation bounds as in Section~\ref{db:rotation}.

In a mixed table with $r>128fk_c$ slots
read enough center records to resolve all but $r^2/32$ center
pairs. Repeated
centers are permitted as distinct slots in the argument above.
For a resolved pair $a=a(x),b=a(y)$ we have a static sum $P^+$
of constantly many upper thresholds and residuals with recorded
maximum $W_+\le G_0 A^+_{ab}$, where $A^+$ measures distance
to the upper list. The residuals have total recording error at
most $W_+/G_0^2$. For frozen finite column thresholds~let
\[
 D=X_x-X_y-b_x+b_y,\qquad
 \vartheta=b_x-b_y-P_x+P_y,\qquad
 W=\max(W_+,\sigma_x,\sigma_y).
\]
If the center difference and $\vartheta$ share an upper gap,
scan the table explicitly. Otherwise
\[
  D=P^+-\vartheta+\sum r_j+e_x-e_y,\qquad
  W\le G_0(|D|+\sigma_x+\sigma_y).
\]
For equal centers use $W_+=0$. At zero scale use the static
sign. For nonzero scale compare $|P^+-\vartheta|$ with $G_2W$,
estimating the ratio within $2/G_2$ in the bounded case.
The error of the resulting estimate of $D/W$ is at most
$\Lambda/G_2$. If its absolute value is no larger than this,
leave the comparison unresolved. Such a pair~satisfies
\begin{equation}\label{db:mixed}
 |D|\le\Lambda^{-c-3}\max(\sigma_x,\sigma_y),
                   \qquad\max(\sigma_x,\sigma_y)>0.
\end{equation}

For this dynamic ratio test a rounded constant $W$ is static.
For real $W$ take quantiles over all real-list entries in the
physical group, attaching cells during preparation. Locate
$G_2|P^+-\vartheta|$ among the quantiles multiplied by
$j=1,\ldots,G_2^2$ and treat open-gap coincidences explicitly.
To choose the counts first bound the number of possible
$\vartheta$ in one request by $\Lambda^{u_1}$ using all pairs,
lower six-step sums and threshold sets. With $Q$ as in Section~\ref{db:rotation} use $Q\Lambda^{u_1}$
upper~quantiles.

Now bound the number of possible dynamic ratio
tests by $\Lambda^{u_2}$ using all static sums $P^+$ and all $j$.
Use $Q\Lambda^{u_2}$ real-list quantiles. Both exponents
are fixed before the packing constants. The $O(\ell)$ cost per real-list
entry was counted above. Each exception concerns a single combined segment.
Even charging $B_c^2\Lambda^{60}$ per hit fits $O(E_0)$.

Only the lower thresholds enter $P_x$ and hence $\vartheta$.
The center codes use the upper list directly. Thus neither
dynamic test needs the old landmarks of~\eqref{db:renew}.

In the graph of new unresolved comparisons assume that no pair
within one original segment has lower gap ambiguity against
$b_x-b_y$. Remove a vertex when its closed two-step neighborhood
contains fewer than $k_c+1$ distinct positions of its own original
segment. At most
$2rf(k_c+1)$ edges disappear. Charge each edge to
the other endpoint. At the first charge from a given segment
all its neighbors in that segment are already in the two-step
neighborhood of the removed vertex, with at most two copies each.
In a nonempty remainder take a vertex maximizing $\sigma_x>0$.

For each of $k_c$ other positions reached in its segment sum
\eqref{db:mixed} along the one or two edges to it. A lower landmark lies between the true
difference and the threshold, so all are reachable with residual
at most $2\Lambda^{-c-3}\sigma_x$. This contradicts the guarantee
for $\sigma_x$. Thus the unresolved count including center omissions
is at most $r^2/16$. If exceeded, scanning the whole table is
charged to an actual lower ambiguity without having to identify
the~pair.

All decisions are common after freezing. Rotate the mixed
tables for $O(\ell)$ synchronous rounds, deferring any table
as soon as it has at most $128fk_c$ slots. By fixed shrinkage
we can then scan all remaining large tables in time linear
in the initial table count. Split each deferred table by
original segment and rotate the resulting tables directly.
Decreasing thresholds preserve domination. The total cost per
initial table is $O(\ell+f\log(2fk_c))=O(\ell)$.

\Needspace{16\baselineskip}
\section{Integer searches in packed rows}\label{db:integer}
\Needspace{10\baselineskip}
\subsection{Integer searches by peeling and scanning}

\begin{lemma}\label{lem:dense-integer}
Use the integer costs $c'\ge-(W/2)\ind_I$ of Section~\ref{db:grid}
and the two packed orientations of Section~\ref{db:int}.
Here $I$ denotes the designated arcs. Let $s$ be the number of
vertices, $s'\ge s$ the number of available positions,
$e$ the arc count and $t'=\Theta(L/\ell)$ the word capacity.
For dyadic $1\le R'\le L^{O(1)}$ set $B=\ceil{\log(2R')}$.
One can return exact zero-source distances or a simple cycle of
$c'$-cost below $W/8$ times its number of designated arcs
deterministically~in
\[
 O\left(\frac{(\ell+Bz^2)B}{t'}(e+s+ss'/R')
                         +sN^{1/16} L^{O(1)}\right)
\]
time. We allow bounded multiplicity per ordered~pair.
\end{lemma}
\begin{proof}
Use the recursion and correctness proof of Section~\ref{db:int}.
Explicit solves on $r$ vertices cost $O(r^2L^4)$
by Lemma~\ref{sr:int}, since $c'$ in the common unit is
polynomially bounded and a negative $c'$-cycle suffices.
Use a large fixed $C$ and~set
\[
 \begin{gathered}
 \theta=1/128,\quad \beta=1/\roundup{2^{14}B},\quad
 P=(2R'\Lambda)^{20},\\
 J=\roundup{C(\ell+Bz)},\qquad G_*=\roundup{\sqrt\ell+Bz}.
 \end{gathered}
\]
Here $J$ bounds the number of steps needed to peel a ball.
The smaller $G_*$ bounds the work of merging two domains after
a successful diameter test. For $s\le P$ solve
explicitly within the vertex term. Otherwise give each vertex
the fixed~mass
\[
 b_v=1+\deg(v)+\ceil{s'/R'},\qquad H'=\sum_v b_v,\qquad
 \mu_v=1+s b_v/H'.
\]
Thus $H'=\Theta(e+s+ss'/R')$ and $\mu(V)=2s$.
At $|X|\le s/P$ solve the current domain $X$~explicitly.

\hd{Two tests}
In a call on $X$ of mass $m$ peel from the current remainder.
For a prescribed $a>0$ use only arcs of length at most $a$,
where length means $l=(c')^+$. In either direction from
one center let $S,T$ be consecutive closed balls of radii
$ja,(j+1)a$ starting at $j=0$. Put $u=\mu(S)$, $U=\mu(T)$,
$y=\log(m/u)$. Count in $E(T)$ the current short arcs
out of $T$ in the search direction. Stop this direction
if $U>(1-\theta)m$. Otherwise accept $T$~if
\begin{equation}\label{db:ring}
 U\le u(1+\beta\min\{\ceil y,B\})\quad\text{or}\quad
                U^2+E(T)\le m u/P .
\end{equation}
Remove $S$, tentatively recording $T$. If only the second
test applies call $T$ small. When committing a peel recurse on
a nonsmall $T$ or solve a small one explicitly, including its
long~arcs.

A direction succeeds or exceeds the cap within $J$ tests.
Indeed the next ball of mass $Z$ contains all heads counted
in $E(T)$, so $E(T)=O(UZ)$. Failure of the second test gives
$\log(m/Z)\le(y+\log P+O(1))/2$. While $y>4\log P$ this
reduces $y$ by a constant factor every two steps, taking
$O(\ell)$ steps from $y\le\log(2s)$. For $y\ge B$ failure
of the first test gives a constant decrease, and below $B$
it gives a factor at most $1-\beta$ by $\log(1+t)\ge t$
on $[0,1]$. This takes $O(\log P+B\log(2B))$ more steps,
since $y$ cannot fall below $\theta$ while~light.

\hd{Work at all sizes}
Put $D=H'/s\ge s/R'$ and $M_i=2s(1-\theta/2)^i$.
Group nonterminal calls into tiers $M_{i+1}<m\le M_i$.
A scan or probe costs, apart from point~work,
\[
 O\left(\frac{m}{t'}\left(\min\{D,|X|\}
                            +\frac{s'}{t'R'}\right)\right).
\]
Section~\ref{db:int} shows that within a tier calls form
disjoint chains of length at most $h=O(z)$, each using
$O(J+hG_*)=O(\ell+Bz^2)$ scans and probes in total.
It also bounds the sum of child masses raised to $1+\gamma$,
$\gamma=512\beta\le 1/(32B)$, by $(1+1/G_*)m^{1+\gamma}$.

The first calls of the chains in tier $i$ are incomparable
and have depths below $h(i+1)$. Iterating the power bound up
to this antichain gives, on their entering~masses,
\[
 \sum m\min\{D,|X|\}
 \le (2s)^{1+\gamma}(1+1/G_*)^{h(i+1)}
                               \min\{D,M_i\}^{1-\gamma}.
\]
Indeed $|X|\le m$, and both factors on the left decrease down
a chain. Until $M_i\le D$ this is $O(H')$ as $(R')^\gamma=O(1)$
and these $O(B)$ tiers have $Bh=O(G_*)$. Thereafter it decreases
geometrically since $h/G_*=o(1)$. Summing and including the
chain costs gives $O(H'B(\ell+Bz^2)/t')$ for the first~terms.

For the tails use $m>s/P$ at every nonterminal call. The depth
is $O(h\log P)=O(z\ell)$, so the accumulated power factor is
$\exp(O(z\ell/G_*))=L^{o(1)}$. Total nonterminal mass is at most
$sP^\gamma L^{o(1)}$, including nonsmall children at the
size stops by the one-level mass bound in Section~\ref{db:int}.
Since $P^\gamma=O(L^{5/8})$ and $s'/R'\le D$, even $O(J)$ scans
per call charge $O(H'/t')$ for tails. The size stops cost
$O((s/P)L^4\cdot sP^\gamma L^{o(1)})=O(H'/t')$ by the choice
of $P$. This proves the bound without changing the group~width.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Packed integer lengths}\label{db:grid}
An implicit slot stores its original weight with row, column
and one of constantly many class adjustments, plus a mask.
Allow $e_+$ explicit arcs. For $p$ input tables in both
orientations use the codes of Section~\ref{db:rotation},
with $O(m_j2^{-64A_j})$ ambiguous tables even at
$\Lambda^{300}$ adaptive thresholds per column~pair.

\hd{Comparing a batch}
For fixed positive $a$ and inputs $x_i,z_i$ with $z_i$ rational
of numerator and denominator bounded by $N^c$, determine the signs
of $x_i-z_i a$ allowing either answer within $a/N^b$, for fixed $b$.
The cost for $p'$ inputs is $O(p'+N^\epsilon)$ for any fixed
$\epsilon>0$. Precompute the polynomially bounded multiples of
a fixed real needed in this argument by digits of base the largest
power of two below $N^{\epsilon/2}$. Store each digit contribution,
so a query costs constant~time.

Take $D=N^{b+c+6}$, rounding exponents up, and an even $P$ above
$10(b+2c+10)$. If $a/N^P\le d\le a/D$ is found, use
$\lfloor z_i\lfloor a/d\rfloor\rfloor d$, of error
at most $(N^c+1)d$. Otherwise maintain previously found approximations
$|q_jx_j-p_ja|<a/N^P$, $1\le q_j\le D$, in lowest terms, whose
denominators have least common multiple $M$, initially one.
Every addition at least doubles $M$.

For $M<D$ or the final
$D\le M\le D^2$, Bezout's identity gives
$c_0+\sum c_jp_j/q_j=1/M$ with $0\le c_j<q_j$.
Apply it successively and reduce coefficients after each step.
Rebuild $d=c_0a+\sum c_jx_j$ from the original inputs, giving
$|d-a/M|\le O(L)a/N^P$. For $M\ge D$ use
$\lfloor Mz_i\rfloor d$~directly.

Process $L^2$ inputs together. For $k_i=\lfloor Mz_i\rfloor$,
when $Mz_i$ is integral compare with $k_id$ directly.
Otherwise the target lies inside $[k_id,(k_i+1)d]$ by a margin
of at least $a/(2DN^c)$. Outside this interval the answer follows.
For the inputs inside, find the largest distance to a nearer~endpoint.

If at most $a/N^{P/2}$, all signs follow from the
nearer endpoint. Otherwise its witness $x$ is bounded by
$(2+2N^c)a$ in magnitude and is farther than $2a/N^P$ from all
multiples of $a/M$. Apply Euclidean division to $a$ and the
remainder of $x$ modulo $a$ up to the first remainder at most
$a/D$.

For successive remainders $s_i=|q_ix-p_ia|$,
$q_i s_{i-1}+q_{i-1}s_i=a$ by the unimodular updates. Thus the
last denominator is at most $D$. The remainder gives either
the fine $d$ above or a new approximation with denominator
not dividing $M$. Use $O(L)$ divisions by doubling and comparison,
rebuilding from the original pair. Restart just the current batch.
There are $O(L)$ restarts, digit tables cost $N^{\epsilon/2}L^{O(1)}$
in all, and the one precision check per batch costs $O(L)$.
All coefficient bounds are polynomial before~cancellation.

\hd{A common downward grid}
Let $\Delta=\beta/N^4$, $g=64$ or $\Gamma$, and
$\omega\in[0,1)$ a multiple of $\Gamma^{-3}$. Round a nonnegative
value $v$ down to zero or the~grid
\[
       2^i\Delta(1+(j+\omega)/g),\qquad
       0\le i\le7L,\quad 0\le j<g .
\]
Discard from the first point of exponent $7L$ onward. The result
$\mathcal R(v)$ satisfies
$\mathcal R(v)\le v\le(1+4/g)\mathcal R(v)+2\Delta$
when retained, and is at least $(1-2/g)v$ when~positive.

Allow each input to include also a rational multiple of $\beta$
with polynomial coefficients split between the endpoints and class.
Use an auxiliary grid from $\nu\Delta$ to $2^{7L+3}\Delta$ with
$\nu^{-1}$ equal subdivisions per doubling interval, where
$\nu=\Gamma^{-6}$. Within one class compare pairs with zero and
all auxiliary points. This uses at most $\Lambda^{256}$ thresholds
per pair. The row term cancels. Compare the shifted threshold to
the landmarks by clearing denominators once per column pair.
Outside ambiguous tables this gives the minimum slot and the
rounded differences from it by one~lookup.

On these minima and
the explicit arcs use batched binary search on the auxiliary
grid. Use the preceding batch procedure with accuracy less than
$\nu^2\Delta/100$ and step back one additional grid point.
There is at most one ambiguous boundary. The resulting
underestimate errs by at most $6\nu\max(\Delta,v)$ below
saturation. Add each nonnegative rounded difference and round
again. The slot estimate $\tilde v$ is low by at most
$16\nu\max(\Delta,v)$, or is safely above the~cutoff.

Flag a slot when a formal grid point or cutoff lies within
$64\nu\max(\Delta,\tilde v)$ of its estimate. All other slots
round correctly from the estimate. Only constantly many exponents
can matter. For each, at most $g$ choices allow an interval of
shifts of length $O(g\nu)$ each, so the fraction flagging a
given slot is $O(g^2\nu+g\Gamma^{-3})=O(\Gamma^{-2})$.

Count the estimate words by type together with masks, treating
explicit arcs as singletons. Enumerate shifts on these types and
choose the minimum total count for both orientations together.
Resolve flagged and ambiguous slots exactly in $O(L^2)$ each
by clearing denominators. For table width $O(L/\ell)$ the total
time~is
\[
 O((p+e_+)\ell+m_j2^{-32A_j})+n_0N^{1/16}L^{O(1)}.
\]
Indeed the additional exact work on flags is bounded by
$O((pL+e_+)L^2/\Gamma^2)$, and a sufficiently small packing
constant pays for enumerating~types.

\hd{Successive corrections}
Start with $W=D,q=0$. While $W>\sigma$, set
\[
 v=x'+(3W/2)\ind_I,\qquad
 c'=\max\{-W/2,\mathcal R(v)-W\ind_I\}
\]
using $g=64$. On retained~arcs
\[
 c'\le x'+(W/2)\ind_I,\qquad
 16c'\ge15x'+4W\ind_I-30\Delta\ind_{E\setminus I}.
\]
The latter follows from $16\mathcal R(v)\ge15v$ unless rounded
to zero, when the arc is ordinary with $v<2\Delta$.
In units $\Delta/\Gamma^4$ the quantities are integers with
$W$ a power of two. The cycle of Lemma~\ref{lem:dense-integer}
has at least one designated arc and gives $x'(Q)<0$ since
$30|Q|\Delta<W$. Otherwise add the zero-source distances to
$q$.

By the first inequality this halves the deficit, also on
discarded arcs because $v\ge N^3\beta$ there and the correction
has magnitude at most the vertex count times $W/2$.
After $O(\ell)$ halvings round $x'+\sigma\ind_I$ with $g=\Gamma$
and add $\beta\ind_I$ for retained arcs. Assign discarded arcs
length $N^2\beta$. This proves~\eqref{db:length}.
The common unit is used only for arithmetic on integer~corrections.

\Needspace{10\baselineskip}
\subsection{The integer recursion}\label{db:int}
Use the parameters and ball tests of Lemma~\ref{lem:dense-integer}.
Solve induced domains $(X,d)$ in costs $c'$ with lengths
$l=(c')^+$, starting at $d=\roundup{s}W$. As in
Lemma~\ref{ra:half}, save returns of length at most $d$ on
each decrease and inherit them otherwise. They may leave $X$.

Apply Lemma~\ref{lem:count} at $\delta=W/2$, $\epsilon=W/8$,
$z=w_*=c'-(W/8)\ind_I$. Every nonpositive walk then has
length at most $4d$ or yields a negative simple $w_*$-cycle
by count above $8d/W$, even before the first decrease.
At $d<W/8$ close a negative arc by its return. Return zero
if all costs are nonnegative. Rebuild witnesses locally at
the stated size~stops.

\hd{Peeling and probes}
A probe at $q$ peels with $a=q/(4J)$, stopping as soon as
the remainder $Y$ has mass at most $(1-\theta)\mu(X)$ or both
directions from one center exceed this cap. In the latter
case the two $q$-balls in the full domain $X$ also exceed the cap,
and we call the probe successful. On failure no set in $X$
of mass above $(1-\theta/2)\mu(X)$ has internal diameter
at most $a$. Indeed the first removed inner ball meeting such a
set has its outer ball containing the set, since paths of length
at most $a$ use only short arcs. Without such a removal the
remainder could not drop below the~cap.

First probe at $q_{\rm hi}=d/128$. On failure commit these peels,
retaining $d$ for their children and the remaining domain $Y$.
On success discard all tentative peels. We will instead split
the entire $X$ at a successful radius chosen as follows. If
$q_{\rm hi}>W/128$, probe at dyadic exponents below
$q_{\rm hi}$ with gaps $1,2,4,8,\ldots$, stopping at a failure,
with a virtual failure at $W/256$. Bisect the last interval
retaining opposite outcomes until adjacent. No monotonicity
is needed. For the resulting success $q$ (or $q=q_{\rm hi}$
if $q_{\rm hi}\le W/128$), either $4q<W/8$ or the probe at
$q/2$ failed. The probe count is
$O(1+\log(1+\log(q_{\rm hi}/q)))=O(\ell)$.

With its successful center $v$ let $C(r)$ be the intersection
of the two $r$-balls in $X$. Choose $r=q+iq/G_*$ in $[q,2q)$
with shell $C(r+q/G_*)\setminus C(r)$ of mass at most
$\mu(X)/G_*$ by disjointness. Recurse~on
\[
           (X\setminus C(r),d),\qquad(C(r+q/G_*),4q).
\]
The first child has mass at most $2\theta\mu(X)$. The second
has returns through $v$. No ordinary merge is needed on this
successful~branch.

\hd{One scan}
Use the ordered scan of Lemma~\ref{ra:half}, reverse peels
first chronologically, then $Y$, then forward peels in reverse.
A peeled $T$ has primary set $S$. Close labels by child prices
$p$ from entering keys $A_v-p_v$, adding $p_v$ back on settlement.
Keep strict improvement pointers to the entering walk or an
earlier settlement. Modify the intermember relaxations as follows,
using snapshot~inputs.
\begin{itemize}
\item After a reverse member send from its primary vertices
along all outgoing arcs. Receive pending offers when a vertex
next enters a member or the scan ends.
\item Before closing a forward member receive pending offers
there, then take offers along all arcs entering its primary set
from visible~labels.
\end{itemize}
In a two-child merge just close both sets in the displayed order.
Finish either scan by full simultaneous relaxation, retaining
old~labels.

In an ordinary scan, where $a=d/(512J)$, any walk of length at
most $a$ propagates.
At the first peel meeting the walk in $S$, a forward peel
takes the suffix from that visit into $T$, with entry at
a primary vertex after the prefix has propagated inductively.
A reverse peel takes the prefix through the last such visit,
so the pending exit offer from that primary vertex arrives
in time. The piece and connector argument of Lemma~\ref{ra:half}
now needs at most $1+4d/a=O(J)$~scans.

In the two-child merge consider the part between the first
and last visits to $C(r)$, if any. At cost above $4q$ replace
this part for comparison by a route through $v$ of length
and cost at most $4q$. Otherwise apply Lemma~\ref{lem:count}
to this part with both the cost and return bounds equal to
$4q$, using the return through $v$. It either gives a negative
$w_*$-cycle or bounds the length by
$4q+(W/2)(8q/(W/8))=36q$.

An excursion between visits to
$C(r)$ leaving $C(r+q/G_*)$ has length above $q/G_*$ by the two
directed triangle inequalities. Use the second child between
visits except on these excursions, using the first for their
interiors and for the initial and final outside parts. There are at most
$36G_*$ excursions and $72G_*+2$ switches. A switch costs at
most one further scan by using the final~relaxation.

Perform $2^{16}J$ scans in an ordinary merge or $128G_*$ in
a two-child merge. Test feasibility
by one further snapshot without changing the labels. Feasible labels are
exact by realization. For a violated arc append it to the
realizing walk at its tail. This gives a nonpositive walk
beating the final label. The preceding proofs applied to
this walk produce a certificate, since a no-dearer walk
propagated within the scan limit is~impossible.

\hd{Mass and depth}
Only the second child of a successful split can stay in the
same tier of Lemma~\ref{lem:dense-integer}. Follow such a
chain from its first success $q_1$. If the probe at $q_1/2$
did not fail, the second child is terminal. Otherwise for
every later success $q$ with another child in this tier,
enlarge that child by the paths witnessing its two~balls.

Each added point can reach the center and be reached from it
within $4q$ by following its path and the return at the endpoint.
The enlarged set lies in the first domain, has mass greater
than $(1-\theta/2)$ times that of the first domain, and has internal diameter
at most $8q$. By failure at $q_1/2$, $q>q_1/(64J)$.

Successive radii drop at least 32-fold. Hence each chain has
length at most $h=\ceil{\log(64J)}+2=O(z)$. Apart from the
first and last calls all exponent searches have
$q_{\rm hi}/q\le64J$ and thus use $O(1+\log\log J)=O(G_*)$
probes. Each such call uses $O(G_*)$ scans including the merge.
The two ends need at most $O(J)$ scans and probes, counting
the ordinary merge only on failure. This proves the chain
bound including chains of one~call.

Put $\gamma=512\beta$. The first test in~\eqref{db:ring} gives
$U^{1+\gamma}\le u m^\gamma$ since $y\ge1/128$ and
$(1+\gamma)2\beta\ceil y\le\gamma y$. The remaining domain
satisfies the same estimate with equal inner and outer masses.
Omit small balls from this accounting. For a successful split
the shell adds at most $m/G_*$ to total mass. Thus in either
case the sum of child powers is at most
$(1+1/G_*)m^{1+\gamma}$, and their plain mass sum is $O(m)$.

\hd{Packed scans}
In both orientations group $t'^2 R'$ consecutive positions.
Pack local names, cost classes and flags in $O(t'\ell)$ bits
per word with one tail per row and group. Keep back pointers,
row directories by group and lists of nonempty groups.
At each represented group tabulate induced slot masks by
word type from point membership, rebuilding on changes.
Test negative and short arcs likewise. Filter and concatenate
in order by lookup, consuming or filling a word each time.
Scanning rows $Z\subseteq X$ costs, apart from point~work,
\[
 O\left(\frac{\mu(Z)}{t'}\left(\min\{H'/s,|X|\}
                                  +\frac{s'}{t'R'}\right)\right)
\]
by the original degree sum or current distinct neighbors.
Scan each nonsmall child's own rows in the parent to build
both orientations and directories, paid by the child mass
sum. At a size stop enumerate nonempty words explicitly in
at most quadratic time in the remaining vertex~count.

Per group and word type store the minimum activated actual
label and minimum arc cost minus head price among open slots,
both with witnesses. Their sum is the exact proposed key.
Activation needs one constant amortized decrease per word
in the heap including all initial keys. Settlement deletes
the initial key and rebuilds the group's type minima and
heap keys. As at initialization, scanning all types and local
columns in a represented group costs $N^\epsilon L^{O(1)}$
per point for any fixed $\epsilon>0$ by choosing the packing
constant~last.

For pending sends activate each reverse primary once, reading
a column by checking its types at point cost. For incoming
offers use transposed words with minimum visible label plus
cost per type, rebuilt at the same point rate on each label
change. Only primary vertices scan whole parent rows in these
extra~operations.

\hd{Growing the balls}
During peeling keep separate short lists. At settlement
compact by group against permanent deletions, unlink empty
groups and count surviving slots to obtain $E(T)$. Include
settled targets still present and settle all ties at the radius.
Maintain separate open masks and type minima across searches,
undoing temporary settlements and retaining primary deletions.
Initialize active minima and heaps~sparsely.

Interleave
directions by operations, so the loser costs at most the
winner plus one step. Pay for a heavy pair once per probe. Keep the original rows
and log writes during tentative peels. Undo them in reverse order
at the end of a probe, retaining the peel descriptions on
commitment. The complete pair of balls needed for a successful
split is computed on the restored domain in one further scan. Charge radius tests to settlements or the first
empty~layer.

At nonsmall successes the sum of the $U$ is $O(m)$ by the
first test, so the scan bound pays directly. At small
successes each scanned word containing a live arc costs one
unit against $E(T)$. An entirely dead full word deletes
$t'$ slots, and a dead tail can be charged to a surviving
slot of its group or the final deletion of that group.
Thus stale work costs at most a constant number of initial
scans in all. Over small~successes
\[
                  \sum_T (U^2+E(T))\le m^2/P .
\]
For a small child list all its pairs explicitly from the
original domain, using a directory of nonempty groups and
at most $O(1+t'R')$ words per pair. Its explicit solve
by Lemma~\ref{sr:int} and its internal closures each fit
$O(U^2(L^4+t'R'))$. The displayed sum pays even these
costs within one scan, since
$m=O(R'\min\{|X|,H'/s\})$ by the mass formula,
so $t'R'(L^4+t'R')=O(P)$ suffices.
This bound is per scan or probe, as~required.

At most $m$ small balls have $O(m^{3/2})$ points together
by Cauchy--Schwarz. Others have $O(m)$. Initialize, select shells
and publish visible labels only at this rate, once per settlement
or snapshot, reading pending offers on entry or scan end.
Thus all point work including heap and mask changes and tracing
one final walk is $O(s^{3/2}N^\epsilon L^{O(1)})$ by mass and
depth. Each occurrence contributes at most one simple closure
leg per scan. For $\epsilon<1/32$ this fits the vertex term
below $s=N^{1/16}$ and $O(H'/t')$~above.

\Needspace{16\baselineskip}
\section{Sharing samples across searches}\label{db:samplework}
\Needspace{10\baselineskip}
\subsection{Deterministic samples for many searches}\label{db:samples}
We give the counting argument separately. A target is an ordered
set of $d$ slots in one original segment. For a batch of $t$ targets
of the same power-of-two size $d$ use a dyadic width $w$
between $k'/f$ and $k'$, with $w\le d\le 2(k')^2$. The
ordering used to measure loss can be decided after~sampling.

It is either a column order or the order of $X_{iv}-b_v$, with
infinite $b_v$ first and ties by name and copy. A target may have
a trigger specified by $O(k')$ column names, shared in each type.
For given names the order is common in the sense that the same
$b$ and tie rules apply. There will be at most $B_c+1$ orders
per physical group. All type keys include the physical group
and the trigger where needed. The total number of targets at a
fixed height and boundary is at most $O(n^2)$.

\begin{lemma}\label{db:sample}
Samples of $O(w)$ distinct slots can be chosen so that
the sum of the numbers preceding the first sample is
$O(td/w)$ plus exceptions, simultaneously for such adaptive
orders. The preparation apart from point work costs
$O(t(d/w)\ell^{O(1)})$.
\end{lemma}
\begin{proof}
We charge partial cycles, type bookkeeping and ambiguities~to
\[
                   E_1=n_0N^{1/32}L^{O(1)}+n^2/\Lambda^{700}.
\]
The powers have slack for polynomial factors in $\ell$ and the
$O(L^{O(1)})$ families below, with at most $\Lambda^{40}$
amplification of the second term. In particular we may charge
all local counts, including quadratic counts, to a touched
segment. A type encountering an ambiguity contains that pair
in every occurrence. All counting is on complete original
cycles before charging exceptions. The algorithm never samples
from a family left over after~removals.

\hd{Initial samples}
Use a binary tree of $w$-slot leaves. At each parent combine
the two samples of size $w$, bucket by their joint signature
and cycle through all $w$-subsets of the $2w$ positions. The
parent keeps its assigned subset. Each short signature suffices
to recover the order on the union except at ambiguous types.
For any ordered prefix $A$, union $D$ and chosen subset $S$,
\begin{equation}\label{db:prefix}
 |D\cap A|\le2|S\cap A|+C\sqrt{\ell |D\cap A|}
\end{equation}
fails on at most a $\Lambda^{-1000}$ fraction of each complete
cycle, simultaneously over the orders and prefixes, for a
large fixed $C$. Indeed under independent half choices on $a$
prefix positions, the lower exponential moment is bounded by
$\exp(-ta/2+t^2a/4)$ for $t\ge0$. Set $t=C\sqrt{\ell/a}$.
Conditioning on size $w$ costs a factor at most $2w+1$, and
there are at most $(B_c+1)(2w+1)$ comparisons. Charge the
entire tree for a failure or incomplete cycle. In an uncharged
tree let $n_j$ count positions preceding the first root sample
among all samples $j$ levels down. By~\eqref{db:prefix},
\[
 n_0=0,\quad n_{j+1}\le2n_j+C\sqrt{2^j\ell n_{j+1}},
 \qquad \sqrt{n_{j+1}/2^{j+1}}\le\sqrt{n_j/2^j}+C\sqrt{\ell}.
\]
The initial loss is therefore $O((d/w)\ell^3)$ per target.
The same estimate applies at any internal node. This initial
construction only requires $w\le k'$ and $w\mid d$. In particular
it applies at width $K_0$ in the small groups~below.

\hd{Improvement round}
Let $S$ now be the accumulated sample. The active set $A_v$ of
target $v$ consists of the positions before its first sample.
The algorithm does not know this set. Include $S$ in the joint
signature of each type, so that membership and relative order
on tested tables are common after the order is fixed. For a
power of two $r$ with $w/r=O(\ell)$ partition each target into
$\gamma=d/r$ tables of size $r$. Write
\[
                 \mu_v=|A_v|/\gamma,\qquad M_1=\sum_v\mu_v.
\]
We will add one table to $S$ in each target, obtaining
\begin{equation}\label{db:improve}
                   \sum_v\mu'_v\le (3/4)M_1+O(t+E_1)
\end{equation}
at the same~normalization.

First choose a constant sequence of matchings on the table
indices so that averaging matched pairs contracts every zero-sum
vector in Euclidean norm by a fixed factor $\eta<1$. Use the
constant-degree graph of Section~\ref{dc:group} (Lists of walks)
on the next allowed size, mapping vertices cyclically onto the
$\gamma$ indices. Its mean-zero norm bound, applied to a vector
constant on the preimages of each index, gives
\[
       \sum_{ij}(x_i-x_j)^2\ \ge\
       c\min_a\sum_i(x_i-a)^2
\]
for an absolute $c>0$. Indeed every index occurs at least once
in the lifted variance and the sum on the left counts edges
with multiplicity. Each index has constantly many preimages.
Color nonloops greedily into constantly many matchings.
Each averaging is an orthogonal projection whose squared
displacement equals half the sum of the current squared matching
differences. The initial matching energy is at most twice the
current energy plus four times the squared displacement so far.
Summing and applying Cauchy--Schwarz to the constant sequence
bounds the full initial energy by a constant times the total
norm squared lost. This proves~contraction.

For every matched pair of tables redistribute its $2r$ slots
by cycling through all $r$-subsets within each type, giving the
other table the complement. With $a$ active slots the chosen
count has mean $a/2$ and variance at most $a/4$ by negative
pairwise correlation. Thus the squared deviation of all counts
from exact averaging is $O(\gamma M_1+E_1)$ per~matching.

Stack
the vectors of counts after subtracting their target means.
After the sequence their norm is at most $\eta$ times its old
value plus $O(\sqrt{\gamma M_1+E_1})$. Repeat $O(\ell)$ times,
starting from squared norm at most $r\gamma M_1$. Denote the
resulting tables by base tables and their counts by $b_{vj}$.
Then
\begin{equation}\label{db:shuffle}
             \sum_v\gamma^{-1}\sum_j (b_{vj}-\mu_v)^2
                              =O(M_1+E_1).
\end{equation}

\hd{Selecting one base table}
Halve the list of $u$ candidate tables, initially all $\gamma$,
by keeping one from each pair. In one target suppress $v$.
Let $c_{ij}$ count active slots of base table $j$ strictly before
the first active slot of candidate $i$, using $c_{ij}=b_j$ if
there is none. Write
\[
 C_i=\gamma^{-1}\sum_j c_{ij},\qquad H=u^{-1}\sum_i C_i,
 \qquad V=\gamma^{-1}\sum_j (b_j-\mu)^2 .
\]
At the end $H=\mu'$, the normalized loss. Initially
$\gamma^{-1}\sum_i b_i C_i\le\mu^2/2$, since this counts
only ordered pairs with the base slot strictly earlier, divided
by $\gamma^2$. As $0\le C_i\le\mu$, Cauchy--Schwarz gives
$H\le\mu/2+\sqrt V$, including $\mu=0$.

To estimate $H$ sparsely, repeat the same averaging sequence
$O(\log\ell)$ times to contract mean-zero vectors by
$\delta=\ell^{-4}$. From each base index $j$ enumerate all
$D'=\ell^{O(1)}$ walks choosing at each matching whether to stay
or cross, staying for either choice at unmatched indices.
Map the endpoint cyclically onto the $u$ candidates.
Both marginals of a uniform edge are uniform since $u\mid\gamma$.
The edge average of a product differs from the product of means
by at most $\delta$ times the two root mean squares multiplied
together, by lifting the candidate function to endpoints and
applying Cauchy--Schwarz.

The edge average of $c_{ij}$ differs from $H$ by
$O(\ell\delta)(\mu+\sqrt V)$. Indeed merge the first active
slot of each candidate with all active base slots, candidates
first on ties and empty candidates at the end. Recursively
bisect this list. A counted pair separates once, base to
the left. Apply the product estimate to the two counts at
each~split.

At one depth the candidate counts have total
squared sum at most $u$, and the base counts at most
$\sum_j b_j^2$. Cauchy--Schwarz over splits and summation
over $O(\ell)$ depths give the error. The same bound holds
on the old edges with surviving candidates weighted twice
and the other candidates omitted, estimating the new $H$.

An edge type records the joint signature of the candidate, base
table and $S$, with the trigger. For each pair of candidates
form the vector of differences in incidence counts by edge
type. Process the pairs greedily, choosing a sign making the
inner product with the running sum nonpositive. Keep the first
candidate for plus and the second for minus. The squared norm
of the final sum is at most the sum of input squared norms,
$O(n^2 L^{O(1)})$ since a pair sees at most $2\gamma D'$ edges.
There are at most $n_0N^{1/32}$ coordinates over all groups.
By Cauchy--Schwarz the sum of absolute discrepancies~is
\[
    O(n\sqrt{n_0N^{1/32}}L^{O(1)})=O(n^2/\Lambda^{800})
\]
since $N=O(n^4)$. For any realized order $c_{ij}$ is fixed
by the type apart from ambiguities and is at most $r$.
Thus the sum of edge averages changes by $O(E_1)$.

Summing over the $O(\ell)$ halvings, we~obtain
\[
  \sum_v\mu'_v\le(1/2+o(1))M_1+
          O\left(\sum_v\sqrt{V_v}+E_1\right).
\]
Here $V_v$ denotes the variance in target $v$. By
\eqref{db:shuffle} the sum of square roots is
$O(\sqrt{t(M_1+E_1)})$, giving~\eqref{db:improve}.

Take 32 rounds at each width from $w/2^{\ceil{\log(2+\ell)}}$
to $w$, doubling each time. Initially $M_1=O(t\ell^3+E_1)$.
Doubling multiplies $M_1$ by two and $2(3/4)^{32}<2^{-10}$,
so finally $M_1=O(t+E_1)$. Total loss is $(d/w)M_1$ and
the accumulated sample has $O(w)$ slots by geometric summation.
The signature, extraction and ordered union of
a constant number of such samples use $\ell^{O(1)}$ operations
by~\eqref{db:sig} and packed sorting, keeping repeated occurrences
of the same slot only once in the union. The sign choices visit
only incident edge types. Each round uses
$O(\gamma\ell^{O(1)})$ work per target, proving the time~bound.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Repeated online searches}\label{db:many}
We now implement the interface of Section~\ref{db:rotation}
repeatedly on a fixed support with the same column terms.
Let $f'=1$ for original segments or $f'=f$ when combining them,
$p'=p/f'+p_{\rm row}$, $2\le q\le2L^{3/4}$ a power of two,
and $J'=\log q$. For an absolute $C_1$ the preparation and each
query cost, apart from $O(E_0)$~each,
\begin{equation}\label{db:manytime}
 \begin{aligned}
 &O\left(D_{\rm in}+p\ell^2+
       m'\log f' +m'q\ell^{C_1}/L\right),\\
 &O\left(p'\ell^2/J'+m'f'q\ell^4/L^2\right).
 \end{aligned}
\end{equation}
For any fixed $a>0$, $g=\roundup{\ell^a}$, another implementation
on original segments~costs
\begin{equation}\label{db:manysmall}
 O(D_{\rm in}+(p+m'/K_0)z),\qquad
 O(p\ell^2+m'\ell^5/(Lg)+m'\ell^{11}/L^2).
\end{equation}

\hd{Ordering, targets and samples}
Compact in one scan and sort by $X_{iv}+y_v$, ties by column.
Within each original segment merge sorted words as in
\eqref{db:sig}, using landmark comparisons in
$O((p+m'/K_0)\ell)$ time. Scan ambiguous segments explicitly.
For $f'>1$ merge these sorted lists by actual values in a balanced
tree, costing $O(p+m'\log f')$. Keep the original segment
index with each position. If the combined order is supplied,
omit the $m'\log f'$ term. To obtain the induced lists on the
original segments stably partition the ordered words by that
index in $O((p+m'/K_0)\log(2f'))$~time.

Use $k'$-slot leaves, rotating short tails directly. Group
$k'$ consecutive leaves into a tree. For $a<k'$ final leaves
double each position of the first $\roundup a-a$ leaves
in place and recut into $\roundup a$ leaves. Copies share
their column. Root count is $H_0=O(p'+m'/(k')^2)$.
Group $J'$ binary levels at a time, allowing fewer at the top.
With $a$ children let $P_i$ be the first $i$ and $S_i$ the
rest. Each nonempty prefix or suffix target splits into at most
$f'$ pieces, one per original~segment.

\hd{Main and waiting samples}
Use width $w=k'/f'$. Apply Lemma~\ref{db:sample} to each piece
of $P_i$, then unite the samples. The union has $O(k')$ slots
and expires when all its columns have closed. For each piece
of $S_i$ use the same lemma with this expiration as~trigger.

Take sets smaller than the prescribed width whole. Otherwise
pad to a power of two by duplicating slots in order, then
project back, coalescing temporary copies. This cannot increase
the loss. Permanent copies retain their distinct numbers. Restore at most
two copies per physical slot before any rotation.
Bucket by level, boundary, kind and padded size.
Determine all main samples first. Include the $O(k')$ column
names of the trigger in each waiting type. The waiting samples
see at most $B_c$ frozen orders per physical group, one at
each closing. The main samples use the reverse closing~order.

\hd{Reading selected positions}
A piece type includes its sample signature, structure and
column names of its expiration or trigger, excluding long
addresses. For each column $v$ the augmented signature of
Section~\ref{db:quotes} orders $X_{ia}+t$ over sample slots
$a$, $t\in T_{va}$. The rank of $X_{iv}$ including equality
gives its cells against all slots. Compare $K_0$ positions at
a time against each original code word of the sample, summing
strict counts and uniting equality flags. There are
$U=O(1+k'Q)$~ranks.

Batch $Q^4$ pieces per type, allowing a short
last batch. Store entries by column, rank and copy with local
piece index, sorted position, name, records and local addresses.
Stable binary partitions take $O(\ell)$ packed scans without
padding between~bins.

To read a column or its slots satisfying
$X_{iv}-X_{ia}$ below a given threshold against sample pivot $a$,
locate the threshold among landmarks and enumerate all matching
ranks including open-gap ambiguities. Find bin ends by binary
search. Per batch charge $O(UB_c^2\Lambda^{10})$ for closures,
pivots, bin ends and administration with lazy initialization.
This is at most its size divided by $(k')^2$ in complete batches
and point work~otherwise.

Sort each read by piece index and tree order. Store packed counts
including zeros with base offset per word. Carry the last run
between words and expand gaps to zeros, consuming a word or
filling one per lookup. Word prefix sums locate any requested
piece in constant time, skipping records of inactive~rows.

\hd{Online operations}
When a main sample expires read each piece's open positions,
which precede it in reverse closing order extended arbitrarily.
At activation descend once per root. Deliver leaves directly.
If $P_a$ expired deliver its residual from the directory and stop.
Else bisect from expired $P_0$ to $P_a$, replacing the endpoint
matching each midpoint's own status. No monotonicity is needed.
At adjacent $P_i,P_{i+1}$ deliver the residual of $P_i$, register
nonempty $S_{i+1}$ against the expiration of $P_{i+1}$,
and descend into child $i+1$. Maintain expiration by type,
spending $O(J')$ per node. Filter subsequently closed
columns on~delivery.

Until expiration an earlier open sample slot dominates the
suffix. A discarded slot has a persistent dominator at its
column. For a waiting slot continue to strictly earlier ones
until an offered or dominated slot is reached. Maintain this
invariant by combining all actual waits triggered at a~closing.

\hd{Filtering a wait}
Rotate the samples of all actual waits at this closing
synchronously, including closed columns. Freeze the resulting
minima $b_v$, using infinity where absent. In a batch with an
actual wait every sample column has finite minimum by common
signature. In each piece let $a$ minimize $X_{ia}-b_a$ over
its sample. Improvement~requires
\[
                    X_{iv}-X_{ia}<b_v-b_a .
\]
Scan ambiguous pieces explicitly. Otherwise tabulate the pivot
from the signature and read the indicated bins, entire columns
at infinity. Every unambiguous read precedes the first sample
of its piece, even for inactive waits. A common trigger gives
one read per batch. Deliver only actual waits by directory.
Rotate these backups once, merging with sample minima, and
restore $y$ at open columns. This gives same-column domination.
Only $O(B_c\ell)$ thresholds per pair occur including rotations.
The loss guarantee allows these adaptive~choices.

\hd{Work}
Let $h=O(\ell/J')$ include all levels. The total target length is
$O(m'qh)$ since targets of a given kind, level and boundary
are disjoint. There are $O(m'f'qh/k')$ pieces, each a
contiguous range of its ordered string. Preparation per piece
is $\ell^{O(1)}$ times one plus its length divided by $w$,
including signatures and indices. All pieces share the
combined sort. Short tails use~\eqref{db:sig} in ordinary
segments, their sorted order and short records in combined~segments.

There are $O(p'+H_0h)$ actual deliveries or registrations.
Apart from returned records each takes $O(\ell)$ time,
including rotation of the $O(k')$ sample slots in a wait.
By Lemma~\ref{db:sample} both kinds of read together return
$O(m'qh/w)=O(m'f'qh/k')$ positions plus exceptions, including
inactive members of each batch. Packed counts cost
$O(m'f'qh/(k')^2)$ since a word holds $\Theta(k')$ of~them.

A position needs one original and at most one mixed short
record. Pack $\Theta(k')$ per word and sort for
$O(\ell/k')$ time per returned slot, charging word ends to
batch administration. Concatenate the ranges of a delivery
of $e$ slots in $O(f'+e/k')$ time. Rotate $O(1+e/k')$ tables,
carrying the position fields for the permutation to sorted
order. Sorting and rotation beyond the cost per delivery~take
\[
 O\left(\frac{m'f'qh\ell}{(k')^2}\right)
          =O\left(\frac{m'f'q\ell^4}{J'L^2}\right).
\]
Together these charges prove~\eqref{db:manytime}.

\hd{Small groups}
For~\eqref{db:manysmall} first cut into groups of $gK_0$ slots
and sort within each group by word merging in $O(z)$ scans.
Use $K_0$-slot leaves, binary children and just the initial
samples in~\eqref{db:prefix}. The two child samples concatenate
and restrict by lookup. Use the sample of the right child
itself for waiting, with the left child's main sample as trigger.
The prefix estimate already includes all $B_c+1$~orders.

Breakpoint ranks cost one lookup per original word at each
height. Emit the short records packed $k'$ per word for sorting,
so $O(m'z\ell/k')=O(m'z/K_0)$ covers all those passes.
Short tails keep their original codes. The root count is
$O(p+m'/(K_0g))$ and the two kinds of read return
$O((m'/K_0)\ell^4)$ entries in all by summing the initial
bound over heights. Deliver $K_0$ slots at a time using short
records. Substituting these sizes in the preceding cost gives
\eqref{db:manysmall}.

\Needspace{10\baselineskip}
\subsection{Peeling at a fixed length}\label{db:peel}
A segment here means a sequence of cuts using one length
assignment. It begins at an active block $X$ and~uses
\[
 d_X=1+\ceil{\log(H_*/h(X))},\quad a_X=\roundup{c_1Ag_j(d_X)},
 \quad\alpha=a_X\beta,\quad b_X=\roundup{c_2a_X}.
\]
Since $h\le h_j\le(1+2^j)h$, activity implies
$h(U)/H_*=\Omega(R_j^{-2})$ and $d_X=O(D_j)$.
For balls in Section~\ref{db:build} put
$u_f=\min(f(B^+),f(U\setminus B^-))$. Require
\begin{equation}\label{db:cuts}
 h(B^+\setminus B^-)\le u_h/(c_sg_j(d_X)),\qquad
 h_j(B^+\setminus B^-)\le u_{h_j}/2 .
\end{equation}
The actual smaller cut side has between half and all of the
corresponding $u_f$.

Set $D_-=\ceil{n_0/(R_j^2\Lambda^{100})}$ and
$D_+=\ceil{n_0/(R_j^4\Lambda^{200})}$. In the current
remainder $U$ of stage mass $W$ count incoming arcs of length
at most $2\beta$ and outgoing arcs of length at most $\alpha$,
using all of $E_j[U]$. Use decreasing high sets $H^-,H^+$
with at least $D_-,D_+$ respective neighbors and with fewer
than twice these numbers for unselected vertices.
Each set has stage mass $\Omega(W)$. Indeed it covers all
but $2n_0D_\pm=o(e_U)$ low arcs at its respective end, and
$k_je_U=\Omega(W)$ by activity. Here $e_U=\Omega(n^2/R_j^2)$
and $n_0=\Omega(n/R_j)$, so rounding is~harmless.

\hd{Two centers}
Keep the cuts of the segment tentative, deferring registrations
and descendant work. Continue while $U$ is active~and
\[
           W>(1-\theta/4)h_j(X),\qquad h(U)>h(X)/2 .
\]
Begin a new search at the start of the segment and whenever
at least $D_-/2$ vertices have been removed since the last
start. Freeze $H^-$ at each start. The search below either
excludes a path of length at most $\alpha$ from the current
$H^-$ to the current $H^+$ in $U$, or gives a path of that
length from a frozen $y$ to a current $x\in H^+$ in $X$.
Paths may be~empty.

On exclusion grow forward balls in $U$ from the current $H^-$
up to radius $\alpha$, testing~\eqref{db:cuts} from inner
radius zero in steps of $4\beta$. The inner
ball contains $H^-$ and the complement of the outer ball
contains $H^+$. Take the cut and end the~segment.

Given the path, grow forward balls from $x$ in $U$ and
reverse balls from $y$. If $y$ has left $U$, start the
reverse search by the entering arcs $uy$ with $u\in U$,
then use only arcs inside $U$. All three balls count only
vertices in $U$. For every arc $uv$ in $U$ the reverse
distances still satisfy $d(u)\le l(uv)+d(v)$, so the
registration proof in Section~\ref{db:build} applies to
the induced graph without any change. At least $D_-/2$
of the original short predecessors of $y$ remain in $U$.
Thus from inner radius $\alpha$ each direction starts with
at least $\min(D_+,D_-/2)$ points, each of mass at least
$kM/n_0$ in either~measure.

Test~\eqref{db:cuts} with inner radii spaced by $4\beta$
only while the outer stage mass is at most $(1-\theta/2)W$.
Take the first successful direction,
setting aside its middle ball and continuing in the complement.
For either search rule, each failure for measure $f$ grows
the ball going forward or its complement going backward
by a factor $1+\Omega(1/g_j(d_X))$ for $h$, or
$1+\Omega(1)$ for $h_j$. Both starting fractions are
$2^{-O(A)}$ or larger, using $h_j\le(1+2^j)h$ for the
complements. Hence $O(Ag_j(d_X))$ tests suffice by monotonicity.
Take $c_1$ large enough for the exclusion case and then $c_2$
so both searches in the path case finish by radius $b_X\beta/16$.

If both outer masses exceed their cap, cancel all tentative
cuts and make a full call on $X$ with center $y$. Indeed
use the path from $y$ to $x$ for the forward direction.
In $X$ both balls at radius $b_X\beta/8$ then have mass
above $(1-\theta/2)(1-\theta/4)h_j(X)>(1-\theta)h_j(X)$.
At every other end of a segment commit its cuts and process
the resulting blocks. Each new active segment except after
a full call loses an $\Omega(\theta)$ fraction of stage
mass or half the round mass. Thus with at most $P_j^*$
full calls per branch there are
$O(P_j^*+1+\theta^{-1}D_j)$ segments on a~branch.

\hd{The search between cuts}
Run Dijkstra from the frozen sources through distance $\alpha$.
Skip deleted vertices at extraction. At a current high outgoing
vertex $x$ pause before scanning, retaining its source $y$.
A forward cut removes $x$, a reverse cut removes at least
$D_-/2$ vertices and forces a new start. Otherwise send on
all current short outgoing arcs, fewer than $2D_+$.
Keep old offers even through removed~vertices.

Every key is realized in $X$. For a current path of length
at most $\alpha$ from $H^-$ to $H^+$ the source was frozen.
Inductively the first unextracted path vertex has key at most
its prefix length since surviving predecessors sent all needed
offers. Even an extraction farther along the path satisfies
its prefix bound by minimality and nonnegativity. Thus the
search must pause by the last vertex since high sets~decrease.

\hd{Search costs}
Use the two integer layouts of Section~\ref{db:int} with
$t_j=\Theta(L/A_j)$ slots and group width $t_j^2R_j$.
Let $W_0=h_j(X)$. In each group chain the words of each
type including the initial short-arc mask. Maintain the
type's live count by column events. Publish its initial
count to its rows and republish when it drops to at most
half its last positive published value, including~zero.

Each word receives $O(\ell)$ notifications. Published
degrees lie between the actual and twice the actual counts.
Select at twice the corresponding threshold. This costs
$O((n_0+W_0/(k_jt_j))\ell)$ by~\eqref{db:sizes}.
At first becoming low outgoing, extract the fewer than
$2D_+$ current short arcs once, testing their heads for
continued presence when used. With at most $1+2n_0/D_-$
heap starts the total work on these arcs~is
\[
 O\left(\frac{n_0W_0}{H_j}(1+n_0/D_-)D_+L\right)
                  =O(W_0/(k_jt_j)),
\]
since $(1+n_0/D_-)D_+=O(n_0/(R_j^2\Lambda^{100}))$.
Scanning each row once for the extraction of its short
arcs is also covered by the original word~count.

Interleave the two ball searches by actual work, continuing
a remaining direction when the other exceeds the cap.
The winning outer balls have total stage mass at most $2W_0$
since their middles are disjoint and~\eqref{db:cuts} holds.
Charge their scans by~\eqref{db:sizes}, including for cuts
later~canceled.

An excluded path or a final pair above cap
uses one further scan of $X$. Scanning both orientations at
removed vertices updates the current low count and does
not change the original lists. Thus cancellation requires
only restoring the initial masks and counts.
Both cut sides have a $2^{-O(A)}$ fraction of stage mass.
There are polynomially many cuts in $L$ per segment, so
even scanning all arcs into a deleted $y$ explicitly at
each trial is point work. The number of active disjoint
blocks and the number of cuts between full calls on a
branch are also polynomial in $L$. Summing over segment
starts gives the stage~bound
\[
       O\big((P_j^*+1+\theta^{-1}D_j)m_j\ell/t_j+P_{\rm pt}\big)
\]
when $P_j^*$ is polynomial in $L$, as verified~below.

\Needspace{16\baselineskip}
\section{Selecting roots}\label{db:rootwork}
\Needspace{10\baselineskip}
\subsection{Robust estimates on a dense sample}\label{db:robust}
We compress the readings once. During the root trials we
adjust only one shift per group. This suffices because the
progress proof charges a supplier group only at its first~failure.

\begin{lemma}\label{db:estimate}
Let each side of a bipartite graph have at most $n_1$ vertices,
$N^{1/20}\le n_1\le N$, and let $m_1\ge n_1^2/\Lambda^{100}$
distinct pairs carry readings $w_{ij}$. For fixed $\eta>0$ one
can partition each side into $\Lambda^{O_\eta(1)}$ groups,
compute shifts $a_i^0$ and one reading $v_{AB}$ per group pair
in deterministic time $O_\eta(m_1\ell)$.

For some constants $\zeta>0,C_f\ge1$ the following holds for
all $D\ge0$ and labels $p_i$. If at most $\zeta m_1$ readings
have $|p_i+w_{ij}-p_j|>D$, there exist group labels $b_A$
such that, except on $\eta m_1$ readings, for $i\in A,j\in B$,
\[
 \max\{|p_i-a_i^0-b_A|,\ |p_j-a_j^0-b_B|,\
                                  |b_A+v_{AB}-b_B|\}\le C_f D.
\]
A physical vertex has separate copies on the two~sides.
\end{lemma}

\begin{proof}
For a sufficiently large fixed integer $\nu$, take a large
constant integer $C_\eta$ and set $T=\Lambda^{C_\eta\nu}$.
We retain all but $\eta m_1/10$ readings. On the retained
readings each side has at most $T$ groups. For any nonnegative
nondecreasing subadditive $F$ with $F(0)=0$ and any comparison
labels $p$, there exist group labels $b_A$~with
\begin{equation}\label{db:loss}
 \sum_{ij\ {\rm kept}}\left(
 F(|p_i-a_i^0-b_{A(i)}|)+F(|p_j-a_j^0-b_{A(j)}|)
 \right)
             \le O_\eta(1)\sum_{ij} F(|w_{ij}+p_i-p_j|).
\end{equation}

\hd{Fixed comparisons in a list}
To compare a list use the fixed graphs of Section~\ref{dc:group}
at the next allowed size, within a factor $D_*^2$ of list length.
Map evenly onto entries. With one to $2D_*^2$ preimages per entry,
a class containing at most half the entries has at least its
size on either lifted shore. By expansion its size is at most a
constant times the number of crossing comparisons. Tabulate ports
and reverse ports at all smaller~sizes.

Each new port needs only
two constant local choices and a two-step walk on old ports.
Reverse the choices and walk to find the reverse port. This
and the final squaring take linear work by geometric growth.
On deletion assign its preimages to a list of entries below
capacity $2D_*^2$, changing incident comparisons only. Rebuild
at exhausted capacity, after losing at least half the entries.
Thus deletion and pair-count updates cost amortized constant~time.

\hd{Row contractions}
Put $h=\lfloor n_1^{1/(\nu-1/2)}\rfloor$. At pass $r+1$,
$0\le r<\nu$, a row contains at most $h^r$ original rows,
keeping original columns and parallel readings. Remove rows
below degree $d_0=n_1h^r/\Lambda^{2 C_\eta\nu^2}$. Group consecutive
rows in groups of at most $h$, filling all but the last.
Each group yields at most $T$ rows. Thus $s_0=n_1$,
$s_{r+1}\le T\ceil{s_r/h}$ and $s_r=O(T^rn_1/h^r)$ for $r<\nu$.
Since $n_1/h^\nu=O(n_1^{-1/(2\nu-1)})$, even
$T^{\nu-1}n_1/h^\nu=o(1)$. Thus $s_{\nu-1}\le h$ and the last
pass has just one starting group if nonempty. Also
$s_r d_0=o(m_1)$.

Write $m_i$ for the current degrees, $M_A$ for their sum in a
row block $A$, $d_{Aj}$ for its count in original column $j$,
and $M$ for the pass total. Inside each starting group split
blocks as follows. Compare entries in each column restricted to
$A$ by the fixed graph, ignoring same-row edges. For $c_{ii'}$
comparisons across two rows~put
\[
 \delta=\phi d_0/h,\qquad b_{ii'}=\lfloor c_{ii'}/\delta\rfloor
\]
with $\phi$ a sufficiently small positive rational constant.
Give the edge weight $\delta b_{ii'}$. Its weighted degrees are
at most $C m_i$ for an absolute integer $C$ and the integer
capacities sum to $O(h^2\Lambda^{2 C_\eta\nu^2})$. Apply the
symmetric elimination test of Section~\ref{dc:group} at $\phi$
with vertex masses $m_i$. It finds a cut of weight below
$\phi$ times smaller mass or certifies expansion
$\Omega(\phi^2)$ by testing indicators ($R\le C$ there).
At $R=0$ split arbitrarily. Stop on a certificate or a
singleton. For a cut with
smaller mass $qM_A$ there are at most $hqM_A/d_0$ crossing
pairs. Rounding lost at most $\phi qM_A$, so
\begin{equation}\label{db:shared}
          \sum_j\min(d_{A_1j},d_{A_2j})\le C'\phi qM_A
\end{equation}
by the comparison property. Rebuild comparisons on the smaller
child by scanning it, using deletions on the larger~one.

Let $G(A)$ be the starting group of a terminal block and~set
\[
 \mathcal H=\sum_A M_A\log(M_{G(A)}/M_A),\qquad
 \mathcal H'=\sum_{A,j}d_{Aj}\log(d_{G(A)j}/d_{Aj}),
\]
omitting zero counts. For binary entropy $h_2$, a split adds
$M_Ah_2(q)$ to the first sum. By concavity and~\eqref{db:shared}
the increment of the second is at most
$M_Ah_2(C'\phi q)\le M_Ah_2(q)/2$, uniformly for $q\le1/2$
by $x\log(1/x)\le h_2(x)\le x\log(1/x)+2x$ there.
For $n_A$ original rows in $A$, $d_{Aj}\le n_A$, so
\[
 \mathcal H-\mathcal H'
 \le M\log n_1+\sum_A M_A\log(n_A/M_A)
 \le M\log(n_1^2/M).
\]
The first term uses the column entropy in each starting group.
Inductively $M\ge m_1/2$, giving $\mathcal H\le202\ell M$.
Since $h_2(q)\ge2q$, scanning small sides costs $O(m_1\ell)$
including all changes to comparison lists. Discard terminal blocks
of mass below $M_{G(A)}/T$ for a loss at most
$\mathcal H/\log T$. Together with the degree test this loses
less than $\eta m_1/(20\nu)$ per pass and leaves at most $T$ terminal
blocks per starting group. This justifies the~induction.

\hd{Fitting retained blocks}
For each oriented pair of positive capacity take the median
$v_{ii'}$ of compared differences $w_e-w_{e'}$. Subadditivity,
bounded comparison degree and the median property give for
block loss $E$ on current~readings
\begin{equation}\label{db:compared}
 \delta\sum b_{ii'}F(|v_{ii'}+p_i-p_{i'}|)=O(E).
\end{equation}
Apply the integer circulation of Section~\ref{dc:group} at
capacities $b_{ii'}$, obtaining $b_i^*$, zero on singletons.
For weighted median $z_0$ of $p_i-b_i^*$ and
$e_i=b_i^*-p_i+z_0$, \eqref{dc:localfit} with expansion
$\Omega(\phi^2/\delta)$ gives $\sum m_iF(|e_i|)=O(E)$.
Its level argument uses only monotonicity and subadditivity
of $F$ since $F(x)-F(y)\le F(x-y)$ for $x\ge y\ge0$.
Add $b_i^*$ to each row's readings and merge, using $z_0$
as comparison label. Residuals change by $e_i$, so loss grows
by a constant factor. The shifts telescope over $\nu$ passes.
Apply independently on reversed negated columns and intersect
the retained sets to obtain~\eqref{db:loss}.

Select medians in linear time. The polynomial rational test and
integer circulation, including all subdivisions of one starting
group, cost $h^{C_{\rm alg}}\Lambda^{O_{\eta,\nu}(1)}$ for an absolute $C_{\rm alg}$.
Indeed there are $O(h)$ blocks. The capacities sum to
$O(h^2\Lambda^{2 C_\eta\nu^2})$ per block. With fixed rational
$\phi$ the weights have a common denominator dividing
$h\Lambda^{2 C_\eta\nu^2}$ times its~denominator.

Masses are
integers at most $n_1^2$. Thus the rational matrices have
$O_{\eta,\nu}(L)$-bit entries, with minor bounds polynomial in $h,L$
of absolute degree. Take $\nu>C_{\rm alg}+2$. Even $O(n_1)$ groups
cost $o(m_1)$. Rebuild every shift on a simple path, hence
using $O(h)$ prior readings. Constantly many compositions preserve polynomial multiplicities.

Use an extra group and zero shifts for discarded vertices.
For each group pair take the median $v_{AB}$ of the retained
$w_{ij}+a_i^0-a_j^0$, using zero for an empty list. The
median property and~\eqref{db:loss} bound
$\sum_{ij\ {\rm kept}}F(|v_{AB}+b_A-b_B|)$ by the same
right side up to a constant. At $D>0$ use
$F(x)=\min(x,D/\zeta)$. The input loss is at most $2Dm_1$,
so the number of retained violations with $C_f=1/\zeta$ is
$O_\eta(\zeta m_1)$. Choose $\zeta$ sufficiently small.
For $D=0$ take $F(x)=\ind_{\{x>0\}}$ to get the same~count.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Root trials and progress}\label{db:roots}

In a full call on $U$, write $e=e_U$, $u=|U|$, $b=b_X$ and let
$E$ be the decreasing set of low arcs. The two shores of $E$
are the tails and the heads. In a forward trial the tails supply
offers and the heads receive them. A reverse trial exchanges
these roles. Choose small positive dyadic constants $\eta$ and
then $\theta$ in the mass tests. The implicit constants in the loss counts below
are absolute. Time bounds may depend on both~choices.

\hd{Sampling the readings}
Use $k'$-slot tables with~\eqref{db:sig} prepared once per stage.
Use one collection per orientation with receivers indexing rows.
In either collection let $p'$ count the tables on the rows of $U$,
including those empty under the low masks. By activity and
\eqref{db:words},
$p'k'=O(e+n_0k')=O(e)$.

Take $q_0=\roundup{C\ell}$ and $\tau=k'/q_0$,
with a large constant $C$. Bucket by column group, signature and
legal mask. Cycle through the $q_0$-subsets of $k'$ slots,
including padding. Keep the assigned legal entries, skipping
incomplete cycles. Use both samples for quotes and either one,
denoted by $F$, for group estimates in both directions. Each
sample~satisfies
\begin{equation}\label{db:subset}
              \big|\tau |F\cap Z|-|E\cap Z|\big|\le\theta~e
\end{equation}
simultaneously for the following~sets.
\begin{enumerate}
\item Entries with $|x_i+w_{iv}+y_v|>D$ for arbitrary row and
column prices and $D\ge0$.
\item Entries selected by any relation on row and column labels,
with at most $\Lambda^{c_0}$ labels on each side, for any fixed
$c_0$ chosen before $C$.
\end{enumerate}

Indeed for fixed column prices a set of the first kind is the
union of two legal prefixes in opposite orders, common within
each type except at ambiguities. For the second kind, fixing the
column labels and the relation leaves at most $\Lambda^{c_0}$
possible subsets in a type, one per row label. For each subset
let $X$ count its selected slots and let $a$ be its~size.

For $t\ge0$ expand $(1+t)^X$ by subsets. Any $b$ draws lie
in the given set with probability at most $(a/k')^b$, so
$\E(1+t)^X\le(1+at/k')^{q_0}$. Taking $1+t=\exp(\epsilon/2)$
and using the complement for the lower tail, the fraction of
a complete cycle with $|\tau X-a|>\epsilon k'$ is at most
$2\exp(-q_0\epsilon^2/4)$. Choose $\epsilon$ small compared
to $\theta$ and $\eta$. Then choose
$C$ large enough that the union over the tests in a type costs
a $\Lambda^{-1000}$ fraction. This argument applies after all
choices, even if row labels or prefixes depend on the assignment.
Partial cycles, ambiguities and the exceptional fraction cost
$o(e)$ since $e=\Omega(n^2/R_j^2)$.

Thus $|F|=\Theta(e/\tau)\ge n^2/\Lambda^{100}$. Apply
Lemma~\ref{db:estimate} with $n_1=n$ on $F$, obtaining shifts
$a_i^0$, groups and readings $v_{AB}$. Including extraction,
the time apart from point work~is
\[
        O(p'q_0+|F|\ell)=O((W/k_j)\ell^3/L).
\]

\hd{Supplier groups}
In reverse use the same arc readings transposed, transpose
$v_{AB}$ and negate the preliminary shifts. In the proof also negate the comparison
prices and group labels in reverse. In either orientation let
$d_i$ be the original degree on its side in $E$. Start with
suppliers of degree at least $\eta e/u$. Keep all~receivers.

Before each trial let $F_t(A,B)$ consist of the sampled entries
from present suppliers in group $A$ to receivers in group $B$.
With at most $T'$ groups per side give the pair integer~capacity
\[
 c_{AB}(t)=\left\lfloor |F_t(A,B)|/\sigma\right\rfloor,\qquad
                   \sigma=|F|/(\Lambda (T')^2).
\]
On group readings $v_{AB}$ run the integer circulation of
Section~\ref{dc:group}. Its labels $l_A,l_B$ have the property
that at each group at most half the incident capacity has
strictly negative~residual
\[
                         r_{AB}=v_{AB}+l_A-l_B
\]
and at least half has nonpositive residual. Indeed all incident
edges at a vertex have the same orientation there. The signed
flow balances and saturates in the corresponding direction
on every nonzero residual. Isolates use zero. The capacities have total
$\Lambda^{O(1)}$, so recomputing the labels costs point work.
Update counts on deletion by scanning the sampled incidence lists
once~overall.

Write $e_{AB}(t)$ for the corresponding active counts in $E$.
For arbitrary trial indices $t_{AB}$,
\begin{equation}\label{db:groupcounts}
 \sum_{A,B}\big|e_{AB}(t_{AB})-\tau\sigma c_{AB}(t_{AB})\big|
                                                   \le 3\theta e .
\end{equation}
To see this, label each supplier by its group and last active
trial, using zero for an initial deletion. Label each receiver
by its group. Presence at $t_{AB}$ is a relation on these
labels. Restrict the relation to the pairs with positive
sampling error, then to those with negative error, and use
\eqref{db:subset}. Rounding costs at most $\tau|F|/\Lambda$.
The number of trials below is $O_\eta(R_j)$, so the groups and
indices fit $\Lambda^{c_0}$ labels by fixing $c_0$ sufficiently
large after Lemma~\ref{db:estimate}.

\hd{Quotes from the same samples}
Each receiver $v$ requests a quote among $a_i+w_{iv}$ from
present suppliers, where $a_i=a_i^0+l_A$ for $i\in A$. Let
$p'_v$ count its wide tables and~set
\[
                  h_v=\eta\max\{d_v,e/u,k'p'_v\}.
\]
Thus $\sum_v h_v=O(\eta)e$. For $A_v$ present entries, answer
if $A_v\ge h_v$ and abstain if $A_v<h_v/2$. A quote must be
a present value with at least $A_v/8$ entries at or below it
and at least $3A_v/4$ at or above~it.

During extraction pack the sampled entries $K_0$ per word
within each original segment, retaining their codes and
pointers to their packed positions. Use their common weight
$\tau$. For an incomplete cycle keep all legal slots at weight
one. In a request, order the present slots of each type by
offer. In a complete cycle restore a table at weight one if
its subset has weighted error above $\epsilon k'$ on any~prefix.

The same tail bound applies to these $k'+1$
tests. Enumerate the offending subset types and visit only their
lists, masking their samples temporarily. Restore ambiguous tables
in full. These costs fit $O(E_0)$ per request, including sorting
a packed sample explicitly in case of a cross-table ambiguity.
Otherwise filtering and sorting one packed word takes one~lookup.

Put $\delta=\epsilon/\eta$. The resulting weight $\widehat A_v$
and each prefix count differ from truth by at most
$\epsilon k'p'_v\le\delta h_v$. Answer when
$\widehat A_v\ge3h_v/4$. Thus we answer whenever $A_v\ge h_v$
and only if $A_v>h_v/2$.

In a sorted word of $t$ entries of equal weight replace consecutive
groups of $\ceil{\delta t}$ by their first entries, adding weights.
Each prefix splits at most one group per word and displaces fewer
than $\delta t$ entries there. The extra prefix error is at most
$\delta\widehat A_v$. Take the weighted $1/6$ quantile of the
representatives in the row by linear selection using medians of
groups of five, choosing the side by weight. The two closed sides
contain at least $(1/6-O(\delta))A_v$ and $(5/6-O(\delta))A_v$
entries, respectively, as required for sufficiently small $\delta$.
There are $O(1)$ representatives per word, so all quotes in a
direction~cost
\[
        O(p+p'q_0/K_0+E_0)=O(p+e\ell^5/L^2+E_0)
\]
per~trial.

\hd{Trials}
Write $s_v$ for forward and $t_x$ for reverse quotes. On all stage arcs in $U$~compute
\begin{equation}\label{db:trial}
       \min_{v,P,x}\{s_v+w(P)+t_x:P:v\to x,\ j(P)\le b\}
\end{equation}
over participating receivers. Stop at infinity, otherwise add
a minimizer $v$ to the list of candidate roots. Set
\[
               Q_0=\eta^2 e^2/(32u^2),\qquad
               T_0=\ceil{e/(4Q_0)} .
\]
In each direction remove suppliers offering at most the chosen
quote at the corresponding receiver until their original degrees
first sum to at least $Q_0$. At least $\eta e/(16u)$ such suppliers
are present, each of degree at least $\eta e/u$. One degree is at
most $u=o(Q_0)$ since $u^2/e=O(R_j)$ and $u\ge n/\Lambda^{O(1)}$.
Thus each side loses between $Q_0$ and $2Q_0$ per trial.
Try at most $T_0=O(u^2/e)$ times. Each side retains more than
$(1/2-\eta)e$ entries before any~trial.

The trials and root tables use $O(bu^2/e)$ closures and
snapshots. Their column terms are fixed signed round prices
for each direction and step class. Only row terms change.
Scan the chosen receivers' neighbors at vertex~cost.

\hd{Progress certificate}
Suppose a strict descendant full call $U'$ in this stage has
the same segment index $d_X$. Its budget $b$ is unchanged.
We~claim
\begin{equation}\label{db:progress}
          h_j(U')\le(1-\theta)W\quad\text{or}\quad
          e_{U'}\le(1-\theta)e .
\end{equation}
Otherwise the descendant belongs to the retained part since
all released mass is at most $10\theta W$. Hence $M_0>0$ and
its scale $\beta_f$ is at most $M_0/(128J)$. In the old-length
test at $U'$ a center $g$ has an intersection $G$ of its two
balls of mass greater than $(1-3\theta)W$. By~\eqref{db:length}
there is a price $p$ such that every point of $G$ is linked
to $g$ both ways by paths of at most $b/8$ steps and reweighted
cost at most $b\beta_f$ each. On surviving low arcs
$|p_i+w_{iv}-p_v|\le3\beta_f$.

All but $O(\theta)e$ arcs of $E$ survive with both ends in $G$,
since arcs incident outside $G$ number at most $(W-h_j(G))/k_j$.
Extend $p$ arbitrarily. By~\eqref{db:subset} at most
$O(\theta)|F|$ sampled entries violate the residual~bound.

Take $\theta$ small enough for Lemma~\ref{db:estimate} and put
$D'=3C_f\beta_f$. Call an endpoint $i\in A$ regular if
$i\in G$ and $|p_i-a_i^0-b_A|\le D'$. Call an entry good if
both ends are regular, its residual at $p$ is at most $3\beta_f$
in magnitude and $|b_A+v_{AB}-b_B|\le D'$. At most $O(\eta)e$
entries are bad. Indeed the exceptions to the group estimates
transfer by~\eqref{db:subset} using group names and one bit for
the endpoint~test.

\hd{Counting missed groups}
Fix either orientation, writing $s_v$ for its quotes. At a trial
put $\delta_A=b_A-l_A$ on both shores~and
\[
     M=\max\{p_v-s_v:v\in G\text{ participates}\},
               \qquad\max\varnothing=-\infty .
\]
Call a receiving group $B$ missed if $\delta_B>M+3D'$.
On a good entry $iv$ from $A$ to $B$ we~have
\[
 |r_{AB}-(\delta_B-\delta_A)|\le D',
       \qquad a_i+w_{iv}\le p_v-\delta_A+2D'.
\]
Thus if $B$ is missed and $r_{AB}\le0$, the offer at a
participating $v$ is strictly below $s_v$.

For each group $B$ that is missed at least once take its first
such trial $t_B$. Sum the active degrees of those groups at
their respective trials and call the sum $S$. At least $S/2-O(\theta e)$ have
$r_{AB}\le0$ by balance and~\eqref{db:groupcounts}. Among the
good ones at participating receivers there are at most $S/4$
by the upper closed side of the quotes. Nonparticipants account
for at most $\sum_v h_v=O(\eta)e$, since each receiver is counted
at one trial. Bad entries cost $O(\eta)e$. Hence $S=O(\eta)e$.
In particular $M$ is finite in every trial, as otherwise every
group would have been missed while more than $(1/2-\eta)e$
entries were still~present.

\hd{Charging a failed trial}
In a direction call the deletion successful if it includes
a regular $i\in A$ with $\delta_A\le M+5D'$. For that~supplier
\[
                  p_i+w_{iv}\le s_v+M+6D'
\]
by the deletion inequality even if $iv$ is bad. Denote the two
maxima by $M_+,M_-$, so the reverse inequality uses $-p_j$
for a deleted column $j$. Joining maximizing receivers through
$g$ makes~\eqref{db:trial} finite and at most
$-M_+-M_-+2b\beta_f$. If both deletions succeed, use
$g\to i\to v$ and $v\to x\to j\to g$ with the minimizing path
from $v$ to $x$. Their total cost is at most $12D'+4b\beta_f$.
Link every point of $G$ through $g$, within $4b$ steps per
direction, to obtain $M_0\le12D'+6b\beta_f$. This contradicts
$\beta_f\le M_0/(128J)$ since $b=O(\ell^3)$.

Thus charge at least $Q_0$ degrees on a failing side of each
trial. Irregular suppliers cost $O(\eta)e$ in all. In a fixed
direction let $t_A$ be the first trial charging a regular
supplier in group $A$. All subsequent regular charges there,
including this one, fit its active degree at $t_A$. Let $S'$
sum these degrees over the charged~groups.

At $t_A$
$\delta_A>M+5D'$. Every good entry from $A$ to a group
not missed at $t_A$ has $r_{AB}<0$. By balance and
\eqref{db:groupcounts}, at most $S'/2+O(\theta e)$ entries
have this sign. Bad entries again cost $O(\eta)e$. Entries to
missed groups total at most $S$, since an entry present at
$t_A$ was present when its receiver group was first missed.
Thus $S'\le S'/2+S+O(\eta)e$, giving $S'=O(\eta)e$.
Both directions together cannot pay
$T_0Q_0\ge e/4$ for sufficiently small $\eta$. This proves
\eqref{db:progress}.

Along a branch $W,e$ decrease monotonically with lower bounds
$\Omega(H_j/R_j),\Omega(m_j/R_j)$. The segment index is
nondecreasing and $O(D_j)$. Thus $P_j^*=O(D_j/\theta)$ and
the sum of entering masses is $O(H_jD_j/\theta)$.
For the stronger count set $x=W/H_j$, $y=e/m_j$ and
$\xi=h(U)/H_*$.

We have $\xi=O(x)$, $x<2y$, $u=O(n\xi)$,
so $u^2/e=O(R_j\xi)$ and $\xi\le2^{2-d_X}$.
Hence $d_X^2u^2/e=O(R_j\min(\sqrt x,\sqrt y))$.
On a branch charge either square root when it decreases by
a constant fraction as in~\eqref{db:progress}. The geometric
sums are $O(1/\theta)$. Charge the last call of each index
by $O(R_jd_X^2 2^{-d_X})$. Since $g_j(d)=O(d^2)$, summing
over vertices~proves
\begin{equation}\label{db:rootcount}
            \sum_U \frac{h_j(U)}{k_j}b_X\frac{|U|^2}{e_U}
                            =O(m_jR_j\ell/\theta).
\end{equation}

\Needspace{16\baselineskip}
\section{The deterministic running time}\label{db:detend}
\Needspace{10\baselineskip}
\subsection{Implementation and total work}\label{db:total}

\hd{Mass accounting}
Use $W\le2^{-A_j}H_j$ for a small exterior domain, excluding
its root, and $W\le2^{-A}H_*$ for small domains in the second
pass. In the latter pass read $j=0$, $h_j=h$, $k_j=k$.

We count the sum of entering masses $W_X$ above any cutoff
$w_0=2^{-c}H_j$, $c\ge0$. Including full calls, all their
exterior trees and the second pass when $j=0$, the sum~is
\begin{equation}\label{db:telescope}
               \sum_{W_X\ge w_0} W_X=O((D_j+c)H_j).
\end{equation}
Full calls cost $O(D_jH_j)$ by Section~\ref{db:roots}. In
each exterior tree follow the lower child when present and
otherwise the upper. Entrance masses along the resulting paths
halve, so their sum is at most twice the initial exterior mass
plus twice the mass on other edges above cutoff. Such edges
enter upper children whose points all leave this exterior tree
in released blocks. Indeed a retained upper point has entrance
sum above the median and misses $V''$ in Lemma~\ref{ra:outside}.

A point released to mass $v$ from mass $W$ pays at most
$1+\log(W/\max\{v,w_0\})$ such edges. Up to the last one,
which may return it for a mixed release, its eventual block
lies in the upper child. The logarithms telescope to at most
$c$ along the point since the next full domain lies in
the release. Full-call depth pays for the extra units.
The second pass has $O(1+c)$ levels above the cutoff
with mass at most $2H_*$ each. This proves~\eqref{db:telescope}.

With $c=A_j=O(A)$ we obtain $O(AH_j)$ nonsmall mass.
The all-depth sum is $O(LH_j)$ by taking $c=L$.
At nonsmall exterior calls take $b_e=\roundup{c_e A(1+j)^2}$,
multiplying by $\Lambda$ at small calls. Each exterior
registration is one out of $\Omega(b')$ layers or one of
$\Omega(b')$ shells of bounded overlap in either direction.
Thus the sum of registered round masses, using $H_j=O(H_*)$,
is at~most
\[
 O\left(\sum_{j<32\ell}\frac{H_j}{b_e}(A+L/\Lambda)\right)
                        =O(H_*/c_e).
\]

The summable charge of Section~\ref{db:rootbudget} applies to
\eqref{db:cuts}. Choose $c_s$ first, then the peeling constants,
then $c_e$ large enough for this sum. Including the
last stage, the first pass omits at most $k/8$ marks. The second
pass omits at most another $k/8$. After reweighting only omitted
marks can be negative, so there are $O(L)$ rounds with total
mark count $O(M)$.

\hd{Preparation}
The early encoding including short records is shared across
rounds for $O(MF_0)$ work. Early stage transfers cost
$O(M/K_0)$ per round by~\eqref{db:words}. By~\eqref{db:middlecost} rebuilding~costs
\[
 O\left(\sum_{0\le t<\log Z}\frac{m_{j_0+t}G\,2^t}{(1+t)^2}
           +\sum_{j\ge j_*}m_jV_r(1+j-j_*)^2\right)
                           =O(MF_0/L)
\]
per round. Build the stage-wide signatures once at cost
$O(M\ell^3z/L)$ summed over stages by~\eqref{db:sig}, since
$2^{j_0}\ge L^{1/5}$. The screening work of Section~\ref{db:peel}
is $O(m_jD_j\ell^2/L)$ per stage. In a full call the reading
subset and estimates cost $O((W/k_j)\ell^3/L)$
by~\eqref{db:words} and Lemma~\ref{db:estimate}.

Put $a=j_0-\log f$ and $a'=j_0-2\ceil{\log\ell}-2$.
Take
\[
     f_j=\begin{cases} f & a\le j<j_*,\\1&\text{otherwise},\end{cases}
     \qquad
     q_j=\begin{cases} q & a'\le j<j_*,\\2&\text{otherwise},\end{cases}
     \qquad J_j=\log q_j .
\]
Let $C_0\ge8$ majorize the fixed exponent in
\eqref{db:manytime} and put $a_0=12C_0$.

\hd{Reuse at small $R_j$}
When $R_j\le\ell^{a_0}$ we have $f_j=1,q_j=2$.
Prepare~\eqref{db:manysmall} on the entire $E_j$ once per stage
for each direction and step class, using $g=\roundup{\ell^{5a_0+20}}$.
This costs $O(m_j\ell^3 z/L)$ since $2^j\le\ell^{a_0}$
and $P_j\ge L^2$. In each query close the columns outside
the current domain before activating any row and never activate
an outside row. This gives exactly the induced~search.

First
expirations and later readings use the resulting closing order
on all columns, including these initial deletions. The prefix
bound applies to every such order. Use fresh state for the
query, clearing at cost of the writes. In particular we charge
the whole query bound even for the inactive~rows.

A search or a full set of quotes costs at~most
\[
 O\left(m_j\left(\ell^{a_0+11}/L^2+\ell^5/(Lg)\right)\right)
\]
apart from exceptions and point work, using~\eqref{db:words}
for segment tails. There are $O(D_jR_j)$ full calls by activity
and the mass bound, each with $O(\ell^3R_j)$ queries.
Thus all queries in this stage cost $O(m_j/L)$.

\hd{Preparation at larger $R_j$}
Otherwise use~\eqref{db:manytime} with $f'=f_j,q=q_j$.
Here $\ell^{C_0}\le R_j^{1/6}$.
Except for the combined sorting and extra branching work, all
preparation at full calls, including the preceding small-$R_j$
case, costs
\[
 O\left(\frac{m_j}{L}D_j(\ell^3+R_j^{1/6})\right).
\]
Since $m_j=M2^{-j}$, $D_j=D_0+j$ and $R_j=2^jR$, the round
sum is $O((M/L)D_0(\ell^3+R^{1/6}))=O(MF_0/L)$, using
$D_0R^{1/6}=O(K_r)$.

For $a\le j<j_*$ sort the combined lists once per stage,
direction and step class. Indeed the trials of~\eqref{db:trial}
use the round costs $w$ on $E_j[U]$. Ordinary arcs are nonnegative
there. The column terms are fixed by the round price. The
changing quotes supply initial and terminal labels, and the
lengths and low masks do not restrict these path~searches.

Store the sorted lists as $K_0$-slot words with original codes,
names, short records and segment indices. At a full call scan the
lists of rows in $U$ and select columns in $U$ by the masks of
Section~\ref{db:rotation}. Compact in order and build the indices
of Section~\ref{db:many} on this~restriction.

Before restriction
the input still satisfies~\eqref{db:words} by the stage degrees.
Thus $D_{\rm in}$ counts the words before restriction.
Recovering the individual orders by stable partitions costs
$O((p+m'/K_0)z)$, covered by the preparation term.
The stage sorts within original segments cost
$O((p+m_j/K_0)\ell)$ apart from exceptions, included in the
preparation bound since $R_j>\ell^{a_0}$. The merges~cost
\[
 O\left(\sum_{a\le j<j_*}m_j\log f\right)
       =O(zm_a)=O\left(\frac{MF_0}{L}\frac{fz}{G}\right).
\]
The extra branching work costs
$O((MF_0/(LG))q\ell^{C_0+3}/L)$ by summing from $a'$. Both fit $O(MF_0/L)$ since $q\le2L^{3/4}$.

\hd{All trials}
At larger $R_j$ a search has principal~cost
\[
 O\left(\left(\frac{p}{f_jJ_j}+p_{\rm row}\right)\ell^2+
                    \frac W{k_j}\frac{f_jq_j\ell^4}{L^2}\right),
\]
using $f_jJ_j=O(\ell^2)$. Per trial the quotes also fit
$b_X$ times this bound since $e=O(W/k_j)$ and $b_X\ge\ell$.
Apply~\eqref{db:rootcount}
and $m_jR_j=MR$. The resulting charges sum~to
\[
 O\left(MR\ell\sum_{j<32\ell}
    \left(\frac{R_j\ell^2}{B_c}+
          \frac{\alpha_j\ell^2}{f_jJ_j}
              +\frac{f_jq_j\ell^4}{L^2}\right)\right).
\]
Here $R_j/B_c\le\Lambda^{-46}$,
$\sum_j f_j q_j=O(q\ell)$ since $j_*-a'=O(z)$ and $fz=O(\ell)$.
The segment terms~satisfy
\[
 \sum_j\frac{\alpha_j}{f_jJ_j}
 =O\left(\frac{2^{j_0}}{P_0 f\log q}
                +\frac{\ell^3}{L^2}+\frac{\ell^2}{L^2V_r}\right).
\]
Before $j_0$ the sum is bounded by three geometric~tails,
\[
 O\left(\frac{1}{P_0}\left(2^{a'}+\frac{2^a}{\log q}
                +\frac{2^{j_0}}{f\log q}\right)\right)
        =O\left(\frac{2^{j_0}}{P_0 f\log q}\right),
\]
since $f\log q=O(\ell^2)$. At intermediate stages $f_j=f$~and
\[
 \alpha_j=O\left(\frac1{(1+t)^4}
                       \left(\frac{2^{j_0}}{P_0}+\frac{\ell^4}{zL^2}\right)\right).
\]
Here $\ell^4/(zf)=O(\ell^3)$. The late widths also sum by
the inverse squares.
Since $2^{j_0}/(P_0 f)=O(\ell^{23/8}/(LF_0^2))$,
in units of $M/L$ the trial cost~is
\[
 O\left(1+\frac{R\ell^{47/8}}{(\log q)F_0^2}
                     +\frac{Rq\ell^6}{L}\right),
\]
as used in Proposition~\ref{prop:dense-det}.

\hd{After choosing a root}
At $W>H_j/(R_j\ell^{10})$ keep the stage-wide tables of
$k'$ slots, updating only masks. The roots and their incident
minimum arcs are explicit. The exit test and contraction use
$O(b_X)$ closures and snapshots per full call. The exterior
tables require $O(b_e)$ per nonsmall call. Each search costs
$O(W\ell/(k_jk'))$ by~\eqref{db:direct}.
Full calls have total mass $O(D_jH_j)$ and
$b_X=O(A(1+j)^2D_j)$. For the exterior and second pass
use~\eqref{db:telescope} with $c=\log(R_j\ell^{10})$ and
$b_e=O(A(1+j)^2)$. By~\eqref{db:words} the total is at~most
\[
 O\left(\frac{\ell^3}{L}
      \sum_jm_j(1+j)^2(D_j^2+D_j+z)\right)
 =O\left(\frac{M\ell^3}{L}(D_0^2+z)\right).
\]

Every grid test needs just the difference cells of the wide
signature. From the result construct integer words directly,
carrying column names, class and flags in order. On returning
scatter masks by the recorded ranges. Thus the per-table factor
through $O(\ell)$ shifts is $O(\ell^2)$, giving grid and conversion
work $O((M/L)(D_0+z)\ell^3)$ by the same mass~estimate.

When first crossing below that mass threshold on a branch while
still nonsmall, let $X_0$ be the entering domain. Compact its
stage tables once in original segment order to $K_0$-slot words,
using the original codes. These starting domains are disjoint
per exterior tree. In the second pass their total mass is at
most $H_*$ by stopping at the first crossing and using the
disjointness in Section~\ref{db:second}. Thus compactions
sum to $O(MD_0\ell^3/L)$ per round. In any descendant $X$
the touched slots number at most $O(|X||X_0|)=O(W/(k_j\ell^{10}))$.
The word count including tails~is
\[
 O\left(n_0+\frac W{k_j}
       \left(\frac{R_j}{B_c}+\alpha_j
                             +\frac1{K_0\ell^{10}}\right)\right).
\]
The parentheses are $O(1/(L\ell^7))$ when $2^j\le L^{1/4}$
and $\ell^{O(1)}/L$ otherwise. With $O(b_e\ell+\ell^2)=O(\ell^6)$
per table and all nonsmall masses, this adds $O(M\ell/L)$.

\hd{Integer time}
At each nonsmall entrance set
$R'=\max\{R_j,\roundup{H_j/W}\}=2^aR_j$, taking $j=0,H_j=H_*$
in the second pass. Then $R'\le2^{A_j}\le\Lambda^{74}$ and
$t'^2R'$ divides $B_c=\Lambda^{80}$ after dyadic rounding.
Group integer words accordingly during conversion. Concatenate
surviving slots in original order as in Section~\ref{db:int},
charging splits across group boundaries to one tail per row
and group. Scatter by back~pointers.

For $u=O(1+n_0W/H_j)$ vertices and $u'=O(n_0)$ positions we have
$e=O(\min(W/k_j,u^2)+e_++n_0)$. At $a=0$,
$uu'/R'=O(n_0+W/k_j)$. Otherwise $W/H_j<2^{1-a}/R_j$ gives
$u^2+uu'/R'=O(n_0+2^{-a}W/k_j)$ by $n_0^2/R_j\le m_j$.
Thus apart from $O(n_0+e_+)$ we~need
\begin{equation}\label{db:groupcharge}
              \sum_X 2^{-a} W_X/k_j
                 = O(2^{-a}(D_j+a)m_j).
\end{equation}

This follows directly from~\eqref{db:telescope} with
$c=a+\log R_j$ since $W_X\ge H_j/(2^aR_j)$ in this class.
Apply Lemma~\ref{lem:dense-integer} at $B=D_j+a$ for $O(\ell)$~shifts.

\hd{Tree access, copies and the second pass}
Use the merge tree, leaf order and binary ancestors of
Section~\ref{ra:pass2}, storing both directional costs as in
Section~\ref{ra:tree}. Selecting a component costs $O(|X|L)$,
measuring a path $O(L)$.

Mask out repeated endpoints. Order each type's column names
by member index and store suffix masks in slot order. Select
by static predecessor as in Section~\ref{app:trie}, grouping
ties. Use the transposed prefix in reverse. Among unique
endpoints the suffix and its complement within the domain
use each position once. Keep only the suffix off the designated
set. In a surcharged closure run both views in one search with
common settlements and column~deletions.

The surcharge is a
row shift on the complement, preserving difference comparisons.
Section~\ref{db:grid} permits both classes. For repeated
endpoints merge the two occurrence lists explicitly. Their total length is at most twice that charged
to repetitions, giving $e_+=O(W/(k\Lambda^5)+n_0)$ by incidence
scans. Allow $\ell^8$ work per such arc. Give repeated copies
consecutive indices and leave singleton indices unchanged.
The mass floor gives $O(n_0 W/H_*)$ copies. During the first pass register vertices and
continue to use all marks. Scan the marks once at its end to
omit those incident to a registered~vertex.

In the second pass distribute surviving marks by membership.
Apply all child omissions before the entrance test and the
repetition omissions before the join. For Lemma~\ref{ra:period}
compute $\lfloor q(u)/\rho\rfloor\bmod\Lambda^2$ once per
terminal by bounded comparisons, charged to point work.
Each remaining mark increments at most two residue
counts. A deletion changes both directional masks once per
nonsmall ancestor. Each level handles at most $k$ marks, giving
$O(kA)$ work per round, including the updates for deletions below
the cutoff. Each call needs only constantly many additional real~closures.

For interleaved cover searches use the integer mask and open
heap updates of Section~\ref{db:int}, settling radius ties
but stopping on mass overflow before scanning the row. Charge
paired searches to the successful outer ball or the entire
current set on double overflow, which freezes the center only
once. Each final occurrence pays at most $O(A)$ nonsmall
ancestors. Thus a cover costs $O(AW/(kt_0))$ for
$t_0=\Theta(L/\ell)$ and all nonsmall levels $O(M\ell^3/L)$.
Round-end rebuilding and final closure use stage-zero wide
tables at $O(M\ell^2/L)$ per~closure.

\hd{Small domains and point costs}
There are at most $2^{A_j}\ell^{O(1)}$ full or nonsmall exterior
calls per stage by their mass threshold. Each uses at most
$R_j\ell^{O(1)}$ real searches. The two kinds of exceptions
cost in total per stage at~most
\[
 O\left(2^{A_j}R_j\ell^{O(1)}
        (m_j2^{-32A_j}+n^2/\Lambda^{500})\right)=O(M/L^2).
\]
The count also covers nonsmall calls of the second pass at
$j=0$. The screening searches use integer data. Process
ownership and activity of all children together at the end
of a full call. A stopped child needs only attachment and
transfer. Type enumeration, temporary masks, triggered
operations and point work total $n_0N^{1/16}L^{O(1)}=o(M/L^c)$
for every fixed $c$, by $N=O(n^4)$ and $R\le\Lambda^2$.

In small domains $u^2=O(\Lambda^{-40}W/k_j)$ off the root
by~\eqref{db:sizes}. Enumerate pairs by $O(L)$ binary search
in groups, tails and slots. Use explicit adjacency and
Lemma~\ref{sr:int} for integer solves. Even $O(L^{20})$ per
pair covers $b'=b_e\Lambda$ columns, real searches, conversions
and $O(\ell)$ shifts. Sum over exterior mass $O(LD_j H_j)$,
charging vertex terms to points. The second pass and its
cover have $O(L)$ depths each at bounded mass per level,
costing $O(ML^{22}/\Lambda^{40})$. The last stage on
$M/\Lambda^{32}$ arcs costs $O(M/L^{29})$ plus a negligible
$O(n_0^{7/4})$ by Section~\ref{db:last}.

\hd{Witnesses and real arithmetic}
Store closure forests and pointers across steps. Expand
certificates by Section~\ref{ra:tree}. Each upper level adds
one leg without internal root visits and one arc per incident
witness, hence $O((|U|+1)(b'+1))$ occurrences. Lower calls
restart and main children inherit the anchor only for attachment.
A simple tree path uses at most two edges per shared anchor.
At a negative root walk first take a negative segment between
consecutive~visits.

In the second pass project away copy links.
For a low walk in $w_1$ prepend the realizing prefix for $p_1-p_*$
to obtain a low walk in $g$. Apply the entrance argument of
Section~\ref{ra:pass2}. Keep the initial exterior segment for a
realized start, even with just one central visit. Discard it
only for a fallback start.
Thus expansion costs first-pass vertex occurrences times
$L^{O(1)}$. Stack decomposition gives a negative original cycle. In a final closure point predecessors
to earlier~settlements.

Reconstruct the round price on simple paths in original costs.
Store temporary reweighted heap keys separately from actual
labels and extend only actual witness costs. A fitted estimate
is used locally in a trial. Recompute the chosen root table with
the actual costs before any length change. In the exterior
recursion $T$ is multiplied by four at most $O(L)$ times before
being reset from a path sum, and lower calls keep the same $T$.
The denominators in real labels divide fixed products of
dyadic $b,b',J,\Lambda$ and their fixed~powers.

In the second
pass reconstruct every returned solution as zero-source simple
paths in round costs. Both mixed computations use the same
$\rho$, with correction rounded to $\rho/4$. The periodic map
has slopes zero and one. Thus a common coarse denominator
$\Lambda^{c_Z}$ for a sufficiently large constant $c_Z$ suffices
for all true~costs.

Prepare those multiples once in $O(M\ell)$
time. Keep the fine corrections in units of $\Delta/\Gamma^4$
as integers, avoiding a fine real copy per arc. All other
temporary real sums and comparison margins have polynomial
multiplicity by their local constructions. No real register
is addressed by value. Finally sum original costs along the
predecessor tree in the original~unit.

\Needspace{.79\textheight}
\subsection{Summing over the stages}
\begin{proof}[Proof of Proposition~\ref{prop:dense-det}]
Use the rounded parameters of Section~\ref{db:mass}, so $M=\Theta(n^2/R)$,
the internal $L$ differs by a constant factor and the internal
$\ell$ by $O(1)$. Thus $R\le\Lambda^2$ with this rounding.
Use the widths fixed in Section~\ref{db:mass}.
The widths in Section~\ref{db:rotation} lie between
$L^2/\ell^{O(1)}$ and $L^3/f$. Moreover
$2^{j_0}\ge L^{1/5}$ since $F_0/G\le\Lambda^{3/4}$.
The preparation bounds follow from Lemma~\ref{lem:dense-row},
\eqref{db:renew} and Section~\ref{db:short}.
With $Y=R\ell^6/L$, the estimates used in Section~\ref{db:total}
reduce~to
\[
       fz=O(G),\qquad
       \frac{R\ell^{47/8}}{J_q F_0^2}=O(F_0),\qquad
       qY=O(Y+K_r).
\]
For the last one, if $q>2$ then
$(qY/K_r)^3=q^3J_r(R/R_r)^2=O(J_q/q)$.

For the integer calls choose the group width on entry and
keep it fixed throughout that recursion. Put $D_j=\log(2R_j)$,
$R_j=2^jR$. Section~\ref{db:total} gives a nonnegative integer $a$
for each such call, with $R'=2^a R_j$. At each $j,a$ the sum of
the arc and position terms in Lemma~\ref{lem:dense-integer},
apart from point work and extra explicit arcs, is
$O(2^{-a}(D_j+a)m_j)$ by~\eqref{db:groupcharge}. There are
$O(\ell)$ shifts and $1/t'=O(\ell/L)$. In units of $M/L$
per round the integer work is~therefore
\begin{align*}
 &O\left(\ell^2\sum_{j,a\ge0}2^{-j-a}
                  (\ell+(D_j+a)z^2)(D_j+a)^2\right)\\
 &\hspace{15mm}=O\left(\ell^3 D_0^2+\ell^2 z^2 D_0^3\right).
\end{align*}
The grid and post-selection costs in Section~\ref{db:total}
are $O(\ell^3(D_0^2+z))$ in the same units. Finally
\[
 \ell^2 z^2 D_0^3
 \le \ell^{5/2}z^2D_0^2+\ell z^2D_0^5=O(V+K_r)
\]
since $D_0^5=O(R^{1/3})$ and $J_r=O(\ell)$.
\end{proof}

\bookmarksetup{startatroot}
\partline{Part VII}{Las Vegas search on dense graphs}
\renewcommand{\runningpart}{Dense Las Vegas search}

\Needspace{12\baselineskip}
\section{The randomized first pass}\label{app:randbase}
\begin{proposition}\label{prop:dense-lv}
There is an absolute constant $C$ such that on a reduced graph
with $U^2\ell^C\le L$ the Las Vegas computation~takes
\[
        O\!\left(n+m+\frac{n^2}{R}
            \left(U+\frac{U^4\ell^2}{Lz}\right)\right)
\]
time in expectation and with probability at least $1-n^{-c}$
for every fixed $c>0$.
\end{proposition}

This section builds the tree. Section~\ref{rb:combine} combines
the local solutions at each join. The main cost is to find the
ordinary arcs that survive a join. We compare entries in packed
rows (Section~\ref{sec:rows}) and use one sampled rank at each
scale to split them (Section~\ref{sec:one-sample}). A depth label
identifies the first split that decides an~entry.

Fresh draws determine the two graphs used for the cover and the
final distances. Static samples locate the corresponding cuts
in the stored lists. Section~\ref{rb:stored} describes how to
reuse these lists, and Section~\ref{rb:cost} bounds the cost
conditional on earlier trials. Contractions change only the
explicit arcs at the~root.

\Needspace{10\baselineskip}
\subsection{Conventions for a round}\label{rb:setup}

Take $R$ rounded up to a power of two and~put
\[
 d_0=\roundup{n/R},\qquad M=\Theta(nd_0),\qquad
 A=\log R+40\log\Lambda,\qquad \Lambda=2^{\ceil{\log L}} .
\]
We may increase $M$ by an absolute factor. All implicit constants below
allow this change. Take $N$ a power of two larger than
$2^{16}(M+n+1)^2$ and at most twice this bound. In particular
$\log N=O(L)$, $A=\Theta(U)$ and $A^2\ell^C=O(L)$. Use the widths
$s,q$ of Section~\ref{rb:ordinary}. Thus $q$ and $s$ are powers of
two, $q\le s$, $q\ge A\ell^{C_q}$ for all sufficiently large inputs,
and $\log q=O(\min\{\ell,\log A\})$, where the constant may depend
on $C_q$.

For physical vertices use
$\max\{1,\ceil{\max\{\deg^+(v),\deg^-(v)\}/d_0}\}$ copies of $v$.
Distribute the two incidence lists separately and link consecutive
copies both ways at zero cost. There are $O(n)$ vertices after the
change and at most one physical arc in any matrix position. The links
stay explicit. A walk lifts by using links between consecutive arcs
and projects by deleting~links.

Use the uniform algorithm proved in
Sections~\ref{ra:start}--\ref{ra:pass2} for this initialization and for
explicit solves below. A zero source is implemented by adjoining a vertex
with one zero arc to every vertex. Ties in a returned distance vector
can always be resolved by a search in its tight~graph.

For an explicit solve of size $S$ put
$h=\ceil{\log(2+S)}$. The local tail at cost $CSh^3$
is $2^{-\Omega(h)}$. Use up to $O(\ceil{L/h})$ independent
runs at that limit, stopping at the first verified answer.
This gives any prescribed global tail within $O(SL^3)$
work. On exhaustion use Bellman--Ford, choosing the tail
exponent to absorb this polynomial fallback. Solve bounded
sizes~directly.

\hd{Initial price}
Sample $\lceil M/\Lambda^{30}\rceil$ arcs
uniformly with replacement from the original arcs. Add the zero links. Compute zero-source
distances by Sections~\ref{ra:start}--\ref{ra:pass2} in $o(M)$ time in
this range. A negative cycle projects to a negative closed walk.
Otherwise take the distances as $\pi$. By Lemma~\ref{lem:difference}
there are $(2M+1)^{O(n)}$ possible marked sets. Each fixed set larger
than $C'n\Lambda^{31}$ is missed with probability at most
$\exp(-\Omega(C'nL))$.

For large $C'$ a union bound permits polynomial
fallback on overflow. Keep initial marks permanently outside the packed
matrix and handle them explicitly. After a round test only the omitted arcs for new marks, as in
Section~\ref{ra:start}.

\hd{Mass}
Write $w$ for the weights after the initial price of the current round,
$P$ for its ordinary arcs and $K$ for its marked arcs, $k=|K|>0$.
A step is a use of a marked arc. Put
\[
 \mu_v=d_0+1+\deg(v),\quad \mu_*=\sum_v\mu_v,\quad
 h(v)=k\mu_v+\mu_* a_v,\qquad H_*=\sum_v h(v)=3k\mu_*,
\]
where $a_v$ counts incidences of $K$. Both orientations count in
the degree. Then $\mu_*=\Theta(M)$. A set of mass $W$ contains
$O(nW/H_*)$ vertices. Registering it omits every incident original
mark globally, at most $W/\mu_*$ marks. During the first pass all
searches still use the marks thus omitted. Put
\[
 H=\Lambda^{10},\qquad J=8H,\qquad B_0=8,\qquad B_1=J^4.
\]
Use the targets of Proposition~\ref{ra:treegoal} with this $H$, even
when a target has no step and only visits a surviving terminal. The
bound $B=(2m'+1)\sum_e |w^0_e|$ uses the number $m'$ of arcs after
splitting and their original costs $w^0$. It dominates $\sum_e|w_e|$
because the prices at the start of a round are simple path~sums.

\hd{Operations on true weights}
Use the snapshots, closures and bounded-step columns of
Section~\ref{db:mass} in either direction. All searches below can
select a canonical answer by keys consisting of cost, number of true
arcs, and original identifiers of a last arc and source, keeping a
canonical predecessor in the preceding column. A closure uses
fewest arcs on cost ties. For public data, ties are settled by the
mathematical labels and original names. For a private witness any
realizing path with the required bound~suffices.

\hd{The precision operation}
At range $D$ and precision $\sigma$ use the preparation of
Lemma~\ref{ra:mixed} on costs $x$, obtaining $q_0$ by closure
off $I$. Thus $x+\nabla q_0\ge-D\ind_I$ unless we already have
a certificate. Starting at the least dyadic multiple of $\sigma$
at least $\max(D,\sigma)$, halve $W$ until it reaches $\sigma$.
For each $W>\sigma$ write $x'=x+\nabla q_i\ge-W\ind_I$ and take
the zero-source distances $p$~for
\begin{equation}\label{rb:half}
 c=x'+(W/2)\ind_I,\qquad q_{i+1}=q_i+p .
\end{equation}
The new deficit is at most $W/2$. By~\eqref{eq:prefix}, stop if
any coordinate falls below $-D$ or a walk of $x'$-cost below
$-D$ is found. A negative cycle for $c$ transfers to $x$.
Sections~\ref{rb:partition}--\ref{rb:merge} justify the search
even in the presence of negative cycles. Finish by closing zero
in $x+\sigma\ind_I$, again testing the range and keeping
realizing paths. The answer on continuation is~canonical.

\Needspace{10\baselineskip}
\subsection{A tree with bounded total length on every path}\label{rb:first}

We prove~\eqref{ra:T} using the common exterior and attachment
of Section~\ref{db:build}. Every main call above cutoff uses
at most $4b$ step columns in either~direction.

\hd{Lengths}
Use a main scale $\beta$ and precision $\sigma=\beta/J^2$.
Then $20J\sigma=o(\beta)$ and $\sigma\le\beta/(256J)$, as
required for the exterior recursion.
At a scale change apply~\eqref{rb:half} with the preparation
and final closure above to $x=w+\nabla a$ at range $D=A_*$
as in~\eqref{eq:pairclose}. The ratio $D/\sigma$ is $L^{O(1)}$.
With the returned distances $p$~use
\[
           l=x+\nabla p+(\beta+\sigma)\ind_I\ge\beta\ind_I .
\]
Initially $\beta=N^3B$, $x=w$ and $p=0$ suffice since
$\sigma\ge B$ and $P$ is nonnegative.
For every closed walk, including ones with arbitrarily long
ordinary portions, the length equals $z+(\beta+\sigma)j$ where
$z$ is its cost and $j$ the step count. Thus for $j\le20J$ and
$z<\beta/4$ every marked arc and every continuous ordinary portion
has length less than $2\beta$. Indeed the total excess over step
tolls of $\beta$ is below $\beta/2$. Conversely two simple paths
closing up with total length $d$ have $j+z^+/\beta\le d/\beta$.

\hd{A main call}
On $U$ of mass $W=h(U)$ hand off the whole induced graph if
$W\le2^{-A}H_*$. The explicit computation after handoff is described
below. Otherwise~take
\begin{gather*}
 b=\roundup{c_b A\ell^2},\qquad \lambda_*=512J/b,\qquad
 32\theta=1/512,\qquad d'=b\beta/4,\\
 i_*=\ceil{\log A},\qquad J'=\roundup{i_*+3},\qquad
 \gamma=d'/(64J').
\end{gather*}
For $0\le i\le i_*$ set $r_i=2^i$, $s_i=2^{8r_i}$,
$a_i=d'/8-2i\gamma$. Draw 256 points independently by mass with
replacement. Compute both $a_0$-balls at each. A point qualifies
if both have mass at least $W/32$. Use the first qualifying point
$r$ if one~exists.

If either $2a_0$-ball has mass at most
$(1-\theta)W$, choose in that direction a radius $t\in[a_0,2a_0]$
whose layer $[t-2\beta,t+2\beta]$ has mass $O(W/b)$ by comparing
$\Omega(b)$ disjoint layers. Register it and recurse at the same
scale on the closed ball and its complement. Both have mass at
least $\theta W$. If both directions are heavy, use the contraction
below. If there is no qualifying draw, use the following~batches.

\hd{Batches}
Start with $Y_0=U$. For $0\le i<i_*$ use distances on the fixed
induced graph of $Y_i$. In batch zero reuse the draws, keeping a
center in each direction only if its $a_0$-ball there has mass
at most $63W/64$. In later nonempty batches draw $s_i$ points of
$Y_i$ by mass, or take all of $Y_i$ if $s_i\ge |U|$, and use both
directions. The comparison uses the size at the start of the call.
Remove duplicate centers and permute each direction independently.
Process the forward list before the reverse list. For each center
and direction~set
\[
 k_i=32r_i,\qquad \vartheta_i=\gamma/k_i,\qquad
                   R_i=a_i-2\gamma+Z_i.
\]
Independently choose the number $j$ of failures before a fair
success, conditioned on $j<k_i$, and choose $Z_i$ uniformly on
the $\beta$-grid in $[j\vartheta_i,(j+1)\vartheta_i)$. The grid
has at least 16 points by taking $c_b$ large. The closed ball of
radius $R_i$ takes all as yet unassigned points in it as one
child. The remainder is $Y_{i+1}$. In a batch, at the first ball
of radius $R_i+2\beta$ containing a point, register the point if
its distance is at least $R_i-2\beta$. Each nonempty child uses
the old lengths. At $i_*$ hand off the remainder with just its
arcs of length less than $2\beta$.

As in Section~\ref{db:build} a target below $\beta/4$ cannot
split. At the first ball taking any part of it, the target is
still in the batch graph. A step endpoint or surviving terminal
reached in the enlarged ball cannot have met an earlier enlarged
ball, since that would have registered or taken it. Thus its
distance is below $R_i-2\beta$ and the next portion stays in
the ball. The same length bound justifies discarding all arcs
of length at least $2\beta$ at~handoff.

\hd{Contraction and exterior}
At the qualifying root with two heavy balls apply the root tables,
quantile $M_0$, test~\eqref{db:exit}, contraction and attachment
of Section~\ref{db:build}, writing $C_0$ for $C$. Indeed
$2a_0\le b\beta/8$. Keep $\lambda_*$ fixed. Use $b'=b$ above nonroot
mass $2^{-A}H_*$ and $b'=b\Lambda$ at or below it. Both are $o(J)$.

\hd{Two exterior steps}
Use Lemma~\ref{ra:outside} with one change of pivot. The first
exterior call is balanced, using the weighted median $M'$ of the
entrance sums $\nu_v$. Whenever $M'>JT$ make the strict upper call
balanced again. Use the following rule in every other child, namely
the lower child for $M'>JT$ or the upper child for $M'\le JT$.

In such a child take $M'$ to be the least entrance sum strictly
above its current $JT$, if one exists. Recurse on the strict upper
side as usual. At the lower cut every vertex of $V''$ has
$\nu_v<M'$ by the simple round trips in Section~\ref{db:build}.
Consequently $\nu_v\le JT$ throughout $V''$. Finish there directly
by the stopping rule of Lemma~\ref{ra:outside}, using the entrance
pairs as stars. If no sum exceeds $JT$, finish this way on the whole
intersection of the step~balls.

Indeed the stopping rule needs only stars of length at most
$8\lambda_*JT$ and feasible labels on zero-step arcs. The entrance
labels restricted to the indicated set give both, even when their
realizing paths leave it. Use~\eqref{eq:pairclose} directly at $T=0$. All
excursion and separation inequalities are unchanged since they use
only the pivot comparisons, with the median used solely for size.
A call with this second pivot can recurse only to a balanced call.
Since both children of a balanced call have at most half its nonroot
mass, every two successive recursion edges halve that~mass.

Write $S$ for the retained complement of the released blocks.
After an update $\beta'=M_0/(128J)$ make one further test.
If the released mass was less than $\theta W$, test both directions at
the old root
on $S$. Use \eqref{ra:cut} with layer $(i-2,i+2]$ in units of
$\beta'$, testing consecutive disjoint layers through $4b$ only
when the outer mass is between $\theta h(S)$ and $(1-\theta)h(S)$.

Here it suffices to accept any layer of mass at most $C h(S)/b$
with a large constant $C$. Indeed between the two thresholds
there can be fewer than $b/8$ consecutive indices without success
after increasing $C$. A success registers the layer and splits
$S$ into children of mass at most $(1-\theta/2)h(S)$. If neither
test succeeds keep $S$~together.

By Section~\ref{db:build} the inherited bound on $S$ is already
at most $J^3\beta'$ before this extra cut, which preserves
all targets below $\beta'/4$. This gives~\eqref{ra:T}, using
the explicit ends~below.

\Needspace{10\baselineskip}
\subsection{Mass and the explicit ends of the first pass}\label{rb:mass}

Use $f_\beta(U,x)=\Phi_\beta(U,x)/b$ from~\eqref{ra:P} with
the cap $20b$ in place of $20J_0$ and the present $b$.
Thus $0\le f_\beta\le20$. Write $F_\beta$ for the corresponding
mass fraction.
A progress event means a change of scale with released mass below
$\theta W$ and no subsequent split. On such an~event
\begin{equation}\label{rb:rootgain}
                   f_{\beta'}(U,r)-f_\beta(U,r)\ge1/2 .
\end{equation}
Indeed the old heavy balls give $f_\beta<1/2$. If
$F_{\beta'}(b)>4\theta$, split each witnessing walk at each of
its vertices. The old tables give $\nu_v<M_0$ throughout the walk,
so it lies in $C_0$. Its new length is at most $(b+1)\beta'$.
Both directions would start the new tests by $b+O(1)$ and
exceed $(1-\theta)h(S)$ by $2b$. Their intersection contains a
point with $\nu_v\ge M_0$ since these points had mass at least
$10\theta W$. Two simple paths with at most $4b$ steps combined
would give $\nu_v\le4b\beta'<M_0$. This contradiction gives
$f_{\beta'}\ge1$.

We include details of the random estimates since the same batches
will also be used inside the precision operation. For $i\ge1$
let $E_i$ be the event that an actual batch draws a center with
either $a_i$-ball larger than $W2^{-r_i}$ by mass. For $i\ge2$,
if a fixed point still has such a ball, in the preceding graph its
ball of this radius had at least that mass. Drawing a point in
that ball in the opposite direction would have taken the given
point. Thus its probability of surviving with so large a ball is
at most $\exp(-2^{3r_i})$.

When such points exist the remainder
has mass at least $W2^{-r_i}$. Summing by mass, then over the new
draws, bounds $\Pr(E_i)$ by $2s_i2^{r_i}\exp(-2^{3r_i})$.
When every point is used in batch $i$, take a union bound over
the at most $s_i$ points of the original $U$ on the two fixed-point
survival estimates. This avoids conditioning on which points
survived. If the preceding batch took all points, the indicated
survival event is~impossible.

For $i=1$ a qualifying mass of $W/64$ or more gives miss
probability at most $e^{-4}$. Otherwise in one direction let $D$
be the nonqualifying centers excluded for having a ball larger
than $63W/64$. Count ordered reachable pairs inside $D$ with
product masses. Each center reaches mass greater than
$h(D)-W/64$ and is reached by mass less than $W/32$. Consequently
$h(D)\le3W/64$. Even including all qualifying centers the loss
is at most $W/16$. A ball exceeding $W/4$ therefore leaves
$3W/16$ usable mass for the reverse draw. In the all-points case
again sum over the at most $s_1$ original points. This gives
$\Pr(E_1)\le e^{-4}+8s_1 e^{-48}$. In~particular
\[
             \sum_i\Pr(E_i)<1/8,\qquad
             \sum_i r_i\Pr(E_i)=O(1).
\]

\hd{Mass of main calls}
We analyze one first-pass attempt under the clocks of
Section~\ref{rb:ordinary}. Stop on a certificate or on the
analytical stop of that section. At a main entrance let the
ideal law use the fresh bits of the first trial without the
time limit. Define the ideal children by exact distances and
the deterministic exterior and recut, continuing past optional
certificates whenever the required distances~exist.

If a
required solve has no finite solution, use an exit. Thus later
exterior trials can only return the prescribed mathematical
answer or end the computation. On any early stop, even in
such a later trial, count an exit for points that have not
continued. The first trial is rejected
with conditional probability $O(z/A)$, as is each retry.
Consequently a nonnegative function of the main choices paid
on acceptance has expectation at most $1+O(z/A)$ times its
ideal mean, by summing the probabilities of reaching each~trial.

For a function in $[0,B']$, the ideal mean is at most
the mean paid plus $O(B'z/A)$, simply by counting the first
trial. Use these inequalities before any test on total mass,
handoff size or omissions of the whole~attempt.

Count all main calls in Lemma~\ref{ra:couple}, with
$w_0=2^{-A}H_*$. In the ideal law, if the qualifying mass
fraction $p<32\theta$, then with probability at least
$1-256p-1/8\ge3/8$ the ordinary batches have no oversized draw and
$t\le63/64$. Otherwise a qualifying draw occurs with probability
at least $p$, and the first such root has the mass law on that~set.

Conditionally, either progress in~\eqref{rb:rootgain} has
probability at least half or $t\le1-\theta/2$ with at least
that probability. Thus the proof of Lemma~\ref{ra:couple}
gives a positive constant lower bound on $\E(1-t+g)$ for
the gain $g$ there. This quantity lies in $[0,2]$ before
averaging. The same lower bound up to a fixed factor holds
with retries, since $z/A=o(1)$. An interruption before a
point continues gives $t=0$, costing at most another factor
two in this bound. Thus the fixed-point proof there~gives
\[
         \Pr\{N_v>CA+x\}\le\exp(-c(A+x)),\qquad x\ge0,
\]
for the number $N_v$ of visits and fixed large $C$ and small
$c>0$. In particular the mass cap $2CAH_*$ fails with
probability $\exp(-\Omega(A))$, by summing the expected
$h(v)(N_v-CA)_+$ and applying Markov's inequality. Check
the cap before entering a new node, counting that proposed
visit in this~estimate.

Let $Z(U)=\sum_i r_i h(Y_i)$ for the batches at a main call
on $U$ of mass $W$, zero if it does not use batches.
Charge it immediately upon accepting the part, including all
proposed children. For the lower comparison with the ideal
mean, on a terminating trial interrupted before this charge
also count the ideal value on its fresh tape. This costs
at most $4AH_*$ once, and ancestors awaiting exterior returns
have no~batches.

Along successive batches a point pays at
most twice the last $r_i$. Charge this to the logarithmic mass
loss of its child, a final $O(A)$ at exit, or $O(1)$ in
conditional expectation for oversized draws by the bounds above
and the factor $1+O(z/A)$. This sums to $O(AH_*)$ in expectation
even on interrupted branches. The registration estimate needs
the ideal mean $\E_0[Z(U)\mid U]$ at each entrance, where the
conditioning includes the whole past. As $0\le Z(U)\le4AW$,
the discrepancy is $O(zW)$ per entrance. Hence
\begin{equation}\label{rb:batches}
       \E\sum_U \E_0[Z(U)\mid U]=O(AzH_*).
\end{equation}

For an untruncated geometric radius a grid atom has mass at most
$\beta/\vartheta_i$ times the tail starting there. Condition on
missing all earlier enlarged balls and sum over the first hit.
The layer has at most five atoms, and conditioning on all
truncations in a batch multiplies probabilities by at most two
since $2s_i2^{-k_i}<1/2$. Thus the expected registration in
a batch under the ideal law is $O(J'r_i h(Y_i)/b)$ given
its~entrance.

Summing within the call before applying the
acceptance factor, then using~\eqref{rb:batches}, gives
$O(J'AzH_*/b)$ in expectation per first-pass attempt.
The single cuts and the recut cost $O(W/b)$. To count exterior
entrances above cutoff, follow one point during a main call. Every
edge to a new balanced call goes to a strict upper side with
$M'>JT$. Its points are released at that parent, either by the upper
call or in $V'\setminus V''$, since $\nu_v<M'$ on $V''$.

For a point
traversing $j>0$ such edges, its final released block is contained in
the parent of the last such edge. Every two edges halve the mass.
Thus $j=O(1+\log(W/u))$ for a release of mass $u$, with a cap of
$O(A)$ above cutoff. There are at most twice as many entrances plus
two. Charge to the main mass and telescope the logarithms to the
next main call, paying a final $O(A)$ per point on~exit.

An unfinished
main call also costs $O(A)$ per point. This gives $O(AH_*)$ entrance
mass under the main mass cap. Below cutoff allow $O(L)$ further
levels per point, using $b\Lambda$ in place of $b$ there. Thus
exterior registration costs $O(AH_*/b)$. In total the expected mass
registered so far is $O(zH_*/\ell)$ since $J'=O(\ell)$.

\hd{Handoff and the explicit forest}
Let $\alpha_0=kd_0$. Tiny input sets are disjoint and have at
most $O(n^2 2^{-A})$ pairs altogether. At $i_*$ use the preceding
miss argument with radius $a_{i_*}>2\beta$. A point having
at most $W2^{-r_{i_*}}$ mass there has at most
$W/(\alpha_0 2^{r_{i_*}})$ remaining low neighbors. The chance
of surviving with more is at most $\exp(-2^{3r_{i_*}})$.

The expected low count at this entrance is
$O(W^2/(\alpha_0^2 2^A))$, also after the acceptance factor.
In total the expected handoff has
$O(n^2 A 2^{-A})=O(MA/\Lambda^{40})$ arcs. Reject above
$M/\Lambda^{32}$ arcs. Check this limit during enumeration in
Section~\ref{rb:strings} and stop the whole attempt on the first
excess, finishing at most one extra~word.

On these disjoint handoff graphs use Section~\ref{db:last}
with $h_j=h$, inherited anchors, the same $\Lambda$ and local
logarithmic bound $\lceil\log N\rceil$. The proof uses only
positive integer masses of total at most $N$, the surviving
terminals and the initial bound on inherited scales. In
particular keep terminals even if no incident mark remains
in that graph. Every cheap target is still~present.

The total
registration here is $O(H_*L/\Lambda^6)$. Reject the first
pass above $k/\sqrt\ell$ omissions. The probability of rejection
from all these tests, including mass and handoff size, is
$O(z/\sqrt\ell)=o(\ell^{-1/3})$ by Markov's inequality,
conditionally on the entrance to this attempt. For $m'$ handed-off
arcs the solve and
tree cost $O((n+m')L^3+n^{7/4})=o(M/s)$ by Section~\ref{app:detbase}.

At a first small exterior entrance instead continue the given
exterior recursion explicitly with $b\Lambda$ and its own
threshold. Enumerate pairs by lookup, keeping the incident
root arcs. In one main call on mass $W$ the disjoint first
small sets $Y$ satisfy
$\sum |Y|^2=O(n^2 2^{-A}W/H_*)$ by the vertex floor.
This gives $O(n^2 A2^{-A})$ pairs at the main mass cap.
There are $O(L)$ further levels per point, each using
$O(b\Lambda)$ ordinary columns and $O(\ell)$ precision calls
by the uniform algorithm on~\eqref{rb:half}. Charge each root
to its nonempty entrance. Even $O(L^{12})$ per pair and point
fits $o(M/s)$.

Use prefix sums and binary search for mass draws, with fair
bits and rejection from the next power of two. Cap at $CL$
attempts per draw for an arbitrarily small polynomial tail
over polynomially many draws. As for other explicit solves,
use polynomial fallback on~overflow.

\Needspace{16\baselineskip}
\section{Combining local solutions}\label{rb:combine}
\Needspace{10\baselineskip}
\subsection{The exact join}\label{rb:join}

Use $h$ again. The tree and weights stay fixed. A call on $X$
without internal surviving marks returns zero. At or below mass
$2^{-A}H_*$ solve directly by the uniform algorithm and rebuild
the zero-source solution in $w$. Otherwise take the least threshold
$a$ giving a component with at least half of $h(X)$ as in
Section~\ref{ra:pass2}. Denote the intersection with $X$ by $C'$
and write $E'=X\setminus C'$. Use the same disjoint children
and apply their omissions before the entrance test. The full tree
down to the cutoff has
$O(A)$ levels of nontrivial joins, at most $O(A2^A)$ such
entrances, and total mass $O(AH_*)$. Small leaves again contain
only $O(n^2 2^{-A})$~pairs.

\hd{Entering the center}
Use the entering test of Section~\ref{db:second} on $C'$ with
$D_C=B_0a$ in place of $d_0$. For $a=0$ test entering minima by snapshot, close zero using
$p_*$ and return. Otherwise take
$T_c=a/(B_1H)$, $H_0=H/64$, $T$ as in
Section~\ref{sec:one-sample}, and $\rho=T/\Lambda^4$.
Apply the mixed procedure of Section~\ref{rb:setup} at range
$D_C$, precision $\rho$, designating all surviving marks in
$X$. On $P$ the price $-p_*$ restores $w$. Thus we get
$w_1=w+\nabla p_1\ge-\rho\ind_{K_X}$ and
$-D_C\le p_1-p_*\le0$. By~\eqref{eq:prefix}, a walk below
$-D_C$ in $w_1$ gives a certificate at the same~range.

\hd{The three ordinary graphs}
Use the fresh graphs of Section~\ref{sec:one-sample}. Their static
quantile lists also give the intermediate graph. In each direction
use the first key as pilot. Write $u_i,v_z$ for the resulting minima
of $l_{iz}=w_1(iz)$ at the tail and head within $X$, with infinity
for a missing value. Put $t_m=4T$.
Keep the arc exactly~when
\begin{equation}\label{rb:middle}
 l_{iz}\le t_m+u_i+v_z\quad\text{if } u_i,v_z\le t_m,
 \qquad l_{iz}\le t_m\quad\text{otherwise}.
\end{equation}
Explicit ordinary arcs use just the latter threshold.
All pilot arcs obey the same test as other physical arcs.
Thus
\[
    \{l\le4T\}\subseteq G_{\rm mid}\subseteq\{l\le12T\},
\]
as required for the sandwich of Section~\ref{sec:one-sample}.

Apply the ordered cover of Section~\ref{rb:partition} to the
larger fresh graph with ordinary lengths $l$, giving marks
length $w_1+T_c/2+\rho$. Every ordinary path of $w_1$-cost
at most $T$ and each single mark of cost at most $T$ have a
nondecreasing assignment. Omit marks incident to repeated
vertices. For the rest of this join a terminal means an
endpoint of a still surviving mark internal to $X$. Each
has a unique member copy and was a terminal in the first~pass.

In a member meeting a surviving terminal, the two
connecting walks from and to the terminal have combined length
at most $8H_0T_c$ and at most $16H_0$ steps. They use only
marks surviving the first pass. Their $w$-cost is at most
$8H_0T_c$ by telescoping. By \eqref{ra:T} the member lies
in one component at $a/2$. Thus it is contained in a solved
child if it meets $C'$, and otherwise it uses the exterior
solution. A member without terminals uses zero on $w$.

\hd{The second mixed graph}
Follow the earliest nondecreasing copy rule of
Section~\ref{ra:central} on \eqref{rb:middle} and on marks
of cost at most $T$. Skip an ordinary transition if no such
copy exists. For unique endpoints it always exists since
each intermediate arc occurs in the cover input and has
length at most $T_c$. Merge lists explicitly at~repetitions.

To keep all implicit arcs ordinary in Section~\ref{rb:ports},
use the full ordinary graph as a second layer. Link the two
copies of each terminal at zero cost in both directions.
Designate only the returns to the member layer and the long
marks between their unique member copies. Subtract $p_1$ and
apply the member shifts with $B$ equal to the resulting span
plus $\rho$. Use the minimum shifted price on the full layer.
All undesignated constraints hold, since ordinary costs in the
full layer are nonnegative and every undesignated link points
to a minimum price. Use range $D_C$ and precision
$\rho$ in the second mixed computation. Walks project at equal cost in $w_1$.

Replace the intermediate ordinary layer by the smaller fresh graph
and take exact zero-source distances with the same $\rho$ surcharge
on designated arcs. The mixed price remains feasible and removing
arcs can only increase the distances. The returned terminal
member prices $q'$ belong to $[-D_C,0]$. Short paths lift
greedily with no surcharge. Each longer ordinary walk uses
one designated return and each long mark pays once. Thus
\eqref{ra:D} holds with $\theta=\rho$ and $b=\Lambda^4$.

Apply Lemma~\ref{ra:period}, add $p_1$ and rebuild the
zero-source solution on $w$ by closure. Repeated mass is at most
$h(X)/\Lambda^5$ and at most $2|K_X|/\Lambda^4$ marks are lost
in the correction. Summation
over the disjoint levels costs $O(kA/\Lambda^4)\le k/\sqrt\ell$.
Only omissions and the rebuilt values are committed. Their
dependence on the new bits is precisely through the two fresh
graphs, the cover and fixed tie rules. This last fact is used
in Section~\ref{rb:pretrial}.

\Needspace{10\baselineskip}
\subsection{One partition rule for both searches}\label{rb:partition}

In a halving use $p_m=\Lambda^{24}$ and lengths $c^+$ for
\eqref{rb:half}, modified at ports in Section~\ref{rb:ports}.
Give each vertex mass $d_0+1$ plus its list sizes, using just
the base at a port with incidences already charged. Write $M_*$
for total mass. Start $d'$ at the initial value of $W$ in the
precision operation, denoted by $d'_{\rm top}\ge D$.

On the
first decrease and every subsequent decrease save returns of
cost at most the new $d'$ between original points, possibly
outside the child. Inherit them until the next decrease.
At $d'<W/2$ a negative $c$-arc closes negatively for $x'$
by its return. If none exists, zero suffices.
In the ordered cover use mass $h$, $p_m=\Lambda^7$ and fixed
$d'=H_0T_c$.

\hd{One generation}
As in Section~\ref{rb:first} take $r_i=2^i$, $s_i=2^{8r_i}$,
$\gamma=d'/(64J')$, $a_i=d'/8-2i\gamma$, now with
$J'=\roundup{2+\log p_m}$. Use the same mass draws, first
qualification test, and direction restrictions. In later batches
take all remaining points when the number of draws reaches
the vertex count at the start of this generation. There
are at most $J'$ batches even in the explicit cover. Write $B_c$
for a sufficiently large fixed power of two. In an ordinary
batch~put
\[
 k_i=32r_i,\qquad K_i=64J'k_i,\qquad
 \vartheta_i=d'/K_i,\qquad \eta_i=\vartheta_i/(B_c p_m).
\]
Use the same truncated geometric choice as before, replacing
the $\beta$-grid by the $\eta_i$-grid. A ball gives its as yet
unassigned vertices their primary child. For the actual child
include every vertex having no earlier primary assignment and
strictly improving its best previous label in this direction
to at most $\eta_i$. The label of a center is distance from it
minus its radius, on the frozen batch graph. Use all nonempty
actual children, including those having only extra~copies.

Keep the best old label across the insertions of one direction
within this batch, resetting it on changing the frozen graph.
Order the reverse children in insertion order, the unassigned
remainder next, then the forward children in reverse insertion
order. Recurse with unchanged $d'$ on actual children and with
the next batch on the remainder. Each batch, including its
remainder child, is a separate node for~merging.

If the first batch has a qualifying center, use only its two
balls. Set $K_i=64$, $\eta_i=d'/(64 B_c p_m)$. Independently choose
two uniform $\eta_i$-grid radii in $[d'/8,3d'/16)$. Write $F,D'$
for the forward and reverse balls and $F^+,D^+$ for the balls
enlarged by $\eta_i$. In this order use the primary and actual~children
\[
 (X\setminus F,\ F\cap D',\ F\setminus D'),\qquad
 (X\setminus F,\ F^+\cap D^+,\ F^+\setminus D').
\]
The outside children have mass at most $31/32$ of the parent
and the middle one admits paths via the center of length at
most $d'/2$. Keep these as return witnesses and halve $d'$
only in the middle child. In a cover end that child as a single
member. A singleton also ends a~cover.

\hd{The lifting property}
On a walk of length $y\le\eta_i$ use prefix length $t$ as a
threshold at each vertex in the forward direction and suffix
length $y-t$ in reverse. In each direction use the first center
in insertion order with label at most the threshold, or none.
By the triangle inequality the sets of eligible centers grow
along the walk in their respective~directions.

In an ordinary batch take the forward winner if present,
then the reverse winner if present, and otherwise the remainder.
A winner improves strictly on all earlier labels, which exceed
a nonnegative threshold. A selected reverse winner has no forward
primary assignment at its vertex. Thus the copies exist.
Forward winners occupy a suffix and move only earlier in insertion
order. The same holds backwards on the preceding prefix for reverse~winners.

In the qualifying split use the first child in the absence
of a forward hit, the middle child with both hits, and the last child
otherwise. Both thresholds are at most $\eta_i$, so these choices
belong to the indicated actual children. In either split the
indices are~nondecreasing.

\hd{Size, depth and repetitions}
In an ordinary batch the probability of at least $j$ extra
appearances of a fixed point is at most $2/(B_c p_m-1)^j$.
Indeed before truncation a hit by the enlarged ball alone
has probability at most $1/(B_c p_m-1)$ times the primary hit
probability. Apply this at successive first enlarged hits
before primary assignment, then condition once on all radii
being truncated. The three-child case uses two independent
uniform intervals, with one extra requiring one boundary hit
and two extras requiring both. In particular the conditional
mean of $2^{\#\text{ extras}}$ in a generation is
$1+O(\ell/p_m)$.

Switch to explicit computation at mass $M_*2^{-A}$, using
the cover entrance mass in the cover case, or at the first
remainder with $r_i\ge A$. Before this switch every chain
obeys, with the caps specified~below,
\begin{equation}\label{rb:chain}
            \sum r_i=O(A),\qquad \sum K_i=O(A\ell).
\end{equation}
Here one moment bounds depth and both sums. Write $m_X$ for
mass and $f_X=d'/W$ in a halving, $f_X=1$ in a cover.
End a generation's estimate at each handoff and start afresh
in every explicit cover. For some fixed $\epsilon,c>0$ and the
continuing children $Y$ of a generation, excluding remainders
passed to later batches or explicit computation, we~have
\[
 \E\sum_Y 2^{\epsilon r(Y)}m_Y^2 f_Y
              \le(1-c)m_X^2 f_X ,
\]
where $r(Y)=r_i$ in batch $i$ and one in the qualifying split.
Indeed all actual children from ordinary batches lie inside
their centers' $a_i$-balls since the enlargement is less than
$\gamma$. Except on the oversized events $E_i$ of
Section~\ref{rb:mass}, of total probability below $1/8$,
$m_Y f_Y\le(63/64)m_X f_X$. This includes the middle child
which ends or halves $d'$. On failure use factor one.
Primary mass sums to at most $m_X$ and extra mass has mean
$O(\ell/p_m)m_X$. This proves strict contraction at $\epsilon=0$.

For the first two indices the increment divided by $m_X^2f_X$
is $O(\epsilon)$. At $i\ge2$ outside $E_i$, $m_Y/m_X\le2^{-r_i}$,
so $(2^{\epsilon r_i}-1)m_Y/m_X=O(\epsilon)$ uniformly.
On $E_i$ even $2s_i$ full copies suffice, giving~increment
\[
 O\left(\sum_{i\ge2}(2^{\epsilon r_i}-1)s_i^2
                       2^{r_i}\exp(-2^{3r_i})\right)=O(\epsilon).
\]
Thus a sufficiently small fixed $\epsilon$ works, without
conditioning the extra mass on the oversized~events.

Iterate and sum over generations. A continuing nonexplicit
descendant has at least $2^{-A}$ of initial mass and at least
$2^{-O(A)}$ of initial $f$ by the precision ratio. Hence a
chain with $\sum r(Y)>CA$ has probability
$2^{O(A)-\epsilon CA}$. Within a generation $\sum_{j\le i}r_j\le2r_i$,
the final incomplete generation costs $O(A)$ and $K_i=O(\ell r_i)$,
proving~\eqref{rb:chain} including depth. In the explicit cover
use mass at least one and $CL$ in place of $CA$. Check these
caps on prefixes. The first bound is an exponential tail in
$A$, the second in $L$.

At a given point each extra child starts another primary chain.
At the depth caps summing this geometric series gives
$O(A\ell/p_m)$ extra chains in expectation or $O(L\ell/p_m)$
through the explicit cover. In the first $L^3$ generation visits
the conditional moment above bounds the probability of $CL$
extra children by $2^{-CL}(1+O(\ell/p_m))^{L^3}$. With fewer,
depth already precludes $L^3$ visits. Thus besides depth failure
the visit caps cost any desired inverse polynomial probability.
Minimum mass gives $2^{O(A)}L^{O(1)}$ nonexplicit nodes,
including remainders. Choose the depth
constant to cover all outer~entrances.

In a cover keep only arcs of length at most $d'/16$ on
entering the last remainder and finish explicitly without
further handoffs. The all-points rule empties a generation
by $r_i=O(L)$, within $J'$ batches. Thus
$\eta_i\ge T_c$ since $H_0/(B_c\Lambda^7 L\ell)\to\infty$.
The deletion preserves required walks. Concatenating the
ordered children gives the lifting property recursively.
Member connections have length at most $d'$ in the cover input.
Repeated mass is at most twice extra mass, hence has mean
$O(L\ell/\Lambda^7)h(X)$. Redraw independently above
$h(X)/\Lambda^5$, costing a bounded geometric~factor.

\Needspace{10\baselineskip}
\subsection{Separating the two ends of an ordinary arc}\label{rb:ports}

Treat each physical layer of a halving separately. In the member layer freeze \eqref{rb:middle}
before moving repeated endpoints to explicit lists. For positions
using its second test, first take the two lists with $l\le t_m$
and $u_i>t_m$ or $v_z>t_m$. Each lies strictly before a first
pilot in its own direction. Transfer both lists in both
directions as described below. In the other positions let
$a_0$ be the minimum incoming pilot in that test. The row
condition for a target with $v_z\le t_m$~is
\[
 u_i\le t_m,\qquad l_{iz}-l_{a_0z}\le t_m+u_i .
\]
Differences use the original price and the two row offsets.
The transposed test is the same. A former pilot gives its
threshold even when its own arc is now explicit. The remaining
physical graph has fixed eligibility in each~direction.

Use the current nonnegative ordinary cost $l_{iz}=c_{iz}$,
and new independent pilot lists restricted to this remaining
graph to obtain minima $u_i,v_z$ in the two directions. Put
\[
 E^+=\{iz:l_{iz}<u_i\},\qquad E^-=\{iz:l_{iz}<v_z\}.
\]
Again transfer these two direct lists to both directions. Retain
direct arcs at their true cost and length. Choose a dyadic
multiple $H'\ge8d'_{\rm top}$ of $W$ with $H'/W=L^{O(1)}$,
and let $\epsilon'=W/\Lambda^{20}$. The classes for
$t_{iz}=(l_{iz}-u_i-v_z)^+$, with both minima finite, are
$[0,\epsilon']$ named $S=0$ and $(S/2,S]$ for dyadic $S$
from $2\epsilon'$ through $H'$.
For each finite $u_i$ add an exit $o_{i,S}$ per class, and for
each finite $v_z$ one entry $e_z$. Add these arcs with their
indicated true costs and lengths used in the~partition.
\[
\begin{array}{lcc}
 \text{arc}&\text{cost}&\text{length}\\ \hline
 i\longrightarrow o_{i,S}&0&u_i+S\\
 o_{i,S}\longrightarrow e_z&l_{iz}&t_{iz}\ind_{\{S=0\}}\\
 e_z\longrightarrow z&0&v_z .
\end{array}
\]
Insert the middle arc only in its class. A direct arc with
both minima finite still gives its middle arc in that class.
In particular no extra column-dependent test for membership
in $E^+$ or $E^-$ is imposed on this middle arc. Values above $H'$
may be deferred. All other explicit arcs and the designated arcs remain on the
central~vertices.

\hd{A bound on designated arcs}
Here central vertices are all vertices present before the
addition of ports, including the exterior vertices of a join.
Use induced subgraphs on central vertices and ports. A walk
between central vertices projects at its true cost by deleting
connectors. Complete three-arc segments have length at least
cost. Thus saved returns between central vertices cost at most
$d'$ in both $c$ and $x'$, even if they leave the~domain.

Order records by cost $c$, arc count, designated count $j(P)$
and last arc name. Copy changes are free and common extension
preserves weak order. Allow empty walks everywhere. If a
nonpositive record has $j(P)>b=\floor{2d'/W}$, trim to its
first and last central vertices. Only nonnegative undesignated
arcs are lost. Lemma~\ref{lem:count} with $\delta=\epsilon=W/2$
bounds the $x'$-cost of the projected walk~by
\begin{equation}\label{rb:closewalk}
                   c(P)-(W/2)j(P)<-d' .
\end{equation}
Before the first decrease, $d'\ge D$, so prepend the realizing
prefix in $x$ by~\eqref{eq:prefix}. After a decrease append the
saved return and extract a negative cycle for $x$. Check counts on completed
snapshots and on settlements before propagation, independently
of tentative offers or table~order.

\begin{lemma}[Reference walks]\label{rb:references}
For every vertex $v$ choose a least zero-source record $P_v$
among walks with $j\le b$ in the current domain, resolving
remaining ties by the sequence of arc names. This choice
exists even in the presence of a negative cycle. It has
polynomially many arcs and length at most $2d'$ apart from
at most two final arcs. Until a certificate is found, no
settled nonpositive record at $v$ can beat $P_v$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:count} applies also on the graph with~ports.

Since $d'/W\le2^{O(A)}$, the bound on its number of simple
pieces is polynomial. The empty walk competes, so
$c^+(P_v)\le bW/2\le d'$.
A nonempty minimizer starts with a negative arc, since
dropping a nonnegative first arc improves the record.
It therefore starts centrally. For each complete three-arc
segment on it we have $l_{iz}\ge\max(u_i,v_z)$, since otherwise
its direct arc saves two hops at equal cost. If $S=0$ its
length is $\max(u_i+v_z,l_{iz})$ and otherwise it is
$u_i+v_z+S\le 2l_{iz}$. This proves the length bound,
with just a possible unfinished segment at the end.
The final assertion follows from~\eqref{rb:closewalk}.
\end{proof}

Store one record per copy, with no count index. At the top,
central winners are realized since nonempty winners start
centrally. Labels lie in $[-d'_{\rm top},0]$ by the count test,
so deferred arcs above $H'$ cannot violate feasibility.
Check central inequalities by one full snapshot. Feasibility and
realization imply exact distances. Without ports use length $c^+$.

\hd{Explicit exits}
Enumerate small domains. At a last remainder temporarily
delete arcs longer than $d'/16$, all on explicit or direct
lists since $\epsilon'\le d'/16$. Solve the remaining graph
in true costs by the uniform algorithm. A negative cycle
projects to one for $x$. For zero-source distances resolve
ties by breadth-first search from zero labels in the tight
graph, minimizing counts by layer then last arc~names.

Alternate full snapshots retaining old values and closures
under this solution, checking~\eqref{rb:closewalk}. By splitting
at the last deleted arc, after $t$ such steps the records
are least among walks with at most $t$ deleted arcs. Each
reference has at most $32+2$ of them. Thus after 34 steps
records equal reference tuples or we have a certificate.
One further snapshot verifies feasibility or yields a
certificate. Small domains need just the initial~solve.

At base mass $d_0+1$ and $M_*=O(nd_0\ell)$ small leaves
enumerate $O(n\ell/2^A)$ pairs per point. The same mean
bounds short arcs at the last remainder by the missed-ball
argument of Section~\ref{rb:mass}, since $a_{i_*}>d'/16$.
In covers the base $kd_0$ and mass at most $H_*$ give
$O(n/2^A)$ per point. At generation caps summation costs
an expected factor $O(A\ell^{O(1)})$ per entrance. Explicit
solves, shortest paths and cover retries fit since
$n/2^A\le d_0/\Lambda^{40}$. Section~\ref{rb:navigation}
explains~extraction.

\Needspace{10\baselineskip}
\subsection{Joining the child solutions of a halving}\label{rb:merge}

Between internal child runs a connection changes copies
at one vertex or traverses one arc between arbitrary~copies.

\begin{lemma}\label{rb:connections}
Fix a walk of polynomially many arcs and length at most $4d'$
before drawing the partition at the current batch. It has a lift
using $T'$ connections with $\E(1+T')=O(K_i)$ and
$1+T'\le C L B_c p_m K_i$ except with any prescribed inverse
polynomial probability. Both bounds allow two additional final~arcs.
\end{lemma}
\begin{proof}
Take longest pieces of length at most $\eta=\eta_i$, following
each by a single arc if one remains. Counting these arcs as
separate pieces gives $O(1+d'/\eta)$ pieces. Restore primary
copies at piece endpoints. Fix the centers and split type.
In an ordinary batch initially omit the geometric~truncation.

In one direction let $N(x,t)$ count centers of label at most
$t$ at $x$. Put $\mathcal H_j=\sum_{k=1}^j1/k$ and
$\Phi(x,t)=\E\mathcal H_{N(x,t)}$. For $t\ge0$,
\[
 0\le\Phi(x,t+\eta)-\Phi(x,t)=O(1/(B_c p_m)).
\]
Indeed, given the larger set of size $k$, each center
independently passes the smaller test with probability at
least $p=1-1/(B_c p_m)$ by the one-step grid tail.
For $R\sim\mathrm{Bin}(k,p)$ the binomial formula~gives
\[
    \E(\mathcal H_k-\mathcal H_R)\le\E[(k-R)/(1+R)]\le(1-p)/p.
\]
In a qualifying split there is just one center and the estimate
follows from the uniform~grid.

Orient a piece from $u$ to $v$ in the direction being counted
and let $y$ be its length. Given the radii, order centers by
first eligibility, breaking simultaneous entries by name.
The winner changes only at record minima of the independent
insertion permutation. Counting a first hit after $u$ as a change,
the expected number given the radii is at most
$\mathcal H_{N(v,y)}-\mathcal H_{N(u,0)}$.
Restoring the threshold at $v$ to zero costs at most
$\mathcal H_{N(v,y)}-\mathcal H_{N(v,0)}$ in conditional
expectation, since the first of $k>0$ eligible centers misses
a subset of size $j$ with probability $(k-j)/k$.

At $u$ the threshold is already zero. Together the two directions
pay for every change of child, since the primary assignment is
the same rule with both thresholds zero. For a single arc longer
than $\eta$ use these tests only to count changes. Equal primary
children admit the arc internally, and distinct ones need just
one~connection.

Averaging over radii and applying the grid estimate
$\lceil y/\eta\rceil$ times gives an expected charge of at~most
\[
 \Phi(v,0)-\Phi(u,0)+O((y+\eta)K_i/d')
\]
in this direction. The differences telescope separately in each
direction and $\Phi\le\mathcal H_{s_i}=O(K_i)$. Conditioning on
truncation costs a constant factor by $2s_i2^{-k_i}<1/2$.

Given the radii, successive relative ranks are independent uniforms.
Thus the number of records has exponential moment at one at most
$\prod_{j\le s_i}(1+(\exp(1)-1)/j)=\exp(O(L))$.
A union bound gives $O(L)$ records per piece in both directions
with the required tail. Two final arcs add at most two~connections.
\end{proof}

\hd{A pass of the merge}
Close common starting records $S^t$ separately in each child
including the remainder, using its returned price only for
ordering. For the result $r^t_C(v)$ write $R^t(v)=\min_C r_C^t(v)$,
with all pass $-1$ records infinite. Use a full parent~snapshot
\begin{equation}\label{rb:simultaneous}
 S^{t+1}(v)=\min\left\{R^t(v),
               \min_{uv}\big(R^t(u)\cdot uv\big)\right\},
 \qquad S^0(v)=\varnothing ,
\end{equation}
in record order, with $\cdot$ denoting extension and
$\varnothing$ the empty walk. Thus labels decrease weakly and
costs stay nonpositive. Use starting costs $S^t(v)-p_C(v)$
under child price $p_C$. Extension strictly increases the
reweighted cost and hop count pair lexicographically.

Propagate only settlements improving $r^{t-1}_C(v)$, called
active. Indeed the old records are internally closed, and a
prefix failing to improve cannot improve by any common suffix.
Likewise retain $S^t$ and send only rows improving $R^{t-1}$
in snapshots. All unchanged offers are already included.
Apply~\eqref{rb:closewalk} before propagation and on completed
snapshots. Test stability after a snapshot by an unchanged~pass.

\begin{lemma}\label{rb:passes}
Before the split fix the references of Lemma~\ref{rb:references}.
For each $v$ there is a pass bound $T_i(v)$ determined by
the split alone, with
\[
 \E T_i(v)=O(K_i),\qquad T_i(v)\le H_i=C L B_c p_m K_i
\]
except, for the second assertion, with any prescribed
inverse polynomial probability. The mean estimate also holds after fixing
the centers and the choice of split type, before drawing
radii and insertion orders. By this bound the search
has terminated or every copy at $v$ has the reference
tuple. The bounds include a further pass to test~stability.
\end{lemma}
\begin{proof}
Follow the lift of $P_v$ in Lemma~\ref{rb:connections}.

One closure propagates each internal run and one transition
\eqref{rb:simultaneous} each connection. A better prefix
suffices by weak order under extension even with more designated
arcs. A count violation terminates the search. Otherwise the
final record cannot beat $P_v$ either. One further snapshot
and closure give its tuple in every copy. Thus take the
connection count plus a~constant.

Stability gives agreement
across copies and all parent inequalities, hence exactness
by realization. This proves correctness from the explicit
exits by induction. Stop the attempt after passes
$0,\ldots,H_i-1$ if still unstable. One connector and one simple
internal leg per pass give a polynomial record~bound.
\end{proof}

\Needspace{12\baselineskip}
\section{Comparisons in a long row}\label{sec:rows}

Use Fredman's difference identity~\cite{Fredman} with
$A\asymp U$ from Section~\ref{rb:setup}. Put
$s=\lfloor cL/A\rfloor_2$, rounding down to a power of two
with sufficiently small $c>0$.

\begin{lemma}\label{lem:row}
Let $X_1,\ldots,X_h$ be arbitrary reals and $C$ a fixed symmetric
set of $2^{O(A)}$ real constants containing zero. Suppose
\[
        \ell\le A\le\sqrt L,\qquad
        1\le q\le\min\{s,A^2\ell^{C_q}\},\qquad h\le qs
\]
for a fixed $C_q$. In expected $O(hA)$ time we can construct a
common word, $O(A)$ bits per position and $O(h)$ private words
in total. The rank of $X_u-X_v$ in $C$, including an equality
bit, takes constant~time.

For any packed subset of at most $s$ positions, a minimum and
all comparisons with one pivot take constant time under the
landmark convention below. With the shared tape of
Lemma~\ref{rd:average} a threshold partition takes expected
$O(\ell)$ time. The common tables cost at most $2^{\epsilon L}$
for any fixed $\epsilon>0$ by the choice of $c$.
\end{lemma}

\hd{Landmark convention}
For keys $X_u+Y_u$ compare the cells of $X_u-X_v$ and $Y_v-Y_u$
among the constants. Singletons determine equality. Only a shared
open gap needs an actual comparison, charged separately to the
caller along with any scan of that word. A partition may compare
a pivot to the actual threshold. The offset cells and tie order
are fixed during tabulation for each block and offset system of
Section~\ref{rb:tables}. Find them by binary search, indexing by
names. Only names and codes enter the lookup~key.

\Needspace{10\baselineskip}
\subsection{The code for a short row}\label{rd:codes}
\begin{lemma}\label{rd:sign}
For $d=O(s)$ coordinates and $2^{O(A)}$ given tests
$X_j-X_k-c_e$, all signs, including zeros, can be read from a
code of $O(d A)$ bits built in expected $O(d A)$ time after
$2^{O(sA)}$ shared~preparation.
\end{lemma}
\begin{proof}
Include zero constants on all pairs. View test $f_e$ as an edge
of length $|f_e|$, negating on reversal. In a forest write
$f_e=C_e+\sum\pm f_i$ along its path, where $C_e$ sums signed
constants. We require maximum path length term $m_e\le T|f_e|$,
$T\le d$.

\hd{Reading a forest}
For $P=2^{16\lceil\log(2+L)\rceil}$ record edges, signs,
sorted positive lengths $s_i$ by rank and
$\lfloor Ps_i/s_{i+1}\rfloor$. For each $s_i$ record the prefix
of $|C_e|\le2d s_i$ by size and, for its maximum $\rho\ge s_i/P$,
$\lfloor P^2s_i/\rho\rfloor$, null otherwise. Use binary search
on the discrete forest's constant list and $O(\ell)$ comparisons
of multiples per~ratio.

At $m_e=0$ or $|C_e|>2d m_e$ use the constant sign. Otherwise
normalize by $m_e=s_i$. A null ratio permits replacing $C_e/s_i$
by zero to error $1/P$. Else divide $C_e/\rho$, tabulated by
comparing fixed multiples to mesh $P^{-2}$, by the recorded
estimate of $s_i/\rho\ge1/(2d)$, with error $O(d^2/P^2)$.
Multiplying adjacent ratios with downward rounding to mesh
$1/P$ errs by at most $2d/P$ per path term. Total error is below
$1/(4d)$, giving the sign since $|f_e|/m_e\ge1/T$.

\hd{Constructing a forest}
At depth $j$ use tests on walks of at most $5^j$ original edges
between the $d_j$ remaining positions. At $d_b<16$ find the
shortest test per pair by binary search and take a minimum spanning
tree. Its bottleneck bound has $T_b=1$ by edge exchange.
Otherwise recurse on $\lfloor d_j/16\rfloor$ uniform distinct
anchors, taking $T_j=16^{b-j}\le d$. Attach every other position
by its shortest one- or two-test link to an anchor. The translated
anchor values are ordered by tests of four current~edges.

Read this provisional tree. Accept the direct cases and
normalized magnitudes estimated at least $3/(2T_j)$.
Acceptance proves the bound and $m_e\le T_j|f_e|/2$ suffices.
Add the shortest edge of every failing pair and take a minimum
spanning tree, which cannot increase~bottlenecks.

For a tested $uv$ of length $r$, if $u$ is an anchor or has one
within a single link of length $r$, the attachments cost at most
$r,2r$. Together with $uv$ they yield an anchor test of at most
five current edges and length at most $4r$. Hence
$m_e\le4T_{j+1}r\le T_jr/2$. Failures thus precede the first
anchor in shortest-test order. Missing the first $k$ has probability
at most $(31/32)^k$, giving $O(d_j)$ expected failures. Retry
above a large multiple of $d_j$, with probability at most $1/4$.

A test index costs $O(5^j A)$ bits. Retaining $O(d_i)$ edges
from each deeper level $i$ still costs $O(d_j5^j A)$ here.
This also pays for searches, sorting and relabeling smaller
components. The expected sum including retries is
$O(\sum_j(4/3)^jd_j5^j A)=O(d A)$. Enumerate walks, forests,
codes, comparisons and failed-pair lists in $2^{O(sA)}$ total
work. Malformed keys get arbitrary replies. All signed sums
and multiples have polynomial~size.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Translating comparisons through neighboring entries}
We now prove Lemma~\ref{lem:row}.
At depth $i$ put $a_i=4^i A$, $s_i=s/4^i$, $C_0=64C$ and $C_{i+1}=4C_i$, where $jC_i$ denotes a $j$-fold sumset. Then $\log|C_i|=O(a_i)$. Start with $h_0=h$. For $h_i\le s_i$ apply Lemma~\ref{rd:sign} with $a_i,s_i$.
This costs $O(h_i a_i)$ in expectation since $s_i a_i=sA$.
Tabulate the sumsets and translated ranks by sorting sums of
$64\cdot4^i$ original constants, coalescing~duplicates.

Otherwise choose a uniform subset $Y$ of $h_{i+1}=\lfloor h_i/256\rfloor$ positions and recurse once on $Y$. For any subset $E$ let $P_u,S_u$ be the inclusive predecessor and successor of $X_u$ in $X_E+C_i$, and let $T_u$ be the inclusive predecessor in $X_E+2C_i$. Store a position, offset and equality bit for each, using sentinels for missing values. The exceptional pairs form the directed~set
\[
      \mathcal A(E)=\{(u,v):P_u<X_v+c'<S_u\text{ for some }c'\in C_i\}.
\]
To compare $P_u=X_w+\alpha$ with $X_v+c'$, compare $X_w+\alpha-c'$ with $T_v=X_b+\beta$. The former is an item of the list defining $T_v$. Hence the comparison and the equality bit of $T_v$ determine its order relative to $X_v$. The needed test is the rank of $X_w-X_b$ at $\beta-\alpha+c'\in4C_i$. The same applies to $S_u$. Outside the gap, $P_u$ alone and its equality bit suffice. Missing neighbors use the corresponding infinite~inequalities.

\hd{Grouping the records}
For the recursive data with $E=Y$ store the exact ranks of the exceptional pairs. Otherwise only $P_u,T_v$ are needed, each depending on one endpoint.
Order left names by their chains of $P$ ancestors from the last level down, and right names by their $T$ ancestors. Descendants of each name are consecutive. The last level $H$~satisfies
\[
 H\le\lceil\log_{64}q\rceil,\qquad s_H\ge s^{2/3}/4,\qquad
 z_i^2\le4h_i/16^i\quad(h_i>s_i),\qquad z_i=\lceil h_i/s_i\rceil.
\]
Here $h_i/s_i^2\le16^{-i}$. Require $O(h_i)$ exceptional pairs in total and $O(\ell)$ per left name for $Y$. Both tests are justified below. The distinct records in the chains from depth $i$ take $O(\sum_{j\ge i}h_j a_j)=O(h_i a_i)$ bits. A cut repeats at most one chain, taking $O(\ell 4^H A)=o(sA)$ bits. Thus greedy groups with at most $s_i$ names and $O(sA)$ bits number $O(z_i)$ on each side. Two group words and the terminal code determine all pair ranks by lookup. Traversing the chains costs $O(h_i\ell)$ apart from writing their~records.

\Needspace{10\baselineskip}
\subsection{Predecessors from short residues}\label{sec:residue}
We now construct the three neighbors for $Y$. Take the left groups of $Y$ as $g=O(z_i)$ segments. Within each use a short code on $4C_i$ to order all $X_w+\alpha$ for $\alpha\in C_i$ or, separately, $\alpha\in2C_i$. Break ties by position and offset. Only the code is materialized. Search for $(X_u,+\infty)$, retaining two strict enclosing endpoints. If the predecessor is equal in value use it also as the inclusive~successor.

Let $N$ be the number of items strictly between the endpoints. Store just a power-of-two upper bound $T$ on $N$, initially the rounded list size. Zero ends the search. Let $B$ be the smallest power of two at least $8g$, $K=\min\{B,T\}$ and $\Delta=T/K$. In each segment let $l$ count items at most the left endpoint and $r'$ count those below the right one. Request~only
\[
          f(x)=\lfloor x/\Delta\rfloor\bmod 2B
\]
at the two ranks. Their difference modulo $2B$ is the exact quotient difference $d$ because it lies in $[0,K]$. Use $w=d$ when $\Delta=1$ and $w=(d-1)_+$ otherwise. Take $w$ consecutive packets of $\Delta$ items starting just after rank $l$. For $\Delta>1$ the number left over in a segment is less than $2\Delta$. Thus, with $W=\sum w$ and $S=\Delta W$,
\[
                    N-T/4\le S\le N,\qquad W\le K .
\]
If $4S<T$, halve $T$ rounding down. Otherwise choose one of $K$ slots uniformly, assigning the first $W$ to the packets in segment order. A vacant slot does nothing. For an occupied one retrieve the full $l$ only in the selected segment and compare the packet median to the real query. Replace the appropriate endpoint. The pivot itself leaves the active~interval.

In median order, packet $j$ removes at least $\Delta\min\{j,W+1-j\}/2$ items, since the medians before or after it certify half their packets. The conditional expected decrease of $N$ is at~least
\[
       \frac{\Delta}{2K}\sum_{j=1}^W\min\{j,W+1-j\}
          \ge\frac{S^2}{8T}\ge\frac{T}{128}.
\]
On a halving step $N<T/2$. Thus $N+T$ contracts in conditional expectation by a factor at most $255/256$ in either case. All searches at one depth can use the same fresh $\log B$ bits, truncated to $\log K$ per query. The initial sum of potentials is $2^{O(a_i)}$. By Markov's inequality a sufficiently large constant times $a_i$ steps makes the probability of a timeout at this depth less than $1/16$.

\hd{Word cost}
Bucket the endpoint requests by right group. A request, with local serial number and offset, takes $O(a_i)$ bits. Scan the buckets once for each left segment. Every finite endpoint comes from $Y$. Its right group, the
segment's left group and the terminal code give its rank residue,
since offset differences are in $4C_i$. A second lookup with
the same key returns the full left rank in the chosen segment.
Infinite endpoints use the two boundary ranks. With $O(s_{i+1})$ requests per word the work~is
\[
       O\big(h_i+g(1+z_i+h_i/s_{i+1})\big)=O(h_i).
\]
Each reply keeps only local serial number, segment, side and residue, hence $O(\ell)$ bits. Concatenate replies before restoring their order by stable binary partitions. The work is $O(\ell+h_i g\ell^2/(sA))=O(h_i)$. For $A\ge\ell^2$ use $g=O(s)$, and otherwise $g=O(q)=O(\ell^{4+C_q})$. The replies to one position fit in a constant number of words, so the packet and its median are recovered in constant~time.

\Needspace{10\baselineskip}
\subsection{One sample for listing and querying}
Take a uniform subset $E\subseteq Y$ of size $\min\{|Y|,s_{i+1}\}=\Theta(s_i)$. It is marginally uniform in the current row. Build its short code on $4C_i$ and find its neighbor records by binary search in $O(h_i a_i)$ expected time. For each $u$, order names $v$ by their closest translate on or above $X_u$, omitting nonexistent items. Every name contributing from that side to $\mathcal A(E)$ precedes the first sampled name. The probability of missing the first $j$ names is at most $\exp(-j|E|/h_i)$. The lower side is identical. With sufficiently large constants the total and maximum left degree~bounds
\[
          O(h_i z_i),\qquad O(z_i\ell)
\]
therefore hold simultaneously with probability at least $15/16$, by Markov's inequality and a union bound over $h_i\le L^2$ names. For $Y$ the corresponding bounds are $O(h_i)$ and $O(\ell)$, with the same~probability.

Divide the current names into consecutive groups of at most $s_i$.
Count $\mathcal A(E)$ for every group pair using only the short
code of $E$ and the records $P,S,T$ against $E$. Return counts
by left name as well, in one packed array per group pair. Accumulate
by packed addition using fields wide enough for $h_i$. After
checking these totals, list the pairs in the same group order.
The list contains $\mathcal A(Y)$. Send one request batch for
each of $P,S$, paired with $T$ on the right, and merge replies
by ordered~pair.

On each candidate the two child ranks for $P_u,S_u$ against $T_v$ determine membership in $\mathcal A(Y)$ and the full rank outside that set by lookup. Count the remaining pairs and check the degree and size tests
for $Y$ before using real binary search on these $O(h_i)$ pairs. The list of $O(h_i z_i)$ records with $O(a_i)$ bits each can be joined to the group labels and sorted back by local names~in
\[
 O\big(h_i+(z_i^2+h_i z_i/s_i)\ell\big)=O(h_i a_i)
\]
operations. Use $O(\ell)$-bit stable partition keys, one tail per group pair,
and attach labels by sorting jointly and broadcasting across~words.

Reject a level on a failed size test or timeout, discarding its descendants. The tests use the marginal bounds before rejection. Conditional on any fixed input the recursive call returns correct data. Its worst expected cost~obeys
\[
      T_i\le2(C' h_i a_i+T_{i+1}),\qquad
                          h_{i+1}a_{i+1}\le h_i a_i/64.
\]
This gives $O(hA)$, including the fair bits for sampling. Retain the top sample $E$ and the exact ranks on $\mathcal A(E)$. Keep the top group words for batched rank requests during the following~construction.

\Needspace{10\baselineskip}
\subsection{A minimum from two further samples}

For $h\le s$ the short code suffices. Otherwise write $G_D(v,Y)$
for the open gap containing $X_v$ among $X_Y+D$, empty on
equality. Put
\[
 D_j=8^{2-j}C\quad(0\le j\le 2),\qquad Y_0=E.
\]
For $j=1,2$ sample all names independently to obtain $Y_j$
at dyadic rate within a factor two of $s^{-(3-j)/3}$. Use
independent samples. For $j=1,2,3$~form
\[
 H_j(v)=\{v\}\cup\left\{w:X_w+c'\in
    \bigcap_{k<j}G_{D_k}(v,Y_k)\text{ for some }c'\in D_{j-1}\right\}.
\]
These lists are nested, with $H_1(v)$ given by $\mathcal A(E)$
and the diagonal. Put $F_j(v)=Y_j\cap H_j(v)$ for $j=1,2$.
Require, for all~names,
\[
 |H_j(v)|=O(s^{(4-j)/3}\ell),\qquad
 |F_j(v)|=O(s^{1/3}\ell).
\]
For $H_1$ this follows from the listing test. For $H_{j+1}$ use
the two geometric tails at $Y_j$ alone. Conditional on the
preceding lists the bound for $F_j$ follows by binomial tails.
Retry both samples on failure. A union bound gives success
probability at least one~half.

\hd{A local comparison}
Keep the short code of $Y_0$ on $8D_0$. Besides the original
records on $D_0$, store $P,S$ on $2D_0$ and $T$ on $4D_0$.
The predecessor rule then compares at every $c'\in C$ outside
$G_{2D_0}(v,Y_0)$.
At $j=1,2$ store at each name $v$ the inclusive predecessor
and successor of $X_v$ among translates of $F_j(v)$ by $2D_j$
and separately by $4D_j$, with equality bits. These records
use $O(A)$ bits per position. Keep the pair
ranks on $F_j(v)$ at $8D_j$ and on $H_3(v)$ at $C$ in private
words. Each square takes $O(s^{2/3}\ell^2 A)=o(sA)$~bits.

Suppose a single name $u$ has been chosen~and
\[
 X_v+a\in\bigcap_{k<j}G_{2D_k}(u,Y_k),\qquad
 X_w+c'\in\bigcap_{k<j}G_{2D_k}(v,Y_k)
              \quad(a,c'\in C).
\]
Using the ranks of $F_j(u)$ alone with the records of $v,w$,
we determine the sign of $X_v-X_w-c'$ unless
$X_w+c'\in G_{2D_j}(v,Y_j)$.

Indeed write $P$ for the predecessor at $v$ with $2D_j$
and $T$ for the successor at $w$ with $4D_j$. When both
names belong to $F_j(u)$, test by lookup~whether
\[
            X_v\ge P\ge T+c'\ge X_w+c'.
\]
The outer comparisons are given, including ties. Test the
reversed inequalities with the other two records as well.
Every successful test gives the exact~sign.

Let $I$ be the closed segment between $X_v$ and $X_w+c'$.
If $X_v\ge X_w+c'$ and $I$ meets $X_{Y_j}+2D_j$, then
$P$ exists in $I$. Indeed the meeting name lies in $H_j(v)$.
Also $P-c'$ is a translate by $4D_j$ in $I-c'$, so $T$ exists
between $X_w$ and $P-c'$.

To check all memberships, for every
$k<j$ the intervals $I,I-c',I+a$ lie in the $D_k$ gaps
at $v,w,u$, respectively. Translating back any forbidden item
would give an item of $X_{Y_k}+2D_k$ in $I$. The offsets of
$P,T+c'$ after any of these shifts belong to $8D_j=D_{j-1}$.
Thus the required names belong to the corresponding local lists,
including $F_j(u)$. The other direction is identical. This
proves the sign rule, including singleton~equalities.

\hd{Queries}
Determine signs in stages. Retain the lookup keys of earlier
stages so the next table can recover their signs. There are
constantly many keys of $O(sA)$ bits each.
For a pivot take $u=v$ throughout. Every sign still missing
after the two further samples has $w\in H_3(v)$ and is read
there. This also gives a single rank in constant~time.

For a minimum eliminate the loser of every fully determined
comparison after each stage, reporting any encountered landmark
ambiguity. The true minimum survives. At each further sample
choose any survivor $u$. For each other survivor $v$ some sign
in the comparison from $u$ to $v$ is still missing, supplying
the required $a$. For $v=u$ take zero, since a missing sign
requires nonempty gaps. Thus the local rule applies to all
remaining unknown signs at once. Return a lone survivor immediately. After both
stages choose a survivor $v$. All survivors now belong to $H_3(v)$, so one
last lookup gives the minimum. Only query positions participate
in the~comparisons.

\hd{Construction}
The common short code and neighbor records at $Y_0$ cost
$O(hA)$ by Lemma~\ref{rd:sign} and binary search. For any
batch of $b'$ ranks on the original row at $64C$, the group
sort and return costs $O((h+b'/s)\ell)$ since $z_0^2=O(h)$.
Use the same sort to attach sample bits by name. Every batch
below has $O(hs)$ requests, since $\sum_v|H_1(v)|=O(hq)$
and each retained square fits in one word. Split each long
$H_1(v)$ list into chunks of at most $s$ names and keep a tail
per list. There are $O(h)$ chunks in~all.

For $j=1,2$ obtain $F_j(v)$ from $H_j(v)$ and request its
square and the ranks against $v$. By lookup these give the
neighbor records, also for $D_j$. To filter $H_j(v)$ to
$H_{j+1}(v)$, test each $c'\in D_j$ against the old gaps and
the new $D_j$ gap using these two new endpoints.
Local endpoints suffice once the old tests pass, since every
translate of $Y_j$ by $D_j$ on the segment has its name in
$F_j(v)$. Check the $D_0$ gap directly from the original $Y_0$ records
as in listing $\mathcal A(E)$.

For each candidate $w$ request
its ranks against $v$ and the other endpoint names in one batch.
These offsets are in $64C$. Filter packed chunks by lookup,
checking sizes before forming each square. Finally request
the $H_3$ squares and discard the group~words.

This costs $O(hA)$ in expectation. Each lookup uses $O(sA)$
bits. The longest retained offset involves $O(4^H)=O(q^{1/3})$
original constants. Temporary forest tests can multiply this
by $5^j$ at local depth $j$, still polynomial in $L$. The
following threshold search finishes the proof of Lemma~\ref{lem:row}.

\begin{lemma}\label{rd:average}
For any constructed codes, $t$ threshold partitions fixed before drawing
$O(\ell^2)$ shared fair bits cost $O(t\ell+\ell^2)$ in expectation,
besides resolving landmark ambiguities. The same bound applies to
a stopped prefix, charging the entire specified~collection.
\end{lemma}
\begin{proof}
Compare the pivot directly with the threshold and
settle the implied side including all ties at its value. Stop on a
landmark ambiguity, bounding the cost by continuing with exact~comparisons.

Share ranks by pivot number. With $k$ entries choose index
$1+\floor{kZ/2^a}$ with $a=\ceil{4\ell}$ fresh fair bits for $Z$.
Each index has probability at most $1/k+2^{-a}$. For pivot rank $j$
the next size is at most $\max(j-1,k-j)$, thus at most $4k/5$ in
expectation. Scan any remainder after $C\ell$ pivots at expected
cost $O(1)$ for large $C$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Construction cost and table size}\label{sec:fullwords}
A group specifies the color among $Q_*=2^{C_QA}$ colors,
$O(q)$ sampled names of $O(A)$ bits and the signs of
$q^2 2^{O(A)}$ anchor-difference tests on $O(q)$ coordinates.
Lemma~\ref{lem:difference} bounds the group count by $2^{O(qA)}$.
After all other constants choose $c$ so this count and
$2^{O(sA)}$ table work are each at most $n^{1/32}$ and
$Q_*\le n2^{-C_0qA}$ as required by Section~\ref{rb:pretrial}.
Section~\ref{rb:strings} sums the block and tail~costs.

Queries read only a constant number of private words per lookup.
Filtering and transposition move a short code and a local~address.

Condition on the groups and landmarks. Use independent random tapes
for the rows and restart each row at twice its mean bound. By
Markov's inequality the cost for a row of length $h_i$ is dominated
by $c_iG_i$ with $c_i=O(h_iA)$ and independent geometric $G_i$
of success probability $1/2$. For $c_{\max}=\max_i c_i$ we~have
\[
        \E\exp\!\left(\frac{c_iG_i}{8c_{\max}}\right)
        =\frac{1}{2\exp(-c_i/(8c_{\max}))-1}
        \le \exp\!\left(O(c_i/c_{\max})\right).
\]
Multiplication and Markov's inequality give total cost
$O(\sum_i c_i+Lc_{\max})=O(MA)$ with the required tail, since
$h_i\le qs$ and the total length is $O(M)$. This also bounds
the expectation for all sample sizes in Section~\ref{rb:ordinary}.

\Needspace{12\baselineskip}
\section{One sampled rank at each scale}\label{sec:one-sample}
\hd{The graph used at commitment}
After the first mixed solve of Section~\ref{rb:join}, write $l_{iz}$
for the nonnegative ordinary prices. We construct $G(t)$~with
\[
                 \{l\le t\}\subseteq G(t)\subseteq\{l\le4t\}.
\]
Put $T=T_c/64$ and $t_c=16T$. The static pilot of~\eqref{rb:middle}
at $4T$ gives $G_{\rm mid}$, while fresh bits determine $G(T)$
and $G(t_c)$. Thus
\[
 \{l\le T\}\subseteq G(T)\subseteq G_{\rm mid}\subseteq G(t_c)
                 \subseteq\{l\le T_c\}.
\]
Use $G(t_c)$ for the ordered cover. A mixed price on the intermediate
layer stays feasible on $G(T)$ for exact closure. Thus only the fresh
graphs affect committed distances and the cover. Break ties as in
Section~\ref{rb:setup}. Failed attempts commit~nothing.

\Needspace{10\baselineskip}
\subsection{Sampling the columns}

In each direction sample the $d_0$ original column slots
statically at rate $q/d_0$ as in Section~\ref{rb:tables}.
Order by price and row name. Denote the finite static prices by
$P_1,P_2,\ldots$. Unavailable slots count as infinities. The outer mask of
Section~\ref{rb:strings} restricts the scans to the real join
domain, before any restrictions to members of a~cover.

At each real column draw $D_e=\Lambda^{10}$ fresh slots with
replacement, $\Lambda=2^{\ceil{\log L}}$. Use empirical ranks
scaled by $q/D_e$ and let $f_x$ be the empirical fraction priced
at most $x$. Take $b$ a large integer multiple of $\ceil{\ell}$ and
$b_0$ a sufficiently large constant multiple of $b$.

If $q f_t<b_0$, test $l_{iz}\le t$ exactly at
this end. Inspect all entries preceding the $(2b_0+1)$st static key
in price order. If this key is absent or priced at most $t$,
inspect all finite entries.
This sparse case normally uses $O(bd_0/q)$ slots as shown below.
If either end is sparse use just this test, transferring the
selected arcs in both directions by Section~\ref{rb:strings}.
Explicit arcs also use the exact~test.

\hd{Offsets}
For a nonsparse end take the power of two $a\le q f_{8t}<2a$.
Independently for each direction and scale $a$ draw a uniform
integer $r\in[a/4,3a/8)$ common to all such ends. Write $v_*$
for the empirical price at index $rD_e/q$, retaining row names
on repeated draws. At a head~use
\[
          j=\floor{v_*/t},\qquad \bar v=v_*-jt\in[0,t).
\]
The target type is $(a,j)$, with $0\le j\le8$. Use the analogous
$\bar u_i$ at a~tail.

For two nonsparse ends keep the arc exactly~when
\[
                l_{iz}\le\bar u_i+\bar v+\theta ,
\]
with one independent $\theta$ uniform on $\Lambda^4$ equally spaced
points of $[t,2t)$ for the whole graph. This proves the factor four.
Use the very same arc test in both traversals. It has no dependence
on static lists. In each direction only the \emph{target} type is
needed, since the opposite offset enters as a row~constant.

\hd{The static interval}
Let $K$ count static keys at most the chosen empirical key and~put
\[
 y_i=l_{iz}-\bar u_i-\theta+jt,\quad
 \lambda_i=\#\{h:P_h<y_i\},\quad
 w=\ceil{\sqrt{ab}},\quad I=[r-w,r+w]\cap\mathbb Z.
\]
Here $a\ge b_0/2$ and $w\le a/32$. Require $K\in I$ at the
target and test throughout the group~that
\[
      P_{a/2}-P_1\le8t,\qquad \#\{h:P_h-P_1\le4t\}\le4a,
\]
requiring finite ranks. Inspect failing targets exactly.
For a passing group first discard rows with
$y_i-P_1>(j+1)t$. Indeed $P_1\ge0$ and $v_*<(j+1)t$.
Accept for $\lambda_i<K$ since $y_i\le P_K\le v_*$, reject for
$\lambda_i>K$ since $v_*\le P_{K+1}<y_i$, and test directly at
equality. This includes price~ties.

The group and row tests, including $\lambda_i$, use only same-column
differences and row constants. They are common to a group or joint
row class except for crossings and ambiguities checked separately
in Section~\ref{rb:tables}. Outside $I$ record the answer in the
class directory, leaving the words untouched until release. Scan
the remaining classes, discarding inactive targets and wrong~types.

\hd{The split}
Bisect $I$ recursively. For a row class follow the path to
$\lambda_i$. Label each surviving position by the first depth
where $K$ leaves this path, reserving a separate label for equality.
Compute all labels in a word by lookup. Discard rejections and sort
the segment stably by these $O(\ell)$ labels, from least to most
significant bit. Thus the entire split takes $O(z)$ passes. At
equality use a threshold partition on the original row, reducing
the column offset by $\bar v$. This costs expected $O(\ell)$ per
word by Lemma~\ref{rd:average}. Keep the accepted singleton lists
for direct~use.

An internal node accepts the left row half against the right
column half. Together with the common acceptance
$\lambda_i<\min I$ these give $O(\ell)$ eligible sets for each
actual target. Include every eligible navigation and pricing sample
even if its own arc is read explicitly. Test sample rows exactly.
For a column meeting the column condition every such sample gives
a genuine arc. A clean sample thus occurs no later than the target
in child order in Section~\ref{rb:navigation}, and a sample blocking
a worse offer is eligible. Only sparse prefixes require~transfer.

Each pass uses constant work per input word and one tail per
segment. Only local names, labels and codes move. Test all
$O(q)$ anchors per class within the point allowance of
Section~\ref{rb:strings}. For fixed $j$, $\lambda_i$ is independent
of $a$ and the intervals $I$ are disjoint as $a$ doubles. Thus a
segment enters only constantly many initial splits and contributes
$O(\ell)$ tails in all, including common~sets.

\Needspace{10\baselineskip}
\subsection{Work of all splits}

\begin{lemma}\label{lem:rank-splitting}
For a column with $\delta d_0$ available original rows, the expected
numbers of slots in the initial scan and reaching singletons,
summed over target types apart from the exceptional events of
Section~\ref{rb:pretrial}, are~respectively
\[
        O(d_0\sqrt{\delta\ell/q}),\qquad O(d_0\ell/q).
\]
\end{lemma}

\begin{proof}
On prefixes of $m$ entries let $x=qm/d_0$ and write $S(m),E(m)$
for the static count and scaled empirical count. Simultaneously
except with probability $L^{-F}$ for arbitrary fixed $F$,
\[
 |S(m)-x|\le C(\sqrt{x\ell}+\ell),\qquad |E(m)-x|\le1
\]
at all finite prefixes. Check the ends and $O(q+1)$ grid prefixes of scaled spacing at most $1/4$ since
$q/d_0=o(1)$. Use binomial tails with large $C$ and empirical
failure $2\exp(-\Omega(D_e/q^2))$ at error $1/2$, then monotonicity.
An interval with $B$ static samples has scaled length $O(B+\ell)$
by rounding inward to this grid and applying lower tails over
all grid intervals. Global list truncation costs a constant~factor.

Thus in the sparse case the true prefix through $t$ has scaled
length at most $b_0+1$ and contains at most $2b_0$ samples.
Conversely this sample count implies scaled length $O(b)$.
Otherwise $P_1\le t$, and the static count through $5t$ is at
most $4a$, while the count through $8t$ is at least $a/2$.
Thus the two group tests~hold.

For the empirical key
the preceding prefix has empirical count below $r$ and the
inclusive one at least $r$. Their true counts differ by at most
one in scaled units. Thus $|K-r|\le w$, choosing the multiplier
in $b$ after $C$. Each individual value of $K(r)$ has at most $O(\ell)$
preimages, since the interval between the corresponding
inclusive prefixes has zero static~count.

Fix both lists and the opposite ranks, thus also $\bar u_i$.
Before drawing $r,\theta$~put
\[
  F_*=\frac{1}{d_0}\#\{i\text{ available}:l_{iz}-P_1\le4t\}.
\]
For each $a$ bound each possible $j$ separately, without conditioning
on the type selected by $r$. The rank and grid therefore remain
uniform. Reading a row
in the initial scan requires $P_{r-w}<y_i\le P_{r+w+1}$.
At a singleton it requires $P_K<y_i\le P_{K+1}$.

For an
interval of width $x$ the grid probability is at most
$x/t+\Lambda^{-4}$. The sum of adjacent gaps through rank
$a/2$ is at most $8t$ by the group test.
Each gap contributes to the first width for $O(w)$ ranks,
even at a column of another type, and to the second for
$O(\ell)$ ranks of its own type. Averaging over the $a/8$
choices gives probabilities $O(\sqrt{\ell/a})$ and
$O(\ell/a)$ respectively since $a\le q\le L$.

The preliminary row test gives
$l_{iz}-P_1\le t+\bar u_i+\theta\le4t$ on every survivor.
The prefix bound gives $F_*\le C'a/q$ on every passing type.
Omit the empty case. Summing $a^{-1/2}$ and $a^{-1}$ over
$a\ge qF_*/C'$ costs $O((qF_*)^{-1/2})$ and $O((qF_*)^{-1})$.
There are constantly many $j$. Multiply by $d_0 F_*$ and
use $F_*\le\delta$ to~conclude.
\end{proof}

\Needspace{16\baselineskip}
\section{Reusing the lists}\label{rb:stored}
\Needspace{10\baselineskip}
\subsection{Static lists and true-price searches}\label{rb:tables}

A physical column always has at most $d_0$ original incoming
positions. Use the transposed layout in the other direction.
Color the target names as evenly as possible with $Q_*=2^{C_Q A}$
colors. In each color sample physical row names independently
at rate $\tau=q/d_0$. A sampled name applies to all its arcs
ending in that color. Intersect with each column's actual
incoming~list.

Use independent families for the quantile list
(including \eqref{rb:middle}), the pilots of Section~\ref{rb:ports},
inner navigation and pricing. Use separate directions. The fresh empirical draws
in Section~\ref{sec:one-sample} are made directly from arrays
of the $d_0$ original slots, treating absent and disallowed
positions as~infinite.

Resample an entire color of a family if its global list exceeds
$C_s qR$ names for a sufficiently large $C_s$. Its failure
probability is $2^{-\Omega(C_s qR)}$. The conditioning thus
costs at most a constant in the expectation of a nonnegative
quantity for that color. A column with over $32q$ samples in
any family is handled explicitly with the same tests, keeping
the identities of all samples. The probability per column
is $O((e/32)^{32q})$.

For all other columns group first by
color and by the lists of local row names in all families.
Their total size in a column is $O(q)$ and local names have
$O(A)$ bits. Below a sampled row in any list is called an
anchor. The time to form the lists fits the point allowance,
since every global list touches $O(qR d_0)=O(nq)$~arcs.

\hd{Joint comparisons}
In a coarse group $G_0$ of columns, let $D_i$ be its available
positions in row $i$. Against each anchor $a$ use the differences
$w^0_{iz}-w^0_{az}$, for $z\in D_i$. Choose $\Lambda^{F+3}$
positions uniformly with replacement, or take all if fewer.
Sort the sampled differences, treating each distinct value as
a singleton and the open gaps as buckets. Any interval longer
than $|D_i|/\Lambda^F$ in the sorted list with name ties is
missed with probability at most $\exp(-\Lambda^3)$. Thus with
the required polynomial tail all open buckets meet this bound.
One can check it during preparation as described~below.

For each anchor pair $a,b$ in a coarse group sort
$w^0_{az}-w^0_{bz}$ over its columns. Mark quantiles at spacing
$\ceil{|G_0|2^{-C_1A}}$, retaining equality separately. An
open gap contains at most $|G_0|2^{-C_1A}$ columns. Refine by
all these intervals and singletons. There are $2^{O(qA)}$
groups in all by the sign count in Section~\ref{sec:fullwords}.
This refinement costs only $n2^{O(A)}L^{O(1)}$ actual records
before grouping. For row $i$ and one fine group $G$ the~list
\[
                 w^0_{az}+\xi_{ia,j}
\]
over anchors and sampled bucket endpoints $\xi_{ia,j}$ has
the same weak order throughout $G$, unless an anchor-pair gap
contains the difference of two endpoints. In that case treat
the corresponding row and group explicitly. For any row and
coarse group at most
$O((1+q\Lambda^{F+3})^2 |G_0|2^{-C_1 A})$ columns are~affected.

For sufficiently large $C_1$ this gives at most $M2^{-C_1 A/2}$
positions in all. Actual data determine the order on the
remaining groups, and one binary search of $O(\ell)$ comparisons
locates $w^0_{iz}$ in it. Its location gives the entire set
of bucket names. Hence only $O(1+q\Lambda^{F+3})$ joint classes
are needed per row and group. Counting each class and distributing
its count to each anchor verifies the open-bucket bounds, with
direct tests for the exceptions. Use the polynomial fallback
on failed~verification.

For each $G$ order the columns by name in blocks of width
$B'=2^{C_B A}$, and form segments of $qs$ positions of a row
within a block and joint class. The last segment may be short.
Their number at row $i$ is at~most
\begin{equation}\label{rb:segments}
 O\left(\frac{\deg(i)}{qs}+
        \frac{n(1+q\Lambda^{F+3})}{B'}+
          2^{O(qA)}L^{O(1)}\right).
\end{equation}
For a block of $m'$ segments draw $(B')^{20}$ segments uniformly
with replacement, or take all. Use all differences of two
co-occurring positions in the sample as landmarks, separately
by position pair. With failure probability at most a polynomial
factor times $\exp(-(B')^{10})$, any open gap of a given pair
contains at most $m'(B')^{-10}$ segments. The proof is the same
interval argument as above. Use the union of the landmark
constants, their negatives and zero for Lemma~\ref{lem:row}.

An unresolved comparison always invokes an exact test.
The comparison code for one segment works on every subset
of at most $s$ positions. It supports stable deletion and
concatenation in constant work per input word, carrying only
the segment-local address and short~code.

\hd{Eligibility and exit ports}
Write offers as $x_i+w^0_{iz}+\bar\rho_z$. In a closure
$x_i=d_i+\bar\pi_i$ for settled value $d_i$, with
$w^0_{iz}+\bar\pi_i+\bar\rho_z\ge0$. Snapshots allow arbitrary
offsets. For each eligible set use row conditions on differences
against anchors and a column mask ensuring every eligible arc
in the domain is genuine. Include eligible samples even when
their arcs are explicit. This applies to unrestricted sets,
\eqref{rb:middle}, the ranks in Section~\ref{sec:one-sample}
and the port classes. For a minimum incoming pilot $a$ the
forward port test~uses
\[
 l_{iz}-u_i-v_z=w^0_{iz}-w^0_{az}+\bar\pi_i-\bar\pi_a-u_i.
\]
Transpose for the reverse test with $v_z$ replacing $u_i$.
This determines the class and the sign at $S=0$. No middle
arc is needed at an infinite~minimum.

At fixed $z$ the entry $e_z$ is independent of class and each
physical row has at most one assigned exit $o_{i,S(i,z)}$.
Use its settlement, copies, boundary mark and source offset.
The common column term lets all classes compete together in
forward merges at true cost. For balls separate positive middle
lengths, which are original entries plus offsets, from zero
lengths using source keys alone. Reverse searches occur only
for balls and have exits as targets, requiring $O(\ell)$ sets
including the split of class~zero.

Freeze assignments before navigation, pricing or partitioning.
Even at absent or masked targets use the hypothetical minimizing
pilot among rows passing row conditions, omitting the column
mask and setting any missing target offset to zero. Only
differences matter, giving the true decision when the mask holds.
Retain assignments after a target or pilot leaves. Virtual
targets never receive offers. Charge a column using all its
eligible original rows regardless of their physical grouping,
so the charged set stays independent of navigation and~pricing.

Each nonexceptional joint row class selects one exit throughout
the fine group. For a sampled row the pilot comparison is
between anchors, so its assignment is common too. Send affected
columns to exact processing on an ambiguous anchor comparison,
at most $|G_0|2^{-C_1A}$ per pair and threshold. A row threshold
against an anchor crosses at most two open buckets including
their boundaries, affecting at most $2|D_i|/\Lambda^F$ positions
over the coarse group when common there. Charge every possible
anchor and threshold separately. Use the true class and tests
on these crossings. Singletons cause no~exceptions.

\hd{When a row can be read}
Physical arcs add one hop. Order them by tail then head with
separate auxiliary ranges. At equal distance and hop count
settle first, then change anchor, then release lists. Break simultaneous
anchor changes by the remaining offer fields. New offers
strictly increase this pair. Send pricing samples directly at
each copy's activation, retaining them for comparisons. Include
previous physical sample bounds in each child from the outset,
even at virtual columns. Last-arc order breaks ties. Direct work
fits point cost by $O(nq)$ incidences per color and the caps
of Section~\ref{rb:strings}.

In one eligible set of a group choose a present pricing sample
$b_0$ minimizing $w^0_{b_0z}+\bar\pi_{b_0}$, breaking ties by
row name. The choice is common except for the exact tests
above. It does not require that the sample itself will become
active. Let $L_{ia}$ be the lower endpoint of the class bucket
against anchor $a$, using its value for a singleton. For an
active row and class~set
\[
 D_{i b_0}=\max_a\{L_{ia}+\min_{z\in G}
                    (w^0_{az}-w^0_{b_0z})\}.
\]
This is a lower bound for $w^0_{iz}-w^0_{b_0z}$ throughout
the class. Schedule its release at
$x_i+D_{i b_0}-\bar\pi_{b_0}$, with the row hop count and
candidate tie fields, or immediately if past. At every valid
position the actual offer is strictly later in the first
two keys, since the $b_0$ arc is~nonnegative.

An active pricing sample $a$ schedules a change of anchor~at
\[
             x_a-\bar\pi_{b_0}+\min_{z\in G}
                               (w^0_{az}-w^0_{b_0z}).
\]
The choice of $b_0$ makes this time no earlier than its
settlement. An already available sample bound from outside
the closure uses this same formula from the outset. Before
the first change, each released class obeys
$x_i+L_{ia}<x_a$ for every eventually active pricing sample
$a$, including discrete tie fields. This follows by comparing
the two displayed bounds at the very same minimum difference.
Where its actual slot fails the strict comparison, the bucket
closure must contain $x_a-x_i$. These are exactly the boundary
exceptions already~counted.

At the first change the winning sample $b$ minimizes all final
sample offers at a column attaining its minimum difference.
Every other sample's offer there less the common $b_0$ term
is at least its own change time. For each competing sample
the order is common throughout the fine group unless the
whole group lies in one exceptional gap for the pair.
A later activation can reveal such a gap. Charge earlier
reads there to the same exception. Earlier omissions remain
valid since the sample used for each comparison was already
available. Cancel pending releases and test all active rows
once more against $b$, then
use this test directly for new activations. Release just the
classes with $x_i+L_{ib}<x_b$ including tie fields. Any skipped
candidate is dominated by a known genuine sample, or by a
valid upper bound in a restricted~closure.

If $b_0$ is absent,
use the best previously known sample, or all eligible rows
if there is no bound. Snapshots use the final sample directly.
Consequently every class is read at most twice per activation
and a nonexceptional read beats every relevant active pricing
sample. The argument uses only row differences for a virtual~position.

It requires nonnegativity only at actual targets.
In particular compare with the parent samples at a virtual
target, withholding the actual offer by its column mask. For a zero-length set in a ball
search all entry differences and static offsets in these
rules are zero. The same schedule then compares the source
keys, including the discrete fields, with no bucket~error.

\hd{Settling a word}
Offer each released word's minimum over open eligible columns,
attaching it there. At settlement close all columns of that
point. Within each block collect the attached words and give
their minima to every still open column before discarding.
Thus the heap represents the open minimum of every pending word
and all open offers of discarded words. Apply a common cutoff
at the word minimum and column bounds at closing. A snapshot
first releases all~rows.

Scan collections of size $m_1\le(B')^2$ directly. Otherwise
freeze the collection, sample $(B')^2$ words with replacement
and compute sample minima per open column. Subtract these as
column offsets and test each word for strict improvement by
Lemma~\ref{lem:row} including ties. Scan only improving or
ambiguous~words.

Each column occurs at most once per word, so
the expected missed improvements there are at most $m_1/(B')^2$
by the geometric tail. Thus expected extra scans cost
$O(sm_1/B')=O(m_1)$. Sampling and small collections cost
$\operatorname{poly}(B',L)$ per column. A block needs at most
$B'+1$ offset systems per closure, with at most
$(B')^2m'(B')^{-10}$ ambiguous segments each. Use the heap
of Section~\ref{pre:closure}.

For the improvement test an unbounded open slot succeeds
immediately. Otherwise minimize the adjusted costs, breaking
ties by decreasing secondary tuple of the column bound.
Indeed suppress the fixed column endpoint in the last arc
order. Within a word the competing tuple is then constant,
with one source record, one physical row and the same increments
in hops and designated count. At adjusted minimum zero it
therefore suffices to compare with the largest bound tuple
among minimizers. Include this order in the offset system.
Both tests now use one minimum each. Threshold partitions
occur only during initial list~construction.

\Needspace{10\baselineskip}
\subsection{Prices shared by many searches}\label{rb:records}

Put $u_0=\ceil{C_s\ell/\tau}$. Before choosing retained tables,
any fixed $u_0$ rows miss the pricing list with probability
at most $L^{-F_0}$ for any prescribed $F_0$ by increasing $C_s$.
In any fixed ordered subset the expected prefix through the
first sample is at most $1/\tau$ before truncation. In a
snapshot or closure use finite eligible rows in final offer
order, also at virtual~columns.

\hd{Many centers}
Insert centers in random order at negative radius, propagating
only strict improvements in distance and then hop count.
Old triangle inequalities imply all offers of unchanged rows,
and every prefix of an improving shortest path improves.
Samples supply even unchanged labels. Thus one can complete
the closure with only point work on unchanged rows, recording
primary, enlarged and first boundary hits at threshold crossings
(zero and $2\beta$ in the first pass).

Expose the permutation backwards given centers and radii.
An unordered prefix of $j$ fixes all labels on the frozen
graph, thus also their offer order for each column, after
the fixed exit assignments but before primary restrictions.
A strict improvement requires the unique best center for its
row to be last. A read also requires no earlier pricing sample
in the order, independent of that last choice. Hence the mean
reads before truncation are at~most
\[
 \frac1j\sum_{h\ge1}(1-\tau)^{h-1}=\frac1{j\tau}.
\]
Summing gives $O(r_i/\tau)$ per column and $O(r_i)$ propagations
per row. The latter indicators have conditional exponential
moments at one bounded by $1+(e-1)/j$. Multiply backwards
for a hard $L^3$ cap with negligible failure. Qualifying batches
use constantly many~balls.

\hd{One pass of a merge}
Fix a column $z$, eligibility set and split. The mathematical
searches of~\eqref{rb:simultaneous} are independent of pricing,
including active rows up to a certificate, breaking settlement
ties by name. At a stopping settlement use only the active
prefix. Release comparisons against its samples still hold.
Here and below allow constantly many reads per activation,
excluding separately charged comparison~exceptions.

Order active snapshot rows by offer. The geometric bound gives
$O(1/\tau)$ expected reads. A sampled row's previous physical
offer also caps every child closure since it enters $S^t$.
All offers shift by the same $-p_C(z)$, even when that row
has no copy in $C$. For the initial anchor $b_0$ requiring
nonnegative reduced cost use only internal~samples.

By Section~\ref{rb:navigation} an eligible row still clean
after splitting occurs once and sends only to its child or
later ones. Count the assigned exit of each physical row,
including samples with explicit arcs. Skip internal clean
reads in a child if a later child has a clean pricing sample.
Then no actual target of this set can lie in the earlier child.
The latest sampled child is common to the group by
Section~\ref{rb:tables}, with disagreements checked exactly.
The parent snapshot stays~unchanged.

Order active clean rows by decreasing child index and within
a child by offer. Even for a virtual column a read requires
every preceding row in this order to miss the sample. Thus
the same geometric bound applies across all~children.

For each newly marked row occurrence compact its internal
segments once to real eligible targets in that child, retaining
classes, codes and addresses. Keep parent lists unchanged.
In each of the first two occurrences of a real target apply
the geometric bound to active marked rows. Charge $d_0$ slots
per pass for the expected $O(p_m^{-2})$ excess occurrences.
Preparation is charged below. Previously marked rows are~explicit.

\hd{All passes of one merge}
Before splitting order eligible rows by the assigned source's
reference tuple extended to $z$, using original entries without
target offset at a virtual column. Put $h=\ceil{1/\tau}$, and
let $T(v)$ be the bound of Lemma~\ref{rb:passes} increased by
one for the outgoing snapshot, truncated at $H_i$. In pass $a$
rank $j$ of source $v_j$ has elapsed if $T(v_j)\le a$.
Such a source no longer activates. Its reference offer is
available from a previous snapshot if sampled, blocking all
later ranks since no propagating record beats its~reference.

Fix the split. Take the first $h$ unelapsed ranks $j_1<\cdots<j_h$,
or all if fewer. A read at $j_r$ requires all $j_r-r$ elapsed
predecessors to miss pricing. Before truncation this costs
probability at most $\exp(2-\tau j_r)$. If $j_h$ exists, a read
beyond it requires the same miss as at $j_h$. Independently, the
one-pass estimate on the suffix alone gives $O(1/\tau)$ reads
in expectation, since ignoring preceding rows can only weaken the
tests. Thus the suffix contributes at~most
\[
 O(h\exp(-\tau j_h))=O\left(\sum_{r=1}^h\exp(-\tau j_r)\right).
\]
Sum over passes first, conditioning on list size only once.
Averaging over the split gives a total bound
$O(\sum_j\exp(-\tau j)\E T(v_j))=O(K_i/\tau)$.
This counts the parent and the first two copies per point.
For excess
source or target copies charge $H_i$ passes and use the two-hit
bound of Section~\ref{rb:partition}. This gives per~column
\begin{equation}\label{rb:mergecount}
          O\left((d_0/q+Ld_0/p_m)K_i\right)
\end{equation}
and $O(K_i)$ per row without pricing, both before the split
without conditioning on~completion.

\Needspace{10\baselineskip}
\subsection{Columns retained after a split}\label{rb:navigation}

In a cover all nondirect physical arcs have length at most
$T_c$. In a halving all implicit middle arcs have length
at most $\epsilon'$. Write $e$ for this respective upper
bound. For each source and direction use the first ball
of radius $R$ in the batch for which the distance $d$ satisfies
$d\le R+e+\eta_i$. Mark a boundary event if $d\ge R-e-\eta_i$,
including hits just outside the ball. Apply the test in
both search directions, and on the two uniform boundaries
in the three-child case. Its probability given earlier
information~is
\[
                  O(K_i e/d'+1/p_m)
\]
by the grid-atom estimate. The mark is used for
the internal lists of this merge and in descendants.
In descendants treat these rows explicitly and cease
using them as witnesses of child order. They continue to be pricing
samples when~eligible.

An unmarked source occurs in exactly one actual child. Every
actual child of an eligible target has index at least the
source's index. Indeed if the source is assigned forward it
was deep inside the first enlarged ball hitting it. The head
is assigned there or earlier, and any extra occurrence is
earlier in the insertion order, hence later in child~order.

If the source is not forward and a reverse enlarged ball
contains the target, the source must be assigned by this
ball at latest in reverse insertion order. This includes
a source in the remainder. For the exceptional split, a
deep point of $F$ sends into $F$, and an arc into $D^+$
starts in $D'$ unless its source is marked. All extra
occurrences require a boundary event. Reverse the order
for the transposed~graph.

\hd{The retained child}
Fix an eligibility set throughout the partition, including
its hypothetical interpretation at an inactive column.
After a split choose the latest child of any still unmarked
eligible navigation sample. Earlier children can drop the
set since no target satisfying its column test can occur
there. Continue the rule only in this retained child. Later
children enter empty subtrees. If there is no such sample
all children enter empty subtrees. The parent still uses
its previous lists when~merging.

To account for all empty subtrees at once, fix the actual
partition before exposing the navigation sample. Name each
row by the successive primary child indices, terminating at
the first boundary event by a symbol smaller than any child
index. Order these names decreasingly with fixed name ties.
Every unmarked row read below an empty entrance precedes the
first eligible navigation sample in this single order. A
larger sampled name diverging earlier would have excluded
the row's child. If it follows the row into the empty
entrance it is a witness there. Termination at a boundary
before divergence makes the name smaller. This proves the
claim even for a virtual~target.

In summing costs first replace each visit by its single-row
conditional expectation before drawing the current split.
Whether the row is being used in this subtree is already
known. Apply \eqref{rb:chain} to the resulting sum. Only
then fix the complete partition to apply the preceding
name argument. The mean number before the first sample
is $O(d_0/q)$ by the geometric sum in this one~order.

On the retained chain each charged
node is also known before drawing its own split. Apply
\eqref{rb:mergecount} and the center bound there and sum by
\eqref{rb:chain}. The same pricing list can be used throughout,
because the true subproblem, labels and permutation decisions
are defined without that list. One may sum the expected
charges of the completed mathematical searches and bound
an interrupted prefix by this sum. In particular no cost is
conditioned on the eventual success of a~merge.

At a last remainder with a real target, test for a qualifying
clean navigation sample there. If present, inspect that
target's original incoming list. Given the partition and
$D_z$ eligible short incoming rows, the probability of this
is at most $qD_z/d_0$. The expected scan is therefore at
most $qD_z$, paid by the missed-ball bound. If absent, the
clean rows form an empty entrance and use the same reverse
prefix as above. Intersect with the actual masks before
enumerating. Direct lists and marked rows are already
available. Small domains can instead use pair~lookups.

\hd{Boundary and repetition charges}
For the temporary lists of Section~\ref{rb:records} one
may even inspect each position of a newly marked row once
per occurrence, with constant work per position. The
expected number of such occurrences at a split, for a
fixed previously unmarked row, is at most the marking
probability plus the mean number of extra copies, hence
$O(K_i\epsilon'/d'+1/p_m)$ in a~halving.

Sum along its
unique chain up to this event, using~\eqref{rb:chain}
and $\epsilon'/d'\le 8/\Lambda^{20}$. This gives
$O(A\ell/\Lambda^{20})$ work per original position.
No pass factor is used for preparation. Subsequent reads
of full words at this merge were counted by real target,
and a tail per segment per occurrence is covered by the
single-row estimate and~\eqref{rb:segments}.

Conditional on the first boundary event the future single-row
bounds remain valid. Each extra chain has the geometric
expectation of Section~\ref{rb:partition}. For a physical
input with sum of degrees and base masses $U^\sharp$,
the cover therefore costs at most
$O(U^\sharp A^2\ell^{O(1)} L/\Lambda^7)$ additional work on
boundary rows, including a logarithmic heap charge. For
halvings the probability bound uses $\epsilon'/d'\le
8/\Lambda^{20}$ and the corresponding denominator can be
$\Lambda^{20}$.

Explicit repeated endpoints at a join have
at most $O(h(X)/(k\Lambda^5))$ incident occurrences by the
degree term in $h$. Scanning the two sorted occurrence lists
of an arc costs their sum. Across all halvings of this join
these positions incur $O(A\ell^{O(1)}L)$ work per incidence
by the same row bound. Since $s,q\le L$ all these costs fit
the ordinary budget. These estimates use the expectation
of future visits after the first event, without a worst-case
pass factor on that~event.

\Needspace{10\baselineskip}
\subsection{Packing along nested sets}\label{rb:strings}

A segment of at most $qs$ positions uses its original common code
and pivot words on all sublists. Here we restrict it to sets in
the two outer trees without sampling. All work on the inner trees
of a halving or cover still uses Section~\ref{rb:navigation}.

\hd{Retrieving a suffix}
Give each of $m'\le qs$ positions a tag in $\{-1,0,\ldots,O(A)\}$.
In $O(1+m'/s)$ work pack them so that the positions tagged at
least $j$ can be read in $O(1+m_j/s)$ work, where $m_j$ is
their number. Store the histogram in $O(A\ell)=o(L)$ bits,
using $O(\ell)$-bit counts with guard bits. A lookup gives the
histogram of each input word. Sum by packed addition.
Keep the largest $\ceil{m'/2}$ tags at the end, breaking ties
stably, and repeat just on this half until its size is at most
$s$.

In each pass the histogram gives the threshold and quota
at equality. Partition by word lookups, carrying the remaining
quota and concatenating tightly. The costs sum geometrically.
For a query take the shortest prepared suffix of size at least
$m_j$, using the whole list if necessary. Its size is at most
$2m_j+s$. Test the tags and compact. Suffix lengths and quotas
are obtained in constant time by~lookup.

The tags used below are the last containing depths on a known
chain of nested sets, with $-1$ for absence. Tabulate these
tags on packed names per block and chain. Each chain is specified
by its deepest join. There are $2^{O(A)}L^{O(1)}$ such choices by
the point bounds below. Thus the lookups fit those bounds.
The test for a single set uses its membership~mask.

\hd{The disjoint tree of joins}
Before the joins, each source row has a known chain of ancestral
domains of length $O(A)$, through the last nonsmall domain
containing it. Tag its targets by this chain. Preparing all
segments in both directions takes $O(M/s)$ plus one tail per
segment. At a join on $X$ use its depth to keep just targets in
$X$ on every read, before any inner masks. Thus only real columns
are charged, and for $U_X=\sum_{v\in X}\mu_v$,
\begin{equation}\label{rb:joinmass}
         d_0|X|\le U_X=O(M),\qquad
         \sum_X U_X=O(MA).
\end{equation}

\hd{Strings of first-pass calls}
In the first pass finish all searches of a main call before visiting
its main children. Start a string with that main call and its first
balanced exterior call, charging both to $D=U$. Every further
balanced call starts a new string charged to the parent's intersection
$X\setminus\{o\}$ of the step balls. A call using the other pivot
stays in its parent's string, including its final stopping test.
Use the same string on return. Each string has at most three~calls.

Use the main visit cap $L^4$ per point, with negligible failure by
Section~\ref{rb:mass}. Each exterior call starts at most one new
string from its domain. Thus the mass bounds of that section~give
\begin{equation}\label{rb:stringcount}
 \sum_{\rm packed\ nodes}d_0|D|=O(MA),\qquad
 \sum_{\rm packed\ nodes}U_Y=O(MA),\qquad U_Y=\sum_{x\in Y}\mu_x .
\end{equation}
Here $Y\subseteq D$ is the physical domain at the node, excluding
the explicit root in an exterior~call.

\hd{Permanent deletion}
At the start of each first-pass attempt make one packed copy per
segment. Whenever a release or extraction reads it, discard positions
outside the current $D$ and repack tightly. This costs one tail and
$O(1/s)$ per surviving or newly deleted slot. Never restore a position,
even on returning to a larger charging set or retrying a failed~part.

Indeed for $D=U$ every later physical domain of the row lies in $U$.
Otherwise the row entered a strict upper call with $M'>JT$. On
return, all searches of its parent that can still use the row are
on $V'\subseteq X$ or a subset thereof. Arcs at the root are
explicit. The row is then released, either by that upper call itself
or in $V'\setminus V''$ since $\nu_v>M'$ on the strict upper~side.

Released blocks pass unchanged through the ancestors. No further
search on their retained sets uses this row, and the next main call
of the row lies inside $D$. This argument uses only the charging set
and branch fixed before entrance. It applies separately to every
deletion regardless of the later random choices. All virtual tests
still have the original samples and class~records.

For the clock, finish each segment retrieval atomically.
Exclude just a fixed allowance per full word permanently
deleted, covering the excess over scanning the surviving list.
Cap this credit at the actual work of that retrieval. The
possible last incomplete word is paid inside the clock.
The total excluded charge in a first-pass attempt, including
retries, is $O(M/s)$. A retrieval takes only $L^{O(1)}$
operations, so one overrun changes the cutoff by a constant
factor at~most.

\hd{Mask before comparing}
During retrieval intersect with the mask of the present domain
$Y$, compacting within each segment by word lookups. This mask
leaves the packed copy unchanged. It costs constant work per input
word and one tail per segment. Only the compacted words need
pivot queries, direct-list transfers or further physical use.
Keep every sample and class test, including the hypothetical
assignments outside $Y$, so the same read bounds hold on $D$
before masking and on $Y$ afterwards. This restriction does
not mask out virtual targets of an inner partition that still
belong to $Y$.

\hd{Direct lists and transposition}
Compare against all eligible pilots for strict prefixes,
including explicit pilots and hypothetical virtual rows.
Intersect with the actual domain and masks before any remaining
partition or transposition. The true prefix up to the first
pilot has expected size $O(d_0/q)$ per column, direction and
class by the geometric sum. The sparse test of
Section~\ref{sec:one-sample} uses its larger rank. For that prefix
and the two prefixes in the second test of~\eqref{rb:middle}, apply
Lemma~\ref{rd:average} at the actual price cutoff before transfer.
Resolve overlap by fixed priority or keep constantly many equal~copies.

A segment belongs to one pair of opposite column blocks,
containing at most $(B')^2$ positions. Store in each position's
code the opposite row, segment, position and short code in
$O(A)$ bits. In touched pairs distribute just extracted true
positions by stable binary partitions on opposite segment number.
Each of $O(A)$ passes costs one unit per packed word plus one
tail per nonempty bin, at most the final segment count of
\eqref{rb:segments}. Keep a touched-pair directory. All later
visits use true offsets and endpoint masks at the row rate,
without navigation or~transposition.

\hd{Exit in original order}
At exit scan the original segments of each departing source
in words of $s$ positions. Intersect each word with the handoff
mask and take its minimum by Lemma~\ref{lem:row}. Scan hits of
the actual cutoff and ambiguous words. Each source exits once,
so the cost is $O(M/s)$ plus one tail per segment, $O(s)$ per
output arc and the ambiguity~charge.

\hd{Point costs and exceptional comparisons}
The caps allow $2^{O(A)}L^{O(1)}$ nonexplicit domains and
center insertions per attempt. Main and exterior mass above
cutoff allow $2^A$ disjoint entrances per normalized mass unit.
Apply Section~\ref{rb:partition} at each of constantly many
nested levels with $2^{O(A)}$ centers per batch. Charge explicit
descendants~separately.

Sample lists, anchor pairs, masks, initial explicit marks,
zero links and heaps use point and group work. There are
$n2^{O(qA)}L^{O(1)}$ row, group and class records. Tabulate
offsets per actual block for all codes together. Even multiplying
by $2^{O(sA)}\operatorname{poly}(B')$ gives
$n^{1+1/16+o(1)}=o(M2^{-32A})$ by Section~\ref{sec:fullwords}.
The boundary terms of~\eqref{rb:segments} cost
$n^2L^{O(1)}2^{O(A)}/B'$ including transpositions.

The total ambiguity cost over block offset systems is bounded
by $O(M(B')^{-6})$ per operation before polynomial factors
for handling a segment. Dynamic anchor-pair ambiguities cost
at most $O(n d_0 L^{O(1)}2^{-C_1A})$ per operation. Choose
$C_B,C_1$ after the exponent in the number of mathematical
operations. For a row-to-anchor crossing the weaker
$\Lambda^{-F}$ fraction suffices. A row can activate only
$L^{O(1)}$ times under the~caps.

During many-center searches
the comparison threshold for a pair of sampled rows changes
only when one of their keys improves. A group sent to
explicit processing scans a nonsampled row only on that
row's actual improvement. Thus all such open-bucket charges
can use the per-row cap, with $F$ larger than its exponent
and the required tail exponent. In a join these latter small
charges are proportional to the actual source degree sum
$U_X$, also when some targets are virtual. Large exceptional
columns from list truncation are charged by color as~below.

Expand a negative witness as in Section~\ref{ra:tree}, taking
a negative segment between successive root visits and reducing
to a simple cycle before expanding root arcs. At a join remove
copy links and lift a low walk in $w_1$ by the realizing prefix
for $p_1-p_*$. As in Section~\ref{ra:pass2}, retain the initial
exterior segment up to the first central visit unless the start
uses the fallback. A low walk adds at most one simple prefix per halving and the two paths
of~\eqref{eq:pairclose} at a scale~change.

Exterior levels add
one root-free leg and one arc, lower calls restart, and tree
paths use at most two edges per anchor change. The visit caps
and $b\Lambda\le L^{O(1)}$ give $nL^{O(1)}$ for constantly
many paths. Halving records also fit since pointers go to
earlier settlements or passes on $O(n\ell)$~vertices.

\Needspace{16\baselineskip}
\section{Conditional costs and the Las Vegas bound}\label{rb:cost}
\Needspace{10\baselineskip}
\subsection{Exact arithmetic for a halving}\label{rb:arith}

We detail the arithmetic in the model of Appendix~\ref{app:model}.
Ordinary coarse scales, radii and surcharges have common
power-of-two denominator $2^{O(A)}$. One enlarged input column
per original arc is obtained in $O(A)$ additions at static
preparation. The tests allow the same common enlargement for
landmarks and bucket endpoints. Across steps of a halving the
price can be reconstructed~using
\[
       q_{i+1}(v)=q_i(u)+x(P_{uv})+(W/2)j(P_{uv})
\]
on a realizing path from its selected zero source $u$.
Thus only one copy of an earlier label is inherited.
During a merge the ordering price of a child is used only
for comparisons, and actual path labels accumulate original
costs of this halving. The final closure in Section~\ref{rb:first}
rebuilds the full price at $v$ as $a_u+w(Q)+\sigma j(Q)$ on a
realizing path $Q:u\to v$. Table witnesses at a new main
call restart with round~costs.

An upper threshold grows
by a factor four for at most $O(L)$ successive levels
before a path-sum reset. The expansions described at the
end of Section~\ref{rb:strings} and the final zero-source
rebuild at each join and round therefore give polynomial
multiplicities before cancellation. An integer floor of
a known polynomially bounded ratio costs $O(L)$ by doubling
and comparisons, charged only at~points.

\Needspace{10\baselineskip}
\subsection{Conditioning before a trial}\label{rb:pretrial}

Condition on initialization. Give each logical trial and
mathematical choice an independent tape indexed by invocation.
In particular qualifying roots, ties and committed omissions
never depend on physical access order. Use polynomial tails
strong enough to pay for polynomial~fallback.

\hd{A bound per color}
At a fixed entrance expose the static families successively.
For each family bound nonnegative charges by color, averaging
first over the entire fresh tape including common ranks, grids
and permutations. Each bound $Y_c$ then depends only on this
color's new lists and~satisfies
\[
 Y_c\le H_c=C(1+n/Q_*)d_0 L^{C_7}.
\]
Indeed first-pass visits and, within a join, occurrences and
passes have polynomial caps in $L$ by~\eqref{rb:chain} and
the merge bounds. Count actual improvements in center sequences.
Every virtual slot still uses an original source incidence.
Thus the $d_0$ positions per column suffice independently of
group count. Whole-group exceptions and table costs were paid
in Section~\ref{rb:strings}.

List truncation is independent across colors. Charge explicit
overflow columns to the offending family. By independence
and $\E e^{Y_c/H_c}\le1+(e-1)\E Y_c/H_c$, for $Z'=\sum_cY_c$,
\begin{equation}\label{rb:color}
 \Pr\{Z'>2\E Z'+M2^{-32A}\}
 \le \exp(-M2^{-32A}/H_c)
 \le \exp(-2^{(C_Q-C_8)A}).
\end{equation}
Choose $C_8$ after $C_7$ using $A\ge40\log\Lambda$, then $C_Q$.

\hd{Order of the bounds}
Apply~\eqref{rb:color} in the following order, conditionally
on earlier families. To evaluate each mean one may integrate
the new list and the fresh tape in either~order.
\begin{enumerate}
\item The first-pass tables, balls, registrations and charging
sets use the mathematical tape and round input. Bound each
part at the sets $D,Y$ fixed before it, and each join at
its fixed $X$. Charge the packing by logical reads inside
each set and the separate total deletion bound. Only when
summing over accepted trials use~\eqref{rb:stringcount}
and~\eqref{rb:joinmass}.
\item Before~\eqref{rb:middle}, $X,w_1$ are fixed. Use each
direction's full prefix up to the first pilot on all possible
current rows, including virtual targets, regardless of the other
pilot. Charge its geometric mean and the hard visit cap on
bad tails. For the same lists at the two fresh thresholds use
Lemma~\ref{lem:rank-splitting}. Both endpoint offsets and the graphs
$G(T),G(t_c)$ use fresh empirical data. The intermediate graph
$G_{\rm mid}$ uses the static pilots. This charge too is local
to the color. Add the charges before applying
\eqref{rb:color}. Charge prefix failures at the visit cap. Only required ranks and common tests need actual
checking, with exact inspection on failure.
\item With eligibility fixed, bound each direct prefix for the
new halving pilots by the geometric sum in its own direction.
For fixed pilots the fresh tape determines the port graphs and
partition trees independently of inner navigation and pricing.
Expose navigation and pricing together by color, using their
independence within a color for the two prefix estimates. For empty subtrees take the row cost before splitting
and charge the resulting chain estimate to the one reverse
prefix. On retained chains membership precedes the current
split. Apply Sections~\ref{rb:records} and~\ref{rb:navigation}
with the same pricing list throughout. For fixed eligibility
each column's bound uses only its color's sample.
\item For any fixed codes and packing order use the constant cost
per minimum and Lemma~\ref{rd:average} for prefix and singleton
partitions. Their inputs are fixed before the pivot tape, since ambiguities
are resolved exactly. Account separately for collection scans and
landmark~ambiguities.
\end{enumerate}
No descendant resamples a list. Prefix errors for a join total
$U_X L^{-F_0}$ or are charged per retained column by
Lemma~\ref{lem:rank-splitting} and Section~\ref{rb:records}.
Section~\ref{rb:ordinary} sums these charges. In the first pass use actual
source visits under the point caps. Take $F_0$ arbitrarily
large. Add $M2^{-32A}$ only constantly often per join or
first-pass~part.

\hd{Adaptive histories}
Fix earlier trial tapes. The two fresh graphs and final closure
in Section~\ref{rb:join} make commitments functions of incoming
mathematical data and fresh bits alone. This holds also in the
first pass. A history of accepts and discards determines later
mathematical entrances without the tested lists, including
restarts of the first pass. Stop impossible~branches.

A discarded part can also delete positions in the packed copies. The bounds
above count all eligible positions of $D$ before masking and of
$Y$ afterwards, uniformly in these deletions. The only other cost is
the total deletion allowance in Section~\ref{rb:strings}. Thus only
acceptance and rejection need to be~recorded.

There are $O(L)$ rounds, $O(A2^A)$ parts or joins per attempt
and at most $\ceil{L^2}$ consecutive retries both locally and
for the first pass. The history has length $2^{O(A)}L^{O(1)}$
independently of $C_Q$. Taking $C_Q$ large in~\eqref{rb:color}
pays for all histories. Average over earlier tapes without
exposing current ranks. Thus the analytical stop in
Section~\ref{rb:ordinary} has probability at most $n^{-c}$ for
arbitrary fixed $c$. No run tests this~condition.

The halving caps on depth, occurrences, records and merges
and the limit of $CL$ consecutive cover rejections together
cost probability at most $2^{-40A}$ per trial by a union bound
over $2^{O(A)}L^{O(1)}$ mathematical entrances, choosing
constants from outer to inner calls. At~\eqref{rb:closewalk}
charge through the stopping record. Expanding its certificate
takes $nL^{O(1)}$ within the point allowance even on retries.
This proves the conditional work bounds through completion,
rejection or~timeout.

\Needspace{10\baselineskip}
\subsection{The budget for a round}\label{rb:ordinary}

Put $W_0=M/s$ and $z=\log(2+\ell)$. We use the slack in the
step columns to reduce the number of rounds. At a first-pass
node the precision operations already pay for $A\ell^2$ ordinary
closures. Using this many step columns as well reduces the
fraction of omitted marks to $O(1/\sqrt\ell)$ on~acceptance.

A trial computes one join or one part of a packed first-pass
node. Cut the work at a node just before entering and just
after returning from each exterior child. Complete all of it
before visiting any new main children. This gives constantly
many parts per node, with all random choices affecting the
first-pass tree at a main node made in its first~part.

On failure repeat only the current part or join with fresh bits.
Retain already solved children. Use fresh scratch space with
trial stamps, keeping the accepted inputs read-only. Reset by
changing the stamp, except for the permanent deletions of
Section~\ref{rb:strings}. We distinguish these trials from
attempts at the whole first~pass.

In the conditional means of Section~\ref{rb:pretrial}, the
$1/q$ terms for one trial per part and per join together~cost
\begin{equation}\label{rb:ordinarybudget}
                  O(W_0 A^2\ell^2/q).
\end{equation}
Lemmas~\ref{rb:references} and~\ref{rb:passes} include stops
on a negative~certificate.

\hd{One set of eligible rows}
Fix a direction and a partition tree. For centers alone we
read $O(A d_0/q)$ entries per retained column and make $O(A)$
activations per source or segment tail, in expectation.
Merges increase both bounds by a factor of $O(\ell)$.
Indeed~\eqref{rb:chain} gives $\sum r_i=O(A)$ and
$\sum K_i=O(A\ell)$.

Section~\ref{rb:records} gives $O(r_i)$
propagations per row and $O(r_i d_0/q)$ slots per retained
column. In empty subtrees charge the row expectation before
splitting to the single reverse prefix of expected size $O(d_0/q)$
in Section~\ref{rb:navigation}. Extra copies cost a geometric
factor. Merges add $O(A\ell)$ and $O(A\ell d_0/q)$ respectively
by~\eqref{rb:mergecount}.

Divide entry counts by $s$ and add one tail per activated
segment. Retrieval and minima cost constant work per word by
Lemma~\ref{lem:row}. A single snapshot or closure
uses the bounds for centers with $1$ for $A$. The bounds
including merges cover
a halving, since Section~\ref{rb:tables} uses constantly many
forward sets, one exit per joint class and $O(\ell)$ reverse
sets, each reverse set using only centers.
Direct prefixes have expected size $O(d_0/q)$ per column
before visits. Charge their visits by row. The $O(A)$ passes of
transposition in Section~\ref{rb:strings} act only on extracted
true positions and their tails, once per~transfer.

\hd{First pass}
At a packed node charge retrieval to the charging set $D$,
comparisons and transfers to the physical domain $Y$, and
tails to its sources by~\eqref{rb:segments}. The node uses
$O(\ell)$ halvings. The root tables, tests and contractions use
$O(A\ell^2)$ snapshots and closures. In particular, for each
of the $4b$ step columns, relax just the explicit marks and
close the entries on the same ordinary~graph.

For reverse
columns use its stored opposite orientation. Neither the
eligibility nor the matrix changes, so these columns use no
direct-list transfers. Contraction creates only explicit root
arcs. The $O(A)$-pass transfers here are for port lists, once
per halving. The batches have $\sum r_i=O(A)$. Hence all these
operations fit $O(\ell)$ uses of the second line.
By~\eqref{rb:stringcount} this~gives
\[
 O\!\left(\frac{A\ell^2}{qs}\sum_{\rm packed\ nodes}
             (d_0|D|+U_Y)\right)
                 =O(W_0 A^2\ell^2/q).
\]
Here the two exterior steps of Section~\ref{rb:first} keep the
number of charges to each $D$ bounded by a~constant.

\hd{Second pass}
Use $U_X$ of~\eqref{rb:joinmass}. The two mixed solves at a join
use $O(\ell)$ halvings, thus $O(U_X A\ell^2/(qs))$ work.
The fresh cover and final closure use only the first line
with constant work per word.
The common acceptances and the split depths together give $O(\ell)$
sets per column and $O(\ell)$ tails per segment.
Lemma~\ref{lem:rank-splitting} gives $O(d_0\ell/q)$
singleton slots per column in~expectation.

Charge their
packed threshold partitions at $O(\ell)$ per word and later
visits by row, including a bounded mean number of cover
attempts and one use on the smaller graph. Sparse and intermediate
prefixes contain $O(d_0\ell/q)$ positions per column in expectation.
Their threshold searches cost $O(\ell)$ per word and transfer uses
$O(A)$ passes. Hence the second pass~costs
\[
 O\!\left(\frac{A\ell^2}{qs}\sum_X U_X\right)
                  =O(W_0 A^2\ell^2/q)
\]
for these~operations.

\hd{Other costs}
Outside the trial clocks charge $O(W_0)$ per whole first-pass
attempt for the permanent deletions and original-order exits of
Section~\ref{rb:strings}. Perform the exits after accepting
the parts leading to them. The direct ends of the first pass
fit this same allowance by Section~\ref{rb:mass}. Preparing the
disjoint tree of joins costs $O(W_0)$ once per round.
Include one tail per segment, covered by~\eqref{rb:segments}.

In the second pass the
small-entrance and missed-ball estimates of Section~\ref{rb:ports}
use $n/2^A\le d_0/\Lambda^{40}$ per point. At the exits of the
cover, Section~\ref{rb:navigation} allows $q$ times the actual
short list for inspecting a target with a clean sample.
Boundary and repeated rows have the separate denominators
$\Lambda^7,\Lambda^5$ there, sufficient since $s,q\le L$.
The point and ambiguity costs of Section~\ref{rb:strings}
and the additive errors in~\eqref{rb:color} are negligible
after summation over the $O(A2^A)$ joins. The polynomial caps
on exceptional executions never multiply an ordinary visit~bound.

\hd{Unresolved entries}
Apply Lemma~\ref{lem:rank-splitting} with $\delta\le1$ in each
direction and charge at most $d_0|X|\le U_X$ original slots.
Each position in the initial scan costs $O(z)$ word passes
including all splits, since each label uses $O(z)$ bits. Divide by $s$ and sum~\eqref{rb:joinmass}
to~obtain
\[
                 O(W_0 Az\sqrt{\ell/q})
\]
per~round.

Section~\ref{rb:pretrial} applies~\eqref{rb:color} to the
conditional means over the fresh tape including the shared
ranks and thresholds, before any decision to~commit.

\hd{Choice of the sample size}
Take $s\asymp L/A$ with small leading constant and $q$ the largest
power of two at most $\min\{A^2\ell^{C_q},s\}$, where $C_q>80$
covers all sampling requirements. Choose $C>C_q+2$ in
Proposition~\ref{prop:dense-lv}. Then $s/A\asymp L/A^2=\Omega(\ell^C)$,
so $q\ge A\ell^{C_q}$ for large inputs.
Write
\[
 V=W_0(1+A^2\ell^2/q),\qquad Az\sqrt{\ell/q}\le 1+A^2\ell^2/q.
\]
For trial $i$ we can therefore choose a predictable upper
bound $b_i$ on its conditional mean cost~satisfying
\[
 b_i\lesssim M2^{-20A}+
 \begin{cases}
 \displaystyle\frac{A\ell^2}{qs}(d_0|D|+U_Y)
         &\text{for a part at }Y,\\[6pt]
 \displaystyle\frac{h(X)}{ks}
       \left(\frac{A\ell^2}{q}+z\sqrt{\frac{\ell}{q}}\right)
         &\text{for a join at }X .
 \end{cases}
\]
The bound for a join includes repeated endpoints, whose incidence
bound uses $h(X)/k$ in Section~\ref{rb:navigation}. We have
$U_X\le h(X)/k=O(M)$ and $\sum_X h(X)/k=O(MA)$ by disjointness
at each depth. The remaining costs proportional to current incidences
fit the displayed bounds since $s,q\le L$. The additive errors
sum over $O(A2^A)$ entrances per first pass or tree of joins.
Thus each bound is $O(V/A)$ and their sum for one trial per
entrance is $O(V)$, also on an interrupted~tree.

\Needspace{.60\textheight}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:dense-lv}]
Use a common trial time limit $V'\asymp V/z$, rounded to a power
of two. Stop the analysis just before the first entrance violating
its static bound in Section~\ref{rb:pretrial}. Until then a trial
fails with conditional probability $O(z/A)$ by Markov's inequality
and the internal caps there. Allow one segment retrieval to
finish at timeout, as in Section~\ref{rb:strings}. For the
charged time $T_i\le 2V'$ of a trial,
its predictable mean bound $b_i$ and the indicator $I_i$ of
acceptance or termination, conditionally on the past we~have
\[
        \E T_i\le b_i=O(V/A),\qquad \E I_i\ge3/4.
\]
Section~\ref{rb:mass} proves that a whole first-pass attempt
requires repetition with conditional probability at most
$\ell^{-1/3}$, accounting for the change of law at local retries.
A completed round leaves $O(k/\sqrt\ell)$ negative arcs, so
$O(L/z)$ rounds suffice. Cap both kinds of consecutive retries
at $\ceil{L^2}$ and use polynomial fallback on~exhaustion.

Let $P$ count whole first-pass attempts up to this stop or
completion. Thus $\E P=O(L/z)$. For $p\ge C L/z$, $p$ attempts
require at least $p/2$ failures among their first $p-1$, with
$C$ sufficiently large. Hence
$\Pr(P\ge p)\le 2^p\ell^{-p/6}$, giving $P=O(L/z)$ except with
probability at most $n^{-c}$. This sharper tail is why the local
time limit uses $V/z$.

The bounds for accepted trials sum to $O(V(P+L/z))$, counting
also any terminating trial. Apply Lemma~\ref{ra:retry} to
$X=T_i/(2V')$ and $Y=b_i I_i/(2V')$ with $\gamma=3/4$.
Thus $\sum_i T_i=O(VL/z)$ in expectation and with the required
tail since $LV'=O(VL/z)$. The charges outside these clocks cost
$O(W_0(P+L/z))$. The static stop and exhaustion of either retry
cap have polynomially small probability of arbitrary order by
Section~\ref{rb:pretrial} and the conditional failure bounds over
$2^{O(A)}L^{O(1)}$ entrances. This absorbs all remaining work
including~fallback.

Including the one-time preparation in Section~\ref{sec:fullwords},
the total time is~therefore
\[
 O\!\left(MA+(L/z)W_0(1+A^2\ell^2/q)\right)
       =O\!\left(M\left(U+\frac{U^4\ell^2}{Lz}\right)\right),
                 \qquad A\asymp U .
\]
Indeed $LW_0=\Theta(MA)$. When $q$ is within a factor two of
$A^2\ell^{C_q}$ the extra factor is bounded, and when $q=s$
it contributes $O(MA^4\ell^2/(Lz))$. The two terms balance at
$U^3\ell^2\asymp Lz$.
\end{proof}

\bookmarksetup{startatroot}
\startgroup{Appendix}
\appendix
\Needspace{16\baselineskip}
\section{Computational model and data structures}\label{app:model}
\Needspace{10\baselineskip}
\subsection{Machine and real operations}
An arc has an identifier, two endpoints and one exact real weight.
The RAM uses $\Theta(\log(n+m))$-bit words. Word arithmetic including
division with remainder, comparisons, Boolean operations, shifts and
indexed access take unit time. Charge longer arrays by the operations
on their words. Only discrete data, including comparison outcomes,
may be addressed by value, inspected by bits or~packed.

Copy, add and compare reals at unit cost. Store $a-b$ as $(a,b)$,
compare by cross addition and test $x$ against zero by comparing
$x+x$ with $x$. Tag empty sums, infinity and missing entries.
Even in discarded trials each physical register must expand to
$(n+m)^{O(1)}$ input summands, with multiplicity before cancellation
in both entries. Rebuild on paths or restart from input columns
to limit this~expansion.

\hd{Scale and precision}
Repeated doubling and addition form an integer multiple in time proportional to the bit length of the multiplier. Store rational expressions by numerators with a prescribed common positive denominator held discretely. For $a>0$ and known polynomial bound on $|x/a|$, find $\lfloor x/a\rfloor$ in $O(L)$ additions and comparisons. Prepare $2^i a$ by doubling and try them in descending order, keeping the largest partial sum below or equal to $|x|$. For $x<0$ negate the resulting integer and subtract one more
unless the final sum equals $|x|$.

\Needspace{10\baselineskip}
\subsection{Initialization and sampling}
Charge all tables, writes, retries and verification. For sparse
polynomial address space map a live address to its position in a
compact list, accepting only in-range positions pointing back.
Clearing costs at most the writes. Independent fair bits cost one
operation each. Rejection from the next power of two samples a
uniform integer in fewer than two trials on average.
The probability of more than $r$ trials is at most $2^{-r}$.
Restarts use fresh bits and reuse~space.

For a sum $Y$ of independent indicators of mean sum $\mu$,
multiplying the individual factors gives
$\E e^{tY}\le\exp(\mu(e^t-1))$. For $|t|\le1$ this yields
$\E e^{t(Y-\mu)}\le\exp(\mu t^2)$. Applying Markov's
inequality with both signs of $t=\min\{1,h/(2\mu)\}$~gives
\[
 \Pr\{|Y-\mu|\ge h\}
 \le2\exp\big(-\min\{h^2/(4\mu),h/2\}\big)
 \qquad(h,\mu>0).
\]
For a uniform sample of $k$ names without replacement from $m$
names, the probability of missing a given $j$ of them is at most
$(1-j/m)^k$, by multiplying the successive conditional chances.
The same product is exact with replacement. These estimates
apply conditionally when the names or their order have been
fixed before the~draw.

\Needspace{.65\textheight}
\subsection{Small dictionaries and queues}
\label{app:trie}
In $L^{O(1)}$ slots, insertion, removal,
key change and a minimum over a slot interval take constant time
for $O(L)$-bit integer keys. Static predecessor with the same
key and set sizes also takes constant~time.

Break ties by slot. On $b=2^{\lfloor(\log L)/2\rfloor}$ slots
store the keys and encode the compact binary trie by its shape,
branching positions and leaf slots, using $O(b\log L)=o(L)$ bits.
Maintain a mask of branching positions. Tables on pairs of
$\lfloor L/32\rfloor$-bit key and mask chunks give selected bits
in order with counts. Concatenate constantly many answers. Follow
the resulting branch bits to a leaf by table lookup. Find the highest differing bit from the leaf key by
looking up the highest set bit in each chunk of the exclusive~or.

If the keys differ, splice just above the first lower test on the
path, or above the leaf if there is no such test. All keys of
that subtree agree there and above. Read the new key's bit there
to choose the side, even when the old mask was empty. The extreme
ranks of the subtree then give the query rank. For an inclusive
predecessor query append a suffix larger than every slot~index.

The old code, search leaf, differing position, side and new slot
determine the updated code by table lookup. Set the corresponding
mask bit. On deletion splice out the parent and clear its bit
only if no other branch uses the position. Handle the empty
and singleton tries directly. The code alone gives the least occupied key
in a slot interval by its leaf~slot.

For more slots use a constant-height $b$-ary tree of child minima.
Query the two boundary chains and the intervening complete ranges,
updating one chain on a change. For static predecessor store sorted
children by their least keys, and descend to the last eligible
child. Construction after sorting is linear by insertion into empty
directories allocated only for occupied nodes. The shared tables
take $2^{L/16}\operatorname{poly}(L)+2^{o(L)}=O(N^{1/4})$~time.

\Needspace{.79\textheight}
\subsection{Heaps and component trees}\label{app:trees}
Use heap-ordered trees with a list of roots, a pointer to a
minimum root and doubly linked child lists, as in the Fibonacci
heaps of Fredman and Tarjan~\cite{FT}. Insert a singleton at the
root list. On a decrease that violates the parent order, cut
the vertex to the root list. Mark a nonroot on losing its first
child since linking. On a second loss cut it too and continue
upwards. A vertex moved to the root list loses its mark. Update
the minimum on every insertion and~decrease.

To extract the minimum, promote its children to roots and scan
the roots into a table by degree. On a collision link the larger
root below the smaller and try the next degree. Choose a new
minimum from the table. Arbitrary deletion first decreases the
key below all others using a~flag.

In attachment order the $i$th surviving child had degree at
least $i-1$ at linking, so its current degree is at least $i-2$.
A degree-$d$ tree therefore has at least $2^{d/2}$ vertices by
induction, summing $1$ and the lower bounds for its children.
Thus the table has $O(L)$ positions. Use potential equal to the
root count plus twice the number of marked nonroots, scaled by
a fixed constant. Each cascading cut clears a mark and creates
one root. Each link removes a root, paying for the scan except
for the $O(L)$ remaining roots and promoted children. This gives
amortized time $O(1)$ for insertion and decrease, and $O(L)$
for deletion, on every prefix starting~empty.

\hd{Component trees}
In a strongly connected graph, adding arcs in order of their
labels gives a tree of distinct strong components under inclusion.
Start with singleton leaves. Sort the distinct labels and bisect
their range. Find the strong components at the middle threshold.
Send each arc present at that threshold to the lower recursion if
its endpoints lie in the same~component.

For the upper recursion contract the components and send all
remaining arcs there, discarding loops. A lower-label arc crossing
components is present from the start in this recursion. Indeed every
lower cycle stays inside one component, and above the threshold
each contracted component can be traversed freely. Identify the
contracted vertex with the root returned by the lower recursion
for that component. At a single label insert all ties~together.

At each split the two lists partition the surviving arcs.
Scan only incident vertices and carry singleton roots unchanged
when they have no lower arc. This takes linear time per depth.
Including sorting and binary ancestors, the total time on a
graph of size $s$ is $O(sL)$.

\section*{Acknowledgements}
Thanks to OpenAI's GPT-6.3 Astra for assistance with research and writing.

\clearpage
\thispagestyle{plain}
\renewcommand{\runningpart}{Single-source shortest paths}
\markboth{References}{References}
\phantomsection
\bookmarksetup{startatroot}

\end{document}